\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,hmargin=28mm,vmargin=29mm,headheight=15pt]{geometry}
\usepackage[mathscr]{euscript}
\usepackage{mathtools,amssymb,amsthm}
\usepackage{array}

\usepackage{graphicx}
\usepackage{jptext}
\newcommand{\Needspace}[1]{%
  \par\penalty-80\relax
  \ifdim\dimexpr\pagegoal-\pagetotal\relax<#1\relax
    \ifdim\pagetotal<\pagegoal\vfill\fi
    \penalty-10000\relax
  \fi}
\newcommand{\RefBox}[1]{%
  \ifhmode\ifdim\lastkern=-1sp\relax
    \hskip0pt plus .11\baselineskip minus .018em\relax
  \fi\fi
  \mbox{#1}\kern1sp\kern-1sp\relax}
\DeclareRobustCommand{\NamedRef}[2]{\RefBox{\hyperref[#2]{#1~\ref*{#2}}}}
\DeclareRobustCommand{\SectionRef}[1]{\RefBox{\hyperref[#1]{第\ref*{#1}節}}}
\usepackage[unicode,colorlinks=false,pdfborder={0 0 1},linkbordercolor={1 0 0},citebordercolor={0 1 0},urlbordercolor={0 1 1}]{hyperref}
\usepackage{bookmark}
\DeclareTextFontCommand{\jaemph}{\upshape\bfseries}
\AtBeginDocument{\let\emph\jaemph}
\makeatletter
\renewcommand*\l@section{\@tocline{1}{1.7pt}{0pt}{2.3em}{\bfseries}}
\renewcommand*\l@subsection{\@tocline{2}{0pt}{.6em}{2.4em}{}}
\makeatother
\AtBeginDocument{\postdisplaypenalty=10000\relax}
\AddToHook{cmd/section/before}{\Needspace{5\baselineskip}}
\AddToHook{cmd/subsection/before}{\Needspace{4\baselineskip}}
\ExplSyntaxOn
\clist_map_inline:nn { theorem, proposition, lemma, corollary, example, definition }
  { \AddToHook{env/#1/before}{\Needspace{4\baselineskip}} }
\ExplSyntaxOff

\AtBeginDocument{\rightskip=0pt plus 1.15em\relax}
\makeatletter
\DeclareMathAlphabet{\ishiki@script}{U}{eus}{m}{n}
\SetMathAlphabet{\ishiki@script}{bold}{U}{eus}{b}{n}

\newcommand*{\N}{\mathbb{N}}
\newcommand*{\Z}{\mathbb{Z}}
\newcommand*{\Q}{\mathbb{Q}}
\newcommand*{\R}{\mathbb{R}}
\newcommand*{\Nzero}{\Z_{\ge 0}}
\newcommand*{\EmptySet}{\emptyset}
\newcommand*{\ind}{\mathbf{1}}
\DeclareMathOperator{\Card}{Card}
\DeclarePairedDelimiter{\abs}{\lvert}{\rvert}
\DeclarePairedDelimiter{\norm}{\lVert}{\rVert}
\DeclarePairedDelimiter{\floor}{\lfloor}{\rfloor}
\newcommand*{\yoopenball}[3]{\mathrm{U}(#1,#2;#3)}
\newcommand*{\yoclosedball}[3]{\mathrm{B}(#1,#2;#3)}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\cl}{cl}
\newcommand*{\MetricSpace}[2]{(#1,#2)}
\newcommand*{\MetricQuotient}[2]{[#1,#2]}
\newcommand*{\GHSpace}{\ishiki@script{M}}
\newcommand*{\UnitDiameterGHSpace}{\GHSpace_{1}}
\newcommand*{\GHDistance}{\mathcal{GH}}
\newcommand*{\CompactHyperspace}{\ishiki@script{K}}
\newcommand*{\HausdorffDistance}[1]{\mathcal{H}[#1]}
\DeclareMathOperator{\Isom}{Isom}
\DeclareMathOperator{\Cor}{Cor}
\DeclareMathOperator{\dis}{dis}
\newcommand*{\SeparableHilbertSpace}{\ell^{2}}
\newcommand*{\ProbabilityMeasures}{\operatorname{\ishiki@script{P}\!rob}}
\newcommand*{\FullSupportProbabilities}[1]{\ProbabilityMeasures_{\mathrm{fs}}(#1)}
\DeclareMathOperator{\supp}{supp}
\newcommand*{\DiracProbability}{\delta}
\newcommand*{\Pushforward}{_{*}}
\makeatother

\newenvironment{useofai}{\par\medskip\noindent\textbf{AIの利用．}\ignorespaces}{\par}
\newcommand*{\MPIm}[1]{\operatorname{MPIm}_{#1}}
\newcommand*{\SourceGroup}{\MPIm{F}(X,d)}
\newcommand*{\TargetGroup}{\MPIm{F^{-1}}(Y,e)}
\newcommand*{\ActingGroup}[1]{\MPIm{\Psi}(#1,h)}
\newcommand*{\LawPushforward}{_{(2)}}
\newcommand*{\SelectedMeasure}[2]{\mathfrak m_{#1,#2}}
\newcounter{notepart}
\renewcommand*{\thenotepart}{\Roman{notepart}}
\newcommand{\notepart}[2]{%
  \clearpage\refstepcounter{notepart}%
  \addcontentsline{toc}{part}{第\thenotepart 部\texorpdfstring{\quad}{ }#2}%
  \begin{center}\large\bfseries 第\thenotepart 部\quad #2\end{center}\nobreak\medskip}
\makeatletter
\def\l@part#1#2{\addvspace{.5\baselineskip}\noindent{\bfseries #1\hfill #2}\par\nobreak}
\makeatother
\newcommand{\researchday}[2]{\Needspace{4\baselineskip}\subsection*{#1\texorpdfstring{\quad}{ }#2}}
\newcommand*{\EuclideanMetric}{d_{\mathrm{Euc}}}
\newcommand*{\IsometryClass}[2]{[#1,#2]}
\newcommand*{\Kmetric}[2]{\MetricSpace{\CompactHyperspace(#1)}{\HausdorffDistance{#2}}}
\newcommand*{\SingletonEmbedding}[1]{\iota_{#1}}
\newcommand*{\HyperspaceOperator}{T}
\newcommand*{\SubspacePairs}[1]{\mathcal{D}(#1)}
\newcommand*{\isometric}{\mathrel{\simeq_{\mathrm{iso}}}}
\newcommand*{\eps}{\varepsilon}
\newcommand*{\bp}{\boxtimes}
\newcommand*{\IndexedMaxProduct}{\mathop{\bp}}
\newcommand*{\CoordinateProjection}{\operatorname{pr}}
\newcommand*{\RestrictionTo}[2]{#1|_{#2}}
\newcommand*{\setopen}[3]{\mathfrak{U}[#1,#2;#3]}
\newcommand*{\setclosed}[3]{\mathfrak{B}[#1,#2;#3]}
\newcommand*{\OpenChainRelation}{\sim}
\newcommand*{\OpenChainComponent}[3]{C(#1,#2;#3)}
\newcommand*{\OpenChainComponents}[3]{\operatorname{Component}(#1,#2;#3)}
\newcommand*{\ChainSupport}[3]{S_{#2}^{#3}(#1)}
\newcommand*{\IndexedSupportComponent}[1]{P_{#1}}
\newcommand*{\ThresholdRelation}[2]{R_{\le #1}^{#2}}
\newcommand*{\EqualBallRelation}[2]{\equiv_{#1,#2}}
\newcommand*{\EqualBallClass}[3]{[#1]_{#2,#3}}
\newcommand*{\IsolationRadius}[1]{s_{#1}}
\newcommand*{\ChebyshevRadius}[1]{\operatorname{rad}_{#1}}
\newcommand*{\IsolationLayer}[1]{I_{#1}}
\newcommand*{\BallData}[4]{(#1,#2,#3;#4)}
\newcommand*{\BallHitComponents}[1]{\mathscr P(#1)}
\newcommand*{\BallLargeComponents}[1]{\mathcal{C}_{\ge 2}(#1)}
\newcommand*{\BallSingletonPoints}[1]{\operatorname{Iso}(#1)}
\newcommand*{\BallLargeUnion}[1]{D_{\ge 2}(#1)}
\newcommand*{\BallLargePart}[1]{A_{\ge 2}(#1)}
\newcommand*{\BallRequiredPoints}[1]{A_{\mathrm{far}}(#1)}
\newcommand*{\BallSupportComponent}[4]{P^{#1}_{#2}(#3,#4)}
\newcommand*{\CutComponentType}[3]{\tau^{#1}_{#2}(#3)}
\newcommand*{\LargestBallType}[1]{u_*(#1)}
\newcommand*{\BallCoverChoices}[1]{\mathcal U(#1)}
\newcommand*{\AugmentedBallCoverChoices}[1]{\mathcal V(#1)}
\newcommand*{\SingletonHitCount}[1]{N_1(#1)}
\newcommand*{\LargestTypeHitCount}[1]{N_{\max}(#1)}
\newcommand*{\PackingNumber}[1]{\operatorname{Sep}^{>}_{#1}}
\newcommand*{\ChainComponentCount}[1]{n_{#1}}
\newcommand*{\PosetMobius}[1]{\mu_{#1}}
\newcommand*{\MarkedMetricSpace}[3]{\bigl(#1,\{#2\}_{#3}\bigr)}
\newcommand*{\MarkedTypeMonoid}[1]{\mathcal{MM}[#1]}
\newcommand*{\ForgetMarks}[1]{\pi_{#1}}
\newcommand*{\PartialProductCounts}[1]{\mathcal{A}[#1]}
\newcommand*{\FactorRecovery}[1]{\operatorname{Rec}_{#1}}
\newcommand*{\RationalMonoidRing}[1]{\Q[#1]}
\newcommand*{\MonoidBasis}[1]{#1}
\DeclarePairedDelimiterXPP{\MonoidCoefficient}[2]{\operatorname{coef}}{(}{)}{}{#1,#2}
\newcommand*{\ApproximateCorrespondence}[1]{\Gamma_{#1}}
\newcommand*{\VietorisSymbol}{\mathscr{V}}
\newcommand*{\VietorisRelation}[1]{\VietorisSymbol(#1)}
\newcommand*{\RelationImage}[2]{#1[#2]}
\newcommand*{\ClosedRelationNeighborhood}[2]{N_{#1}[#2]}
\newcommand*{\BallAgreementRelation}[2]{C_{#1}(#2)}
\newcommand*{\AgreementProjection}[3]{\Pi_{#1}(#2,#3)}
\newcommand*{\RelationIterate}[2]{#1^{\circ #2}}
\newcommand*{\ConnectivityRadius}{\varpi}
\newcommand*{\GraphRelation}[1]{R_{#1}}
\newcommand*{\GraphHyperspace}[1]{\mathcal H(#1)}
\newcommand*{\GraphTwinClass}[2]{[#2]_{#1}}
\newcommand*{\GraphClosedNeighborhoodSize}[1]{b_{#1}}
\newcommand*{\GraphMinimumVertices}[1]{V_{\min}(#1)}
\newcommand*{\GraphPowerVertices}[1]{V_{\mathrm{pow}}(#1)}
\newcommand*{\GraphRecoveredVertices}[1]{V_{\mathrm{rec}}(#1)}
\newcommand*{\RecoveredTwinFamily}[1]{\operatorname{Tw}(#1)}
\newcommand*{\GraphClosedNeighborhood}[2]{\ClosedRelationNeighborhood{#1}{#2}}
\newcommand*{\HitFamily}[1]{\mathcal T(#1)}
\newcommand*{\MarkedIsometryClass}[2]{[#1;#2]}
\newcommand*{\ExtendedHyperspace}{\widehat{\CompactHyperspace}}
\newcommand*{\ExtendedHausdorffDistance}[1]{\widehat{\mathcal H}[#1]}
\newcommand*{\ExtendedKmetric}[2]{\MetricSpace{\ExtendedHyperspace(#1)}{\ExtendedHausdorffDistance{#2}}}
\newcommand*{\hypImage}{\mathcal{I}}
\newcommand*{\MarkedGHSpace}[1]{\GHSpace_{#1}^{*}}
\newcommand*{\ExtendedGHDistance}{\GHDistance^{\mathrm{ext}}}
\newcommand*{\MarkedGHDistance}[1]{\GHDistance_{#1}}
\newcommand*{\DiameterSlice}[1]{\GHSpace_{#1}}
\newcommand*{\SliceDistance}[1]{\GHDistance_{#1}^{\mathrm{res}}}
\newcommand*{\specd}{\operatorname{Spec}}
\newcommand*{\NeighborhoodSystem}[2]{\mathcal N_{#2}(#1)}
\newcommand*{\ClosedNeighborhoodSystem}[2]{\mathcal N^{\mathrm{cl}}_{#2}(#1)}
\newcommand*{\ScaleChainRelation}[2]{\sim_{<#1}^{#2}}
\newcommand*{\ClosedChainRelation}[2]{\sim_{\le #1}^{#2}}
\newcommand*{\ClosedChainComponent}[3]{C_{\le #2}^{#3}(#1)}
\newcommand*{\BestPackingDistance}[1]{\sigma_{#1}}
\newcommand*{\ContainingHyperspace}[2]{\CompactHyperspace_{#1}(#2)}
\newcommand*{\RestrictedVietorisRelation}[2]{V_{#1}(#2)}
\newcommand*{\Bor}{\mathcal B}
\newcommand*{\SampleProbability}{\mathbb P}
\newcommand*{\SampleProbabilitySpace}{(\Omega,\mathcal F,\SampleProbability)}
\newcommand*{\FiniteConfigurations}{\mathsf N_f}
\newcommand*{\LocallyFiniteConfigurations}{\mathsf N_{\mathrm{loc}}}
\newcommand*{\ConfigurationSigmaAlgebra}[1]{\mathcal E_{#1}}
\newcommand*{\PoissonMeasure}{\operatorname{Pois}}
\newcommand*{\UnionMap}[1]{v_{#1}}
\newcommand*{\SampleSetMap}[1]{u_{#1}}
\newcommand*{\HyperspaceMeasure}[1]{\mathcal{Q}[#1]}
\newcommand*{\UnionMeasure}[1]{P^\cup_{#1}}
\newcommand*{\LocalDimension}{\dim_{\mathrm{loc}}}
\newcommand*{\LowerLocalDimension}{\underline{\dim}_{\mathrm{loc}}}
\newcommand*{\UpperLocalDimension}{\overline{\dim}_{\mathrm{loc}}}
\newcommand*{\CapacityFunctional}[1]{T_{#1}}
\newcommand{\markfam}{\mathcal M}
\newcommand{\dmark}{D_{\markfam}}
\newcommand{\kernels}{\mathcal L}
\newcommand{\projerr}{B_{\markfam}}
\newcommand{\pack}{Q_e}
\newcommand{\wgt}{W_e}
\newcommand{\chains}[1]{\mathcal C_{#1}}
\newcommand{\hitbase}{\mathcal S_r}
\newcommand{\hitcomponents}{\mathcal P_r}
\newcommand{\dyadic}{\mathcal R}
\newcommand{\sumweights}{Z_{r,e}}
\newcommand{\uball}[1]{U_{#1}}
\newcommand*{\ZeroProjection}{\mathcal{Z}}
\newcommand*{\BiKat}{\mathcal{B}}
\newcommand*{\BallTest}{\mathcal{A}}
\newcommand{\capped}[2]{#1\wedge #2}
\newcommand*{\parts}[1]{\mathcal P_{#1}}
\newcommand*{\supportset}[1]{S_{#1}}
\newcommand*{\capnum}[1]{Q_{#1}}
\newcommand*{\pairenergy}[1]{J_{#1}}
\newcommand*{\pos}[1]{\left[#1\right]_{+}}
\newcommand*{\projection}{\operatorname{pr}}
\newcommand*{\markedrel}[1]{\mathcal R_{#1}}
\newcommand*{\iso}[1]{I_{#1}}
\newcommand*{\noniso}{N}
\newcommand*{\sepnum}[1]{\operatorname{Sep}^{\ge}_{#1}}
\newcommand*{\liftlaw}[1]{Q_{#1}}
\newcommand*{\obs}[2]{q_{#1}^{#2}}
\newcommand*{\samplelaw}[2]{\mathbb P_{#1,#2}}
\newcommand*{\cloudcost}[1]{J_{#1}}
\newcommand*{\plan}[1]{\pi_{#1}}
\newcommand*{\sourceset}[1]{\mathcal I(#1)}
\newcommand*{\family}{\boldsymbol{\gamma}}
\newcommand*{\diagmap}[1]{\iota_{#1}}
\newcommand*{\coeff}{\boldsymbol{a}}
\newcommand*{\data}{\mathcal D}
\newcommand*{\targets}[1]{\mathcal T(#1)}
\newcommand*{\omspace}[1]{\Omega(#1)}
\newcommand*{\fillball}[2]{V_{#1,#2}}
\newcommand*{\timen}[2]{T_{#1,#2}}
\newcommand*{\MetricDiameter}[2]{\diam(#1,#2)}
\newcommand*{\SingletonDiameter}[1]{\omega_{#1}}
\newcommand*{\SourceMark}[1]{P_{#1}}
\newcommand*{\TargetMark}[1]{Q_{#1}}
\newcommand*{\Candidates}[1]{S_{#1}}
\newcommand*{\DistTuple}[2]{\Delta_{#1}^{#2}}
\newcommand*{\AugmentedHyperspace}{\CompactHyperspace_0}
\newcommand*{\SampleObservation}[3]{\Theta_{#1,#2}^{#3}}
\newcommand*{\LeftObs}{\mathcal O}
\newcommand*{\RightObs}{\mathcal P}
\newcommand*{\K}{\CompactHyperspace}
\newcommand*{\Prob}{\ProbabilityMeasures}
\newcommand*{\HD}{\HausdorffDistance}
\newcommand*{\av}{\mathcal A}
\newcommand*{\dd}{\,\mathrm d}
\newcommand*{\RawLaw}{\Gamma}
\newcommand*{\CodedMixture}{\mathcal D}
\newcommand*{\MeanCode}{Q^{\mathrm{av}}}
\newcommand*{\BallPacking}[2]{s^{#1}_{#2}}
\newcommand*{\LawImage}{\mathscr{E}}
\newcommand*{\RecoverLaw}{\mathcal R}
\newcommand*{\EmpiricalCode}{\widetilde Q}
\newcommand*{\EmpiricalLaw}{\widetilde\Xi}
\newcommand*{\ReadEmpirical}{\widetilde R}
\newcommand*{\EmpiricalRange}{\widetilde O}
\newcommand*{\ChainParts}[1]{\mathcal C_{#1}}
\newcommand*{\JumpLevels}{\mathcal B}
\newcommand*{\MatchEvent}[1]{\mathscr J_{#1}}
\newcommand*{\SingleError}[1]{\ell_{#1}}
\newcommand*{\MaxError}{\ell_{\max}}
\newcommand*{\TestEvent}[1]{E_{#1}}
\newcommand*{\BaseMaps}[1]{\mathcal I_{#1}}
\newcommand*{\FixedLaw}[2]{\mathcal E_{#1,#2}}
\newcommand*{\Shannon}{\mathsf H}
\newcommand*{\RelEntropy}{\mathsf D}
\newcommand*{\CubicTest}[1]{{B^{(#1)}_{3,t}}}
\newcommand*{\TreeReciprocal}[1]{T(#1)}
\newcommand*{\TreeMass}[1]{\nu(#1)}
\newcommand*{\TreeMean}[1]{m(#1)}
\newcommand*{\TreeSum}{\mathcal Z}
\newcommand*{\CubicExpect}{\mathbb E}
\newcommand*{\CubicLaw}{\mathcal L_*}
\newcommand*{\CloseProbability}[2]{p^{#1}_{#2}}
\newcommand*{\BallProbability}[2]{q^{#1}_{#2}}

\newcommand*{\DirectImage}[1]{{#1}_{\to}}
\newcommand*{\Js}{\mathscr J}
\newcommand*{\PairRel}[2]{R_{#1}(#2)}
\newcommand*{\MaxRadius}{\ell}
\newcommand*{\KK}{\CompactHyperspace_0}
\newcommand*{\ExtendedHausdorff}[1]{\mathcal H_0[#1]}
\newcommand*{\HypLaw}[1]{\nu_{#1}}
\newcommand*{\OpenFamily}{\mathcal U}
\newcommand*{\JointContainment}[1]{F_{#1}}
\newcommand*{\IntersectionProduct}[1]{Q_{#1}}
\newcommand*{\RadiusCount}[2]{N_{#1,#2}}
\newtheoremstyle{jpmath}{6pt plus 2pt minus 2pt}{6pt plus 2pt minus 2pt}
  {\normalfont}{}{\bfseries}{．}{.5em}{}
\theoremstyle{jpmath}
\newtheorem{theorem}{定理}[section]
\newtheorem{lemma}[theorem]{補題}
\newtheorem{proposition}[theorem]{命題}
\newtheorem{corollary}[theorem]{系}
\newtheorem{definition}[theorem]{定義}
\newtheorem{localdefinition}[theorem]{定義}

\newtheorem{example}[theorem]{例}
\numberwithin{equation}{section}
\renewcommand{\proofname}{証明}
\makeatletter
\renewenvironment{proof}[1][\proofname]{%
  \par\pushQED{\qed}\normalfont\topsep6\p@\@plus6\p@\relax
  \trivlist\item[\hskip\labelsep{\normalfont\bfseries #1．}]\ignorespaces
}{\popQED\endtrivlist\@endpefalse}
\makeatother
\title[A Record of Attempts to Reconstruct Metric Spaces]{A Record of Attempts to Reconstruct Metric Spaces from Their Hyperspaces}
\author[伊敷喜斗]{伊敷喜斗 (Yoshito Ishiki)}
\address{東京都立大学 理学研究科 数理科学専攻\\〒192-0397 東京都八王子市南大沢}
\email{ishiki-yoshito@tmu.ac.jp}
\date{}

\hypersetup{pdftitle={A Record of Attempts to Reconstruct Metric Spaces from Their Hyperspaces},pdfauthor={Yoshito Ishiki (伊敷喜斗)},pdfkeywords={Hausdorff hyperspace, isometry, metric reconstruction, Poisson process, Haar integral, Wasserstein distance},pdflang={ja}}
\begin{document}
\raggedbottom
\begin{abstract}
非空コンパクト距離空間は，その Hausdorff 冪空間から等長同型を除いて復元できる．冪空間の等長同型写像が単点集合の全体を保つとは限らないのに，どのようにしてもとの空間の点を見いだすか．本稿では，著者の論文 \textit{Reconstruction of Compact Metric Spaces from Their Hyperspaces} の第1版とその後の日本語改訂稿に至るまでに試みた証明を記す．閉対応の極限，Poisson 標本，指定した半径の開球を保つ同相写像を用いて，対応する全ての部分冪空間からもとの部分集合を同時に復元する．また，基礎空間に指定した確率測度をも保つ等長同型写像の存在を判定し，正の一時刻での判定に対する反例を与える．冪空間を取る前後の距離の比と Haar 積分の最良指数を扱い，末尾に研究日誌と記録の索引を付す．
\end{abstract}
\maketitle
\noindent\begin{minipage}{\linewidth}
\small
\hrule height .4pt
\smallskip
\noindent\textbf{翻訳のための AI 利用．}著者は，英語その他の言語への翻訳を目的として，本稿の全部または一部を AI に読み込ませることを許可する．\par
\smallskip
\noindent\textbf{Permission for AI-assisted translation.} You may upload all or part of this paper to an AI tool to translate it into English or any other language.\par
\smallskip
\hrule height .4pt
\end{minipage}\par
\setcounter{tocdepth}{1}
\bookmarksetup{depth=2}
\tableofcontents

\section{序論}\label{sec:introduction}

非空コンパクト距離空間 $\MetricSpace{X}{d}$ の空でないコンパクト部分集合全体を $\CompactHyperspace(X)$ と書く．これにHausdorff距離 $\HausdorffDistance{d}$ を入れた $\Kmetric{X}{d}$ を $\MetricSpace{X}{d}$ の\emph{冪空間}と呼ぶ．$\Kmetric{X}{d}$ から，もとの距離空間 $\MetricSpace{X}{d}$ を等長同型を除いて復元できるだろうか．
答えは肯定的である．二つの非空コンパクト距離空間の冪空間が等長同型ならば，もとの二つの空間も等長同型である．これが著者の論文 \textit{Reconstruction of Compact Metric Spaces from Their Hyperspaces} の日本語改訂稿（以下，\emph{改訂稿}と呼ぶ）の主定理である（\cite[定理1.1]{IshikiReconstructionJa2026}）．以下，距離を保つ写像を\emph{等長埋め込み}と呼び，全射である等長埋め込みを\emph{等長同型写像}と呼ぶ．

本稿では，冪空間の等長同型写像を一つ指定して，もとの空間の部分集合まで同時に復元する．この結論を\NamedRef{定理}{thm:reconstruction}に述べる．著者が Hexagon で公開した第1版（\href{https://hexagonmath.org/2612.01685v1}{Hexagon:2612.01685v1}）では，さらに基礎空間に確率測度を指定して復元の条件を求めた（\cite[定理1.3]{IshikiReconstruction2026}）．第\ref{part:law}部でその結果を扱い，第\ref{part:radii}部で改訂稿の証明に戻る．

各 $E\subseteq X$ には制限距離 $d_E=\RestrictionTo{d}{E\times E}$ を入れる．$\CompactHyperspace(E)=\{A\in\CompactHyperspace(X)\mid A\subseteq E\}$ とし，$\Kmetric{E}{d_E}$ を $E$ の\emph{部分冪空間}と呼ぶ．特に $\CompactHyperspace(\EmptySet)=\EmptySet$ である．
$x\in X$ と $C\subseteq X$ に対して $d(x,C)=\inf_{c\in C}d(x,c)$ とし，$\inf\EmptySet=+\infty$ と約束する．二つの部分集合 $E,L\subseteq X$ の間の距離は $d(E,L)=\inf_{e\in E,\,z\in L}d(e,z)$ と書く．
$A,B\in\CompactHyperspace(X)$ の\emph{Hausdorff距離}は
\[
 \HausdorffDistance{d}(A,B)=\max\left\{\max_{a\in A}d(a,B),\ \max_{b\in B}d(b,A)\right\}
\]
である．Blaschkeの選択定理（\NamedRef{定理}{cit:blaschke}）により，$\MetricSpace{X}{d}$ がコンパクトなら $\Kmetric{X}{d}$ もコンパクトである．

\Needspace{8\baselineskip}
\begin{theorem}[冪空間からの復元]\label{thm:reconstruction}

$\MetricSpace{X}{d},\MetricSpace{Y}{\rho}$ を非空コンパクト距離空間とし，写像
\[
 F\colon \Kmetric{X}{d}\to \Kmetric{Y}{\rho}
\]
を取る．もしも $F$ が等長同型写像ならば，ある等長同型写像 $f\colon\MetricSpace{X}{d}\to\MetricSpace{Y}{\rho}$ が存在し，任意のコンパクト部分集合 $E\subseteq X$ と $L\subseteq Y$ について
\begin{equation}\label{eq:marks}
 F(\CompactHyperspace(E))=\CompactHyperspace(L) \quad\Longrightarrow\quad f(E)=L
\end{equation}
が成り立つ．
\end{theorem}

第1版の系5.4（\cite[34--35頁]{IshikiReconstruction2026}）は，\NamedRef{定理}{thm:reconstruction}で $E,L$ を非空とした主張である．$F$ は全単射なので，\eqref{eq:marks}の仮定の下で $E,L$ の一方が空ならば他方も空である．従って空集合を許しても結論は変わらない．本稿では第\ref{subsec:proof-reconstruction}小節で閉対応の極限を用いて\NamedRef{定理}{thm:reconstruction}を証明する．写像 $F\colon\Kmetric{X}{d}\to\Kmetric{Y}{\rho}$ を取る．$E\subseteq X$ と $L\subseteq Y$ をそれぞれの空間のコンパクト部分集合の範囲で動かし，どちらにも空集合を許す．部分冪空間の像を用いて
\[
 \SubspacePairs{F}=\bigl\{(E,L)\mid F(\CompactHyperspace(E))=\CompactHyperspace(L)\bigr\}
\]
と定め，この集合の元を $F$ の\emph{印}と呼ぶ．ここで $F(\CompactHyperspace(E))$ は $\{F(A)\mid A\in\CompactHyperspace(E)\}$ である．各 $(E,L)\in\SubspacePairs{F}$ に対し，制限写像 $\RestrictionTo{F}{\CompactHyperspace(E)}\colon\CompactHyperspace(E)\to\CompactHyperspace(L)$ は全射であり，$E$ と $L$ がそれぞれその始域と終域を定める．$(\EmptySet,\EmptySet)$ は $\SubspacePairs{F}$ に属し，$F$ が全射なら $(X,Y)$ も属する．

非空コンパクト距離空間 $\MetricSpace{X}{d}$ の等長類を $\IsometryClass{X}{d}$ と書き，これらの類全体にGromov--Hausdorff距離を入れた空間を $\MetricSpace{\GHSpace}{\GHDistance}$ とする．\emph{冪空間作用素}を
\[
 \HyperspaceOperator\colon\MetricSpace{\GHSpace}{\GHDistance}\to\MetricSpace{\GHSpace}{\GHDistance},\qquad
 \HyperspaceOperator(\IsometryClass{X}{d})=\IsometryClass{\CompactHyperspace(X)}{\HausdorffDistance{d}}
\]
で定める．$\xi,\eta\in\GHSpace$ とする．Mikhailovの非拡大性定理（\cite[Theorem~2]{Mikhailov2018}）によれば
\[
 \GHDistance(\HyperspaceOperator(\xi),\HyperspaceOperator(\eta))\le\GHDistance(\xi,\eta)
\]
が成り立つ．本稿の\NamedRef{定理}{thm:reconstruction}から，この冪空間作用素 $\HyperspaceOperator$ が単射であることが従う（\NamedRef{系}{cor:hyperspace-injective}）．一方，著者の例（\cite[Theorem~5.1]{IshikiFiniteHyperspaces}）では，二つの有限超距離空間の等長類 $\xi,\eta$ について $\GHDistance(\xi,\eta)=3/2$ に対し $\GHDistance(\HyperspaceOperator(\xi),\HyperspaceOperator(\eta))=1$ である．

著者（\cite[Theorems~3.3 and~4.2]{IshikiFiniteHyperspaces}）は，有限距離空間 $\MetricSpace{X}{d}$ のうち，二点集合上の写像 $\{u,v\}\mapsto d(u,v)$ が単射である{もの（\emph{strongly rigid}な有限距離空間）}のクラス上で，冪空間作用素が単射であることを示した．有限超距離空間のクラス上でも同じ結論を得た．\NamedRef{定理}{thm:reconstruction}では，比較する二つの空間を任意の非空コンパクト距離空間に取れる．

冪空間の等長同型写像 $F$ 自身が，もとの空間の写像から誘導される場合もある．例えば，$\MetricSpace{V}{d_V}$ が狭義凸ノルムを持つ有限次元実ノルム空間で $d_V(u,v)=\norm{u-v}$ とする．ここで $\CompactHyperspace(V)$ は $\MetricSpace{V}{d_V}$ の非空コンパクト部分集合全体とする．Bandtの定理（\cite[Section~5, Theorem~4]{Bandt1986}）によれば，$\Kmetric{V}{d_V}$ の任意の等長自己同型写像 $F$ に対し，$\MetricSpace{V}{d_V}$ の等長自己同型写像 $f$ が存在し，全ての $A\in\CompactHyperspace(V)$ について $F(A)=f(A)$ が成り立つ．{一方，次の三点の例はAseev，Tetenov，Maksimova（\cite[ロシア語原著，第1節，164頁]{AseevTetenovMaksimova2005}）による．}

{
\begin{example}[もとの空間の写像から誘導されない等長同型写像]\label{ex:three-point-exchange}

実数 $u<v<w$ に対し $X_3=\{u,v,w\}$ とおく．$\Kmetric{X_3}{\EuclideanMetric}$ 上で $X_3$ と $\{u,w\}$ を交換し，他の元を全て固定する写像 $G$ は等長同型写像である．この $G$ は，$\MetricSpace{X_3}{\EuclideanMetric}$ のどの等長自己同型写像からも誘導されない．
\end{example}
\begin{proof}[{\NamedRef{例}{ex:three-point-exchange}の証明}]

$G$ の等長性はAseev，Tetenov，Maksimovaの上記の例による．もしも $\MetricSpace{X_3}{\EuclideanMetric}$ のある等長自己同型写像 $g$ が全ての $A\in\CompactHyperspace(X_3)$ について $G(A)=g(A)$ を満たすならば，各 $x\in X_3$ で $\{g(x)\}=G(\{x\})=\{x\}$ となる．従って $g(X_3)=X_3$ であるが，$G(X_3)=\{u,w\}$ である．\end{proof}}

{
\begin{example}[単点集合を二点集合に写す等長同型写像]\label{ex:two-point-exchange}

$X=\{u,v\}$，$d(u,v)=2$ とする二点距離空間 $\MetricSpace{X}{d}$ を取る．$\{u\}$ と $X$ を交換し，$\{v\}$ を固定する写像 $F$ は $\Kmetric{X}{d}$ の等長自己同型写像であり，
\[
 \SubspacePairs{F}=\{(\EmptySet,\EmptySet),(\{v\},\{v\}),(X,X)\}
\]
である．従って，もとの距離空間 $\MetricSpace{X}{d}$ の恒等写像はこの三組を全て保つ．
\end{example}
\begin{proof}[{\NamedRef{例}{ex:two-point-exchange}の証明}]

これはHidaの例（\cite[Lemma~4.14, p.~14]{Hida2026}）で距離を $2$ 倍したものである．相異なる $A,B\in\CompactHyperspace(X)$ について $\HausdorffDistance{d}(A,B)=2$ なので，$F$ は等長同型写像である．$F(\CompactHyperspace(\{u\}))=\{X\}$ は単点集合を元に持たず，どの部分冪空間にも等しくない．他の三つの部分冪空間はそれぞれ不変であり，主張の三組を得る．また，$\{u\}$ と $F(\{u\})$ を中心とする閉 $1$-球は相異なるが，半径 $t\ge2$ では両方の閉球が $\CompactHyperspace(X)$ に等しい．\end{proof}}

\paragraph*{閉対応による証明の概要}

以下，\NamedRef{定理}{thm:reconstruction}の等長同型写像 $F\colon\Kmetric{X}{d}\to\Kmetric{Y}{\rho}$ を固定する．$F(\{x\})$ は二点以上を含み得るので，各 $x\in X$ に複数の $y\in Y$ が対応することを許す．$\CoordinateProjection_1(x,y)=x$，$\CoordinateProjection_2(x,y)=y$ と書く．$C\subseteq X\times Y$ が $\CoordinateProjection_1(C)=X$ と $\CoordinateProjection_2(C)=Y$ を満たすとき，$C$ を $X,Y$ の\emph{対応}と呼ぶ．非空な関係 $S\subseteq X\times Y$ の\emph{歪み}を
\[
 \dis(S)=\sup_{(x,y),(z,w)\in S}\abs{d(x,z)-\rho(y,w)}
\]
と定める．各 $\eps>0$ に対し，$\dis(\ApproximateCorrespondence{\eps})\le\eps$ を満たす閉対応 $\ApproximateCorrespondence{\eps}$ を求める．さらに，任意の $(E,L)\in\SubspacePairs{F}$ に対し
\[
 \CoordinateProjection_1(\ApproximateCorrespondence{\eps}\cap(E\times L))=E,\qquad
 \CoordinateProjection_2(\ApproximateCorrespondence{\eps}\cap(E\times L))=L
\]
を要求する．{ここで重要なのは，組 $(E,L)$ ごとに閉対応を選び直さず，全ての組に対して一つの $\ApproximateCorrespondence{\eps}$ を用いることである．}

第\ref{sec:capacity}節では，距離 $r$ 未満の歩幅で互いに行き来できる点を一つの開 $r$-連鎖成分にまとめる．開 $r$-連鎖成分全体を $\{C_i\}_{i\in J}$ と重複なく列挙し，$A\in\CompactHyperspace(X)$ がどの成分と交わるか{を\emph{支持} }$\ChainSupport{A}{r}{d}=\{i\in J\mid A\cap C_i\ne\EmptySet\}$ で記録する．支持の値 $S$ を固定し，距離を $r$ で上から切断すると，$A\mapsto(A\cap C_i)_{i\in S}$ はこの $S$ を持つ集合全体から各成分の切断冪空間の最大積への等長同型写像になる．第\ref{sec:local-reconstruction}節では，各 $i\in J$ と各 $(E,L)\in\SubspacePairs{F}$ に対し，第 $i$ 因子に閉集合 $\CompactHyperspace(E\cap C_i)$ を指定する．成分の空でない部分族が与える積を，指定した閉集合を保つ等長同型写像によって分類する．各型の出現回数から，個々の因子の型と重複度を復元する（\NamedRef{系}{cor:truncated-factors}）．

有限距離空間 $\MetricSpace{X}{d}$ が一点ならば結論は明らかである．$X$ が二点以上を持つとき，半径 $\ConnectivityRadius$ を，距離 $t$ 以下の相異なる二点を結ぶグラフが連結になる最小の $t$ とする．このとき $\ConnectivityRadius>0$ である．開 $\ConnectivityRadius$-連鎖成分ごとの帰納法で $\ConnectivityRadius$ 未満の距離を，$t\ge \ConnectivityRadius$ の閉近傍が一致する頂点の類から残りの距離を復元する（\NamedRef{命題}{lem:finite-metric-marked}）．

一般のコンパクト距離空間 $\MetricSpace{X}{d}$ が二点以上を持つとき，$\eps>0$ を固定し，{各点 $u\in X$ の\emph{分離距離}} $\IsolationRadius{d}(u)=d(u,X\setminus\{u\})$ を用いて $a=\max\{\eps,\max_{u\in X}\IsolationRadius{d}(u)\}$ とおく．どの $b>a$ に対しても，分離距離が $b$ 以上の点は $\MetricSpace{X}{d}$ に存在しないので，\NamedRef{系}{cor:isolation-count}より $\MetricSpace{Y}{\rho}$ にも存在しない．非孤立点 $x\in X$ については，$A=F(\{x\})$ の直径が $\max_{v\in A}\IsolationRadius{\rho}(v)$ に等しく，従って $a$ 以下である（\NamedRef{命題}{prop:nonisolated-singleton-diameter}）．\NamedRef{命題}{lem:cloud-balls}より，各 $y\in A$ と $t\ge a$ に対し
\[
 \yoclosedball{A}{t}{\HausdorffDistance{\rho}}
 =\yoclosedball{\{y\}}{t}{\HausdorffDistance{\rho}}
\]
が成り立つ．{この等式を全ての $t\ge a$ で満たす $y\in Y$ が存在しないような $x\in X$ は，有限個の孤立点に限られる}（\NamedRef{系}{cor:cloud-projection-complement}）．半径 $a$ 以上の閉球から大きい距離を比較する．$a>\eps$ ならば，対応する一点成分の点どうしを組にする．二点以上を含む開 $a$-連鎖成分では，分離距離が $\eps$ を超える点の個数が $X$ 全体での個数より小さくなるので，帰納仮定を使う．$a=\eps$ なら，全ての $t\ge0$ で $\max\{\eps,\min\{t,a\}\}=\eps$ となり，この値を両空間で一致させるための帰納は不要である．残る孤立点を含む有限層に\NamedRef{命題}{lem:finite-metric-marked}を用いると，上の二つの射影条件を満たす閉対応 $\ApproximateCorrespondence{\eps}$ を得る（\NamedRef{命題}{prop:cloud-relation}）．

Blaschkeの選択定理により，閉対応の列 $\{\ApproximateCorrespondence{2^{-n}}\}_{n\in\Nzero}$ はHausdorff収束する部分列を持つ．その極限を $R$ とする．各 $(E,L)\in\SubspacePairs{F}$ について，全ての $x\in E$ で $\{x\}\times L$ に交わり，全ての $y\in L$ で $E\times\{y\}$ に交わるという条件は，極限に引き継がれる．従って $R\cap(E\times L)$ の両射影はそれぞれ $E,L$ である．Chowdhury--Mémoliの\NamedRef{補題}{cit:distortion-estimate}より歪みはHausdorff収束に関して連続なので，$\dis(\ApproximateCorrespondence{2^{-n}})\le 2^{-n}$ から $\dis(R)=0$ を得る．ゆえに $R$ は等長同型写像 $f$ のグラフであり，同じ $f$ が全ての $(E,L)\in\SubspacePairs{F}$ について $f(E)=L$ を満たす．

\subsection*{どの写像を復元するか}
$\MetricSpace{X}{d}$ の点 $x$ を $\{x\}$ に移してから $F$ を作用させると，得られるのは $Y$ の部分集合である．この集合から一点を選ぶだけで全ての距離を同時に保てるとは限らない．\NamedRef{定理}{thm:reconstruction}が要求するのは，部分冪空間が対応するときにその基礎を移すことである．例えば\NamedRef{例}{ex:two-point-exchange}で $F$ が固定する単点集合に着目すると，基礎空間で選ぶべき等長同型写像は恒等写像に限られる．この恒等写像が冪空間に誘導する写像は $F$ とは異なる．

以下ではこの違いを三つの問いに分ける．第一に，全ての印を同時に保つ写像のグラフをどのように構成するか．第二に，$F$ 自身が基礎空間の写像から誘導されることをどう判定するか．第三に，基礎空間の確率測度 $\mu,\nu$ を指定したとき，全ての印を保つ写像 $f$ の中に $f\Pushforward\mu=\nu$ を満たすものがあるか．

\subsection*{復元定理に至るまで}
2026年11月17日，歩幅の上限を固定して連鎖成分を対応させる方法で，全ての印を同時に保つ等長同型写像の存在を示した（第\ref{sec:diary}節，\hyperlink{record-163}{記録163}）．第\ref{sec:cloud}節と第\ref{sec:sample-proof}節の証明に共通するのは，$X\times Y$ の中に歪みが零に近づく閉対応の列を作ることである．第\ref{sec:sample-proof}節では，閉対応から点対を標本に取り，二つの点対が同時に選ばれる確率を用いて距離の一致を示す．12月1日には，閉対応の列から Hausdorff 収束する部分列を取れば，極限がそのまま求める写像のグラフになることを確かめた．この証明を第\ref{sec:cloud}節に置いた．

第1版では，極限を取る前から距離を正確に保つために，各点の像として $Y$ の非空コンパクト部分集合を許した．すなわち，同論文の第5節（\cite[命題5.3，系5.4，33--35頁]{IshikiReconstruction2026}）では，各 $s>0$ に対して等長埋め込み $j_s\colon\MetricSpace{X}{d}\to\Kmetric{Y}{\rho}$ を構成した．各 $j_s(x)$ の直径は $s$ 以下であり，任意の印 $(E,L)$ と $x\in E$ に対して $j_s(x)\subseteq L$ が成り立つ．$s=2^{-n}$ とし，Arzelà--Ascoli の定理により一様収束する部分列を取ると，各 $x$ で極限は単点集合 $\{f(x)\}$ となる．こうして得た $f$ が全ての印を保つ等長同型写像である．

第三の問いでは，$\mu,\nu$ の台がそれぞれ $X,Y$ の真部分集合であっても，$X$ 全体から $Y$ 全体への等長同型写像を求める．第1版の定理1.3（\cite[4頁，第8.3小節]{IshikiReconstruction2026}）は，全ての印を保ち，かつ $f\Pushforward\mu=\nu$ を満たす等長同型写像 $f$ が存在するかどうかを判定する三つの条件を与える．第一の条件は，$\mu$ に従う有限標本の順序と重複を記録した法則を，$F$ が $\nu$ について同様に定めた法則に移すことである．第二の条件は，単点集合上に移した測度の軌道間の距離が零となることである．第三の条件は，時刻を無限大にするとき hyperspatial lift の軌道間の距離が零に収束することである．本稿の\NamedRef{定理}{thm:law-reconstruct}で，求める $f$ の存在とこれら三条件とが同値であることを述べ，第\ref{subsec:law-recover-proof}小節で証明する．

\subsection*{本稿の構成}
第\ref{part:direct}部では，同じ閉対応から，集合の極限と標本の極限をそれぞれ取る．第\ref{part:applications}部では，冪空間作用素の単射性と距離の保存とを区別する．任意の非空開集合の中で，冪空間を取る前後の距離の比として $1/2$ から $1$ までの各値を実現できる（\NamedRef{系}{cor:local-contraction}）．また，一つの全台確率測度を適切に選べば，第二の問いをその測度から得られる冪空間測度によって判定できる（\NamedRef{定理}{prop:one-cloud-induced}）．

第\ref{part:soft}部では，閉対応を非負函数の劣位集合で表す．距離の誤差を $A$，射影の誤差を $B$ とすると，$A+\lambda B$ の最小値は最小歪みの $\min\{1,\lambda/2\}$ 倍になる（\NamedRef{定理}{thm:soft-penalty}）．第\ref{part:energy}部では，同じ開閉分割から実数値函数と輸送計画を別々に構成する．前者からは閉対応が，後者からは稠密な点列の各点に割り当てる確率測度が得られる．第\ref{part:tuple}部では，有限個の点の像を選ぶ問題を，単点像の直径が最大になる点に帰着する．

第\ref{part:law}部では，有限列の長さ，順序および反復を記録する法則を用いて第三の問いに答える．第\ref{part:time}部では正の一時刻を指定する．一方の台が有限のときに固定した二測度に対して成り立つことと，時刻に応じて二測度を選ぶときに成り立つことを分けて述べる．第\ref{part:moments}部では単点像の直径の指数函数を積分し，三次の評価で等号に近づくときの有限標本の法則を求める．

第\ref{part:radii}部では，もとの空間の二点間の距離が指定した半径より小さいかどうかを調べる．半径を大きい方から順に取り，そのたびに冪空間の間の写像を選び直す．このとき保ち続けた部分冪空間の対から，極限で全ての印を復元する．

第\ref{part:diary}部には，2026年11月16日から12月20日までの研究日誌と研究記録の索引を収めた．どの仮定を外すことができ，どの予想に反例が見つかったかを，その時点の記録に沿って記す．

\medskip\noindent\textbf{規約と記法．}

自然数と列の添字は $\Nzero=\{0,1,\ldots\}$ から取る．包含には $\subseteq$，真の包含には $\subsetneq$ を用いる．集合 $E$ の濃度を $\Card(E)$，直積 $E\times E$ を $E^2$ と書く．
位相空間 $X$ の部分集合 $E$ の閉包を $\cl_X(E)$ と書く．$\isometric$ は等長同型写像の存在を表す．

部分冪空間には $\MetricSpace{X}{d}$ の部分集合 $E$ 上の制限距離 $d_E$ が定めるHausdorff距離を用いる．すなわち $\HausdorffDistance{d_E}=\RestrictionTo{\HausdorffDistance{d}}{\CompactHyperspace(E)^2}$ である．

非空な $E\subseteq X$ の\emph{直径}を $\diam(E,d_E)=\sup_{x,y\in E}d(x,y)$ とする．
$E\subseteq X$ と $r>0$ に対し，\emph{開 $r$-近傍}と\emph{閉 $r$-近傍}を
\[
 \setopen{E}{r}{d}=\{y\in X\mid d(y,E)<r\},\qquad
 \setclosed{E}{r}{d}=\{y\in X\mid d(y,E)\le r\}
\]
とする．中心が点 $x$ のときは同じ式で $d(y,x)$ を用い，{\emph{開球} }$\yoopenball{x}{r}{d}$ {と\emph{閉球} }$\yoclosedball{x}{r}{d}$ を定める．閉近傍と閉球では $r=0$ も許す．特に $\setclosed{\{x\}}{r}{d}=\yoclosedball{x}{r}{d}$ である．例えば $A\in\CompactHyperspace(X)$ について $\setclosed{A}{r}{d}$ は $X$ の部分集合，$\yoclosedball{A}{r}{\HausdorffDistance{d}}$ は $\CompactHyperspace(X)$ の部分集合である．

距離空間 $\MetricSpace{X}{d}$ と $r>0$ に対し，{$d$ を $r$ で切断した\emph{切断距離} $d\wedge r$ を，}任意の $x,y\in X$ に対し $(d\wedge r)(x,y)=\min\{d(x,y),r\}$ で定める．

$\MetricSpace{X}{d}$ と $\MetricSpace{Y}{\rho}$ の\emph{最大積}を $\MetricSpace{X}{d}\bp\MetricSpace{Y}{\rho}=\MetricSpace{X\times Y}{d\bp\rho}$ と書く．その距離は
\[
 (d\bp\rho)((x,y),(z,w))=\max\{d(x,z),\rho(y,w)\}
\]
である．有限非空集合 $I$ で添字付けられた距離空間の族 $\{\MetricSpace{X_i}{d_i}\}_{i\in I}$ の最大積を $\MetricSpace{\prod_{i\in I}X_i}{\IndexedMaxProduct_{i\in I}d_i}$ と書く．積の二点 $x=(x_i)_{i\in I},\ y=(y_i)_{i\in I}$ の距離は $\max_{i\in I}d_i(x_i,y_i)$ である．

{各 $x\in X$ を $\{x\}$ に写す写像を\emph{単点埋め込み}と呼び，これを} $\SingletonEmbedding{d}\colon\MetricSpace{X}{d}\to\Kmetric{X}{d}$，$\SingletonEmbedding{d}(x)=\{x\}$ と書く．この写像は $\HausdorffDistance{d}(\{x\},\{y\})=d(x,y)$ を満たす．

\medskip\noindent\textbf{印と分離の規約．}
空集合の対は全ての写像が保つ．従って，$\SubspacePairs{F}$ にこの対を含めるかどうかは，復元すべき写像の集合を変えない．第\ref{part:tuple}部以降では，印の各集合から点を取るので，空集合の対を除く．また，二点間の距離を尺度 $s$ と比較するとき，$s$ より大きいことを要求する場合と $s$ 以上でよい場合を区別する．後者では，距離を上から $s$ で切っても分離条件が変わらない．

\begin{useofai}
証明の構成と点検，文献の照合，旧稿の整理，日本語原稿と \LaTeX ソースの作成および研究日誌の編纂に OpenAI Codex を用いた．
\end{useofai}

\notepart{direct}{閉対応の構成と二つの極限操作}\label{part:direct}
\section{冪空間の準備}\label{sec:capacity}

本節では，復元に用いる冪空間の二つの性質を示す．まず，非空コンパクト距離空間 $\MetricSpace{X}{d}$ の距離を $r>0$ で切断する．冪空間の各開 $r$-連鎖成分を，$\MetricSpace{X}{d}$ の開 $r$-連鎖成分に対応する冪空間の最大積として表す．この分解は第\ref{sec:finite}節で個々の因子を識別するために用いる．次に，$X$ の部分集合の近傍と，それが定める部分冪空間の近傍を結ぶ公式を述べる．閉対応の極限を取る第\ref{sec:cloud}節では，冪空間のコンパクト性，閉集合に交わるという条件の閉性，および歪みの連続性を用いる．

\begin{theorem}[{Blaschkeの選択定理，D.~Burago，Y.~Burago，S.~Ivanov \cite[Theorem~7.3.8, p.~253]{BBI2001}}]\label{cit:blaschke}

非空コンパクト距離空間 $\MetricSpace{X}{d}$ の冪空間 $\Kmetric{X}{d}$ はコンパクトである．
\end{theorem}

\subsection{開連鎖成分と積分解}\label{sec:chain-products}

非空コンパクト距離空間 $\MetricSpace{X}{d}$ と $r>0$ を取り，その開 $r$-連鎖成分を $\{C_i\}_{i\in J}$ とする．$A\in\CompactHyperspace(X)$ が交わる成分の添字を集めて $S=\{i\in J\mid A\cap C_i\ne\EmptySet\}$ とおく．二つの集合が冪空間の同じ開 $r$-連鎖成分に属することと，この添字集合が一致することは同値である．$S$ を固定すると，$A\mapsto(A\cap C_i)_{i\in S}$ は，$r$ で切断したHausdorff距離を各座標で切断した距離の最大値に移す（\NamedRef{命題}{lem:chain-support}）．後にこの積から因子を取り出すため，{等長埋め込み}による順序と，一点因子の個数を求めるRotaの反転公式も準備する．

\begin{localdefinition}[開連鎖とその成分]\label{def:chain-components}

距離空間 $\MetricSpace{X}{d}$ と $r>0$ を固定する．$x,y\in X$ とする．
$x$ から $y$ への\emph{開 $r$-連鎖}とは，$X$ の点の有限列 $x_0,\ldots,x_n$ で，$n\in\Nzero$，$x_0=x$，$x_n=y$ であり，$0\le i<n$ を満たす全ての整数 $i$ について
\[
 d(x_i,x_{i+1})<r
\]
が成り立つものをいう．このような列が存在するとき $x\OpenChainRelation y$ と書く．
これは $X$ 上の同値関係である．
$x$ の同値類 $\OpenChainComponent{x}{r}{d}=\{y\in X\mid x\OpenChainRelation y\}$ を，$x$ を含む\emph{開 $r$-連鎖成分}と呼ぶ．これらの成分がなす $X$ の分割を
\[
 \OpenChainComponents{X}{r}{d}
 =\{\OpenChainComponent{x}{r}{d}\mid x\in X\}
\]
と書く．
\end{localdefinition}

\begin{proof}[{\NamedRef{定義}{def:chain-components}の関係が同値関係であることの証明}]

任意の $x\in X$ に対し，一点の列 $(x)$ により $x\OpenChainRelation x$ が成り立つ．
$x$ から $y$ への開 $r$-連鎖 $x_0,\ldots,x_n$ を取る．距離の対称性により，逆順の列 $x_n,\ldots,x_0$ は $y$ から $x$ への開 $r$-連鎖である．
さらに $y$ から $z$ への開 $r$-連鎖 $y_0,\ldots,y_m$ があれば，$x_n=y=y_0$ より $d(x_n,y_0)=0<r$ である．したがって $x_0,\ldots,x_n,y_0,\ldots,y_m$ は $x$ から $z$ への開 $r$-連鎖である．\end{proof}

開 $r$-連鎖成分ごとに $r$ 未満のHausdorff距離を計算するために，Bandtの次の積補題を用いる．

\Needspace{8\baselineskip}
\begin{lemma}[{Bandtの積補題 \cite[Section~2, Product lemma, p.~176]{Bandt1986}}]\label{cit:bandt-product}

距離空間 $\MetricSpace{X}{d}$ の二つの非空部分集合 $C_1,C_2$ が
\[
 \delta=d(C_1,C_2)=\inf\{d(x,y)\mid x\in C_1,\ y\in C_2\}>0
\]
を満たすとする．$C_1\cup C_2$ のコンパクト部分集合で $C_1,C_2$ の両方と交わるもの全体を $\mathcal P$ とする．写像
\[
 \Phi\colon\MetricSpace{\mathcal P}{\RestrictionTo{\HausdorffDistance{d}}{\mathcal P^2}}\to\IndexedMaxProduct_{i=1,2}\Kmetric{C_i}{d_{C_i}},
 \qquad A\longmapsto(A\cap C_1,A\cap C_2)
\]
は全単射であり，逆写像は $(A_1,A_2)\mapsto A_1\cup A_2$ である．積に最大距離を入れると，$\Phi$ は $\delta$ 未満の距離を保つ．すなわち，{もしも $A,B\in\mathcal P$ が} $\HausdorffDistance{d}(A,B)<\delta$ {を満たすならば，}
\begin{equation}\label{eq:separated-hausdorff}
 \HausdorffDistance{d}(A,B)
 =\max_{i=1,2}\HausdorffDistance{d}(A\cap C_i,B\cap C_i)
\end{equation}
が成り立つ．
\end{lemma}

非空コンパクト距離空間 $\MetricSpace{X}{d}$ と $r>0$ を固定し，$\OpenChainComponents{X}{r}{d}$ の元を $\{C_i\}_{i\in J}$ と重複なく列挙する．$A\in\CompactHyperspace(X)\cup\{\EmptySet\}$ に対し，
\[
 \ChainSupport{A}{r}{d}=\{i\in J\mid A\cap C_i\ne\EmptySet\}
\]
を尺度 $r$ における $A$ の\emph{支持}と呼ぶ．特に $\ChainSupport{\EmptySet}{r}{d}=\EmptySet$ である．支持はこの列挙に関する添字の集合であり，対応する成分の族は $\{C_i\mid i\in\ChainSupport{A}{r}{d}\}$ である．

\begin{theorem}[{Franz \cite[Section~24, pp.~94--95, Theorem~24.6]{Franz1965}}]\label{cit:franz-chain-components}

$\MetricSpace{X}{d}$ をコンパクト距離空間とする．{このとき，各 $x\in X$ の連結成分} $C_X(x)$ は $\bigcap_{r>0}\OpenChainComponent{x}{r}{d}$ に等しい．
\end{theorem}{

\begin{theorem}[{Alonso-Morón--Cuchillo-Ibáñez--Luzón \cite[著者稿，Section~4, Corollary~12]{AlonsoMoronEtAl2008}}]\label{cit:finite-chain-partition}

$\MetricSpace{X}{d}$ を非空コンパクト距離空間とし，$r>0$ とする．このとき $\OpenChainComponents{X}{r}{d}$ は $X$ の有限開閉分割である．
\end{theorem}}

\begin{corollary}[開連鎖成分による連結成分の表示]\label{lem:chain-intersection}

{$\MetricSpace{X}{d}$ を非空コンパクト距離空間とする．このとき，各} $x\in X$ の連結成分 $C_X(x)$ は
\[
 C_X(x)=\bigcap_{r>0}\OpenChainComponent{x}{r}{d}
       =\bigcap_{n\in\Nzero}\OpenChainComponent{x}{2^{-n}}{d}
\]
である．
\end{corollary}

\begin{proof}

{}全ての $r>0$ にわたる共通部分の式はFranzの\NamedRef{定理}{cit:franz-chain-components}である．各 $r>0$ に対して $2^{-n}\le r$ となる $n\in\Nzero$ を取れば $\OpenChainComponent{x}{2^{-n}}{d}\subseteq\OpenChainComponent{x}{r}{d}$ となるので，二番目の等号も従う．\end{proof}

\begin{proposition}[開連鎖成分の積分解]\label{lem:chain-support}

非空コンパクト距離空間 $\MetricSpace{X}{d}$ と $r>0$ に対し，$\OpenChainComponents{X}{r}{d}$ の元を $\{C_i\}_{i\in J}$ と重複なく列挙する．非空な $S\subseteq J$ に対し
\[
 \IndexedSupportComponent{S}=\{A\in\CompactHyperspace(X)\mid \ChainSupport{A}{r}{d}=S\}
\]
とおくと，
\[
 \OpenChainComponents{\CompactHyperspace(X)}{r}{\HausdorffDistance{d}}
 =\{\IndexedSupportComponent{S}\mid\EmptySet\ne S\subseteq J\}
\]
が成り立つ．各非空部分集合 $S\subseteq J$ について，$\MetricSpace{\IndexedSupportComponent{S}}{\RestrictionTo{(\HausdorffDistance{d}\wedge r)}{\IndexedSupportComponent{S}^2}}$ は，写像 $\Phi_S\colon A\mapsto(A\cap C_i)_{i\in S}$ によって $\IndexedMaxProduct_{i\in S}\Kmetric{C_i}{d_{C_i}\wedge r}$ と等長である．
\end{proposition}

\begin{proof}

$\HausdorffDistance{d}(A,B)<r$ なら $a\in A\cap C_i$ に対して $d(a,b)<r$ となる $b\in B$ があり，$b\in C_i$ である．両向きに適用すると $\ChainSupport{A}{r}{d}=\ChainSupport{B}{r}{d}$ を得る．{逆に，非空な $S\subseteq J$ を固定する．Alonso-Morón--Cuchillo-Ibáñez--Luzónの\NamedRef{定理}{cit:finite-chain-partition}より $S$ は有限で，各 $C_i$ は開閉である．}$A$ を選ぶ前に各 $i\in S$ で一点 $c_i\in C_i$ を取る．任意の $A\in \IndexedSupportComponent{S}$ について，$A\cap C_i$ から有限な $r/2$-ネットを選び，その和集合を $D$ とすれば $\HausdorffDistance{d}(A,D)\le r/2$ となる．$D$ の点を添字付きで並べ，各点を順に $C_i$ 内の鎖に沿って $c_i$ へ移す．{動かす点以外の添字にある点全体を $H$ とし，その一歩を $u$ から $v$ への移動とする．途中で点が重なっても，一歩の距離は}
\[
 \HausdorffDistance{d}(H\cup\{u\},H\cup\{v\})\le d(u,v)<r
\]
である．どの $A\in \IndexedSupportComponent{S}$ からも同じ $\{c_i\mid i\in S\}$ に達するので，$\IndexedSupportComponent{S}$ は一つの成分である．

座標写像 $\Phi_S$ の逆写像は $(A_i)_{i\in S}\mapsto\bigcup_{i\in S}A_i$ である．任意の $A,B\in\IndexedSupportComponent{S}$ を取り，$h=\HausdorffDistance{d}(A,B)$，$h_i=\HausdorffDistance{d}(A\cap C_i,B\cap C_i)$ とおく．和集合を取れば $h\le\max_{i\in S} h_i$ である．$h<r$ のときは，各成分が残りの成分から $r$ 以上離れているのでBandtの積補題（\NamedRef{補題}{cit:bandt-product}）を順に適用して $h=\max_{i\in S} h_i$ を得る．$h\ge r$ のときは $\max_{i\in S} h_i\ge h\ge r$ である．従ってどちらの場合も $h\wedge r=\max_{i\in S}(h_i\wedge r)$ となる．これは $\HausdorffDistance{d\wedge r}=\HausdorffDistance{d}\wedge r$ より求める等長性である．\end{proof}

この積分解に現れる因子を比較するため，{等長埋め込み}が定める順序を用いる．
非空コンパクト距離空間 $\MetricSpace{X}{d},\MetricSpace{Y}{\rho}$ に対し，$\MetricSpace{X}{d}$ から $\MetricSpace{Y}{\rho}$ への{等長埋め込み}が存在するとき $\IsometryClass{X}{d}\preceq\IsometryClass{Y}{\rho}$ と書く．等長類 $u,v$ について，$u\preceq v$ かつ $u\ne v$ のとき $u\prec v$ と書く．

\begin{theorem}[{Freudenthal--Hurewicz \cite[Satz~VI]{FreudenthalHurewicz1936}}]\label{cit:compact-isometry}

コンパクト距離空間 $\MetricSpace{X}{d}$ の任意の{等長自己埋め込み} $u\colon\MetricSpace{X}{d}\to\MetricSpace{X}{d}$ は全射である．
\end{theorem}

\begin{theorem}[{Freudenthal--Hurewicz \cite[Satz~VII]{FreudenthalHurewicz1936}}]\label{cit:mutual-isometry}

$\MetricSpace{X}{d},\MetricSpace{Y}{\rho}$ をコンパクト距離空間とする．もしも両向きの{等長埋め込み}が存在するならば，$\MetricSpace{X}{d}\isometric\MetricSpace{Y}{\rho}$ である．
\end{theorem}

\begin{lemma}\label{lem:isometry-order}

非空コンパクト距離空間の等長類上で $\preceq$ は半順序である．
\end{lemma}

\begin{proof}

恒等写像により $\IsometryClass{X}{d}\preceq\IsometryClass{X}{d}$ である．{\allowbreak{}等長埋め込み} $\MetricSpace{X}{d}\to\MetricSpace{Y}{\rho}$ と $\MetricSpace{Y}{\rho}\to\MetricSpace{Z}{h}$ の合成も{等長埋め込み}なので推移律が従う．また $\IsometryClass{X}{d}\preceq\IsometryClass{Y}{\rho}\preceq\IsometryClass{X}{d}$ ならFreudenthal--Hurewiczの\NamedRef{定理}{cit:mutual-isometry}より両等長類は等しく，反対称律も成り立つ．\end{proof}

\begin{proposition}[最大積と等長類の半順序]\label{lem:product-order}

非空コンパクト距離空間 $\MetricSpace{X}{d},\MetricSpace{Y}{\rho}$ {を取る．もしも $\Card(Y)\ge2$ ならば} $\IsometryClass{X}{d}\prec\IsometryClass{X\times Y}{d\bp \rho}$ である．
\end{proposition}

\begin{proof}

相異なる二点 $y_0,y_1\in Y$ を取り，$i(x)=(x,y_0)$ とおく．最大距離の定義から $i$ は等長である．{逆向きの等長埋め込みが存在しないことを背理法で示す．等長埋め込み }$j\colon\MetricSpace{X\times Y}{d\bp \rho}\to\MetricSpace{X}{d}$ {が存在すると仮定する．このとき，}
\[
 (i\circ j)(X\times Y)\subseteq X\times\{y_0\},
 \qquad (X\times\{y_1\})\cap(i\circ j)(X\times Y)=\EmptySet
\]
となる．$X\ne\EmptySet$ より $i\circ j$ は全射でなく，コンパクト距離空間 $\MetricSpace{X\times Y}{d\bp \rho}$ に対するFreudenthal--Hurewiczの\NamedRef{定理}{cit:compact-isometry}に反する．\end{proof}

\begin{theorem}[{RotaのMöbius反転公式 \cite[Section~3, Corollary~1, p.~345]{Rota1964}}]\label{cit:mobius-upper}

$(P,\le)$ を\emph{局所有限}な半順序集合とする．すなわち，もしも $x\le y$ ならば区間 $[x,y]=\{z\in P\mid x\le z\le y\}$ は有限である．$P$ の\emph{Möbius函数}は，各 $x\in P$ に対して $\PosetMobius{P}(x,x)=1$ とおき，$x<y$ となる各 $x,y\in P$ について
\[
 \PosetMobius{P}(x,y)=-\sum_{\substack{z\in P\\x\le z<y}}\PosetMobius{P}(x,z)
\]
と再帰的に定める．$q\in P$ を固定する．もしも函数 $f\colon P\to\R$ が $x\not\le q$ となる全ての $x\in P$ に対して $f(x)=0$ を満たすならば，各 $x\in P$ について $g(x)=\sum_{\substack{y\in P\\y\ge x}}f(y)$ とおくと，全ての $x\in P$ について
\[
 f(x)=\sum_{\substack{y\in P\\y\ge x}}\PosetMobius{P}(x,y)\,g(y)
\]
が成り立つ．$g(x)$ と $f(x)$ を表す二つの和では，零でない項は $x\le y\le q$ を満たす．
\end{theorem}

\subsection{部分冪空間の近傍と閉対応の極限}

非空コンパクト距離空間 $\MetricSpace{X}{d}$ で，$A\in\CompactHyperspace(X)$ を $E\in\CompactHyperspace(X)$ の部分集合でどこまで近似できるかを調べる．Mikhailovの距離公式から部分冪空間の閉近傍を求める．指定した誤差 $t$ で近似できるとき，{\NamedRef{系}{cor:largest-approximation}は} $\HausdorffDistance{d}(A,B)\le t$ を満たす $B\in\CompactHyperspace(E)$ のうち包含に関する最大元を与える．この集合を\NamedRef{命題}{lem:ball-hit-criterion}で用いる．主定理で閉対応の極限を取るために，閉集合と交わるという条件がHausdorff収束の下で保たれることと，歪みの変化をHausdorff距離で抑える評価を述べる．

\begin{proposition}[{Mikhailovの距離公式 \cite[Proposition~7, Corollary~2]{Mikhailov2018}{}}]\label{cit:distance-to-pure}

非空コンパクト距離空間 $\MetricSpace{X}{d}$ と $A,E\in\CompactHyperspace(X)$ に対し，冪空間 $\Kmetric{X}{d}$ では
\begin{equation}\label{eq:pure-subspace-distance}
 \min_{B\in\CompactHyperspace(E)}\HausdorffDistance{d}(A,B)=\max_{a\in A}d(a,E)
\end{equation}
が成り立つ．{}
\end{proposition}

\begin{proof}

{Mikhailovの命題と系を，周囲の距離空間を $\MetricSpace{X}{d}$，その二つのコンパクト部分集合を $A,E$ として用いると，
\[
 \HausdorffDistance{d}(A,\CompactHyperspace(E))
    =\sup_{a\in A}d(a,E)
\]
となる．右辺は $A$ のコンパクト性により最大値である．また，Blaschkeの\NamedRef{定理}{cit:blaschke}より $\Kmetric{E}{d_E}$ はコンパクトなので，左辺の下限も達成される．}\end{proof}{

\begin{corollary}[{閉球内の最大元}]\label{cor:largest-approximation}

非空コンパクト距離空間 $\MetricSpace{X}{d}$ と $A,E\in\CompactHyperspace(X)$ を取る．もしも $t\ge\max_{a\in A}d(a,E)$ ならば，
\[
 \{B\in\CompactHyperspace(E)\mid\HausdorffDistance{d}(A,B)\le t\}
\]
は包含に関する最大元 $B_t=E\cap\setclosed{A}{t}{d}$ を持つ．
\end{corollary}
\begin{proof}

Mikhailovの距離公式\eqref{eq:pure-subspace-distance}より，この族は空でない．任意の元 $B$ について $B\subseteq E\cap\setclosed{A}{t}{d}=B_t$ である．従って $B_t$ は非空コンパクトで，$A\subseteq\setclosed{B}{t}{d}\subseteq\setclosed{B_t}{t}{d}$ と $B_t\subseteq\setclosed{A}{t}{d}$ より $\HausdorffDistance{d}(A,B_t)\le t$ を得る．\end{proof}}

\begin{corollary}\label{cor:pure-closed-neighborhood}

非空コンパクト距離空間 $\MetricSpace{X}{d}$ と $E\in\CompactHyperspace(X)$，$s>0$ に対し，$\setclosed{\CompactHyperspace(E)}{s}{\HausdorffDistance{d}}=\CompactHyperspace(\setclosed{E}{s}{d})$ が成り立つ．
\end{corollary}

\begin{proof}

$A\in\CompactHyperspace(X)$ を取る．Mikhailovの距離公式\eqref{eq:pure-subspace-distance}により，$A$ が左辺に属する条件は $\max_{a\in A}d(a,E)\le s$ である．これは全ての $a\in A$ が $\setclosed{E}{s}{d}$ に属することと同値である．従って左辺は $\{A\in\CompactHyperspace(X)\mid A\subseteq\setclosed{E}{s}{d}\}=\CompactHyperspace(\setclosed{E}{s}{d})$ に等しい．\end{proof}\Needspace{6\baselineskip}{

\begin{theorem}[{Vietoris位相とHausdorff距離位相の一致，Michael \cite[Theorem~3.3, p.~160, Proposition~3.6, p.~161]{Michael1951}}]\label{cit:michael-vietoris}

$\MetricSpace{X}{d}$ を非空コンパクト距離空間とする．開集合 $U\subseteq X$ に対する $\{A\in\CompactHyperspace(X)\mid A\subseteq U\}$ と $\{A\in\CompactHyperspace(X)\mid A\cap U\ne\EmptySet\}$ を準開基とする $\CompactHyperspace(X)$ 上の位相を\emph{Vietoris位相}と呼ぶ．このとき，Vietoris位相は $\HausdorffDistance{d}$ が定める位相と一致する．
\end{theorem}}

\begin{theorem}[{{\allowbreak{}閉集合に交わる集合族の閉性，Michael \cite[Lemma~2.2.2, p.~156]{Michael1951}}}]\label{cit:michael-closed-hits}

非空コンパクト距離空間 $\MetricSpace{X}{d}$ を取る．{このとき，}閉集合 $B\subseteq X$ に対し，$\HitFamily{B}=\{A\in\CompactHyperspace(X)\mid A\cap B\ne\EmptySet\}$ は $\Kmetric{X}{d}$ の閉部分集合である．
\end{theorem}

\begin{lemma}[{Chowdhury--Mémoliの歪みの評価 \cite[Lemma~2.1(3), p.~56]{ChowdhuryMemoli2018}}]\label{cit:distortion-estimate}

非空コンパクト距離空間 $\MetricSpace{X}{d},\MetricSpace{Y}{\rho}$ の最大積を $\MetricSpace{Z}{h}=\MetricSpace{X}{d}\bp\MetricSpace{Y}{\rho}$ とする．任意の $R,S\in\CompactHyperspace(Z)$ について
\[
 \abs{\dis(R)-\dis(S)}\le 4\HausdorffDistance{h}(R,S)
\]
が成り立つ．
\end{lemma}

\section{閉近傍と有限距離空間の復元}\label{sec:local-reconstruction}

本節では，冪空間からもとの距離空間を復元するための二つの手順を示す．まず，もとの距離空間上の関係を冪空間に持ち上げ，その関係とHausdorff距離から，部分集合の閉近傍に含まれる非空コンパクト集合の族を識別する．次に，前節の積分解の各因子に閉集合の族を指定し，この族を保つ等長同型写像に関して，因子の型とその個数を復元する．有限距離空間では，これを各半径の閾値グラフにおける閉近傍の比較と組み合わせて，任意の二点間の距離を復元する（\NamedRef{命題}{lem:finite-metric-marked}）．

\paragraph*{関係のVietoris持ち上げ}

コンパクト距離空間 $\MetricSpace{X}{d},\MetricSpace{Y}{\rho}$ と関係 $R\subseteq X\times Y$ を取る．$A\subseteq X$ の $R$ による像を $\RelationImage{R}{A}=\{y\in Y\mid \exists a\in A,\ (a,y)\in R\}$ と書く．
{\emph{逆関係}を} $R^{-1}=\{(y,x)\mid (x,y)\in R\}$ と書く．$R$ の\emph{Vietoris持ち上げ}とは，$\CompactHyperspace(X)$ と $\CompactHyperspace(Y)$ の間の次の関係 $\VietorisRelation{R}$ をいう．$A\in\CompactHyperspace(X)$ と $B\in\CompactHyperspace(Y)$ に対し，
\[
 (A,B)\in\VietorisRelation{R}
 \quad\Longleftrightarrow\quad
 A\subseteq\RelationImage{R^{-1}}{B}\ \text{かつ}\ B\subseteq\RelationImage{R}{A}
\]
が成り立つ．
第一の包含は，各 $a\in A$ に対し $(a,b)\in R$ となる $b\in B$ が存在することを表す．第二の包含では，逆に各 $b\in B$ がそのような $a\in A$ を持つ．{この二つの包含で定まる関係は，\emph{Egli--Milner関係}の}非空コンパクト集合への制限である（Abbadini--Bezhanishvili--Carai~\cite[Definition~2.4, p.~217]{AbbadiniEtAl2024}）．要素ごとの表示はGoy--Petrişan--Aiguierによる定理24の証明（\cite[p.~132:12]{GoyPetrisanAiguier2021}）にも現れる．

有限距離空間 $\MetricSpace{X}{d}$ では $\CompactHyperspace(X)$ は $X$ の非空部分集合全体である．$t\ge0$ を固定し，点の隣接関係を $R=\{(x,y)\in X^2\mid d(x,y)\le t\}$ と定める．任意の $A,B\in\CompactHyperspace(X)$ について $(A,B)\in\VietorisRelation{R}$ と $\HausdorffDistance{d}(A,B)\le t$ は同値である（第\ref{sec:neighborhood}節）．各閾値で点どうしの隣接関係を部分集合どうしの隣接関係に移すという意味で，Vietoris持ち上げはHausdorff冪空間の構成の離散版である．

\begin{proposition}[{Abbadini--Bezhanishvili--Carai \cite[Proposition~2.6, p.~217]{AbbadiniEtAl2024}}]\label{cit:vietoris-closed}

コンパクト距離空間 $\MetricSpace{X}{d},\MetricSpace{Y}{\rho}$ に対し，もしも $R\subseteq X\times Y$ が閉ならば，$\VietorisRelation{R}$ は積空間 $\Kmetric{X}{d}\bp\Kmetric{Y}{\rho}$ の閉集合である．
\end{proposition}

\begin{proof}

空集合を含む全閉集合上のEgli--Milner関係を $\widetilde{\VietorisSymbol}(R)$ と書く．Abbadini--Bezhanishvili--Caraiの命題（\cite[Proposition~2.6]{AbbadiniEtAl2024}）により，この関係はVietoris位相に関して閉である．定義から
\[
 \VietorisRelation{R}=\widetilde{\VietorisSymbol}(R)\cap
       \bigl(\CompactHyperspace(X)\times\CompactHyperspace(Y)\bigr)
\]
である．
{Michaelの\NamedRef{定理}{cit:michael-vietoris}}より，各因子の相対位相はHausdorff距離の位相に等しい．従ってこの制限は積空間の閉集合である．\end{proof}

\begin{proposition}[{{\allowbreak{}Vietoris持ち上げの合成，Goy--Petrişan--Aiguier \cite[Theorem~6, Propositions~18--19]{GoyPetrisanAiguier2021}，Abbadini--Bezhanishvili--Carai \cite[Theorem~2.8(2)]{AbbadiniEtAl2024}}}]\label{cit:vietoris}

三つのコンパクト距離空間 $\MetricSpace{X}{d},\MetricSpace{Y}{\rho},\MetricSpace{Z}{h}$ {を取る．もしも $R\subseteq X\times Y$ と $S\subseteq Y\times Z$ がともに閉関係ならば，} $\VietorisRelation{S\circ R}=\VietorisRelation{S}\circ \VietorisRelation{R}$ である．
\end{proposition}

\begin{proof}

{空集合も含めた閉集合全体について，Abbadini--Bezhanishvili--Caraiの定理（\cite[Theorem~2.8(2), pp.~218--219]{AbbadiniEtAl2024}）を $R,S$ に適用すると，
\[
 \widetilde{\VietorisSymbol}(S\circ R)
 =\widetilde{\VietorisSymbol}(S)\circ\widetilde{\VietorisSymbol}(R)
\]
を得る．この定理を先に証明したのはGoy--Petrişan--Aiguierである（\cite[p.~247, Note Added in Proof]{AbbadiniEtAl2024}）．}
$A\in\CompactHyperspace(X)$ を取る．この合成で $A$ に続く中間の閉集合 $B\subseteq Y$ は，$(A,B)\in\widetilde{\VietorisSymbol}(R)$ を満たす．定義より $A\subseteq\RelationImage{R^{-1}}{B}$ であり，$A\ne\EmptySet$ なので $B\ne\EmptySet$ である．$\MetricSpace{Y}{\rho}$ はコンパクトなので $B\in\CompactHyperspace(Y)$ となり，両辺を $\CompactHyperspace(X)\times\CompactHyperspace(Z)$ に制限すれば主張の等式を得る．\end{proof}

\subsection{閾値グラフによる閉近傍の復元}\label{sec:neighborhood}

非空コンパクト距離空間 $\MetricSpace{X}{d}$ と反射的かつ対称な閉関係 $R\subseteq S\subseteq X^2$ を取り，$A\in\CompactHyperspace(X)$ とする．反射性から $A\subseteq\RelationImage{S}{A}$ であり，$\RelationImage{S}{A}=\CoordinateProjection_2(S\cap(A\times X))$ はコンパクト集合の第2座標への射影像なのでコンパクトである．\NamedRef{命題}{lem:neighborhood}の仮定の下で，距離 $\HausdorffDistance{d}$ と二つのVietoris持ち上げ $\VietorisRelation{R},\VietorisRelation{S}$ から $\CompactHyperspace(\RelationImage{S}{A})$ を復元する．まず $\RelationImage{R}{B}=X$ を満たす非空コンパクト集合 $B\subseteq X$ の族を識別し，次に，どの閉近傍の和集合を取れば求める族が得られるかを示す．有限最大積にも同じ構成を施し，第\ref{sec:rigidity}節で使う，指定点を含む直積形の真部分集合を得る．以下，$R$ を頂点集合 $X$ を持つグラフの隣接関係とみなす．各頂点にはループがある．一般に，集合 $Z$ 上の反射的かつ対称な関係 $T$ と $z\in Z$ に対し，{$z$ の\emph{閉近傍}を} $\ClosedRelationNeighborhood{T}{z}=\RelationImage{T}{\{z\}}$ と書く．$A,B\subseteq X$ に対し，$B\subseteq\RelationImage{R}{A}$ のとき $A$ は $B$ を $R$ で\emph{覆う}という．$\RelationImage{R}{A}=X$ である $A$ を $R$ の\emph{支配集合}と呼ぶ．

距離空間 $\MetricSpace{X}{d}$ と $t\ge0$ に対し，{距離が $t$ 以下の点対からなる\emph{閾値関係}を}
\[
 \ThresholdRelation{t}{d}=\{(x,y)\in X^2\mid d(x,y)\le t\}
\]
とおく．これは $X$ 上の反射的かつ対称な閉関係である．{
\begin{lemma}[閾値関係とHausdorff距離]\label{lem:threshold-vietoris}

距離空間 $\MetricSpace{X}{d}$ と $t\ge0$ を取る．任意の $A,B\in\CompactHyperspace(X)$ に対し，
\[
 \RelationImage{\ThresholdRelation{t}{d}}{A}=\setclosed{A}{t}{d},
 \qquad
 (A,B)\in\VietorisRelation{\ThresholdRelation{t}{d}}
 \quad\Longleftrightarrow\quad \HausdorffDistance{d}(A,B)\le t
\]
が成り立つ．
\end{lemma}
\begin{proof}[{\NamedRef{補題}{lem:threshold-vietoris}の証明}]

$x\in X$ に対し，$A$ のコンパクト性から $d(x,A)=d(x,u)$ となる $u\in A$ がある．従って $d(x,A)\le t$ となるのは，ある $u\in A$ について $(u,x)\in\ThresholdRelation{t}{d}$ のときである．これが第一式を与える．第二式は，対称性と第一式により，持ち上げの二条件が $A\subseteq\setclosed{B}{t}{d}$ と $B\subseteq\setclosed{A}{t}{d}$ になることから従う．\end{proof}}

一般の $R$ についても，$\ClosedRelationNeighborhood{\VietorisRelation{R}}{A}$ は冪空間で $A$ に隣接する元の集合である．まず，これが一つの部分冪空間に等しくなる条件を求める．

\begin{proposition}[閉近傍が部分冪空間となる条件]\label{lem:pure-ball-criterion}

{非空コンパクト距離空間 $\MetricSpace{X}{d}$ とその上の反射的かつ対称な閉関係 $R$ を取る．このとき，任意の $A,E\in\CompactHyperspace(X)$ に対して}
\begin{equation}\label{eq:pure-ball-criterion}
 \ClosedRelationNeighborhood{\VietorisRelation{R}}{A}=\CompactHyperspace(E)
       \quad\Longleftrightarrow\quad \forall a\in A,\quad \ClosedRelationNeighborhood{R}{a}=E
\end{equation}
が成り立つ．
\end{proposition}

\begin{proof}

$z\in \RelationImage{R}{A}$ なら反射性から $(A,A\cup\{z\})\in\VietorisRelation{R}$ である．また $(A,\{z\})\in\VietorisRelation{R}$ は，全ての $a\in A$ について $(a,z)\in R$ となることと同値である．従って
\[
 \bigcup_{B\in \ClosedRelationNeighborhood{\VietorisRelation{R}}{A}}B=\RelationImage{R}{A},\qquad
 \{z\mid\{z\}\in \ClosedRelationNeighborhood{\VietorisRelation{R}}{A}\}=\bigcap_{a\in A}\ClosedRelationNeighborhood{R}{a}
\]
を得る．
$\ClosedRelationNeighborhood{\VietorisRelation{R}}{A}=\CompactHyperspace(E)$ なら両式の左辺は $E$ であり，各 $\ClosedRelationNeighborhood{R}{a}$ はその共通部分と和集合の間にあるから $E$ に等しい．逆に各 $\ClosedRelationNeighborhood{R}{a}=E$ とする．$\EmptySet\ne B\subseteq E$ なら各 $a\in A$ は $B$ の任意の点に隣接する．従って任意の $B\in\CompactHyperspace(X)$ について $(A,B)\in\VietorisRelation{R}\iff B\subseteq E$ である．\end{proof}

\begin{localdefinition}[コンパクトクリーク]\label{def:compact-clique}

距離空間 $\MetricSpace{X}{d}$ 上に反射的かつ対称な関係 $R\subseteq X^2$ を取る．$K\subseteq X$ が $K\times K\subseteq R$ を満たすとき，$K$ を $R$ の\emph{クリーク}と呼ぶ．$R$ を隣接関係とするグラフからループを除けば，この条件は $K$ の相異なるどの二頂点も辺で結ばれること，すなわち $K$ が誘導する部分グラフが完全グラフであることと同値である．$K$ がさらに $\MetricSpace{X}{d}$ でコンパクトならば\emph{コンパクトクリーク}と呼ぶ．空集合も許す．
\end{localdefinition}

非空コンパクト距離空間 $\MetricSpace{X}{d}$ と $s>0$ を取り，$L\subseteq X$ とする．相異なる全ての $u,v\in L$ について $d(u,v)>s$ が成り立つとき，$L$ を {\emph{$s$-分離集合}}と呼ぶ．コンパクトクリークの大きさを比較するために使う\emph{パッキング数}を
\[
 \PackingNumber{s}(X,d)=\max\{\Card(L)\mid L\subseteq X \text{ は有限な }s\text{-分離集合}\}
\]
と定める．{
\begin{lemma}[パッキング数の有限性]\label{lem:packing-finite}

非空コンパクト距離空間 $\MetricSpace{X}{d}$ と $s>0$ に対し，$\PackingNumber{s}(X,d)$ は有限であり，これを点数とする $s$-分離集合が存在する．
\end{lemma}
\begin{proof}[{\NamedRef{補題}{lem:packing-finite}の証明}]

$\MetricSpace{X}{d}$ のコンパクト性より，$X=\bigcup_{i\in I}\yoopenball{x_i}{s/2}{d}$ となる有限集合 $I$ と点の族 $\{x_i\}_{i\in I}$ がある．各開球の直径は $s$ 以下なので，$s$-分離集合 $L$ は $\Card(L)\le\Card(I)$ を満たす．一点集合は $s$-分離集合なので，可能な点数の集合は空でない有限集合であり，最大値を持つ．\end{proof}}

\begin{localdefinition}[標準支配集合]\label{def:universal-dominating-set}

非空コンパクト距離空間 $\MetricSpace{X}{d}$ と，その上の反射的かつ対称な閉関係 $R$ を取る．$R$ の非空コンパクトな支配集合全体
\[
 \mathcal Z=\{B\in\CompactHyperspace(X)\mid\RelationImage{R}{B}=X\}
\]
を $R$ の\emph{標準支配集合}と呼ぶ．
\end{localdefinition}

\begin{proposition}[標準支配集合の構成]\label{lem:dominating-family}

$\MetricSpace{X}{d}$，$R$ および $\mathcal Z$ を\NamedRef{定義}{def:universal-dominating-set}のように取る．{もしも $R$ が対角線の近傍を含み，かつ，$X$ が一点からなるか各点が自分と異なる点に隣接するならば，} $\mathcal Z$ は，冪空間の距離 $h=\HausdorffDistance{d}$ と関係 $T=\VietorisRelation{R}$ から次のように構成できる．$T$ に関する閉近傍のうち，クリークをなすもの全体を
\[
 \mathcal W=\{\ClosedRelationNeighborhood{T}{A}\mid A\in\CompactHyperspace(X),\
                        \ClosedRelationNeighborhood{T}{A}^2\subseteq T\}
\]
とおき，$W\in\mathcal W$ に対して $h_W=\RestrictionTo{h}{W^2}$ と書く．このとき $\mathcal Z$ は，次の性質を持つ唯一の $W_*\in\mathcal W$ である．各 $W\in\mathcal W$ に対し，ある $b>0$ について
\[
 \IsometryClass{W}{h_W\wedge b}\preceq\IsometryClass{W_*}{h_{W_*}\wedge b}
\]
が成り立つ．{より詳しくは，各} $W\in\mathcal W\setminus\{\mathcal Z\}$ に対して，ある $\delta_W>0$ と等長埋め込み
\[
 \phi_W\colon\MetricSpace{W}{h_W\wedge\delta_W}\to
      \MetricSpace{\mathcal Z}{h_{\mathcal Z}\wedge\delta_W}
\]
と $K_W\in\mathcal Z$ が存在し，全ての $B\in W$ で $h(K_W,\phi_W(B))\ge\delta_W$ となる．従って全ての $0<s<\delta_W$ について
\begin{equation}\label{eq:clique-comparison}
 \PackingNumber{s}(\mathcal Z,h_{\mathcal Z})\ge \PackingNumber{s}(W,h_W)+1
\end{equation}
が成り立つ．
\end{proposition}

\begin{proof}

Abbadini--Bezhanishvili--Caraiの\NamedRef{命題}{cit:vietoris-closed}より各 $\ClosedRelationNeighborhood{T}{A}$ はコンパクトである．$\ClosedRelationNeighborhood{T}{X}=\mathcal Z$ であり，$B,C\in\mathcal Z$ なら $\RelationImage{R}{B}=\RelationImage{R}{C}=X$ なので $(B,C)\in T$ である．従って $\mathcal Z\in\mathcal W$ である．
$\ClosedRelationNeighborhood{T}{A}\in\mathcal W$ とし，$L=\RelationImage{R}{A}$ とおく．全ての $B\in \ClosedRelationNeighborhood{T}{A}$ で $B\subseteq L$ であり，各 $u\in L$ について $A\cup\{u\}\in \ClosedRelationNeighborhood{T}{A}$ なので，$\bigcup_{B\in \ClosedRelationNeighborhood{T}{A}}B=L$ である．クリーク性より，$B\in \ClosedRelationNeighborhood{T}{A}$ は $\ClosedRelationNeighborhood{T}{A}$ の全ての元を覆うので $L\subseteq\RelationImage{R}{B}$ となる．もしも $L=X$ ならば，$\ClosedRelationNeighborhood{T}{A}\subseteq\mathcal Z$ であり，各 $Z\in\mathcal Z$ も $A\subseteq\RelationImage{R}{Z}$，$Z\subseteq L$ を満たすので $\ClosedRelationNeighborhood{T}{A}=\mathcal Z$ である．

$W=\ClosedRelationNeighborhood{T}{A}\ne\mathcal Z$ とする．上で示したことから $L\ne X$ である．{$X^2\setminus\operatorname{int}R$ が空なら $b=1$ とする．空でなければ，このコンパクト集合上での $d$ の最小値を $b$ とする．対角線が $\operatorname{int}R$ に含まれるので $b>0$ である．いずれの場合も $d(u,v)<b$ ならば $(u,v)\in R$ である．そこで，}$X\setminus L$ の有限な開 $b$-ネット $D\subseteq X\setminus L$ を取る．$D$ は有限で $L$ は閉なので $\eta=d(D,L)>0$ である．各 $B\in W$ に対して $\phi_W(B)=B\cup D$ とおく．$L\subseteq\RelationImage{R}{B}$，$X\setminus L\subseteq\RelationImage{R}{D}$ より $\RelationImage{R}{\phi_W(B)}=X$ であり，$\phi_W(B)\in\mathcal Z$ である．$B,C\in W$ はともに $L$ に含まれ，$D$ の各点は $L$ から距離 $\eta$ 以上離れるので，
\[
 h(\phi_W(B),\phi_W(C))\wedge\eta=h(B,C)\wedge\eta
\]
となる．$z\in D$ を固定する．$X\setminus\{z\}$ の有限な開 $b$-ネット $D_0\subseteq X\setminus\{z\}$ と，$z$ と異なる隣接点 $v$ を取り，$K_W=D_0\cup\{v\}$ とおく．$D_0$ は $X\setminus\{z\}$ を，$v$ は $z$ を覆うので $K_W\in\mathcal Z$ である．全ての $B\in W$ について $z\in\phi_W(B)$ かつ $z\notin K_W$ だから，$h(K_W,\phi_W(B))\ge d(z,K_W)>0$ である．従って $\delta_W=\min\{\eta,d(z,K_W)\}$ は求める尺度である．$0<s<\delta_W$ なら，$W$ の最大点数の $s$-分離集合を $\phi_W$ で移した像に $K_W$ を加えても $s$-分離集合であるから，\eqref{eq:clique-comparison}を得る．

{各 $\phi_W$ と恒等写像により，$W_*=\mathcal Z$ は主張の性質を満たす．その一意性を背理法で示す．$W\in\mathcal W\setminus\{\mathcal Z\}$ がこの性質を持つと仮定すると，ある $b>0$ について $\MetricSpace{\mathcal Z}{h_{\mathcal Z}\wedge b}$ から $\MetricSpace{W}{h_W\wedge b}$ への等長埋め込みがある．$0<s<\min\{b,\delta_W\}$ を取ると，この埋め込みは $s$-分離集合を $s$-分離集合に写す．従って $\PackingNumber{s}(\mathcal Z,h_{\mathcal Z})\le\PackingNumber{s}(W,h_W)$ となり，\eqref{eq:clique-comparison}に矛盾する．}\end{proof}

{
\begin{corollary}[標準支配集合の保存]\label{cor:dominating-invariance}

$\MetricSpace{X}{d},R$ と $\MetricSpace{Y}{\rho},R_Y$ はそれぞれ\NamedRef{命題}{lem:dominating-family}の仮定を満たすとし，その標準支配集合を順に $\mathcal Z,\mathcal Z_Y$ とする．もしも等長同型写像 $G\colon\Kmetric{X}{d}\to\Kmetric{Y}{\rho}$ が $(G\times G)(\VietorisRelation{R})=\VietorisRelation{R_Y}$ を満たすならば，
\[
 G(\mathcal Z)=\mathcal Z_Y
 =\{B\in\CompactHyperspace(Y)\mid\RelationImage{R_Y}{B}=Y\}
\]
が成り立つ．
\end{corollary}
\begin{proof}[{\NamedRef{系}{cor:dominating-invariance}の証明}]

各 $A\in\CompactHyperspace(X)$ について $G(\ClosedRelationNeighborhood{\VietorisRelation{R}}{A})=\ClosedRelationNeighborhood{\VietorisRelation{R_Y}}{G(A)}$ である．従って $W\mapsto G(W)$ はクリークをなす閉近傍の族の間の全単射であり，各 $b>0$ で切断した距離も保つ．\NamedRef{命題}{lem:dominating-family}の一意性から $G(\mathcal Z)=\mathcal Z_Y$ を得る．\end{proof}}

\begin{proposition}[閉近傍が定める部分冪空間の復元]\label{lem:neighborhood}

$\MetricSpace{X}{d},R$ は\NamedRef{命題}{lem:dominating-family}の仮定を満たすとし，その標準支配集合を $\mathcal Z$ とする．{$S\supseteq R$ を反射的かつ対称な閉関係とする．}各 $A\in\CompactHyperspace(X)$ に対し，標準支配集合の元のうち，$A$ の $\VietorisRelation{S}$ に関する閉近傍に属するものを集めて
\[
 \mathcal D(A)=\mathcal Z\cap \ClosedRelationNeighborhood{\VietorisRelation{S}}{A}
\]
{とおく．もしも全ての $A\in\CompactHyperspace(X)$ で $\RelationImage{R}{\RelationImage{S}{A}}=X$ が成り立つならば，各 $A\in\CompactHyperspace(X)$ に対し，部分冪空間} $\CompactHyperspace(\RelationImage{S}{A})$ は閉近傍の和集合として
\[
 \CompactHyperspace(\RelationImage{S}{A})
 =\bigcup_{\substack{B\in\CompactHyperspace(X)\\\mathcal D(B)\subseteq\mathcal D(A)}} \ClosedRelationNeighborhood{\VietorisRelation{S}}{B}
\]
と表せる．
従って左辺は $\HausdorffDistance{d},\VietorisRelation{R},\VietorisRelation{S}$ から定まる．
\end{proposition}

\begin{proof}

$Z\in\mathcal Z$ なら $\RelationImage{S}{Z}\supseteq\RelationImage{R}{Z}=X$ である．従って $\mathcal D(A)=\{Z\in\mathcal Z\mid Z\subseteq\RelationImage{S}{A}\}$ であり，仮定より $\RelationImage{S}{A}$ 自身がその最大元である．ゆえに $\mathcal D(B)\subseteq\mathcal D(A)$ と $\RelationImage{S}{B}\subseteq\RelationImage{S}{A}$ は同値である．この条件の下で $C\in \ClosedRelationNeighborhood{\VietorisRelation{S}}{B}$ なら $C\subseteq\RelationImage{S}{B}\subseteq\RelationImage{S}{A}$ だから，和集合は左辺に含まれる．

逆に $C\in\CompactHyperspace(\RelationImage{S}{A})$ に対し，$B=A\cap\RelationImage{S}{C}$ とおく．各 $c\in C$ について $(a,c)\in S$ となる $a\in A$ があり，対称性から $a\in B$ となる．従って $B$ は非空コンパクトで，$C\subseteq\RelationImage{S}{B}$ かつ $B\subseteq\RelationImage{S}{C}$ なので $C\in \ClosedRelationNeighborhood{\VietorisRelation{S}}{B}$ である．$B\subseteq A$ より $\mathcal D(B)\subseteq\mathcal D(A)$ となり，$C$ は右辺に属する．\end{proof}

\begin{corollary}\label{cor:product-neighborhood}

$I$ を空でない有限集合とする．各 $i\in I$ に対して，非空コンパクト距離空間 $\MetricSpace{X_i}{d_i}$ と二つの関係 $R_i\subseteq S_i\subseteq X_i^2$ が\NamedRef{命題}{lem:neighborhood}の仮定を満たすとする．最大積とその上の二つの積関係を
\[
 \MetricSpace{\mathcal X}{h}=\IndexedMaxProduct_{i\in I}\Kmetric{X_i}{d_i},\qquad
 R^*=\prod_{i\in I}\VietorisRelation{R_i},\qquad
 S^*=\prod_{i\in I}\VietorisRelation{S_i}
\]
とおく．すなわち $A=(A_i)_{i\in I},B=(B_i)_{i\in I}\in\mathcal X$ なら $h(A,B)=\max_{i\in I}\HausdorffDistance{d_i}(A_i,B_i)$ であり，$(A,B)\in R^*$ とは全ての $i\in I$ で $(A_i,B_i)\in\VietorisRelation{R_i}$ となることである．$S^*$ も同様に定める．$R^*$ のクリークをなす閉近傍全体を
\[
 \mathcal W^*=\{\ClosedRelationNeighborhood{R^*}{B}\mid B\in\mathcal X,\ \ClosedRelationNeighborhood{R^*}{B}^2\subseteq R^*\}
\]
とし，各 $W\in\mathcal W^*$ に対して $h_W=\RestrictionTo{h}{W^2}$ と書く．このとき，次の性質を持つ $\mathcal Z^*\in\mathcal W^*$ がただ一つ存在する．各 $W\in\mathcal W^*$ に対し，ある $b>0$ が存在して
\[
 \IsometryClass{W}{h_W\wedge b}\preceq\IsometryClass{\mathcal Z^*}{h_{\mathcal Z^*}\wedge b}
\]
が成り立つ．各 $B\in\mathcal X$ に対し $\mathcal D(B)=\mathcal Z^*\cap \ClosedRelationNeighborhood{S^*}{B}$ とおくと，各 $A=(A_i)_{i\in I}\in\mathcal X$ に対して
\[
 \prod_{i\in I}\CompactHyperspace(\RelationImage{S_i}{A_i})
 =\bigcup_{\substack{B\in\mathcal X\\\mathcal D(B)\subseteq\mathcal D(A)}}\ClosedRelationNeighborhood{S^*}{B}
\]
が成り立つ．右辺は $h,R^*,S^*$ のみから定まる．
\end{corollary}

\begin{proof}

$A=(A_i)_{i\in I}\in\mathcal X$ に対し，$\ClosedRelationNeighborhood{R^*}{A}=\prod_{i\in I}W_i$ である．ここで各 $i\in I$ に対し $W_i=\ClosedRelationNeighborhood{\VietorisRelation{R_i}}{A_i}$ とおいた．各 $W_i$ は非空なので，この積がクリークであることと，全ての $i\in I$ で $W_i$ がクリークであることは同値である．各 $i\in I$ の標準支配集合を $\mathcal Z_i$ とおけば，$Z=\prod_{i\in I}\mathcal Z_i=\ClosedRelationNeighborhood{R^*}{(X_i)_{i\in I}}$ は $\mathcal W^*$ に属する．

$W=\prod_{i\in I}W_i\in\mathcal W^*\setminus\{Z\}$ とし，$J=\{i\in I\mid W_i\ne\mathcal Z_i\}$ とおく．$W\ne Z$ より $J\ne\EmptySet$ である．各 $i\in J$ に対し，\NamedRef{命題}{lem:dominating-family}の $\delta_i,\phi_i,K_i$ を $W_i$ について取る．各 $i\in I\setminus J$ では $\phi_i$ を $W_i=\mathcal Z_i$ の恒等写像とする．$\delta=\min_{i\in J}\delta_i$，$\phi=\prod_{i\in I}\phi_i$ とおく．各 $\phi_i$ は $\delta$ で切断した距離を保つので，任意の $B=(B_i)_{i\in I},C=(C_i)_{i\in I}\in W$ について
\[
 h(\phi(B),\phi(C))\wedge\delta
 =\max_{i\in I}\bigl(\HausdorffDistance{d_i}(B_i,C_i)\wedge\delta\bigr)
 =h(B,C)\wedge\delta
\]
が成り立つ．一つの $j\in J$ を固定し，第 $j$ 座標が $K_j$ である $z\in Z$ を取れば，全ての $B\in W$ で $h(z,\phi(B))\ge\HausdorffDistance{d_j}(K_j,\phi_j(B_j))\ge\delta$ となる．{一意性を背理法で示す．もしもある $b>0$ で} $Z$ から $W$ への切断距離を保つ{埋め込み} $\psi$ が存在すれば，$\phi\circ\psi$ は $b\wedge\delta$ で距離を切断した $Z$ の{等長自己埋め込み}となり，その像は $z$ を含まない．これはFreudenthal--Hurewiczの\NamedRef{定理}{cit:compact-isometry}に反する．従って全ての $W$ から埋め込める共通の終域は $\mathcal Z^*=Z$ だけである．

各 $i\in I$ と $U\in\CompactHyperspace(X_i)$ に対し，$\mathcal D_i(U)=\mathcal Z_i\cap\ClosedRelationNeighborhood{\VietorisRelation{S_i}}{U}$ とおく．$\mathcal D_i(U)$ は $\RelationImage{S_i}{U}$ を元に持つので非空である．$\mathcal D(A)=\prod_{i\in I}\mathcal D_i(A_i)$ より，$\mathcal D(B)\subseteq\mathcal D(A)$ は，全ての $i\in I$ について $\mathcal D_i(B_i)\subseteq\mathcal D_i(A_i)$ が成り立つことと同値である．従って和集合を取るときに各 $B_i$ を独立に選べる．\NamedRef{命題}{lem:neighborhood}を各座標に用いると
\[
 \begin{aligned}
 \bigcup_{\substack{B\in\mathcal X\\\mathcal D(B)\subseteq\mathcal D(A)}}\ClosedRelationNeighborhood{S^*}{B}
 &=\prod_{i\in I}
    \biggl(\bigcup_{\substack{U\in\CompactHyperspace(X_i)\\\mathcal D_i(U)\subseteq\mathcal D_i(A_i)}}
      \ClosedRelationNeighborhood{\VietorisRelation{S_i}}{U}\biggr)\\
 &=\prod_{i\in I}\CompactHyperspace(\RelationImage{S_i}{A_i})
 \end{aligned}
\]
を得る．\end{proof}

\begin{proposition}[指定点を含む直積形の真部分集合]\label{lem:proper-rectangle}

{$I,J$ を空でない有限集合とする．連結な非空コンパクト距離空間の族 $\{\MetricSpace{X_i}{d_i}\}_{i\in I}$ と}非空コンパクト距離空間の族 $\{\MetricSpace{Y_j}{\rho_j}\}_{j\in J}$ を取る．等長同型写像
\[
 G\colon\IndexedMaxProduct_{i\in I}\Kmetric{X_i}{d_i}
       \to
       \IndexedMaxProduct_{j\in J}\Kmetric{Y_j}{\rho_j}
\]
{を取る．もしも少なくとも一つの $X_i$ が二点以上を持つならば，任意の $x=(x_i)_{i\in I}\in\prod_{i\in I}X_i$ に対し，}次の性質を持つ集合族 $\{E_i\}_{i\in I}$ と $\{L_j\}_{j\in J}$ が存在する．各 $i\in I$ について $E_i\in\CompactHyperspace(X_i)$ かつ $x_i\in E_i$ であり，少なくとも一つの $\ell\in I$ について $E_\ell\subsetneq X_\ell$ である．各 $j\in J$ について $L_j\in\CompactHyperspace(Y_j)$ であり，これらの部分冪空間の積について
\[
 G\!\left(\prod_{i\in I}\CompactHyperspace(E_i)\right)
       =\prod_{j\in J}\CompactHyperspace(L_j)
\]
が成り立つ．
\end{proposition}

\begin{proof}

$0<t<\max_{i\in I}\diam(X_i,d_i)$ を固定する．各 $i\in I$ に対する関係 $R_i$ と各 $j\in J$ に対する関係 $T_j$ を，それぞれ
\[
 \begin{aligned}
 R_i  &=\ThresholdRelation{t}{d_i}
       =\{(u,v)\in X_i^2\mid d_i(u,v)\le t\},\\
 T_j &=\ThresholdRelation{t}{\rho_j}
       =\{(u,v)\in Y_j^2\mid \rho_j(u,v)\le t\}
 \end{aligned}
\]
とおく．集合 $Z$ 上の関係 $T$ の $k$ 回の合成を $\RelationIterate{T}{k}$ と書く．$\RelationIterate{T}{0}=\{(z,z)\mid z\in Z\}$ とおき，各 $k\in\Nzero$ について
\[
 \RelationIterate{T}{(k+1)}=T\circ\RelationIterate{T}{k}
\]
と定める．従って $(u,v)\in\RelationIterate{R_i}{k}$ とは，$X_i$ の点列 $\{x_h\}_{h=0}^k$ で，$x_0=u$，$x_k=v$ であり，$1\le h\le k$ となる全ての整数 $h$ について $d_i(x_{h-1},x_h)\le t$ を満たすものが存在することをいう．同じ点を繰り返せるので，これは $u,v$ が $k$ 歩以内で結ばれることと同値である．各 $\MetricSpace{X_i}{d_i}$ は連結なので任意の二点が開 $t$-連鎖で結ばれる．有限な $t/2$-ネットの各点を一つの代表点に結び，鎖長の最大を $k_i$ とすれば，任意の二点を結ぶのに $2(k_i+1)$ 歩で足りる．従って第 $i$ 因子の閾値グラフの\emph{道直径}，すなわち任意の二頂点を結ぶのに十分な最小の歩数 $m_i=\min\{k\in\Nzero\mid \RelationIterate{R_i}{k}=X_i^2\}$ は有限である．$m=\max_{i\in I}m_i$ とおくと，$t$ の選び方より $m\ge2$ である．

コンパクト距離空間 $\MetricSpace{X}{d}$ 上の閉関係 $R$ と整数 $k\ge1$ に対し，$X^{k+1}$ の点 $(x_0,\ldots,x_k)$ で，全ての整数 $1\le j\le k$ について $(x_{j-1},x_j)\in R$ を満たすもの全体を $Q_k$ とおく．{座標射影を $\CoordinateProjection_{i,j}(x_0,\ldots,x_k)=(x_i,x_j)$ と書くと，
\[
 Q_k=\bigcap_{j=1}^{k}\CoordinateProjection_{j-1,j}^{-1}(R)
\]
であり，$Q_k$ はコンパクト空間 $X^{k+1}$ の閉集合なのでコンパクトである．}両端への射影 $\CoordinateProjection_{0,k}(x_0,\ldots,x_k)=(x_0,x_k)$ は連続であり，$\RelationIterate{R}{k}=\CoordinateProjection_{0,k}(Q_k)$ はコンパクト，従って閉である．

{\allowbreak{}従ってGoy--Petrişan--Aiguierによる合成公式（\NamedRef{命題}{cit:vietoris}）}を反復できる．各 $i\in I$ で $\RelationIterate{R_i}{m}=X_i^2$ なので，$\RelationIterate{\VietorisRelation{R_i}}{m}=\VietorisRelation{\RelationIterate{R_i}{m}}=\CompactHyperspace(X_i)^2$ である．反射性により各座標で歩数を $m$ にそろえれば，始域の最大積の任意の二点は $m$ 歩で結ばれる．$G$ は距離 $t$ 以下の点対を保つので，終域でも同様である．任意の $j\in J$ と $u,v\in Y_j$ について，第 $j$ 座標の両端を $\{u\},\{v\}$ と取る．道を第 $j$ 座標に射影し，同じ合成公式を用いると $(\{u\},\{v\})\in\VietorisRelation{\RelationIterate{T_j}{m}}$，すなわち $(u,v)\in\RelationIterate{T_j}{m}$ を得る．各閾値グラフは連結で，二点以上あれば各点は自分と異なる隣接点を持つ．$S_i=\RelationIterate{R_i}{(m-1)}$，$U_j=\RelationIterate{T_j}{(m-1)}$ とおく．$m\ge2$ と反射性から $R_i\subseteq S_i$，$T_j\subseteq U_j$ である．これらは対称な閉関係であり，$t>0$ より $R_i,T_j$ は対角線の近傍を含む．任意の $i\in I$，$j\in J$ と $A\in\CompactHyperspace(X_i)$，$B\in\CompactHyperspace(Y_j)$ に対し，
\[
 \RelationImage{R_i}{\RelationImage{S_i}{A}}=\RelationImage{\RelationIterate{R_i}{m}}{A}=X_i,\qquad
 \RelationImage{T_j}{\RelationImage{U_j}{B}}=\RelationImage{\RelationIterate{T_j}{m}}{B}=Y_j
\]
が成り立つ．従って両側で\NamedRef{系}{cor:product-neighborhood}を適用できる．

$m_\ell=m$ となる $\ell\in I$ を取る．$\RelationIterate{R_\ell}{(m-1)}\ne X_\ell^2$ なので，$(u,v)\in X_\ell^2\setminus S_\ell$ を選べる．各 $i\in I$ で $z_i=x_i$ とおき，$\ClosedRelationNeighborhood{S_\ell}{x_\ell}=X_\ell$ のときだけ $z_\ell=u$ と置き直す．後者では $x_\ell\in \ClosedRelationNeighborhood{S_\ell}{u}$ かつ $v\notin \ClosedRelationNeighborhood{S_\ell}{u}$ である．従って $E_i=\ClosedRelationNeighborhood{S_i}{z_i}$ は $x_i\in E_i$ および $E_\ell\subsetneq X_\ell$ を満たす．$(B_j)_{j\in J}=G((\{z_i\})_{i\in I})$ とし，$L_j=\RelationImage{U_j}{B_j}$ と置く．始域では $\prod_{i\in I}\VietorisRelation{S_i}=\RelationIterate{\bigl(\prod_{i\in I}\VietorisRelation{R_i}\bigr)}{(m-1)}$ であり，終域でも同様である．$G$ は距離 $t$ 以下の点対からなる関係を保つので，その $(m-1)$ 回の合成も保つ．従って\NamedRef{系}{cor:product-neighborhood}より
\[
 G\!\left(\prod_{i\in I}\CompactHyperspace(E_i)\right)=\prod_{j\in J}\CompactHyperspace(L_j)
\]
を得る．\end{proof}

\subsection{因子の識別と有限距離空間の復元}\label{sec:finite}

開連鎖成分の切断冪空間を因子とみなす．因子の族の空でない部分族それぞれについて積を取り，得られる部分積を印付き等長型ごとに数える．この個数から，各因子の印付き等長型と重複度を復元する（\NamedRef{命題}{lem:finite-factors}と\NamedRef{系}{cor:truncated-factors}）．有限距離空間では，短い距離を各成分の内側で求め，残りの距離を連結な閾値グラフの閉近傍から求める．最後に成分の個数を用いて，一つの冪空間が複数の冪空間の最大積になるための必要条件を導く．この条件を次節の積分解不能性の証明に用いる．

\begin{localdefinition}[印付き距離空間の最大積]\label{def:marked-product-type}

添字集合 $I$ を固定する．非空コンパクト距離空間 $\MetricSpace{X}{d}$ とその閉集合の族 $\{E_\alpha\}_{\alpha\in I}$ からなる組 $\MarkedMetricSpace{\MetricSpace{X}{d}}{E_\alpha}{\alpha\in I}$ を\emph{印付き距離空間}と呼ぶ．各 $\alpha\in I$ に対し，この組で指定した閉集合 $E_\alpha$ を\emph{印}と呼ぶ．空集合も印として許す．この組ともう一つの印付き距離空間 $\MarkedMetricSpace{\MetricSpace{Y}{\rho}}{L_\alpha}{\alpha\in I}$ が同じ\emph{印付き等長型}を持つとは，全ての $\alpha\in I$ について $f(E_\alpha)=L_\alpha$ を満たす等長同型写像 $f\colon\MetricSpace{X}{d}\to\MetricSpace{Y}{\rho}$ が存在することをいう．{これら二つの組の\emph{最大積}を}
\[
 \MarkedMetricSpace{\MetricSpace{X\times Y}{d\bp\rho}}{E_\alpha\times L_\alpha}{\alpha\in I}
\]
と定める．印付き等長型全体を $\MarkedTypeMonoid{I}$ と書き，型 $u,v$ の最大積の型を $u\cdot v$ とする．この積は $\MarkedTypeMonoid{I}$ に可換モノイドの構造を定める．{単位元 $1$ は，$\MarkedMetricSpace{\MetricSpace{\{\ast\}}{0}}{\{\ast\}}{\alpha\in I}$ の印付き等長型である．}
\end{localdefinition}{
\begin{proof}[{\NamedRef{定義}{def:marked-product-type}の積についての証明}]

二つの写像 $f,g$ が対応する印をそれぞれ保つ等長同型写像ならば，その直積も等長同型写像であり，各 $\alpha\in I$ に対し $(f\times g)(E_\alpha\times L_\alpha)=f(E_\alpha)\times g(L_\alpha)$ である．従って積の型は代表によらない．座標の交換，括弧の付け替え，および $(x,\ast)\mapsto x$ は全ての印を保つ等長同型写像なので，可換律，結合律，単位元の性質が従う．\end{proof}}

\begin{localdefinition}[有理モノイド環]\label{def:rational-monoid-ring}

可換モノイド $M$ の\emph{有理モノイド環} $\RationalMonoidRing{M}$ は，$M$ を基底とする $\Q$-ベクトル空間に，$M$ の積を $\Q$-双線形に延長した積を入れた環である．各 $u\in M$ を対応する基底元と同一視し，$H\in\RationalMonoidRing{M}$ における $u$ の係数を $\MonoidCoefficient{H}{u}\in\Q$ と書く．このとき $H$ は $H=\sum_{u\in M}\MonoidCoefficient{H}{u}\,\MonoidBasis{u}$ と一意に表され，非零の係数は有限個である．
\end{localdefinition}

$I$ を印の添字集合とする．有限集合 $J$ と$\MarkedTypeMonoid{I}$ の元からなる族 $\mathbf m=\{m_i\}_{i\in J}$ を取る．各型 $v\in\MarkedTypeMonoid{I}$ に対し，部分積の型が $v$ となる $J$ の空でない部分集合の個数を
\[
 c_{\mathbf m}(v)=\Card\Bigl(\Bigl\{S\subseteq J\Bigm|S\ne\EmptySet,\ \prod_{i\in S}m_i=v\Bigr\}\Bigr)
\]
とおく．$J$ と $\mathbf m$ を動かして得られる函数 $c_{\mathbf m}\colon\MarkedTypeMonoid{I}\to\Nzero$ の全体を $\PartialProductCounts{I}$ と書く．

著者の補題（\cite[Lemma~4.1]{IshikiFiniteHyperspaces}）によれば，可換モノイド $M$ が乗法的な次数 $\deg\colon M\to\Z_{>0}$ を持ち，$\deg(m)=1$ と $m=1$ が同値なら，{有限集合 $J$ と族 $\{a_i\}_{i\in J}$（各 $i\in J$ で $a_i\in M$） に対して，$\RationalMonoidRing{M}$ における積 $\prod_{i\in J}(1+a_i)$ から，任意の $u\in M$ の出現回数 $\Card(\{i\in J\mid a_i=u\})$ が定まる．}印のない有限距離空間の等長型には，点数がこのような次数を与える．{
\begin{proposition}[印付き等長型と乗法的な次数]\label{prop:no-marked-degree}

$I$ を空でない集合とする．任意の $u,v\in\MarkedTypeMonoid{I}$ に対し
\[
 \deg(uv)=\deg(u)\deg(v),\qquad
 \deg(u)=1\quad\Longleftrightarrow\quad u=1
\]
を満たす写像 $\deg\colon\MarkedTypeMonoid{I}\to\Z_{>0}$ は存在しない．
\end{proposition}
\begin{proof}[{\NamedRef{命題}{prop:no-marked-degree}の証明}]

背理法で示す．二条件を満たす次数 $\deg$ が存在すると仮定する．$U\subsetneq I$ を取り，一点距離空間 $\MetricSpace{\{\ast\}}{0}$ で $\alpha\in U$ のときだけ印が $\ast$ を含む型を $e_U$ とする．$e_U^2=e_U\ne1$ である．乗法性から $\deg(e_U)^2=\deg(e_U)$ となるので，正整数値を取る次数ならば $\deg(e_U)=1$ である．仮定より $e_U=1$ となり，矛盾する．\end{proof}

そこで\NamedRef{命題}{lem:finite-factors}では，一点型の個数をMöbius反転で求め，残りの型を印を忘れた空間の等長埋め込みの順序に沿って復元する．}

\begin{proposition}[印付き因子の復元]\label{lem:finite-factors}

任意の添字集合 $I$ に対し，次の性質を持つ函数 $\FactorRecovery{I}\colon\PartialProductCounts{I}\times\MarkedTypeMonoid{I}\to\Nzero$ がただ一つ存在する．有限集合 $J$ を取る．各 $i\in J$ に対して非空コンパクト距離空間 $\MetricSpace{X_i}{d_i}$ を取り，各 $\alpha\in I$ に対して閉集合 $E_{i,\alpha}\subseteq X_i$ を指定する．第 $i$ 因子 $\MarkedMetricSpace{\MetricSpace{X_i}{d_i}}{E_{i,\alpha}}{\alpha\in I}$ の印付き等長型を $m_i$ とする．任意の型 $u\in\MarkedTypeMonoid{I}$ に対し，この函数に $c_{\mathbf m}$ と $u$ を代入すると，
\[
 \FactorRecovery{I}(c_{\mathbf m},u)=\Card(\{i\in J\mid m_i=u\})
\]
となる．右辺は型 $u$ の因子の個数である．
\end{proposition}

\begin{proof}

$c=c_{\mathbf m}$ とおく．非空な $S\subseteq J$ を数えると $\sum_{u\in\MarkedTypeMonoid{I}}c(u)=2^{\Card(J)}-1$ なので，$c$ から因子の総数も定まる．型 $u$ の因子の個数を $k(u)$ と書く．空積も含めた型 $u$ の出現回数を $N(u)$ とすれば，$N(1)=c(1)+1$ であり，$u\ne1$ なら $N(u)=c(u)$ である．各部分集合 $S\subseteq J$ が積の展開の一項を与えるので，
\[
 H=\sum_{\substack{u\in\MarkedTypeMonoid{I}\\N(u)>0}} N(u)\,\MonoidBasis{u}=\prod_{j\in J}(1+\MonoidBasis{m_j})\in\RationalMonoidRing{\MarkedTypeMonoid{I}}
\]
を得る．従って各 $u\in\MarkedTypeMonoid{I}$ に対し $\MonoidCoefficient{H}{u}=N(u)$ であり，$H$ は函数 $c$ から定まる．

一点型を，その点を含む印の添字集合 $U\subseteq I$ によって $e_U$ と書くと，$e_Ue_V=e_{U\cap V}$ である．$\mathcal T=\{U\subseteq I\mid N(e_U)>0\}$ は有限であり，包含順序での最大元は空積 $e_I$ に対応する $I$ である．各 $V\subseteq I$ に対し $n(V)=k(e_V)$ とおく．$n(V)>0$ なら一因子だけの選択により $V\in\mathcal T$ である．$U\in\mathcal T$ に対し，部分積が $V\supseteq U$ を満たす一点型 $e_V$ となる選び方は，$W\supseteq U$ を満たす一点因子 $e_W$ から任意の部分族を選ぶことで尽くされる．従って
\[
 a(U)=\log_2\!\biggl(\sum_{V\in\mathcal T,\,U\subseteq V}N(e_V)\biggr)
     =\sum_{V\in\mathcal T,\,U\subseteq V}n(V)
\]
が成り立つ．Rotaの\NamedRef{定理}{cit:mobius-upper}を $(\mathcal T,\subseteq)$，$q=I$，$(f,g)=(n,a)$ に適用すると $n(U)=\sum_{V\in\mathcal T,\,U\subseteq V}\PosetMobius{\mathcal T}(U,V)\,a(V)$ を得る．

$\MonoidBasis{e_U}^2=\MonoidBasis{e_U}$ より $(1+\MonoidBasis{e_U})^{-1}=1-\tfrac12\MonoidBasis{e_U}$ である．そこで
\[
 B=H\prod_{U\in\mathcal T}(1-\tfrac12\MonoidBasis{e_U})^{n(U)}
   =\prod_{j\in J,\,\Card(X_j)\ge2}(1+\MonoidBasis{m_j})
\]
とおけば，$\MonoidCoefficient{B}{m}$ は残りの因子だけを使う部分積が型 $m$ を持つ回数である．

$m\in\MarkedTypeMonoid{I}$ を表す印付き距離空間を $\MarkedMetricSpace{\MetricSpace{X}{d}}{E_\alpha}{\alpha\in I}$ とする．印の族を忘れる写像を
\[
 \ForgetMarks{I}\colon\MarkedTypeMonoid{I}\to\GHSpace,\qquad
 \ForgetMarks{I}(m)=\IsometryClass{X}{d}
\]
と定める．同じ $m$ を表す二つの組の間には全ての印を保つ等長同型写像があるので，右辺は代表の選び方によらない．例えば，一点型 $e_U$ については，どの $U\subseteq I$ に対しても $\ForgetMarks{I}(e_U)=\IsometryClass{\{\ast\}}{0}$ である．

$\mathcal S=\{m\in\MarkedTypeMonoid{I}\mid m\ne1,\ \MonoidCoefficient{B}{m}>0\}$ とおく．$m\in\mathcal S$ を与える部分積が二個以上の因子からなるとする．そのうち一因子の型を $v$ とすると，残りの積は二点以上を持つから，\NamedRef{命題}{lem:product-order}より $\ForgetMarks{I}(v)\prec\ForgetMarks{I}(m)$ である．$\mathcal S_{<m}=\{v\in\mathcal S\mid\ForgetMarks{I}(v)\prec\ForgetMarks{I}(m)\}$ とおく．$\MonoidCoefficient{B}{m}$ からこれらの選択数を引けば，型 $m$ の因子を一つだけ選ぶ場合が残るので，
\[
 k(m)=\MonoidCoefficient{B}{m}-
 \MonoidCoefficient[\bigg]{\prod_{v\in\mathcal S_{<m}}(1+\MonoidBasis{v})^{k(v)}}{m}
\]
を得る．有限集合 $\ForgetMarks{I}(\mathcal S)$ を\NamedRef{補題}{lem:isometry-order}の順序で小さい方からたどると，右辺に現れる $k(v)$ は全て既に定まっている．$\ForgetMarks{I}(m)$ が同じでも，$m$ の係数を取ることで各印付き等長型 $m$ の個数 $k(m)$ が求まる．印を忘れて得る距離空間が二点以上を持つ型 $m\notin\mathcal S$ は，一因子だけを選んだ部分積にも現れないので $k(m)=0$ である．

以上の計算は $c$ と型 $u$ だけから $k(u)$ を定める．従って $\FactorRecovery{I}(c,u)=k(u)$ とおけば，$c=c_{\mathbf m}$ を与える族 $\mathbf m$ の選び方によらず，主張の式が成り立つ．$\PartialProductCounts{I}$ の各元はある族の $c_{\mathbf m}$ であるから，この式は函数の値を定義域全体で一意に定める．\end{proof}

\begin{corollary}\label{cor:truncated-factors}

$\MetricSpace{X}{d},\MetricSpace{Y}{\rho}$ を非空コンパクト距離空間とし，$F\colon\Kmetric{X}{d}\to\Kmetric{Y}{\rho}$ を等長同型写像とする．$r>0$ に対し，次の性質をもつ全単射
\[
 \sigma\colon\OpenChainComponents{X}{r}{d}\to\OpenChainComponents{Y}{r}{\rho}
\]
が存在する．{各 $C\in\OpenChainComponents{X}{r}{d}$ に対して $D=\sigma(C)$ とおく．}切断冪空間 $\Kmetric{C}{d_C\wedge r},\Kmetric{D}{\rho_D\wedge r}$ に，各 $(E,L)\in\SubspacePairs{F}$ を添字として，それぞれ $\CompactHyperspace(E\cap C),\CompactHyperspace(L\cap D)$ を印に指定する．これらの因子は同じ印付き等長型を持ち，{ある等長同型写像 $G_C\colon\Kmetric{C}{d_C\wedge r}\to\Kmetric{D}{\rho_D\wedge r}$ が}全ての $(E,L)\in\SubspacePairs{F}$ について $G_C(\CompactHyperspace(E\cap C))=\CompactHyperspace(L\cap D)$ を満たす．
\end{corollary}

\begin{proof}

$\OpenChainComponents{X}{r}{d}=\{C_i\mid i\in J\}$ と重複なく列挙し，$I=\SubspacePairs{F}$ とおく．各 $i\in J$ と各 $D\in\OpenChainComponents{Y}{r}{\rho}$ に対し，組 $(E,L)\in I$ を共通の添字として，二つの切断冪空間に印を指定した因子をそれぞれ
\[
 \begin{gathered}
 \MarkedMetricSpace{\Kmetric{C_i}{d_{C_i}\wedge r}}{\CompactHyperspace(E\cap C_i)}{(E,L)\in I},\\
 \MarkedMetricSpace{\Kmetric{D}{\rho_D\wedge r}}{\CompactHyperspace(L\cap D)}{(E,L)\in I}
 \end{gathered}
\]
とする．非空な $S\subseteq J$ と $(E,L)\in I$ を取り，$\IndexedSupportComponent{S}=\{A\in\CompactHyperspace(X)\mid \ChainSupport{A}{r}{d}=S\}$ とおく．各 $A\in \IndexedSupportComponent{S}$ は $\bigcup_{i\in S}(A\cap C_i)$ に等しい．従って，$A\subseteq E$ であることと，全ての $i\in S$ について $A\cap C_i\subseteq E\cap C_i$ であることは同値である．\mbox{\NamedRef{命題}{lem:chain-support}}の座標写像 $\Phi_S$ を $\IndexedSupportComponent{S}\cap\CompactHyperspace(E)$ に制限した写像
\[
 \Phi_{S,E}\colon \IndexedSupportComponent{S}\cap\CompactHyperspace(E)
    \to\prod_{i\in S}\CompactHyperspace(E\cap C_i),
 \qquad A\longmapsto(A\cap C_i)_{i\in S}
\]
は全単射である．実際，右辺の組 $(A_i)_{i\in S}$ を取る．$S$ は有限で，各 $A_i$ は $E\cap C_i$ の非空コンパクト部分集合なので，$B=\bigcup_{i\in S}A_i$ は $E$ に含まれる非空コンパクト集合である．成分は互いに素であるから，全ての $i\in S$ について $B\cap C_i=A_i$ であり，$\ChainSupport{B}{r}{d}=S$ である．従って $(A_i)_{i\in S}\mapsto B$ が $\Phi_{S,E}$ の逆写像となる．$E\cap C_i=\EmptySet$ となる $i\in S$ があれば，$\Phi_{S,E}$ の始域と終域はいずれも空である．両側で部分積を型ごとに数える函数を $c_X,c_Y$ とする．$F$ は冪空間の開 $r$-連鎖成分を開 $r$-連鎖成分の上に写し，どの $(E,L)\in I$ に対しても
$F(\CompactHyperspace(E))=\CompactHyperspace(L)$ を満たす．{成分 $P$ の像を $Q=F(P)$ と書くと，$F$ の単射性から
\[
 F(P\cap\CompactHyperspace(E))=Q\cap\CompactHyperspace(L)
\]
となる．従って $F$ の制限は全ての印を同時に保ち，各型を与える非空支持の個数は両側で等しく，}$c_X=c_Y$ である．\NamedRef{命題}{lem:finite-factors}より，各型 $u\in\MarkedTypeMonoid{I}$ の因子の個数は両側で $\FactorRecovery{I}(c_X,u)=\FactorRecovery{I}(c_Y,u)$ と一致する．同じ型の因子どうしを一対一に対応させて $\sigma$ を定める．各 $C$ について，$C$ と $\sigma(C)$ に対応する因子の印付き等長型の一致を実現する写像を $G_C$ に取る．\end{proof}

有限距離空間を復元するため，各半径 $t$ で距離 $t$ 以下の相異なる二点を辺で結ぶ．連結な閾値グラフでは，閉近傍の一致する頂点をまとめると，その類の部分冪空間を識別できる．単純グラフ $G$ の頂点集合を $V(G)$，対角線と隣接頂点の順序対からなる関係を $\GraphRelation{G}$ と書く．頂点 $v$ の閉近傍を $\GraphClosedNeighborhood{G}{v}=\ClosedRelationNeighborhood{\GraphRelation{G}}{v}$ と書く．このとき，
\[
 \GraphTwinClass{G}{v}=\{w\in V(G)\mid\GraphClosedNeighborhood{G}{w}=\GraphClosedNeighborhood{G}{v}\}
\]
は\emph{閉近傍一致類}（true twin class，Penev~\cite[Section~3.2]{Penev2023}）である．非空有限頂点集合 $A$ に対し，$\RelationImage{\GraphRelation{G}}{A}=\bigcup_{v\in A}\GraphClosedNeighborhood{G}{v}$ とおく．全ての非空有限頂点集合を頂点とし，相異なる $A,B$ が $A\subseteq\RelationImage{\GraphRelation{G}}{B}$ かつ $B\subseteq\RelationImage{\GraphRelation{G}}{A}$ {のとき，かつそのときに限り辺で結ばれるグラフを $G$ の\emph{冪空間グラフ}と呼び，$\GraphHyperspace{G}$ と書く．}$G$ が有限なら，この隣接関係に対角線を加えた関係は $\VietorisRelation{\GraphRelation{G}}$ に等しい．連結グラフの道距離 $d_G$ では $\GraphClosedNeighborhood{G}{v}=\yoclosedball{v}{1}{d_G}$ である．

\Needspace{12\baselineskip}
\begin{theorem}[{Hida \cite[Theorem~4.7]{Hida2026}}]\label{cit:minimum-graph-ball}

$G$ を最小次数 $q\ge1$ の連結局所有限単純グラフとし，$\GraphTwinClass{G}{v}$ を $v$ の閉近傍一致類とする．このとき最小の閉近傍の大きさは
\[
 \min_{A\in V(\GraphHyperspace{G})}\Card(\GraphClosedNeighborhood{\GraphHyperspace{G}}{A})
 =2^{q+1}-1
\]
であり，任意の $A\in V(\GraphHyperspace{G})$ について
\[
 \begin{aligned}
 &\Card(\GraphClosedNeighborhood{\GraphHyperspace{G}}{A})=2^{q+1}-1\\
 &\qquad\Longleftrightarrow\quad
 \exists v\in V(G)\ \bigl(\deg_G(v)=q\ \text{かつ}\ \EmptySet\ne A\subseteq\GraphTwinClass{G}{v}\bigr)
 \end{aligned}
\]
が成り立つ．
\end{theorem}

Hidaの定理（\cite[Theorem~4.11]{Hida2026}）によれば，局所有限な連結正則{グラフ $G$ の道距離を $d_G$ とすると，$\Kmetric{V(G)}{d_G}$ の非拡大な自己全単射}は，閉近傍一致類の冪空間 $\CompactHyperspace(\GraphTwinClass{G}{v})$ の族を置換する．以下では，任意の有限連結単純グラフについて，この族を冪空間グラフの隣接関係から復元する．非空有限単純グラフ $H$ の各頂点 $a$ に対し $\GraphClosedNeighborhoodSize{H}(a)=\Card(\GraphClosedNeighborhood{H}{a})$ とおき，$\GraphClosedNeighborhoodSize{H}$ が最小となる頂点全体を $\GraphMinimumVertices{H}$ とする．また，
\[
 \GraphPowerVertices{H}=\{a\in V(H)\mid 1+\GraphClosedNeighborhoodSize{H}(a)\in\{2^j\mid j\in\Nzero\}\}
\]
とおく．$S\subseteq V(H)$ が誘導する部分グラフを $H[S]$ と書く．$H[\GraphMinimumVertices{H}\cup \GraphPowerVertices{H}]$ のうち $\GraphMinimumVertices{H}$ に交わる連結成分の頂点集合を全て合わせて $\GraphRecoveredVertices{H}$ とし，$\RecoveredTwinFamily{H}=\{\GraphTwinClass{H}{a}\mid a\in \GraphRecoveredVertices{H}\}$ と定める．

\begin{proposition}[閉近傍一致類の冪空間の復元]\label{lem:finite-graph-twins}

非空有限連結単純グラフ $G$ とその冪空間グラフ $H=\GraphHyperspace{G}$ を取る．$\GraphClosedNeighborhoodSize{H}$ が最小となる頂点 $a_0$ を任意に取る．
このとき $a_0\in\GraphPowerVertices{H}$ であり，$H[\GraphPowerVertices{H}]$ で $a_0$ を含む連結成分の頂点集合は $\GraphRecoveredVertices{H}$ {に等しい．より詳しくは，}
\[
 \begin{aligned}
 \GraphRecoveredVertices{H}&=\bigcup_{v\in V(G)}\CompactHyperspace(\GraphTwinClass{G}{v}),\\
 \RecoveredTwinFamily{H}&=\{\CompactHyperspace(\GraphTwinClass{G}{v})\mid v\in V(G)\}
 \end{aligned}
\]
が成り立つ．従って，二つの非空有限連結単純グラフ $G_0,G_1$ とグラフ同型 $\Phi\colon\GraphHyperspace{G_0}\to\GraphHyperspace{G_1}$ に対し，$\mathcal A\mapsto\{\Phi(A)\mid A\in\mathcal A\}$ は $\RecoveredTwinFamily{\GraphHyperspace{G_0}}$ から $\RecoveredTwinFamily{\GraphHyperspace{G_1}}$ への全単射である．
\end{proposition}

\begin{proof}

第一式の右辺を $U$ とおく．任意の $v\in V(G)$ と $A\in V(H)$ に対し，\eqref{eq:pure-ball-criterion}より
\[
 \GraphClosedNeighborhood{H}{A}=\CompactHyperspace(\GraphClosedNeighborhood{G}{v})
 \quad\Longleftrightarrow\quad A\in\CompactHyperspace(\GraphTwinClass{G}{v})
\]
が成り立つ．従って右辺の各 $A$ は $1+\GraphClosedNeighborhoodSize{H}(A)=2^{\Card(\GraphClosedNeighborhood{G}{v})}$ を満たし，$U\subseteq \GraphPowerVertices{H}$ である．この $A$ は $\{v\}$ と等しいか隣接する．さらに $G$ の辺に沿って単点集合どうしが結ばれるので $H[U]$ は連結である．$G$ が一点なら $\GraphMinimumVertices{H}=U$ であり，二点以上ならHidaの\NamedRef{定理}{cit:minimum-graph-ball}より $\GraphMinimumVertices{H}\subseteq U$ である．

$v\in V(G)$ を固定し，$A\in\CompactHyperspace(\GraphTwinClass{G}{v})$ と $B\in\GraphPowerVertices{H}\cap\GraphClosedNeighborhood{H}{A}$ を取る．$B\subseteq\GraphClosedNeighborhood{G}{v}$ より $v$ は全ての $u\in B$ の閉近傍に入る．$E=\RelationImage{\GraphRelation{G}}{B}$ とおくと，
\[
 \{C\subseteq E\mid v\in C\}\subseteq\GraphClosedNeighborhood{H}{B}\subseteq\CompactHyperspace(E)
\]
である．そこで $h=\Card(E)$ とすれば $2^{h-1}<1+\GraphClosedNeighborhoodSize{H}(B)\le2^h$ を得る．$B\in \GraphPowerVertices{H}$ より $1+\GraphClosedNeighborhoodSize{H}(B)=2^h$ となり，$\GraphClosedNeighborhood{H}{B}=\CompactHyperspace(E)$ である．\eqref{eq:pure-ball-criterion}より全ての $u\in B$ について $\GraphClosedNeighborhood{G}{u}=E$ なので，$B$ も一つの閉近傍一致類に含まれ，$B\in U$ である．

従って $U$ は $H[\GraphPowerVertices{H}]$ の一つの連結成分の頂点集合であり，$\GraphMinimumVertices{H}\subseteq U$ より $\GraphRecoveredVertices{H}=U$ を得る．最初の同値から $\GraphTwinClass{H}{\{v\}}=\CompactHyperspace(\GraphTwinClass{G}{v})$ であり，これが $\GraphRecoveredVertices{H}$ の各頂点の属する類を全て与える．最後に，グラフ同型は閉近傍と連結成分を保つので，$\GraphRecoveredVertices{H}$ およびその頂点の閉近傍一致類を保つ．従って主張の全単射を得る．\end{proof}

{
\begin{example}[七頂点の道グラフ]\label{ex:path-power-size}

$0,1,\ldots,6$ をこの順に結んだ道グラフ $G$ を取り，$H=\GraphHyperspace{G}$ とおく．このとき $A=\{0,3,6\}$ は $\GraphPowerVertices{H}$ に属するが，$\GraphRecoveredVertices{H}$ には属さない．
\end{example}
\begin{proof}[{\NamedRef{例}{ex:path-power-size}の証明}]

$0,3,6$ の閉近傍は，それぞれ $\{0,1\},\{2,3,4\},\{5,6\}$ であり，$V(G)$ を分割する．$B\in\GraphClosedNeighborhood{H}{A}$ となるのは，$B$ がこの三つの集合の全てに交わるときである．従って
\[
 1+\GraphClosedNeighborhoodSize{H}(A)
 =1+(2^2-1)(2^3-1)(2^2-1)=64
\]
なので $A\in\GraphPowerVertices{H}$ である．一方，三頂点の閉近傍は相異なるので，\NamedRef{命題}{lem:finite-graph-twins}より $A\notin\GraphRecoveredVertices{H}$ である．\end{proof}}

以下の有限距離空間に対する命題を，第\ref{sec:cloud}節で孤立点の間の距離を復元する際に用いる．

\begin{proposition}[有限距離空間とその部分集合の復元]\label{lem:finite-metric-marked}

$\MetricSpace{X}{d},\MetricSpace{Y}{\rho}$ を非空有限距離空間とし，
$F\colon\Kmetric{X}{d}\to\Kmetric{Y}{\rho}$ を等長同型写像とする．このとき等長同型写像 $f\colon\MetricSpace{X}{d}\to\MetricSpace{Y}{\rho}$ が存在し，全ての $(E,L)\in\SubspacePairs{F}$ について $f(E)=L$ が成り立つ．
\end{proposition}

\begin{proof}

$2^{\Card(X)}-1=2^{\Card(Y)}-1$ より $\Card(X)=\Card(Y)$ である．この点数について帰納する．一点なら結論は明らかである．二点以上とし，$t\ge0$ に対して距離 $t$ 以下の相異なる二点を結ぶグラフを，それぞれ $G_{X,t},G_{Y,t}$ と書く．\NamedRef{系}{cor:truncated-factors}より，各 $r>0$ で両空間の開 $r$-連鎖成分数は等しい．従って
\[
 \ConnectivityRadius=\inf\{r>0\mid \Card(\OpenChainComponents{X}{r}{d})=1\}
\]
とおくと，$\MetricSpace{Y}{\rho}$ からも同じ下限を得る．各空間で開 $r$-連鎖成分が一つとなるのは，その点集合上の完全グラフが辺長 $r$ 未満の辺だけからなる全域木を持つときである．全域木は有限個なので，$\ConnectivityRadius$ は各全域木の最大辺長のうち最小のものであり，正である．従って両方の閉閾値グラフは $t\ge\ConnectivityRadius$ のとき，かつそのときに限り連結となる．

一方，辺長が全て $\ConnectivityRadius$ 未満の全域木は存在しないので，両空間の開 $\ConnectivityRadius$-連鎖成分は全て真部分集合である．\NamedRef{系}{cor:truncated-factors}により，全単射 $\sigma\colon\OpenChainComponents{X}{\ConnectivityRadius}{d}\to\OpenChainComponents{Y}{\ConnectivityRadius}{\rho}$ が存在する．各 $C\in\OpenChainComponents{X}{\ConnectivityRadius}{d}$ に対し $D=\sigma(C)$ とおくと，同じ系から等長同型写像
\[
 G_C\colon\Kmetric{C}{d_C\wedge\ConnectivityRadius}\to\Kmetric{D}{\rho_D\wedge\ConnectivityRadius}
\]
を，全ての $(E,L)\in\SubspacePairs{F}$ について $(E\cap C,L\cap D)\in\SubspacePairs{G_C}$ となるように取れる．$G_C$ に帰納仮定を適用すると，切断距離に関する等長同型写像
\[
 g_C\colon\MetricSpace{C}{d_C\wedge\ConnectivityRadius}\to\MetricSpace{D}{\rho_D\wedge\ConnectivityRadius}
\]
が存在し，全ての $(E,L)\in\SubspacePairs{F}$ について $g_C(E\cap C)=L\cap D$ が成り立つ．各 $C$ 上で $\RestrictionTo{g}{C}=g_C$ と定めると，全単射 $g\colon X\to Y$ が得られ，{全ての $(E,L)\in\SubspacePairs{F}$ について，$\mathcal I=\OpenChainComponents{X}{\ConnectivityRadius}{d}$ と書けば
\[
 g(E)=\bigcup_{C\in\mathcal I}g_C(E\cap C)
     =\bigcup_{C\in\mathcal I}(L\cap\sigma(C))=L
\]
となる．}異なる成分の点の間の距離は両側で $\ConnectivityRadius$ 以上なので，任意の $x,z\in X$ に対して
\[
 \min\{d(x,z),\ConnectivityRadius\}=\min\{\rho(g(x),g(z)),\ConnectivityRadius\}
\]
である．

$t\ge\ConnectivityRadius$ を固定し，$H_X=\GraphHyperspace{G_{X,t}}$，$H_Y=\GraphHyperspace{G_{Y,t}}$ とおく．$G_{X,t},G_{Y,t}$ は連結である．$H_X,H_Y$ における頂点の閉近傍は，それぞれのHausdorff距離に関する閉 $t$-球なので，$F\colon H_X\to H_Y$ はグラフ同型である．
各 $x\in X$ に対し $A_x=F(\{x\})$ とおく．\NamedRef{命題}{lem:finite-graph-twins}より，$G_{Y,t}$ のある閉近傍一致類 $T_x$ について $F(\CompactHyperspace(\GraphTwinClass{G_{X,t}}{x}))=\CompactHyperspace(T_x)$ が成り立つ．$\{x\}\subseteq\GraphTwinClass{G_{X,t}}{x}$ より $A_x\in\CompactHyperspace(T_x)$ である．また，$(\GraphTwinClass{G_{X,t}}{x},T_x)\in\SubspacePairs{F}$ を $g$ が保つので $g(x)\in T_x$ である．従って $A_x$ と $\{g(x)\}$ は，$H_Y$ の同じ閉近傍一致類 $\CompactHyperspace(T_x)$ に属する．
{$F$ の等長性より $d(x,z)=\HausdorffDistance{\rho}(A_x,A_z)$ である．$A_z$ が $A_x$ の閉近傍に属するかどうかは，$A_x$ を $\{g(x)\}$ に替えても変わらない．隣接関係の対称性により $A_z$ も $\{g(z)\}$ に替えられる．従って任意の $x,z\in X$ について
\[
 d(x,z)\le t\quad\Longleftrightarrow\quad \rho(g(x),g(z))\le t
\]}
を得る．この同値は全ての $t\ge\ConnectivityRadius$ で成り立つ．両辺の不等式を満たす最小の $t\ge\ConnectivityRadius$ をそれぞれ取ると，$\max\{\ConnectivityRadius,d(x,z)\}=\max\{\ConnectivityRadius,\rho(g(x),g(z))\}$ となる．先に示した切断距離の等式と合わせれば $d(x,z)=\rho(g(x),g(z))$ である．\end{proof}

{
\begin{example}[一つの開連鎖成分内で変わる距離]\label{ex:chain-truncation}

$X=\{0,2,4,7\}$ とし，実数直線のユークリッド距離 $\EuclideanMetric(u,v)=\abs{u-v}$ を $X$ に制限する．$\MetricSpace{X}{\EuclideanMetric}$ では $\ConnectivityRadius=3$ であり，一つの開 $\ConnectivityRadius$-連鎖成分の中にも切断で距離が変わる点対がある．
\end{example}
\begin{proof}[{\NamedRef{例}{ex:chain-truncation}の証明}]

$t<3$ では $7$ は孤立頂点であり，$t=3$ では $0,2,4,7$ がこの順に辺で結ばれる．従って $\ConnectivityRadius=3$ である．開 $3$-連鎖成分 $\{0,2,4\}$ の二点 $0,4$ について，$\EuclideanMetric(0,4)=4$ であるが，$(\EuclideanMetric\wedge3)(0,4)=3$ となる．\end{proof}}

非空コンパクト距離空間 $\MetricSpace{X}{d}$ と $r>0$ を取る．その開 $r$-連鎖成分から空でない部分族を一つ選ぶと，$\Kmetric{X}{d}$ の開 $r$-連鎖成分が一つ定まる．冪空間の積では，どの座標でも空でない部分族を選ぶ必要がある．この二つの数え方を比較する．

\begin{proposition}[冪空間の最大積と各因子の開連鎖成分]\label{lem:product-chain-constraint}

非空コンパクト距離空間 $\MetricSpace{X}{d}$ と $r>0$ に対し，開 $r$-連鎖成分の個数を $\ChainComponentCount{r}(X,d)=\Card(\OpenChainComponents{X}{r}{d})$ と書く．
$k\ge2$ とし，$I=\{0,\ldots,k-1\}$ とおく．$\MetricSpace{X}{d}$ と各 $i\in I$ の $\MetricSpace{X_i}{d_i}$ を非空コンパクト距離空間とする．
もしも $\Kmetric{X}{d}\isometric\IndexedMaxProduct_{i\in I}\Kmetric{X_i}{d_i}$ ならば，任意の $r>0$ と任意の $i\in I$ に対して
\begin{equation}\label{eq:chain-product-count}
 \bigl(\exists\,u,v\in X_i,\quad 0<d_i(u,v)<r\bigr)
 \quad\Longrightarrow\quad
 \forall j\in I\setminus\{i\},\quad \ChainComponentCount{r}(X_j,d_j)=1
\end{equation}
が成り立つ．
\end{proposition}

\begin{proof}

尺度 $r>0$ を固定する．任意の非空コンパクト距離空間 $\MetricSpace{X}{d}$ に対し，$\mathcal D=\OpenChainComponents{X}{r}{d}$，$n=\Card(\mathcal D)$，$m(X,d)=2^n-1$ とする．各 $D\in\mathcal D$ の因子の等長類を $u_D=\IsometryClass{\CompactHyperspace(D)}{\HausdorffDistance{d_D\wedge r}}$ とおく．ここでは各成分自身を添字とし，支持を $\mathcal D$ の部分集合として表す．等長類の積は最大積の等長類とする．\NamedRef{命題}{lem:chain-support}により，各非空な $S\subseteq\mathcal D$ を支持とする成分の切断距離での型は $u_S=\prod_{D\in S}u_D$ である．各余分な座標を一点に固定する{等長埋め込み}により，これらの最大元は $p(X,d)=\prod_{D\in\mathcal D}u_D$ である．全成分の型の積を $v(X,d)$ とする．各 $D$ が $2^{n-1}$ 個の支持に属するので
\[
 v(X,d)=\prod_{\EmptySet\ne S\subseteq\mathcal D}u_S
        =p(X,d)^{(m(X,d)+1)/2}
\]
を得る．
$m=m(X,d)$，$m_i=m(X_i,d_i)$，$p_i=p(X_i,d_i)$，$q_i=\prod_{j\in I\setminus\{i\}}m_j$ とおく．最大積の二点を開 $r$-連鎖で結べることは，各座標でそれらを結べることと同値である．実際，短い鎖の終点を繰り返せば全座標の鎖長をそろえられる．従って{仮定の等長同型写像は}成分の個数，最大の型，全成分の型の積について
\[
 m=\prod_{i\in I} m_i,\qquad p(X,d)=\prod_{i\in I} p_i,\qquad
 v(X,d)=\prod_{i\in I} v(X_i,d_i)^{q_i}
\]
を与える．最後の指数は，他の座標における成分の選択数である．ここに $\MetricSpace{X}{d}$ および各 $\MetricSpace{X_i}{d_i}$ に対する上の公式を代入する．$m=m_iq_i$ より $q_i(m_i+1)/2-(m+1)/2=(q_i-1)/2$ {である．各 $m_j$ は奇数なので $q_i$ も奇数であり，$(q_i-1)/2$ は非負整数である．従って}
\[
 v(X,d)=v(X,d)\prod_{i\in I} p_i^{(q_i-1)/2}
\]
となる．\NamedRef{命題}{lem:product-order}により付加した積は一点の型である．$i\in I$ を任意に固定し，$0<d_i(u,v)<r$ となる $u,v\in X_i$ が存在すると仮定する．$u,v$ は同じ成分 $D$ に属し，$\{u\},\{v\}$ がその因子の異なる二点となるので，$p_i$ は一点型でない．よって $q_i=1$ となる．$q_i=\prod_{j\in I\setminus\{i\}}m_j$ の各因子は正整数なので，任意の $j\in I\setminus\{i\}$ に対して $m_j=2^{\ChainComponentCount{r}(X_j,d_j)}-1=1$，従って $\ChainComponentCount{r}(X_j,d_j)=1$ である．\end{proof}

\begin{corollary}\label{cor:connected-rectangle-bases}

$k\ge2$ とし，$I=\{0,\ldots,k-1\}$ とおく．$\MetricSpace{X}{d}$ と各 $i\in I$ の $\MetricSpace{X_i}{d_i}$ を非空コンパクト距離空間とする．全ての $i\in I$ で $X_i$ は二点以上を持ち，少なくとも一つの $X_i$ は無限とする．
非空コンパクト集合 $E\subseteq X$ と，各 $i\in I$ に対して非空コンパクト集合 $E_i\subseteq X_i$ を取る．もしも等長同型写像 $G\colon\Kmetric{X}{d}\to\IndexedMaxProduct_{i\in I}\Kmetric{X_i}{d_i}$ が
\[
 G(\CompactHyperspace(E))=\prod_{i\in I}\CompactHyperspace(E_i)
\]
を満たすならば，各 $\MetricSpace{E_i}{(d_i)_{E_i}}$ は連結である．
\end{corollary}

\begin{proof}

無限な因子 $\MetricSpace{X_i}{d_i}$ を取る．各 $r>0$ に対して $\MetricSpace{X_i}{d_i}$ を有限個の半径 $r/2$ の開球で覆うと，そのうちの一つは相異なる二点を含むので，その距離は $r$ 未満である．\eqref{eq:chain-product-count}より，各 $j\in I\setminus\{i\}$ について $\OpenChainComponent{z}{2^{-n}}{d_j}=X_j$ が全ての $n\in\Nzero$ と $z\in X_j$ について成り立つ．\NamedRef{系}{lem:chain-intersection}により $\MetricSpace{X_j}{d_j}$ は連結である．このような $j$ は存在し，$\MetricSpace{X_j}{d_j}$ は二点以上の連結空間なので無限である．$\MetricSpace{X_j}{d_j}$ を出発点に同じ計算をすると $\MetricSpace{X_i}{d_i}$ も連結である．

$s>0$ とする．最大距離を入れた有限積では，点から直積形の部分集合までの距離は，各座標から対応する因子までの距離の最大値である．従って仮定の両辺で閉 $s$-近傍を取り，\NamedRef{系}{cor:pure-closed-neighborhood}を使えば
\[
 G(\CompactHyperspace(\setclosed{E}{s}{d}))=\prod_{i\in I}\CompactHyperspace(\setclosed{E_i}{s}{d_i})
\]
となる．各 $i\in I$ と各 $e_i\in E_i$ に対して，開球 $\yoopenball{e_i}{s}{d_i}$ は無限集合であり，
$\setclosed{E_i}{s}{d_i}$ に含まれる．実際，有限な開球があれば $e_i$ は連結空間 $\MetricSpace{X_i}{d_i}$ の孤立点になってしまう．{この制限写像に対し，$X$ を $\setclosed{E}{s}{d}$，各 $X_i$ を $\setclosed{E_i}{s}{d_i}$ に替え，それぞれの制限距離で証明の冒頭の議論を適用すると，各} $\setclosed{E_i}{s}{d_i}$ は連結である．{$s=2^{-n}$ と取ると，これらは連結な非空コンパクト集合の減少列をなし，
\[
 \bigcap_{n\in\Nzero}\setclosed{E_i}{2^{-n}}{d_i}=E_i
\]
となる．従って $\MetricSpace{E_i}{(d_i)_{E_i}}$ は連結である．}\end{proof}

\section{単点集合の像}\label{sec:rigidity}

本節では，冪空間の等長同型写像 $F\colon\Kmetric{X}{d}\to\Kmetric{Y}{\rho}$ に対し，単点集合の像 $F(\{x\})$ について何が分かるかを調べる．まず，$\MetricSpace{X}{d}$ に孤立点がなければ $F$ が単点集合の族を保つことを示す．孤立点を許す場合には，非自明な連結成分上で単点集合の像に共通して現れる孤立点を特定する．さらに，$F$ による閉球の像が部分冪空間ならば，
もとの閉球が部分冪空間であることと単点集合を含むことが同値であると示す．この条件を用いて，非孤立点 $x$ に対する $F(\{x\})$ の直径を求める．第\ref{sec:cloud}節では任意の $x\in X$ と $a>0$ に対して $A=F(\{x\})$ とおく．全ての $t\ge a$ で $A$ と同じ閉 $t$-球をもつ単点集合 $\{y\}$ が存在するための必要十分条件は，$\diam(A,\rho_A)\le a$ である．このとき，どの $v\in A$ を選んでも，そのような $y$ の全体は，全ての $t\ge a$ で $\yoclosedball{y}{t}{\rho}=\yoclosedball{v}{t}{\rho}$ を満たす点 $y\in Y$ の集合である（\NamedRef{命題}{lem:cloud-balls}）．

\subsection{冪空間の積分解と単点集合の識別}

無限コンパクト距離空間の冪空間には，二つ以上の非自明な冪空間を因子とする有限最大積への分解がないことを示す（\NamedRef{定理}{prop:indecomposable}）．次に，各尺度で孤立点を数え，冪空間から，もとの距離空間に孤立点があるかどうかを判定する．孤立点がない場合，$x\in X$ を固定し，$x$ を含み $F(\CompactHyperspace(E_x))$ が部分冪空間となる
最小のコンパクト集合 $E_x$ を取る．$\MetricSpace{E_x}{d_{E_x}}$ が連結で二点以上を持つと，
\NamedRef{命題}{lem:proper-rectangle}より $E_x$ の最小性に反する．非連結なら，$E_x$ の閉近傍の開連鎖成分を取り，
その切断冪空間に\NamedRef{定理}{prop:indecomposable}を適用して矛盾を導く．その結果，ある $y\in Y$ について $F(\{x\})=\{y\}$ が従う（\NamedRef{命題}{prop:no-isolates}）．

\begin{theorem}[冪空間を因子とする最大積への分解不能性]\label{prop:indecomposable}

$\MetricSpace{X}{d}$ を無限コンパクト距離空間とし，$k\ge2$，$I=\{0,\ldots,k-1\}$ とする．各 $i\in I$ に対し，$\MetricSpace{X_i}{d_i}$ を二点以上を持つコンパクト距離空間とする．
このとき
$\Kmetric{X}{d}$ と $\IndexedMaxProduct_{i\in I}\Kmetric{X_i}{d_i}$
は等長にならない．
\end{theorem}

\begin{proof}

背理法で示す．等長同型写像 $G\colon\Kmetric{X}{d}\to\MetricSpace{\mathcal X}{h}$，$\mathcal X=\prod_{i\in I}\CompactHyperspace(X_i)$，$h=\IndexedMaxProduct_{i\in I}\HausdorffDistance{d_i}$ があると仮定する．距離空間の族 $\{\MetricSpace{X_i}{d_i}\}_{i\in I}$ の最大積を $\MetricSpace{B}{d_B}$ と書く．すなわち，$B=\prod_{i\in I}X_i$，$d_B=\IndexedMaxProduct_{i\in I} d_i$ である．まず $x=(x_i)_{i\in I}\in B$ を固定し，$u_x=(\{x_i\})_{i\in I}$ とおく．$G^{-1}(u_x)$ を求めるために，$K\in\CompactHyperspace(X)$ と各 $i\in I$ に対する $K_i\in\CompactHyperspace(X_i)$ の組 $(K,\{K_i\}_{i\in I})$ を考える．全ての $i\in I$ で $x_i\in K_i$ であり，かつ
\[
 G(\CompactHyperspace(K))=\prod_{i\in I}\CompactHyperspace(K_i)
\]
を満たす組を全て集める．$(X,\{X_i\}_{i\in I})$ はその一つである．この族を $\{(E^\lambda,\{E_i^\lambda\}_{i\in I})\}_{\lambda\in\Lambda}$ と添字付けし，$E=\bigcap_{\lambda\in\Lambda}E^\lambda$ とおく．各 $i\in I$ について $E_i=\bigcap_{\lambda\in\Lambda}E_i^\lambda$ とおく．全ての $\lambda\in\Lambda$ について $u_x\in G(\CompactHyperspace(E^\lambda))$ なので $G^{-1}(u_x)\subseteq E$ であり，各 $i\in I$ について $x_i\in E_i$ である．$G$ は全単射であるから
\[
 G(\CompactHyperspace(E))
 =\bigcap_{\lambda\in\Lambda} G(\CompactHyperspace(E^\lambda))
 =\prod_{i\in I}\CompactHyperspace\!\left(\bigcap_{\lambda\in\Lambda} E_i^\lambda\right)
\]
を得る．
従ってこの交わり自身も候補である．

$X$ は無限なので $\mathcal X$ も無限で，少なくとも一つの $X_i$ は無限である．\NamedRef{系}{cor:connected-rectangle-bases}より各 $\MetricSpace{E_i}{(d_i)_{E_i}}$ は連結となる．背理法で各 $E_i$ が一点集合であることを示す．ある $E_i$ が二点以上を含むと仮定する．逆写像の制限
\[
 G^{-1}\colon\IndexedMaxProduct_{i\in I}\Kmetric{E_i}{(d_i)_{E_i}}\to\Kmetric{E}{d_E}
\]
に\NamedRef{命題}{lem:proper-rectangle}を用いる．{指定点を $x=(x_i)_{i\in I}\in\prod_{i\in I}E_i$ とし，終域を一因子の積とみなすと}，$x_i\in D_i\subseteq E_i$，$D\subseteq E$ で $G(\CompactHyperspace(D))=\prod_{i\in I}\CompactHyperspace(D_i)$ となり，ある $j\in I$ で $D_j\subsetneq E_j$ となる．ところが $(D,\{D_i\}_{i\in I})$ も共通部分を取った候補の一つなので $E_j\subseteq D_j$ である．この矛盾から全ての $E_i$ が $\{x_i\}$ に等しい．ゆえに $\CompactHyperspace(E)=\{G^{-1}(u_x)\}$ であり，$z\in E$ の単点集合もこの族に入るので $G^{-1}(u_x)=\{z\}$ となる．

この一意な $z$ を $f(x)$ と書く．$x,y\in B$ に対し
\[
 d(f(x),f(y))=\HausdorffDistance{d}(G^{-1}(u_x),G^{-1}(u_y))
 =\max_{i\in I} d_i(x_i,y_i)=d_B(x,y)
\]
である．従って $\CompactHyperspace(f)\colon\Kmetric{B}{d_B}\to\Kmetric{X}{d}$，$A\mapsto f(A)$ は{等長埋め込み}である．さらに $J\colon\MetricSpace{\mathcal X}{h}\to\Kmetric{B}{d_B}$，$J((A_i)_{i\in I})=\prod_{i\in I} A_i$ とおくと，座標ごとに最近点を選べるので $d_B(x,\prod_{i\in I} A_i)=\max_{i\in I} d_i(x_i,A_i)$ であり，
\[
 \HausdorffDistance{d_B}(J((A_i)_{i\in I}),J((D_i)_{i\in I}))
 =\max_{i\in I}\HausdorffDistance{d_i}(A_i,D_i)
\]
となる．従って $J\circ G\circ\CompactHyperspace(f)$ はコンパクト距離空間 $\Kmetric{B}{d_B}$ の{等長自己埋め込みである．従って，}Freudenthal--Hurewiczの\NamedRef{定理}{cit:compact-isometry}より全射である．

任意の $A\in\CompactHyperspace(B)$ に対して $G(f(A))=(A_i)_{i\in I}$ と書くと，各 $i\in I$ について $A_i\in\CompactHyperspace(X_i)$ であり，$J$ の定義から
\[
 (J\circ G\circ\CompactHyperspace(f))(A)=\prod_{i\in I}A_i
\]
となる．$x,y\in B$ を第 $0,1$ 座標だけが異なるように取る．もしも $\{x,y\}=\prod_{i\in I}A_i$ ならば，第 $i$ 座標への射影により，全ての $i\in I$ で $A_i=\{x_i,y_i\}$ となる．そこで $z_1=y_1$ とし，各 $i\in I\setminus\{1\}$ について $z_i=x_i$ とおくと，$z=(z_i)_{i\in I}$ は $\prod_{i\in I}A_i$ に属する．しかし $z_1\ne x_1$ かつ $z_0\ne y_0$ なので $z\notin\{x,y\}$ である．従って $\{x,y\}$ はこの合成の像に入らず，全射性に反する．\end{proof}

{
\begin{proposition}[有限距離空間の冪空間の因子数]\label{prop:finite-factor-parity}

非空有限距離空間 $\MetricSpace{X}{d}$ と空でない有限集合 $I$ を取る．各 $i\in I$ に対して $\MetricSpace{X_i}{d_i}$ を二点以上を持つコンパクト距離空間とする．もしも
\[
 \Kmetric{X}{d}\isometric\IndexedMaxProduct_{i\in I}\Kmetric{X_i}{d_i}
\]
ならば，$\Card(I)$ は奇数である．
\end{proposition}
\begin{proof}[{\NamedRef{命題}{prop:finite-factor-parity}の証明}]

各 $i\in I$ について，第 $i$ 座標以外を固定すれば $\Kmetric{X_i}{d_i}$ は有限な $\Kmetric{X}{d}$ に等長に埋め込まれる．従って単点集合の個数を数えれば $X_i$ も有限である．$n=\Card(X)$ とし，各 $i\in I$ について $n_i=\Card(X_i)$ とおく．各 $n_i$ は $2$ 以上であり，$\CompactHyperspace(X)$ も二点以上を持つので $n\ge2$ である．両辺の元の個数を比較すると
\[
 -1\equiv 2^n-1=\prod_{i\in I}(2^{n_i}-1)\equiv(-1)^{\Card(I)}\pmod4
\]
となる．従って $\Card(I)$ は奇数である．\end{proof}

\begin{example}[三つの冪空間の最大積への分解]\label{ex:three-factors}

各 $n\in\{2,3,6\}$ に対し，辺長 $1$ の $n$ 点等距離空間を $\MetricSpace{E_n}{d_n}$ とする．このとき
\[
 \Kmetric{E_6}{d_6}\isometric
 \Kmetric{E_2}{d_2}\bp\Kmetric{E_2}{d_2}\bp\Kmetric{E_3}{d_3}
\]
が成り立つ．
\end{example}
\begin{proof}[{\NamedRef{例}{ex:three-factors}の証明}]

各 $\Kmetric{E_n}{d_n}$ では，相異なる二つの集合の一方にだけ属する点から他方の集合までの距離は $1$ である．従って左辺も右辺も相異なる二点間の距離は全て $1$ である．点数も $2^6-1=(2^2-1)^2(2^3-1)=63$ と一致するので，任意の全単射が等長同型写像となる．\end{proof}}

孤立点を持たない距離空間に\NamedRef{定理}{prop:indecomposable}を用いるために，まず孤立点の有無を冪空間から判定する．

距離空間 $\MetricSpace{X}{d}$ における点 $x$ の\emph{分離距離}を $\IsolationRadius{d}(x)=d(x,X\setminus\{x\})$ とする．特に $X=\{x\}$ なら $\IsolationRadius{d}(x)=+\infty$ である．点 $x$ が孤立点であることと $\IsolationRadius{d}(x)>0$ であることは同値である．{
\begin{lemma}[一点からなる開連鎖成分]\label{lem:isolation-chain}

距離空間 $\MetricSpace{X}{d}$ の点 $x\in X$ と任意の $r>0$ に対して
\[
 \IsolationRadius{d}(x)\ge r\quad\Longleftrightarrow\quad
 \OpenChainComponent{x}{r}{d}=\{x\}
\]
が成り立つ．
\end{lemma}
\begin{proof}[{\NamedRef{補題}{lem:isolation-chain}の証明}]

$\OpenChainComponent{x}{r}{d}\ne\{x\}$ ならば，$x$ から別の点に達する開 $r$-連鎖で初めて $x$ と異なる点を $y$ とすると，$\IsolationRadius{d}(x)\le d(x,y)<r$ である．逆に $\IsolationRadius{d}(x)<r$ ならば，$d(x,y)<r$ を満たす $y\in X\setminus\{x\}$ が存在し，$(x,y)$ は開 $r$-連鎖である．\end{proof}

\begin{lemma}[分離距離の連続性]\label{lem:isolation-lipschitz}

二点以上を持つ距離空間 $\MetricSpace{X}{d}$ に対し，分離距離 $\IsolationRadius{d}\colon\MetricSpace{X}{d}\to\MetricSpace{\R}{\EuclideanMetric}$ は $1$-Lipschitzである．
\end{lemma}
\begin{proof}[{\NamedRef{補題}{lem:isolation-lipschitz}の証明}]

相異なる $u,v\in X$ に対して $\IsolationRadius{d}(u),\IsolationRadius{d}(v)\in[0,d(u,v)]$ なので，$\abs{\IsolationRadius{d}(u)-\IsolationRadius{d}(v)}\le d(u,v)$ である．$u=v$ ならば両辺とも $0$ である．\end{proof}

Michaelの命題（\cite[Proposition~4.13.4, p.~166]{Michael1951}）によれば，非空コンパクト距離空間 $\MetricSpace{X}{d}$ が孤立点を持たないことと，その冪空間 $\Kmetric{X}{d}$ が孤立点を持たないことは同値である．次の命題では各 $A\in\CompactHyperspace(X)$ の分離距離を求める．}

\begin{proposition}[冪空間における分離距離]\label{lem:isolation}

非空コンパクト距離空間 $\MetricSpace{X}{d}$ と $b>0$ に対し，$\IsolationLayer{b}(X,d)=\{x\in X\mid \IsolationRadius{d}(x)\ge b\}$ とおく．任意の $A\in\CompactHyperspace(X)$ に対し，冪空間 $\Kmetric{X}{d}$ における分離距離は
\[
 \IsolationRadius{\HausdorffDistance{d}}(A)=\min_{x\in A}\IsolationRadius{d}(x)
\]
で与えられる．特に，冪空間で分離距離が $b$ 以上の点の集合は $\IsolationLayer{b}(\CompactHyperspace(X),\HausdorffDistance{d})=\CompactHyperspace(\IsolationLayer{b}(X,d))$ を満たす．
\end{proposition}

\begin{proof}

$h=\HausdorffDistance{d}$ とおく．$X$ が一点なら両辺は $+\infty$ であり，{二点以上ならば，\NamedRef{補題}{lem:isolation-lipschitz}と $A$ のコンパクト性により最小値が存在する．$r>0$ を任意に取る．\NamedRef{命題}{lem:chain-support}の積分解により，$\OpenChainComponent{A}{r}{h}$ が一点からなるのは，$A$ と交わる全ての開 $r$-連鎖成分 $C$ について $\CompactHyperspace(C)$ が一点からなるとき，すなわち各 $C$ が一点からなるときである．従って，もとの距離空間と冪空間に\NamedRef{補題}{lem:isolation-chain}を適用すると
\[
 \IsolationRadius{h}(A)\ge r
 \quad\Longleftrightarrow\quad
 \min_{x\in A}\IsolationRadius{d}(x)\ge r
\]
が成り立つ．全ての $r>0$ でこの判定が一致するので，二つの分離距離の値は等しい．$r=b$ と取れば，$\IsolationRadius{h}(A)\ge b$ は $A\subseteq\IsolationLayer{b}(X,d)$ と同値なので，第二式も従う．}\end{proof}

\begin{corollary}[分離距離が $b$ 以上の点の個数]\label{cor:isolation-count}

非空コンパクト距離空間 $\MetricSpace{X}{d}$ と $b>0$ に対し，もとの空間と冪空間で分離距離が $b$ 以上の点の個数は
\[
 \Card(\IsolationLayer{b}(X,d))
 =\log_2\!\bigl(1+\Card\bigl(\IsolationLayer{b}(\CompactHyperspace(X),\HausdorffDistance{d})\bigr)\bigr)
\]
を満たす．{従って，もしも非空コンパクト距離空間} $\MetricSpace{Y}{\rho}$ との間に冪空間の等長同型写像 $F\colon\Kmetric{X}{d}\to\Kmetric{Y}{\rho}$ {があるならば，}任意の $b>0$ に対して $\Card(\IsolationLayer{b}(X,d))=\Card(\IsolationLayer{b}(Y,\rho))$ が成り立つ．
\end{corollary}

\begin{proof}

$\IsolationLayer{b}(X,d)$ の相異なる二点の距離は $b$ 以上なので，半径 $b/2$ の各開球にこの集合の点は高々一つしか入らない．コンパクト性により，このような開球を有限個選んで $X$ を覆えるので，$n=\Card(\IsolationLayer{b}(X,d))$ は有限である．\NamedRef{命題}{lem:isolation}より，冪空間で分離距離が $b$ 以上の点は，この $n$ 点から取れる空でない部分集合に一致する．その個数は $n=0$ の場合も含めて $2^n-1$ であるから，主張の等式を得る．等長同型写像 $F$ は各 $A\in\CompactHyperspace(X)$ について $\IsolationRadius{\HausdorffDistance{\rho}}(F(A))=\IsolationRadius{\HausdorffDistance{d}}(A)$ を満たすので，両方の冪空間で分離距離が $b$ 以上の点の個数は等しい．\end{proof}

{
\begin{lemma}[共通部分と部分冪空間の像]\label{lem:dcd-intersections}

非空コンパクト距離空間 $\MetricSpace{X}{d},\MetricSpace{Y}{\rho}$ と写像 $F\colon\Kmetric{X}{d}\to\Kmetric{Y}{\rho}$ を取る．空でない添字集合 $I$ と $\SubspacePairs{F}$ に属する組の族 $\{(E_i,L_i)\}_{i\in I}$ を取る．もしも $F$ が単射ならば，
\begin{equation}\label{eq:mark-intersections}
 F\!\left(\CompactHyperspace\!\left(\bigcap_{i\in I}E_i\right)\right)
 =\bigcap_{i\in I}F(\CompactHyperspace(E_i))
 =\CompactHyperspace\!\left(\bigcap_{i\in I}L_i\right)
\end{equation}
が成り立ち，$(\bigcap_{i\in I}E_i,\bigcap_{i\in I}L_i)\in\SubspacePairs{F}$ である．
\end{lemma}
\begin{proof}[{\NamedRef{補題}{lem:dcd-intersections}の証明}]

任意の $A\in\CompactHyperspace(X)$ について，$A\subseteq\bigcap_{i\in I}E_i$ であることと，全ての $i\in I$ に対して $A\in\CompactHyperspace(E_i)$ であることは同値である．従って $\CompactHyperspace(\bigcap_{i\in I}E_i)=\bigcap_{i\in I}\CompactHyperspace(E_i)$ である．$F$ は単射なので共通部分を保ち，\eqref{eq:mark-intersections}の最初の等号を得る．各 $i\in I$ で $F(\CompactHyperspace(E_i))=\CompactHyperspace(L_i)$ であり，$L_i$ にも同じ共通部分の公式を用いれば二番目の等号が従う．各共通部分はコンパクトなので，この等式より結論を得る．\end{proof}}

\begin{proposition}\label{prop:no-isolates}

$\MetricSpace{X}{d}$ を孤立点のない非空コンパクト距離空間，$\MetricSpace{Y}{\rho}$ を非空コンパクト距離空間とする．
このとき任意の等長同型写像
$F\colon \Kmetric{X}{d}\to \Kmetric{Y}{\rho}$
は $F(\SingletonEmbedding{d}(X))=\SingletonEmbedding{\rho}(Y)$ を満たす．
\end{proposition}

\begin{proof}

全ての $b>0$ で $\IsolationLayer{b}(X,d)=\EmptySet$ なので，\NamedRef{系}{cor:isolation-count}より $\MetricSpace{Y}{\rho}$ にも孤立点はない．{$x\in X$ を固定し，$\mathcal I_x=\{(E,L)\in\SubspacePairs{F}\mid x\in E\}$ とおく．$(X,Y)\in\mathcal I_x$ なのでこの族は空ではない．
\begin{equation}\label{eq:marks-at-point}
 E_x=\bigcap_{(E,L)\in\mathcal I_x}E,\qquad
 L_x=\bigcap_{(E,L)\in\mathcal I_x}L
\end{equation}
と定める．\NamedRef{補題}{lem:dcd-intersections}より $(E_x,L_x)\in\SubspacePairs{F}$ である．以下，$(E,L)=(E_x,L_x)$ とおく．}$E$ は $x$ を含み，$x\in H$ である任意の $(H,K)\in\SubspacePairs{F}$ に対して $E\subseteq H$ を満たす．{背理法で $E=\{x\}$ を示す．$E$ は二点以上を含むと仮定する．まず $\MetricSpace{E}{d_E}$ が連結なら，}$\RestrictionTo{F}{\CompactHyperspace(E)}$ と指定点 $x$ に\NamedRef{命題}{lem:proper-rectangle}を適用すると，$x\in H\subsetneq E$ となる $(H,K)\in\SubspacePairs{F}$ が得られ，最小性に反する．

$\MetricSpace{E}{d_E}$ が非連結なら，互いに素な非空コンパクト集合 $E_0,E_1$ により $E=E_0\sqcup E_1$，$x\in E_0$ と書ける．$\tau=d(E_0,E_1)>0$，$s=\tau/8$，$r=\tau/2$ とし，$N_X=\setclosed{E}{s}{d}$，$N_Y=\setclosed{L}{s}{\rho}$ とおく．$F$ は閉近傍を保つので，\NamedRef{系}{cor:pure-closed-neighborhood}より
\[
 F(\CompactHyperspace(N_X))
 =\setclosed{\CompactHyperspace(L)}{s}{\HausdorffDistance{\rho}}
 =\CompactHyperspace(N_Y)
\]
である．$N_X=\setclosed{E_0}{s}{d}\cup\setclosed{E_1}{s}{d}$ であり，二つの閉近傍の間の距離は $\tau-2s$ 以上で $r$ より大きい．従って $D=\OpenChainComponent{x}{r}{d_{N_X}}$ とおけば $E\cap D\subseteq E_0$ である．

$z\in N_X$ に対し $E$ 内の最近点 $e$ を取る．$d(z,e)\le s<r$ であり，任意の $v\in\yoopenball{e}{s}{d}$ は $N_X$ に属し，$d(e,v)<s<r$ を満たす．従って $(z,e,v)$ は $\MetricSpace{N_X}{d_{N_X}}$ の開 $r$-連鎖であり，$\yoopenball{e}{s}{d}\subseteq\OpenChainComponent{z}{r}{d_{N_X}}$ である．$\MetricSpace{X}{d}$ に孤立点がないので，この開球は無限である．同じ議論を $\MetricSpace{Y}{\rho}$ と $L$ に適用すると，$\MetricSpace{N_X}{d_{N_X}}$ と $\MetricSpace{N_Y}{\rho_{N_Y}}$ の開 $r$-連鎖成分は全て無限である．$\OpenChainComponents{N_Y}{r}{\rho_{N_Y}}$ の元を $\{C_j\}_{j\in J}$ と重複なく列挙する．$D=\OpenChainComponent{x}{r}{d_{N_X}}$ だから，$\CompactHyperspace(D)$ は $\Kmetric{N_X}{d_{N_X}}$ の開 $r$-連鎖成分である．等長同型写像 $\RestrictionTo{F}{\CompactHyperspace(N_X)}\colon\Kmetric{N_X}{d_{N_X}}\to\Kmetric{N_Y}{\rho_{N_Y}}$ はこれを終域の開 $r$-連鎖成分に写す．この像に\NamedRef{命題}{lem:chain-support}を用いると，ある非空な $S\subseteq J$ に対し
\[
 \begin{gathered}F(\CompactHyperspace(D))=\{A\in\CompactHyperspace(N_Y)\mid \ChainSupport{A}{r}{\rho_{N_Y}}=S\},\\
 \Kmetric{D}{d_D\wedge r}\isometric
 \IndexedMaxProduct_{j\in S}\Kmetric{C_j}{\rho_{C_j}\wedge r}\end{gathered}
\]
が成り立つ．
\NamedRef{定理}{prop:indecomposable}より $S=\{j\}$ である．第一式より $(D,C_j)\in\SubspacePairs{F}$ である．この組と $(E,L)$ に\eqref{eq:mark-intersections}を用いると，$(E\cap D,L\cap C_j)\in\SubspacePairs{F}$ を得る．$x\in E\cap D\subseteq E_0\subsetneq E$ となり，この場合も最小性に反する．

{どちらの場合も矛盾を得たので，$E=\{x\}$ である．}$\CompactHyperspace(L)=\{F(\{x\})\}$ なので $L$ は一点で，$F(\{x\})=L$ となる．これで $F(\SingletonEmbedding{d}(X))\subseteq\SingletonEmbedding{\rho}(Y)$ を得た．$\MetricSpace{Y}{\rho}$ にも孤立点がないので $F^{-1}$ に同じ包含を適用でき，逆包含が従う．\end{proof}

\subsection{連結成分の像と冪空間の閉球}\label{sec:components}

孤立点があると，一つの単点集合の像に複数の点が含まれ得る．そこで，非空コンパクト距離空間 $\MetricSpace{X}{d}$ と $A\in\CompactHyperspace(X)$，$r>0$，$t\ge0$ に対し，$\xi=\BallData{A}{r}{t}{d}$ とおく．冪空間の閉 $t$-球に交わる開 $r$-連鎖成分について，一点からなる成分の個数 $\SingletonHitCount{\xi}$ と，切断距離で最大の等長型を持つ成分の個数 $\LargestTypeHitCount{\xi}$ を比較する（\NamedRef{命題}{lem:ball-support-counts}）．この比較から，冪空間の等長同型写像 $F\colon\Kmetric{X}{d}\to\Kmetric{Y}{\rho}$ と $\MetricSpace{X}{d}$ の非自明な連結成分 $C$ に対し，$F(\CompactHyperspace(C))$ を $\MetricSpace{Y}{\rho}$ の連結成分と有限個の孤立点で記述する（\NamedRef{命題}{prop:component-singletons}）．次に，$F$ がある閉球を部分冪空間の上に写すと仮定し，もとの閉球が部分冪空間であることと
それが単点集合を含むことが同値であると示す（\NamedRef{命題}{lem:unmarked-full-ball}）．この条件を用いて，非孤立点 $x$ に対する $F(\{x\})$ の直径を，その像に属する点の分離距離で表す（\NamedRef{命題}{prop:nonisolated-singleton-diameter}）．

中心 $A$，連鎖の尺度 $r$，半径 $t$ に対し，冪空間の閉球に交わる成分全体を
\[
 \BallHitComponents{\xi}
 =\{P\in\OpenChainComponents{\CompactHyperspace(X)}{r}{\HausdorffDistance{d}}
       \mid P\cap\yoclosedball{A}{t}{\HausdorffDistance{d}}\ne\EmptySet\}
\]
と書く．各 $P\in\BallHitComponents{\xi}$ について $\CutComponentType{d}{r}{P}=\IsometryClass{P}{\RestrictionTo{(\HausdorffDistance{d}\wedge r)}{P^2}}$ とおく．$\SingletonHitCount{\xi}$ は $\Card(P)=1$ を満たす $P\in\BallHitComponents{\xi}$ の個数である．{等長埋め込み}の順序 $\preceq$ に関して $\{\CutComponentType{d}{r}{P}\mid P\in\BallHitComponents{\xi}\}$ が最大元を持つとき，それを $\LargestBallType{\xi}$ と書き，$\CutComponentType{d}{r}{P}=\LargestBallType{\xi}$ を満たす $P\in\BallHitComponents{\xi}$ の個数を $\LargestTypeHitCount{\xi}$ とする．

$\MetricSpace{X}{d}$ の開 $r$-連鎖成分のうち，$\setclosed{A}{t}{d}$ に交わるものを考える．二点以上を持つ成分の族と，一点成分 $\{u\}$ をなす点 $u$ の集合を，それぞれ
\[
 \begin{aligned}
 \BallLargeComponents{\xi}&=\{C\in\OpenChainComponents{X}{r}{d}\mid
          \Card(C)\ge2,\ C\cap\setclosed{A}{t}{d}\ne\EmptySet\},\\
 \BallSingletonPoints{\xi}&=\setclosed{A}{t}{d}\cap\IsolationLayer{r}(X,d)
 \end{aligned}
\]
と書く．ここで $\OpenChainComponent{u}{r}{d}=\{u\}$ と $\IsolationRadius{d}(u)\ge r$ は分離距離の定義より同値である．$\BallLargeComponents{\xi}$ に属する成分の和集合を $\BallLargeUnion{\xi}=\bigcup_{C\in\BallLargeComponents{\xi}}C$ とおく．

\Needspace{9\baselineskip}
\begin{proposition}[開連鎖成分が閉球に交わる条件]\label{lem:ball-hit-criterion}

$J\subseteq\BallLargeComponents{\xi}$ と $L\subseteq\BallSingletonPoints{\xi}$ を取り，少なくとも一方は非空とする．各開 $r$-連鎖成分をそれ自身で添字付ける．$H\in\CompactHyperspace(X)$ のうち
\[
 \ChainSupport{H}{r}{d}=J\cup\{\{u\}\mid u\in L\}
\]
を満たすもの全体を $\BallSupportComponent{d}{r}{J}{L}$ とする．
この開 $r$-連鎖成分と，$A$ を中心とする冪空間の閉 $t$-球について
\begin{equation}\label{eq:cover-support}
 \BallSupportComponent{d}{r}{J}{L}\cap\yoclosedball{A}{t}{\HausdorffDistance{d}}\ne\EmptySet
 \quad\Longleftrightarrow\quad
 A\subseteq\setclosed{L\cup\bigcup_{C\in J}C}{t}{d}
\end{equation}
が成り立つ．
\end{proposition}

\begin{proof}

$V=L\cup\bigcup_{C\in J}C$ とおく．$H\in\BallSupportComponent{d}{r}{J}{L}$ が $\HausdorffDistance{d}(A,H)\le t$ を満たすならば，$H\subseteq V$ より $A\subseteq\setclosed{H}{t}{d}\subseteq\setclosed{V}{t}{d}$ である．逆に $A\subseteq\setclosed{V}{t}{d}$ とする．$V$ は有限個の開閉成分の和集合なのでコンパクトであり，$\max_{a\in A}d(a,V)\le t$ である．{\NamedRef{系}{cor:largest-approximation}}を $E=V$ として適用すると，$\HausdorffDistance{d}(A,H)\le t$ を満たす $H\in\CompactHyperspace(V)$ のうち，包含に関する最大元は $H=V\cap\setclosed{A}{t}{d}$ である．$V$ に含めた各成分は $\setclosed{A}{t}{d}$ に交わるので，$H\in\BallSupportComponent{d}{r}{J}{L}$ である．\end{proof}

\eqref{eq:cover-support}の右辺で $J=\EmptySet$ としたときと $J=\BallLargeComponents{\xi}$ としたときに選べる $L$ の族を，それぞれ
\begin{equation}\label{eq:ball-cover-families}
 \begin{aligned}
 \BallCoverChoices{\xi}
   &=\{L\subseteq\BallSingletonPoints{\xi}\mid A\subseteq\setclosed{L}{t}{d}\},\\
 \AugmentedBallCoverChoices{\xi}
   &=\{L\subseteq\BallSingletonPoints{\xi}\mid A\subseteq\setclosed{L\cup\BallLargeUnion{\xi}}{t}{d}\}
 \end{aligned}
\end{equation}
と定める．
二点以上を持つ開 $r$-連鎖成分に属する $A$ の点の集合を $\BallLargePart{\xi}=A\cap\BallLargeUnion{\xi}=A\setminus\BallSingletonPoints{\xi}$ と書く．また，一点成分をなす $A$ の点のうち，$\BallLargeUnion{\xi}$ までの距離が $t$ を超えるもの全体を
\[
 \BallRequiredPoints{\xi}=A\setminus\setclosed{\BallLargeUnion{\xi}}{t}{d}
 =\{s\in A\cap\BallSingletonPoints{\xi}\mid d(s,\BallLargeUnion{\xi})>t\}
\]
とおく．

\begin{proposition}[閉球に交わる一点成分と最大の等長型を持つ成分]\label{lem:ball-support-counts}

非空コンパクト距離空間 $\MetricSpace{X}{d}$，$A\in\CompactHyperspace(X)$ および $r>0$，$t\ge0$ に対し，$\xi=\BallData{A}{r}{t}{d}$ とし，$P_*=\BallSupportComponent{d}{r}{\BallLargeComponents{\xi}}{\BallSingletonPoints{\xi}}$ とおく．このとき $\{\CutComponentType{d}{r}{P}\mid P\in\BallHitComponents{\xi}\}$ は最大元 $\LargestBallType{\xi}=\CutComponentType{d}{r}{P_*}$ を持ち，\eqref{eq:ball-cover-families}の二つの族について
\[
 \begin{aligned}
 \{P\in\BallHitComponents{\xi}\mid\Card(P)=1\}
    &=\{\BallSupportComponent{d}{r}{\EmptySet}{L}\mid L\in\BallCoverChoices{\xi}\},\\
 \{P\in\BallHitComponents{\xi}\mid\CutComponentType{d}{r}{P}=\LargestBallType{\xi}\}
    &=\{\BallSupportComponent{d}{r}{\BallLargeComponents{\xi}}{L}\mid L\in\AugmentedBallCoverChoices{\xi}\}
 \end{aligned}
\]
が成り立つ．従って $\SingletonHitCount{\xi}=\Card(\BallCoverChoices{\xi})$ および $\LargestTypeHitCount{\xi}=\Card(\AugmentedBallCoverChoices{\xi})$ である．{}
\end{proposition}

\begin{proof}

$A$ は非空で $A\subseteq\BallSingletonPoints{\xi}\cup\BallLargeUnion{\xi}$ であるから，$\BallLargeComponents{\xi}$ と $\BallSingletonPoints{\xi}$ の少なくとも一方は非空である．従って $P_*$ が定まり，\eqref{eq:cover-support}より $P_*\in\BallHitComponents{\xi}$ である．冪空間の閉 $t$-球の各元は $\setclosed{A}{t}{d}$ に含まれる．ゆえに，この閉球に交わる各成分は一意な組 $(J,L)$ の定める $\BallSupportComponent{d}{r}{J}{L}$ である．\NamedRef{命題}{lem:chain-support}より，各 $u\in L$ に対応する座標は一点であり，切断距離での型は $J$ のみによって定まる．$J=\EmptySet$ なら成分は一点であり，$J\ne\EmptySet$ なら最大積 $\IndexedMaxProduct_{C\in J}\Kmetric{C}{d_C\wedge r}$ は二点以上を持つ．従って\eqref{eq:cover-support}より一点成分はちょうど $L\in\BallCoverChoices{\xi}$ に対する $\BallSupportComponent{d}{r}{\EmptySet}{L}$ である．$J\subsetneq\BallLargeComponents{\xi}$ のとき，残りの因子の積は二点以上を持つので，\NamedRef{命題}{lem:product-order}より $\CutComponentType{d}{r}{\BallSupportComponent{d}{r}{J}{L}}\prec\CutComponentType{d}{r}{P_*}$ となる．$J=\BallLargeComponents{\xi}$ のときは $P_*$ と同じ型を持ち，\eqref{eq:cover-support}の条件は $L\in\AugmentedBallCoverChoices{\xi}$ に等しい．特に $\BallLargeComponents{\xi}=\EmptySet$ なら，閉球に交わる全ての成分が一点型を持ち，$\BallLargeUnion{\xi}=\EmptySet$ より $\AugmentedBallCoverChoices{\xi}=\BallCoverChoices{\xi}$ である．各族の異なる $L$ は異なる成分を指定するので，二つの個数の式を得る．

{以上の対応を具体的に書くと，$\BallCoverChoices{\xi}$ 上では $L\mapsto\BallSupportComponent{d}{r}{\EmptySet}{L}$ が，$\AugmentedBallCoverChoices{\xi}$ 上では $L\mapsto\BallSupportComponent{d}{r}{\BallLargeComponents{\xi}}{L}$ が，それぞれ求める全単射である．}\end{proof}{

\begin{corollary}[{単点集合を中心とする閉球に交わる成分の個数}]\label{cor:singleton-ball-counts}

非空コンパクト距離空間 $\MetricSpace{X}{d}$ と $x\in X$，$r>0$，$t\ge0$ を取る．$\xi=\BallData{\{x\}}{r}{t}{d}$，$j=\Card(\BallSingletonPoints{\xi})$ とおくと，
\[
 \SingletonHitCount{\xi}=2^j-1,\qquad
 \LargestTypeHitCount{\xi}=
 \begin{cases}
  2^j   & \text{$\BallLargeComponents{\xi}\ne\EmptySet$ のとき},\\
  2^j-1 & \text{$\BallLargeComponents{\xi}=\EmptySet$ のとき}
 \end{cases}
\]
となる．
\end{corollary}
\begin{proof}

\NamedRef{命題}{lem:ball-support-counts}で $A=\{x\}$ とする．各 $u\in\BallSingletonPoints{\xi}$ は $d(x,u)\le t$ を満たすので，$\BallCoverChoices{\xi}$ は $\BallSingletonPoints{\xi}$ の空でない部分集合全体である．$\AugmentedBallCoverChoices{\xi}$ はこれらを全て含み，さらに $\EmptySet$ を含むのは $d(x,\BallLargeUnion{\xi})\le t$ のときである．これは $\BallLargeComponents{\xi}\ne\EmptySet$ と同値であるから，二つの個数の式を得る．\end{proof}}

{
\begin{corollary}[閉球の半径が連鎖の尺度より小さい場合]\label{cor:short-ball-counts}

非空コンパクト距離空間 $\MetricSpace{X}{d}$，$A\in\CompactHyperspace(X)$，$r>0$ および $0\le t<r$ に対し，$\xi=\BallData{A}{r}{t}{d}$ とおく．このとき $\LargestTypeHitCount{\xi}=1$ であり，
\[
 \SingletonHitCount{\xi}=1\quad\Longleftrightarrow\quad
 \min_{u\in A}\IsolationRadius{d}(u)\ge r
\]
が成り立つ．
\end{corollary}
\begin{proof}[{\NamedRef{系}{cor:short-ball-counts}の証明}]

各 $H\in\yoclosedball{A}{t}{\HausdorffDistance{d}}$ について $\HausdorffDistance{d}(A,H)\le t<r$ なので，この閉球は $A$ の開 $r$-連鎖成分に含まれる．従ってその成分のみが最大の型を持つ．それが一点からなる条件は $\IsolationRadius{\HausdorffDistance{d}}(A)\ge r$ であるから，\NamedRef{補題}{lem:isolation-chain}と\NamedRef{命題}{lem:isolation}より結論を得る．\end{proof}}

{
\begin{example}[一点成分だけに交わる閉球]\label{ex:two-point-counts}

$X=\{u,v\}$，$d(u,v)=2$ とする距離空間 $\MetricSpace{X}{d}$ で $A=\{u\}$，$r=t=1$ とおく．$\xi=\BallData{A}{r}{t}{d}$ とすると，$\SingletonHitCount{\xi}=\LargestTypeHitCount{\xi}=1$ である．
\end{example}
\begin{proof}[{\NamedRef{例}{ex:two-point-counts}の証明}]

$\yoclosedball{u}{1}{d}=\{u\}$ であり，$\{u\}$ は開 $1$-連鎖成分である．従って $\BallLargeComponents{\xi}=\EmptySet$，$\BallSingletonPoints{\xi}=\{u\}$ であり，\NamedRef{系}{cor:singleton-ball-counts}を $j=1$ として用いればよい．\end{proof}}

{
\begin{example}[最大の型を持つ二つの成分]\label{ex:three-point-counts}

$X=\{x,u,v\}$，$d(u,v)=1$，$d(x,u)=d(x,v)=2$ とする距離空間 $\MetricSpace{X}{d}$ で $A=\{x\}$，$r=t=2$ とおく．$\xi=\BallData{A}{r}{t}{d}$ とすると，$\SingletonHitCount{\xi}=1$，$\LargestTypeHitCount{\xi}=2$ である．
\end{example}
\begin{proof}[{\NamedRef{例}{ex:three-point-counts}の証明}]

開 $2$-連鎖成分を $C_0=\{x\}$，$C_1=\{u,v\}$ と書く．$\yoclosedball{x}{2}{d}=X$ より，$x$ 自身は一点成分に属するが，$\BallLargeComponents{\xi}=\{C_1\}$ である．冪空間でも中心 $\{x\}$ の閉 $2$-球は $\CompactHyperspace(X)$ 全体である．支持 $\ChainSupport{H}{2}{d}$ が $\{0\}$，$\{1\}$，$\{0,1\}$ である三つの開 $2$-連鎖成分は，順に $1,3,3$ 個の元 $H$ を持つ．二つの三点成分は一点因子の有無だけが異なるので，\NamedRef{命題}{lem:chain-support}により切断距離で等長である．これらが最大の型を持ち，残る一成分は一点である．\end{proof}}

\begin{lemma}[二つの被覆条件を満たす選択の個数の差]\label{lem:ball-support-gap}

$\xi=\BallData{A}{r}{t}{d}$ を\NamedRef{命題}{lem:ball-support-counts}のように取る．もしも $\BallLargePart{\xi}\ne\EmptySet$ ならば，\eqref{eq:ball-cover-families}で定めた二つの族について，$\BallCoverChoices{\xi}\subseteq\AugmentedBallCoverChoices{\xi}$ かつ $\BallRequiredPoints{\xi}\in\AugmentedBallCoverChoices{\xi}\setminus\BallCoverChoices{\xi}$ である．もしも $\Card(\AugmentedBallCoverChoices{\xi})-\Card(\BallCoverChoices{\xi})=1$ ならば，任意の $s\in \BallSingletonPoints{\xi}\setminus \BallRequiredPoints{\xi}$ について $\BallLargePart{\xi}\subseteq\yoclosedball{s}{t}{d}$ であり，任意の相異なる $u,v\in \BallRequiredPoints{\xi}$ について $d(u,v)>t$ である．
\end{lemma}

\begin{proof}

$\setclosed{L}{t}{d}\subseteq \setclosed{L\cup \BallLargeUnion{\xi}}{t}{d}$ から $\BallCoverChoices{\xi}\subseteq\AugmentedBallCoverChoices{\xi}$ である．定義より $A\setminus \BallRequiredPoints{\xi}\subseteq \setclosed{\BallLargeUnion{\xi}}{t}{d}$，一方 $\BallLargePart{\xi}\subseteq \BallLargeUnion{\xi}$ であり，全ての $m\in \BallRequiredPoints{\xi}$ で $d(m,\BallLargeUnion{\xi})>t$ だから $\BallLargePart{\xi}\cap \setclosed{\BallRequiredPoints{\xi}}{t}{d}=\EmptySet$ である．$\BallLargePart{\xi}\ne\EmptySet$ より $\BallRequiredPoints{\xi}\in\AugmentedBallCoverChoices{\xi}\setminus\BallCoverChoices{\xi}$ となる．差が一なら $\AugmentedBallCoverChoices{\xi}\setminus\BallCoverChoices{\xi}=\{\BallRequiredPoints{\xi}\}$ である．$s\in \BallSingletonPoints{\xi}\setminus \BallRequiredPoints{\xi}$ では $\BallRequiredPoints{\xi}\cup\{s\}\in\AugmentedBallCoverChoices{\xi}$ より $\BallRequiredPoints{\xi}\cup\{s\}\in\BallCoverChoices{\xi}$ となり，$\BallLargePart{\xi}\subseteq\yoclosedball{s}{t}{d}$ となる．{最後の距離の主張を背理法で示す．相異なる }$u,v\in \BallRequiredPoints{\xi}$ が $d(u,v)\le t$ を満たすと仮定し，$L=\BallRequiredPoints{\xi}\setminus\{u\}$ とおく．$v\in L$ より $\BallRequiredPoints{\xi}\subseteq\setclosed{L}{t}{d}$ なので，$L\cup \BallLargeUnion{\xi}$ は $A$ を距離 $t$ 以内で覆う．一方，$L\subseteq \BallRequiredPoints{\xi}$ より $L$ だけでは $\BallLargePart{\xi}$ を覆えない．従って $L\in\AugmentedBallCoverChoices{\xi}\setminus\BallCoverChoices{\xi}$ であるが，$u\in \BallRequiredPoints{\xi}\setminus L$ より $L\ne \BallRequiredPoints{\xi}$ であり，$\AugmentedBallCoverChoices{\xi}\setminus\BallCoverChoices{\xi}=\{\BallRequiredPoints{\xi}\}$ に矛盾する．\end{proof}

\begin{lemma}[被覆の選択数が二のべきとなる条件]\label{lem:ball-binary-count}

$\xi=\BallData{A}{r}{t}{d}$ を\NamedRef{命題}{lem:ball-support-counts}のように取り，$\BallLargePart{\xi}\ne\EmptySet$ とする．$D=\BallSingletonPoints{\xi}\setminus\BallRequiredPoints{\xi}$ とおく．{もしも\eqref{eq:ball-cover-families}の二つの族が $\Card(\AugmentedBallCoverChoices{\xi})-\Card(\BallCoverChoices{\xi})=1$ を満たすならば，次の三条件は同値である．第一に，$\Card(\AugmentedBallCoverChoices{\xi})$ が $2$ のべきである．第二に，$D\cap\setclosed{\BallRequiredPoints{\xi}}{t}{d}=\EmptySet$ である．第三に，
\[
 \AugmentedBallCoverChoices{\xi}
   =\{L\subseteq\BallSingletonPoints{\xi}\mid\BallRequiredPoints{\xi}\subseteq L\}
\]
が成り立つ．}
\end{lemma}

\begin{proof}

この証明では $M=\BallRequiredPoints{\xi}$ と略記する．$D_1=D\cap\setclosed{M}{t}{d}$ とおく．$R\subseteq D$ を固定し，$L\cap D=R$ を満たす $L\subseteq\BallSingletonPoints{\xi}$ を考える．\NamedRef{補題}{lem:ball-support-gap}より相異なる $M$ の点は互いを覆えず，$\BallLargeUnion{\xi}$ は $M$ のどの点も覆わない．従って
\[
 L\in\AugmentedBallCoverChoices{\xi}\quad\Longleftrightarrow\quad M\setminus \setclosed{R}{t}{d}\subseteq L
\]
が成り立つ．この $R$ に対応する $L$ の選び方は $2^{\Card(M\cap \setclosed{R}{t}{d})}$ 通りであり，$D\setminus D_1$ の選択はこの指数に影響しない．従って
\[
 \Card(\AugmentedBallCoverChoices{\xi})=2^{\Card(D\setminus D_1)}\sum_{R\subseteq D_1}2^{\Card(M\cap \setclosed{R}{t}{d})}
\]
となる．
$R=\EmptySet$ の項は $1$ で，非空な $R$ の項は偶数である．従ってこの和は奇数である．{第一の条件を仮定すると}和は $1$ となり，$D_1=\EmptySet$ {を得る．これが第二の条件である．第二の条件の下では}全ての $R\subseteq D$ で $M\cap\setclosed{R}{t}{d}=\EmptySet$ であり，上の同値から $L\in\AugmentedBallCoverChoices{\xi}$ と $M\subseteq L$ は同値である．{従って第三の条件が成り立つ．最後に，第三の条件 }$\AugmentedBallCoverChoices{\xi}=\{L\subseteq \BallSingletonPoints{\xi}\mid M\subseteq L\}$ なら $\Card(\AugmentedBallCoverChoices{\xi})=2^{\Card(D)}$ である．\end{proof}

\Needspace{8\baselineskip}
\begin{corollary}\label{cor:ball-forced-points}

$\xi=\BallData{A}{r}{t}{d}$ を\NamedRef{命題}{lem:ball-support-counts}のように取り，$\BallLargePart{\xi}\ne\EmptySet$ とする．もしも $\Card(\AugmentedBallCoverChoices{\xi})-\Card(\BallCoverChoices{\xi})=1$ で，$\Card(\AugmentedBallCoverChoices{\xi})$ が $2$ のべきであり，$r\le t$ ならば，
\[
 \BallRequiredPoints{\xi}=\{u\in A\mid \IsolationRadius{d}(u)>t\},\qquad
 \BallSingletonPoints{\xi}\setminus \BallRequiredPoints{\xi}\subseteq\bigcap_{x\in A\setminus \BallRequiredPoints{\xi}}\yoclosedball{x}{t}{d}
\]
が成り立つ．
\end{corollary}

\begin{proof}

$D=\BallSingletonPoints{\xi}\setminus \BallRequiredPoints{\xi}$ とする．\NamedRef{補題}{lem:ball-binary-count}より $D\cap \setclosed{\BallRequiredPoints{\xi}}{t}{d}=\EmptySet$ である．{\NamedRef{補題}{lem:ball-support-gap}と $\BallRequiredPoints{\xi}$ の定義より，$m\in \BallRequiredPoints{\xi}$ は}他の $\BallRequiredPoints{\xi}$ の点とも $\BallLargeUnion{\xi}$ とも距離が $t$ を超える．$m\in A$ なので，もしも $u\ne m$，$d(u,m)\le t$ ならば $u$ の成分は $\setclosed{A}{t}{d}$ に交わり，$u\in(\BallSingletonPoints{\xi}\setminus\{m\})\cup \BallLargeUnion{\xi}$ となって矛盾する．コンパクト性と $m$ の孤立性より $\IsolationRadius{d}(m)>t$ である．逆に $\IsolationRadius{d}(m)>t\ge r$，$m\in A$ なら $\{m\}$ は一点成分で $d(m,\BallLargeUnion{\xi})>t$ である．これで第一式を得る．$s\in D$ について $\BallRequiredPoints{\xi}\cup\{s\}\in\BallCoverChoices{\xi}$ であり，$\setclosed{\BallRequiredPoints{\xi}}{t}{d}=\BallRequiredPoints{\xi}$ だから $A\setminus \BallRequiredPoints{\xi}\subseteq\yoclosedball{s}{t}{d}$ となる．対称性より第二式が従う．\end{proof}

\begin{proposition}[連結成分の冪空間の像]\label{prop:component-singletons}

非空コンパクト距離空間 $\MetricSpace{X}{d},\MetricSpace{Y}{\rho}$ の冪空間の間に等長同型写像 $F\colon\Kmetric{X}{d}\to\Kmetric{Y}{\rho}$ があるとする．{もしも $C$ が} $\MetricSpace{X}{d}$ の非自明連結成分ならば，$\MetricSpace{Y}{\rho}$ {の非自明な連結成分 $D$，$D$ の外にある孤立点からなる有限集合 $T$ および $b>0$ が存在して，}
\[
 F(\CompactHyperspace(C))=\{L\cup T\mid L\in\CompactHyperspace(D)\},\qquad
 \{F(\{x\})\mid x\in C\}=\{\{y\}\cup T\mid y\in D\}
\]
{となり，}$H\mapsto F(H)\setminus T$ は $\Kmetric{C}{d_C\wedge b}$ から $\Kmetric{D}{\rho_D\wedge b}$ への等長同型写像である．
\end{proposition}

\begin{proof}

$\mathcal D=\{2^{-n}\mid n\in\Nzero\}$ とおく．各 $r\in\mathcal D$ に対し，$C$ を含む $\MetricSpace{X}{d}$ の開 $r$-連鎖成分を $C(r)$ とする．\NamedRef{命題}{lem:chain-support}より $\CompactHyperspace(C(r))$ の像は支持を指定した一成分で，切断距離では $\Kmetric{C(r)}{d_{C(r)}\wedge r}$ と等長である．$C(r)$ は無限なので，\NamedRef{定理}{prop:indecomposable}より像の支持には非一点成分 $D(r)$ が一つだけあり，それは無限である．その支持に属する一点成分の和集合を $T(r)$ と書けば
\[
 F(\CompactHyperspace(C(r)))=\{L\cup T(r)\mid L\in\CompactHyperspace(D(r))\}
\]
である．この像を $\mathcal A(r)$ と書く．$D(r)$ は二点以上を持つので $\bigcap_{H\in\mathcal A(r)}H=T(r)$，$\bigcup_{H\in\mathcal A(r)}H=D(r)\cup T(r)$ である．$s,r\in\mathcal D$，$s<r$ なら $C(s)\subseteq C(r)$ より $\mathcal A(s)\subseteq\mathcal A(r)$ となる．従って $T(r)\subseteq T(s)$，$D(s)\cup T(s)\subseteq D(r)\cup T(r)$ を得る．$D(s)$ を含む開 $r$-連鎖成分は二点以上を持つので，$D(s)\subseteq D(r)$，$T(s)\setminus T(r)\subseteq D(r)$ である．

$D=\bigcap_{r\in\mathcal D}D(r)$，$T=\bigcup_{r\in\mathcal D}T(r)$ とする．非空コンパクト集合 $D(r)$ は減少するので $D\ne\EmptySet$ である．$z\in D$ を取ると $D(r)=\OpenChainComponent{z}{r}{\rho}$ であり，\NamedRef{系}{lem:chain-intersection}より $D=C_Y(z)$ となる．$D\cap T=\EmptySet$ である．各 $r\in\mathcal D$ について $T\setminus T(r)\subseteq D(r)$ であり，$T(r)$ は有限，$D(r)$ は閉なので，$T$ の集積点は全て $D$ に入る．また，
\[
 \bigcap_{r\in\mathcal D}\bigl(D(r)\cup T(r)\bigr)=D\cup T
\]
が成り立つ．実際，左辺の点が $T$ の外にあれば，全ての $D(r)$ に属する．逆に $D\subseteq D(r)$ かつ $T\setminus T(r)\subseteq D(r)$ より，$D\cup T$ は各 $D(r)\cup T(r)$ に含まれる．\NamedRef{系}{lem:chain-intersection}より $\bigcap_{r\in\mathcal D}C(r)=C$ であり，$F$ の単射性から $F(\CompactHyperspace(C))=\bigcap_{r\in\mathcal D}\mathcal A(r)$ である．従って
\begin{equation}\label{eq:component-intersection}
 F(\CompactHyperspace(C))=\{H\in\CompactHyperspace(D\cup T)\mid T\subseteq H,\ H\cap D\ne\EmptySet\}
\end{equation}
を得る．実際，全ての $\mathcal A(r)$ に属する $H$ は $T\subseteq H\subseteq D\cup T$ を満たし，非空コンパクト集合 $H\cap D(r)$ の減少列の共通部分 $H\cap D$ も非空である．逆に右辺の $H$ は各 $r$ について $T(r)\subseteq H\subseteq D(r)\cup T(r)$ かつ $H\cap D(r)\ne\EmptySet$ を満たすので，$\mathcal A(r)$ に属する．

{$T$ が有限であることを背理法で示す．$T$ が無限であると仮定する．$\MetricSpace{Y}{\rho}$ のコンパクト性と上で確かめた集積点の性質により，互いに異なる $T$ の点の列 $\{s_k\}_{k\in\Nzero}$ と $z\in D$ を $\rho(s_k,z)\to0$ となるように取れる．}$x\in C$，$A=F(\{x\})$ とし，$t_k=\rho(s_k,z)>0$ とおく．各 $k$ に対し，$T=\bigcup_{q\in\mathcal D}T(q)$ より $s_k\in T(q_k)$ となる $q_k\in\mathcal D$ を取り，
$r_k<\min\{q_k,t_k\}$ となる $r_k\in\mathcal D$ を選ぶ．$T(q_k)\subseteq T(r_k)$ より $s_k\in T(r_k)$ である．
この尺度 $r_k$ で $\xi_{X,k}=\BallData{\{x\}}{r_k}{t_k}{d}$，$\xi_{Y,k}=\BallData{A}{r_k}{t_k}{\rho}$，$j_k=\Card(\BallSingletonPoints{\xi_{X,k}})$ とおく．$x\in C(r_k)$ で $C(r_k)$ は無限なので，$C(r_k)\in\BallLargeComponents{\xi_{X,k}}$ である．また，$A\cap D(r_k)\ne\EmptySet$ で $D(r_k)$ は無限なので，$\BallLargePart{\xi_{Y,k}}\ne\EmptySet$ である．$P\mapsto F(P)$ は $\BallHitComponents{\xi_{X,k}}$ から $\BallHitComponents{\xi_{Y,k}}$ への全単射で，各成分の切断距離での等長型を保つ．従って{\NamedRef{系}{cor:singleton-ball-counts}を中心} $\{x\}$ に適用すると
\[
 \SingletonHitCount{\xi_{Y,k}}=\SingletonHitCount{\xi_{X,k}}=2^{j_k}-1,\qquad
 \LargestTypeHitCount{\xi_{Y,k}}=\LargestTypeHitCount{\xi_{X,k}}=2^{j_k}
\]
を得る．
{従って\NamedRef{命題}{lem:ball-support-counts}より }$\Card(\AugmentedBallCoverChoices{\xi_{Y,k}})-\Card(\BallCoverChoices{\xi_{Y,k}})=1$ である．$s_k\in T(r_k)\subseteq A$ は一点成分をなし，$z\in D(r_k)$ より $\rho(s_k,D(r_k))\le t_k$ だから，$s_k\in\BallSingletonPoints{\xi_{Y,k}}\setminus\BallRequiredPoints{\xi_{Y,k}}$ である．\NamedRef{補題}{lem:ball-support-gap}より
\[
 A\cap D\subseteq A\cap D(r_k)\subseteq\yoclosedball{s_k}{t_k}{\rho}
\]
が成り立つ．
ここで $y\in A\cap D$ を任意に固定する．この包含は全ての $k$ で成り立つので， $\rho(y,z)\le\rho(y,s_k)+\rho(s_k,z)\le2t_k\to0$ である．$A\cap D\ne\EmptySet$ より $A\cap D=\{z\}$ となる．\eqref{eq:component-intersection}より $F(\{x\})=T\cup\{z\}$ が全ての $x\in C$ で成り立ち，単射性に反する．

ゆえに $T$ は有限で，\eqref{eq:component-intersection}の右辺は $\{L\cup T\mid L\in\CompactHyperspace(D)\}$ である．左辺は二元以上を含むので $D$ は非自明である．$0<b<\rho(D,T)$ とし，$T=\EmptySet$ なら任意の $b>0$ を取る．{$L,B\in\CompactHyperspace(D)$ に対し，$T$ と $D$ の間の距離が $b$ より大きいので，
\[
 \HausdorffDistance{\rho}(L\cup T,B\cup T)\wedge b
 =\HausdorffDistance{\rho_D}(L,B)\wedge b
\]
である．実際，$u\in L$ について $\rho(u,B\cup T)\wedge b=\rho(u,B)\wedge b$ であり，$B$ の各点についても同様である．\eqref{eq:component-intersection}より，$T$ を除く操作の逆は $L\mapsto L\cup T$ である．従って}
\[
 \Phi\colon\Kmetric{C}{d_C\wedge b}\to\Kmetric{D}{\rho_D\wedge b},\qquad
 \Phi(H)=F(H)\setminus T
\]
が等長同型写像となる．$\MetricSpace{C}{d_C\wedge b}$ と $\MetricSpace{D}{\rho_D\wedge b}$ はともに非自明な連結距離空間なので孤立点を持たず，\NamedRef{命題}{prop:no-isolates}より $\Phi$ は単点集合族を単点集合族へ全射に移す．\end{proof}

{
\begin{example}[単点集合の像に共通する孤立点]\label{ex:fixed-isolated-point}

区間 $C=[0,1]$ にユークリッド距離 $d_C=\EuclideanMetric$ を入れ，一点 $p\notin C$ を取る．距離空間 $\MetricSpace{X}{d}$ を $X=C\cup\{p\}$，$\RestrictionTo{d}{C^2}=d_C$，全ての $x\in C$ に対して $d(p,x)=2$ と定める．$\Kmetric{X}{d}$ 上で $\{p\}$ を固定し，各 $L\in\CompactHyperspace(C)$ と $L\cup\{p\}$ を交換する写像を $F$ とする．この $F$ は等長同型写像であり，\NamedRef{命題}{prop:component-singletons}で $D=C$，$T=\{p\}$ となる．
\end{example}
\begin{proof}[{\NamedRef{例}{ex:fixed-isolated-point}の証明}]

$\diam(C,d_C)=1$ かつ $d(p,C)=2$ なので，任意の $L,B\in\CompactHyperspace(C)$ に対して
\[
 \HausdorffDistance{d}(L\cup\{p\},B\cup\{p\})=\HausdorffDistance{d_C}(L,B),\qquad
 \HausdorffDistance{d}(L,B\cup\{p\})=2
\]
が成り立つ．$\{p\}$ から他の全ての元までの距離も $2$ なので，$F$ は距離を保つ．また，$F\circ F$ は恒等写像であり，任意の $x\in C$ について $F(\{x\})=\{x,p\}$ である．\end{proof}}

\begin{proposition}[共通近傍点を持つ閉球]\label{lem:unmarked-full-ball}

非空コンパクト距離空間 $\MetricSpace{X}{d},\MetricSpace{Y}{\rho}$，等長同型写像 $F\colon\Kmetric{X}{d}\to\Kmetric{Y}{\rho}$，$B\in\CompactHyperspace(X)$，$U\in\CompactHyperspace(Y)$ と $t\ge0$ を取る．$Q=\yoclosedball{B}{t}{\HausdorffDistance{d}}$ {とおく．}
{もしも $F(Q)=\CompactHyperspace(U)$ ならば，}$Q$ が部分冪空間であることと，それが単点集合を含むことは同値である．
後者は，ある $v\in X$ について $B\subseteq\yoclosedball{v}{t}{d}$ が成り立つことと同値である．
{この仮定の下で同値な二条件が成り立つとき，}全ての $b\in B$ について
\[
 \yoclosedball{b}{t}{d}=\setclosed{B}{t}{d},\qquad
 \yoclosedball{B}{t}{\HausdorffDistance{d}}=\CompactHyperspace(\setclosed{B}{t}{d})
\]
となる．
\end{proposition}

\begin{proof}

非空な部分冪空間は単点集合を含む．逆に，$\{v\}\in Q$ と仮定する．
Hausdorff距離の定義より，$\{v\}\in Q$ であることと $B\subseteq\yoclosedball{v}{t}{d}$ であることは同値である．
$r>0$ を固定し，$\setclosed{B}{t}{d}$ に交わる $\MetricSpace{X}{d}$ の開 $r$-連鎖成分の数を $n_X(r)$，$U$ に交わる $\MetricSpace{Y}{\rho}$ の開 $r$-連鎖成分の数を $n_Y(r)$ とする．前者の $n_X(r)$ 個のうち $v$ の成分を含むどの選択も，$B$ の閉 $t$-球に交わる冪空間の成分を与える（\NamedRef{命題}{lem:ball-hit-criterion}）．$Y$ 側では，$\CompactHyperspace(U)$ の各元が交わる成分は後者の $n_Y(r)$ 個の空でない部分族をなす．
逆に，そのような部分族 $\mathcal S$ を指定し，各 $C\in\mathcal S$ から $y_C\in C\cap U$ を一つずつ取ると，
有限集合 $\{y_C\mid C\in\mathcal S\}$ は $\CompactHyperspace(U)$ に属し，ちょうど $\mathcal S$ の元に交わる．
\NamedRef{命題}{lem:chain-support}より，二つのコンパクト集合が冪空間の同じ成分に属することと支持が等しいことは同値である．
従って，$\CompactHyperspace(U)$ に交わる冪空間の成分とこれらの空でない部分族は一対一に対応する．仮定より $F$ は $\yoclosedball{B}{t}{\HausdorffDistance{d}}$ と $\CompactHyperspace(U)$ を対応させ，開 $r$-連鎖成分を保つので
\[
 2^{n_X(r)-1}\le 2^{n_Y(r)}-1\le 2^{n_X(r)}-1
\]
となる．従って $n_Y(r)=n_X(r)$ であり，$X$ 側でも全ての非空な選択が現れる．特に $\setclosed{B}{t}{d}$ に交わるどの成分を一つ選んでも，それだけを支持とする元が $B$ の閉 $t$-球に属する．

$z\in\setclosed{B}{t}{d}$，$C=C_X(z)$ とする．$k\in\Nzero$ に対し $\mathcal L_k=\yoclosedball{B}{t}{\HausdorffDistance{d}}\cap\CompactHyperspace(\OpenChainComponent{z}{2^{-k}}{d})$ とおく．上の結論より $\{\mathcal L_k\}_{k\in\Nzero}$ は非空コンパクト集合の減少列である．従って\NamedRef{系}{lem:chain-intersection}より
\[
 \mathcal L=\bigcap_{k\in\Nzero}\mathcal L_k=\CompactHyperspace(C)\cap\yoclosedball{B}{t}{\HausdorffDistance{d}}\ne\EmptySet
\]
となる．
{$H\in\mathcal L$ と $w\in C\cap\setclosed{B}{t}{d}$ を取ると，$\HausdorffDistance{d}(B,H\cup\{w\})\le t$ なので $H\cup\{w\}\in\mathcal L$ である．逆に各 $H\in\mathcal L$ は $C\cap\setclosed{B}{t}{d}$ に含まれる．従って}$\bigcup\mathcal L=C\cap\setclosed{B}{t}{d}$ である．$L_0=\{w\in C\mid \{w\}\in\mathcal L\}$ {とおく．任意の $H\in\CompactHyperspace(L_0)$ に対し，$H\subseteq C\cap\setclosed{B}{t}{d}$ であり，各 $w\in H$ について $B\subseteq\yoclosedball{w}{t}{d}$ である．従って $\HausdorffDistance{d}(B,H)\le t$ となり，$\CompactHyperspace(L_0)\subseteq\mathcal L$ を得る．}$C$ が一点なら $\mathcal L\ne\EmptySet$ より $\CompactHyperspace(L_0)=\mathcal L$ である．

$C$ が非自明なときは，\NamedRef{命題}{prop:component-singletons}の $D,T,b$ と等長同型写像 $\Phi(H)=F(H)\setminus T$ を取る．$F(\mathcal L)=F(\CompactHyperspace(C))\cap\CompactHyperspace(U)\ne\EmptySet$ より $T\subseteq U$ であり，$\Phi(\mathcal L)=\CompactHyperspace(D\cap U)$ を得る．$\Phi$ と $\Phi^{-1}$ は単点集合を単点集合に移すので，各 $w\in L_0$ について $\Phi(\{w\})=\{\phi(w)\}$ と定めると，$\phi\colon\MetricSpace{L_0}{d_{L_0}\wedge b}\to\MetricSpace{D\cap U}{\rho_{D\cap U}\wedge b}$ は等長同型写像である．そこで $h=\RestrictionTo{(\HausdorffDistance{d}\wedge b)}{\mathcal L^2}$ とおき，$\mathcal L$ の各元に $\Phi$ を，次いで $\phi^{-1}$ をその各点に施すと，
\[
 J\colon\MetricSpace{\mathcal L}{h}\to\MetricSpace{\mathcal L}{h},
 \qquad J(H)=\{\phi^{-1}(y)\mid y\in\Phi(H)\}
\]
は像が $\CompactHyperspace(L_0)\subseteq\mathcal L$ である{等長自己埋め込み}となる．{$\MetricSpace{\mathcal L}{h}$ はコンパクトであるから}，Freudenthal--Hurewiczの\NamedRef{定理}{cit:compact-isometry}より $J$ は全射である．従って $\CompactHyperspace(L_0)=\mathcal L$ を得る．

$z\in\bigcup\mathcal L=L_0$ より $B\subseteq\yoclosedball{z}{t}{d}$ である．各 $z\in\setclosed{B}{t}{d}$ でこれが成り立つので
\[
 \bigcap_{b\in B}\yoclosedball{b}{t}{d}
   =\setclosed{B}{t}{d}=\bigcup_{b\in B}\yoclosedball{b}{t}{d}
\]
を得る．
従って各 $b$ の閉球は $\setclosed{B}{t}{d}$ に等しく，\NamedRef{命題}{lem:pure-ball-criterion}が冪空間の閉球の式を与える．\end{proof}

\begin{proposition}[非孤立点における単点集合の像の直径]\label{prop:nonisolated-singleton-diameter}

非空コンパクト距離空間 $\MetricSpace{X}{d},\MetricSpace{Y}{\rho}$ と等長同型写像 $F\colon\Kmetric{X}{d}\to\Kmetric{Y}{\rho}$ を取る．もしも $x\in X$ が $\MetricSpace{X}{d}$ の非孤立点ならば，$A=F(\{x\})$ の直径について
\[
 \diam(A,\rho_A)=\max_{y\in A}\IsolationRadius{\rho}(y)
\]
が成り立つ．
\end{proposition}

\begin{proof}

$\MetricSpace{X}{d}$ が非孤立点 $x$ を持つので，両冪空間は二点以上を持ち，$\Card(Y)\ge2$ である．$\IsolationRadius{\rho}$ は連続であり，$A$ は非空コンパクトなので $\beta=\max_{y\in A}\IsolationRadius{\rho}(y)$ とおける．\NamedRef{命題}{lem:isolation}と $F$ の等長性より
\[
 \min_{y\in A}\IsolationRadius{\rho}(y)
 =\IsolationRadius{\HausdorffDistance{\rho}}(A)
 =\IsolationRadius{\HausdorffDistance{d}}(\{x\})=\IsolationRadius{d}(x)=0
\]
である．この最小値を取る $y_1\in A$ は $\MetricSpace{Y}{\rho}$ の非孤立点である．

まず $\beta=0$ とする．$A$ の各点は非孤立点である．$r>0$ を固定し，$C_r=\OpenChainComponent{x}{r}{d}$，$\mathcal S_r=\{D\in\OpenChainComponents{Y}{r}{\rho}\mid D\cap A\ne\EmptySet\}$ とおく．$F(\CompactHyperspace(C_r))$ は $\Kmetric{Y}{\rho}$ において $A=F(\{x\})$ を含む開 $r$-連鎖成分である．従って\NamedRef{命題}{lem:chain-support}より
\[
 \Kmetric{C_r}{d_{C_r}\wedge r}\isometric
 \IndexedMaxProduct_{D\in\mathcal S_r}\Kmetric{D}{\rho_D\wedge r}
\]
が成り立つ．$x$ は非孤立点で $C_r$ は $x$ の開近傍だから，$C_r$ は無限である．従って\NamedRef{定理}{prop:indecomposable}より，$\mathcal S_r$ のうち二点以上を持つ成分は高々一つである．一方，$y_1\in A$ は非孤立点なので $\OpenChainComponent{y_1}{r}{\rho}$ はそのような成分である．$A$ の他の各点も非孤立点なので同じ成分に属する．これが全ての $r>0$ で成り立つから，\NamedRef{系}{lem:chain-intersection}より
\[
 A\subseteq\bigcap_{n\in\Nzero}\OpenChainComponent{y_1}{2^{-n}}{\rho}=C_Y(y_1)
\]
となる．$D=C_Y(y_1)$ が一点なら $A=\{y_1\}$ である．$D$ が二点以上を持つときは\NamedRef{命題}{prop:component-singletons}を $F^{-1}$ と $D$ に用いる．$\MetricSpace{X}{d}$ のある連結成分 $C$ と有限集合 $T\subseteq X\setminus C$ について $F^{-1}(A)=\{x\}=L\cup T$ となる $L\in\CompactHyperspace(C)$ がある．$L\ne\EmptySet$ かつ $L\cap T=\EmptySet$ より $L=\{x\}$，$T=\EmptySet$ である．\NamedRef{命題}{prop:component-singletons}の単点集合の像に関する等式より，ある $y\in D$ について $F^{-1}(\{y\})=\{x\}$ となり，$A=\{y\}$ を得る．従って $\diam(A,\rho_A)=0$ である．

次に $\beta>0$ とする．$\IsolationRadius{\rho}(y_0)=\beta$ となる $y_0\in A$ と $0<r<\beta$ を取り，$\xi_X=\BallData{\{x\}}{r}{\beta}{d}$，$\xi_Y=\BallData{A}{r}{\beta}{\rho}$，$j=\Card(\BallSingletonPoints{\xi_X})$ とおく．$x,y_1$ は非孤立点なので，$\OpenChainComponent{x}{r}{d}\in\BallLargeComponents{\xi_X}$ かつ $y_1\in\BallLargePart{\xi_Y}$ である．$F$ は両閉球に交わる開 $r$-連鎖成分を一対一に対応させ，切断距離での等長型を保つ．\NamedRef{命題}{lem:ball-support-counts}{を中心 $A$ に，\NamedRef{系}{cor:singleton-ball-counts}を単点中心 $\{x\}$ に適用すると，}
\[
 \begin{aligned}
 \Card(\BallCoverChoices{\xi_Y})
   &=\SingletonHitCount{\xi_Y}=\SingletonHitCount{\xi_X}=2^j-1,\\
 \Card(\AugmentedBallCoverChoices{\xi_Y})
   &=\LargestTypeHitCount{\xi_Y}=\LargestTypeHitCount{\xi_X}=2^j
 \end{aligned}
\]
となる．差が $1$ で第二式の値は $2$ のべきなので，\NamedRef{系}{cor:ball-forced-points}より $\BallRequiredPoints{\xi_Y}=\{v\in A\mid \IsolationRadius{\rho}(v)>\beta\}=\EmptySet$ である．$y_0\in\BallSingletonPoints{\xi_Y}$ だから，同じ系の第二式より $A\subseteq\yoclosedball{y_0}{\beta}{\rho}$ を得る．

$F^{-1}(\yoclosedball{A}{\beta}{\HausdorffDistance{\rho}})=\CompactHyperspace(\yoclosedball{x}{\beta}{d})$ だから，\NamedRef{命題}{lem:unmarked-full-ball}を $F^{-1}$ に用いると，全ての $v\in A$ で $A\subseteq\setclosed{A}{\beta}{\rho}=\yoclosedball{v}{\beta}{\rho}$ となる．一方，$\IsolationRadius{\rho}(y_1)=0<\beta$ より $y_1\ne y_0$ である．従って $\beta=\IsolationRadius{\rho}(y_0)\le\rho(y_0,y_1)\le\diam(A,\rho_A)\le\beta$ を得る．\end{proof}

\section{閉対応の構成と定理\ref*{thm:reconstruction}の証明}\label{sec:cloud}

本節で\NamedRef{定理}{thm:reconstruction}を証明する．各 $\eps>0$ について閉対応 $\ApproximateCorrespondence{\eps}\subseteq X\times Y$ を作り，その任意の二点 $(x,y),(z,w)$ に対して $\abs{d(x,z)-\rho(y,w)}\le\eps$ を得る．この一つの対応を，任意の $(E,L)\in\SubspacePairs{F}$ について，$E\times L$ への制限が $E$ と $L$ の両方に全射となるように選ぶ．$\eps=2^{-n}$ として一つの収束部分列を取ると，そのHausdorff極限は全ての組を同時に保つ等長同型写像のグラフになる．

\subsection{閉球を共有する点の関係と閉対応の構成}

冪空間の点 $F(\{x\})$ と $\{y\}$ が全ての半径 $t\ge a$ で同じ閉球を持つ点対 $(x,y)$ を集めて，閉関係 $\BallAgreementRelation{a}{F}\subseteq X\times Y$ を作る．単点集合の像の直径からこの関係の両射影像を判定する．各 $\eps>0$ に対して尺度 $a\ge\eps$ を適切に選ぶと，両射影像の補集合は有限個の孤立点からなる．$a>\eps$ の場合には，二点以上を含む開 $a$-連鎖成分に，分離距離が $\eps$ を超える点の個数についての帰納仮定を用いる．射影像の外に残る点には第\ref{sec:finite}節の有限距離空間の復元を用いる．こうして両座標射影が全射である閉対応 $\ApproximateCorrespondence{\eps}$ を構成する（\NamedRef{命題}{prop:cloud-relation}）．

距離空間 $\MetricSpace{X}{d}$ と $a>0$ を取る．$u,v\in X$ が，全ての $w\in X$ に対して
\begin{equation}\label{eq:cloud-profile}
 \max\{a,d(u,w)\}=\max\{a,d(v,w)\}
\end{equation}
を満たすとき $u\EqualBallRelation{d}{a}v$ {と書く．このとき $u,v$ は尺度 $a$ 以上で\emph{閉球を共有する}という．$x\in X$} に対して $\EqualBallClass{x}{d}{a}=\{u\in X\mid u\EqualBallRelation{d}{a}x\}$ とおく．

以下，$\MetricSpace{X}{d},\MetricSpace{Y}{\rho}$ を非空コンパクト距離空間とし，$a>0$ を固定する．等長同型写像 $F\colon\Kmetric{X}{d}\to\Kmetric{Y}{\rho}$ に対し，上の関係を冪空間 $\Kmetric{Y}{\rho}$ に適用して
\[
 \BallAgreementRelation{a}{F}=\{(x,y)\in X\times Y\mid F(\{x\})\EqualBallRelation{\HausdorffDistance{\rho}}{a}\{y\}\}
\]
とおく．その第1射影像と第2射影像をそれぞれ
\[
 \AgreementProjection{1}{F}{a}=\CoordinateProjection_1(\BallAgreementRelation{a}{F})\subseteq X,\qquad
 \AgreementProjection{2}{F}{a}=\CoordinateProjection_2(\BallAgreementRelation{a}{F})\subseteq Y
\]
と書く．

\begin{lemma}[閉球による同値関係の特徴付け]\label{lem:cloud-profile}

{距離空間 $\MetricSpace{X}{d}$ と $a>0$ を取る．このとき} $\EqualBallRelation{d}{a}$ は閉同値関係であり，$u\EqualBallRelation{d}{a}v$ となるのは，全ての $t\ge a$ について $\yoclosedball{u}{t}{d}=\yoclosedball{v}{t}{d}$ となるときである．{}
\end{lemma}

\begin{proof}

$\varphi_u(w)=\max\{a,d(u,w)\}$ とおく．$u\EqualBallRelation{d}{a}v$ は $\varphi_u=\varphi_v$ という同値関係で，各 $w$ に対する閉集合 $\{(u,v)\mid\varphi_u(w)=\varphi_v(w)\}$ の交わりである．$t\ge a$ では $\varphi_u(w)\le t\iff w\in\yoclosedball{u}{t}{d}$ で，これらの $t$ の下限は $\varphi_u(w)$ である．よって全ての $t\ge a$ での閉球の一致と函数の一致は同値である．{}\end{proof}{

\begin{lemma}[{閉関係と逆写像}]\label{lem:closed-agreement}

非空コンパクト距離空間 $\MetricSpace{X}{d},\MetricSpace{Y}{\rho}$ と等長同型写像 $F\colon\Kmetric{X}{d}\to\Kmetric{Y}{\rho}$ を取り，$a>0$ とする．このとき $\BallAgreementRelation{a}{F}$ は $\MetricSpace{X\times Y}{d\bp\rho}$ 上の閉集合であり，その逆関係と第2射影の像は
\[
 \BallAgreementRelation{a}{F}^{-1}=\BallAgreementRelation{a}{F^{-1}},
 \qquad
 \AgreementProjection{2}{F}{a}=\AgreementProjection{1}{F^{-1}}{a}
\]
を満たす．
\end{lemma}
\begin{proof}

$h=\HausdorffDistance{\rho}$ とし，$\Psi(x,y)=(F(\{x\}),\{y\})$ とおく．$\Psi$ は連続であり，
\[
 \BallAgreementRelation{a}{F}
 =\Psi^{-1}\bigl(\{(A,B)\in\CompactHyperspace(Y)^2\mid A\EqualBallRelation{h}{a} B\}\bigr)
\]
であるから，\NamedRef{補題}{lem:cloud-profile}よりこの関係は閉である．さらに，$F^{-1}$ は等長同型写像なので，$F(\{x\})\EqualBallRelation{h}{a}\{y\}$ であることは $F^{-1}(\{y\})\EqualBallRelation{\HausdorffDistance{d}}{a}\{x\}$ と同値である．従って $\BallAgreementRelation{a}{F}^{-1}=\BallAgreementRelation{a}{F^{-1}}$ であり，$\AgreementProjection{2}{F}{a}=\AgreementProjection{1}{F^{-1}}{a}$ となる．\end{proof}}

{
\begin{example}[二つの射影像が異なる場合]\label{ex:different-projections}

$X=\{u,v\}$，$d(u,v)=1$ とする二点距離空間 $\MetricSpace{X}{d}$ を取る．$\Kmetric{X}{d}$ 上で $\{u\}\mapsto\{v\}\mapsto X\mapsto\{u\}$ と巡回させる写像 $G$ は等長同型写像であり，$0<a<1$ のとき $\AgreementProjection{1}{G}{a}=\{u\}$，$\AgreementProjection{2}{G}{a}=\{v\}$ である．
\end{example}
\begin{proof}[{\NamedRef{例}{ex:different-projections}の証明}]

冪空間の相異なる二点間の距離は全て $1$ なので，$G$ は距離を保つ．$0<a<1$ では各閉 $a$-球は一点からなる．従って $(x,y)\in\BallAgreementRelation{a}{G}$ となるのは $G(\{x\})=\{y\}$ のときであり，$\BallAgreementRelation{a}{G}=\{(u,v)\}$ となる．\end{proof}}

\begin{lemma}[同値類と閉球の部分冪空間の像]\label{lem:cloud-ball-marks}

{もしも $(x,y)\in \BallAgreementRelation{a}{F}$ ならば，}同値類の組と任意の $t\ge a$ に対する閉球の組について
\begin{equation}\label{eq:cloud-ball-marks}
 \bigl(\EqualBallClass{x}{d}{a},\EqualBallClass{y}{\rho}{a}\bigr)\in\SubspacePairs{F},\qquad
 \bigl(\yoclosedball{x}{t}{d},\yoclosedball{y}{t}{\rho}\bigr)\in\SubspacePairs{F}
\end{equation}
が成り立つ．

\end{lemma}

\begin{proof}

任意の $t\ge a$ について $\yoclosedball{\{x\}}{t}{\HausdorffDistance{d}}=\CompactHyperspace(\yoclosedball{x}{t}{d})$ である．$A\in\CompactHyperspace(X)$ を取る．\eqref{eq:pure-ball-criterion}を関係 $\ThresholdRelation{t}{d}$ に適用すると，$A$ の閉 $t$-球がこれに等しいのは，$\yoclosedball{u}{t}{d}=\yoclosedball{x}{t}{d}$ が全ての $u\in A$ で成り立つときである．\NamedRef{補題}{lem:cloud-profile}より，この条件が全ての $t\ge a$ で成り立つことは，各 $u\in A$ が $u\EqualBallRelation{d}{a}x$ を満たすことと同値である．従って
\[
 \EqualBallClass{\{x\}}{\HausdorffDistance{d}}{a}=\{A\in\CompactHyperspace(X)\mid A\subseteq\EqualBallClass{x}{d}{a}\}=\CompactHyperspace(\EqualBallClass{x}{d}{a})
\]
を得る．$F(\{x\})\EqualBallRelation{\HausdorffDistance{\rho}}{a}\{y\}$ だから，任意の $t\ge a$ について
\[
 \begin{aligned}
 F\bigl(\yoclosedball{\{x\}}{t}{\HausdorffDistance{d}}\bigr)
 &=\yoclosedball{F(\{x\})}{t}{\HausdorffDistance{\rho}}\\
 &=\yoclosedball{\{y\}}{t}{\HausdorffDistance{\rho}}
 \end{aligned}
\]
が成り立つ．また，等長同型写像 $F$ は $\{x\}$ の同値類を $\{y\}$ の同値類の上に写す．以上の二つの表示を代入すれば\eqref{eq:cloud-ball-marks}となる．\end{proof}

\begin{corollary}[同値類の直積]\label{cor:cloud-class-product}
もしも $(x,y)\in\BallAgreementRelation{a}{F}$ ならば，
\[
 \EqualBallClass{x}{d}{a}\times\EqualBallClass{y}{\rho}{a}
 \subseteq\BallAgreementRelation{a}{F}
\]
が成り立つ．
\end{corollary}
\begin{proof}
$u\in\EqualBallClass{x}{d}{a}$ と $v\in\EqualBallClass{y}{\rho}{a}$ を取る．
\NamedRef{補題}{lem:cloud-ball-marks}により $F(\{u\})\in\CompactHyperspace(\EqualBallClass{y}{\rho}{a})$ である．この類の各点は，半径 $t\ge a$ の閉球が $y$ の閉球と一致する．\eqref{eq:pure-ball-criterion}を各 $t\ge a$ で使うと，
\[
 \yoclosedball{F(\{u\})}{t}{\HausdorffDistance{\rho}}
 =\CompactHyperspace(\yoclosedball{y}{t}{\rho})
 =\yoclosedball{\{v\}}{t}{\HausdorffDistance{\rho}}
\]
を得る．従って定義により $(u,v)\in\BallAgreementRelation{a}{F}$ である．
\end{proof}

\begin{proposition}[単点集合の像の直径と閉球を共有する点]\label{lem:cloud-balls}

$x\in X$ とし，$A=F(\{x\})$ とおく．$x\in\AgreementProjection{1}{F}{a}$ であること，$A$ が $\MetricSpace{Y}{\rho}$ のある閉 $a$-球に含まれること，および $\diam(A,\rho_A)\le a$ {であることは同値である．これらの条件が成り立つとき，}任意の $v\in A$ に対し
\[
 \RelationImage{\BallAgreementRelation{a}{F}}{\{x\}}=\EqualBallClass{v}{\rho}{a}
\]
が成り立つ．
\end{proposition}

\begin{proof}

$h=\HausdorffDistance{\rho}$ とおく．$(x,y)\in \BallAgreementRelation{a}{F}$ なら，{\eqref{eq:cloud-profile}に $u=A$，$v=\{y\}$，$w=A$ と代入すると，$\max\{a,h(A,\{y\})\}=\max\{a,h(A,A)\}=a$ となるので，} $h(A,\{y\})\le a$ を得る．従って $A\subseteq\yoclosedball{y}{a}{\rho}$ である．次に，ある $z\in Y$ で $A\subseteq\yoclosedball{z}{a}{\rho}$ とする．各 $t\ge a$ について，$A\subseteq\yoclosedball{z}{t}{\rho}$ かつ $F^{-1}(\yoclosedball{A}{t}{h})=\CompactHyperspace(\yoclosedball{x}{t}{d})$ である．従って\NamedRef{命題}{lem:unmarked-full-ball}を $F^{-1}$ に適用すると，全ての $v\in A$ と $t\ge a$ に対し
\[
 \yoclosedball{A}{t}{h}
 =\CompactHyperspace(\yoclosedball{v}{t}{\rho})
 =\yoclosedball{\{v\}}{t}{h}
\]
となる．特に $t=a$ で $A$ は右辺に属するので，全ての $v\in A$ で $A\subseteq\yoclosedball{v}{a}{\rho}$ であり，$\diam(A,\rho_A)\le a$ を得る．また\NamedRef{補題}{lem:cloud-profile}より全ての $v\in A$ について $(x,v)\in \BallAgreementRelation{a}{F}$ となり，$x\in\AgreementProjection{1}{F}{a}$ である．逆に $\diam(A,\rho_A)\le a$ なら任意の $v\in A$ で $A\subseteq\yoclosedball{v}{a}{\rho}$ である．以上で三条件の同値性が従う．

三条件が成り立つとし，$v\in A$ を固定する．$(x,v)\in \BallAgreementRelation{a}{F}$ なので，\NamedRef{系}{cor:cloud-class-product}より $\EqualBallClass{v}{\rho}{a}\subseteq\RelationImage{\BallAgreementRelation{a}{F}}{\{x\}}$ である．逆に $(x,y)\in \BallAgreementRelation{a}{F}$ なら推移律より $\{y\}\EqualBallRelation{h}{a}\{v\}$ である．全ての $w\in Y$ の単点集合 $\{w\}$ で\eqref{eq:cloud-profile}を評価すると $\max\{a,\rho(y,w)\}=\max\{a,\rho(v,w)\}$ となり，$y\in\EqualBallClass{v}{\rho}{a}$ を得る．\end{proof}

コンパクト距離空間 $\MetricSpace{Y}{\rho}$ における $A\in\CompactHyperspace(Y)$ の\emph{Chebyshev半径}は $\ChebyshevRadius{Y}(A)=\min_{z\in Y}\max_{w\in A}\rho(z,w)$ である．{この最小値を達成する点を $A$ の\emph{Chebyshev中心}と呼ぶ（Tsar'kov~\cite[第1節，236頁]{Tsarkov2018}）．

\begin{corollary}[単点集合の像のChebyshev中心]\label{cor:singleton-chebyshev}

非空コンパクト距離空間 $\MetricSpace{X}{d},\MetricSpace{Y}{\rho}$ と等長同型写像 $F\colon\Kmetric{X}{d}\to\Kmetric{Y}{\rho}$ を取る．任意の $x\in X$ に対し，$A=F(\{x\})$ とおくと，$\ChebyshevRadius{Y}(A)=\diam(A,\rho_A)$ であり，$A$ の各点は $A$ のChebyshev中心である．
\end{corollary}
\begin{proof}[{\NamedRef{系}{cor:singleton-chebyshev}の証明}]

$z\mapsto\max_{w\in A}\rho(z,w)$ は三角不等式により $1$-Lipschitzなので，コンパクトな $\MetricSpace{Y}{\rho}$ 上で最小値を取る．$A=F(\{x\})$ なので，\NamedRef{命題}{lem:cloud-balls}より，全ての $a>0$ について $\ChebyshevRadius{Y}(A)\le a$ と $\diam(A,\rho_A)\le a$ は同値である．従って両者は等しく，任意の $v\in A$ で
\[
 \ChebyshevRadius{Y}(A)\le\max_{w\in A}\rho(v,w)
 \le\diam(A,\rho_A)=\ChebyshevRadius{Y}(A)
\]
となる．従って $v$ は $A$ のChebyshev中心である．\end{proof}

\begin{example}[Chebyshev半径が直径より小さい集合]\label{ex:interval-chebyshev}

閉区間 $\MetricSpace{[0,2]}{\EuclideanMetric}$ の部分集合 $B=\{0,2\}$ に対して $\ChebyshevRadius{[0,2]}(B)=1<2=\diam(B,\EuclideanMetric)$ が成り立つ．
\end{example}
\begin{proof}[{\NamedRef{例}{ex:interval-chebyshev}の証明}]

各 $z\in[0,2]$ について $\max_{w\in B}\EuclideanMetric(z,w)=\max\{z,2-z\}\ge1$ であり，$z=1$ のとき等号が成り立つ．一方，$\EuclideanMetric(0,2)=2$ である．\end{proof}}

\begin{corollary}\label{cor:cloud-projection-balls}

もしも $x\in\AgreementProjection{1}{F}{a}$ ならば $\yoclosedball{x}{a}{d}\subseteq\AgreementProjection{1}{F}{a}$ である．同じく，もしも $y\in\AgreementProjection{2}{F}{a}$ ならば $\yoclosedball{y}{a}{\rho}\subseteq\AgreementProjection{2}{F}{a}$ である．
\end{corollary}

\begin{proof}

$(x,y)\in \BallAgreementRelation{a}{F}$ を取り，$u\in\yoclosedball{x}{a}{d}$ とする．\NamedRef{補題}{lem:cloud-ball-marks}により
\[
 F(\{u\})\in F(\CompactHyperspace(\yoclosedball{x}{a}{d}))
 =\CompactHyperspace(\yoclosedball{y}{a}{\rho})
\]
を得る．
\NamedRef{命題}{lem:cloud-balls}より $u\in \AgreementProjection{1}{F}{a}$ となる．{従って各 $x\in\AgreementProjection{1}{F}{a}$ について $\yoclosedball{x}{a}{d}\subseteq\AgreementProjection{1}{F}{a}$ である．\NamedRef{補題}{lem:closed-agreement}より $\AgreementProjection{2}{F}{a}=\AgreementProjection{1}{F^{-1}}{a}$ なので，$F^{-1}$ にこの包含を適用すれば第2射影についての結論を得る．}\end{proof}

\begin{corollary}\label{cor:cloud-projection-complement}

もしも $\MetricSpace{X}{d}$ の全ての孤立点の分離距離が $a$ 以下ならば，$X\setminus\AgreementProjection{1}{F}{a}$ と $Y\setminus\AgreementProjection{2}{F}{a}$ はともに有限個の孤立点からなる．
\end{corollary}

\begin{proof}

各 $b>a$ で $\IsolationLayer{b}(X,d)=\EmptySet$ だから，\NamedRef{系}{cor:isolation-count}より $\IsolationLayer{b}(Y,\rho)=\EmptySet$ である．従って両空間の全ての点で分離距離は $a$ 以下である．$\MetricSpace{X}{d}$ の非孤立点 $x$ と $A=F(\{x\})$ に対し，\NamedRef{命題}{prop:nonisolated-singleton-diameter}より $\diam(A,\rho_A)=\max_{v\in A}\IsolationRadius{\rho}(v)\le a$ であり，\NamedRef{命題}{lem:cloud-balls}より $x\in\AgreementProjection{1}{F}{a}$ となる．ゆえに $X\setminus\AgreementProjection{1}{F}{a}$ の各点は孤立点である．{\NamedRef{系}{cor:cloud-projection-balls}より，任意の $u\in\AgreementProjection{1}{F}{a}$ について $\yoopenball{u}{a}{d}\subseteq\AgreementProjection{1}{F}{a}$ である．従って $X\setminus\AgreementProjection{1}{F}{a}$ は閉集合であり，コンパクトなので，}その単点開集合による被覆は有限部分被覆を持つ．従って $X\setminus\AgreementProjection{1}{F}{a}$ は有限である．$F^{-1}$ に同じ議論を用いると $Y$ 側の結論も従う．\end{proof}

{
\begin{example}[射影像の補集合が無限となる場合]\label{ex:infinite-projection-complement}

\NamedRef{例}{ex:fixed-isolated-point}の等長同型写像 $F$ について，もしも $0<a<2$ ならば $X\setminus\AgreementProjection{1}{F}{a}=X\setminus\AgreementProjection{2}{F}{a}=[0,1]$ である．従って\NamedRef{系}{cor:cloud-projection-complement}の分離距離に関する仮定を外すと，射影像の補集合は無限になり得る．
\end{example}
\begin{proof}[{\NamedRef{例}{ex:infinite-projection-complement}の証明}]

$x\in[0,1]$ なら $F(\{x\})=\{x,p\}$ の直径は $2$ であり，$F(\{p\})=\{p\}$ の直径は $0$ である．従って\NamedRef{命題}{lem:cloud-balls}と $F^{-1}=F$ より，$0<a<\IsolationRadius{d}(p)=2$ では $\AgreementProjection{1}{F}{a}=\AgreementProjection{2}{F}{a}=\{p\}$ となり，両方の補集合が $[0,1]$ に等しい．$a\ge2$ では両射影像とも $X$ である．\end{proof}}

{
\begin{example}[射影像の補集合が空でない場合]\label{ex:missing-block}

\NamedRef{系}{cor:cloud-projection-complement}の仮定の下でも，射影像の補集合は空とは限らない．$X$ を互いに素な四つの集合 $B_0,B_1,B_2,B_3$ の和集合とし，その点数を順に $6,2,2,3$ とする．相異なる二点の距離を，同じ $B_i$ に属すれば $1$，他の場合は $2$ と定めた距離空間 $\MetricSpace{X}{d}$ を取る．このとき，ある等長同型写像 $F\colon\Kmetric{X}{d}\to\Kmetric{X}{d}$ について
\[
 X\setminus\AgreementProjection{1}{F}{1}
 =X\setminus\AgreementProjection{2}{F}{1}=B_0
\]
が成り立つ．
\end{example}
\begin{proof}[{\NamedRef{例}{ex:missing-block}の証明}]

四つの $B_i$ は開 $2$-連鎖成分である．この列挙に関する $A\in\CompactHyperspace(X)$ の支持は $\ChainSupport{A}{2}{d}=\{i\in\{0,1,2,3\}\mid A\cap B_i\ne\EmptySet\}$ である．相異なる $A,B\in\CompactHyperspace(X)$ のHausdorff距離は $\ChainSupport{A}{2}{d}=\ChainSupport{B}{2}{d}$ なら $1$，それ以外なら $2$ である．\NamedRef{例}{ex:three-factors}と同様に，$\ChainSupport{A}{2}{d}=\{0\}$ を満たす族と $\ChainSupport{A}{2}{d}=\{1,2,3\}$ を満たす族の元の個数は，いずれも $2^6-1=(2^2-1)^2(2^3-1)=63$ である．二族を順に $\mathcal P_0,\mathcal P_{123}$ とし，全単射 $\sigma\colon\mathcal P_0\to\mathcal P_{123}$ を一つ取る．
\[
 F(H)=
 \begin{cases}
 \sigma(H) & H\in\mathcal P_0,\\
 \sigma^{-1}(H) & H\in\mathcal P_{123},\\
 H & H\notin\mathcal P_0\cup\mathcal P_{123}
 \end{cases}
\]
と定めると，支持の一致と不一致が保たれるので，$\Kmetric{X}{d}$ の等長自己同型写像 $F$ を得る．全ての $x\in X$ で $\IsolationRadius{d}(x)=1$ なので，$a=1$ は\NamedRef{系}{cor:cloud-projection-complement}の仮定を満たす．各 $x\in B_0$ で $A=F(\{x\})$ は $B_1,B_2,B_3$ の全てに交わる．従って $\diam(A,d_A)=2$ であるが，$\max_{v\in A}\IsolationRadius{d}(v)=1$ である．これは\NamedRef{命題}{prop:nonisolated-singleton-diameter}で $x$ の非孤立性が必要となる例である．

この $A$ を中心とする閉球 $Q=\yoclosedball{A}{1}{\HausdorffDistance{d}}$ は，支持が $\{1,2,3\}$ である集合の全体に等しい．従って $F(Q)=\CompactHyperspace(B_0)$ である．$Q$ の各元は $B_1,B_2,B_3$ の全てに交わるので，$Q$ は単点集合を含まない．\NamedRef{命題}{lem:unmarked-full-ball}より，$Q$ 自身は部分冪空間ではない．
各 $i\in\{1,2,3\}$ と $x\in B_i$ については $F(\{x\})=\{x\}$ かつ $\EqualBallClass{x}{d}{1}=B_i$ だから，\NamedRef{命題}{lem:cloud-balls}より $\BallAgreementRelation{1}{F}=\bigcup_{i=1}^{3}(B_i\times B_i)$ となり，両方の射影像の補集合は $B_0$ に等しい．\end{proof}}

次の命題では，各 $\eps>0$ に対して一つの閉対応 $\ApproximateCorrespondence{\eps}\subseteq X\times Y$ を構成する．この対応を用いると，全ての $(E,L)\in\SubspacePairs{F}$ について，$\ApproximateCorrespondence{\eps}\cap(E\times L)$ の第1射影は $E$，第2射影は $L$ となる．

\begin{proposition}[射影条件を同時に満たす閉対応の構成]\label{prop:cloud-relation}

非空コンパクト距離空間 $\MetricSpace{X}{d},\MetricSpace{Y}{\rho}$ と等長同型写像 $F\colon\Kmetric{X}{d}\to\Kmetric{Y}{\rho}$ を取る．任意の $\eps>0$ に対して，次の二条件を満たす閉対応 $\ApproximateCorrespondence{\eps}\subseteq X\times Y$ が存在する．
任意の $(x,y),(z,w)\in\ApproximateCorrespondence{\eps}$ について
\begin{equation}\label{eq:cloud-distance}
 \max\{\eps,d(x,z)\}=\max\{\eps,\rho(y,w)\}
\end{equation}
が成り立つ．また，任意の $(E,L)\in\SubspacePairs{F}$ について
\begin{equation}\label{eq:cloud-projections}
 \CoordinateProjection_1\bigl(\ApproximateCorrespondence{\eps}\cap(E\times L)\bigr)=E,\qquad
 \CoordinateProjection_2\bigl(\ApproximateCorrespondence{\eps}\cap(E\times L)\bigr)=L
\end{equation}
が成り立つ．
\end{proposition}

\begin{proof}

$\eps>0$ を固定する．$X$ が一点なら $F$ の全単射性より $Y$ も一点なので，唯一の点対を取ればよい．以下 $X,Y$ は二点以上を持つとする．$J=\{z\in X\mid\IsolationRadius{d}(z)>\eps\}$ とおく．$J\subseteq\IsolationLayer{\eps}(X,d)$ なので，\NamedRef{系}{cor:isolation-count}より $J$ は有限である．{整数 $m=\Card(J)$ に関する強い帰納法で示す．帰納仮定は，同じ $\eps$ に対し，始域で分離距離が $\eps$ を超える点が $m$ 個未満である全ての場合の主張である．}$\IsolationRadius{d}$ はコンパクト距離空間 $\MetricSpace{X}{d}$ 上で連続なので，その最大値を用いて $a=\max\{\eps,\max_{z\in X}\IsolationRadius{d}(z)\}$ とおける．
$t\ge0$ に対し $\theta(t)=\max\{\eps,\min\{t,a\}\}$，$\psi(t)=\max\{a,t\}$ とおく．$a\ge\eps$ より
\begin{equation}\label{eq:threshold-split}
 \max\{\eps,t\}=\theta(t)+\psi(t)-a
\end{equation}
が成り立つ．開 $a$-連鎖成分を使って $\theta$ の値を合わせ，半径 $a$ 以上の閉球を使って $\psi$ の値を合わせる．

まず $\theta$ を保ち，全ての $(E,L)\in\SubspacePairs{F}$ について\eqref{eq:cloud-projections}の射影条件を満たす閉集合 $\ApproximateCorrespondence{\theta}$ を作る．$m=0$ なら $a=\eps$ なので $\theta$ は定値であり，$\ApproximateCorrespondence{\theta}=X\times Y$ と取れる．実際，$(E,L)\in\SubspacePairs{F}$ では $E,L$ は同時に空または同時に非空なので，$E\times L$ の両射影は $E,L$ である．次に $m>0$ の場合を考える．このとき $a>\eps$ である．$\mathcal I=\OpenChainComponents{X}{a}{d}$ とおき，\NamedRef{系}{cor:truncated-factors}の全単射 $\sigma\colon\mathcal I\to\OpenChainComponents{Y}{a}{\rho}$ を取る．各 $C\in\mathcal I$ に対して $D=\sigma(C)$ とおく．同じ系により，等長同型写像
$G_C\colon\Kmetric{C}{d_C\wedge a}\to\Kmetric{D}{\rho_{D}\wedge a}$ を一つ選んで，全ての $(E,L)\in\SubspacePairs{F}$ に対し
\[
 G_C\bigl(\CompactHyperspace(E\cap C)\bigr)=\CompactHyperspace(L\cap D)
\]
とできる．$\IsolationRadius{d}(u)=a$ となる $u\in J$ を一つ取る．全ての $v\in X\setminus\{u\}$ について $d(u,v)\ge a$ なので，$\OpenChainComponent{u}{a}{d}=\{u\}$ である．二点以上を含む成分 $C$ の各点 $z$ は，$C$ 内に距離 $a$ 未満の別の点を持ち，$C$ の外の全ての点から距離 $a$ 以上離れている．従って $\IsolationRadius{d_C\wedge a}(z)=\IsolationRadius{d}(z)$ であり，$u\in J\setminus C$ より
\[
 \Card\bigl(\{z\in C\mid \IsolationRadius{d_C\wedge a}(z)>\eps\}\bigr)
 =\Card(J\cap C)<m
\]
となる．そのような $C$ では $G_C$ に帰納仮定を適用し，切断距離について\eqref{eq:cloud-distance}を満たし，全ての $(H,K)\in\SubspacePairs{G_C}$ について\eqref{eq:cloud-projections}の射影条件を満たす閉対応 $\ApproximateCorrespondence{C}\subseteq C\times D$ を取る．$C$ が一点なら $D$ も一点なので，$\ApproximateCorrespondence{C}=C\times D$ とする．

$a>\eps$ の場合に各成分から得た $\ApproximateCorrespondence{\theta}=\bigcup_{C\in\mathcal I}\ApproximateCorrespondence{C}$ {は有限個の閉集合の和集合なので閉である．任意の $(x,y),(z,w)\in\ApproximateCorrespondence{\theta}$ を取る．}同じ成分の点対では帰納法から，異なる成分の点対では双方の距離が $a$ 以上であることから，$\theta(d(x,z))=\theta(\rho(y,w))$ を得る．各 $C\in\mathcal I$ と各 $(E,L)\in\SubspacePairs{F}$ について $(E\cap C,L\cap\sigma(C))\in\SubspacePairs{G_C}$ である．構成により
\[
 \begin{aligned}
 \CoordinateProjection_1\bigl(\ApproximateCorrespondence{\theta}\cap(E\times L)\bigr)
 &=\bigcup_{C\in\mathcal I}\CoordinateProjection_1\bigl(\ApproximateCorrespondence{C}\cap(E\times L)\bigr)
   =\bigcup_{C\in\mathcal I}(E\cap C)=E,\\
 \CoordinateProjection_2\bigl(\ApproximateCorrespondence{\theta}\cap(E\times L)\bigr)
 &=\bigcup_{C\in\mathcal I}(L\cap\sigma(C))=L
 \end{aligned}
\]
となる．第二行の最後の等号は，$C\in\mathcal I$ を動かしたとき，$\sigma(C)$ が $Y$ の分割をなすことによる．

$D_1=X\setminus\AgreementProjection{1}{F}{a}$，$D_2=Y\setminus\AgreementProjection{2}{F}{a}$ とする．全ての $z\in X$ で $\IsolationRadius{d}(z)\le a$ なので，\NamedRef{系}{cor:cloud-projection-complement}より $D_1,D_2$ はともに有限個の孤立点からなる．{そこで
\[
 b=\min\bigl(\{a\}\cup\{\IsolationRadius{d}(x)\mid x\in D_1\}
                     \cup\{\IsolationRadius{\rho}(y)\mid y\in D_2\}\bigr)
\]
とおく．これは空でない有限個の正数の最小値なので，$D_1,D_2$ の一方または両方が空でも $b>0$ である．この $b$ を用いて}
\[
 I_1=\IsolationLayer{b}(X,d)\supseteq D_1,\qquad
 I_2=\IsolationLayer{b}(Y,\rho)\supseteq D_2
\]
とおく．\NamedRef{系}{cor:isolation-count}より $\Card(I_1)=\Card(I_2)$ である．{\NamedRef{命題}{lem:isolation}と $F$ の等長性より
\[
 F(\CompactHyperspace(I_1))
 =F(\IsolationLayer{b}(\CompactHyperspace(X),\HausdorffDistance{d}))
 =\IsolationLayer{b}(\CompactHyperspace(Y),\HausdorffDistance{\rho})
 =\CompactHyperspace(I_2)
\]
なので，$(I_1,I_2)\in\SubspacePairs{F}$ である．}$I_1\ne\EmptySet$ の場合，制限写像 $F_I=\RestrictionTo{F}{\CompactHyperspace(I_1)}$ に\NamedRef{命題}{lem:finite-metric-marked}を適用すると，全ての $(H,K)\in\SubspacePairs{F_I}$ について $g(H)=K$ を満たす等長同型写像
\[
 g\colon\MetricSpace{I_1}{\RestrictionTo{d}{I_1^2}}
      \to\MetricSpace{I_2}{\RestrictionTo{\rho}{I_2^2}}
\]
を得る．$I_1=I_2=\EmptySet$ のときは $g$ を空写像とする．

任意の $(E,L)\in\SubspacePairs{F}$ に対し，$(I_1,I_2)\in\SubspacePairs{F}$ と\eqref{eq:mark-intersections}より
\[
 F(\CompactHyperspace(E\cap I_1))=\CompactHyperspace(L\cap I_2)
\]
である．$I_1\ne\EmptySet$ の場合には，この式を $F_I$ の定義域で読めば $g(E\cap I_1)=L\cap I_2$ を得る．$I_1=\EmptySet$ の場合も両辺は空集合である．特に各 $(x,y)\in \BallAgreementRelation{a}{F}$ について，\NamedRef{補題}{lem:cloud-ball-marks}より $g(I_1\cap\EqualBallClass{x}{d}{a})=I_2\cap\EqualBallClass{y}{\rho}{a}$ である．{\NamedRef{補題}{lem:cloud-ball-marks}により，各 $(x,y)\in\BallAgreementRelation{a}{F}$ に対し $\EqualBallClass{x}{d}{a}\times\EqualBallClass{y}{\rho}{a}\subseteq\BallAgreementRelation{a}{F}$ である．従って
\[
 \AgreementProjection{1}{F}{a}
 =\bigcup_{(x,y)\in\BallAgreementRelation{a}{F}}\EqualBallClass{x}{d}{a},\qquad
 \AgreementProjection{2}{F}{a}
 =\bigcup_{(x,y)\in\BallAgreementRelation{a}{F}}\EqualBallClass{y}{\rho}{a}
\]
となる．同値類について得た等式の両辺でこの和集合を取れば} $g(I_1\cap\AgreementProjection{1}{F}{a})=I_2\cap\AgreementProjection{2}{F}{a}$ となる．$g$ は全単射であるから，$I_2$ 内で補集合を取って $g(D_1)=g(I_1)\setminus g(I_1\cap\AgreementProjection{1}{F}{a})=D_2$ を得る．

求める集合を $\ApproximateCorrespondence{\eps}=(\ApproximateCorrespondence{\theta}\cap \BallAgreementRelation{a}{F})\cup\{(z,g(z))\mid z\in D_1\}$ とする．{\NamedRef{補題}{lem:closed-agreement}より} $\BallAgreementRelation{a}{F}$ は閉であり，第二項は有限なので $\ApproximateCorrespondence{\eps}$ は閉である．$(E,L)\in\SubspacePairs{F}$ と $x\in E\cap \AgreementProjection{1}{F}{a}$ を取る．$(x,y_0)\in \BallAgreementRelation{a}{F}$ を選べば，\NamedRef{補題}{lem:cloud-ball-marks}と\eqref{eq:mark-intersections}より $(E\cap\EqualBallClass{x}{d}{a},L\cap\EqualBallClass{y_0}{\rho}{a})\in\SubspacePairs{F}$ である．この組に対する $\ApproximateCorrespondence{\theta}$ の射影条件から，$y\in L\cap \EqualBallClass{y_0}{\rho}{a}$ で $(x,y)\in\ApproximateCorrespondence{\theta}$ となるものを得る．$\EqualBallClass{x}{d}{a}\times \EqualBallClass{y_0}{\rho}{a}\subseteq \BallAgreementRelation{a}{F}$ より $(x,y)\in\ApproximateCorrespondence{\eps}$ である．{

次に $y\in L\cap\AgreementProjection{2}{F}{a}$ を取る．$(x_0,y)\in\BallAgreementRelation{a}{F}$ となる $x_0\in X$ を選ぶ．\NamedRef{補題}{lem:cloud-ball-marks}と\eqref{eq:mark-intersections}より
\[
 (E\cap\EqualBallClass{x_0}{d}{a},L\cap\EqualBallClass{y}{\rho}{a})\in\SubspacePairs{F}
\]
である．この組に対する $\ApproximateCorrespondence{\theta}$ の第2射影の条件から，$(x,y)\in\ApproximateCorrespondence{\theta}$ となる $x\in E\cap\EqualBallClass{x_0}{d}{a}$ が取れる．$\EqualBallClass{x_0}{d}{a}\times\EqualBallClass{y}{\rho}{a}\subseteq\BallAgreementRelation{a}{F}$ なので $(x,y)\in\ApproximateCorrespondence{\eps}$ である．}補集合上では $g(E\cap I_1)=L\cap I_2$ と $g(D_1)=D_2$ の両辺の共通部分を取ると $g(E\cap D_1)=L\cap D_2$ となるので，全ての $(E,L)\in\SubspacePairs{F}$ について\eqref{eq:cloud-projections}が成り立つ．特に $(E,L)=(X,Y)$ と取れば両座標射影が全射となるので，$\ApproximateCorrespondence{\eps}$ は閉対応である．

$(x,y),(z,w)\in\ApproximateCorrespondence{\theta}\cap\BallAgreementRelation{a}{F}$ とし，$h=\HausdorffDistance{\rho}$，$A_x=F(\{x\})$，$A_z=F(\{z\})$ とおく．$A_x\EqualBallRelation{h}{a}\{y\}$ を $A_z$ で，次いで $A_z\EqualBallRelation{h}{a}\{w\}$ を $\{y\}$ で評価すると，
\[
 \psi(d(x,z))=\psi(h(A_x,A_z))=\psi(h(\{y\},A_z))=\psi(\rho(y,w))
\]
となる．
$\ApproximateCorrespondence{\theta}$ 上では $\theta(d(x,z))=\theta(\rho(y,w))$ も成り立つ．従って\eqref{eq:threshold-split}を両距離に適用すると\eqref{eq:cloud-distance}を得る．

次に $(x,y)\in\ApproximateCorrespondence{\theta}\cap \BallAgreementRelation{a}{F}$ と $z\in D_1$ を取る．各 $t\ge a$ について，\NamedRef{補題}{lem:cloud-ball-marks}の二つの閉球と $I_1,I_2$ の共通部分は $F_I$ の下で対応するので
\[
 g\bigl(I_1\cap\yoclosedball{x}{t}{d}\bigr)=I_2\cap\yoclosedball{y}{t}{\rho}
\]
となる．$z\in I_1$ と $g$ の単射性から，半径の集合について
\[
 \{t\ge a\mid d(x,z)\le t\}
 =\{t\ge a\mid \rho(y,g(z))\le t\}
\]
が成り立つ．\NamedRef{系}{cor:cloud-projection-balls}より $d(x,z)>a$，$\rho(y,g(z))>a$ なので，両辺の最小元を比べると $d(x,z)=\rho(y,g(z))$ となる．最後に $z_1,z_2\in D_1$ なら $d(z_1,z_2)=\rho(g(z_1),g(z_2))$ は $g$ の等長性である．これで\eqref{eq:cloud-distance}は全ての点対で成り立つ．\end{proof}

{
\begin{example}[共通部分と射影条件]\label{ex:intersection-projections}

$X=\{0,1,2\}$ とし，相異なる二点間の距離が $1$ の距離空間 $\MetricSpace{X}{d}$ を取る．$F$ を $\Kmetric{X}{d}$ の恒等写像とする．ある閉対応について $\SubspacePairs{F}$ の二つの組がそれぞれ\eqref{eq:cloud-projections}を満たしても，各座標の共通部分からなる組が同じ条件を満たすとは限らない．
\end{example}
\begin{proof}[{\NamedRef{例}{ex:intersection-projections}の証明}]

閉対応 $\Gamma=X^2\setminus\{(0,0)\}$ は $\eps=1$ で\eqref{eq:cloud-distance}を満たす．$E_0=\{0,1\}$，$E_1=\{0,2\}$ とおけば，各 $i\in\{0,1\}$ で $\Gamma\cap E_i^2$ の両射影は $E_i$ に等しい．一方，$E_0\cap E_1=\{0\}$ については $\Gamma\cap\{0\}^2=\EmptySet$ なので，\eqref{eq:cloud-projections}が成り立たない．\end{proof}}

{
\begin{example}[収束しない閉対応の列]\label{ex:alternating-correspondences}

各 $n\in\Nzero$ に対して $\eps=2^{-n}$ として\NamedRef{命題}{prop:cloud-relation}の閉対応を選んでも，その列全体が収束するとは限らない．
\end{example}
\begin{proof}[{\NamedRef{例}{ex:alternating-correspondences}の証明}]

\NamedRef{例}{ex:intersection-projections}の三点距離空間 $\MetricSpace{X}{d}$ の冪空間上に，$F(X)=X$ とし，
$X$ の空でない真部分集合 $A$ に対して $F(A)=X\setminus A$ とおいて写像 $F$ を定める．
冪空間の相異なる二点間の距離は全て $1$ なので，この置換は等長同型写像である．
$E$ が一点集合なら，$F(\CompactHyperspace(E))$ の元は一つの二点集合のみである．
$E$ が二点集合なら，像の三つの元のうち単点集合は一つであるが，三つの元からなる部分冪空間には単点集合が二つある．
従って $\SubspacePairs{F}=\{(\EmptySet,\EmptySet),(X,X)\}$ である．
$P=\{(x,x)\mid x\in X\}$，$Q=\{(0,1),(1,0),(2,2)\}$ とおくと，どちらも等長同型写像のグラフで，
全ての $\eps>0$ について\eqref{eq:cloud-distance}と\eqref{eq:cloud-projections}を満たす．
そこで各 $k\in\Nzero$ に対して $\ApproximateCorrespondence{2^{-2k}}=P$，$\ApproximateCorrespondence{2^{-(2k+1)}}=Q$ と取る．$\HausdorffDistance{d\bp d}(P,Q)=1$ だから，この列は収束しない．\end{proof}}

\subsection{{定理\ref*{thm:reconstruction}の証明（閉対応の極限）}}\label{subsec:proof-reconstruction}

$\eps=2^{-n}$ とし，前小節の閉対応からHausdorff収束する一つの部分列を取る．各 $(E,L)\in\SubspacePairs{F}$ に対する二つの射影条件はその極限にも残り，距離の誤差は零になる．これより，極限は等長同型写像 $f$ のグラフであり，同じ $f$ が全ての組 $(E,L)\in\SubspacePairs{F}$ に対して $f(E)=L$ を満たすことを示す．最後に，二つの冪空間が等長ならば，それらを定める二つの距離空間も等長であることから，Gromov--Hausdorff空間上の冪空間作用素の単射性を導く．

\begin{proof}[{\NamedRef{定理}{thm:reconstruction}の証明}]

$\MetricSpace{Z}{h}=\MetricSpace{X}{d}\bp\MetricSpace{Y}{\rho}$ とし，各 $n\in\Nzero$ に対して\NamedRef{命題}{prop:cloud-relation}の閉対応 $\ApproximateCorrespondence{2^{-n}}$ を一つずつ取る．Blaschkeの\NamedRef{定理}{cit:blaschke}により，この列は収束部分列を持つ．その添字を昇順に $\{n_j\}_{j\in\Nzero}$ と書き，極限を $R\in\CompactHyperspace(Z)$ とする．$\eps_j=2^{-n_j}$ とおけば，$\eps_j\to0$ かつ $\HausdorffDistance{h}(\ApproximateCorrespondence{\eps_j},R)\to0$ である．この部分列を固定してから，$(E,L)\in\SubspacePairs{F}$ を任意に取る．各 $x\in E$ について，\eqref{eq:cloud-projections}より全ての $j\in\Nzero$ で $\ApproximateCorrespondence{\eps_j}\in\HitFamily{\{x\}\times L}$ である．Michaelの\NamedRef{定理}{cit:michael-closed-hits}よりこの族は閉なので，極限 $R$ も $\{x\}\times L$ に交わる．{各 $y\in L$ に対しても，全ての $j\in\Nzero$ で $\ApproximateCorrespondence{\eps_j}\in\HitFamily{E\times\{y\}}$ だから，Michaelの\NamedRef{定理}{cit:michael-closed-hits}より $R\in\HitFamily{E\times\{y\}}$ である．}従って
\[
 \CoordinateProjection_1(R\cap(E\times L))=E,\qquad
 \CoordinateProjection_2(R\cap(E\times L))=L
\]
である．

各 $j\in\Nzero$ と任意の $(x,y),(u,v)\in\ApproximateCorrespondence{\eps_j}$ について，\eqref{eq:cloud-distance}より，$d(x,u)$ と $\rho(y,v)$ は等しいか，ともに $\eps_j$ 以下である．従って $\dis(\ApproximateCorrespondence{\eps_j})\le\eps_j$ である．Chowdhury--Mémoliの\NamedRef{補題}{cit:distortion-estimate}を $R,\ApproximateCorrespondence{\eps_j}$ に適用すると，
\[
 0\le\dis(R)\le4\HausdorffDistance{h}(R,\ApproximateCorrespondence{\eps_j})+\eps_j\longrightarrow0
\]
となる．ゆえに全ての $(x,y),(u,v)\in R$ について $d(x,u)=\rho(y,v)$ である．

$p=\RestrictionTo{\CoordinateProjection_1}{R}\colon\MetricSpace{R}{h_R}\to\MetricSpace{X}{d}$，$q=\RestrictionTo{\CoordinateProjection_2}{R}\colon\MetricSpace{R}{h_R}\to\MetricSpace{Y}{\rho}$ とおく．$(X,Y)\in\SubspacePairs{F}$ に対する射影条件より両者は全射である．任意の $z,w\in R$ に対し $d(p(z),p(w))=\rho(q(z),q(w))$ であるから，一方の座標が一致すれば他方も一致する．ゆえに $p,q$ は全単射であり，$f=q\circ p^{-1}\colon\MetricSpace{X}{d}\to\MetricSpace{Y}{\rho}$ は等長同型写像である．各 $(E,L)\in\SubspacePairs{F}$ に対し $R_{E,L}=R\cap(E\times L)$ とおく．射影条件は $p(R_{E,L})=E$，$q(R_{E,L})=L$ であり，$p$ が単射なので $p^{-1}(E)=R_{E,L}$ となる．従って $f(E)=q(R_{E,L})=L$ である．部分列は $(E,L)$ を選ぶ前に固定したので，同じ $f$ が $\SubspacePairs{F}$ の全ての組についてこの等式を満たす．\end{proof}

\begin{corollary}[冪空間作用素の単射性]\label{cor:hyperspace-injective}

冪空間作用素 $\HyperspaceOperator\colon\MetricSpace{\GHSpace}{\GHDistance}\to\MetricSpace{\GHSpace}{\GHDistance}$ は単射である．
\end{corollary}

\begin{proof}

非空コンパクト距離空間 $\MetricSpace{X}{d},\MetricSpace{Y}{\rho}$ について $\HyperspaceOperator(\IsometryClass{X}{d})=\HyperspaceOperator(\IsometryClass{Y}{\rho})$ とする．両冪空間は同じ等長類に属するので，等長同型写像 $F\colon\Kmetric{X}{d}\to\Kmetric{Y}{\rho}$ が存在する．\NamedRef{定理}{thm:reconstruction}を $F$ に適用すると等長同型写像 $f\colon\MetricSpace{X}{d}\to\MetricSpace{Y}{\rho}$ を得る．従って $\IsometryClass{X}{d}=\IsometryClass{Y}{\rho}$ である．\end{proof}

\section{有限 Poisson 標本による別証明}\label{sec:sample-proof}
\NamedRef{命題}{prop:cloud-relation}で得た閉対応上に，台が閉対応全体となる確率測度を置く．二つの点対を同時に選ぶ確率を正にしておけば，標本の極限からグラフ上の距離の一致を調べられる．同じ標本を後に基礎測度の識別にも使うため，まず標本の値全体がなす有限集合の法則を定める．

$\MetricSpace{Z}{h}$ を非空コンパクト距離空間とする．$\ExtendedHyperspace(Z)=\CompactHyperspace(Z)\cup\{\EmptySet\}$ とおく．この上の距離 $\ExtendedHausdorffDistance{h}$ を，非空集合の間では $\HausdorffDistance{h}$，空集合と各非空集合の間では $1+\diam(Z,h)$ と定める．従って $\EmptySet$ は孤立点である．
\subsection{有限Poisson点過程の標本}\label{sec:random-sets}

非空コンパクト距離空間 $\MetricSpace{Z}{h}$ の点を重複を許して選ぶ過程と，選んだ点の集合が冪空間上に定める確率測度を記述する．点数と各点を別々に指定し，空集合にも質量を持つ測度を構成する．

位相空間 $E$ のBorel集合族を $\Bor(E)$ とする．以下，確率空間を $\SampleProbabilitySpace$ と書き，確率変数 $V\colon\Omega\to S$ は $(\Omega,\mathcal F)$ から指定した可測空間 $(S,\mathcal S)$ への可測写像とする．位相空間にはBorel集合族を，$\Nzero$ には離散位相を用いる．\emph{像測度}は $(V\Pushforward\SampleProbability)(B)=\SampleProbability(V^{-1}(B))$ $(B\in\mathcal S)$ である．点 $z$ の\emph{Dirac測度}を $\DiracProbability_z$ と書く．

可測空間 $(E,\mathcal E)$ 上で，有限個の点 $x_0,\ldots,x_{k-1}$ の出現回数を記録する測度 $\xi=\sum_{i<k}\DiracProbability_{x_i}$ を\emph{有限重み付き数え上げ測度}と呼ぶ．同じ点は現れた回数だけ数え，$k=0$ なら $\xi=0$ とする．このような測度の全体を $\FiniteConfigurations(E)$，評価 $\xi\mapsto\xi(B)$ $(B\in\mathcal E)$ が生成する $\sigma$-集合族を $\ConfigurationSigmaAlgebra{E}$ と書く（Last--Penrose~\cite[Section~2.1, Eq.~(2.1)]{LastPenrose2017}）．

$u>0$ について $\PoissonMeasure(u)(\{k\})=\exp(-u)u^k/k!$ $(k\in\Nzero)$，$\PoissonMeasure(0)=\DiracProbability_0$ とする．有限測度 $\alpha$ を強度とする\emph{Poisson点過程}とは，可測写像 $\eta_\alpha\colon\Omega\to(\FiniteConfigurations(E),\ConfigurationSigmaAlgebra{E})$ で，互いに素な $B_0,\ldots,B_{m-1}\in\mathcal E$ の点数
\[
 N_{B_j}\colon\Omega\to\Nzero,\qquad N_{B_j}(\omega)=\eta_\alpha(\omega)(B_j)
\]
が独立で，$(N_{B_j})\Pushforward\SampleProbability=\PoissonMeasure(\alpha(B_j))$ となるものをいう．その像測度を $P_\alpha=(\eta_\alpha)\Pushforward\SampleProbability$ と書く．例えば時間区間で $\alpha=\lambda\,dt$ とすれば，$(s,t]$ の点数の像測度は $\PoissonMeasure(\lambda(t-s))$ である．

\begin{proposition}[{Last--Penrose \cite[Proposition~3.5, p.~21]{LastPenrose2017}}]\label{cit:poisson-binomial}

可測空間 $(E,\mathcal E)$ 上の有限測度 $\alpha$ について $m=\alpha(E)>0$ とする．もしも確率空間 $\SampleProbabilitySpace$ 上の互いに独立な可測写像
\[
 N\colon\Omega\to\Nzero,\qquad Y_i\colon\Omega\to(E,\mathcal E)\quad(i\in\Nzero)
\]
が $N\Pushforward\SampleProbability=\PoissonMeasure(m)$，$(Y_i)\Pushforward\SampleProbability=\alpha/m$ を満たすならば，
\[
 \eta_\alpha\colon\Omega\to(\FiniteConfigurations(E),\ConfigurationSigmaAlgebra{E}),
 \qquad \eta_\alpha(\omega)=\sum_{0\le i<N(\omega)}\DiracProbability_{Y_i(\omega)}
\]
で定める可測写像は確率空間 $\SampleProbabilitySpace$ 上で強度 $\alpha$ の Poisson 点過程である．
\end{proposition}

\begin{proposition}[{Last--Penrose \cite[Proposition~3.8, p.~23]{LastPenrose2017}}]\label{cit:poisson-conditional}
可測空間 $(E,\mathcal E)$ 上の有限測度 $\alpha$ に対し，$m=\alpha(E)>0$ とする．
確率空間 $\SampleProbabilitySpace$ 上で強度 $\alpha$ の Poisson 点過程 $\xi\colon\Omega\to(\FiniteConfigurations(E),\ConfigurationSigmaAlgebra{E})$ を取る．総点数を $N_E(\omega)=\xi(\omega)(E)$ と書く．
$k\in\Nzero$ に対し，写像 $T_k\colon E^k\to\FiniteConfigurations(E)$ を $T_k(z)=\sum_{0\le i<k}\DiracProbability_{z_i}$ と定める．
$E^0=\{()\}$，$T_0(())=0$，$(\alpha/m)^{\otimes0}=\DiracProbability_{()}$ と約束する．このとき
\[
 \xi\Pushforward\bigl(\SampleProbability(\,\cdot\mid N_E=k)\bigr)
 =(T_k)\Pushforward(\alpha/m)^{\otimes k}
\]
が成り立つ．
\end{proposition}

\begin{localdefinition}[冪空間上の確率測度]\label{def:cloud-law}

$\MetricSpace{Z}{h}$ 上の有限Borel測度 $\mu$ と $t\ge0$ に対し，$\alpha=(t\log 2)\mu$ とおく．Last--Penroseの\NamedRef{命題}{cit:poisson-binomial}に $(E,\mathcal E)=(Z,\Bor(Z))$ を代入する．$\alpha(Z)>0$ のとき，その標本集合と\emph{冪空間測度}を
\[
 \begin{gathered}
 S_\alpha\colon\Omega\to\ExtendedHyperspace(Z),\qquad
 S_\alpha(\omega)=\{Y_i(\omega)\mid 0\le i<N(\omega)\},\\
 \HyperspaceMeasure{t\mu}=(S_\alpha)\Pushforward\SampleProbability .
 \end{gathered}
\]
と定める．$N=k\ge1$ 上では $(z_i)_{i<k}\mapsto\{z_i\mid i<k\}$ が最大積距離からHausdorff距離へ $1$-Lipschitzであり，$N=0$ 上では値が $\EmptySet$ なので，$S_\alpha$ は可測である．$\alpha=0$ なら $S_0(\omega)=\EmptySet$，$\HyperspaceMeasure{0}=\DiracProbability_{\EmptySet}$ とし，$Z=\EmptySet$ の場合にもこの約束を用いる．
\end{localdefinition}

$\MetricSpace{Z}{h}$ 上のBorel確率測度全体を $\ProbabilityMeasures(Z)$ と書く．有限Borel測度の\emph{台}は $\supp\mu=\{z\in Z\mid\mu(\yoopenball{z}{r}{h})>0\ (r>0)\}$ である．$\supp\mu=Z$ のとき $\mu$ は\emph{全台}であるという．全ての実数値連続函数 $g$ に対し $\int g\,d\mu_n\to\int g\,d\mu$ となることを\emph{弱収束}といい，$\mu_n\Rightarrow\mu$ と書く．$\ProbabilityMeasures(Z)$ にはこの収束を定める弱位相を入れる．

\subsection{冪空間測度の台と標本数による表示}\label{sec:hyperspace-measure-properties}

第\ref{sec:random-sets}節のPoisson標本が定める確率測度を，Charatonik--Insallの積公式から特徴付ける．基礎測度の台から冪空間測度の台を求め，Poisson標本の点数で場合を分けてこの測度を級数に表す．

Last--Penroseの\NamedRef{命題}{cit:poisson-binomial}の表示を\emph{混合二項点過程}という（Last--Penrose~\cite[Definition~3.4]{LastPenrose2017}，Durrett~\cite[Example~3.7.7]{Durrett2019}）．$\alpha=0$ では $\eta_0(\omega)=0$ とする．$B\in\mathcal E$ の点数が定める確率測度は $\PoissonMeasure(\alpha(B))$ なので，
\[
 \SampleProbability\{\omega\in\Omega\mid\eta_\alpha(\omega)(B)=0\}=\exp(-\alpha(B))
\]
である．基礎の可測写像で配置を移すときは次の定理を用いる．

\begin{theorem}[{Last--Penroseの写像定理 \cite[Theorem~5.1, p.~38]{LastPenrose2017}}]\label{cit:poisson-mapping}

$(E,\mathcal E),(W,\mathcal D)$ を可測空間，$\eta_\alpha\colon\SampleProbabilitySpace\to(\FiniteConfigurations(E),\ConfigurationSigmaAlgebra{E})$ を有限強度 $\alpha$ のPoisson点過程とする．可測写像 $g\colon(E,\mathcal E)\to(W,\mathcal D)$ に対し，
\[
 G\colon\Omega\to(\FiniteConfigurations(W),\ConfigurationSigmaAlgebra{W}),
 \qquad G(\omega)=g\Pushforward\eta_\alpha(\omega)
\]
は強度 $g\Pushforward\alpha$ のPoisson点過程である．
\end{theorem}

\begin{lemma}[{Schneider--Weil \cite[Lemma~2.1.1, p.~18]{SchneiderWeil2008}}]\label{cit:fell-generators}

$E$ を可算基を持つ局所コンパクトHausdorff空間とし，空集合を含む閉集合全体を $\mathcal F(E)$ とする．開集合に交わる族とコンパクト集合に交わらない族を準開基とする位相を $\mathcal F(E)$ の\emph{Fell位相}という．このとき
\[
 \Bor(\mathcal F(E))=
 \sigma\bigl(\{\{L\in\mathcal F(E)\mid L\cap U\ne\EmptySet\}
                     \mid U\subseteq E\text{ は開集合}\}\bigr)
\]
である．
\end{lemma}

\begin{lemma}[{Molchanov \cite[Definition~C.1, Corollary~D.7]{Molchanov2017}}]\label{cit:fell-hausdorff}

非空コンパクト距離空間 $\MetricSpace{Z}{h}$ では，$\mathcal F(Z)=\ExtendedHyperspace(Z)$ 上のFell位相は距離 $\ExtendedHausdorffDistance{h}$ の定める位相に一致する．
\end{lemma}

\begin{proof}

$\MetricSpace{Z}{h}$ の閉集合はコンパクトであるから，Fell位相の準開基にある回避条件は閉集合の回避条件と一致する．従って非空集合上ではVietoris位相となり，Molchanovの系（\cite[Corollary~D.7]{Molchanov2017}）によりこれはHausdorff距離の位相である．また $Z$ を避ける閉集合は $\EmptySet$ だけなので，$\EmptySet$ はFell位相でも孤立点である．\end{proof}

Schneider--Weilの\NamedRef{補題}{cit:fell-generators}を $E=Z$ に適用し，Molchanovの\NamedRef{補題}{cit:fell-hausdorff}によってBorel集合族を書き換えると，
\begin{equation}\label{eq:fell-hit-sigma}
 \Bor(\ExtendedHyperspace(Z))
   =\sigma\bigl(\{\HitFamily{O}\mid O\subseteq Z\text{ は開集合}\}\bigr)
\end{equation}
を得る．

\begin{lemma}[配置の台を取る写像の可測性]\label{lem:configuration-support-measurable}

有限重み付き数え上げ測度にその台を対応させる写像
\[
 D\colon(\FiniteConfigurations(Z),\ConfigurationSigmaAlgebra{Z})
 \to(\ExtendedHyperspace(Z),\Bor(\ExtendedHyperspace(Z))),
 \qquad D(\xi)=\supp\xi
\]
は可測である．ここで $D(0)=\EmptySet$ である．
\end{lemma}

\begin{proof}

各開集合 $O\subseteq Z$ について
\[
 D^{-1}(\HitFamily{O})=\{\xi\in\FiniteConfigurations(Z)\mid \xi(O)>0\}
 \in\ConfigurationSigmaAlgebra{Z}
\]
である．右辺は評価写像 $\xi\mapsto\xi(O)$ の可測性から可測であり，Schneider--Weilの\NamedRef{補題}{cit:fell-generators}より $D$ は可測である．\end{proof}

例えば相異なる $a,b\in Z$ に対して $\xi=2\DiracProbability_a+\DiracProbability_b$ なら，$\xi(\{a\})=2$ であり，$D(\xi)=\{a,b\}$ である．$\MetricSpace{Z}{h}$ 上の有限Borel測度 $\alpha$ を強度とするPoisson点過程 $\eta_\alpha$ に\NamedRef{補題}{lem:configuration-support-measurable}を適用すると，可測写像
\[
 S_\alpha=D\circ\eta_\alpha\colon\Omega\to\ExtendedHyperspace(Z),
 \qquad S_\alpha(\omega)=\supp(\eta_\alpha(\omega))
\]
を得る．
Last--Penroseの\NamedRef{命題}{cit:poisson-binomial}により，この可測写像の像測度は，$\alpha=(t\log 2)\mu$ に対して\NamedRef{定義}{def:cloud-law}の $\HyperspaceMeasure{t\mu}=D\Pushforward P_\alpha$ である．特に $\HyperspaceMeasure{t\mu}(\{\EmptySet\})=\exp(-\alpha(Z))$ となる．

$\ExtendedKmetric{Z}{h}$ 上のBorel確率測度 $Q$ の\emph{容量汎函数}を，コンパクト集合 $K\subseteq Z$ に対し $\CapacityFunctional{Q}(K)=Q(\HitFamily{K})$ と定める．Choquet（\cite[Chapter~VII, \S49, pp.~270--272, Theorem~51.1, p.~278]{Choquet1954}）による容量の表現測度の一意性を，ここでは閉集合との交差確率についての次の形で用いる（Molchanov~\cite[Theorem~1.1.29, p.~15]{Molchanov2017}）．

\begin{theorem}[{Choquetの定理の一意性，Schneider--Weil \cite[Theorem~2.1.3, p.~22]{SchneiderWeil2008}}]\label{cit:choquet-uniqueness}

$\MetricSpace{Z}{h}$ を非空コンパクト距離空間とし，$Q,Q'$ を $\ExtendedKmetric{Z}{h}$ 上のBorel確率測度とする．$\HitFamily{K}=\{A\in\ExtendedHyperspace(Z)\mid A\cap K\ne\EmptySet\}$ とおく．このとき
\begin{equation}\label{eq:law-by-hits}
 \bigl[\,\forall K\in\CompactHyperspace(Z),\quad
             Q(\HitFamily{K})=Q'(\HitFamily{K})\,\bigr]
       \quad\Longrightarrow\quad Q=Q'
\end{equation}
が成り立つ．
\end{theorem}

$K$ の回避確率は $1-\CapacityFunctional{Q}(K)$ だから，Choquetの\NamedRef{定理}{cit:choquet-uniqueness}では回避確率を用いてもよい．特に $K=Z$ と取ると $Q(\{\EmptySet\})=1-\CapacityFunctional{Q}(Z)$ である．

$D_0,\ldots,D_{m-1}\subseteq Z$ に対して
\[
 \langle D_0,\ldots,D_{m-1}\rangle
 =\left\{A\in\CompactHyperspace(Z)\ \mid \
 A\subseteq\bigcup_{0\le i<m} D_i,\quad A\cap D_i\ne\EmptySet\ (0\le i<m)\right\}
\]
と書く．CharatonikとInsallの積公式を，コンパクト距離空間の場合にPoisson点過程の台から導く．

\begin{theorem}[{Charatonik--Insall \cite[Definition~2.1(2), Theorem~3.1(1)]{CharatonikInsall2016}}]\label{cit:hyperspace-measure}

非空コンパクト距離空間 $\MetricSpace{Z}{h}$ 上の有限Borel測度 $\mu$ に対し，冪空間 $\Kmetric{Z}{h}$ 上に次の性質を持つ有限Borel測度 $M_\mu$ が存在する．もしも $D_0,\ldots,D_{m-1}\subseteq Z$ $(m\ge1)$ が互いに素で，全て開集合または全て閉集合ならば，
\[
 M_\mu(\langle D_0,\ldots,D_{m-1}\rangle)=\prod_{0\le i<m}(2^{\mu(D_i)}-1),
 \qquad M_\mu(\CompactHyperspace(Z))=2^{\mu(Z)}-1
\]
が成り立つ．
\end{theorem}

\begin{proof}

$\alpha=(\log 2)\mu$ とし，$M_\mu=2^{\mu(Z)}\RestrictionTo{\HyperspaceMeasure{\mu}}{\CompactHyperspace(Z)}$ とおく．これは有限Borel測度である．
$D=\bigcup_{0\le i<m}D_i$ とおく．各 $D_i$ が開なら $\langle D_0,\ldots,D_{m-1}\rangle$ はVietoris位相で開であり，各 $D_i$ が閉ならこの族は閉である．
$E\in\Bor(Z)$ に対し，点数を表す可測写像 $N_E\colon\SampleProbabilitySpace\to\Nzero$ を $N_E(\omega)=\eta_\alpha(\omega)(E)$ と書く．有限配置の台について
\[
 S_\alpha^{-1}(\langle D_0,\ldots,D_{m-1}\rangle)
 = N_{Z\setminus D}^{-1}(\{0\})\cap
       \bigcap_{0\le i<m} N_{D_i}^{-1}(\Z_{\ge1})
\]
が成り立つ．$Z\setminus D,D_0,\ldots,D_{m-1}$ は互いに素なので，これらの点数は独立である．$(N_E)\Pushforward\SampleProbability=\PoissonMeasure(\alpha(E))$ より
\[
 \begin{aligned}
 M_\mu(\langle D_0,\ldots,D_{m-1}\rangle)
 &=2^{\mu(Z)}\,2^{-\mu(Z\setminus D)}
                  \prod_{0\le i<m}(1-2^{-\mu(D_i)})\\
 &=\prod_{0\le i<m}(2^{\mu(D_i)}-1)
 \end{aligned}
\]
を得る．$m=1$，$D_0=Z$ と取れば総質量の式が従う．\end{proof}

\begin{corollary}[{Charatonik--Insall \cite[Theorem~3.1(2)]{CharatonikInsall2016}}]\label{cit:hyperspace-full-support}

$\mu$ を非空コンパクト距離空間 $\MetricSpace{Z}{h}$ 上の有限Borel測度とする．もしも $\supp\mu=Z$ ならば，$\supp M_\mu=\CompactHyperspace(Z)$ である．
\end{corollary}

\begin{proof}

$A\in\CompactHyperspace(Z)$ と $\eps>0$ を取る．$A$ の相異なる点 $z_0,\ldots,z_{m-1}$ を $A\subseteq\bigcup_{0\le i<m}\yoopenball{z_i}{\eps/3}{h}$ となるように選ぶ．
$0<s<\eps/3$ を十分小さく取り，開球 $D_i=\yoopenball{z_i}{s}{h}$ を互いに素にする．
$L\in\langle D_0,\ldots,D_{m-1}\rangle$ なら，$L$ の各点はある $z_i$ から距離 $s$ 未満にあり，各 $z_i$ も $L$ のある点から距離 $s$ 未満にある．従って $\HausdorffDistance{h}(A,L)\le\eps/3+s<\eps$ である．
$\supp\mu=Z$ より各 $\mu(D_i)>0$ だから，Charatonik--Insallの積公式（\NamedRef{定理}{cit:hyperspace-measure}）により
\[
 M_\mu(\yoopenball{A}{\eps}{\HausdorffDistance{h}})
 \ge M_\mu(\langle D_0,\ldots,D_{m-1}\rangle)
 =\prod_{0\le i<m}(2^{\mu(D_i)}-1)>0
\]
を得る．よって $A\in\supp M_\mu$ である．\end{proof}

\begin{lemma}[{回避確率，Molchanov \cite[Eq.~(1.9.5), p.~166]{Molchanov2017}}]\label{lem:cloud-avoidance}

非空コンパクト距離空間 $\MetricSpace{Z}{h}$ 上の有限Borel測度 $\mu$ と，閉集合または開集合 $E\subseteq Z$ に対し，
\begin{equation}\label{eq:cloud-avoid}
 \HyperspaceMeasure{\mu}(\{A\mid A\cap E=\EmptySet\})=2^{-\mu(E)}
\end{equation}
が成り立つ．
\end{lemma}

\begin{proof}

$\alpha=(\log 2)\mu$ とおく．$S_\alpha(\omega)\cap E=\EmptySet$ と $\eta_\alpha(\omega)(E)=0$ は同値であり，後者の確率は $\exp(-\alpha(E))=2^{-\mu(E)}$ である．\end{proof}

\begin{lemma}[Charatonik--Insallの測度の一意性と正規化]\label{lem:cloud-poisson}

非空コンパクト距離空間 $\MetricSpace{Z}{h}$ 上の有限Borel測度を $\mu$ とする．もしも $\Kmetric{Z}{h}$ 上の有限Borel測度 $M_\mu$ がCharatonik--Insallの積公式（\NamedRef{定理}{cit:hyperspace-measure}）を満たすならば，$M_\mu(\{\EmptySet\})=0$ として $\ExtendedHyperspace(Z)$ に延長すると，
\[
 \HyperspaceMeasure{\mu}=2^{-\mu(Z)}(M_\mu+\DiracProbability_{\EmptySet})
\]
が成り立つ．特に，積公式を満たす $M_\mu$ は一意である．
\end{lemma}

\begin{proof}

右辺を $\widetilde Q$ とおく．$M_\mu(\CompactHyperspace(Z))=2^{\mu(Z)}-1$ なので $\widetilde Q$ は確率測度である．閉集合 $K\subseteq Z$ と $O=Z\setminus K$ について，$K$ を避ける集合の族は $\{\EmptySet\}\cup\langle O\rangle$ である．Charatonik--Insallの積公式（\NamedRef{定理}{cit:hyperspace-measure}）と\NamedRef{補題}{lem:cloud-avoidance}より
\[
 \widetilde Q(\{\EmptySet\}\cup\langle O\rangle)
 =2^{-\mu(Z)}\bigl(1+2^{\mu(O)}-1\bigr)
 =2^{-\mu(K)}=\HyperspaceMeasure{\mu}(\{A\mid A\cap K=\EmptySet\})
\]
を得る．従って $\CapacityFunctional{\widetilde Q}(K)=\CapacityFunctional{\HyperspaceMeasure{\mu}}(K)$ が全ての閉集合 $K\subseteq Z$ で成り立つ．Choquetの\NamedRef{定理}{cit:choquet-uniqueness}より $\widetilde Q=\HyperspaceMeasure{\mu}$ である．\end{proof}

\begin{lemma}[{Parthasarathy \cite[Chapter~II, Theorem~6.4, p.~45]{Parthasarathy2005}}]\label{cit:weak-compactness}

もしも距離空間 $\MetricSpace{Z}{h}$ がコンパクトならば，弱位相を持つ $\ProbabilityMeasures(Z)$ はコンパクトかつ距離化可能である．
\end{lemma}

\begin{theorem}[{Repovš--Semenov--Ščepin \cite[Corollary~1.4, p.~199]{RepovsSemenovScepin1997}}]\label{cit:weak-selection}

非空コンパクト距離空間 $\MetricSpace{Z}{h}$ に対し，Hausdorff距離から弱位相への連続写像
\[
s\colon\Kmetric{Z}{h}\to\ProbabilityMeasures(Z),\qquad
                 \supp s(C)=C\quad(C\in\CompactHyperspace(Z))
\]
が存在する．
\end{theorem}

\begin{lemma}[冪空間測度の台]\label{lem:cloud-law-support}

$\MetricSpace{Z}{h}$ を非空コンパクト距離空間とし，$\mu$ をその有限Borel測度とする．冪空間測度の台は
\[
                 \supp \HyperspaceMeasure{\mu}=\{\EmptySet\}\cup\CompactHyperspace(\supp\mu)
\]
である．
\end{lemma}

\begin{proof}

$S=\supp\mu$ とおく．$S=\EmptySet$ なら $\mu=0$，$\HyperspaceMeasure{\mu}=\DiracProbability_{\EmptySet}$ である．$S\ne\EmptySet$ のとき，包含写像 $j\colon\MetricSpace{S}{h_S}\hookrightarrow\MetricSpace{Z}{h}$ は閉埋込み $\widehat j\colon\ExtendedKmetric{S}{h_S}\to\ExtendedKmetric{Z}{h}$，$A\mapsto j(A)$ を誘導する．$j\Pushforward(\RestrictionTo{\mu}{S})=\mu$ と $D(j\Pushforward\xi)=\widehat j(D(\xi))$ から，Last--Penroseの写像定理（\NamedRef{定理}{cit:poisson-mapping}）により $\widehat j\Pushforward \HyperspaceMeasure{\RestrictionTo{\mu}{S}}=\HyperspaceMeasure{\mu}$ である．全台測度 $\RestrictionTo{\mu}{S}$ にCharatonik--Insallの\NamedRef{系}{cit:hyperspace-full-support}と\NamedRef{補題}{lem:cloud-poisson}を適用すると，
\[
 \supp \HyperspaceMeasure{\mu}=\widehat j(\supp \HyperspaceMeasure{\RestrictionTo{\mu}{S}})=\{\EmptySet\}\cup\CompactHyperspace(S)
\]
となる．\end{proof}

\begin{lemma}[独立な標本による冪空間測度の表示]\label{lem:poisson-sample-mixture}

非空コンパクト距離空間 $\MetricSpace{Z}{h}$ と $t>0$ を固定し，$c=t\log 2$ とおく．$k\ge1$ に対し，写像 $\SampleSetMap{k}\colon Z^k\to\CompactHyperspace(Z)$ を $\SampleSetMap{k}(z_0,\ldots,z_{k-1})=\{z_0,\ldots,z_{k-1}\}$ と定める．$k=0$ のとき $Z^0=\{()\}$，$\SampleSetMap{0}(())=\EmptySet$ とする．$\mu\in\ProbabilityMeasures(Z)$ に対し $\mu^{\otimes0}=\DiracProbability_{()}$ とおくと，
\begin{equation}\label{eq:poisson-sample-mixture}
 \HyperspaceMeasure{t\mu}
 =\exp(-c)\sum_{k=0}^{\infty}\frac{c^k}{k!}
         (\SampleSetMap{k})\Pushforward\mu^{\otimes k}
\end{equation}
が成り立つ．
\end{lemma}

\begin{proof}

Last--Penroseの\NamedRef{命題}{cit:poisson-conditional}を $\alpha=c\mu$ に適用する．総点数は平均 $c$ の Poisson 分布に従うから，$k$ 点となる確率は $\exp(-c)c^k/k!$ である．この条件の下で点配置の台が定める確率測度は $(\SampleSetMap{k})\Pushforward\mu^{\otimes k}$ であるから，\eqref{eq:poisson-sample-mixture}を得る．\end{proof}

\begin{lemma}[{Portmanteauの定理，Billingsley \cite[Theorem~2.1(iii)--(iv), p.~16]{Billingsley1999}}]\label{cit:weak-set-bounds}

$\MetricSpace{Z}{h}$ をコンパクト距離空間とし，$\mu_n,\mu\in\ProbabilityMeasures(Z)$ $(n\in\Nzero)$ とする．もしも $\mu_n\Rightarrow\mu$ ならば，任意の閉集合 $K\subseteq Z$ と開集合 $U\subseteq Z$ について
\[
 \limsup_{n\to\infty}\mu_n(K)\le\mu(K),\qquad
 \mu(U)\le\liminf_{n\to\infty}\mu_n(U)
\]
が成り立つ．
\end{lemma}
\subsection{定理\ref*{thm:reconstruction}の別証明（共通の Poisson 標本）}\label{sec:poisson-proof}

点対を同じ添字で標本に取り，各尺度の有限標本を一つの確率空間上で収束させる．全ての印を覆うことは閉対応の極限で保たれ，距離の一致は二つの添字を同時に選ぶ確率から従う．

\begin{proof}[{\NamedRef{定理}{thm:reconstruction}の別証明}]

$\MetricSpace{Z}{h}=\MetricSpace{X}{d}\bp\MetricSpace{Y}{\rho}$ とし，\NamedRef{命題}{prop:cloud-relation}の閉対応を $C_n=\ApproximateCorrespondence{2^{-n}}$ と書く．$\MetricSpace{Z}{h}$ の稠密列 $\{u_i\}_{i\in\Nzero}$ を固定する．$z_{n,i}\in C_n$ を $u_i$ の最近点とすれば，
\[
 h(z,z_{n,i})\le h(z,u_i)+h(u_i,C_n)\le2h(z,u_i)\qquad(z\in C_n)
\]
が成り立つ．コンパクト性と対角線論法により，全ての $i$ について $z_{n_j,i}\to z_i$ となる一つの部分列を取る．$R=\cl_Z(\{z_i\mid i\in\Nzero\})$ とおく．$\eta>0$ に対し有限集合 $I\subseteq\Nzero$ を，$\{u_i\mid i\in I\}$ が $Z$ の $\eta$-ネットとなるように取る．最近点の選び方より $\{z_{n_j,i}\mid i\in I\}$ は $C_{n_j}$ の $2\eta$-ネットである．$I$ は有限なので，各 $k\in\Nzero$ について
\[
 \min_{i\in I} h(z_k,z_i)
 =\lim_{j\to\infty}\min_{i\in I}h(z_{n_j,k},z_{n_j,i})\le2\eta
\]
となる．左辺の $z_k$ を $z$ に置き換えた函数は連続で，$\{z_k\mid k\in\Nzero\}$ は $R$ に稠密である．従って $\{z_i\mid i\in I\}$ は $R$ の $2\eta$-ネットである．二つのネットで同じ添字の点を対応させれば，
\[
\HausdorffDistance{h}(C_{n_j},R)\le 4\eta+\max_{i\in I}h(z_{n_j,i},z_i)
\]
を得る．右辺の最大値は $j\to\infty$ のとき $0$ に収束する．$\eta>0$ は任意なので，$\HausdorffDistance{h}(C_{n_j},R)\to0$ である．任意の印 $E\mapsto L$ と $x\in E,\ y\in L$ に対し，$C_{n_j}$ は閉集合 $\{x\}\times L$ と $E\times\{y\}$ の双方に交わる．Michaelの\NamedRef{定理}{cit:michael-closed-hits}より $R$ も双方に交わり，全ての印について\eqref{eq:cloud-projections}が保たれる．

$p_i=2^{-i-1}$，$c=\log 2$ とし，同じ確率空間 $\SampleProbabilitySpace$ 上に互いに独立な可測写像 $N,I_\ell\colon\Omega\to\Nzero$ $(\ell\in\Nzero)$ を，$N\Pushforward\SampleProbability=\PoissonMeasure(c)$，$(I_\ell)\Pushforward\SampleProbability=\sum_i p_i\DiracProbability_i$ となるように取る．有限集合 $J(\omega)=\{I_\ell(\omega)\mid 0\le\ell<N(\omega)\}$ を与える写像 $J$ は，$\Omega$ から $\Nzero$ の有限部分集合全体（離散可測空間）への可測写像である．$\mu_n=\sum_i p_i\DiracProbability_{z_{n,i}}$，$\mu=\sum_i p_i\DiracProbability_{z_i}$ とおけば，最近点の評価と $p_i>0$ から $\supp\mu_n=C_n$，$\supp\mu=R$ である．可測写像 $S_j,S\colon\Omega\to(\ExtendedHyperspace(Z),\Bor(\ExtendedHyperspace(Z)))$ を
\[
 S_j(\omega)=\{z_{n_j,i}\mid i\in J(\omega)\},\quad S(\omega)=\{z_i\mid i\in J(\omega)\}
\]
と定める．その像測度はLast--Penroseの\NamedRef{命題}{cit:poisson-binomial}と\NamedRef{定義}{def:cloud-law}より，それぞれ $\HyperspaceMeasure{\mu_{n_j}},\HyperspaceMeasure{\mu}$ である．$J(\omega)$ が非空なら $\HausdorffDistance{h}(S_j(\omega),S(\omega))\le\max_{i\in J(\omega)}h(z_{n_j,i},z_i)\to0$ で，空なら両方が空である．各有界連続函数に有界収束定理を用いて $\HyperspaceMeasure{\mu_{n_j}}\Rightarrow\HyperspaceMeasure{\mu}$ を得る．

$z=(x,y),w=(u,v)\in Z$ に対し $\Delta(z,w)=\abs{d(x,u)-\rho(y,v)}$ とおく．各 $\omega\in\Omega$ について，$i,k\in J(\omega)$ ならば $S_j(\omega)\subseteq C_{n_j}$ と\eqref{eq:cloud-distance}より $\Delta(z_{n_j,i},z_{n_j,k})\le 2^{-n_j}$ である．極限を取ると $S(\omega)$ の任意の二点で $\Delta=0$ となる．一方，相異なる添字 $i,k$ をちょうど一度ずつ選ぶ確率は
\[
 \SampleProbability\{N=2,\ J=\{i,k\}\}=\exp(-c)c^2p_i p_k>0
\]
である．このとき $S=\{z_i,z_k\}$ なので $\Delta(z_i,z_k)=0$ である．$\Delta(z_i,z_i)=0$ でもあり，連続性と稠密性から $\Delta=0$ が $R\times R$ 全体で成り立つ．

$p=\RestrictionTo{\CoordinateProjection_1}{R}\colon\MetricSpace{R}{h_R}\to\MetricSpace{X}{d}$，$q=\RestrictionTo{\CoordinateProjection_2}{R}\colon\MetricSpace{R}{h_R}\to\MetricSpace{Y}{\rho}$ とおく．全体の印 $X\mapsto Y$ により両者は全射である．任意の $z,w\in R$ に対し $d(p(z),p(w))=\rho(q(z),q(w))$ であるから，一方の座標が一致すれば他方も一致する．ゆえに $p,q$ は全単射であり，$f=q\circ p^{-1}\colon\MetricSpace{X}{d}\to\MetricSpace{Y}{\rho}$ は等長同型写像である．印 $E\mapsto L$ に対し $R_E=R\cap(E\times L)$ とおく．射影条件は $p(R_E)=E$，$q(R_E)=L$ であり，$p$ が単射なので $p^{-1}(E)=R_E$ となる．従って $f(E)=q(R_E)=L$ である．部分列は印を選ぶ前に固定したので，同じ $f$ が全ての印を保つ．
\end{proof}

\notepart{applications}{冪空間作用素の距離と冪空間上の確率測度}\label{part:applications}
\section{距離の比と誘導写像の判定}\label{sec:applications}

$\mathcal O\subseteq\GHSpace$ を非空開集合とする．有限距離空間の等長類 $\alpha\in\mathcal O$ を適切に選んで固定すると，各 $\lambda\in[1/2,1]$ に対して有限距離空間の等長類 $\beta\in\mathcal O\setminus\{\alpha\}$ で
\[
 \GHDistance(\HyperspaceOperator(\alpha),\HyperspaceOperator(\beta))=\lambda\,\GHDistance(\alpha,\beta)
\]
となるものが取れる（\NamedRef{系}{cor:local-contraction}）．その証明では一つの有限距離空間の各点を小さな三点等距離空間または九点距離空間に置き換え，後者の距離を連続的に変える．

確率測度 $\mu$ を $\MetricSpace{X}{d}$ 上に取る．強度 $(\log 2)\mu$ のPoisson点過程の標本集合を表す可測写像
\[
 S_{(\log 2)\mu}\colon\SampleProbabilitySpace\to
 \bigl(\ExtendedHyperspace(X),\Bor(\ExtendedHyperspace(X))\bigr),\qquad
 \ExtendedHyperspace(X)=\CompactHyperspace(X)\cup\{\EmptySet\}
\]
の像測度を $\HyperspaceMeasure{\mu}=(S_{(\log 2)\mu})\Pushforward\SampleProbability$ とする．空集合は孤立点とする（\NamedRef{定義}{def:cloud-law}と\NamedRef{補題}{lem:cloud-poisson}）．基礎の稠密な点集合に原子を置き，その集合の異なる非空有限部分集合が冪空間の原子として異なる質量を持つようにCharatonik--Insallの積公式（\NamedRef{定理}{cit:hyperspace-measure}）を用いる．こうして選んだ全台確率測度 $\mu$ は弱位相で稠密な族をなす．各 $\mu$ と任意の非空コンパクト距離空間 $\MetricSpace{Y}{\rho}$ に対し，冪空間の同相写像 $F\colon\Kmetric{X}{d}\to\Kmetric{Y}{\rho}$ を $F(\EmptySet)=\EmptySet$ と拡張する．このとき $F$ が基礎の同相写像から誘導されるための必要十分条件は，ある確率測度 $\nu$ に対して $F\Pushforward\HyperspaceMeasure{\mu}=\HyperspaceMeasure{\nu}$ となることである（\NamedRef{定理}{prop:one-cloud-induced}）．

第\ref{sec:related}節では復元定理の具体例と冪空間測度の構成を扱う．第\ref{sec:sampling}節ではPoisson点過程を互いに素な部分へ制限し，独立性と標本集合の集中を示す．第\ref{sec:image}節では復元定理をグラフと印付き距離空間に適用し，距離比の実現，冪空間作用素の反復像，および冪空間測度からの基礎測度の復元を示す．

\subsection{復元定理から引き継ぐ条件}\label{sec:base-facts}
以下の閉対応は\NamedRef{命題}{prop:cloud-relation}の二条件 \eqref{eq:cloud-distance} と \eqref{eq:cloud-projections} を満たすものとする．後者は，任意の印 $(E,L)$ に対し，閉対応を $E\times L$ に制限しても両座標への射影がそれぞれ $E,L$ の上への写像となることをいう．基礎の閉集合を指定する場合には，この条件を残したまま極限を取る．

開 $r$-連鎖で結べることを $x\ScaleChainRelation{r}{d}y$ と書く．各歩幅が $r$ 以下の有限列で結べるときは $x\ClosedChainRelation{r}{d}y$ と書き，このときの $x$ の同値類を $\ClosedChainComponent{x}{r}{d}$ と書く．$\PackingNumber{s}(X,d)$ は異なる二点の距離が $s$ より大きい有限部分集合の最大点数とする．

次の補題を使うと，基礎空間の部分集合を閉包に置き換えたときの部分冪空間を求められる．

\begin{lemma}[{Michael \cite[Lemma~2.3.2, p.~156]{Michael1951}}]\label{cit:michael-closure}

非空コンパクト距離空間 $\MetricSpace{X}{d}$ と任意の部分集合 $D\subseteq X$ に対し，
\[
 \cl_{\CompactHyperspace(X)}(\CompactHyperspace(D))=\CompactHyperspace(\cl_X(D))
\]
が成り立つ．
\end{lemma}

\section{閉近傍と部分冪空間の例}\label{sec:related}

$\cong$ を同相の記号とする．本節では冪空間作用素 $\HyperspaceOperator\colon\MetricSpace{\GHSpace}{\GHDistance}\to\MetricSpace{\GHSpace}{\GHDistance}$ の距離と像について先行研究を比較し，復元定理の仮定と単点集合の挙動を具体例で調べる．開閉分割に沿う貼り合わせと，固定集合を含む部分冪空間への拡張を示す．第\ref{sec:sample-proof}節で導入した有限 Poisson 点過程を用いる．第\ref{sec:random-set-literature}節では，冪空間上の確率測度から強度を識別する問題と，確率幾何における粒子の識別との関係を述べる．

\paragraph*{関連研究}
\begin{theorem}[{Mikhailov \cite[Theorem~2, Proposition~10]{Mikhailov2018}}]\label{cit:hyperspace-nonexpansion}

非空コンパクト距離空間の等長類 $\xi,\eta\in\GHSpace$ に対し，
\[
 \GHDistance(\HyperspaceOperator(\xi),\HyperspaceOperator(\eta))\le\GHDistance(\xi,\eta)
\]
が成り立つ．もしも両方が等距離空間の等長類ならば，等号が成り立つ．
\end{theorem}

一方，著者（\cite[Theorem~5.1]{IshikiFiniteHyperspaces}）は有限超距離空間について，六点の $\MetricSpace{X}{d}$ と五点の $\MetricSpace{Y}{\rho}$ で $\GHDistance(\IsometryClass{X}{d},\IsometryClass{Y}{\rho})=3/2$，$\GHDistance(\HyperspaceOperator(\IsometryClass{X}{d}),\HyperspaceOperator(\IsometryClass{Y}{\rho}))=1$ となる例を構成した．著者の復元定理（\NamedRef{定理}{thm:reconstruction}）は $\GHDistance(\HyperspaceOperator(\IsometryClass{X}{d}),\HyperspaceOperator(\IsometryClass{Y}{\rho}))=0$ ならば $\GHDistance(\IsometryClass{X}{d},\IsometryClass{Y}{\rho})=0$ となることを示す．van Breugel--Costantini--Watsonの非等長性定理（\cite[Corollary~5, p.~55]{VanBreugelCostantiniWatson2004}）を二点以上のコンパクト距離空間 $\MetricSpace{X}{d}$ に適用すると，非空閉集合は全てコンパクトであるから $\IsometryClass{X}{d}\ne\HyperspaceOperator(\IsometryClass{X}{d})$ が従う．Abdullaev（\cite[Sections~2.3 and~3.2]{Abdullaev2026}）はこの比較を反復冪空間に拡張した．第\ref{sec:image}節では有限段の像 $\HyperspaceOperator^n(\GHSpace)$ 全体までの距離を扱う．

二つの基礎の復元について，著者（\cite[Theorems~3.3 and~4.2]{IshikiFiniteHyperspaces}）は有限強剛距離空間と有限超距離空間の場合を扱った．$\MetricSpace{X}{d},\MetricSpace{Y}{\rho}$ がともに有限強剛であるか，ともに有限超距離空間であれば，$\HyperspaceOperator(\IsometryClass{X}{d})=\HyperspaceOperator(\IsometryClass{Y}{\rho})$ から $\IsometryClass{X}{d}=\IsometryClass{Y}{\rho}$ が従う．ここで $\MetricSpace{X}{d}$ が\emph{強剛}であるとは，$0<d(x,y)=d(u,v)$ なら $\{x,y\}=\{u,v\}$ となることをいう．位相的な復元では，Illanes（\cite[proof of Theorem~4.4, pp.~53--55]{Illanes2011}）が，$\MetricSpace{X}{d},\MetricSpace{Y}{\rho}$ が連続体で $\MetricSpace{X}{d}$ が遺伝的非分解ならば，任意の冪空間の同相写像 $F$ が $F(\SingletonEmbedding{d}(X))=\SingletonEmbedding{\rho}(Y)$ を満たすことを示した．この場合，$F$ が等長なら単点集合族への制限が基礎の等長同型写像を与える．

冪空間の等長自己同型写像 $F$ 自身を基礎の写像 $f$ で $F(A)=f(A)$ と表す問題も研究されてきた．Bandt（\cite[Theorems~3 and~4]{Bandt1986}）は，連結かつ局所コンパクトで倍加条件と局所等長斉次性を満たす空間では，冪空間の双Lipschitz自己同相写像 $F$ が各非空有限集合 $A$ について $\Card(F(A))=\Card(A)$ を満たすことを示した．さらに狭義凸な有限次元ノルム空間では，等長自己同型写像 $F$ に対して基礎の等長同型写像 $f$ が存在し，任意の $A$ で $F(A)=f(A)$ となる．Foertsch（\cite[Theorem~2, p.~72]{Foertsch2005}）は，閉有界集合がコンパクトで，任意の二点を結ぶ測地線分が一意であり，測地完備かつ測地線が分岐しない距離空間でも，全ての非空コンパクト部分集合の冪空間について同じ結論を得た．Kurowski（\cite[Theorem~1, p.~127]{Kurowski2022}）は，一意測地性，測地完備性，測地線の非分岐性の三条件からこの結論を導いた．Aseev--Tetenov--Maksimova（\cite[Section~1, p.~149]{AseevTetenovMaksimova2005}）の例では，$\MetricSpace{X}{d}=\MetricSpace{\{a,b,c\}}{\EuclideanMetric}$，$a<b<c$ とすると，$\{a,c\}$ と $X$ だけを交換してもHausdorff距離は保たれる．\NamedRef{定理}{thm:reconstruction}では，$F$ が定める部分冪空間の対応をすべて一つの $f$ で実現する．\NamedRef{例}{ex:interval-pad}では $F(\{x\})=\{x,p\}$ $(x\in[0,1])$ であり，この例で全ての $(E,E')\in\SubspacePairs{F}$ について $f(E)=E'$ を満たす $f$ は恒等写像に限る．

CharatonikとInsallは\NamedRef{定理}{cit:hyperspace-measure}で，有限測度 $\mu$ から冪空間上の測度を構成した．この測度に空集合の質量を加えて正規化すると，閉集合 $K$ を避ける確率は $2^{-\mu(K)}$ になる．これは，強度 $(\log 2)\mu$ のPoisson点過程が $K$ に点を持たない確率に等しい（Durrett~\cite[Example~3.7.7]{Durrett2019}）．ここで基礎はコンパクト距離空間 $\MetricSpace{Z}{h}$ であり，有限個の標本点の集合は閉じている．一般の位相では，Charatonik--Insallの定理文（\cite[Theorem~3.1(1), p.~4756]{CharatonikInsall2016}）にあるBorel集合の可測性だけでは，閉集合全体に全測度が集中するとは限らない．例えば，二点のSierpiński空間 $E=\{0,1\}$ に開集合族 $\{\EmptySet,\{1\},E\}$ と数え上げ測度 $\mu$ を入れる．冪集合上の測度を $\widetilde M$ とすると，原論文の積公式から $\widetilde M(\{\{1\}\})=2^{\mu(\{1\})}-1=1$ であるが，$\{1\}$ は閉じていない．

Molchanov（\cite[Section~1.9.2, Theorem~4.1.10]{Molchanov2017}）は，閉集合を点とするPoisson点過程について，そこに現れる集合の和集合が定める確率測度を調べた．この構成で強度を単点集合族に集中させると，Charatonik--Insallの測度を上のように正規化したものが得られる（\NamedRef{補題}{lem:cloud-poisson}と\NamedRef{系}{cor:poisson-union-singletons}）．第\ref{sec:image}節では，積空間 $\MetricSpace{X\times Y}{d\bp\rho}$ の各閉対応 $C$ に，$\supp\mu_C=C$ を満たす確率測度 $\mu_C$ を連続に割り当てる（Repovš--Semenov--Ščepinの\NamedRef{定理}{cit:weak-selection}）．この選択により，閉対応の歪みを有限標本上の歪みの平均で近似できる（\NamedRef{命題}{prop:cloud-marked-distance}）．

閉対応のHausdorff極限における距離の誤差を見積もる．非空コンパクト距離空間 $\MetricSpace{X}{d},\MetricSpace{Y}{\rho}$ の最大積を $\MetricSpace{Z}{h}=\MetricSpace{X}{d}\bp\MetricSpace{Y}{\rho}$ とおく．$z=(x,y),w=(u,v)\in Z$ の距離の誤差を
$\Delta(z,w)=\abs{d(x,u)-\rho(y,v)}$ とする．非空コンパクト集合 $A\subseteq Z$ の\emph{歪み}を $\dis(A)=\max_{z,w\in A}\Delta(z,w)$ とし，$\dis(\EmptySet)=0$ とおく．こうして函数 $\dis\colon\ExtendedKmetric{Z}{h}\to\MetricSpace{[0,\infty)}{\EuclideanMetric}$ を得る．

\begin{lemma}[歪みの連続性]\label{lem:distortion-continuity}

任意の $A,B\in\ExtendedHyperspace(Z)$ に対して
\[
 \abs{\dis(A)-\dis(B)}\le4\ExtendedHausdorffDistance{h}(A,B)
\]
が成り立つ．特に $\dis$ は有界連続である．
\end{lemma}

\begin{proof}

$A,B\ne\EmptySet$ の場合はChowdhury--Mémoliの\NamedRef{補題}{cit:distortion-estimate}を適用する．$A\ne\EmptySet$，$B=\EmptySet$ の場合は
\[
 \abs{\dis(A)-\dis(\EmptySet)}
 =\dis(A)\le\diam(Z,h)<1+\diam(Z,h)
 =\ExtendedHausdorffDistance{h}(A,\EmptySet)
\]
となる．対称性と $\dis(\EmptySet)=0$ により残りの場合も従う．\end{proof}

\NamedRef{命題}{prop:cloud-relation}の閉対応 $C_n=\ApproximateCorrespondence{2^{-n}}$ が部分列に沿って $C_{n_j}\to R$ を満たすとき，\NamedRef{補題}{lem:distortion-continuity}は $\dis(R)\le 2^{-n_j}+4\HausdorffDistance{h}(C_{n_j},R)$ という誤差評価も与える．

基礎に孤立点がない場合，冪空間の等長同型写像は単点集合族を保つ（\NamedRef{命題}{prop:no-isolates}）．基礎がさらに全不連結なら，全ての有限集合の点数も保たれる（\NamedRef{系}{cor:cantor-cardinality}）．第\ref{sec:image}節では復元定理をGromov--Hausdorff距離に適用する．一方の基礎が有限であれば，その距離値の最小間隔から，冪空間作用素が印付き距離を保つ範囲を具体的に定められる（\NamedRef{定理}{thm:finite-gap}）．最後に，基礎の測度を指定する．異なる二つの強度で得た冪空間測度を保つ冪空間の同相写像は，単点集合族に制限すると基礎測度を保つ同相写像を誘導する（\NamedRef{系}{cor:cloud-singleton-measure}）．一つの冪空間測度を用いる場合には，基礎測度を選ぶことで，与えられた冪空間の同相写像そのものが基礎から誘導されるかを判定できる（\NamedRef{定理}{prop:one-cloud-induced}）．

グラフとの接点もある．Witzの\NamedRef{定理}{cit:graph-path-hausdorff}によれば，有限連結グラフ $G$ の頂点集合に道距離を入れた $\MetricSpace{V(G)}{d_G}$ では，その冪空間グラフ $\GraphHyperspace{G}$ の道距離が $\HausdorffDistance{d_G}$ に等しい．第\ref{sec:image}節では，非空有限頂点集合を全て用いるこの構成について，連結成分が有限個の局所有限グラフ $G$ は $\GraphHyperspace{G}$ から同型を除いて定まることを示す（\NamedRef{定理}{cor:graphs}）．

\begin{lemma}[{著者 \cite[Lemma~4.1]{IshikiFiniteHyperspaces}}]\label{cit:graded-subproducts}

単位元 $1$ をもつ可換モノイド $M$ 上に写像 $\deg\colon M\to\Z_{\ge1}$ を取る．もしも $\deg$ が任意の $u,v\in M$ に対して
\[
 \deg(uv)=\deg(u)\deg(v),\qquad \deg(u)=1\ \Longleftrightarrow\ u=1
\]
を満たすならば，有限族 $\{a_i\}_{i\in J}$ の全部分積 $\prod_{i\in S}a_i$ $(S\subseteq J)$ の多重集合は，因子 $a_i$ の多重集合を一意に定める．ここでは空積も一度数える．
\end{lemma}

著者の\NamedRef{補題}{cit:graded-subproducts}では次数によって因子を識別する．部分積からの因子の復元（\NamedRef{命題}{lem:finite-factors}）は印付き等長型について，この次数の仮定を外したものである．

\subsection{単点集合の像，閉球と開閉分割}

単点集合の像に孤立点が加わる例と，閉球の形を調べる際に共通近傍点が必要となる例を与える．続いて，開閉分割の各部分で得た写像を貼り合わせ，異なる部分をまたぐ距離を復元する．

\begin{example}\label{ex:two-points}

二点距離空間 $\MetricSpace{X}{d}$ の冪空間では，単点集合と二点集合を交換し，他の元を固定する写像は等長自己同型写像である．
\end{example}

\begin{proof}

$X=\{x,y\}$，$a=d(x,y)>0$ とおく．$A,B\in\{\{x\},\{y\},X\}$ が異なれば，対称差の一点と他方の集合との距離は $a$ であり，どの二点の距離も $a$ 以下である．従って $\HausdorffDistance{d}(A,B)=a$ である．特に $\{x\}$ と $X$ を入れ替える置換は全射で，この距離を保つ．\end{proof}

\begin{example}\label{ex:interval-pad}

$C=[0,1]$ とし，$d_C$ を $C$ 上のユークリッド距離 $\EuclideanMetric$ とする．$X=C\sqcup\{p\}$ 上の距離 $d$ を，$C$ 上では $d_C$，$x\in C$ に対しては $d(x,p)=1$ と定める．
$\Kmetric{X}{d}$ 上で，$\{p\}$ を固定し，各 $A\in\CompactHyperspace(C)$ と $A\cup\{p\}$ を交換する写像 $F$ は等長自己同型写像である．従って全ての $x\in C$ について $\{x\}$ は $\{x,p\}$ に移る．全ての $(E,E')\in\SubspacePairs{F}$ に対し $f(E)=E'$ を満たす基礎の等長同型写像 $f$ は恒等写像に限る．
\end{example}

\begin{proof}

$A\in\CompactHyperspace(C)$ に対して $A_0=A$，$A_1=A\cup\{p\}$ とおく．$\diam(C,d_C)=1$ かつ $d(p,C)=1$ なので，$i,j\in\{0,1\}$ について
\[
 \HausdorffDistance{d}(A_i,B_j)=
 \begin{cases}\HausdorffDistance{d_C}(A,B)&(i=j),\\1&(i\ne j),\end{cases}
 \qquad \HausdorffDistance{d}(A_i,\{p\})=1
\]
となる．従って $F(A_i)=A_{1-i}$，$F(\{p\})=\{p\}$ と置けば $F^2=\mathrm{id}$ であり，$F$ は等長である．

$p\in E$ ならば $A_0\subseteq E\iff A_1\subseteq E$ より $F(\CompactHyperspace(E))=\CompactHyperspace(E)$ となる．逆に $\EmptySet\ne E\subseteq C$ とし，$x\in E$ を取る．もしも $F(\CompactHyperspace(E))=\CompactHyperspace(E')$ なら，$F(\{x\})=\{x,p\}\subseteq E'$ より $\{p\}\in\CompactHyperspace(E')$ である．すると $F^{-1}(\{p\})=\{p\}\subseteq E$ となり矛盾する．従って $(E,E')\in\SubspacePairs{F}$ なら $E'=E$ であり，恒等写像は所要の条件を満たす．特に $(\{p\},\{p\})$ と $(\{x,p\},\{x,p\})$ が $\SubspacePairs{F}$ に属するので，同じ条件を満たす等長同型写像 $f$ は $f(p)=p$ および $f(x)\in\{x,p\}\setminus\{p\}=\{x\}$ を満たす．\end{proof}

\NamedRef{例}{ex:interval-pad}では，$0<a<1$ のとき $\{x,p\}$ $(x\in C)$ を含む閉 $a$-球はなく，$\{p\}$ はそれ自身を中心とする閉 $a$-球に入る．$\Pi_X(a)$ を，ある $y\in X$ について全ての $t\ge a$ で $\yoclosedball{F(\{x\})}{t}{\HausdorffDistance{d}}=\yoclosedball{\{y\}}{t}{\HausdorffDistance{d}}$ となる $x\in X$ の集合とする．著者の閉球の判定（\NamedRef{命題}{lem:cloud-balls}）により $\Pi_X(a)=\{p\}$ である．$\yoclosedball{p}{1}{d}=X$ なので $\Pi_X(1)=X$ となる．

距離空間 $\MetricSpace{X}{d}$，$r>0$，$x\in X$ について，開連鎖と閉連鎖の端点の違いを見ておく．隣り合う点に対する条件を $d(x_i,x_{i+1})\le r$ としたものを\emph{閉 $r$-連鎖}と呼ぶ．同様に $\ClosedChainComponent{x}{r}{d}=\{y\in X\mid x\ClosedChainRelation{r}{d}y\}$ を $x$ の\emph{閉 $r$-連鎖成分}という．

\begin{example}\label{ex:chain-endpoint}

$\MetricSpace{X}{d}=\MetricSpace{\{0,1,2\}}{\EuclideanMetric}$ では，開 $3/2$-連鎖成分は $X$ 一つである．尺度 $1$ では，開連鎖成分は三つの単点集合であり，閉連鎖成分は $X$ 一つである．
\end{example}

\begin{proof}

$d(0,1)=d(1,2)=1<3/2$ より $0\ScaleChainRelation{3/2}{d}1\ScaleChainRelation{3/2}{d}2$ である．同じ二辺は $d\le1$ も満たすから $\ClosedChainComponent{0}{1}{d}=X$ である．一方，$d(u,v)<1$ なら $u=v$ なので，開 $1$-連鎖 $x_0,\ldots,x_n$ は $x_i=x_0$ $(0\le i\le n)$ を満たす．よって $\OpenChainComponent{u}{1}{d}=\{u\}$ となる．\end{proof}

$A\in\CompactHyperspace(X)$ と $t,r>0$ に対し，$\setclosed{A}{t}{d}$ に交わる開 $r$-連鎖成分のうち，一点成分をなす点の全体を $W_0$，二点以上を持つ成分の和集合を $D_+$ とする．\NamedRef{命題}{lem:ball-support-counts}で閉球の成分数を求めるのに用いた二族
\[
 \mathcal U=\{L\subseteq W_0\mid A\subseteq\setclosed{L}{t}{d}\},\qquad
 \mathcal V=\{L\subseteq W_0\mid A\subseteq\setclosed{L\cup D_+}{t}{d}\}
\]
の大きさを四点の例で計算する．

\begin{example}\label{ex:ball-support-counts}

$X=\{u,v,p,q\}$ に，$c\in\{1,2\}$ に応じて，異なる二点間の距離を
\[
 \begin{aligned}
 d(u,v)&=1/4, & d(u,q)=d(v,q)&=1,\\
 d(p,q)&=c,   & d(u,p)=d(v,p)&=2
 \end{aligned}
\]
と定める．$r=1/2,\ t=1,\ A=\{u,p\}$ とする．このとき，$(\Card(\mathcal U),\Card(\mathcal V))$ は $c=2$ なら $(1,2)$，$c=1$ なら $(2,3)$ である．
\end{example}

\begin{proof}

非一点成分は $\{u,v\}$ だけで，$W_0=\{p,q\}$ である．点 $u$ を一点成分だけで覆うには $q$ を選ぶ必要がある．$c=2$ のとき $p$ を覆うには $p$ 自身が必要なので
\[
 \mathcal U=\{\{p,q\}\},\qquad \mathcal V=\{\{p\},\{p,q\}\}
\]
となる．$c=1$ のときは $q$ が $u,p$ の双方を覆い，この二族にそれぞれ $\{q\}$ が加わる．従って個数は順に $(1,2)$ と $(2,3)$ である．\end{proof}

\begin{example}\label{ex:ball-no-common-neighbor}

閉球の像に関する結果（\NamedRef{命題}{lem:unmarked-full-ball}）の仮定を満たす二点距離空間で，$B$ の全点を覆う共通近傍点が存在せず，$B$ の二点の閉 $t$-近傍が異なるものがある．
\end{example}

\begin{proof}

$\MetricSpace{X}{d}=\MetricSpace{\{x,y\}}{u}$，$u(x,y)=u(y,x)=1$，$u(x,x)=u(y,y)=0$，$0<t<1$ とし，$B=X$ とおく．\NamedRef{例}{ex:two-points}の交換 $F$ を $F(X)=\{x\}$ と選べば
\[
 F(\yoclosedball{X}{t}{\HausdorffDistance{d}})=\{\{x\}\}=\CompactHyperspace(\{x\})
\]
を得る．一方 $\yoclosedball{x}{t}{d}=\{x\}$，$\yoclosedball{y}{t}{d}=\{y\}$ で，両者は交わらない．\end{proof}

基礎を有限個の開閉部分に分け，対応する各部分の中で等長同型写像を取ったとする．それらが異なる部分の間でも距離を保つための条件を，閉球から求める．

\begin{proposition}[コンパクト距離空間の開閉分割の貼り合わせ]\label{lem:clopen-gluing}

非空コンパクト距離空間 $\MetricSpace{X}{d},\MetricSpace{Y}{\rho}$ の有限開閉分割を $X=\bigsqcup_i C_i,\ Y=\bigsqcup_i C'_i$ とする．冪空間の等長同型写像 $F\colon\Kmetric{X}{d}\to\Kmetric{Y}{\rho}$ が全ての $\CompactHyperspace(C_i)$ を $\CompactHyperspace(C'_i)$ に移すとする．$F_i=\RestrictionTo{F}{\CompactHyperspace(C_i)}$ とする．もしも各 $i$ で，全ての $(H,H')\in\SubspacePairs{F_i}$ に対して $f_i(H)=H'$ を満たす等長同型写像 $f_i\colon \MetricSpace{C_i}{d_{C_i}}\to\MetricSpace{C'_i}{\rho_{C'_i}}$ が存在するならば， $\RestrictionTo{f}{C_i}=f_i$ で定めた $f$ は等長同型写像であり，全ての $(E,E')\in\SubspacePairs{F}$ について $f(E)=E'$ を満たす．
\end{proposition}

\begin{proof}

分割が一部分だけなら主張は仮定から従う．各部分はコンパクトで，分割は有限なので，両分割で異なる部分間の全ての距離より小さい $a>0$ を取れる．$S\in\CompactHyperspace(C_i)$，$t\ge0$ とし，$\mathcal F_j=\yoclosedball{S}{t}{\HausdorffDistance{d}}\cap\CompactHyperspace(C_j)$ とおく．$\yoclosedball{S}{t}{\HausdorffDistance{d}}\cup\{\EmptySet\}$ の距離 $h_a$ を，非空な二元の間では $\HausdorffDistance{d}\wedge a$，一方だけが空集合なら $a$，両方が空なら $0$ と定める．各座標の制限距離を $h_{a,j}=\RestrictionTo{h_a}{(\mathcal F_j\cup\{\EmptySet\})^2}$ とする．写像
\[
 U_S\colon\IndexedMaxProduct_j\MetricSpace{\mathcal F_j\cup\{\EmptySet\}}{h_{a,j}}\to
 \MetricSpace{\yoclosedball{S}{t}{\HausdorffDistance{d}}\cup\{\EmptySet\}}{h_a},\qquad (D_j)_j\longmapsto\bigcup_jD_j
\]
を考える．$D_j\ne\EmptySet$ なら $D_j\subseteq \setclosed{S}{t}{d}$ かつ $S\subseteq \setclosed{D_j}{t}{d}$ なので和集合は値域に入る．像の二集合の距離が $a$ 未満なら，距離 $a$ 未満の点対は必ず同じ部分に属する．従って両集合の非空座標は一致し，その距離は座標のHausdorff距離の最大値に等しい．逆に座標距離の最大値が $a$ 未満なら，和集合の距離もその値以下である．切断後はいずれの距離も $a$ 以下なので，$U_S$ は等長埋め込みである．定義域と値域はともにコンパクトである．従ってFreudenthal--Hurewiczの\NamedRef{定理}{cit:compact-isometry}により，$U_S$ が全射であることは，この二つの空間の等長型が一致することと同値である．

像側の中心 $T$ についても $\mathcal F'_j(T)=\yoclosedball{T}{t}{\HausdorffDistance{\rho}}\cap\CompactHyperspace(C'_j)$ とおき，和集合写像 $U'_T$ を同様に定める．任意の $S\in\CompactHyperspace(C_i)$ で，$F$ が球と各部分冪空間を移すことから
\[
 F(\mathcal F_j)=F\bigl(\yoclosedball{S}{t}{\HausdorffDistance{d}}\bigr)\cap F(\CompactHyperspace(C_j))
                =\mathcal F'_j(F(S))
\]
である．$F$ を $\EmptySet\mapsto\EmptySet$ と延長すれば，各座標への制限の積は $U_S,U'_{F(S)}$ の定義域の間の等長同型写像を与え，$F$ 自身の制限は値域の間の等長同型写像を与える．従って前段の判定より，$U_S$ が全射であることと $U'_{F(S)}$ が全射であることは同値である．

$x\in C_i,\ y\in C_j,\ i\ne j$ とし，$t=d(x,y)$，$D=\yoclosedball{x}{t}{d}$，$T=F(\{x\})$，$D'=\setclosed{T}{t}{\rho}$ とおく．$\yoclosedball{\{x\}}{t}{\HausdorffDistance{d}}=\CompactHyperspace(D)$ であり，各開閉部分との交わりはコンパクトなので $U_{\{x\}}$ は全射である．従って $U'_T$ も全射であり，$F(\{y\})\in\mathcal F'_j(T)$ より $D'\setminus C'_i\ne\EmptySet$ である．各 $v\in D'\setminus C'_i$ に対して $T\cup\{v\}$ は $T$ の閉 $t$-球に属する．$U'_T$ の全射性より，この集合の $v$ を含む座標 $\{v\}$ も同じ球に属し，$T\subseteq\yoclosedball{v}{t}{\rho}$ である．このような $v$ を一つ固定する．$u\in D'\cap C'_i$ に対しては $\{u,v\}$ が $T$ の閉 $t$-球に属するので，その $C'_i$ 座標 $\{u\}$ も属する．従って $D'$ のどの一点も $T$ を覆い， $\yoclosedball{T}{t}{\HausdorffDistance{\rho}}=\CompactHyperspace(D')$ である．

$E=\{u\in C_i\mid\yoclosedball{u}{t}{d}=D\}$，$E'=\{v\in C'_i\mid\yoclosedball{v}{t}{\rho}=D'\}$ とする．\eqref{eq:pure-ball-criterion}から $F(\CompactHyperspace(E))=\CompactHyperspace(E')$ を得る．Michaelの\NamedRef{補題}{cit:michael-closure}により，両辺の閉包は $\CompactHyperspace(\cl_X(E))$ と $\CompactHyperspace(\cl_Y(E'))$ で対応する．従って $(\cl_X(E),\cl_Y(E'))\in\SubspacePairs{F_i}$ であり，また $\CompactHyperspace(D)\cap\CompactHyperspace(C_j)$ の像は $\CompactHyperspace(D')\cap\CompactHyperspace(C'_j)$ なので，$(D\cap C_j,D'\cap C'_j)\in\SubspacePairs{F_j}$ である．ゆえに $f_i(x)\in\cl_Y(E')$，$f_j(y)\in D'\cap C'_j$ である．$E'\times D'\subseteq\{(u,v)\in Y^2\mid\rho(u,v)\le t\}$ と右辺の閉性から $\rho(f_i(x),f_j(y))\le d(x,y)$ を得る．逆写像に適用して等号を得る．任意の $(H,H')\in\SubspacePairs{F}$ に対し $(H\cap C_i,H'\cap C'_i)\in\SubspacePairs{F_i}$ なので，$f_i(H\cap C_i)=H'\cap C'_i$ であり，和集合を取れば結論が従う．\end{proof}

\begin{corollary}[有限距離空間の貼り合わせ]\label{lem:finite-clopen-gluing}

非空有限距離空間 $\MetricSpace{X}{d},\MetricSpace{Y}{\rho}$ の分割 $X=\bigsqcup_{i\in I} C_i,\ Y=\bigsqcup_{i\in I} C'_i$ と，等長同型写像 $F\colon\Kmetric{X}{d}\to\Kmetric{Y}{\rho}$ を取る．
$F(\CompactHyperspace(C_i))=\CompactHyperspace(C'_i)$ とし，$F_i=\RestrictionTo{F}{\CompactHyperspace(C_i)}$ とおく．もしも各 $i$ で，全ての $(H,H')\in\SubspacePairs{F_i}$ に対して $f_i(H)=H'$ を満たす等長同型写像 $f_i\colon\MetricSpace{C_i}{d_{C_i}}\to\MetricSpace{C'_i}{\rho_{C'_i}}$ が存在するならば，
$\RestrictionTo{f}{C_i}=f_i$ で定める $f\colon\MetricSpace{X}{d}\to\MetricSpace{Y}{\rho}$ は等長同型写像であり，全ての $(E,E')\in\SubspacePairs{F}$ について $f(E)=E'$ を満たす．
\end{corollary}

\begin{proof}

有限距離空間の全ての部分集合は開閉なので，\NamedRef{命題}{lem:clopen-gluing}をこの分割に適用する．\end{proof}

\subsection{固定集合を含む部分冪空間}\label{sec:fixed-hyperspaces}

固定したコンパクト集合を全ての元に含ませたときにも閉近傍の復元公式が成り立つことを示す．これを用いて，二点以上を持つ基礎の冪空間と等長になり得ない部分冪空間を与える．
非空コンパクト距離空間 $\MetricSpace{X}{d}$ 上の反射的かつ対称な閉関係を $R$ とする．

$P\subseteq X$ を空でもよいコンパクト集合とし，$\ContainingHyperspace{P}{X}=\{A\in\CompactHyperspace(X)\mid P\subseteq A\}$ に $\HausdorffDistance{d}$ の制限を入れる．$\RestrictedVietorisRelation{P}{R}=\VietorisRelation{R}\cap(\ContainingHyperspace{P}{X})^2$ とおく．従って $\RelationImage{\RestrictedVietorisRelation{P}{R}}{\{A\}}=\RelationImage{\VietorisRelation{R}}{\{A\}}\cap\ContainingHyperspace{P}{X}$ である．

\begin{lemma}\label{lem:graph-power}

正整数 $k$ に対し，冪空間の二点が $\VietorisRelation{R}$ による $k$ 歩で結ばれることと，$\VietorisRelation{R^k}$ で関係することは同値である．両端が $P$ を含む場合には，途中の集合も全て $P$ を含むように取れる．
\end{lemma}

\begin{proof}

Goy--Petrişan--Aiguierの合成公式（\NamedRef{命題}{cit:vietoris}）を用いると，各 $j=1,\ldots,k-1$ に対して $\VietorisRelation{R^{j+1}}=\VietorisRelation{R}\circ \VietorisRelation{R^j}$ であり，従って $\VietorisRelation{R^k}=\VietorisRelation{R}^k$ となる．$A_0,\ldots,A_k$ をその道とし，$P\subseteq A_0\cap A_k$ とする．反射性より
\[
 A_{j+1}\cup P\subseteq \RelationImage{R}{A_j}\cup \RelationImage{R}{P}=\RelationImage{R}{A_j\cup P}
\]
であり，$j,j+1$ を交換した包含も成り立つ．従って $\{A_j\cup P\}_{0\le j\le k}$ は同じ両端を結ぶ $\ContainingHyperspace{P}{X}$ 内の道である．\end{proof}

\begin{proposition}\label{lem:fixed-neighborhood}

非空コンパクト距離空間の有限族 $\{\MetricSpace{X_i}{d_i}\}_{i\in I}$ に，空でもよいコンパクト集合 $P_i\subseteq X_i$ と反射的かつ対称な閉関係 $R_i\subseteq S_i\subseteq X_i^2$ を取る．$R_i$ は対角線の近傍を含み，$\Card(X_i)\ge2$ のとき $X_i\setminus P_i$ の各点は自分と異なる点と $R_i$ で隣接するとする．もしも各 $A_i\in\mathcal P_i=\ContainingHyperspace{P_i}{X_i}$ について $\RelationImage{R_i}{\RelationImage{S_i}{A_i}}=X_i$ ならば，最大積 $\IndexedMaxProduct_i\MetricSpace{\mathcal P_i}{\RestrictionTo{\HausdorffDistance{d_i}}{\mathcal P_i^2}}$ の距離と二つの積関係 $\prod_i\RestrictedVietorisRelation{P_i}{R_i}$，$\prod_i\RestrictedVietorisRelation{P_i}{S_i}$ から，各 $(A_i)_i$ に対して $\prod_i\ContainingHyperspace{P_i}{\RelationImage{S_i}{A_i}}$ が定まる．
\end{proposition}

\begin{proof}

一座標で添字を省く．著者の支配集合族の識別法（\NamedRef{命題}{lem:dominating-family}の証明）にならい， $W(A)=\RelationImage{\RestrictedVietorisRelation{P}{R}}{\{A\}}$，$\mathcal Z=\{B\in\mathcal P\mid \RelationImage{R}{B}=X\}$ とする．$\mathcal Z=W(X)$ は $\RestrictedVietorisRelation{P}{R}$ のクリークである．他の候補も $W(A)\times W(A)\subseteq\RestrictedVietorisRelation{P}{R}$ となるものに限る．$P\subseteq A$ なので，任意の $u\in L=\RelationImage{R}{A}$ に対して $A\cup\{u\}\in W(A)$ である．$L\ne X$ のとき，比較に使う $B\cup D$ は $P$ を含む．ここで $D$ は，$d(u,v)<b\Rightarrow(u,v)\in R$ となる $b>0$ を取り，$X\setminus L$ の中に選んだ有限開 $b$-ネットである．$z\in D$ は $P\subseteq L$ の外にあるから，自分と異なる隣接点を持つ．$X\setminus\{z\}$ の有限開 $b$-ネットに $z$ と異なるその隣接点を加えた集合を $K$ とする．$K\cup P$ を用いれば，$z\notin K\cup P$ であり，$d(z,K\cup P)>0$ となる．従って十分小さい $s>0$ に対して $\mathcal Z$ の中の $s$-分離集合の最大点数は $W(A)$ におけるそれを上回り，$\mathcal Z$ を識別できる．

$\mathcal D(A)=\{Z\in\mathcal Z\mid Z\subseteq\RelationImage{S}{A}\}$ の最大元はやはり $\RelationImage{S}{A}$ である．$P\subseteq C\subseteq\RelationImage{S}{A}$ なら $B=A\cap\RelationImage{S}{C}$ は $P$ を含む．従って著者の閉近傍の復元公式（\NamedRef{命題}{lem:neighborhood}の証明）は
\[
 \ContainingHyperspace{P}{\RelationImage{S}{A}}
   =\bigcup_{\mathcal D(B)\subseteq\mathcal D(A)}\RelationImage{\RestrictedVietorisRelation{P}{S}}{\{B\}}
\]
となる．各座標で切断距離を保つ写像とその像から離れた点を上のように取れるので，著者の積における閉近傍の復元公式（\NamedRef{系}{cor:product-neighborhood}）と同じ座標ごとの議論が適用できる．\end{proof}

\begin{corollary}\label{lem:fixed-rectangle}

$\{\MetricSpace{X_i}{d_i}\}_{i\in I}$ を連結な非空コンパクト距離空間の有限族とし，少なくとも一つは二点以上を持つとする．非空コンパクト距離空間の有限族 $\{\MetricSpace{Y_j}{\rho_j}\}_{j\in J}$ と，各 $j$ のコンパクト集合 $P_j\subseteq Y_j$ を取る．$P_j$ は空でもよい．もしも等長同型写像
\[
 G\colon\IndexedMaxProduct_i\Kmetric{X_i}{d_i}
       \to
       \IndexedMaxProduct_j\MetricSpace{\ContainingHyperspace{P_j}{Y_j}}{\HausdorffDistance{\rho_j}}
\]
が存在するならば，任意の $x_i\in X_i$ に対して，$x_i\in E_i\subseteq X_i$ と $P_j\subseteq E'_j\subseteq Y_j$ を満たすコンパクト集合を，
\[
 G\!\left(\prod_i\CompactHyperspace(E_i)\right)
       =\prod_j\ContainingHyperspace{P_j}{E'_j}
\]
かつ少なくとも一つの $i$ で $E_i\subsetneq X_i$ となるように取れる．
\end{corollary}

\begin{proof}

$0<t<\max_i\diam(X_i,d_i)$ とし，$R_i=\ThresholdRelation{t}{d_i},\ R'_j=\ThresholdRelation{t}{\rho_j}$ とおく．$m$ を $R_i$ の道直径の最大値とする．各因子の連結性とコンパクト性により $2\le m<\infty$ である（\NamedRef{命題}{lem:proper-rectangle}の証明）．左の積の任意の二点が距離 $t$ 以下の $m$ 歩で結ばれるので，$G$ は等長同型写像なので，右の積でも同じことが成り立つ．\NamedRef{補題}{lem:graph-power}より，$P_j=\EmptySet$ なら両端を $\{u\},\{v\}$ として $(R'_j)^m[\{u\}]=Y_j$ を，$P_j\ne\EmptySet$ なら両端を $P_j,P_j\cup\{v\}$ として $(R'_j)^m[P_j]=Y_j$ を得る．従って二点以上ある座標の $P_j$ の外の点には自分と異なる隣接点がある．また全ての $A'_j\in\ContainingHyperspace{P_j}{Y_j}$ に対して $(R'_j)^m[A'_j]=Y_j$ である．$G$ は閾値関係とその $(m-1)$ 乗を保ち，\NamedRef{補題}{lem:graph-power}により後者は座標ごとの $(m-1)$ 乗の制限された持ち上げの積である．そこで $S_i=R_i^{m-1}$，$S'_j=(R'_j)^{m-1}$ とし，道直径が $m$ の因子を $\ell$ とする．全ての $i$ で $z_i=x_i$ とし，$\RelationImage{S_\ell}{\{x_\ell\}}=X_\ell$ のときだけ，ある $v$ と $(z_\ell,v)\notin S_\ell$ を満たす頂点 $z_\ell$ に取り直す．対称性より $x_i\in E_i=\RelationImage{S_i}{\{z_i\}}$ で，$E_\ell\subsetneq X_\ell$ である．$(A'_j)_j=G((\{z_i\})_i)$，$E'_j=\RelationImage{S'_j}{A'_j}$ とおいて\NamedRef{命題}{lem:fixed-neighborhood}を用いればよい．\end{proof}

指定した点を含む最小のコンパクト集合を選ぶ議論を，像側で全ての元が一つの固定集合を含む場合に適用する．

\begin{proposition}[固定集合を含む部分冪空間との非等長性]\label{thm:required}

$\MetricSpace{U}{d_U}$ を二点以上を持つコンパクト距離空間とし，$P$ を非空コンパクト距離空間 $\MetricSpace{V}{d_V}$ の非空コンパクト部分集合とする．
このとき $\Kmetric{U}{d_U}$ と $\Kmetric{V}{d_V}$ の部分空間 $\MetricSpace{\ContainingHyperspace{P}{V}}{\RestrictionTo{\HausdorffDistance{d_V}}{\ContainingHyperspace{P}{V}^2}}$ は等長にならない．
\end{proposition}

\begin{proof}

背理法で示す．等長同型写像 $G\colon\Kmetric{U}{d_U}\to\MetricSpace{\ContainingHyperspace{P}{V}}{\RestrictionTo{\HausdorffDistance{d_V}}{\ContainingHyperspace{P}{V}^2}}$ が存在すると仮定する．$r>0$ における両基礎の開連鎖成分数を $k,\ell$ とする．$\ContainingHyperspace{P}{V}$ の元の支持は $S_r^{d_V}(P)\subseteq S\subseteq\{0,\ldots,\ell-1\}$ の全てである．実際，余分に指定した各成分から一点を $P$ に加えればよい．同じ支持の $A,B$ を\NamedRef{命題}{lem:chain-support}の鎖 $A_0,\ldots,A_m$ で結ぶと，
\[
 A=A_0\cup P,\quad B=A_m\cup P,\quad
 \HausdorffDistance{d_V}(A_j\cup P,A_{j+1}\cup P)
 \le\HausdorffDistance{d_V}(A_j,A_{j+1})<r
\]
となる．従って各支持がちょうど一つの成分を与える．$G$ の両側で数えれば $2^k-1=2^{\ell-\Card(S_r^{d_V}(P))}$ となる．左辺は奇数だから両辺は $1$，特に $k=1$ である．全尺度でこれが成り立つので\NamedRef{系}{lem:chain-intersection}より $\MetricSpace{U}{d_U}$ は連結である．

$x\in U$ に対し，$x\in H$，$P\subseteq H'$，$G(\CompactHyperspace(H))=\ContainingHyperspace{P}{H'}$ を満たすコンパクト集合の組を全て取る．全空間の組がその中にあり，$E=\bigcap H$，$E'=\bigcap H'$ は $x\in E$，$P\subseteq E'$ を満たす．全単射性より
\[
 G(\CompactHyperspace(E))=\bigcap\ContainingHyperspace{P}{H'}=\ContainingHyperspace{P}{E'}
\]
なので，この組も候補である．制限写像に先の成分数の計算を用いれば $\MetricSpace{E}{(d_U)_E}$ は連結である．$\Card(E)\ge2$ なら\NamedRef{系}{lem:fixed-rectangle}から，もう一つの候補 $D,D'$ で $x\in D\subsetneq E$ となるものを得る．定義上 $E\subseteq D$ でもあるから矛盾する．よって $E=\{x\}$ である．$P\in\ContainingHyperspace{P}{E'}=\{G(\{x\})\}$ より，任意の $x\in U$ に対して $G(\{x\})=P$ となる．相異なる二点を取れば $G$ の単射性に反する．\end{proof}
\subsection{コンパクト集合を標本とするPoisson点過程}\label{sec:random-set-literature}

非空コンパクト距離空間 $\MetricSpace{Z}{h}$ を固定する．第\ref{sec:random-sets}節では $Z$ の点を標本として，その台が定める確率測度 $\HyperspaceMeasure{\mu}$ を構成した．ここでは $Z$ のコンパクト集合を標本とし，それらの和集合が定める確率測度から強度をどこまで復元できるかを調べる．特に単点集合に集中する強度について，$\mu\mapsto\HyperspaceMeasure{t\mu}$ が閉埋込みを与えることを示す．これを用いて，台を指定した冪空間測度を連続に選ぶ．最後に，ユークリッド空間上の定常Booleanモデルと比較する．

次に，点の動く空間を $\MetricSpace{Z}{h}$ からその冪空間 $\Kmetric{Z}{h}$ に替える．$\Kmetric{Z}{h}$ 上の有限Borel測度 $\Lambda$ を取り，Poisson点過程の定義に
\[
 (E,\mathcal E,\alpha)=(\CompactHyperspace(Z),\Bor(\CompactHyperspace(Z)),\Lambda)
\]
を代入する．得られる可測写像を $\Xi_\Lambda\colon\Omega\to(\FiniteConfigurations(\CompactHyperspace(Z)),\ConfigurationSigmaAlgebra{\CompactHyperspace(Z)})$ と書く．$\Xi_\Lambda(\omega)$ の各点は $Z$ の非空コンパクト部分集合である．

\begin{lemma}[和集合を取る写像の可測性]\label{lem:poisson-union-measurable}

強度 $\Lambda$ のPoisson点過程 $\Xi_\Lambda$ の各実現に対し，そこに現れる有限個のコンパクト集合の和集合を取る写像
\[
 U_\Lambda\colon\Omega\to\ExtendedHyperspace(Z),\qquad
 U_\Lambda(\omega)=\bigcup_{L\in\supp(\Xi_\Lambda(\omega))}L
\]
は可測である．空の配置の和集合は $\EmptySet$ とする．
\end{lemma}

\begin{proof}

開集合 $O\subseteq Z$ に対し，$\HitFamily{O}$ は $\Kmetric{Z}{h}$ で開であり，
\[
 U_\Lambda^{-1}(\HitFamily{O})
 =\{\omega\in\Omega\mid\Xi_\Lambda(\omega)(\HitFamily{O})>0\}\in\mathcal F
\]
である．$\HitFamily{O}$ はSchneider--Weilの\NamedRef{補題}{cit:fell-generators}における生成族の元であるから，$U_\Lambda$ は可測である．\end{proof}

\NamedRef{補題}{lem:poisson-union-measurable}より，和集合が $\ExtendedKmetric{Z}{h}$ 上に定めるBorel確率測度を $\UnionMeasure{\Lambda}=(U_\Lambda)\Pushforward\SampleProbability$ と書ける（Molchanov~\cite[Section~1.9.2, pp.~170--171]{Molchanov2017}）．

\begin{proposition}[{MolchanovのPoisson表示，\cite[Theorem~4.1.10, Eq.~(4.1.5), pp.~384--385]{Molchanov2017}}]\label{cit:poisson-union-avoidance}

非空コンパクト距離空間 $\MetricSpace{Z}{h}$ の冪空間 $\Kmetric{Z}{h}$ 上の有限Borel測度を $\Lambda$ とする．強度 $\Lambda$ のPoisson点過程に現れる集合の和集合が定める確率測度 $\UnionMeasure{\Lambda}$ は，全てのコンパクト集合 $K\subseteq Z$ について
\[
 \UnionMeasure{\Lambda}(\HitFamily{K}^{c})=\exp\bigl(-\Lambda(\HitFamily{K})\bigr)
\]
を満たす．左辺の補集合は $\ExtendedHyperspace(Z)$ で取る．
\end{proposition}

単点埋込み $\SingletonEmbedding{h}\colon\MetricSpace{Z}{h}\to\Kmetric{Z}{h}$，$\SingletonEmbedding{h}(z)=\{z\}$ は連続である．Last--Penroseの写像定理（\NamedRef{定理}{cit:poisson-mapping}）により，$\Xi_\Lambda(\omega)=(\SingletonEmbedding{h})\Pushforward\eta_\alpha(\omega)$ とおくと，その強度は $\Lambda=(\SingletonEmbedding{h})\Pushforward\alpha$ である．この配置に現れる単点集合の和集合は
\[
 \bigcup_{K\in\supp(\Xi_\Lambda(\omega))}K
 =\bigcup_{z\in\supp(\eta_\alpha(\omega))}\{z\}=S_\alpha(\omega)
\]
である．特に $\alpha=(t\log 2)\mu$ とおくと
\begin{equation}\label{eq:singleton-union-law}
 \HyperspaceMeasure{t\mu}=\UnionMeasure{(\SingletonEmbedding{h})\Pushforward\alpha}
\end{equation}
を得る．

\begin{lemma}[{Molchanov \cite[Proposition~4.1.13, p.~386]{Molchanov2017}}]\label{cit:poisson-union-convergence}

非空コンパクト距離空間 $\MetricSpace{Z}{h}$ に対し，$\Lambda_n,\Lambda$ を $\Kmetric{Z}{h}$ 上の有限Borel測度とする．このとき弱収束について
\[
  \UnionMeasure{\Lambda_n}\Rightarrow \UnionMeasure{\Lambda}
  \quad\Longleftrightarrow\quad \Lambda_n\Rightarrow\Lambda
\]
が成り立つ．
\end{lemma}

各 $m\ge1$ について $\UnionMap{m}\colon\ExtendedHyperspace(Z)^m\to\ExtendedHyperspace(Z)$ を $\UnionMap{m}(L_0,\ldots,L_{m-1})=\bigcup_{0\le j<m} L_j$ とする．各コンパクト集合 $K\subseteq Z$ に対し，$(\UnionMap{m})^{-1}(\HitFamily{K}^{c})=(\HitFamily{K}^{c})^m$ である．Molchanovの\NamedRef{命題}{cit:poisson-union-avoidance}より，積測度によるこの逆像の測度は $\exp(-\Lambda(\HitFamily{K})/m)^m=\exp(-\Lambda(\HitFamily{K}))$ である．Choquetの\NamedRef{定理}{cit:choquet-uniqueness}を用いれば，
\[
 \UnionMeasure{\Lambda}=(\UnionMap{m})\Pushforward(\UnionMeasure{\Lambda/m})^{\otimes m}
\]
となる．従ってこれらの確率測度は和集合について無限分解可能である．また，$\Kmetric{Z}{h}$ はコンパクトなので，強度に対する漠収束は弱収束に一致する．

\begin{lemma}[基礎測度から冪空間測度への閉埋込み]\label{lem:cloud-law-embedding}

非空コンパクト距離空間 $\MetricSpace{Z}{h}$ と $t>0$ を固定する．$\mu\mapsto \HyperspaceMeasure{t\mu}$ は弱位相に関して $\ProbabilityMeasures(Z)$ から $\ProbabilityMeasures(\ExtendedHyperspace(Z))$ への閉埋込みである．
\end{lemma}

\begin{proof}

$c=t\log 2>0$，$\lambda_\mu=c(\SingletonEmbedding{h})\Pushforward\mu$ とおく．単点埋込みは閉埋込みなので $\mu\mapsto\lambda_\mu$ は弱位相について連続かつ単射である．定義域 $\ProbabilityMeasures(Z)$ はコンパクト（Parthasarathyの\NamedRef{補題}{cit:weak-compactness}）で，有限測度の弱位相はHausdorffであるから，この写像は閉埋込みである．従って\eqref{eq:singleton-union-law}とMolchanovの\NamedRef{補題}{cit:poisson-union-convergence}より
\[
 \HyperspaceMeasure{t\mu_n}\Rightarrow\HyperspaceMeasure{t\mu}
 \quad\Longleftrightarrow\quad \lambda_{\mu_n}\Rightarrow\lambda_\mu
 \quad\Longleftrightarrow\quad \mu_n\Rightarrow\mu
\]
を得る．定数列に適用すれば単射性が従う．\NamedRef{補題}{cit:weak-compactness}より両側の確率測度の空間は距離化可能であり，像はコンパクトなので閉である．\end{proof}

この固定した $t>0$ と任意の $\mu\in\ProbabilityMeasures(Z)$ について，各閉集合 $K\subseteq Z$ に対する基礎測度の値は，回避確率\eqref{eq:cloud-avoid}から
\[
 \mu(K)=-t^{-1}\log_2\HyperspaceMeasure{t\mu}(\HitFamily{K}^{c})
\]
と読み取れる．

\begin{lemma}[台を指定した冪空間測度]\label{lem:cloud-law-selection}

非空コンパクト距離空間 $\MetricSpace{Z}{h}$ に対し，$C\in\CompactHyperspace(Z)$ を台に持つ確率測度 $\mu_C$ を $C$ について連続に選べる．この選択に対して
\[
  \Lambda\colon\Kmetric{Z}{h}\to\ProbabilityMeasures(\ExtendedHyperspace(Z)),
                 \qquad \Lambda(C)=\HyperspaceMeasure{\mu_C}
\]
は位相的埋込みであり，その像上の逆写像は冪空間測度の台における包含に関する最大元を返す．
\end{lemma}

\begin{proof}

Repovš--Semenov--Ščepinの連続選択定理（\NamedRef{定理}{cit:weak-selection}）が与える写像を $s$ とし，$\mu_C=s(C)$ と置く．$\Lambda$ は $C\mapsto s(C)\mapsto \HyperspaceMeasure{s(C)}$ の合成だから\NamedRef{補題}{lem:cloud-law-embedding}より連続である．\NamedRef{補題}{lem:cloud-law-support}より
\[
 \bigcup_{A\in\supp\Lambda(C)} A=C,\qquad C\in\supp\Lambda(C)
\]
を得る．従って $C$ は $\supp\Lambda(C)$ の最大元として $\Lambda(C)$ から一意に定まる．値域はParthasarathyの\NamedRef{補題}{cit:weak-compactness}よりHausdorffであり，コンパクト空間からHausdorff空間への連続単射はその像への同相写像なので，この復元操作は像上で連続である．\end{proof}

$\ExtendedHyperspace(Z)$ 上のBorel確率測度 $Q$ と閉集合 $K\subseteq Z$ に対し，$\CapacityFunctional{Q}(K)=Q(\HitFamily{K})$ は $K$ と交わる確率である．例えば $K_1,K_2\subseteq Z$ が閉ならば，$\CapacityFunctional{Q}(K_1)+\CapacityFunctional{Q}(K_2)-\CapacityFunctional{Q}(K_1\cup K_2)$ は $K_1,K_2$ の双方に当たる確率である．このような差を反復したときの符号条件は，Choquetの容量論（\cite[Chapter~III]{Choquet1954}）に現れる．Matheronの初期の講義録と専門書（\cite{Matheron1969,Matheron1975}），Kendallの論考（\cite[pp.~322--376]{Kendall1974}），Bocșanの研究書（\cite{Bocsan1986}）はランダム集合の基礎を扱う．有限基礎の場合から一般のランダム閉集合，Choquet積分，弱収束に進む入門としてNguyen（\cite[pp.~109, 131, 157]{Nguyen2006}）がある．日本語では間瀬・武田（\cite[第2章，第5.1節]{MaseTakeda2001}）が空間点過程とランダム閉集合を扱っている．

ユークリッド空間 $\MetricSpace{\R^d}{\EuclideanMetric}$ の非空コンパクト部分集合全体を $\mathcal C_d$ と書く．$\nu$ を $\MetricSpace{\mathcal C_d}{\HausdorffDistance{\EuclideanMetric}}$ 上のBorel確率測度，$\gamma>0$ とし，$\lambda_d$ をLebesgue測度とする．$\tau_x L=\{x+y\mid y\in L\}$ とおく．粒子の位置と形の組 $(x,L)$ は $\R^d\times\mathcal C_d$ の点であり，それが占める集合は $\tau_x L$ である．

$\R^d\times\mathcal C_d$ 上の局所有限な数え上げ測度の空間を $\LocallyFiniteConfigurations(\R^d\times\mathcal C_d)$ と書く．ここで局所有限とは，各有界なBorel集合 $B\subseteq\R^d$ について母点窓 $B\times\mathcal C_d$ に有限個の点を持つことをいい，Borel集合の計数写像が生成する $\sigma$-代数を入れる．強度 $\gamma(\lambda_d\otimes\nu)$ のPoisson点過程を可測写像 $\Xi_{\gamma,\nu}\colon\Omega\to\LocallyFiniteConfigurations(\R^d\times\mathcal C_d)$ とし，その像測度を $\Pi_{\gamma,\nu}=(\Xi_{\gamma,\nu})\Pushforward\SampleProbability$ と書く．この強度の全質量は無限であり，第\ref{sec:random-sets}節の有限配置とは値を取る配置空間が異なる．有界なBorel集合 $B\subseteq\R^d$ に対し，可測写像 $N_B\colon\Omega\to\Nzero$ を $N_B(\omega)=\Xi_{\gamma,\nu}(\omega)(B\times\mathcal C_d)$ とおけば，$(N_B)\Pushforward\SampleProbability=\PoissonMeasure(\gamma\lambda_d(B))$ である．

コンパクト集合 $K\subseteq\R^d$ に対して
\[
 v_\nu(K)=\int_{\mathcal C_d}\lambda_d(\{x\in\R^d\mid \tau_x L\cap K\ne\EmptySet\})\,d\nu(L)
\]
とおく．全ての $r>0$ で $v_\nu(\yoclosedball{0}{r}{\EuclideanMetric})<\infty$ とする（Last--Penrose~\cite[Eq.~(17.10)]{LastPenrose2017}）．母点窓の計数とは別に，可測写像 $H_K\colon\Omega\to\Nzero\cup\{\infty\}$ を
\[
 H_K(\omega)=\Xi_{\gamma,\nu}(\omega)(\{(x,L)\mid\tau_xL\cap K\ne\EmptySet\})
\]
とおく．この仮定により $(H_K)\Pushforward\SampleProbability=\PoissonMeasure(\gamma v_\nu(K))$ であり，$\infty$ の質量は零である．$K_m=\yoclosedball{0}{m+1}{\EuclideanMetric}$ $(m\in\Nzero)$ と置けば
\[
 \SampleProbability\left(\bigcap_{m\in\Nzero}\{\omega\mid H_{K_m}(\omega)<\infty\}\right)=1
\]
となる．任意の有界窓はある $K_m$ に含まれるので，この一つの集合上では全ての有界窓に当たるコンパクト粒子が有限個であり，その和集合は閉じている．

閉集合全体を $\mathcal F(\R^d)$ と書いてFellのBorel構造を入れ，写像 $u\colon\LocallyFiniteConfigurations(\R^d\times\mathcal C_d)\to\mathcal F(\R^d)$ を $u(\xi)=\cl_{\R^d}\left(\bigcup_{(x,L)\in\supp\xi}\tau_xL\right)$ と定める．開集合 $U\subseteq\R^d$ に対し $D_U=\{(x,L)\mid\tau_xL\cap U\ne\EmptySet\}$ は平行移動の連続性から開であり，
\[
 \{\xi\mid u(\xi)\cap U\ne\EmptySet\}=\{\xi\mid\xi(D_U)>0\}
\]
となる．Schneider--Weilの\NamedRef{補題}{cit:fell-generators}を $E=\R^d$ に用いれば，この逆像式で $u$ の可測性が従う．上の確率1の集合では和集合が閉じているから，$u$ の閉包は $\Pi_{\gamma,\nu}$ に関してほとんど確実に省ける．和集合が定める確率測度を $P_{\gamma,\nu}=u\Pushforward\Pi_{\gamma,\nu}$ とおく．このPoisson粒子の和集合を\emph{定常Booleanモデル}という．

\begin{theorem}[{Last--Penrose \cite[Theorem~17.3, Eq.~(17.6), p.~180]{LastPenrose2017}}]\label{cit:boolean-avoidance}

$\gamma>0$ を母点の強度，$\nu$ を粒子空間 $\MetricSpace{\mathcal C_d}{\HausdorffDistance{\EuclideanMetric}}$ 上のBorel確率測度とし，全ての $r>0$ で $v_\nu(\yoclosedball{0}{r}{\EuclideanMetric})<\infty$ とする．この定常Booleanモデルの確率測度 $P_{\gamma,\nu}$ は，各非空コンパクト集合 $K\subseteq\R^d$ に対し
\[
 P_{\gamma,\nu}(\{A\in\mathcal F(\R^d)\mid A\cap K=\EmptySet\})
   =\exp(-\gamma v_\nu(K))
\]
を満たす．
\end{theorem}

Last--Penroseの\NamedRef{定理}{cit:boolean-avoidance}では，$\tau_xL\cap K\ne\EmptySet$ となる $x$ の集合は $\{k-\ell\mid k\in K,\,\ell\in L\}$ である．原著の式に現れる $\{\ell-k\mid k\in K,\,\ell\in L\}$ とこの集合は原点に関して対称なので，Lebesgue測度が等しい．Poisson点過程からこの構成を導くには，Chiu--Stoyan--Kendall--Mecke（\cite[Chapters~2, 3, 6]{ChiuStoyanKendallMecke2013}）およびWeil編の講義録（\cite[pp.~185--245]{Weil2007}）を参照されたい．

可測な中心 $c\colon\mathcal C_d\to\R^d$ を $c(\tau_x L)=x+c(L)$ となるように固定し，$g_c(L)=\tau_{-c(L)}L$ とおく．

\begin{theorem}[{Last--Penrose \cite[Lemma~17.9, Theorem~17.10, pp.~183--185]{LastPenrose2017}}]\label{cit:boolean-centered-grains}

母点の強度を $\gamma,\gamma'>0$，粒子の確率測度をそれぞれ $\nu,\nu'$ とする二つの定常Booleanモデルを考える．
\[
 v_\mu(\yoclosedball{0}{r}{\EuclideanMetric})<\infty
            \qquad(r>0,\ \mu\in\{\nu,\nu'\})
\]
とする．全ての $K\in\mathcal C_d$ で両モデルの回避確率が等しければ，
\[
 \gamma=\gamma',\qquad (g_c)\Pushforward\nu=(g_c)\Pushforward\nu'
\]
である．
\end{theorem}

Last--Penroseの\NamedRef{定理}{cit:boolean-centered-grains}で中心を揃えるのは，粒子を平行移動しても，その分だけ母点を移すことで同じ集合が得られるためである．\NamedRef{系}{cor:poisson-union-singletons}では，粒子そのものを $\Kmetric{Z}{h}$ の点とする．任意の非空コンパクト距離空間 $\MetricSpace{Z}{h}$ で，$\Lambda(\HitFamily{K})$ の値からこの空間上の強度 $\Lambda$ が定まる．

点配置を測度として扱う一般論は，Kingman（\cite[Chapter~2]{Kingman1993}），Daley--Vere-Jones（\cite{DaleyVereJones2003,DaleyVereJones2008}），Kallenberg（\cite{Kallenberg1986,Kallenberg2017}）にある．和集合については，独立な二つの配置がともに $K$ に当たらない確率が，各々の回避確率の積となる（\NamedRef{系}{cor:cloud-superposition}）．Molchanov（\cite[pp.~29--65]{Molchanov1993Unions}）はこの積構造を用いて和集合に関する無限分解可能性と正規化した和集合の極限を扱った．ランダム測度とランダム集合の弱収束はKallenberg（\cite{Kallenberg2002}）が，点過程の収束を通じた極値の解析はResnick（\cite{Resnick1987}）が扱っている．

Booleanモデルを調べるときは，和集合が既知の窓に当たったか，そこを覆い尽くしたか，無限連結成分を持つかで問いが異なる．Molchanov（\cite[Section~4.1]{Molchanov1997Boolean}）は容量汎函数の推定を，Hall（\cite{Hall1988}）は被覆過程を，Meester--Roy（\cite{MeesterRoy1996}）は連続パーコレーションを扱う．点配置を直接与えた場合の推定法についてはIllian--Penttinen--H.~Stoyan--D.~Stoyan（\cite{IllianEtAl2008}）とMøller--Waagepetersen（\cite{MollerWaagepetersen2004}）を参照されたい．これらの確率幾何モデルの系譜はStoyan--Mecke（\cite{StoyanMecke1983}），Ambartzumian--Mecke--Stoyan（\cite{AmbartzumianMeckeStoyan1989}），Mecke--Schneider--Stoyan--Weil（\cite{MeckeSchneiderStoyanWeil1990}）にたどれる．窓を拡大したときの極限と，空間モデルのシミュレーションについては，それぞれSpodarev編（\cite{Spodarev2013}）とSchmidt編（\cite{Schmidt2015}）の講義録がある．

二相媒質や二値画像の一方の相を閉集合 $A$ とすれば，試験集合 $K$ との交差 $A\cap K\ne\EmptySet$ が得られる．画像の形態解析とBooleanモデルの関係はSerra（\cite{Serra1982}，Rosenfeld編\cite[pp.~343--370]{Rosenfeld1981}）が，粒子・画像のモデルはGoutsias--Mahler--Nguyen編（\cite{GoutsiasMahlerNguyen1997}），Jeulin編（\cite{Jeulin1997}），Bilodeau--Meyer--Schmitt編（\cite[pp.~135--181]{BilodeauMeyerSchmitt2005}）が扱う．媒質の構成と相関についてはJeulin（\cite{Jeulin2021}），Lantuéjoul（\cite{Lantuejoul2002}），Torquato（\cite{Torquato2002}），粒子や断面からの幾何量の測定についてはBeneš--Rataj（\cite{BenesRataj2004}），Ohser--Mücklich（\cite{OhserMucklich2000}），Ohser--Schladitz（\cite{OhserSchladitz2009}）を参照されたい．

距離空間 $\MetricSpace{Z}{d}$ の母点集合 $P$ に対し，$p\in P$ のVoronoiセルは閉集合 $\bigcap_{q\in P}\{x\in Z\mid d(x,p)\le d(x,q)\}$ である（Møller~\cite{Moller1994}，Okabe--Boots--Sugihara--Chiu~\cite{OkabeEtAl2000}）．点配置と形状の統計はD.~Stoyan--H.~Stoyan（\cite{StoyanStoyan1994}）が扱う．連続な場の標本函数 $u$ からは上位集合 $\{x\mid u(x)\ge t\}$ が得られる（Adler--Taylor~\cite{AdlerTaylor2007}）．分割と場の幾何についてはBiermé編（\cite{Bierme2025}），時間軸上の再生閉集合についてはMaisonneuve（\cite{Maisonneuve1974}）を参照されたい．

冪空間での収束を調べるにはBeer（\cite{Beer1993}）とIllanes--Nadler（\cite{IllanesNadler1999}）が，ランダムコンパクト集合と確率測度の緊密性を比較するにはCrauel（\cite[pp.~7--16]{Crauel2002}）が参考になる．再び非空コンパクト距離空間 $\MetricSpace{Z}{h}$ を固定する．可測写像 $H\colon\SampleProbabilitySpace\to(\CompactHyperspace(Z),\Bor(\CompactHyperspace(Z)))$ に対し，可測写像 $s\colon\SampleProbabilitySpace\to(Z,\Bor(Z))$ で $s(\omega)\in H(\omega)$ を満たすものを選ぶ問題は可測選択の問題である．Castaing--Valadier（\cite{CastaingValadier1977}）は可測多価写像とその積分を扱い，Aubin--Frankowska（\cite{AubinFrankowska1990}），Hu--Papageorgiou（\cite{HuPapageorgiou1997,HuPapageorgiou2000}），Rockafellar--Wets（\cite[Chapter~14]{RockafellarWets1998}）は多価解析，微分包含，変分解析の立場から集合値写像を研究した．Molchanov--Molinari（\cite[Chapter~1]{MolchanovMolinari2018}）は，得られた集合と両立するパラメータの集合に可測選択を用いている．

集合値過程の積分はZhang--Li--Wang--Gao（\cite{ZhangLiWangGao2007}）とKisielewicz（\cite{Kisielewicz2013,Kisielewicz2020}）が扱う．凸コンパクト集合では，支持函数に移るとMinkowski和が函数の和になる（Schneider~\cite{Schneider2014}）．集合値・ファジィ集合値の極限定理についてはLi--Ogura--Kreinovich（\cite{LiOguraKreinovich2002}），集合値の標本からの統計的推論についてはKruse--Meyer（\cite[pp.~63--70]{KruseMeyer1987}）とCouso--Dubois--Sánchez（\cite{CousoDuboisSanchez2014}）を参照されたい．

次に，$\MetricSpace{Z}{h}$ を有限距離空間とし，$Q$ を $\ExtendedHyperspace(Z)$ 上の確率測度とする．各 $A\subseteq Z$ に対して $m(A)=Q(\{A\})$ とおけば，各 $K\subseteq Z$ に対する包含確率と交差確率はそれぞれ
\[
 Q(\{A\mid A\subseteq K\})=\sum_{A\subseteq K}m(A),\qquad
 \CapacityFunctional{Q}(K)=\sum_{A\cap K\ne\EmptySet}m(A)
\]
となる．$Q(\{\EmptySet\})=0$ の場合，この二つはShafer（\cite{Shafer1976}）の信念函数（belief function）とplausibility functionに当たる．多価写像からこれらの集合函数を作るDempsterの原論文はYager--Liu編（\cite{YagerLiu2008}）に収められている．容量の積分はDenneberg（\cite{Denneberg1994}），Wang--Klir（\cite{WangKlir2009}），菅野・室伏（\cite{SugenoMurofushi1993}）が，有限集合上の容量の変換はGrabisch（\cite{Grabisch2016}）が扱う．和集合を半群演算としたときの完全交代性はBerg--Christensen--Ressel（\cite{BergChristensenRessel1984}）の半群上の調和解析にも現れる．

複数の対象を同時に測るときには，対象の個数と位置の両方を一つの有限集合で表せる．この形式を用いる情報統合の理論はGoodman--Mahler--Nguyen（\cite{GoodmanMahlerNguyen1997}）とMahler（\cite{Mahler2007}）に，粒子フィルタによる推定と地図構成への応用はそれぞれRistic（\cite{Ristic2013}）とMullane--Vo--Adams--Vo（\cite{MullaneEtAl2011}）にある．本稿の\NamedRef{命題}{cor:cloud-singletons}と\NamedRef{系}{cor:cloud-singleton-measure}では，全台確率測度 $\mu,\nu$ と $0<a<b$ に対し，$\HyperspaceMeasure{a\mu},\HyperspaceMeasure{b\mu}$ をそれぞれ $\HyperspaceMeasure{a\nu},\HyperspaceMeasure{b\nu}$ に移す冪空間の同相写像を考える．単点集合族への制限から，$\mu$ を $\nu$ に移す基礎の同相写像が得られる．

\section{冪空間測度の制限と極限}\label{sec:sampling}

互いに素な部分への点過程の制限は独立である．この積構造を用いて，孤立点の所属を交換する写像が冪空間測度を保つ条件を求める．また，閉対応の任意のHausdorff収束部分列 $C_{n_j}\to R$ に対し，強度パラメータ $t_j$ を無限大にすると，$C_{n_j}$ 上の標本集合が極限グラフ $R$ に確率収束することを示す（\NamedRef{系}{cor:cloud-graph-concentration}）．同じ集中評価は，第\ref{sec:image}節で印付き対応の歪みを標本上の歪みの平均で近似する際にも用いる（\NamedRef{命題}{prop:cloud-marked-distance}）．
\subsection{点過程の制限と標本の収束}

$\MetricSpace{Z}{h}$ を非空コンパクト距離空間とする．まず，冪空間上のPoisson点過程に現れる集合の和集合が，どの強度のときに $\HyperspaceMeasure{\mu}$ を与えるかを決定する．次に，標本集合の各連鎖成分への制限を求め，強度を増すと標本が基礎測度の台をどの程度近似するかを評価する．最後に，閉対応の収束部分列を取り，その極限グラフへの標本集合の集中を示す．

Molchanovの\NamedRef{命題}{cit:poisson-union-avoidance}より，和集合の回避確率から強度の値 $\Lambda(\HitFamily{K})=-\log\UnionMeasure{\Lambda}(\HitFamily{K}^c)$ が求まる．その値で強度を決定するのが次の補題である（Molchanov~\cite[Theorem~1.1.33, p.~17]{Molchanov2017}も参照）．

\begin{lemma}[{Schneider--Weil \cite[Lemma~2.3.1, pp.~32--33]{SchneiderWeil2008}}]\label{cit:intensity-uniqueness}

$\MetricSpace{Z}{h}$ を非空コンパクト距離空間とし，$\Lambda,\Lambda'$ を空集合を含まない冪空間 $\Kmetric{Z}{h}$ 上の有限Borel測度とする．各コンパクト集合と交わる族の測度について
\begin{equation}\label{eq:grain-intensity-by-hits}
 \bigl[\,\forall K\in\CompactHyperspace(Z),\quad
 \Lambda(\HitFamily{K})=\Lambda'(\HitFamily{K})\,\bigr]
 \quad\Longrightarrow\quad\Lambda=\Lambda'
\end{equation}
が成り立つ．
\end{lemma}

Choquetの\NamedRef{定理}{cit:choquet-uniqueness}では全質量を $1$ と指定した．一方，Schneider--Weilの\NamedRef{補題}{cit:intensity-uniqueness}では $\EmptySet$ を強度の定義域から除く．実際，$\ExtendedHyperspace(Z)$ 上で強度に $c\DiracProbability_{\EmptySet}$ $(c>0)$ を加えても，どの $\HitFamily{K}$ の測度も変わらない．

\begin{theorem}[{Last--Penroseの制限定理 \cite[Theorem~5.2, p.~39]{LastPenrose2017}}]\label{cit:poisson-restriction}

可測空間 $(Z,\mathcal E)$ 上の有限測度 $\alpha$ を強度とするPoisson点過程 $\eta_\alpha\colon\SampleProbabilitySpace\to(\FiniteConfigurations(Z),\ConfigurationSigmaAlgebra{Z})$ を取る．もしも $E_0,\ldots,E_{m-1}\in\mathcal E$ が互いに素ならば，各制限
\[
 \eta_{\alpha,j}\colon\Omega\to(\FiniteConfigurations(E_j),\ConfigurationSigmaAlgebra{E_j}),
 \qquad \eta_{\alpha,j}(\omega)=\RestrictionTo{\eta_\alpha(\omega)}{E_j}
\]
は強度 $\RestrictionTo{\alpha}{E_j}$ のPoisson点過程であり，これらは独立である．従って
\[
 (\eta_{\alpha,0},\ldots,\eta_{\alpha,m-1})\Pushforward\SampleProbability
       =\bigotimes_{0\le j<m} P_{\RestrictionTo{\alpha}{E_j}}
\]
となる．
\end{theorem}

\begin{proposition}[{Leskelä \cite[Theorem~3, Eq.~(IV.1)]{Leskela2024}}]\label{cit:poisson-likelihood}

可測空間 $(Z,\mathcal E)$ 上の確率測度 $\mu$ と $a,b>0$ に対し，強度 $(t\log 2)\mu$ のPoisson点過程が配置空間に定める確率測度を $P_t=P_{(t\log 2)\mu}$ $(t>0)$ とおく．$P_b$ と $P_a$ は互いに絶対連続で，その密度は
\begin{equation}\label{eq:poisson-intensity-ratio}
 \frac{dP_b}{dP_a}(\xi)=2^{a-b}(b/a)^{\xi(Z)}
 \qquad(P_a\text{-ほとんど全ての }\xi)
\end{equation}
である．ここで $\xi(Z)$ は重複度を含む総点数である．
\end{proposition}

\begin{proposition}[{Last--Penrose \cite[Proposition~6.9]{LastPenrose2017}}]\label{cit:poisson-simple}

もしも非空コンパクト距離空間 $\MetricSpace{Z}{h}$ 上の有限Borel測度 $\alpha$ が全ての $z\in Z$ について $\alpha(\{z\})=0$ を満たすならば，
\[
 P_\alpha\{\xi\in\FiniteConfigurations(Z)\mid\xi(Z)=\Card(\supp\xi)\}=1
\]
である．すなわち，ほとんど全ての配置で各点の重みは $1$ である．
\end{proposition}

\begin{corollary}\label{cor:cloud-superposition}

非空コンパクト距離空間 $\MetricSpace{Z}{h}$ 上の有限Borel測度を $\mu,\nu$ とする．もしも独立な可測写像 $A,B\colon\Omega\to\ExtendedHyperspace(Z)$ が $A\Pushforward\SampleProbability=\HyperspaceMeasure{\mu}$，$B\Pushforward\SampleProbability=\HyperspaceMeasure{\nu}$ を満たすならば，
\[
 U\colon\Omega\to\ExtendedHyperspace(Z),\qquad U(\omega)=A(\omega)\cup B(\omega)
\]
は $U\Pushforward\SampleProbability=\HyperspaceMeasure{\mu+\nu}$ を満たす可測写像である．
\end{corollary}

\begin{proof}

$\UnionMap{2}(K,L)=K\cup L$ は連続なので $U=\UnionMap{2}\circ(A,B)$ は可測である．各閉集合 $K\subseteq Z$ について $U^{-1}(\HitFamily{K}^c)=A^{-1}(\HitFamily{K}^c)\cap B^{-1}(\HitFamily{K}^c)$ なので，独立性と\NamedRef{補題}{lem:cloud-avoidance}より
\[
 (U\Pushforward\SampleProbability)(\HitFamily{K}^c)
 =2^{-\mu(K)}2^{-\nu(K)}=\HyperspaceMeasure{\mu+\nu}(\HitFamily{K}^c)
\]
を得る．Choquetの\NamedRef{定理}{cit:choquet-uniqueness}より $U\Pushforward\SampleProbability=\HyperspaceMeasure{\mu+\nu}$ である．\end{proof}

\begin{corollary}[冪空間上の強度の識別]\label{cor:poisson-union-singletons}

$\mu$ を $\MetricSpace{Z}{h}$ 上の，$\Lambda$ を $\Kmetric{Z}{h}$ 上の有限Borel測度とする．単点埋込み $\SingletonEmbedding{h}(z)=\{z\}$ について
\[
 \UnionMeasure{\Lambda}=\HyperspaceMeasure{\mu}\quad\Longleftrightarrow\quad
 \Lambda=(\log 2)(\SingletonEmbedding{h})\Pushforward\mu
\]
が成り立つ．
\end{corollary}

\begin{proof}

$\UnionMeasure{\Lambda}=\HyperspaceMeasure{\mu}$ とする．各閉集合 $K\subseteq Z$ について，Molchanovの\NamedRef{命題}{cit:poisson-union-avoidance}と\NamedRef{補題}{lem:cloud-avoidance}で回避確率の負の対数を取り，$\SingletonEmbedding{h}^{-1}(\HitFamily{K})=K$ を用いると
\[
 \Lambda(\HitFamily{K})=-\log \HyperspaceMeasure{\mu}(\HitFamily{K}^c)
 =(\log 2)\mu(K)=(\log 2)((\SingletonEmbedding{h})\Pushforward\mu)(\HitFamily{K})
\]
を得る．従ってSchneider--Weilの\NamedRef{補題}{cit:intensity-uniqueness}より $\Lambda=(\log 2)(\SingletonEmbedding{h})\Pushforward\mu$ である．逆は単点埋込みによる表示\eqref{eq:singleton-union-law}から従う．\end{proof}

例えば $a,b\in Z$，$a\ne b$ とし，$\Lambda=c\DiracProbability_{\{a,b\}}$ $(c>0)$ とする．このとき $\UnionMeasure{\Lambda}$ は $\EmptySet$ に質量 $\exp(-c)$，$\{a,b\}$ に質量 $1-\exp(-c)$ を与える．$\Lambda$ は二点集合に質量を持つから，\NamedRef{系}{cor:poisson-union-singletons}により，どの $\mu$ に対しても $\UnionMeasure{\Lambda}\ne \HyperspaceMeasure{\mu}$ である．一方，有限集合 $Z$ の数え上げ測度 $\mu$ では，各 $D\subseteq Z$ について $\HyperspaceMeasure{\mu}(\{D\})=2^{-\Card(Z)}$ となる（Charatonik--Insall~\cite[Remark~2.2]{CharatonikInsall2016}）．

\begin{lemma}[各連鎖成分への制限の独立性]\label{lem:component-cloud}

非空コンパクト距離空間 $\MetricSpace{X}{d}$ 上の有限Borel測度 $\mu$ と $r>0$ を取り，開 $r$-連鎖成分の全体を $\{C_i\}_{i\in J}$ とする．確率空間 $\SampleProbabilitySpace$ 上で，$H\Pushforward\SampleProbability=\HyperspaceMeasure{\mu}$ を満たす可測写像 $H\colon\Omega\to\ExtendedHyperspace(X)$ を取る．各成分への制限
\[
 A_i\colon\Omega\to\ExtendedHyperspace(C_i),
 \qquad A_i(\omega)=H(\omega)\cap C_i
\]
を座標とする可測写像 $A\colon\Omega\to\prod_{i\in J}\ExtendedHyperspace(C_i)$，$A(\omega)=(A_i(\omega))_{i\in J}$ に対し，
\[
 A\Pushforward\SampleProbability=\bigotimes_{i\in J}\HyperspaceMeasure{\RestrictionTo{\mu}{C_i}}
\]
が成り立つ．各 $S\subseteq J$ に対し，$E_S=\{L\in\ExtendedHyperspace(X)\mid S_r^{d}(L)=S\}$ とおくと，
\begin{equation}\label{eq:component-cloud-product}
 \begin{aligned}
 \SampleProbability\{\omega\in\Omega\mid S_r^{d}(H(\omega))=S\}
 &=\HyperspaceMeasure{\mu}(E_S)\\
 &=\prod_{i\in S}(1-2^{-\mu(C_i)})\prod_{i\in J\setminus S}2^{-\mu(C_i)}
 \end{aligned}
\end{equation}
が成り立つ．特に，もしも全ての $i\in J$ で $\mu(C_i)=1$ ならば，どの $S\subseteq J$ についても $\HyperspaceMeasure{\mu}(E_S)=2^{-\Card(J)}$ である．
\end{lemma}

\begin{proof}

各 $C_i$ は開閉なので，$\Phi\colon\ExtendedHyperspace(X)\to\prod_{i\in J}\ExtendedHyperspace(C_i)$，$\Phi(L)=(L\cap C_i)_{i\in J}$ は連続である．$\alpha=(\log 2)\mu$ とし，強度 $\alpha$ のPoisson点過程が $(\FiniteConfigurations(X),\ConfigurationSigmaAlgebra{X})$ に定める確率測度を $P_\alpha$ とする．台を取る写像 $D(\xi)=\supp\xi$ は $D\Pushforward P_\alpha=\HyperspaceMeasure{\mu}$ を満たす（\NamedRef{補題}{lem:cloud-poisson}）．$A=\Phi\circ H$ だから
\[
 A\Pushforward\SampleProbability
 =\Phi\Pushforward\HyperspaceMeasure{\mu}
 =(\Phi\circ D)\Pushforward P_\alpha,\qquad
 (\Phi\circ D)(\xi)=\bigl(\supp(\RestrictionTo{\xi}{C_i})\bigr)_{i\in J}
\]
となる．各 $i\in J$ に対して制限を可測写像
\[
 T_i\colon(\FiniteConfigurations(X),\ConfigurationSigmaAlgebra{X},P_\alpha)
      \to(\FiniteConfigurations(C_i),\ConfigurationSigmaAlgebra{C_i}),
 \qquad T_i(\xi)=\RestrictionTo{\xi}{C_i}
\]
とみなす．Last--Penroseの制限定理（\NamedRef{定理}{cit:poisson-restriction}）より，これらは独立なPoisson点過程で，第 $i$ 成分の強度は $\RestrictionTo{\alpha}{C_i}=(\log 2)(\RestrictionTo{\mu}{C_i})$ である．各座標で台を取れば，$(\Phi\circ D)\Pushforward P_\alpha=\bigotimes_{i\in J}\HyperspaceMeasure{\RestrictionTo{\mu}{C_i}}$ を得る．

$E_S$ は $i\in S$ で $L\cap C_i\ne\EmptySet$，$i\in J\setminus S$ で $L\cap C_i=\EmptySet$ を満たす $L$ の集合である．各 $C_i$ は開閉で $J$ は有限なので $E_S$ も開閉である．従って $\SampleProbability(H^{-1}(E_S))=\HyperspaceMeasure{\mu}(E_S)$ であり，各座標が空となる確率 $\HyperspaceMeasure{\RestrictionTo{\mu}{C_i}}(\{\EmptySet\})=2^{-\mu(C_i)}$ と独立性から\eqref{eq:component-cloud-product}を得る．\end{proof}

\begin{proposition}[{Last--Penrose \cite[Example~4.8, Eq.~(4.21), p.~33]{LastPenrose2017}}]\label{cit:poisson-janossy}

非空コンパクト距離空間 $\MetricSpace{Z}{h}$ 上の有限Borel測度 $\alpha$ を強度とするPoisson点過程を考える．$k\ge1$ に対し，総点数が $k$ の配置に制限し，その $k$ 個の点を $k!$ 通りに並べ，各順序に重み $1/k!$ を与えて得る $Z^k$ 上の有限測度を第 $k$ 次の\emph{Janossy測度} $J_k$ とする．同じ位置にある点も重複度だけ数える．このとき
\[
 J_k=\frac{\exp(-\alpha(Z))}{k!}\,\alpha^{\otimes k}
\]
である．
\end{proposition}

\begin{proposition}\label{lem:cloud-packing}

非空コンパクト距離空間 $\MetricSpace{M}{h}$ 上の全台確率測度を $\mu$ とする．各 $s>0$ について $\PackingNumber{s}(M,h)$ は
\[
 \HyperspaceMeasure{\mu}\bigl(\{A\mid\Card(A)=k,\ h(x,y)>s\ \text{（全ての相異なる $x,y\in A$）}\}\bigr)>0
\]
を満たす最大の整数 $k$ に等しい．
\end{proposition}

\begin{proof}

各整数 $k\ge1$ に対し，$D_{k,s}=\{(x_i)_{i<k}\in M^k\mid h(x_i,x_j)>s\ (0\le i<j<k)\}$，$E_{k,s}=\SampleSetMap{k}(D_{k,s})$ とおく．$D_{k,s}$ は開であり，$E_{k,s}$ は主張に現れる $k$ 点集合の族である．厳密不等号を閉条件で近似すれば
\[
 E_{k,s}=\bigcup_{\ell\in\Nzero}\SampleSetMap{k}
 \bigl(\{(x_i)_{i<k}\in M^k\mid
       h(x_i,x_j)\ge s+2^{-\ell}\ (0\le i<j<k)\}\bigr)
\]
となる．各項はコンパクト集合の連続像なので $E_{k,s}$ はBorelである．強度 $(\log 2)\mu$ のPoisson点過程の第 $k$ 次Janossy測度を $J_k$ とする．$\SampleSetMap{k}^{-1}(E_{k,s})=D_{k,s}$ なので，\eqref{eq:poisson-sample-mixture}の $t=1$ の第 $k$ 項とLast--Penroseの\NamedRef{命題}{cit:poisson-janossy}より
\[
 \HyperspaceMeasure{\mu}(E_{k,s})\ge J_k(D_{k,s})=
 \frac{(\log 2)^k}{2k!}\,\mu^{\otimes k}(D_{k,s})
\]
を得る．$J_k(D_{k,s})$ は，重複度を含む総点数がちょうど $k$ となる配置からの寄与である．$D_{k,s}\ne\EmptySet$ なら $\mu$ の全台性により $\mu^{\otimes k}(D_{k,s})>0$ である．$D_{k,s}=\EmptySet$ なら $E_{k,s}=\EmptySet$ である．従って $\HyperspaceMeasure{\mu}(E_{k,s})>0$ は $k\le\PackingNumber{s}(M,h)$ と同値である．\end{proof}

例えば一点空間 $\MetricSpace{\{z\}}{0}$ 上の $\mu=\DiracProbability_z$ では，$\HyperspaceMeasure{\mu}(\{\{z\}\})=1/2$ である．総点数が一となる確率は $\PoissonMeasure(\log 2)(\{1\})=(\log 2)/2$ であり，総点数が二以上の配置も同じ台 $\{z\}$ を与える．

\begin{lemma}[強度を増したときの一様収束]\label{lem:cloud-uniform-concentration}

$\MetricSpace{Z}{h}$ を非空コンパクト距離空間とし，$\CompactHyperspace(Z)\ni C\mapsto\mu_C\in\ProbabilityMeasures(Z)$ を $\supp\mu_C=C$ を満たす任意の連続写像とする．任意の $r>0$ に対して
\[
 \lim_{t\to\infty}\ \sup_{C\in\CompactHyperspace(Z)}
 \HyperspaceMeasure{t\mu_C}\bigl(\{\EmptySet\}\cup
   \{A\in\CompactHyperspace(Z)\mid \HausdorffDistance{h}(A,C)>r\}\bigr)=0
\]
が成り立つ．
\end{lemma}

\begin{proof}

$r>0$ とし，$\Kmetric{Z}{h}$ の開球 $V_r(C)=\yoopenball{C}{r}{\HausdorffDistance{h}}$ を取る．空集合は孤立点なので $V_r(C)$ は $\ExtendedKmetric{Z}{h}$ でも開である．\NamedRef{補題}{lem:cloud-law-support}より $C\in\supp\HyperspaceMeasure{\mu_C}$ であり，$b_r(C)=\HyperspaceMeasure{\mu_C}(V_r(C))>0$ となる．$C_j\to C$ なら，各 $0<u<r$ について十分大きな $j$ で $V_u(C)\subseteq V_r(C_j)$ である．\NamedRef{補題}{lem:cloud-law-embedding}とBillingsleyの\NamedRef{補題}{cit:weak-set-bounds}より
\[
 \HyperspaceMeasure{\mu_C}(V_u(C))
 \le\liminf_{j\to\infty}\HyperspaceMeasure{\mu_{C_j}}(V_u(C))
 \le\liminf_{j\to\infty}b_r(C_j)
\]
を得る．$u\uparrow r$ とすると $b_r$ の下半連続性が従う．$\Kmetric{Z}{h}$ はコンパクトなので，$a_r=\min_{C\in\CompactHyperspace(Z)} b_r(C)>0$ である．

$t\ge1$，$m=\lfloor t\rfloor$ とする．\NamedRef{系}{cor:cloud-superposition}を反復すると，和集合写像 $\UnionMap{m+1}$ について
\[
 (\UnionMap{m+1})\Pushforward
 \bigl(\HyperspaceMeasure{\mu_C}^{\otimes m}\otimes
       \HyperspaceMeasure{(t-m)\mu_C}\bigr)=\HyperspaceMeasure{t\mu_C}
\]
となる．\NamedRef{補題}{lem:cloud-law-support}より，この積測度に関してほとんど全ての組 $(A_1,\ldots,A_{m+1})$ は $A_i\subseteq C$ を満たす．そのうち一つが $V_r(C)$ に属すれば，$A_i\subseteq\bigcup_j A_j\subseteq C$ から $\bigcup_j A_j\in V_r(C)$ である．従って $\ExtendedHyperspace(Z)$ で補集合を取れば
\[
 \HyperspaceMeasure{t\mu_C}(V_r(C)^c)
 \le (1-b_r(C))^m\le(1-a_r)^{\lfloor t\rfloor}
\]
を得る．主張の集合は $V_r(C)^c$ に含まれ，右辺は $C$ によらず零に収束する．\end{proof}

次に，非空コンパクト距離空間 $\MetricSpace{X}{d},\MetricSpace{Y}{\rho}$ の最大積 $\MetricSpace{Z}{h}=\MetricSpace{X\times Y}{d\bp\rho}$ 上の確率測度を考える．\NamedRef{補題}{lem:distortion-continuity}と同じく，$z=(x,y),w=(u,v)$ に対して $\Delta(z,w)=\abs{d(x,u)-\rho(y,v)}$ とし，コンパクト集合の歪みを $\dis$ と書く．次の補題と系では，極限測度の台に属する集合の和集合を $R$ とし，$\dis(R)=0$ を導く条件と，$R$ が指定された閉集合に交わる条件を求める．

\begin{lemma}[歪みが零となる極限]\label{lem:cloud-limit}

$\MetricSpace{Z}{h}$ 上の確率測度の列 $\{\pi_n\}_{n\in\Nzero}$ に対し，$\HyperspaceMeasure{\pi_n}\Rightarrow\nu$ とする．もしも $\int\dis\,d\HyperspaceMeasure{\pi_n}\to0$ ならば，
\[
 R=\bigcup_{A\in\supp\nu}A
\]
はコンパクトで，任意の $z,w\in R$ について $\Delta(z,w)=0$ である．
\end{lemma}

\begin{proof}

\NamedRef{補題}{lem:cloud-law-embedding}より $\nu=\HyperspaceMeasure{\pi}$ となる確率測度 $\pi$ が存在する．\NamedRef{補題}{lem:cloud-law-support}より $\supp\nu=\{\EmptySet\}\cup\CompactHyperspace(\supp\pi)$ だから，$R=\supp\pi$ はコンパクトで $R\in\supp\nu$ である．\NamedRef{補題}{lem:distortion-continuity}と弱収束より
\[
 \int\dis\,d\nu=\lim_{n\to\infty}\int\dis\,d\HyperspaceMeasure{\pi_n}=0
\]
を得る．非負連続函数 $\dis$ は $\supp\nu$ 上で消える．特に $\dis(R)=0$ だから，全ての $z,w\in R$ で $\Delta(z,w)=0$ となる．\end{proof}

\begin{corollary}[極限の台と閉集合]\label{cor:cloud-limit-hit}

任意の非空コンパクト距離空間 $\MetricSpace{Z}{h}$ 上の確率測度の列 $\{\pi_n\}_{n\in\Nzero}$ について，$\HyperspaceMeasure{\pi_n}\Rightarrow\nu$ とし，$R=\bigcup_{A\in\supp\nu}A$ とおく．もしも閉集合 $B\subseteq Z$ が $\limsup_{n\to\infty}\pi_n(B)>0$ を満たすならば，$R\cap B\ne\EmptySet$ である．
\end{corollary}

\begin{proof}

\NamedRef{補題}{lem:cloud-law-embedding}より $\pi_n\Rightarrow\pi$ かつ $\nu=\HyperspaceMeasure{\pi}$ となる $\pi\in\ProbabilityMeasures(Z)$ が存在する．\NamedRef{補題}{lem:cloud-law-support}より $R=\supp\pi$ である．閉集合 $B$ についてBillingsleyの\NamedRef{補題}{cit:weak-set-bounds}を用いると
\[
 0<\limsup_{n\to\infty}\pi_n(B)\le\pi(B)=\pi(B\cap R)
\]
を得る．従って $B\cap R\ne\EmptySet$ である．\end{proof}

\begin{corollary}\label{cor:cloud-support-convergence}

\NamedRef{命題}{prop:cloud-relation}の閉対応 $C_n=\ApproximateCorrespondence{2^{-n}}$ の任意の部分列は，さらにHausdorff収束する部分列を持つ．各Hausdorff極限は基礎の等長同型写像 $f$ のグラフであり，全ての $(E,E')\in\SubspacePairs{F}$ について $f(E)=E'$ が成り立つ．
\end{corollary}

\begin{proof}

Blaschkeの\NamedRef{定理}{cit:blaschke}を積空間 $\MetricSpace{Z}{h}=\MetricSpace{X}{d}\bp\MetricSpace{Y}{\rho}$ に適用すれば前半を得る．任意の収束部分列 $C_{n_j}\to R$ について，\eqref{eq:cloud-projections}に現れる各閉集合 $\{x\}\times E'$ $(x\in E)$ および $E\times\{y\}$ $(y\in E')$ と交わる条件はMichaelの\NamedRef{定理}{cit:michael-closed-hits}により極限でも保たれ，\eqref{eq:cloud-distance}の距離の誤差は $2^{-n_j}\to0$ となる．従って $R$ は所要のグラフである．\end{proof}

\begin{corollary}\label{cor:cloud-graph-concentration}

\NamedRef{系}{cor:cloud-support-convergence}の閉対応の任意の収束部分列 $C_{n_j}\to R$ を取る．積空間 $\MetricSpace{Z}{h}=\MetricSpace{X}{d}\bp\MetricSpace{Y}{\rho}$ の稠密列 $\{u_i\}_{i\in\Nzero}$ を固定し，各 $C_{n_j}$ における $u_i$ の最近点を $z_{n_j,i}$ として $\mu_{n_j}=\sum_i 2^{-i-1}\DiracProbability_{z_{n_j,i}}$ とおく．$\nu_j=\mu_{n_j}$ とするか，\NamedRef{補題}{lem:cloud-law-selection}の連続選択 $C\mapsto\mu_C$ により $\nu_j=\mu_{C_{n_j}}$ とする．$t_j>0$，$t_j\to\infty$ とし，確率空間 $\SampleProbabilitySpace$ 上の可測写像
\[
 A_j\colon\Omega\to\ExtendedHyperspace(Z),
 \qquad (A_j)\Pushforward\SampleProbability=\HyperspaceMeasure{t_j\nu_j}
\]
を取る．このとき $A_j$ は $\ExtendedHausdorffDistance{h}$ に関して定値 $R$ に確率収束する．
\end{corollary}

\begin{proof}

$r>0$ を固定し，$C=C_{n_j}$ とおく．$\HausdorffDistance{h}(C_{n_j},R)\to0$ より十分大きい $j$ で $\HausdorffDistance{h}(C,R)<r/2$ である．$A_j$ は確率 $1$ で $C$ の部分集合なので，非空かつ $C$ の $r/2$-ネットとなる確率が $1$ に近づくことを示せばよい．連続選択の場合は\NamedRef{補題}{lem:cloud-uniform-concentration}から従う．$\nu_j=\mu_{n_j}$ のときは，$\{u_i\mid i\in I\}$ が $Z$ の開 $r/4$-ネットとなる有限添字集合 $I$ を一つ選ぶ．$h(z,z_{n_j,i})\le 2h(z,u_i)$ $(z\in C_{n_j})$ なので，$\{z_{n_j,i}\mid i\in I\}$ は $C$ の $r/2$-ネットである．各 $i\in I$ に対して $\mu_{n_j}(\{z_{n_j,i}\})\ge2^{-i-1}$ なので，Poisson点数が零となる確率を用いると
\[
 \SampleProbability\{\omega\mid \{z_{n_j,i}\mid i\in I\}\not\subseteq A_j(\omega)\}
 \le\sum_{i\in I}\exp(-t_j(\log 2)2^{-i-1})\longrightarrow0
\]
となる．従って，$A_j$ が $C$ の $r/2$-ネットとなる確率は $1$ に収束する．\end{proof}

\subsection{孤立点の交換と冪空間測度}

まず，単点集合の像に伴う孤立点を，それらの閉球と分離距離で特徴付ける．次いで，非空コンパクト距離空間 $\MetricSpace{X}{d}$ の孤立点 $p$ を固定し，$a=\IsolationRadius{d}(p)$ とおく．孤立点を持たない開 $a$-連鎖成分 $D$ について，$y\in D$ の単点集合に $p$ を付加する冪空間の等長自己同型写像が存在する条件を求める．この条件の下で，$D$ に交わる集合について $p$ の所属を反転し，空集合を固定する写像を $\tau_D$ とする．全台有限Borel測度 $\mu$ に対して，$(\tau_D)\Pushforward\HyperspaceMeasure{\mu}=\HyperspaceMeasure{\mu}$ が成り立つための必要十分条件が $\mu(\{p\})=1$ であることを示す．

\begin{proposition}\label{prop:component-pads}

$\MetricSpace{X}{d},\MetricSpace{Y}{\rho}$ を非空コンパクト距離空間とし，
$F\colon \Kmetric{X}{d}\to \Kmetric{Y}{\rho}$ を等長同型写像とする．
$C\subseteq X$ を二点以上を持つ連結成分，$S$ を $C$ の外の孤立点からなる有限集合とする．
このとき $\MetricSpace{Y}{\rho}$ のある非自明連結成分 $D$ と，その外の孤立点からなる有限集合 $T$ が存在して，
\[
 \{F(H\cup S)\mid H\in\CompactHyperspace(C)\}=\{L\cup T\mid L\in\CompactHyperspace(D)\}
\]
が成り立つ．さらに，$F$ は $x\in C$ にわたる $\{x\}\cup S$ の族を，$y\in D$ にわたる $\{y\}\cup T$ の族へ全射に移す．
両側から固定集合を外すと，共通の正の尺度 $b$ で $\Kmetric{C}{d_C\wedge b}$ と $\Kmetric{D}{\rho_D\wedge b}$ の間に等長同型写像が得られる．
\end{proposition}

\begin{proof}

$C_r$ を $C$ を含む開 $r$-連鎖成分とし，$r>0$ を $S$ の各点の分離距離より小さく取る．\NamedRef{命題}{lem:chain-support}と最大積の分解に関する定理（\NamedRef{定理}{prop:indecomposable}）をこの尺度で用いると，
\[
 \{F(H\cup S)\mid H\in\CompactHyperspace(C_r)\}
 =\{L\cup T_r\mid L\in\CompactHyperspace(D_r)\}
\]
となる．ここで $D_r$ は唯一の非一点成分で，$T_r$ の各点は一点成分をなす．従って $H\mapsto F(H\cup S)\setminus T_r$ は $\Kmetric{C_r}{d_{C_r}\wedge r}$ から $\Kmetric{D_r}{\rho_{D_r}\wedge r}$ への等長同型写像である．この写像とその連結成分 $C$ に著者の連結成分の像に関する命題（\NamedRef{命題}{prop:component-singletons}）を適用する．同命題が与える $D,T_0$ について $T=T_r\cup T_0$ とすればよい．$D_r$ は開閉なので $D$ は $\MetricSpace{Y}{\rho}$ の連結成分で，$T_0$ の孤立点もそこで孤立する．切断尺度は $r$ と同命題の尺度の最小値に取れる．\end{proof}

\begin{lemma}\label{lem:full-ball}

$\MetricSpace{X}{d},\MetricSpace{Y}{\rho}$ を非空コンパクト距離空間とし，$F\colon\Kmetric{X}{d}\to\Kmetric{Y}{\rho}$ を等長同型写像とする．$t\ge0$ とし，$P\subseteq X,\ P'\subseteq Y$ を，分離距離が $t$ を超える孤立点からなる有限集合とする．$B\in\CompactHyperspace(X\setminus P),\ U'\in\CompactHyperspace(Y\setminus P')$ が
\[
 F\bigl(\yoclosedball{B\cup P}{t}{\HausdorffDistance{d}}\bigr)=\{L\cup P'\mid L\in\CompactHyperspace(U')\}
\]
を満たすとする．もしも $B$ の全点から距離 $t$ 以下にある点が存在するならば，任意の $b\in B$ に対し $\yoclosedball{b}{t}{d}=\setclosed{B}{t}{d}$ であり，
\[
       \yoclosedball{B\cup P}{t}{\HausdorffDistance{d}}
              =\{L\cup P\mid L\in\CompactHyperspace(\setclosed{B}{t}{d})\}
\]
が成り立つ．
\end{lemma}

\begin{proof}

$P,P'$ の各点が一点成分となる全ての十分小さい $r>0$ を考える．分離距離が $t$ より大きいので $P$ の各点は自分自身でしか覆えず，$B$ の点も覆えない．$\setclosed{B}{t}{d}$ と $U'$ に当たる開 $r$-連鎖成分の個数を $n,n'$ とすると，像側の支持は $P'$ と $n'$ 個の成分の任意の非空な選択からなる．逆像側では，$P$ に加えて共通近傍点の成分を選べば十分である．著者の閉球と支持の交差判定（\NamedRef{命題}{lem:ball-hit-criterion}）より $2^{n-1}\le 2^{n'}-1\le 2^n-1$，従って $n=n'$ であり，$P$ に一成分だけを加える全ての支持が実現する．

$z\in\setclosed{B}{t}{d}$，$C=C_X(z)$ とする．閉球の像に関する結果（\NamedRef{命題}{lem:unmarked-full-ball}）の証明と同様に，十分大きい各 $k$ について，閉球の元のうち，各 $\{p\}$ $(p\in P)$ と $\OpenChainComponent{z}{2^{-k}}{d}$ に交わり，他の開 $2^{-k}$-連鎖成分には交わらないものを集める．各 $k$ で得た族の共通部分に属する各集合から $P$ を除くと
\[
 \mathcal L=\{H\in\CompactHyperspace(C)\mid  H\cup P\in
 \yoclosedball{B\cup P}{t}{\HausdorffDistance{d}}\}\ne\EmptySet,\qquad
 \bigcup\mathcal L=C\cap\setclosed{B}{t}{d}
\]
となる．$L_0=\{w\in C\mid \{w\}\in\mathcal L\}$ は $\CompactHyperspace(L_0)\subseteq\mathcal L$ を満たす．$C$ が一点なら等号である．$C$ が非自明なら\NamedRef{命題}{prop:component-pads}を $C,P$ に用いる．$F(H\cup P)=L\cup T$ と書けば，$H\in\mathcal L$ であることと $L\cup T\in\{K\cup P'\mid K\in\CompactHyperspace(U')\}$ は同値である．$P'\cap D=\EmptySet$ と共通部分の非空性から $P'\subseteq T$，$T\setminus P'\subseteq U'$ となり，許される $L$ は $\CompactHyperspace(D\cap U')$ の全てである．切断距離で単点集合も両方向に対応するので，閉球の像に関する結果（\NamedRef{命題}{lem:unmarked-full-ball}）と同じ等長埋め込みの議論から $\mathcal L=\CompactHyperspace(L_0)$ を得る．従って $z\in L_0$ であり，$B\subseteq\yoclosedball{z}{t}{d}$ である．これを全ての $z\in\setclosed{B}{t}{d}$ に適用すれば所要の基礎の球の等式を得る．閉球の各元は $P$ を含み，それ以外の点は $\setclosed{B}{t}{d}$ から任意に非空コンパクト部分集合を取れるので，冪空間の球の等式も従う．\end{proof}

\begin{definition}\label{def:admissible}

$\MetricSpace{X}{d}$ をコンパクト距離空間とし，$x\in X$ を非孤立点とする．孤立点 $s\in X$ が $x$ に\emph{付加可能}であるとは，任意の $p\in X\setminus\{s\}$ に対し
\begin{equation}\label{eq:admissible}
 d(s,p)=\max\{\IsolationRadius{d}(s),d(x,p)\}
\end{equation}
が成り立つことをいう．
\end{definition}

付加可能な点 $s$ は，その分離距離 $\IsolationRadius{d}(s)$ 以上の全ての尺度で $x$ と閉近傍を共有する．この性質を冪空間の閉球から読み取る．

\begin{proposition}\label{prop:admissible}

$\MetricSpace{X}{d},\MetricSpace{Y}{\rho}$ を非空コンパクト距離空間とし，$F\colon\Kmetric{X}{d}\to\Kmetric{Y}{\rho}$ を等長同型写像とする．$\MetricSpace{X}{d}$ の非孤立点 $x$ と，$x$ に付加可能な孤立点からなる任意の集合 $S$ に対し，$\{x\}\cup S$ はコンパクトである．この形の集合全体を $\mathcal A(X,d)$ とする．同様に $\mathcal A(Y,\rho)$ を定めると $F(\mathcal A(X,d))=\mathcal A(Y,\rho)$ である．
\end{proposition}

\begin{proof}

$s\in S$ に対し，\eqref{eq:admissible}で $p=x$ とおくと $d(x,s)=\IsolationRadius{d}(s)$ となる．従って，任意の $\eps>0$ に対し
\[
 S\setminus\yoopenball{x}{\eps}{d}
 =\{s\in S\mid\IsolationRadius{d}(s)\ge\eps\}
 \subseteq\IsolationLayer{\eps}(X,d)
\]
となる．右辺は著者の孤立点の計数公式（\NamedRef{系}{cor:isolation-count}）の証明より有限である．$\{x\}\cup S$ の任意の開被覆で $x$ を含む元を一つ取ると，その外には有限個の点しか残らない．よって有限部分被覆がある．

$A'=\{y\}\cup T\in\mathcal A(Y,\rho)$ とし，$A=F^{-1}(A')$ とおく．$A'$ は非孤立点 $y$ を含むので著者の分離距離の公式（\NamedRef{命題}{lem:isolation}）より冪空間で孤立しない．従って $A$ は基礎の非孤立点を含む．実際，孤立点だけのコンパクト集合は有限で，各点の分離距離の最小値は正である．

$t>0$ を固定し，$P'=\{u\in T\mid \IsolationRadius{\rho}(u)>t\}$ とする．$P'$ は有限で，各点は自分自身だけを覆う．$u\in T\setminus P'$ では，付加可能性より $\yoclosedball{u}{t}{\rho}=\yoclosedball{y}{t}{\rho}$ である．従って
\begin{equation}\label{eq:shadow-ball}
 \yoclosedball{A'}{t}{\HausdorffDistance{\rho}}
 =\{L\cup P'\mid L\in\CompactHyperspace(\yoclosedball{y}{t}{\rho})\}
\end{equation}
となる．$0<r\le t$ を取り，この基礎の閉球に当たる開 $r$-連鎖成分のうち一点成分の個数を $j'$ とする．$y$ の成分は無限である．\eqref{eq:shadow-ball}では $P'$ を必ず選ぶ．追加する支持のうち，一点成分だけの非空選択は $2^{j'}-1$ 個，全非一点成分を含む選択は $2^{j'}$ 個である．著者の支持数の公式（\NamedRef{命題}{lem:ball-support-counts}）と $F$ の等長性より $A$ 側で $(\Card(\mathcal U),\Card(\mathcal V))=(2^{j'}-1,2^{j'})$ となる．よって著者の閉球に入る孤立点に関する系（\NamedRef{系}{cor:ball-forced-points}）の集合 $M$ は，どの $r$ でも $M_t=\{s\in A\mid \IsolationRadius{d}(s)>t\}$ である．

$B_t=A\setminus M_t$ の共通近傍点を求める．$s\in B_t$ が孤立点なら $0<r<\min\{\IsolationRadius{d}(s),t\}$ と取る．このとき $s\in W_0\setminus M_t$ なので，著者の閉球に入る孤立点に関する系（\NamedRef{系}{cor:ball-forced-points}）より $B_t\subseteq\yoclosedball{s}{t}{d}$ である．次に $B_t$ の全点が非孤立とする．各 $u\in T$ は $\rho(y,u)=\IsolationRadius{\rho}(u)<r$ なら $y$ と同じ成分に入り，$\IsolationRadius{\rho}(u)\ge r$ なら一点成分をなす．従って $A'$ の成分は切断距離に関して一つの無限成分の冪空間に等長である．\NamedRef{命題}{lem:chain-support}と最大積の分解に関する定理（\NamedRef{定理}{prop:indecomposable}）より $A$ の支持にも非一点成分は一つだけである．$b\in B_t$ を取れば，全ての $r\le t$ で $B_t\subseteq \OpenChainComponent{b}{r}{d}$，従って\NamedRef{系}{lem:chain-intersection}より $B_t\subseteq D:=C_X(b)$ となる．$D$ が一点なら $B_t=\{b\}$ である．非自明なら\NamedRef{命題}{prop:component-pads}により
\[
 \{F(H\cup M_t)\mid H\in\CompactHyperspace(D)\}=\{L\cup P''\mid L\in\CompactHyperspace(E)\}
\]
と書ける．$E$ は非自明連結成分で全点が非孤立なので $A'\cap E=\{y\}$ である．同命題の単点集合の対応を逆に使えばやはり $B_t=\{b\}$ となる．いずれの場合も共通近傍点が得られた．

\eqref{eq:shadow-ball}を\NamedRef{補題}{lem:full-ball}に用いると，$B_t$ の各点の閉 $t$ 球は等しい．$A$ 内の二つの非孤立点 $x,z$ は任意の $t>0$ で $B_t$ に入るので $d(x,z)\le t$，従って $x=z$ である．この唯一の点を $x$ とする．$s\in A\setminus\{x\}$，$a=\IsolationRadius{d}(s)$，$p\ne s$ を取る．$t\ge a$ では $x,s\in B_t$ なので $d(s,p)\le t\iff d(x,p)\le t$ である．$d(s,p)\ge a$ と合わせて
\begin{align*}
 d(s,p)&=\inf\{t\ge a\mid d(s,p)\le t\}\\
       &=\inf\{t\ge a\mid d(x,p)\le t\}=\max\{a,d(x,p)\}
\end{align*}
を得る．従って $F^{-1}(\mathcal A(Y,\rho))\subseteq\mathcal A(X,d)$ であり，$F^{-1}$ にも適用して逆向きの包含を得る．\end{proof}

\begin{corollary}\label{cor:admissible-singleton}

\NamedRef{命題}{prop:admissible}の $\MetricSpace{X}{d},\MetricSpace{Y}{\rho},F$ を取る．もしも $x\in X$ が非孤立点ならば，$F(\{x\})$ はただ一つの非孤立点と，その点に付加可能な孤立点からなる．
\end{corollary}

\begin{proof}

定義で付加する集合を $S=\EmptySet$ と取れば $\{x\}=\{x\}\cup S\in\mathcal A(X,d)$ である．従って\NamedRef{命題}{prop:admissible}より $F(\{x\})=\{y\}\cup T$ と書ける．ここで $y$ は $\MetricSpace{Y}{\rho}$ の非孤立点であり，$T$ の各点は $y$ に付加可能な孤立点である．従って $F(\{x\})$ に属する非孤立点は $y$ だけである．\end{proof}

\begin{corollary}\label{cor:one-isolated-switch}

非空コンパクト距離空間 $\MetricSpace{X}{d}$ の孤立点 $p$ と $y\ne p$ を取る．$a=\IsolationRadius{d}(p)$ とする．もしも $y$ を含む開 $a$-連鎖成分 $D$ が孤立点を持たないならば，冪空間のある等長自己同型写像で $\{y,p\}$ が単点集合の像となることと，$p$ が $D$ の全ての点に付加可能であることは同値である．後者の場合，$D$ に交わる集合についてだけ $p$ の所属を反転すれば，$D$ の各 $u$ の単点集合を $\{u,p\}$ に移す等長自己同型写像 $\tau_D$ を得る．
\end{corollary}

\begin{proof}

$F(\{x\})=\{y,p\}$ とする．$C=\OpenChainComponent{x}{a}{d}$ とおくと，\NamedRef{命題}{lem:chain-support}より双方の中心の支持から $F(\CompactHyperspace(C))=\{L\cup\{p\}\mid L\in\CompactHyperspace(D)\}$ となる．$H\mapsto F(H)\setminus\{p\}$ は，$a$ で切断した両冪空間の等長同型写像である．逆写像に著者の単点集合の保存定理（\NamedRef{命題}{prop:no-isolates}）を用いると $u\in D$ ごとに $\{u,p\}=F(\{v\})$ となる $v\in C$ を得る．$D$ が孤立点を持たないので，著者の分離距離の公式（\NamedRef{命題}{lem:isolation}）より $C$ にも孤立点はなく，$C$ は開なので $v$ は $X$ でも非孤立である．\NamedRef{系}{cor:admissible-singleton}より $p$ は $u$ に付加可能である．

逆向きには，$A\cap D\ne\EmptySet$ なら $\tau_D(A)=A\mathbin{\triangle}\{p\}$，それ以外では $\tau_D(A)=A$ と定める．$\tau_D^2=\mathrm{id}$ である．$t<a$ で $\HausdorffDistance{d}(A,B)\le t$ なら両集合の開 $a$-支持は同じなので，反転は同時に起こる．$p$ は自分自身しか覆えず，両側で $p$ を同時に加除しても相互被覆が保たれる．$t\ge a$ では各 $u\in D$ で $\yoclosedball{u}{t}{d}=\yoclosedball{p}{t}{d}$ である．従って $A\cap D\ne\EmptySet$ なら $\setclosed{\tau_D(A)}{t}{d}=\setclosed{A}{t}{d}$ であり，他方の $t$-近傍が $u\in A\cap D$ を含むときは $p$ も含む．ゆえに反転後も両向きの被覆が成り立つ．対合性から全ての $t$ で同値が得られ，$\tau_D$ は等長である．\end{proof}

\begin{corollary}\label{cor:isolated-switch-law}

\NamedRef{系}{cor:one-isolated-switch}の付加可能性の仮定の下で，$\tau_D$ は空集合を固定するものとする．全台有限測度 $\mu$ について，像測度 $(\tau_D)\Pushforward \HyperspaceMeasure{\mu}$ がある有限測度から作った冪空間測度となるための必要十分条件は $\mu(\{p\})=1$ である．そのとき $\tau_D$ は $\HyperspaceMeasure{\mu}$ 自身を保つ．
\end{corollary}

\begin{proof}

$\tau_D$ は空集合を固定する同相写像である．$H=\{D_0\mid D_0\cap D\ne\EmptySet\}$，$J=\{D_0\mid p\in D_0\}$，$q=1-2^{-\mu(\{p\})}$ とおく．$0<\HyperspaceMeasure{\mu}(H)=1-2^{-\mu(D)}<1$ であり，Last--Penroseの\NamedRef{定理}{cit:poisson-restriction}により，標本集合の $\{p\}$ への制限と $X\setminus\{p\}$ への制限は独立である．従って
\[
 \HyperspaceMeasure{\mu}(\tau_D^{-1}(J)\mid H)=1-q,\qquad \HyperspaceMeasure{\mu}(\tau_D^{-1}(J)\mid H^c)=q
\]
となる．$\tau_D^{-1}(H)=H$ だから，像測度が $\HyperspaceMeasure{\nu}$ の形なら同じ独立性から $1-q=q$，従って $\mu(\{p\})=1$ である．逆に $q=1/2$ なら $X\setminus\{p\}$ への制限を固定しても，$p$ の所属の二つの値は同じ条件付き質量を持つ．入替えで積測度は保存され，$(\tau_D)\Pushforward \HyperspaceMeasure{\mu}=\HyperspaceMeasure{\mu}$ を得る．\end{proof}

\begin{corollary}\label{cor:isolated-switch-cone}

非空コンパクト距離空間 $\MetricSpace{X}{d}$ で $p$ を唯一の孤立点とする．もしも $C=X\setminus\{p\}$ とした制限距離空間 $\MetricSpace{C}{d_C}$ が二点以上を持ち連結ならば，ある等長自己同型写像で $\{y,p\}$ が単点集合の像となる $y\in C$ が存在することと，ある $c\ge\diam(C,d_C)$ に対して全ての $u\in C$ で $d(p,u)=c$ となることは同値である．
\end{corollary}

\begin{proof}

$a=\IsolationRadius{d}(p)$ とする．$\MetricSpace{C}{d_C}$ は連結で，$p$ は開 $a$-連鎖で他の点に達しないので $\OpenChainComponent{y}{a}{d}=C$ である．\NamedRef{系}{cor:one-isolated-switch}によって調べるべき条件は
\[
 d(p,v)=\max\{a,d(u,v)\}\qquad(u,v\in C)
\]
である．$v=u$ を代入すると $d(p,u)=a$ が全ての $u$ に対し成り立つ．これを元の式に戻すと $d(u,v)\le a$，従って $\diam(C,d_C)\le a$ を得る．逆に $d(p,u)=c$ が一定で $c\ge\diam(C,d_C)$ ならば $a=c$，$\max\{a,d(u,v)\}=c=d(p,v)$ なので条件を満たす．例えば $\MetricSpace{C}{d_C}=\MetricSpace{[0,2]}{\EuclideanMetric}$，$d(p,u)=\max\{1,u\}$ では $a=1$ で $p$ は $0$ に付加可能だが，$d(p,0)=1<2=d(p,2)$ なので $\{0,p\}$ は単点集合の像にならない．\end{proof}

\section{復元定理の応用と冪空間測度}\label{sec:image}

まず\NamedRef{定理}{thm:reconstruction}とその証明に用いた閉近傍の復元を，局所有限グラフと印付きGromov--Hausdorff空間に適用する．次に冪空間作用素 $\HyperspaceOperator$ が距離を保つ範囲，その反復像までの距離，および対 $(\GHSpace,\HyperspaceOperator(\GHSpace))$ の位相型を調べる．最後に，基礎に確率測度を指定したとき，冪空間からその測度と有限集合の点数をどこまで復元できるかを示す．

\subsection{連鎖成分とグラフの復元，有限集合の識別}

著者の復元定理（\NamedRef{定理}{thm:reconstruction}）が与える基礎の等長同型写像は各尺度の連鎖成分を保つ．閉関係のVietoris持ち上げも与えられた場合には，この等長同型写像が基礎の閉関係を保つための条件を示す．続いて，局所有限グラフ，冪空間の積分解，および全不連結空間における集合の点数を扱う．

\begin{corollary}\label{prop:chain-quotient}

$\MetricSpace{X}{d},\MetricSpace{Y}{\rho}$ と $F$ を\NamedRef{定理}{thm:reconstruction}のように取り，$r>0$ とする．両基礎の開 $r$-連鎖成分の間には，成分間の最小距離を保つ全単射がある．対応する成分 $C,D$ について，全ての $(E,E')\in\SubspacePairs{F}$ に対し $E\cap C\ne\EmptySet\iff E'\cap D\ne\EmptySet$ が成り立つ．また，両成分の切断冪空間の間には，これら全ての組について $\CompactHyperspace(E\cap C)$ を $\CompactHyperspace(E'\cap D)$ に移す等長同型写像がある．
\end{corollary}

\begin{proof}

\NamedRef{定理}{thm:reconstruction}の写像を $f$ とする．鎖 $x_0,\ldots,x_m$ に $f$ を作用させると各歩幅が不変で，$f^{-1}$ についても同じなので $f(\OpenChainComponent{x}{r}{d})=\OpenChainComponent{f(x)}{r}{\rho}$ である．二成分 $C,D$ について $\min_{u\in C,v\in D}d(u,v)=\min_{u'\in f(C),v'\in f(D)}\rho(u',v')$ となる．また $f(E\cap C)=E'\cap f(C)$ だから $E\cap C$ と $E'\cap f(C)$ の非空性は同値である．$d\wedge r$ と $\rho\wedge r$ の間でも $\RestrictionTo{f}{C}$ は等長であるため，$A\mapsto f(A)$ が所要の切断冪空間の写像となる．\end{proof}

\begin{corollary}\label{cor:twin-marks}

\NamedRef{命題}{lem:neighborhood}の仮定の下で，関係 $x\sim_S y$ を $\RelationImage{S}{\{x\}}=\RelationImage{S}{\{y\}}$ で定める．これは写像 $x\mapsto\RelationImage{S}{\{x\}}$ の値が等しいという同値関係である．全ての $\sim_S$-同値類 $E$ を動かした非標識な族 $\{\CompactHyperspace(E)\mid E\in X/{\sim_S}\}$ は，冪空間の距離と $\VietorisRelation{R},\VietorisRelation{S}$ から定まる．距離と二関係を保つ同型は，この族を標的側の対応する族へ全単射に移す．
\end{corollary}

\begin{proof}

$D=\RelationImage{S}{\{x\}}$，$E=\{y\in X\mid \RelationImage{S}{\{y\}}=D\}$ とおく．\NamedRef{命題}{lem:neighborhood}から得た族 $\CompactHyperspace(\RelationImage{S}{A})$ と閉近傍 $\RelationImage{\VietorisRelation{S}}{\{A\}}$ を比較する．\eqref{eq:pure-ball-criterion}より
\[
 \{A\mid \RelationImage{\VietorisRelation{S}}{\{A\}}=\CompactHyperspace(\RelationImage{S}{A})=\CompactHyperspace(D)\}
 =\{A\in\CompactHyperspace(X)\mid A\subseteq E\}
\]
を得る．右辺は $\CompactHyperspace(E)$ である．左辺に現れる $\CompactHyperspace(D)$ は少なくとも中心 $\{x\}$ で実現するから，中心 $x$ を動かすと全ての $\sim_S$-同値類の非標識な族を得る．この操作は距離と $\VietorisRelation{R},\VietorisRelation{S}$ だけで定まるため，それらを保つ同型は得られた族を標的側の族へ全単射に移す．\end{proof}

同じ閉近傍を持つ点の類は閉集合とは限らない．例えば $\MetricSpace{X}{d}=\MetricSpace{\{-1\}\cup[0,1]}{\EuclideanMetric}$ とし，$R=S=\ThresholdRelation{1}{d}$ とおく．$R$ は対角線の近傍を含み，各点は自分と異なる点と隣接する．また $0$ は全点と隣接するので，任意の $A\in\CompactHyperspace(X)$ で $\RelationImage{R}{\RelationImage{S}{A}}=X$ である．ところが
\[
 \RelationImage{S}{\{-1\}}=\{-1,0\},\qquad
 \RelationImage{S}{\{0\}}=X,\qquad
 \RelationImage{S}{\{x\}}=[0,1]\quad(0<x\le1)
\]
であり，$(0,1]$ が一つの同値類となる．次の系では，同値類の閉包から得られる部分冪空間に\NamedRef{定理}{thm:reconstruction}を適用する．

\begin{corollary}[基礎の等長同型写像による閉関係の復元]\label{cor:base-closed-relation}

$\MetricSpace{X}{d},\MetricSpace{Y}{\rho}$ を非空コンパクト距離空間とし，その上の二組の閉関係 $R,S$ と $R',S'$ はそれぞれ\NamedRef{命題}{lem:neighborhood}の仮定を満たすとする．もしも等長同型写像 $F\colon\Kmetric{X}{d}\to\Kmetric{Y}{\rho}$ が
\[
 (F\times F)(\VietorisRelation{R})=\VietorisRelation{R'},\qquad
 (F\times F)(\VietorisRelation{S})=\VietorisRelation{S'}
\]
を満たすならば，全ての $(H,H')\in\SubspacePairs{F}$ に対し $f(H)=H'$ を満たす任意の等長同型写像 $f\colon\MetricSpace{X}{d}\to\MetricSpace{Y}{\rho}$ について
\[
 f(\RelationImage{S}{\{x\}})=\RelationImage{S'}{\{f(x)\}}\qquad(x\in X)
\]
が成り立つ．
\end{corollary}

\begin{proof}

$x\in X$ を固定し，その $\sim_S$-同値類を $E$ とする．\NamedRef{系}{cor:twin-marks}により $F(\CompactHyperspace(E))=\CompactHyperspace(E')$ となる $\sim_{S'}$-同値類 $E'$ がある．$F(\{x\})$ は $E'$ の非空部分集合なので，$y\in E'$ を一つ取れば $\RelationImage{S'}{F(\{x\})}=\RelationImage{S'}{\{y\}}$ である．この閉集合を $D'$ とおく．\NamedRef{命題}{lem:neighborhood}を $A=\{x\}$ に用いると $F(\CompactHyperspace(\RelationImage{S}{\{x\}}))=\CompactHyperspace(D')$ となり，$f$ の仮定から $f(\RelationImage{S}{\{x\}})=D'$ を得る．

$\cl_X(E)$ の非空コンパクト部分集合は $E$ の有限部分集合でHausdorff近似できるから，$\cl_{\CompactHyperspace(X)}(\CompactHyperspace(E))=\CompactHyperspace(\cl_X(E))$ である．標的側でも同様なので，$F$ が同相写像であることから $(\cl_X(E),\cl_Y(E'))\in\SubspacePairs{F}$ である．従って $f(x)\in f(\cl_X(E))=\cl_Y(E')$ である．各 $z\in D'$ について $E'\times\{z\}\subseteq S'$ であり，$S'$ の閉性より $(f(x),z)\in S'$ となる．これで $f(\RelationImage{S}{\{x\}})\subseteq\RelationImage{S'}{\{f(x)\}}$ を得た．$(H',H)\in\SubspacePairs{F^{-1}}$ と $(H,H')\in\SubspacePairs{F}$ は同値であり，そのとき $f^{-1}(H')=H$ であるから，同じ包含を $f(x)$ に用いて $f^{-1}(\RelationImage{S'}{\{f(x)\}})\subseteq\RelationImage{S}{\{x\}}$ を得る．従って等号が成り立つ．特に $f(x)$ の閉近傍は $D'$ であり，$f(x)\in E'$ となる．逆写像にもこれを用いると $f(E)=E'$ が従う．\end{proof}

\begin{lemma}[{Mikhailov \cite[Theorem~1]{Mikhailov2018}}]\label{cit:pure-isometry}

非空コンパクト距離空間 $\MetricSpace{X}{d}$ と $E,F\in\CompactHyperspace(X)$ について
\begin{equation}\label{eq:pure-subspace-isometry}
 \HausdorffDistance{\HausdorffDistance{d}}(\CompactHyperspace(E),\CompactHyperspace(F))
       =\HausdorffDistance{d}(E,F)
\end{equation}
が成り立つ．
\end{lemma}

\begin{proposition}[{Kamalutdinov \cite[Proposition~1]{Kamalutdinov2017}}]\label{cit:hyperspace-spectrum}

非空コンパクト距離空間 $\MetricSpace{X}{d}$ の\emph{距離値集合}を $\specd(X,d)=\{d(x,y)\mid x,y\in X\}$ とする．このとき
\begin{equation}\label{eq:hyperspace-spectrum}
 \specd(\CompactHyperspace(X),\HausdorffDistance{d})=\specd(X,d)
\end{equation}
が成り立つ．
\end{proposition}

第\ref{sec:finite}節で定義した冪空間グラフ $\GraphHyperspace{G}$ を考える．有限グラフでは，非空有限頂点集合 $A,B$ に対する条件 $A\subseteq \RelationImage{\GraphRelation{G}}{B},\ B\subseteq \RelationImage{\GraphRelation{G}}{A}$ は，Boxer（\cite[Definition~3.1]{Boxer2023}）のデジタル冪空間における閉近傍の条件である．

\begin{theorem}[{Witz \cite[Theorem~8.1, pp.~39--40]{Witz2015}}]\label{cit:graph-path-hausdorff}

有限連結グラフ $G$ とその冪空間グラフ $\GraphHyperspace{G}$ の道距離をそれぞれ $d_G,d_{\GraphHyperspace{G}}$ とする．任意の非空頂点部分集合 $A,B\subseteq V(G)$ について
\[
 d_{\GraphHyperspace{G}}(A,B)=\HausdorffDistance{d_G}(A,B)
\]
が成り立つ．
\end{theorem}

Witz（\cite[Chapter~10, p.~50]{Witz2015}）で，頂点部分集合の点数を制限した対称積から基礎を復元できるかを問うた．Boxer（\cite[Corollary~5.2]{Boxer2023}）によれば，有限グラフの頂点写像 $f\colon V(G)\to V(H)$ が与えられているときは，$f$ がグラフ同型であることと，$A\mapsto f(A)$ が冪空間グラフの同型であることが同値である．

連結局所有限な正則グラフに対し，Hida（\cite[Theorem~4.11]{Hida2026}）は，冪空間の非拡大全単射が閉近傍の一致類の商の等長同型写像を誘導し，対応する各類の点数を保つことを示した．以下では正則性を仮定せずに，グラフ同型から各類を求める．

\begin{lemma}\label{lem:graph-twin-propagation}

$G$ を非空連結局所有限単純グラフとする．$[v]=\{w\in V(G)\mid \GraphClosedNeighborhood{G}{w}=\GraphClosedNeighborhood{G}{v}\}$ とおく．閉近傍一致類 $T=[v]$ を動かした非標識な族 $\{\CompactHyperspace(T)\mid T=[v],\ v\in V(G)\}$ は $\GraphHyperspace{G}$ から定まる．従って $\GraphHyperspace{G}$ の同型はこの族を相手側の族へ全単射に対応させる．
\end{lemma}

\begin{proof}

一点の場合は明らかである．それ以外では，$q=\min_{v\in V(G)}\deg(v)$ とおく．Hidaの\NamedRef{定理}{cit:minimum-graph-ball}より，連結局所有限グラフでも，$\Card(\GraphClosedNeighborhood{\GraphHyperspace{G}}{A})$ を最小にする $A$ の族は $L_0=\bigcup_{\deg(v)=q}\CompactHyperspace([v])$ である．著者が有限グラフに用いた漸化式（\NamedRef{命題}{lem:finite-graph-twins}の証明）で，この $L_0$ から順に
\[
 \begin{aligned}
 L_{n+1}=L_n\cup\bigl\{A\ \bigm|\;&
    \exists B\in L_n,\quad A\in\GraphClosedNeighborhood{\GraphHyperspace{G}}{B},\\
 & 1+\Card(\GraphClosedNeighborhood{\GraphHyperspace{G}}{A})
     \in\{2^j\mid j\in\Nzero\}\bigr\}.
 \end{aligned}
\]
と定める．各段の数え上げに必要な $\Card(\RelationImage{\GraphRelation{G}}{A})<\infty$ は，$A$ の有限性と局所有限性から従う．また連結性より，最小次数の頂点から各 $v$ へ長さ $m<\infty$ の道があり，$\CompactHyperspace([v])\subseteq L_{m+1}$ となる．従って有限の場合と同じく，$\bigcup_{n\in\Nzero}L_n$ を $\GraphClosedNeighborhood{\GraphHyperspace{G}}{A}$ の一致で分ければよい．\end{proof}

\begin{theorem}[局所有限グラフの復元]\label{cor:graphs}

有限個の連結成分を持つ非空局所有限単純グラフ $G$ は，非空有限頂点集合の冪空間グラフ $\GraphHyperspace{G}$ から同型を除いて定まる．
\end{theorem}

\begin{proof}

$G$ が連結なら，\NamedRef{補題}{lem:graph-twin-propagation}によって閉近傍一致類の非標識な族が得られる．冪空間グラフの同型が誘導する類どうしの対応に沿って，各類の点数と類間の辺を復元する．局所有限性より $T=[v]\subseteq \GraphClosedNeighborhood{G}{v}$ は有限で，$\Card(T)=\log_2(1+\Card(\CompactHyperspace(T)))$ である．同じ類の二頂点は隣接し，異なる類 $T,U$ の間には全ての辺があるか，一本もないかのどちらかである．前者であることは，$\CompactHyperspace(T)$ と $\CompactHyperspace(U)$ に隣接する一対があることで判定できる．従って各類をその点数のクリークで置き換えると $G$ を得る．

一般に基礎の成分を $G_i$ $(1\le i\le k)$ とする．非空有限頂点集合 $A$ に対して $S(A)=\{i\mid A\cap V(G_i)\ne\EmptySet\}$ とおく．隣接する $A,B$ の各頂点は他方の同じ成分内に等しい頂点または隣接頂点を持つので，$S(A)=S(B)$ である．逆に $S(A)=S(B)=S$ なら，各 $i\in S$ に代表点 $v_i\in V(G_i)$ を一つ固定する．$A$ の各頂点を同じ成分内の道に沿って一辺ずつ $v_i$ に移せば，途中の集合は直前の集合と等しいか隣接し，最後に $\{v_i\mid i\in S\}$ を得る．$B$ も同じ集合に結べる．従って冪空間の成分は非空支持 $S$ に対応し，$A\mapsto(A\cap V(G_i))_{i\in S}$ によりグラフの強積 $\prod_{i\in S}\GraphHyperspace{G_i}$ と同型である．この積での閉近傍は各座標の閉近傍の積である．

連結局所有限グラフの同型類はこの積について可換モノイドをなし，単位元は一点グラフ $K_1$ の型である．$b(H)=\min_{v\in V(H)}\Card(\GraphClosedNeighborhood{H}{v})$ は正の整数で，$b(H_1\times H_2)=b(H_1)b(H_2)$ かつ $b(H)=1\iff\Card(V(H))=1$ である．冪空間の成分の多重集合に空積 $[K_1]$ を一つ加え，著者の\NamedRef{補題}{cit:graded-subproducts}を適用すれば，各因子 $[\GraphHyperspace{G_i}]$ が重複度まで定まる．連結の場合から各 $G_i$ を得る．特に有限の場合は辺に距離 $1$，相異なる非隣接点に距離 $2$ を与えれば，冪空間の距離も隣接時に $1$，非隣接時に $2$ となり，\NamedRef{定理}{thm:reconstruction}からも基礎の同型類が定まる．ここでも各頂点ラベルではなく，類どうしの対応を復元する．\end{proof}

\begin{example}\label{ex:infinite-graph-components}

互いに同型でない局所有限単純グラフ $G,G^\prime$ で，頂点集合は可算，次数は一様有界であり，$\GraphHyperspace{G}$ と $\GraphHyperspace{G^\prime}$ は同型となるものが存在する．
\end{example}

\begin{proof}

$K_j$ を $j$ 頂点の完全グラフとし，$G=\bigsqcup_{n\in\Nzero}(K_2\sqcup K_3)$，$G'=G\sqcup K_6$ と取る．有限支持が $K_2$ を $r$ 個，$K_3$ を $s$ 個含めば，対応する冪空間成分は $K_{3^r7^s}$ である．$r+s>0$ なら各型が可算無限回現れる．$K_6$ を含む支持を加えると頂点数は $63\cdot3^r7^s=3^{r+2}7^{s+1}$ となり，既に可算無限回現れる型だけが増える．従って両冪空間グラフは同型である．一方，$G$ には $K_6$ 成分がなく，$G'$ には一つある．両者は可算で次数は高々 $5$ である．\end{proof}

双方向に覆い合うことから，一方の集合がもう一方を覆うことまで分かる場合がある．次の命題は，三角形のないグラフにも，距離二の二頂点の間の最短路が常に一意なグラフにも適用できる．

\begin{proposition}\label{prop:triangle-free-directed}

$G$ を連結局所有限単純グラフとし，$\RelationImage{\GraphRelation{G}}{A}$ を有限頂点集合 $A$ の単位閉近傍の和とする．もしも三角形に属する各頂点 $x$ から，距離二の各頂点への最短路が一意ならば， $\GraphHyperspace{G}$ の任意の自己同型 $F$ は一方向の被覆 $B\subseteq \RelationImage{\GraphRelation{G}}{A}$ を両方向に保つ．
\end{proposition}

\begin{proof}

\NamedRef{定理}{cor:graphs}の復元で $F$ が誘導する類 $[v]$ の置換を，基礎の自己同型 $g$ で実現する．同じ類 $T$ の中の非空集合は全て同じ頂点を覆い，同じ頂点集合に覆われる．従って $\CompactHyperspace(g^{-1})$ と各 $\CompactHyperspace(T)$ 内の置換を合成して，全ての $\{v\}$ を固定する自己同型に帰着できる．以下この自己同型を $F$ と書く．

まず，任意の $A$ に対し $\RelationImage{\GraphRelation{G}}{F(A)}=\RelationImage{\GraphRelation{G}}{A}$ が示せれば十分である．実際，$A\subseteq \RelationImage{\GraphRelation{G}}{B}$ とすると $B_0=B\cap \RelationImage{\GraphRelation{G}}{A}$ は非空で，$A\in \GraphClosedNeighborhood{\GraphHyperspace{G}}{B_0}$ となる．従って $F(A)\subseteq \RelationImage{\GraphRelation{G}}{F(B_0)}=\RelationImage{\GraphRelation{G}}{B_0}\subseteq \RelationImage{\GraphRelation{G}}{B}$ である．逆写像に同じ議論を用いて $A\subseteq \RelationImage{\GraphRelation{G}}{B}\iff F(A)\subseteq \RelationImage{\GraphRelation{G}}{B}$ を得る．$\RelationImage{\GraphRelation{G}}{F(A)}=\RelationImage{\GraphRelation{G}}{A}$ と合わせれば $\GraphClosedNeighborhood{\GraphHyperspace{G}}{F(A)}=\GraphClosedNeighborhood{\GraphHyperspace{G}}{A}$ も従う．有限グラフではこの二つの等式を頂点数について同時に帰納する．仮定は誘導部分グラフに遺伝する．実際，その中の三角形と相異なる二本の長さ二の最短路は，両端に辺がないため全体でも同じ性質を持つ．

$x\in \RelationImage{\GraphRelation{G}}{A}$ を固定し，$r=\max_v d_G(x,v)$ とする．$x$ を中心とする道距離の閉球 $D$ について，$\CompactHyperspace(D)$ は冪空間で $\{x\}$ から同じ歩数で到達できる頂点の族なので $F$ が保つ．これは各 $d\in D$ への道の同じ段の点を集めれば分かる．従って真の閉球 $D$ に対し，帰納法を $\GraphHyperspace{G[D]}$ 上の制限に用いることができる．$r\le1$ の場合は全ての非空集合が $x$ を覆う．

$r\ge3$ では $D=\yoclosedball{x}{r-1}{d_G}$ とし，各 $a\in A$ に $c_a\in D\cap \GraphClosedNeighborhood{G}{a}$ を選ぶ．$C=\{x\}\cup\{c_a\mid a\in A\}$ は $A$ と相互に覆い合う．帰納法により $C,F(C)$ は $D$ 内で同じ冪空間閉近傍を持つ．従ってある $z\in F(C)$ について $\GraphClosedNeighborhood{G[D]}{z}\subseteq \GraphClosedNeighborhood{G[D]}{x}$ である．そうでなければ，各 $z\in F(C)$ に $w_z\in \GraphClosedNeighborhood{G[D]}{z}\setminus \GraphClosedNeighborhood{G[D]}{x}$ を選んだ集合は $F(C)$ と相互に覆い合うが，$x\in C$ を覆わない．ここで $z\in \GraphClosedNeighborhood{G[D]}{x}$ かつ $D$ は $x$ の半径二の球を含むから $\GraphClosedNeighborhood{G}{z}=\GraphClosedNeighborhood{G[D]}{z}\subseteq \GraphClosedNeighborhood{G}{x}$ である．$F(A)$ が $F(C)$ を覆うので $F(A)\cap \GraphClosedNeighborhood{G}{z}\ne\EmptySet$，従って $x\in \RelationImage{\GraphRelation{G}}{F(A)}$ となる．

$r=2$ とし，$D=\GraphClosedNeighborhood{G}{x}$ とおく．まず，各 $a\notin D$ に $v_a\in \GraphClosedNeighborhood{G}{a}\cap D$ が一意とする．$A\cap D=\EmptySet$ のときは $\GraphClosedNeighborhood{\GraphHyperspace{G}}{A}\cap\CompactHyperspace(D)=\{\{v_a\mid a\in A\}\}$ である．逆に $A\cap D\ne\EmptySet$ とする．$B=((A\cap D)\setminus\{x\})\cup\{v_a\mid a\in A\setminus D\}$ と置き，$A=\{x\}$ の場合だけ $B$ を一つの隣接頂点の単点集合とする．すると $B,B\cup\{x\}$ は異なる二元で，いずれも $A$ と相互に覆い合う．従って $A\cap D\ne\EmptySet$ はこの族が二元以上を持つことと同値であり，$F$ が保つ．

$r=2$ で上の一意性が破れる場合には，仮定より $x$ は三角形に属さず，$D$ は葉 $L=D\setminus\{x\}$ を二つ以上持つ星である．その冪空間で $C$ の閉近傍から葉の所属を
\[
 v\in C\quad\Longleftrightarrow\quad
 H\cap\{x,v\}\ne\EmptySet\quad(H\in \GraphClosedNeighborhood{\GraphHyperspace{G[D]}}{C}\ \text{の全て})
\]
と判定できる．逆向きは，$v\notin C$ のとき $C\cap L$ を取り，空なら $v$ 以外の一葉を取れば分かる．さらに $C\cap L\ne L$ のときは，欠けた葉が $\RelationImage{\GraphRelation{G[D]}}{C}$ に入ることと $x\in C$ が同値である．従って帰納法により $L,D$ 以外の元は全て $F$ が固定し，$\{L,D\}$ も保つ．各 $a\in A\setminus D$ について $v_a\in L\cap \GraphClosedNeighborhood{G}{a}$ を選び $S=\{v_a\mid a\in A\setminus D\}$ と置く．$\{x\}\cup S$ は $A$ と相互に覆い合う．$S\ne L$ ならこの集合は固定されるので $x\in \RelationImage{\GraphRelation{G}}{F(A)}$ となる．$S=L$ なら $L,D\in \GraphClosedNeighborhood{\GraphHyperspace{G}}{A}$ で，$\{L,D\}$ の不変性より $D\in \GraphClosedNeighborhood{\GraphHyperspace{G}}{F(A)}$，従ってやはり $x\in \RelationImage{\GraphRelation{G}}{F(A)}$ となる．逆写像から逆包含を得て，有限の場合の帰納法が閉じる．

無限の場合も $A$ は有限である．$r=\max\{3,\max_{a\in A}d_G(x,a)\}$ とし，$D=\yoclosedball{x}{r-1}{d_G}$ と取れば，局所有限性より $D$ は有限連結である．$r\ge3$ の段落で必要なのはこの $D$ の結論だけであるから，有限の場合を使って $x\in \RelationImage{\GraphRelation{G}}{F(A)}$ を得る．逆写像に適用して等号を得れば，初めの議論から一方向の被覆も両向きに保存される．\end{proof}

\begin{corollary}\label{cor:hyperspace-graph-automorphism}

\NamedRef{命題}{prop:triangle-free-directed}の仮定の下で，冪空間グラフ $\GraphHyperspace{G}$ の各自己同型 $F$ は基礎自己同型から誘導される写像と，冪空間で同じ閉近傍を持つ各類の中の置換との合成である．もしも相異なる基礎頂点の閉近傍が異なるならば，この基礎自己同型は一意である．
\end{corollary}

\begin{proof}

$T$ の対応を実現する基礎自己同型を $g$ とし，$H=\CompactHyperspace(g^{-1})\circ F$ とおく．各 $\CompactHyperspace(T)$ 内で $H(\{v\})$ を $\{v\}$ に戻す置換を選び，その積を $\pi$ とする．同じ $T$ に含まれる二元は冪空間の閉近傍が等しいので，$\pi$ はそのような類内の置換である．$G_0=\pi\circ H$ は全ての単点集合を固定する．\NamedRef{命題}{prop:triangle-free-directed}より
\begin{align*}
 x\in \RelationImage{\GraphRelation{G}}{G_0(A)}&\iff x\in \RelationImage{\GraphRelation{G}}{A},\\
 A\subseteq \RelationImage{\GraphRelation{G}}{B}&\iff G_0(A)\subseteq \RelationImage{\GraphRelation{G}}{G_0(B)}=\RelationImage{\GraphRelation{G}}{B}
\end{align*}
を得る．従って $\GraphClosedNeighborhood{\GraphHyperspace{G}}{G_0(A)}=\GraphClosedNeighborhood{\GraphHyperspace{G}}{A}$ で，$H=\pi^{-1}\circ G_0$ も同じ閉近傍の類の中で作用する．$F=\CompactHyperspace(g)\circ H$ が求める分解である．基礎の各類が一点なら，$\CompactHyperspace([v])$ の像が $g(v)$ を一意に定める．\end{proof}

\begin{localdefinition}[semi-metricとその冪空間]\label{def:finite-semi-metric}

集合 $V$ 上の \emph{semi-metric} とは，任意の $x,y\in V$ に対して
\[
 \delta(x,y)=\delta(y,x),\qquad \delta(x,y)=0\ \Longleftrightarrow\ x=y
\]
を満たす函数 $\delta\colon V\times V\to[0,\infty)$ をいう．三角不等式は仮定しない．
$V$ が非空有限集合のとき，$\CompactHyperspace(V)=\{A\subseteq V\mid A\ne\EmptySet\}$ 上のsemi-metricを
\[
 \HausdorffDistance{\delta}(A,B)
 =\max\left\{\max_{a\in A}\min_{b\in B}\delta(a,b),\
              \max_{b\in B}\min_{a\in A}\delta(a,b)\right\}
\]
で定める．
\end{localdefinition}

\begin{proposition}\label{prop:finite-marked}

$\delta,\delta'$ をそれぞれ非空有限集合 $V,V'$ 上のsemi-metricとする．全単射 $F\colon\Kmetric{V}{\delta}\to\Kmetric{V'}{\delta'}$ を取る．もしも $F$ が任意の $A,B\in\CompactHyperspace(V)$ に対し
\[
 \HausdorffDistance{\delta'}(F(A),F(B))=\HausdorffDistance{\delta}(A,B)
\]
を満たすならば，任意の $x,y\in V$ に対して $\delta'(f(x),f(y))=\delta(x,y)$ を満たす全単射 $f\colon\MetricSpace{V}{\delta}\to\MetricSpace{V'}{\delta'}$ で，$F(\CompactHyperspace(E))=\CompactHyperspace(E')$ となる全ての $E\subseteq V,\ E'\subseteq V'$ について $f(E)=E'$ を満たすものが存在する．
\end{proposition}

\begin{proof}

有限性より，$\HausdorffDistance{\delta}(A,B)$ を定める最大値と最小値は達成される．また $\delta(x,y)=\HausdorffDistance{\delta}(\{x\},\{y\})$ である．従って $\delta,\delta'$ の値域は等しい．共通の正の値域を $[1,2]$ へ狭義単調に写す $\theta$ を取り，$\theta(0)=0$ とする．$d=\theta\circ\delta$，$e=\theta\circ\delta'$ は，異なる三点の二辺の和が $2$ 以上なので距離である．$\theta$ が有限個の最大・最小と可換なことから $\HausdorffDistance{d}=\theta\circ\HausdorffDistance{\delta}$ で，$e$ 側も同様である．従って $F$ は新しい距離でも等長であり，$d,e$ を保つ基礎全単射は $\theta$ の単射性より $\delta,\delta'$ を保つ． 有限距離空間の復元定理（\NamedRef{命題}{lem:finite-metric-marked}）を $\MetricSpace{V}{d},\MetricSpace{V'}{e}$ に適用すれば，全ての $(E,E')\in\SubspacePairs{F}$ に対し $f(E)=E'$ を満たす全単射 $f$ を得る．\end{proof}

非空コンパクト距離空間 $\MetricSpace{X}{d},\MetricSpace{Y}{\rho}$ の間の全単射 $g$ が\emph{距離順序を保つ}とは，狭義増加全単射 $\theta\colon\specd(X,d)\to\specd(Y,\rho)$ が存在して $\rho(g(x),g(u))=\theta(d(x,u))$ $(x,u\in X)$ となることをいう．Kamalutdinov（\cite[Definitions~2--4, Theorem~3]{Kamalutdinov2017}）は，このとき $A\mapsto g(A)$ も同じ $\theta$ により冪空間の距離順序を保つことを示した．次に，冪空間の間にそのような写像が与えられたとき，基礎の二点間距離の順序を復元する．

\begin{corollary}\label{cor:ordinal}

$\MetricSpace{X}{d},\MetricSpace{Y}{\rho}$ を非空コンパクト距離空間とする．全単射
\[
 F\colon \Kmetric{X}{d}\to\Kmetric{Y}{\rho}
\]
を取る．もしも $F$ が Hausdorff 距離の順序を保つならば，その距離値の変換 $\theta$ に対して全単射 $f\colon\MetricSpace{X}{d}\to\MetricSpace{Y}{\rho}$ が存在して
\[
 \begin{aligned}
 \rho(f(x),f(u))&=\theta(d(x,u)) &&(x,u\in X),\\
 f(E)&=E' &&\bigl((E,E')\in\SubspacePairs{F}\bigr)
 \end{aligned}
\]
が成り立つ．
\end{corollary}

\begin{proof}

Kamalutdinovの\NamedRef{命題}{cit:hyperspace-spectrum}より $\theta$ の定義域と値域はそれぞれ $\specd(X,d)$ と $\specd(Y,\rho)$ である．両者は実数のコンパクト部分集合で，順序位相は相対位相に一致する．従って順序同型 $\theta$ は同相で，$\theta(0)=0$ である．$d'(x,u)=\theta(d(x,u))$ とおくと
\[
 d'(x,u)=\HausdorffDistance{\rho}(F(\{x\}),F(\{u\}))
\]
なので $d'$ は距離であり，$\theta$ とその逆の $0$ での連続性より元の位相を誘導する．コンパクト集合上で達成される最大・最小に $\theta$ を通せば $\HausdorffDistance{d'}(A,B)=\theta(\HausdorffDistance{d}(A,B))$ である．従って $F$ は $\MetricSpace{X}{d'}$ と $\MetricSpace{Y}{\rho}$ の冪空間の間の等長同型写像である．コンパクト部分集合の族も $F$ の集合としての作用も同じなので，$\SubspacePairs{F}$ は距離の変更で変わらない．\NamedRef{定理}{thm:reconstruction}の $f$ は $\rho(f(x),f(u))=d'(x,u)$ と，主張の二番目の等式を満たす．\end{proof}

開連鎖成分の数え上げには，基礎全体の復元とは別の帰結もある．
有限基礎の冪空間が複数の冪空間の積になる場合を求め，次いで全不連結な基礎で冪空間の各元の点数を調べる．

\begin{theorem}[{Bang--Zsigmondyの定理の底 $2$ の場合，Zsigmondy~\cite[Section~XII, p.~283]{Zsigmondy1892}}]\label{cit:primitive-divisor}

整数 $n>1$ を取る．もしも $n\ne6$ ならば，ある素数 $p$ が存在して
\[
 p\mid 2^n-1,\qquad p\nmid 2^j-1\quad(1\le j<n)
\]
となる．
\end{theorem}

\begin{proposition}[有限冪空間の積分解の例外]\label{cor:finite-product-exception}

$\MetricSpace{C}{d_C}$ と $\MetricSpace{C_i}{d_i}$ $(0\le i<k)$ をそれぞれ二点以上を持つ有限距離空間とし，$k\ge2$ とする．$\Kmetric{C}{d_C}$ が $\IndexedMaxProduct_i\Kmetric{C_i}{d_i}$ に等長となるのは，$\MetricSpace{C}{d_C}$ が六点等距離空間で，因子 $\MetricSpace{C_i}{d_i}$ が順序を除き，同じ辺長の二点，二点，三点の等距離空間となる場合に限る．
\end{proposition}

\begin{proof}

$n=\Card(C)$，$n_i=\Card(C_i)$ とする．元の個数から $2^n-1=\prod_i(2^{n_i}-1)$ であり，$2\le n_i<n$ である．$n\ne6$ ならBang--Zsigmondyの定理（\NamedRef{定理}{cit:primitive-divisor}）が与える素数は左辺を割り，右辺のどの因子も割らず矛盾する．$n=6$ のとき $63$ を割る $2^j-1$ $(2\le j<6)$ は $3,7$ に限るので，$63=3\cdot3\cdot7$ より基礎の点数は $2,2,3$ である．

全因子での最小の正距離を $\delta$ とし，$r>\delta$ を $0<d_i(u,v)<r\iff d_i(u,v)=\delta$ となるように取る．距離 $\delta$ が現れる座標 $i$ に著者の連鎖成分の個数公式（\eqref{eq:chain-product-count}）を用いると $j\ne i$ の全因子は開 $r$-連鎖連結となる．そのような $j$ にも距離 $\delta$ の辺があるので，逆に第 $i$ 因子も連鎖連結である．従って両二点因子の辺長は $\delta$ で，それぞれの冪空間の三点を半径 $\delta$ の球内で自由に選べる．

積の全ての閉 $\delta$ 球の点数は $3\cdot3$ の倍数である．単点集合 $\{x\}$ の閉球を数えれば $9\mid 2^{j}-1$，$j=\Card(\yoclosedball{x}{\delta}{d_C})$ となる．$1\le j\le6$ でこれを満たすのは $j=6$ だけなので $\diam(C,d_C)\le\delta$ である．積の相異なる点の距離は $\delta$ 以上で，$\MetricSpace{C}{d_C}$ は単点埋込みを通じてこの積に入るから，各正距離は $\delta$ に等しい．各因子も同じ積に埋め込めるので等距離である．逆に共通辺長 $\delta$ の上記の三因子の積と六点空間の冪空間はいずれも辺長 $\delta$ の $63$ 点等距離空間である．\end{proof}

孤立点のない全不連結空間では，連鎖成分を二つの尺度で数えれば，測度を指定せずに有限集合の点数を識別できる．

\begin{lemma}\label{lem:cantor-support-count}

$\MetricSpace{X}{d}$ を孤立点のない非空全不連結コンパクト距離空間とし，$\MetricSpace{Y}{\rho}$ を非空コンパクト距離空間とする．等長同型写像 $F\colon\Kmetric{X}{d}\to\Kmetric{Y}{\rho}$ は，任意の $r>0$ と $A\in\CompactHyperspace(X)$ について，$A$ と $F(A)$ がそれぞれの基礎で交わる開 $r$-連鎖成分の個数を保つ．
\end{lemma}

\begin{proof}

$r>0$ を固定し，開 $r$-連鎖成分 $C_i$ に含まれる開 $s$-連鎖成分数を $n_i(s)$ $(s<r)$ とする．$C_i$ は無限で，全不連結性と\NamedRef{系}{lem:chain-intersection}より，その任意の相異なる有限個の点は小さい尺度で別々の成分に入る．従って $\min_i n_i(s)\to\infty$ である．

支持 $S$ の冪空間成分を細分したときの成分数は
\[
 q_S(s)=\prod_{i\in S}(2^{n_i(s)}-1)
\]
となる．実際，$i\in S$ の各座標で細かい成分を空でないように選び，他の座標では一つも選ばない．対応する像の支持を $S'$ とすれば $q_S(s)=q'_{S'}(s)$ であり，全支持での最小値も等しい．この最小値は無限に増えるので，特に像側の一元支持についても $2^{n'_j(s)}-1\to\infty$ である．

両側の指数が全て $7$ 以上となる $s$ を選ぶ．二つの積で同じ指数の因子を相殺し，因子が残れば最大の指数を $n$ とする．Bang--Zsigmondyの定理（\NamedRef{定理}{cit:primitive-divisor}）が与える素数 $p$ は $2^n-1$ を割り，反対側に残った $2^j-1$ $(j<n)$ のどれも割らないので矛盾する．従って指数の多重集合は一致し，特に $\Card(S)=\Card(S')$ となる．\end{proof}

\begin{corollary}\label{cor:cantor-cardinality}

$\MetricSpace{X}{d}$ を孤立点のない非空全不連結コンパクト距離空間とし，$\MetricSpace{Y}{\rho}$ を非空コンパクト距離空間とする．両冪空間の間の任意の等長同型写像 $F$ は，各整数 $k\ge1$ に対して $k$ 点集合の族を $k$ 点集合の族へ全射に移す．
\end{corollary}

\begin{proof}

\NamedRef{定理}{thm:reconstruction}より $\MetricSpace{Y}{\rho}$ は $\MetricSpace{X}{d}$ に等長なので，いずれの空間も全不連結である．相異なる $u,v$ について\NamedRef{系}{lem:chain-intersection}より $v\notin \OpenChainComponent{u}{2^{-n}}{d}$ となる $n$ がある．従って $A$ の任意の $m$ 個の相異なる点は，十分大きな $n$ で互いに異なる開 $2^{-n}$-連鎖成分に入る．一方 $\Card(S_{2^{-n}}^{d}(A))\le\Card(A)$ だから，その個数の上限は $A$ が有限なら $\Card(A)$，無限なら $+\infty$ である．\NamedRef{補題}{lem:cantor-support-count}より各 $n$ で $\Card(S_{2^{-n}}^{d}(A))=\Card(S_{2^{-n}}^{\rho}(F(A)))$ なので，任意の $k\ge1$ で $\Card(A)=k\iff\Card(F(A))=k$ となる．$F$ の全射性から所要の族の等式を得る．\end{proof}

\begin{example}\label{ex:cantor-infinite-clouds}

二進列の空間 $X=\{0,1\}^{\Nzero}$ に，初めて異なる座標が $n$ のとき距離を $2^{-n}$ とする超距離 $d$ を入れる．$\mu=((\DiracProbability_0+\DiracProbability_1)/2)^{\otimes\Nzero}$ とする．$\Kmetric{X}{d}$ の等長同型写像で，空集合を固定して拡張すると全ての $c>0$ で $\HyperspaceMeasure{c\mu}$ を保ち，可算なコンパクト集合を孤立点のない非可算なコンパクト集合に移すものがある．
\end{example}

\begin{proof}

$n\in\Nzero$ と $H\in\CompactHyperspace(X)$ に対し，長さ $n$ の語 $s$ に対応する筒 $[s]$ と，$H$ に交わる筒の添字集合を
\[
 [s]=\{x\in X\mid x_i=s_i\ (0\le i<n)\},\qquad
 S_n(H)=\{s\in\{0,1\}^n\mid H\cap[s]\ne\EmptySet\}
\]
とおく．各 $s\in S_n(H)$ には二つの子 $s0,s1$ がある．$\Card(S_n(H))=m$ のとき，$S_n(H)$ を固定したまま次の支持に $j$ 個の語を選ぶ方法の数は
\[
 \binom{m}{j-m}2^{2m-j}\qquad(m\le j\le2m)
\]
である．両子を選ぶ親を $j-m$ 個決め，他の親で一子を選ぶからである．従って $\Card(S_n(A))=\Card(S_n(B))$ が全ての $n$ で成り立てば，支持の木の各頂点で，子を次段の語数ごとに全単射で対応させられる．指定の枝では $S_{n+1}(A)$ を $S_{n+1}(B)$ に対応させる．整合する無限枝 $\{S_n\}_{n\in\Nzero}$ に対応する非空コンパクト集合は $\bigcap_{n\in\Nzero}\bigcup_{s\in S_n}[s]$ で一意に定まる．従って $A$ を $B$ に移す全単射 $F$ が得られる．二つの支持が初めて異なる深さが $n+1$ ならHausdorff距離は $2^{-n}$ であるから，この写像は等長である．

$F(\EmptySet)=\EmptySet$ と定める．深さ $n$ の非空な支持 $S$ に対して $E_{n,S}=\{H\in\CompactHyperspace(X)\mid S_n(H)=S\}$ とおく．長さ $n$ の各筒は質量 $2^{-n}$ を持つので，$m=\Card(S)$ に対して
\[
 \HyperspaceMeasure{c\mu}(E_{n,S})=(1-2^{-c2^{-n}})^m2^{-c2^{-n}(2^n-m)}
\]
である．語の個数が $S$ と等しい支持 $S'$ が存在し，$F(E_{n,S})=E_{n,S'}$ となる．深さ $k\ge n$ の支持 $T$ から各語の初めの $n$ 文字を取って得る集合を $\pi_n(T)$ とすると，$E_{n,S}\cap E_{k,T}$ は $S=\pi_n(T)$ のとき $E_{k,T}$，それ以外のとき空である．従って深さ $n$ を固定して得る $E_{n,S}$ と $\{\EmptySet\}$ がなす有限分割は深さとともに細分される．各 $E_{n,S}$ は開閉で，そのHausdorff直径は $2^{-n}$ 以下であるから，これらの分割はBorel集合族を生成する．有限分割上の値が一致するので，確率測度の一意性より $F\Pushforward\HyperspaceMeasure{c\mu}=\HyperspaceMeasure{c\mu}$ である．

$1$ を高々一つ含む列全体を $A$ とする．これは可算なコンパクト集合である．$B$ の支持は，根だけからなる列から始める．先頭の語 $s$ を取り出し，他の語 $u$ を順に $u0$ に更新してから，末尾に $s0,s1$ を加える．$A$ が当たる長さ $n$ の語は $0^n$ と $0^i10^{n-1-i}$ $(0\le i<n)$ であり，$B$ の語は一段で一つ増える．従って
\[
 \Card(S_n(A))=\Card(S_n(B))=n+1\qquad(n\in\Nzero)
\]
となる．どの語の延長も有限段で先頭に達して二分されるため，残った枝の集合 $B$ は孤立点を持たない非空コンパクト集合である．分岐を繰り返すと異なる二進列に異なる枝が対応し，$B$ は非可算である．以上の全単射をこの $A,B$ に適用する．\end{proof}

\subsection{閉埋込みと有限基礎からの距離}

基礎空間とともに有限個の非空コンパクト部分集合を番号付きで指定すると，冪空間作用素は印付きGromov--Hausdorff空間の固有な閉埋込みを与える．一方の基礎が二点以上の有限距離空間である場合に，距離値の最小間隔から距離保存を保証する閾値を求める．さらに印のない場合には，任意の非空開集合の中で，冪空間化後の距離と基礎の距離との比が $[1/2,1]$ の各値を取ることを示す．
$k\in\Nzero$ とする．非空コンパクト距離空間 $\MetricSpace{X}{d}$ とその番号付きの非空コンパクト部分集合 $E_i$（$0\le i<k$）からなる組の
等長類を $\mathbf X=\MarkedIsometryClass{\MetricSpace{X}{d}}{\{E_i\}_{0\le i<k}}$ とし，これらの印付き等長類全体を $\MarkedGHSpace{k}$ とする．
$\mathbf Y=\MarkedIsometryClass{\MetricSpace{Y}{\rho}}{\{F_i\}_{0\le i<k}}$ に対し，$E_k=X$，$F_k=Y$ とおき，
\[
 \MarkedGHDistance{k}(\mathbf X,\mathbf Y)
  =\inf_{\MetricSpace{Z}{\sigma},\,i,\,j}\ \max_{0\le \ell\le k}\HausdorffDistance{\sigma}(i(E_\ell),j(F_\ell))
\]
と定める．下限は距離空間 $\MetricSpace{Z}{\sigma}$ と等長埋め込み
$i\colon \MetricSpace{X}{d}\to\MetricSpace{Z}{\sigma}$，$j\colon \MetricSpace{Y}{\rho}\to\MetricSpace{Z}{\sigma}$ にわたる．
これはMiermont（\cite[Section~6.4]{Miermont2009}）の印付きGromov--Hausdorff距離である．$k=1$ の場合，Ahumada GómezとChe（\cite[Definitions~2.6--2.7]{AhumadaChe2024}）は二つのHausdorff距離 $u,v$ の最大 $\max\{u,v\}$ を和 $u+v$ に替えた距離を用いている．以下では上記の最大を用いる．

閉対応が定める冪空間測度について歪みを積分し，印付きGromov--Hausdorff距離を求める．$\MetricSpace{Z}{h}=\MetricSpace{X}{d}\bp\MetricSpace{Y}{\rho}$ とし，第\ref{sec:related}節で定めた歪み $\dis$ を用いる（\NamedRef{補題}{lem:distortion-continuity}）．すなわち $\dis(\EmptySet)=0$ とし，非空コンパクト集合 $A\subseteq Z$ に対しては $\dis(A)=\max_{(x,y),(u,v)\in A}\abs{d(x,u)-\rho(y,v)}$ とする．各 $\ell$ に対して $C_\ell=C\cap(E_\ell\times F_\ell)$ と書き，印を覆う閉対応の族を
\[
 \mathcal C=\{C\in\CompactHyperspace(Z)\mid
   \CoordinateProjection_X C_\ell=E_\ell,\ \CoordinateProjection_Y C_\ell=F_\ell
   \quad(0\le\ell\le k)\}
\]
とする．

\begin{proposition}[{Miermontの対応公式とKhezeliによる最小値の達成}]\label{cit:marked-correspondence}

$k\in\Nzero$，$\mathbf X,\mathbf Y\in\MarkedGHSpace{k}$ とする．各印を両側で覆う閉対応の族 $\mathcal C$ について
\begin{equation}\label{eq:marked-correspondence}
               2\MarkedGHDistance{k}(\mathbf X,\mathbf Y)=\min_{C\in\mathcal C}\dis(C)
\end{equation}
が成り立つ．
\end{proposition}

\begin{proof}

Miermont（\cite[Proposition~9(i), p.~766]{Miermont2009}）は，同じ族 $\mathcal C$ にわたる下限が $2\MarkedGHDistance{k}(\mathbf X,\mathbf Y)$ に等しいことを示した．各印を非空コンパクト部分集合とし，$k$ 個の印の距離に最大距離を取ると，Khezeli（\cite[著者稿v5, Proposition~2.36, Lemma~2.37, Example~2.38, p.~22]{Khezeli2023}）によりこの下限を達成する閉対応 $C\in\mathcal C$ を取れる．\end{proof}

\begin{lemma}[{Miermont \cite[Proposition~9(iii)]{Miermont2009}}]\label{cit:marked-precompact}

$\mathcal E\subseteq\MarkedGHSpace{k}$ とし，指定した集合を忘れて得る基礎空間の族を $\mathcal E_0\subseteq\GHSpace$ とする．$\mathcal E$ が $\MetricSpace{\MarkedGHSpace{k}}{\MarkedGHDistance{k}}$ で相対コンパクトであることと，$\mathcal E_0$ が $\MetricSpace{\GHSpace}{\GHDistance}$ で相対コンパクトであることは同値である．
\end{lemma}

基礎空間の相対コンパクト性について，Miermont（\cite[Proposition~5(ii), p.~762]{Miermont2009}）は直径と被覆数による次の必要十分条件を述べている．この条件の十分性はD.~Burago，Y.~Burago，S.~Ivanovの定理（\cite[Theorem~7.4.15, p.~264]{BBI2001}）からも従う．

\begin{theorem}[{Gromovの相対コンパクト性定理}]\label{cit:gh-covering}

$\mathcal E_0\subseteq\GHSpace$ とする．$s>0$ に対し，$N_s(X,d)$ を $\MetricSpace{X}{d}$ を覆う半径 $s$ の開球の最少個数とする．$\mathcal E_0$ が $\MetricSpace{\GHSpace}{\GHDistance}$ で相対コンパクトであるための必要十分条件は，
\[
 \sup_{\IsometryClass{X}{d}\in\mathcal E_0}\diam(X,d)<\infty,\qquad
 \sup_{\IsometryClass{X}{d}\in\mathcal E_0}N_s(X,d)<\infty\quad(s>0)
\]
である．
\end{theorem}

\begin{lemma}[分離点数による相対コンパクト性の判定]\label{lem:gh-packing}

$\mathcal E_0\subseteq\GHSpace$ とする．$\mathcal E_0$ が相対コンパクトであるための必要十分条件は
\begin{equation}\label{eq:gh-packing-criterion}
 \sup_{\IsometryClass{X}{d}\in\mathcal E_0}\diam(X,d)<\infty,\qquad
 \sup_{\IsometryClass{X}{d}\in\mathcal E_0}\PackingNumber{s}(X,d)<\infty\quad(s>0)
\end{equation}
である．
\end{lemma}

\begin{proof}

半径 $s/2$ の開球は，互いに $s$ より大きく離れた点を高々一点含む．逆に，そのような点の極大集合 $D$ について $X=\bigcup_{z\in D}\yoclosedball{z}{s}{d}$ である．従って
\[
 N_{2s}(X,d)\le\Card(D)\le \PackingNumber{s}(X,d)\le N_{s/2}(X,d)
\]
となる．全ての $s>0$ での $N_s$ の一様有界性と $\PackingNumber{s}$ の一様有界性は同値である．従ってGromovの\NamedRef{定理}{cit:gh-covering}の被覆数を分離点数に置き換えると，\eqref{eq:gh-packing-criterion}を得る．\end{proof}

\begin{proposition}[強度を増したときの歪みの平均]\label{prop:cloud-marked-distance}

$\mathcal C$ 上で，台が $C$ に等しい確率測度 $\mu_C$ を\NamedRef{補題}{lem:cloud-law-selection}のように連続に選び，$t>0$ に対して $\Lambda_t(C)=\HyperspaceMeasure{t\mu_C}$ とおく．このとき
\begin{equation}\label{eq:cloud-marked-distance}
 2\MarkedGHDistance{k}(\mathbf X,\mathbf Y)=
       \lim_{t\to\infty}\ \min_{C\in\mathcal C}\int \dis\,d\Lambda_t(C)
\end{equation}
が成り立つ．
\end{proposition}

\begin{proof}

$X\times Y\in\mathcal C$ であり，Michaelの\NamedRef{定理}{cit:michael-closed-hits}より各印の射影条件は閉である．従って $\mathcal C$ は非空コンパクトである．$g_t(C)=\int \dis\,d\Lambda_t(C)$ は\NamedRef{補題}{lem:cloud-law-embedding}より連続で，最小値を持つ．$M=\max \dis$，$\delta>0$ とする．$\Lambda_t(C)$ は $\{\EmptySet\}\cup\CompactHyperspace(C)$ に集中する．$A\in\CompactHyperspace(C)$ で $\HausdorffDistance{h}(A,C)\le\delta$ なら，$A\subseteq C$ と\NamedRef{補題}{lem:distortion-continuity}より $0\le\dis(C)-\dis(A)\le4\delta$ だから
\[
 0\le \dis(C)-g_t(C)\le 4\delta+
 M\,\Lambda_t(C)(\{\EmptySet\}\cup\{A\ne\EmptySet\mid\HausdorffDistance{h}(A,C)>\delta\})
\]
を得る．\NamedRef{補題}{lem:cloud-uniform-concentration}より，右辺の第二項は $C$ に一様に零に近づく．$\delta\downarrow0$ とすれば $\sup_C\abs{g_t(C)-\dis(C)}\to0$ である．最小値の差もこの上界以下だから，Miermontの対応公式（\NamedRef{命題}{cit:marked-correspondence}）から結論を得る．\end{proof}

\begin{theorem}[{Diniの定理，Billingsley \cite[Appendix~M8, p.~242]{Billingsley1999}}]\label{cit:dini}

$\MetricSpace{S}{d_S}$ を非空コンパクト距離空間とし，$u_n\colon\MetricSpace{S}{d_S}\to\MetricSpace{\R}{\EuclideanMetric}$ $(n\in\Nzero)$ を連続函数とする．もしも全ての $x\in S$ について $u_n(x)\downarrow0$ ならば，$\sup_{x\in S}u_n(x)\to0$ である．
\end{theorem}

\begin{proposition}[固定した強度における歪みのモーメント]\label{prop:cloud-moment-distance}

\NamedRef{命題}{prop:cloud-marked-distance}と同じ連続選択を用い，$\Lambda_1(C)=\HyperspaceMeasure{\mu_C}$ とする．このとき
\[
 2\MarkedGHDistance{k}(\mathbf X,\mathbf Y)=
       \lim_{p\to\infty}\ \min_{C\in\mathcal C}\norm{\dis}_{L^p(\Lambda_1(C))}
\]
が成り立つ．
\end{proposition}

\begin{proof}

$g_p(C)=(\int \dis^p\,d\Lambda_1(C))^{1/p}$ とおく．台は $\{\EmptySet\}\cup\CompactHyperspace(C)$ で，その上で $\dis(A)\le \dis(C)$ となる．しかも $C$ が台に入るので，$\dis(C)>0$ のとき各 $0<b<\dis(C)$ に対し $\Lambda_1(C)(\{\dis>b\})>0$ である．従って $\norm{\dis}_{L^\infty(\Lambda_1(C))}=\dis(C)$ となる．各 $g_p$ は弱連続性より $C$ の連続函数であり，確率測度の $L^p$ ノルムの単調性より $g_n(C)\uparrow \dis(C)$ である．$\mathcal C$ はコンパクトで $\dis$ は連続なので，$u_n(C)=\dis(C)-g_{n+1}(C)$ にDiniの\NamedRef{定理}{cit:dini}を適用すると $\sup_{C\in\mathcal C}u_n(C)\to0$ を得る．$p\ge1$ について $0\le \dis(C)-g_p(C)\le \dis(C)-g_{\floor{p}}(C)$ と評価し，最小値を比較すればMiermontの対応公式（\NamedRef{命題}{cit:marked-correspondence}）より主張が従う．\end{proof}

冪空間化で収束する列から基礎の収束部分列を取り出せることを用いて，印を指定した場合の閉埋込みを示す．

\begin{lemma}\label{lem:marked-nonexpansion}

$\HyperspaceOperator_k(\mathbf X)=\MarkedIsometryClass{\Kmetric{X}{d}}{\{\CompactHyperspace(E_i)\}_{0\le i<k}}$ は
$\MetricSpace{\MarkedGHSpace{k}}{\MarkedGHDistance{k}}$ からそれ自身への非拡大写像である．
\end{lemma}

\begin{proof}

共通の距離空間への等長埋め込み $i,j$ を固定し，$W=i(X)\cup j(Y)$ に制限距離 $\sigma$ を入れる．$A\mapsto i(A)$，$B\mapsto j(B)$ は $\Kmetric{W}{\sigma}$ への等長埋め込みである．Mikhailovの距離公式\eqref{eq:pure-subspace-isometry}より各 $\ell\le k$ で，その中での印どうしのHausdorff距離は
\[
 \HausdorffDistance{\HausdorffDistance{\sigma}}
  (\CompactHyperspace(i(E_\ell)),\CompactHyperspace(j(F_\ell)))
 =\HausdorffDistance{\sigma}(i(E_\ell),j(F_\ell))
\]
に等しい．従って $\ell$ についての最大はもとの埋込み対で得る値に等しい．$i,j$ について下限を取れば結論が従う．\end{proof}

\begin{proposition}[印付き冪空間作用素の固有性と閉埋込み]\label{cor:marked-embedding}

各 $k\in\Nzero$ に対し，$\HyperspaceOperator_k$ は $\MetricSpace{\MarkedGHSpace{k}}{\MarkedGHDistance{k}}$ からそれ自身への固有な閉埋込みである．
\end{proposition}

\begin{proof}

\NamedRef{補題}{lem:marked-nonexpansion}より $\HyperspaceOperator_k$ は連続である．$\HyperspaceOperator_k\mathbf X=\HyperspaceOperator_k\mathbf Y$ なら各部分冪空間を対応させる等長同型写像があり，\NamedRef{定理}{thm:reconstruction}より $\mathbf X=\mathbf Y$ なので単射である．

$\mathbf X_j$ の基礎を $\MetricSpace{X_j}{d_j}$ とし，$\HyperspaceOperator_k\mathbf X_j\to\mathbf W$ とする．印を忘れた冪空間の列は相対コンパクトである．単点埋込みが等長なので，全ての $s>0$ に対して
\[
 \diam(X_j,d_j)\le\diam(\CompactHyperspace(X_j),\HausdorffDistance{d_j}),\qquad
 \PackingNumber{s}(X_j,d_j)\le \PackingNumber{s}(\CompactHyperspace(X_j),\HausdorffDistance{d_j})
\]
である．\NamedRef{補題}{lem:gh-packing}とMiermontの判定（\NamedRef{補題}{cit:marked-precompact}）をこの順に使うと $\{\mathbf X_j\}_j$ は相対コンパクトとなる．従ってある部分列について $\mathbf X_{j_m}\to\mathbf X$，$\HyperspaceOperator_k\mathbf X=\mathbf W$ である．特に閉集合内から取った列なら $\mathbf X$ は同じ閉集合に属し，$\HyperspaceOperator_k$ は閉写像である．連続な閉単射なので閉埋込みとなる．またコンパクトな $K$ と $\mathbf X_j\in \HyperspaceOperator_k^{-1}(K)$ に対しては，まず像の収束部分列を選べば $\mathbf W\in K$ で，上の $\mathbf X$ は $\HyperspaceOperator_k^{-1}(K)$ に属する．ゆえに逆像もコンパクトである．\end{proof}

\begin{corollary}\label{cor:embedding}

冪空間作用素 $\HyperspaceOperator$ は $\MetricSpace{\GHSpace}{\GHDistance}$ からそれ自身への位相的埋込みであり，その像は閉集合である．
\end{corollary}

\begin{proof}

指定する部分集合の個数を $m$ とする．$m=0$ では印付き空間は基礎空間だけであり，印付き冪空間作用素は $\IsometryClass{X}{d}\mapsto\IsometryClass{\CompactHyperspace(X)}{\HausdorffDistance{d}}=\HyperspaceOperator(\IsometryClass{X}{d})$ となる．従って\NamedRef{命題}{cor:marked-embedding}の閉像性と埋込みの主張がそのまま $\HyperspaceOperator$ に適用される．\end{proof}

二点以上を持つ有限距離空間 $\MetricSpace{X}{d}$ について，$\eta(X,d)=\min\{\abs{s-t}\mid s,t\in\specd(X,d),\ s\ne t\}$ とおく．
相異なる非対角点対 $\{x,y\}\ne\{u,v\}$ に対して $d(x,y)\ne d(u,v)$ となる有限距離空間 $\MetricSpace{X}{d}$ を\emph{強剛}と呼ぶ．著者の定理（\cite[Theorem~3.6]{IshikiFiniteHyperspaces}）によれば，$\MetricSpace{X}{d},\MetricSpace{Y}{\rho}$ がともに強剛で $2\le\Card(X)=\Card(Y)<\infty$ のとき，$h_0=\GHDistance(\HyperspaceOperator(\IsometryClass{X}{d}),\HyperspaceOperator(\IsometryClass{Y}{\rho}))$ とおけば $4h_0<\eta(X,d)$ から $\GHDistance(\IsometryClass{X}{d},\IsometryClass{Y}{\rho})=h_0$ が従う．

\begin{theorem}\label{thm:finite-gap}

$\mathbf X,\mathbf Y\in\MarkedGHSpace{k}$ の基礎をそれぞれ $\MetricSpace{X}{d},\MetricSpace{Y}{\rho}$ とし，$\MetricSpace{X}{d}$ を二点以上の有限距離空間とする．
このとき
\[
 h=\MarkedGHDistance{k}(\HyperspaceOperator_k\mathbf X,\HyperspaceOperator_k\mathbf Y)<\eta(X,d)/4
 \quad\Longrightarrow\quad \MarkedGHDistance{k}(\mathbf X,\mathbf Y)=h
\]
が成り立つ．
特に，もしも $\MarkedGHDistance{k}(\mathbf X,\mathbf Y)<\eta(X,d)/4$ ならば，距離が保存される．
\end{theorem}

\begin{proof}

Miermontの対応公式とKhezeliによる最小値の達成（\NamedRef{命題}{cit:marked-correspondence}）により，$\HyperspaceOperator_k\mathbf Y$ から $\HyperspaceOperator_k\mathbf X$ への印を覆う閉対応 $C$ で歪みが $2h$ のものがある．$(A,B),(A,B')\in C$ なら $\HausdorffDistance{d}(B,B')\le2h<\eta(X,d)$ である．Kamalutdinovの\NamedRef{命題}{cit:hyperspace-spectrum}より正の距離は全て $\eta(X,d)$ 以上なので $B=B'$ となる．従って $C$ は全射 $\pi\colon\Kmetric{Y}{\rho}\to\Kmetric{X}{d}$ のグラフであり，$\pi(\CompactHyperspace(F_\ell))=\CompactHyperspace(E_\ell)$ である．

$s\in\specd(X,d)$ を中心とする閉区間 $[s-2h,s+2h]$ は $4h<\eta(X,d)$ より互いに交わらない．歪みの上界より，$\Kmetric{Y}{\rho}$ の各距離値 $t$ はその一つに入る．その中心を $q(t)$ とすれば $q$ は非減少で
\[
 \HausdorffDistance{d}(\pi(A),\pi(B))=q(\HausdorffDistance{\rho}(A,B)),
 \qquad \abs{q(t)-t}\le2h
\]
を満たす．特に $\sigma_0(y,z)=q(\rho(y,z))$ は $y\mapsto\pi(\{y\})$ で引き戻した擬距離である．その商 $\MetricSpace{V}{d_V}=\MetricQuotient{Y}{\sigma_0}$ は $\Kmetric{X}{d}$ の部分空間に等長なので有限である．商写像 $p$ は $\rho(y,z)<\eta(X,d)-2h\Rightarrow p(y)=p(z)$ より連続である．

達成される最大・最小と $q$ が可換なので，
\[
 \HausdorffDistance{d_V}(p(A),p(B))
 =q(\HausdorffDistance{\rho}(A,B))=\HausdorffDistance{d}(\pi(A),\pi(B))
\]
となる．従って $p(A)\mapsto\pi(A)$ は代表の選択によらず等長である．$V$ が有限なのでその各部分集合は各点の原像を一つずつ取って $p(A)$ と書ける．$p(F_\ell)$ 内なら原像を $F_\ell$ から取れる．よって上の写像は全射で，$\CompactHyperspace(p(F_\ell))$ を $\CompactHyperspace(E_\ell)$ へ移す．有限距離空間の復元定理（\NamedRef{命題}{lem:finite-metric-marked}）より $v(p(F_\ell))=E_\ell$ を満たす等長同型写像 $v\colon\MetricSpace{V}{d_V}\to\MetricSpace{X}{d}$ を得る．$v\circ p$ のグラフは各印を覆い，その歪みは $\sup_{y,z}\abs{q(\rho(y,z))-\rho(y,z)}\le2h$ である．従って $\MarkedGHDistance{k}(\mathbf X,\mathbf Y)\le h$ であり，\NamedRef{補題}{lem:marked-nonexpansion}が逆の不等式と最後の十分条件を与える．\end{proof}

\begin{corollary}\label{cor:marked-singleton-distance}

$\mathbf X,\mathbf Y\in\MarkedGHSpace{k}$ とし，$\mathbf Y$ の基礎を $\MetricSpace{Y}{\rho}$ とする．もしも $\mathbf X$ の基礎が $\MetricSpace{\{x\}}{0}$ならば，$\MarkedGHDistance{k}(\mathbf X,\mathbf Y)=\MarkedGHDistance{k}(\HyperspaceOperator_k\mathbf X,\HyperspaceOperator_k\mathbf Y)=\diam(Y,\rho)/2$ である．
\end{corollary}

\begin{proof}

$X=\{x\}$ なら唯一の対応は $\{x\}\times Y$ であり，各印への制限は $\{x\}\times F_\ell$ で両側を覆う．その歪みは $\max_{y,z\in Y}\abs{0-\rho(y,z)}=\diam(Y,\rho)$ である．冪空間側でも基礎が一点のままであり，Kamalutdinovの\NamedRef{命題}{cit:hyperspace-spectrum}より $\diam(\CompactHyperspace(Y),\HausdorffDistance{\rho})=\diam(Y,\rho)$ なので，Miermontの対応公式（\NamedRef{命題}{cit:marked-correspondence}）を両側に用いて等式を得る．\end{proof}

$V_m=\{0,\ldots,m-1\}$ とする．任意の集合で $u_b(x,y)=b\,\mathbf1_{\{x\ne y\}}$ $(b>0)$ と定めると，$\MetricSpace{V_m}{u_b}$ は辺長 $b$ の $m$ 点等距離空間である．

二点空間では，一つの印を許しても，\NamedRef{定理}{thm:finite-gap}の近さの仮定を全て外せる．Mikhailov（\cite[Propositions~10--11]{Mikhailov2018}）は，$\Card(Y)\le m$ の有限距離空間 $\MetricSpace{Y}{\rho}$ に対して $\GHDistance(\HyperspaceOperator(\IsometryClass{V_m}{u_{b}}),\HyperspaceOperator(\IsometryClass{Y}{\rho}))=\GHDistance(\IsometryClass{V_m}{u_{b}},\IsometryClass{Y}{\rho})$ を示した．$Y$ も等距離空間なら，この等式は任意の $m,\Card(Y)$ に対して成り立つ．次の命題では比較先を任意のコンパクト距離空間とする．

\begin{proposition}\label{prop:two-point-distance}

$b>0$ とし，$\MetricSpace{X}{d}=\MetricSpace{V_2}{u_{b}}$，$\MetricSpace{Y}{\rho}$ を非空コンパクト距離空間とする．それぞれに非空コンパクト部分集合 $E\subseteq X,\ F\subseteq Y$ を一つずつ指定し，$\mathbf X=\MarkedIsometryClass{\MetricSpace{X}{d}}{E},\ \mathbf Y=\MarkedIsometryClass{\MetricSpace{Y}{\rho}}{F}$ とおく．このとき
\[
      \MarkedGHDistance{1}(\mathbf X,\mathbf Y)
         =\MarkedGHDistance{1}(\HyperspaceOperator_1\mathbf X,\HyperspaceOperator_1\mathbf Y)
\]
が成り立つ．
特に印のない場合，\[
 \GHDistance(\IsometryClass{V_2}{u_b},\IsometryClass{Y}{\rho})
 =\GHDistance(\IsometryClass{V_3}{u_b},\IsometryClass{\CompactHyperspace(Y)}{\HausdorffDistance{\rho}})
\]
である．
\end{proposition}

\begin{proof}

$R\subseteq\CompactHyperspace(Y)\times\CompactHyperspace(X)$ を右辺の距離を実現する印付き閉対応とし，$r=\dis(R)$ とおく．$\CompactHyperspace(X)$ の三点に $0,1,2$ と名前を付け，$(Y,0)\in R$ としてよい．$I(A)=\{i\mid(A,i)\in R\}$ とし，$i\in I(A)$ のとき $A$ は\emph{色 $i$ を持つ}という．歪みの定義より
\begin{align*}
 i\in I(A)\cap I(B)&\ \Longrightarrow\ \HausdorffDistance{\rho}(A,B)\le r,\\
 i\in I(A),\ j\in I(B),\ i\ne j&\ \Longrightarrow\
 \abs{\HausdorffDistance{\rho}(A,B)-b}\le r
\end{align*}
を得る．特に $0\in I(\{u\})$ なら $\max_v\rho(u,v)\le r$ である．

$b>r$ なら各 $I(A)$ は一点であり，Hausdorff距離 $b-r$ 未満の二集合の色は等しい．よって\NamedRef{命題}{lem:chain-support}より色は開 $(b-r)$-連鎖成分に関する支持だけで決まる．以下 $b>r$ ではこれらの成分，$b\le r$ では各一点集合を部分 $C$ とする．$\sup_{u\in C,\,v\in Y}\rho(u,v)\le r$ を満たす部分 $C$ の族を $\mathcal J_*$ とし，その元を\emph{自由な部分}と呼ぶ．それ以外では $\rho(u,v)>r$ となる $u\in C,v\in Y$ がある．$\{u\},\{v\}$ は色 $0$ を持たず，色も共有しないので $I(\{u\})=\{i\}$，$I(\{v\})=\{3-i\}$ $(i=1,2)$ である．$C$ の単点集合は全て同じ色を持つから $C$ を $\mathcal J_i$ に入れる．

$i\in I(A)$ $(i=1,2)$ なら $A$ は $\mathcal J_{3-i}$ の部分には交わらない．実際，そのような $C$ で上の $u,v$ を取れば $i\in I(\{v\})$ である．$A\cap C\ne\EmptySet$ なら $b>r$ の場合 $A\cup\{u\}$ の支持は $A$ と同じで，$b\le r$ の場合は $u\in A$ である．いずれも $i\in I(A\cup\{u\})$ となるが，$\HausdorffDistance{\rho}(A\cup\{u\},\{v\})\ge\rho(u,v)>r$ に反する．

$\mathcal J_1,\mathcal J_2$ を $X$ の異なる点に割り当て，$\mathcal J_*$ の各部分は任意の一方へ，$b\le r$ なら両方へも割り当ててよい．同じ点に割り当てた二点の距離は，同色の単点集合の評価または $\mathcal J_*$ の定義より $r$ 以下である．異なる点に割り当てた距離は，$\diam(Y,\rho)\le b+r$ より $b+r$ 以下であり，$b>r$ では異なる連鎖成分間なので $b-r$ 以上である．従って得る関係の歪みは $r$ 以下である．あとは印を覆い，両点を使えばよい．

$\Card(E)=1$ なら $F$ 内の全単点集合は，指定されたただ一色を少なくとも持つ．従って $F$ に交わる $\mathcal J_1,\mathcal J_2$ は高々一方である．その族を $E$ の点に割り当て，$F$ に交わる $\mathcal J_*$ の部分もその点に割り当てる．$\mathcal J_1\cup\mathcal J_2\ne\EmptySet$ なら上の $u,v$ によって $\mathcal J_1,\mathcal J_2$ はともに非空なので両点が使われる．全部分が自由なら，$b\le r$ では両点を使える．$b>r$ では $F$ に当たらない部分がある．なければ，全ての非空支持を $F$ 内で実現でき，$\CompactHyperspace(F)$ が一色であることから冪空間全体が一色となり，$R$ の全射性に反する．その部分をもう一方に割り当てる．

$E=X$ ならば $\CompactHyperspace(F)$ には三色全てが現れる．$F$ が自由な部分に交わらなければ，色 $i=1,2$ の集合が交わり得る部分についての結論から，$F$ は $\mathcal J_1,\mathcal J_2$ の双方に交わる．自由な部分に交われば，$F$ 内で欠けた側を自由な部分で補う．$b>r$ で $F$ が自由な部分だけに交わる場合，一つの部分だけでは三色を実現できないので，$F$ に当たる二つの自由な部分を別々に割り当てられる．$b\le r$ なら同じ自由な部分を両点に割り当ててよい．以上の関係の閉包は各印を覆い，歪みは引き続き $r$ 以下である．Miermontの対応公式（\NamedRef{命題}{cit:marked-correspondence}）より左辺は $r/2$ 以下で，逆向きは\NamedRef{補題}{lem:marked-nonexpansion}から従う．$E=X,F=Y$ と置けば印のない等式を得る．\end{proof}

\begin{example}\label{ex:marked-two-point-gap}

二点等距離空間 $\MetricSpace{X}{d}=\MetricSpace{V_2}{u_2}$ の一点を $x$ とし，二つの印をともに $\{x\}$ とする．$\MetricSpace{Y}{\rho}=\MetricSpace{V_3}{u_1}$ を一点と残りの二点とに分け，その二集合を順に印とする．これらの印付き空間を $\mathbf X,\mathbf Y$ と書くと，
\[
     \MarkedGHDistance{2}(\mathbf X,\mathbf Y)=1,\qquad
     \MarkedGHDistance{2}(\HyperspaceOperator_2\mathbf X,\HyperspaceOperator_2\mathbf Y)=\tfrac12=\eta(X,d)/4
\]
を得る．
\end{example}

\begin{proof}

$X=\{x,x'\}$，$Y=\{u,v,w\}$ とし，$Y$ の印を $\{u\}$ と $\{v,w\}$ とする．歪みが $2$ 未満なら，同じ $y\in Y$ は $x,x'$ の両方に対応できない．各印での射影条件は $u,v,w$ の全てを $x$ に対応させるから，$x'$ が被覆されず矛盾する．一方 $X\times Y$ の歪みは $2$ なので基礎距離は $1$ である．

冪空間では，$\{u\},\{v\},\{w\},\{v,w\}$ を $\{x\}$ に移し，$\{u,v\},\{u,w\},Y$ の像を順に $\{x'\},X,\{x\}$ とする．この全射は両方の部分冪空間を指定の一点へ移す．異なる二元はもともと距離 $1$ にあり，その像の距離は $0$ または $2$ だから歪みは $1$ となる．逆に直径差 $\abs{2-1}=1$ は全対応の歪みの下界である．従って冪空間側の距離は $1/2=\eta(X,d)/4$ である．\end{proof}

\leavevmode

一点空間からの距離は直径の半分であり，冪空間化で保たれる．\NamedRef{命題}{prop:two-point-distance}によれば二点空間からの距離も保たれる．次の例により，印のない場合に距離が縮みうる最小の基礎点数は三である．

\begin{theorem}[{Grigor'ev--Ivanov--Tuzhilin \cite[preprint, Theorem~2.1]{GrigorevIvanovTuzhilin2019}}]\label{cit:simplex-larger}

$\MetricSpace{V}{d_V}$ を非空有限距離空間とし，$\lambda>0$，$m>\Card(V)$ とする．このとき
\begin{equation}\label{eq:simplex-larger}
 2\GHDistance(\IsometryClass{V}{d_V},\IsometryClass{V_m}{u_{\lambda}})=\max\{\lambda,\diam(V,d_V)-\lambda\}
\end{equation}
が成り立つ．
\end{theorem}

\begin{proposition}[{Ivanov--Tuzhilin \cite[Theorem~2.11(1)--(2)]{IvanovTuzhilinTwoDistances}}]\label{cit:simplex-two-distances}

$\MetricSpace{V}{d_V}$ を正の距離値が $1,2$ の二つである有限距離空間とし，$1<m<\Card(V)$ とする．
距離 $1$ の点対を辺とするグラフの全頂点を覆うのに必要なクリークの最少個数を $\theta$ とする．このとき
\begin{equation}\label{eq:simplex-clique-cover}
 2\GHDistance(\IsometryClass{V}{d_V},\IsometryClass{V_m}{u_{2}})
 =\begin{cases}2 & (m<\theta),\\ 1 & (m\ge\theta)\end{cases}
\end{equation}
が成り立つ．
\end{proposition}

\begin{proposition}[{Ivanov--Tuzhilin \cite[Theorem~2.11(1)]{IvanovTuzhilinTwoDistances}}]\label{cit:simplex-components}
$\MetricSpace{V}{d_V}$ を正の距離値が $a<b$ の二つである有限距離空間とし，$\lambda>0$，$1<m<\Card(V)$ とする．
距離 $a$ の点対を辺とするグラフの連結成分数を $k$，全頂点を覆うのに必要なクリークの最少個数を $\theta$ とする．
もしも $k=\theta<m$ ならば，
\begin{equation}\label{eq:simplex-components}
 2\GHDistance(\IsometryClass{V}{d_V},\IsometryClass{V_m}{u_{\lambda}})
 =\max\{b-\lambda,a,\lambda-a\}
\end{equation}
が成り立つ．
\end{proposition}

\begin{example}\label{ex:gap-boundary}

$\MetricSpace{X}{d}=\MetricSpace{V_3}{u_{2}}$ とする．九点距離空間 $\MetricSpace{Y}{\rho}$ で
\[
 \GHDistance(\IsometryClass{X}{d},\IsometryClass{Y}{\rho})=1,\qquad
 \GHDistance\bigl(\HyperspaceOperator(\IsometryClass{X}{d}),\HyperspaceOperator(\IsometryClass{Y}{\rho})\bigr)=\tfrac12=\eta(X,d)/4
\]
となるものが存在する．
\end{example}

\begin{proof}

$Y=\{o,a_0,a_1,b_0,b_1,c_{00},c_{01},c_{10},c_{11}\}$ とし，$\bar i=1-i$ と書く．グラフ $H$ の辺を $oa_i,ob_j,a_0a_1,b_0b_1$ と，$c_{ij}$ から $a_i,b_j,c_{\bar i\bar j}$ への辺とする．開隣接関係を $\GraphRelation{H}^\circ=\GraphRelation{H}\setminus\{(v,v)\mid v\in Y\}$ と書く．$\rho$ を，辺に距離 $2$，異なる非隣接点に距離 $1$ を与える距離とする．直径 $1$ 以下の集合は $H$ の独立集合なので，Ivanov--Tuzhilinの\NamedRef{命題}{cit:simplex-two-distances}の\eqref{eq:simplex-clique-cover}の $\theta(Y,\rho)$ は彩色数である．三色で $o$ を第三色とすると，$(a_0,a_1)$ と $(b_0,b_1)$ はそれぞれ初めの二色を使う．色の異なる $a_i,b_j$ を選べば $a_{\bar i},b_{\bar j}$ も異なる色である．隣り合う $c_{ij},c_{\bar i\bar j}$ がともに第三色を強制されるから $\theta(Y,\rho)>3$ である．従って $2\GHDistance(\IsometryClass{X}{d},\IsometryClass{Y}{\rho})=2$ を得る．

各 $L\subseteq Y$ について $\mathcal D_L=\{\EmptySet\ne A\subseteq L\mid L\subseteq \setclosed{A}{1}{\rho}\}$ と置く．$A,A'\in\mathcal D_L$ なら $A\subseteq L\subseteq \setclosed{A'}{1}{\rho}$ で，逆方向も同じなので $\diam(\mathcal D_L,\HausdorffDistance{\rho})\le1$ である．$P=\{a_0,a_1,b_0,b_1\}$，$Q_{ij}=\{a_i,b_j,c_{\bar i\bar j}\}$ とし，$L$ を
\[
 Y,\quad P,\quad P^c,\quad Q_{01},\quad Q_{10},\quad Q_{00}^c,\quad Q_{11}^c
\]
に動かす．これらが全ての $A$ を覆うことを確かめる．$B=\bigcap_{v\in A}\RelationImage{\GraphRelation{H}^\circ}{\{v\}}$ とすれば，$A\in\mathcal D_L\iff A\subseteq L\subseteq Y\setminus B$ である．$B=\EmptySet$ なら $L=Y$ でよい．$B\ne\EmptySet$ なら $(A,B)$ を極大な完全二部部分グラフまで拡張すれば，その両側を分ける $L$ が元の対も分ける．次の表では二つの向きに用いる集合を示す．
\[
\begin{array}{cc|cc}
 \text{左側}&\text{右側}&L_{\to}&L_{\gets}\\ \hline
 \{o\}&\RelationImage{\GraphRelation{H}^\circ}{\{o\}}&P^c&P\\
 \{a_0\}&\RelationImage{\GraphRelation{H}^\circ}{\{a_0\}}&Q_{01}&Q_{00}^c\\
 \{c_{00}\}&\RelationImage{\GraphRelation{H}^\circ}{\{c_{00}\}}&Q_{00}^c&Q_{11}^c\\
 \{c_{01}\}&\RelationImage{\GraphRelation{H}^\circ}{\{c_{01}\}}&Q_{10}&Q_{01}\\
 \{a_i,b_j\}&\{o,c_{ij}\}&P&P^c\\
 \{a_0,c_{10}\}&\{a_1,c_{01}\}&Q_{01}&Q_{10}\\
 \{a_0,c_{11}\}&\{a_1,c_{00}\}&Q_{11}^c&Q_{00}^c
\end{array}
\]
一方が一点なら $a,b$ の交換と添字 $0,1$ の同時交換により初めの四行に帰着する．両側が二点以上なら，二頂点の共通隣接点が二個以上ある．上の辺のリストより，そのような対と共通隣接点は $\{a_i,b_j\}\leftrightarrow\{o,c_{ij}\}$，$\{a_i,c_{\bar i j}\}\leftrightarrow\{a_{\bar i},c_{i\bar j}\}$ およびその対称形に尽きる．これらは最後の三行で分離される．よって $\theta(\CompactHyperspace(Y),\HausdorffDistance{\rho})\le7$ である．$\HyperspaceOperator(\IsometryClass{X}{d})=\IsometryClass{V_7}{u_{2}}$ なのでIvanov--Tuzhilinの\NamedRef{命題}{cit:simplex-two-distances}の\eqref{eq:simplex-clique-cover}より $2\GHDistance(\HyperspaceOperator(\IsometryClass{X}{d}),\HyperspaceOperator(\IsometryClass{Y}{\rho}))=1$ となる．\end{proof}

\begin{lemma}\label{lem:local-distance-ratio}

$\MetricSpace{\GHSpace}{\GHDistance}$ の異なる二点 $\alpha,\beta$ に対して
\[
 D(\alpha,\beta)=\frac{\GHDistance(\alpha,\beta)}{\GHDistance(\HyperspaceOperator(\alpha),\HyperspaceOperator(\beta))}
\]
とおく．任意の非空開集合 $\mathcal O\subseteq\GHSpace$ について
\[
 \sup_{\substack{\alpha,\beta\in\mathcal O\\\alpha\ne\beta}}D(\alpha,\beta)
 =\sup_{\substack{\alpha,\beta\in\GHSpace\\\alpha\ne\beta}}D(\alpha,\beta)
\]
が成り立つ．
\end{lemma}

\begin{proof}

$\mathcal O$ に有限距離空間の等長類 $\IsometryClass{P}{d_P}$ を取り，互いに等長でない $\MetricSpace{U}{d_U},\MetricSpace{V}{d_V}$ を固定する．$\MetricSpace{P\times U}{d_P\bp(t d_U)}$ から $\MetricSpace{P}{d_P}$ への射影の歪みは $t\diam(U,d_U)$ 以下で，$V$ 側も同様なので，十分小さい $t>0$ では両積は $\mathcal O$ に入る．$P$ が一点なら元の距離比のままである．以下，$P$ の最小正距離を $\sigma$，$b=t\max\{\diam(U,d_U),\diam(V,d_V)\}<\sigma/3$ とする．同じ $P$ 座標上に $U,V$ の最適対応を置けば積の間の距離は $t\GHDistance(\IsometryClass{U}{d_U},\IsometryClass{V}{d_V})$ 以下である．最小歪みは $b$ 以下であり，$b<\sigma-b$ である．同じ繊維に属する二点の相手が異なる繊維に入れば歪みは $\sigma-b$ 以上になる．逆方向でも同様だから，最適対応は繊維を置換し，その一組への制限が $\MetricSpace{U}{t d_U},\MetricSpace{V}{t d_V}$ の対応を与える．ゆえに
\[
 \GHDistance(\IsometryClass{P\times U}{d_P\bp(t d_U)},\IsometryClass{P\times V}{d_P\bp(t d_V)})=t\,\GHDistance(\IsometryClass{U}{d_U},\IsometryClass{V}{d_V})
\]
となる．

冪空間の元 $A$ を $P$ への射影 $S$ と各 $p\in S$ の非空な切片 $A_p$ で表す．同じ支持を持つ $A,B$ の距離は $t\max_{p\in S}\HausdorffDistance{d_U}(A_p,B_p)$ である．支持が異なる場合は，異なる繊維間では距離が基礎 $P$ の距離に等しく，共通座標の誤差は $b<\sigma$ なので，距離は $\HausdorffDistance{d_P}(S,S')$ となる．従って同一支持の下で各座標に $\HyperspaceOperator(\IsometryClass{U}{d_U}),\HyperspaceOperator(\IsometryClass{V}{d_V})$ の最適対応を用いれば，冪空間間の距離は $t\GHDistance(\HyperspaceOperator(\IsometryClass{U}{d_U}),\HyperspaceOperator(\IsometryClass{V}{d_V}))$ 以下である．$\HyperspaceOperator$ は単射なので分母は正であり，$\mathcal O$ 内で元の比以上の比が得られた．逆向きの上限の不等式は $\mathcal O\subseteq\GHSpace$ より従う．\end{proof}

\begin{corollary}[任意の開集合における距離比の実現]\label{cor:local-contraction}

$\MetricSpace{\GHSpace}{\GHDistance}$ の任意の非空開集合 $\mathcal O$ には有限距離空間の等長類 $\alpha$ が存在し，各 $\lambda\in[1/2,1]$ に対して，ある有限距離空間の等長類 $\beta\in\mathcal O\setminus\{\alpha\}$ が
\[
 \GHDistance(\HyperspaceOperator(\alpha),\HyperspaceOperator(\beta))
 =\lambda\,\GHDistance(\alpha,\beta)
\]
を満たす．
\end{corollary}

\begin{proof}

有限距離空間 $\MetricSpace{P}{d_P}$ を $\beta_0=\IsometryClass{P}{d_P}\in\mathcal O$ となるように選び，$m=\Card(P)$ とおく．\NamedRef{例}{ex:gap-boundary}の辺長 $2$ の三点等距離空間 $\MetricSpace{U}{d_U}$ と正距離が $1,2$ の九点空間 $\MetricSpace{V}{d_V}$ を用い，
\[
 \alpha=\IsometryClass{P\times U}{d_P\bp(t d_U)},\qquad
 \beta_s=\IsometryClass{P\times V}{d_P\bp(s d_V)}\quad(0<s\le t)
\]
とおく．$P$ への射影の歪みはそれぞれ $2t,2s$ 以下なので，$t>0$ を十分小さく取れば $\alpha,\beta_s\in\mathcal O$ となる．$m\ge2$ なら $6t<\min_{p\ne q}d_P(p,q)$ も課す．\NamedRef{補題}{lem:local-distance-ratio}の証明の積に対する評価に\NamedRef{例}{ex:gap-boundary}を代入すると
\[
 \GHDistance(\alpha,\beta_t)=t,\qquad
 \GHDistance(\HyperspaceOperator(\alpha),\HyperspaceOperator(\beta_t))\le t/2
\]
を得る．$m=1$ では同じ評価が距離を $t$ 倍することから直接従う．

有限距離空間 $\MetricSpace{L}{d_L},\MetricSpace{M}{d_M}$ で $\Card(L)<\Card(M)$ なら，どの対応も異なる $y,z\in M$ を同じ $x\in L$ に対応させる．従ってMiermontの対応公式（\NamedRef{命題}{cit:marked-correspondence}）より $2\GHDistance(\IsometryClass{L}{d_L},\IsometryClass{M}{d_M})\ge\min_{y\ne z}d_M(y,z)$ である．$\HyperspaceOperator(\alpha),\HyperspaceOperator(\beta_t)$ を表す冪空間の点数はそれぞれ $2^{3m}-1,2^{9m}-1$ で，後者の異なる二集合のHausdorff距離は $t$ 以上である．従って $\GHDistance(\HyperspaceOperator(\alpha),\HyperspaceOperator(\beta_t))=t/2$ である．他端では $\alpha$ の代表は $3m$ 点で，その冪空間とともに最小正距離は $2t$ である．$\beta_0$ の代表とその冪空間はそれぞれ $m$ 点と $2^m-1$ 点である．同じ下界，$P$ への射影，およびMikhailovの非拡大性（\NamedRef{定理}{cit:hyperspace-nonexpansion}）より
\[
 \GHDistance(\alpha,\beta_0)=\GHDistance(\HyperspaceOperator(\alpha),\HyperspaceOperator(\beta_0))=t
\]
である．

$s,u>0$ では $P\times V$ の恒等対応を用い，一方が $0$ なら $P$ への射影を用いると，$\GHDistance(\beta_s,\beta_u)\le\abs{s-u}$ $(0\le s,u\le t)$ を得る．$\beta_s$ を表す基礎の点数は $s=0$ で $m$，$s>0$ で $9m$ だから，どの $s$ でも $\GHDistance(\alpha,\beta_s)>0$ である．従ってMikhailovの非拡大性により
\[
 r(s)=\frac{\GHDistance(\HyperspaceOperator(\alpha),\HyperspaceOperator(\beta_s))}
             {\GHDistance(\alpha,\beta_s)}
\]
は $[0,t]$ 上で連続である．$r(0)=1$，$r(t)=1/2$ だから，中間値の定理により各 $\lambda\in[1/2,1]$ に対し $r(s)=\lambda$ となる $s$ が存在する．この $\beta_s$ が求める等長類である．\end{proof}

\subsection{反復像までの距離と像の位相型}

基礎の直径と互いに離れた点の個数から，各反復像までの距離を評価し，その極限がコンパクトな空間族上で一様となることを示す．この評価を用いて像を避ける球の最良半径比を求める．さらに，像を避ける連続変形により，像と周囲の空間がなす対の位相型を定める．

冪空間作用素の像を $\hypImage=\HyperspaceOperator(\GHSpace)$ とする．$t>0$ では $\MetricSpace{S_t}{d_t}=\MetricSpace{V_2}{u_t}$ とし，$t=0$ では $\MetricSpace{S_0}{d_0}=\MetricSpace{\{0\}}{0}$ とする．
$b\ge0$ に対し，$\DiameterSlice{b}=\{\IsometryClass{A}{d_A}\in\GHSpace\mid\diam(A,d_A)=b\}$ とおく．この切片の距離は $\SliceDistance{b}=\RestrictionTo{\GHDistance}{\DiameterSlice{b}^2}$ とする．

$n\in\Nzero$，$b\ge0$ に対して $\hypImage_n=\HyperspaceOperator^n(\GHSpace)$，$\hypImage_{n,b}=\HyperspaceOperator^n(\DiameterSlice{b})$ とおく．
$\PackingNumber{s}(\IsometryClass{W}{h})=\PackingNumber{s}(W,h)$ および $\ChainComponentCount{s}(\IsometryClass{W}{h})=\ChainComponentCount{s}(W,h)$ と定める．ともに等長同型写像で保たれるので等長類上に定まる．$\mathcal J\subseteq\GHSpace$ に対し $\GHDistance(\IsometryClass{A}{d_A},\mathcal J)=\inf_{\IsometryClass{B}{d_B}\in\mathcal J}\GHDistance(\IsometryClass{A}{d_A},\IsometryClass{B}{d_B})$ と書く．
$k\ge2$ に対し，非空コンパクト距離空間 $\MetricSpace{A}{d_A}$ の\emph{$k$ 点トレース}を
\[
 \BestPackingDistance{k}(\IsometryClass{A}{d_A})=\max_{x_0,\ldots,x_{k-1}\in A}\ \min_{0\le i<j<k}d_A(x_i,x_j)
\]
で定める．$k\le\Card(A)$ では，これは $k$ 点の最小点間距離の最大値である．Bondarenko--Hardin--Saff（\cite[Section~1]{BondarenkoHardinSaff2014}）は無限コンパクト距離空間でこの量を\emph{$k$-point best-packing distance}と呼ぶ．有限の場合も同じ最大化を用いる．$k>\Card(A)$ では必ず二項が一致するので $\BestPackingDistance{k}(\IsometryClass{A}{d_A})=0$ である．各 $s>0$ について，最小点間距離が $s$ より大きい $k$ 点が存在する条件を二通りに書くと
\begin{equation}\label{eq:trace-packing-number}
 \BestPackingDistance{k}(\IsometryClass{A}{d_A})>s
 \quad\Longleftrightarrow\quad \PackingNumber{s}(A,d_A)\ge k
\end{equation}
となる．

Abdullaev（\cite[Definition~3.4, Proposition~3.7, Theorem~3.10]{Abdullaev2026}）は，一般の距離空間に対する拡張Gromov--Hausdorff距離 $\ExtendedGHDistance$ を用いる．後続段では非空有界閉集合の冪空間を取り，極限段では単点埋込みによる直極限を取って，超限反復 $H^\alpha\MetricSpace{A}{d_A}$ を定める．コンパクト距離空間 $\MetricSpace{A}{d_A}$ は可分であるから，最小の非可算順序数 $\omega_1$ に対して同定理より
\[
 \ExtendedGHDistance\bigl(\MetricSpace{A}{d_A},H^{\omega_1}\MetricSpace{A}{d_A}\bigr)=\tfrac12\diam(A,d_A)
\]
である．$\Card(A)\ge2$ なら，ある $s>0$ に対して $H^\omega\MetricSpace{A}{d_A}$ は点間距離が $s$ 以上の無限集合を含むので，この段で既にコンパクト性を失う．以下では，$\IsometryClass{A}{d_A}$ から有限段の反復像 $\hypImage_n\subseteq\GHSpace$ 全体までの距離を扱う．

\begin{proposition}[{Abdullaev \cite[Theorem~2.11, p.~7]{Abdullaev2026}}]\label{cit:trace}

$\MetricSpace{A}{d_A}$ と $\MetricSpace{B}{d_B}$ を非空コンパクト距離空間とする．各整数 $k\ge2$ に対して
\[
 \abs{\BestPackingDistance{k}(\IsometryClass{A}{d_A})-\BestPackingDistance{k}(\IsometryClass{B}{d_B})}\le2\GHDistance(\IsometryClass{A}{d_A},\IsometryClass{B}{d_B})
\]
が成り立つ．
\end{proposition}

\begin{proof}

$\xi=\IsometryClass{A}{d_A}$，$\zeta=\IsometryClass{B}{d_B}$ とし，任意の閉対応 $C\subseteq A\times B$ を取る．
コンパクトな積 $\IndexedMaxProduct_{0\le i<k}\MetricSpace{A}{d_A}$ 上で函数 $(a_i)_{i<k}\mapsto\min_{i<j}d_A(a_i,a_j)$ は連続である．従って $\BestPackingDistance{k}(\xi)$ を達成する $(a_0,\ldots,a_{k-1})\in A^k$ を取れる．各 $i$ に対し $(a_i,b_i)\in C$ となる $b_i\in B$ を選ぶ．
$d_A(a_i,a_j)\le d_B(b_i,b_j)+\dis(C)$ であるから
\[
 \begin{aligned}
 \BestPackingDistance{k}(\xi)
 &=\min_{0\le i<j<k}d_A(a_i,a_j)\\
 &\le\min_{0\le i<j<k}d_B(b_i,b_j)+\dis(C)
 \le\BestPackingDistance{k}(\zeta)+\dis(C)
 \end{aligned}
\]
を得る．点の重複を許しているので，$k$ が $A$ または $B$ の点数を超える場合もこの評価は成り立つ．
逆の対応 $C^{-1}$ に同じ評価を適用し，$\dis(C^{-1})=\dis(C)$ を用いると，$\abs{\BestPackingDistance{k}(\xi)-\BestPackingDistance{k}(\zeta)}\le\dis(C)$ である．印を付けない場合のMiermontの対応公式（\NamedRef{命題}{cit:marked-correspondence}）により，右辺の下限は $2\GHDistance(\xi,\zeta)$ に等しい．\end{proof}

Abdullaev（\cite[proof of Theorem~2.11, p.~7]{Abdullaev2026}）の証明では，有界写像の歪みをGromov--Hausdorff距離の $2$ 倍で上から評価している．この評価は一般には成立しない．$I=[0,1]$，$J=[0,2]$ とし，$g\colon\MetricSpace{J}{\EuclideanMetric}\to\MetricSpace{I}{\EuclideanMetric}$ を $g(y)=y/4$ とする．両区間の直径差は $1$ であり，$y\mapsto y/2$ のグラフは歪み $1$ の対応であるから，
\[
 2\GHDistance(\IsometryClass{I}{\EuclideanMetric},\IsometryClass{J}{\EuclideanMetric})
 =1<\tfrac32=\dis(\{(y,g(y))\mid y\in J\})
\]
である．

\begin{proposition}[{Abdullaev \cite[Proposition~2.17]{Abdullaev2026}}]\label{cit:hyperspace-trace}

非空コンパクト距離空間 $\MetricSpace{B}{d_B}$ と各整数 $k\ge2$ について
\[
\BestPackingDistance{2^k-1}(\HyperspaceOperator(\IsometryClass{B}{d_B}))\ge\BestPackingDistance{k}(\IsometryClass{B}{d_B})
\]
が成り立つ．
\end{proposition}

\begin{theorem}[反復像までの距離の評価]\label{prop:iterate-distance}

$\IsometryClass{A}{d_A}\in\GHSpace$ とし，$D=\diam(A,d_A)$，$a_0=2$，$a_{n+1}=2^{a_n}-1$ とおく．$b\ge0$ と $n\in\Nzero$ に対し
\begin{align}
 0&\le \frac D4-\GHDistance(\IsometryClass{A}{d_A},\hypImage_n)
       \le \frac{\BestPackingDistance{a_n}(\IsometryClass{A}{d_A})}4, \label{eq:iterate-unmarked}\\
 0&\le \frac12\max\{b,D-b\}-\GHDistance(\IsometryClass{A}{d_A},\hypImage_{n,b})
       \le \frac{\BestPackingDistance{a_n}(\IsometryClass{A}{d_A})}2 \label{eq:iterate-slice}
\end{align}
が成り立つ．
両評価の右辺の係数 $1/4$ と $1/2$ は，それぞれ各 $n$ について最良である．
\end{theorem}

\begin{proof}

$\diam(B,d_B)=b$ とする．$\BestPackingDistance{2}(\IsometryClass{B}{d_B})=b$ である．Abdullaevの\NamedRef{命題}{cit:hyperspace-trace}より $\BestPackingDistance{a_n}(\HyperspaceOperator^n(\IsometryClass{B}{d_B}))\ge b$ で，逆にトレースは直径 $b$ 以下である．従ってAbdullaevの\NamedRef{命題}{cit:trace}を $2$ 点と $a_n$ 点に用いれば
\begin{equation}\label{eq:iterate-trace}
 2\GHDistance(\IsometryClass{A}{d_A},\HyperspaceOperator^n(\IsometryClass{B}{d_B}))\ge\max\{\abs{D-b},b-\BestPackingDistance{a_n}(\IsometryClass{A}{d_A})\}
\end{equation}
を得る．$\sigma=\BestPackingDistance{a_n}(\IsometryClass{A}{d_A})$ とおくと，右辺は $\max\{b,D-b\}-\sigma$ 以上であり，また $(D-b+b-\sigma)/2=(D-\sigma)/2$ 以上である．直径を固定した下限と，自由にした下限をそれぞれ取ると両式の距離の下界を得る．

$\delta>0$ に対し，直径を実現する点を含む有限 $\delta$-ネット $E\subseteq A$（制限距離 $(d_A)_E$） を取る．$b>0$ のとき $\HyperspaceOperator(\IsometryClass{V_j}{u_{b}})=\IsometryClass{V_{2^j-1}}{u_{b}}$ なので，$\hypImage_{n,b}$ に属する $\IsometryClass{V_m}{u_{b}}$ を $m>\Card(E)$ となるように選べる．Grigor'ev--Ivanov--Tuzhilinの\NamedRef{定理}{cit:simplex-larger}より
\[
 \GHDistance(\IsometryClass{A}{d_A},\hypImage_{n,b})\le\delta+\GHDistance(\IsometryClass{E}{(d_A)_E},\IsometryClass{V_m}{u_{b}})
 =\delta+\tfrac12\max\{b,D-b\}
\]
を得る．$\delta\downarrow0$ とすればよい．$b=0$ のときは一点空間までの距離 $D/2$ が同じ上界を与える．$b=D/2$ とすれば $\GHDistance(\IsometryClass{A}{d_A},\hypImage_n)\le D/4$ である．最後に $\IsometryClass{A}{d_A}=\HyperspaceOperator^n(\IsometryClass{V_2}{u_D})=\IsometryClass{V_{a_n}}{u_D}$ $(D>0)$ と取る．このとき $b=D$ で両距離は零，$\BestPackingDistance{a_n}(\IsometryClass{A}{d_A})=D$ となり，両係数が達成される．\end{proof}

\begin{corollary}[コンパクトな族上の反復像までの距離]\label{cor:iterate-image-limits}

$\mathcal E$ を $\MetricSpace{\GHSpace}{\GHDistance}$ の非空コンパクト部分集合とし，$\xi=\IsometryClass{A}{d_A}$ に対し $D(\xi)=\diam(A,d_A)$ と書く．このとき
\[
 \lim_{n\to\infty}\sup_{\xi\in\mathcal E}
 \abs[\Big]{\GHDistance(\xi,\hypImage_n)-\frac{D(\xi)}4}=0
\]
である．
\end{corollary}

\begin{proof}

$s>0$ を固定する．$\mathcal E$ はコンパクトなので，\NamedRef{補題}{lem:gh-packing}より $M_s=\sup_{\IsometryClass{A}{d_A}\in\mathcal E}\PackingNumber{s}(A,d_A)<\infty$ である．$a_n>M_s$ なら\eqref{eq:trace-packing-number}より $\sup_{\xi\in\mathcal E}\BestPackingDistance{a_n}(\xi)\le s$ となる．$a_n\to\infty$ かつ $s>0$ は任意だから
\begin{equation}\label{eq:iterate-trace-vanishing}
 \lim_{n\to\infty}\sup_{\xi\in\mathcal E}\BestPackingDistance{a_n}(\xi)=0
\end{equation}
を得る．実際，$a_n>M_s$ では\eqref{eq:iterate-unmarked}の右辺は全ての $\xi\in\mathcal E$ で $s/4$ 以下である．\end{proof}

\begin{corollary}[直径を指定した反復像までの距離の一様収束]\label{cor:iterate-slice-limit}

$\mathcal E$ を $\MetricSpace{\GHSpace}{\GHDistance}$ の非空コンパクト部分集合とする．$\xi\in\mathcal E$ と指定する直径 $b\ge0$ について同時に
\[
 \lim_{n\to\infty}\ \sup_{\substack{\xi\in\mathcal E\\ b\ge0}}
 \abs[\Big]{\GHDistance(\xi,\hypImage_{n,b})-\tfrac12\max\{b,D(\xi)-b\}}=0
\]
である．
\end{corollary}

\begin{proof}

$s>0$ に対し，前の系の証明と同じ $M_s$ を取る．$a_n>M_s$ ならば，\eqref{eq:iterate-slice}の右辺は全ての $\xi\in\mathcal E$ と全ての $b\ge0$ について $s/2$ 以下である．$a_n\to\infty$ より結論を得る．\end{proof}

$\mathcal E=\{\IsometryClass{A}{d_A}\}$ とすれば，固定した空間からの二つの距離の極限を得る．一方，直径 $1$ の切片 $\DiameterSlice{1}$ 全体では，どちらの収束も一様でない．実際，$\xi_n=\HyperspaceOperator^n(\IsometryClass{V_2}{u_1})$ は $D(\xi_n)=1$ かつ $\xi_n\in\hypImage_{n,1}\subseteq\hypImage_n$ を満たす．従って両距離は $0$ であり，極限式との差はそれぞれ $1/4$ と $1/2$（$b=1$）である．

\begin{corollary}[有限距離空間における有限段での等号]\label{cor:iterate-finite-stabilization}

$\MetricSpace{A}{d_A}$ を直径 $D$ の非空有限距離空間とし，$a_0=2$，$a_{n+1}=2^{a_n}-1$ とおく．$\Card(A)<a_n$ を満たす各 $n\in\Nzero$ について，
\[
 \GHDistance(\IsometryClass{A}{d_A},\hypImage_n)=\frac D4,\qquad
 \GHDistance(\IsometryClass{A}{d_A},\hypImage_{n,b})=\frac12\max\{b,D-b\}
 \quad(b\ge0)
\]
である．
\end{corollary}

\begin{proof}

$\Card(A)<a_n$ なら，$A$ の任意の $a_n$ 項の列に相等しい二項がある．よって $\BestPackingDistance{a_n}(\IsometryClass{A}{d_A})=0$ であり，\eqref{eq:iterate-unmarked}と\eqref{eq:iterate-slice}の誤差はいずれも零である．\end{proof}

\begin{corollary}\label{cor:iterate-persistent-image}

$\bigcap_{n\in\Nzero}\hypImage_n$ は一点空間の等長類だけからなる．
\end{corollary}

\begin{proof}

$\IsometryClass{A}{d_A}\in\bigcap_n\hypImage_n$ なら，各 $n$ で $\GHDistance(\IsometryClass{A}{d_A},\hypImage_n)=0$ である．\NamedRef{系}{cor:iterate-image-limits}より \[
 \diam(A,d_A)=4\lim_n\GHDistance(\IsometryClass{A}{d_A},\hypImage_n)=0
\]
なので $\MetricSpace{A}{d_A}$ は一点空間である．逆に$\MetricSpace{\{0\}}{0}$ では $\CompactHyperspace(\{0\})=\{\{0\}\}$ なので $\HyperspaceOperator^n(\IsometryClass{\{0\}}{0})=\IsometryClass{\{0\}}{0}$ が全ての $n$ で成り立つ．\end{proof}

\begin{corollary}\label{cor:iterate-fixed-diameter}

$\MetricSpace{A}{d_A}$ を直径 $D$ の非空コンパクト距離空間とする．もしも $b\ge D$ ならば，
\[
 \lim_{n\to\infty}\ \sup_{\IsometryClass{B}{d_B}\in\DiameterSlice{b}}
       \abs[\big]{2\GHDistance(\IsometryClass{A}{d_A},\HyperspaceOperator^n(\IsometryClass{B}{d_B}))-b}=0
\]
である．
\end{corollary}

\begin{proof}

直径 $b$ は反復後も保たれ，$D\le b$ である．従って両基礎集合の直積で与えられる対応の歪みは高々 $b$ である．一方\eqref{eq:iterate-trace}より $2\GHDistance(\IsometryClass{A}{d_A},\HyperspaceOperator^n(\IsometryClass{B}{d_B}))\allowbreak\ge b-\BestPackingDistance{a_n}(\IsometryClass{A}{d_A})$ である．従って
\[
 0\le\sup_{\IsometryClass{B}{d_B}\in\DiameterSlice{b}}\abs{2\GHDistance(\IsometryClass{A}{d_A},\HyperspaceOperator^n(\IsometryClass{B}{d_B}))-b}
 \le\BestPackingDistance{a_n}(\IsometryClass{A}{d_A})\longrightarrow0
\]
となる．ここで最後の収束には $\mathcal E=\{\IsometryClass{A}{d_A}\}$ とした\eqref{eq:iterate-trace-vanishing}を用いた．特に $b=D$，$\IsometryClass{B}{d_B}=\IsometryClass{A}{d_A}$ とすれば $\GHDistance(\IsometryClass{A}{d_A},\HyperspaceOperator^n(\IsometryClass{A}{d_A}))\to D/2$ を得る．\end{proof}

等距離空間については，開連鎖成分の個数から各反復像までの距離を正確に求められる．

\begin{corollary}\label{cor:simplex-iterate}

$c(k)=2^k-1$ とし，その $n$ 回反復を $c^{\circ n}$ と書く．$J_n=\{c^{\circ n}(k)\mid k\ge2\}$ は最小元 $a_n$ を持つ．$m\ge2,\ D>0,\ b\ge0$ に対し
\[
 2\GHDistance(\IsometryClass{V_m}{u_{D}},\hypImage_{n,b})
 =\begin{cases}
      \max\{b,D-b\}, & m<a_n,\\
      \abs{D-b}, & m\in J_n,\\
      \max\{D/2,\abs{D-b}\}, & m\ge a_n,\ m\notin J_n
   \end{cases}
\]
が成り立つ．
特に $\IsometryClass{V_m}{u_{D}}$ から $\hypImage_n$ までの距離は，$m\in J_n$ なら零，それ以外なら $D/4$ である．
\end{corollary}

\begin{proof}

$m<a_n$ なら $\BestPackingDistance{a_n}(\IsometryClass{V_m}{u_{D}})=0$ なので\eqref{eq:iterate-slice}を適用する．$b=0$ なら $\hypImage_{n,0}=\{\IsometryClass{\{0\}}{0}\}$ で，どの場合も距離の二倍は $D$ である．以下 $b>0$ とする．$m=c^{\circ n}(k)$ なら $\HyperspaceOperator^n(\IsometryClass{V_k}{u_{b}})=\IsometryClass{V_m}{u_{b}}$ であり，同じ添字の点を結ぶ対応は直径差 $\abs{D-b}$ を歪みとして実現する．

残るとき $c^{\circ n}(k)<m<c^{\circ n}(k+1)$ となる $k\ge2$ を取る．\NamedRef{命題}{lem:chain-support}より，開 $s$-連鎖成分の個数は $\ChainComponentCount{s}(\HyperspaceOperator^n(\IsometryClass{B}{d_B}))=c^{\circ n}(\ChainComponentCount{s}(B,d_B))$ である．歪みが $D/2$ 未満の対応があれば，$\IsometryClass{V_m}{u_{D}}$ の各頂点に対応する点は同じ頂点の相手同士で距離 $D/2$ 未満，異なる頂点の相手同士では $D/2$ より大きい．従って $\ChainComponentCount{D/2}(\HyperspaceOperator^n(\IsometryClass{B}{d_B}))=m$ となるが，$m\notin\{1\}\cup J_n$ に矛盾する．よって最小歪みは $\max\{D/2,\abs{D-b}\}$ 以上である．

$b\le D/2$ なら $m$ より大きい等距離空間を $\hypImage_{n,b}$ から取り，Grigor'ev--Ivanov--Tuzhilinの\NamedRef{定理}{cit:simplex-larger}により上界 $D-b$ を得る．$b>D/2$ なら $\MetricSpace{V_k}{u_b}$ の一点を距離 $D/2$ の二点に置き換え，他の点までの距離は $b$ とする．得られた超距離空間を $\MetricSpace{B}{d_B}$ とする．$\HyperspaceOperator^n(\IsometryClass{B}{d_B})$ の代表元の点数は $c^{\circ n}(k+1)$，開 $b$-連鎖成分数は $c^{\circ n}(k)$ である．成分内の正距離は $D/2$，成分間は $b$ なので，小さい距離のグラフは各成分で完全である．Ivanov--Tuzhilinの\NamedRef{命題}{cit:simplex-components}の\eqref{eq:simplex-components}に $a=D/2$，$\lambda=D$ を入れれば距離の二倍は $\max\{b-D,D/2\}=\max\{\abs{D-b},D/2\}$ となる．最後に $b$ について下限を取ると，$m\in J_n$ では $b=D$ で零に達し，それ以外では最小値が $D/2$ なので非指定時の距離は $D/4$ である．\end{proof}

反復像への距離評価を使って，$\hypImage$ と交わらない球をどれだけ大きく取れるかを調べる．

\begin{proposition}\label{prop:porosity}

任意の $\IsometryClass{A}{d_A}\in\GHSpace$ と $R>0$ に対し，$\yoopenball{\IsometryClass{A}{d_A}}{R}{\GHDistance}$ は $\hypImage$ と交わらない半径 $R/3$ の開球を含む．一点空間を中心とする場合，この半径は最良である．
\end{proposition}

\begin{proof}

まず，最小正距離が $t$ 以上の偶数点距離空間 $\MetricSpace{P}{d_P}$ を取る．歪み $t/2$ 未満の対応で $\MetricSpace{P}{d_P}$ と $\MetricSpace{W}{h}$ が結ばれれば，各頂点の相手の集合は直径 $t/2$ 未満で，異なる頂点の相手間は距離 $t/2$ より大きい．従って開 $t/2$-連鎖成分数は偶数 $\Card(P)$ である．\NamedRef{命題}{lem:chain-support}より冪空間の成分数は奇数なので $\GHDistance(\IsometryClass{P}{d_P},\hypImage)\ge t/4$ となる．

$t=4R/3$，$E\subseteq A$ を有限 $t/2$-ネットとし，$E$ の正距離だけを $\delta_t(e,e')=\max\{t,d_A(e,e')\}$ に置き換える．$\MetricSpace{P}{d_P}=\MetricSpace{E\times S_t}{\delta_t\bp d_t}$ は $2\Card(E)$ 点を持つ．$(e,i)$ に $d_A(e,x)\le t/2$ の全ての $x\in A$ を対応させる．二つの対応対について $\abs{d_A(x,x')-d_A(e,e')}\le t$ であり，$\MetricSpace{P}{d_P}$ 側の点が異なれば距離は $\max\{t,d_A(e,e')\}$ となる．$d_A(x,x')\ge0$ より下から $t$ で切っても誤差は $t$ 以下である．同じ点に対応する $x,x'$ も距離 $t$ 以下なので $\GHDistance(\IsometryClass{A}{d_A},\IsometryClass{P}{d_P})\le t/2$ を得る．従って $\IsometryClass{P}{d_P}$ を中心とする半径 $t/4=R/3$ の開球は像と交わらず，$t/2+t/4=R$ より所要の開球に入る．

中心が $\IsometryClass{\{0\}}{0}$ の場合，$\yoopenball{\IsometryClass{P}{d_P}}{s}{\GHDistance}$ が像を避けて $\yoopenball{\IsometryClass{\{0\}}{0}}{R}{\GHDistance}$ に含まれるとする．$D=\diam(P,d_P)>0$ であり，\NamedRef{定理}{prop:iterate-distance}より $s\le\GHDistance(\IsometryClass{P}{d_P},\hypImage)\le D/4$ である．$0<u<s$ では恒等対応と直径差より $\GHDistance(\IsometryClass{P}{d_P},\IsometryClass{P}{(1+2u/D)d_P})=u$ なので，$D/2+u=\GHDistance(\IsometryClass{\{0\}}{0},\IsometryClass{P}{(1+2u/D)d_P})<R$ となる．$u\uparrow s$ とし，$D/2\ge2s$ を代入すれば $3s\le R$ を得る．\end{proof}

\begin{proposition}\label{prop:slice-porosity}

$b>0$，$\IsometryClass{A}{d_A}\in\DiameterSlice{b}$，$R>0$ とする．直径 $b$ のスライスで，相対開球 $\yoopenball{\IsometryClass{A}{d_A}}{R}{\SliceDistance{b}}$は，$\hypImage$ と交わらない半径 $\min\{R/3,b/4\}$ の相対開球を含む．
\end{proposition}

\begin{proof}

$t=\min\{4R/3,b\}$ とし，\NamedRef{命題}{prop:porosity}の有限ネット $E$ に距離 $b$ を実現する二点を含める．前の構成の $\MetricSpace{P}{d_P}=\MetricSpace{E\times S_t}{\delta_t\bp d_t}$ は $\diam(P,d_P)=\max\{\diam(E,(d_A)_E),t\}=b$ を満たす．先の二評価は $\GHDistance(\IsometryClass{A}{d_A},\IsometryClass{P}{d_P})\le t/2$，$\GHDistance(\IsometryClass{P}{d_P},\hypImage)\ge t/4$ である．従って $\yoopenball{\IsometryClass{P}{d_P}}{t/4}{\SliceDistance{b}}$ は求める相対開球に入る（$3t/4\le R$）．その半径は $t/4=\min\{R/3,b/4\}$ である．\end{proof}

\begin{corollary}\label{cor:slice-hole-radius}

もしも $b>0$ かつ $R>b/2$ ならば，直径 $b$ のスライスの半径 $R$ の任意の相対開球で，$\hypImage$ を避ける相対開球の最大半径は $b/2$ である．
\end{corollary}

\begin{proof}

$\diam(A,d_A)=\diam(B,d_B)=b$ なら全対応 $A\times B$ の歪みは $b$ 以下なので，$R>b/2$ の相対開球は $\DiameterSlice{b}$ 全体である．\NamedRef{系}{cor:simplex-iterate}を $m=2<a_1=3$，$D=b$ に用いれば $\GHDistance(\IsometryClass{S_b}{d_b},\hypImage_{1,b})=b/2$ となる．従って $\IsometryClass{S_b}{d_b}$ の半径 $b/2$ の相対開球は像に当たらない．それより大きい半径ではどの中心でも切片全体になり，$\HyperspaceOperator(\IsometryClass{S_b}{d_b})$ を含むので，最大半径は $b/2$ である．\end{proof}

距離空間 $\MetricSpace{M}{s}$ の閉集合 $Z$ を取る．$M$ の開被覆 $\mathcal U$ に対し，連続写像 $h\colon\MetricSpace{M}{s}\to\MetricSpace{M}{s}$ が恒等写像と\emph{$\mathcal U$-近接}であるとは，各 $x\in M$ に対して $\{x,h(x)\}\subseteq U$ となる $U\in\mathcal U$ が存在することをいう．どの開被覆 $\mathcal U$ に対しても，このような $h$ を $h(M)\cap Z=\EmptySet$ となるように選べるとき，$Z$ を\emph{Z集合}と呼ぶ．さらに $\cl_M(h(M))\cap Z=\EmptySet$ となるように選べるとき，$Z$ を\emph{強いZ集合}と呼ぶ．次の変形では各空間に二点等距離空間を掛けて $\hypImage$ を避ける．

\begin{lemma}\label{lem:hyperspace-avoiding-homotopy}

$H\colon\MetricSpace{\GHSpace\times[0,\infty)}{\GHDistance\bp\EuclideanMetric}\to\MetricSpace{\GHSpace}{\GHDistance}$ を $H(\IsometryClass{A}{d_A},t)=\IsometryClass{A\times S_t}{d_A\bp d_t}$ と定める．$H$ は連続で，$H(\IsometryClass{A}{d_A},0)=\IsometryClass{A}{d_A}$，$\GHDistance(H(\IsometryClass{A}{d_A},t),\IsometryClass{A}{d_A})\le t/2$ を満たす．もしも $t>0$ ならば，$H(\IsometryClass{A}{d_A},t)\notin\hypImage$ である．
\end{lemma}

\begin{proof}

$\MetricSpace{A}{d_A},\MetricSpace{B}{d_B}$ の対応と $\MetricSpace{S_t}{d_t},\MetricSpace{S_s}{d_s}$ の対応の直積を取る．二組の非負数について $\abs{\max\{a,b\}-\max\{a',b'\}}\le\max\{\abs{a-a'},\abs{b-b'}\}$ なので，直積対応の歪みは両歪みの最大以下である．$\GHDistance(\IsometryClass{S_t}{d_t},\IsometryClass{S_s}{d_s})=\abs{t-s}/2$（一方が一点でも同じ）より
\[
 \GHDistance(H(\IsometryClass{A}{d_A},t),H(\IsometryClass{B}{d_B},s))\le\max\{\GHDistance(\IsometryClass{A}{d_A},\IsometryClass{B}{d_B}),\abs{t-s}/2\}
\]
を得る．$H(\IsometryClass{A}{d_A},0)=\IsometryClass{A}{d_A}$ と合わせて連続性と変位の上界を得る．$0<r<t$ なら開 $r$-連鎖は $S_t$ 座標を変えられず，$\ChainComponentCount{r}(H(\IsometryClass{A}{d_A},t))=2\ChainComponentCount{r}(A,d_A)$ である．\NamedRef{命題}{lem:chain-support}より $\ChainComponentCount{r}(\HyperspaceOperator(\IsometryClass{X}{d}))=2^{\ChainComponentCount{r}(X,d)}-1$ なので $H(\IsometryClass{A}{d_A},t)$ は像外にある．また $\diam(A\times S_t,d_A\bp d_t)=\max\{\diam(A,d_A),t\}$ より $t\le b$ のとき直径 $b$ の切片が保たれる．\end{proof}

\begin{proposition}\label{prop:zset}

$\hypImage$ は $\MetricSpace{\GHSpace}{\GHDistance}$ の強いZ集合であり，任意の $b>0$ に対して $\hypImage\cap\DiameterSlice{b}$ も $\MetricSpace{\DiameterSlice{b}}{\SliceDistance{b}}$ の強いZ集合である．
\end{proposition}

\begin{proof}

$\MetricSpace{\GHSpace}{\GHDistance}$ の開被覆 $\mathcal U$ と各点 $\alpha\in\GHSpace$ に対し
\[
 t(\alpha)=\sup_{U\in\mathcal U}\min\{1,\GHDistance(\alpha,\GHSpace\setminus U)\},
 \qquad g(\alpha)=H(\alpha,t(\alpha))
\]
とおく．補集合が空ならその距離を $+\infty$ とする．$t$ は正の $1$-Lipschitz函数で，$\GHDistance(\alpha,g(\alpha))\le t(\alpha)/2$ である．$\GHDistance(\alpha,\GHSpace\setminus U)>t(\alpha)/2$ となる $U$ を選べば $\{\alpha,g(\alpha)\}\subseteq U$ を得る．

$g(\alpha_j)\to\beta$ とする．$\alpha_j=\IsometryClass{A_j}{d_j}$ とすれば，
$\MetricSpace{A_j}{d_j}$ は $g(\alpha_j)$ の代表元 $\MetricSpace{A_j\times S_{t(\alpha_j)}}{d_j\bp d_{t(\alpha_j)}}$ に等長に埋め込める．従って $\BestPackingDistance{2}(\alpha_j)\le\BestPackingDistance{2}(g(\alpha_j))$，$\PackingNumber{s}(\alpha_j)\le \PackingNumber{s}(g(\alpha_j))$ である．\NamedRef{補題}{lem:gh-packing}より部分列 $\alpha_{j_m}\to\alpha$ が取れ，連続性より $\beta=g(\alpha)$ となる．従って $g(\GHSpace)$ は閉であり，\NamedRef{補題}{lem:hyperspace-avoiding-homotopy}よりその閉包は $\hypImage$ と交わらない．切片 $\MetricSpace{\DiameterSlice{b}}{\SliceDistance{b}}$ ではその内部の補集合で $t$ を定め，$g(\alpha)=H(\alpha,\min\{b,t(\alpha)\})$ とする．$b>0$ なので時刻は正であり，直径の連続性から部分列の極限も切片に属する．よって切片でも同じ結論を得る．\end{proof}

Gromov--Hausdorff空間の可分Hilbert空間としての位相分類を用いると，像の埋込みの位相型も定まる．

$\MetricSpace{H}{d_H}$ を可分無限次元実Hilbert空間とし，$d_H(x,y)=\norm{x-y}$ とする．閉単位球を $B(H)=\{x\in H\mid\norm{x}\le1\}$，単位球面を $S(H)=\{x\in H\mid\norm{x}=1\}$ とする．以下，$\SeparableHilbertSpace$ には距離 $d_2(u,v)=\norm{u-v}_2$ を入れる．

\begin{theorem}[{Klee \cite[Chapter~III, Section~1, (1.3)]{Klee1953}}]\label{cit:hilbert-sphere}

可分無限次元実Hilbert空間 $\MetricSpace{H}{d_H}$ の単位球面について
\[
 \MetricSpace{S(H)}{\RestrictionTo{d_H}{S(H)^2}}\cong\MetricSpace{\SeparableHilbertSpace}{d_2}
\]
が成り立つ．
\end{theorem}

\begin{theorem}[{角谷 \cite[Theorem~2, p.~270]{Kakutani1943}}]\label{cit:sphere-retraction}

可分無限次元実Hilbert空間 $\MetricSpace{H}{d_H}$ では，連続写像
\[
 \kappa\colon\MetricSpace{B(H)}{\RestrictionTo{d_H}{B(H)^2}}\to
                  \MetricSpace{S(H)}{\RestrictionTo{d_H}{S(H)^2}},
 \qquad \RestrictionTo{\kappa}{S(H)}=\mathrm{id}_{S(H)}
\]
が存在する．
\end{theorem}

\begin{lemma}[{Z集合の近似による判定，Niemiec \cite[preprint, Section~3, p.~6]{Niemiec2012}}]\label{cit:z-set-test}

$\MetricSpace{M}{d_M}\cong\MetricSpace{\SeparableHilbertSpace}{d_2}$ とする．Hilbert立方体 $Q=[0,1]^{\Nzero}$ に $d_Q(x,y)=\sum_{n\ge0}2^{-n-1}\abs{x_n-y_n}$ を入れる．閉集合 $A\subseteq M$ がZ集合であるための必要十分条件は，各連続写像 $u\colon\MetricSpace{Q}{d_Q}\to\MetricSpace{M}{d_M}$ と各 $\eps>0$ に対し，連続写像
\[
 v\colon\MetricSpace{Q}{d_Q}\to\MetricSpace{M\setminus A}{\RestrictionTo{d_M}{(M\setminus A)^2}},
 \qquad \sup_{q\in Q}d_M(u(q),v(q))<\eps
\]
が存在することである．
\end{lemma}

\begin{theorem}[{Z集合の同相写像の延長，Anderson \cite[Corollary~10.3, p.~381]{Anderson1967}}]\label{cit:z-set-unknotting}

$\MetricSpace{M}{d_M}\cong\MetricSpace{\SeparableHilbertSpace}{d_2}$ とし，$A,B\subseteq M$ をZ集合とする．任意の同相写像 $h\colon\MetricSpace{A}{(d_M)_A}\to\MetricSpace{B}{(d_M)_B}$ に対し，$\MetricSpace{M}{d_M}$ の自己同相写像 $\bar h$ で $\RestrictionTo{\bar h}{A}=h$ を満たすものが存在する．
\end{theorem}

Andersonの系は可分無限次元Fréchet空間に適用できる．同相写像 $u\colon\MetricSpace{M}{d_M}\to\MetricSpace{\SeparableHilbertSpace}{d_2}$ を取り，$uhu^{-1}\colon u(A)\to u(B)$ の延長を $H$ とすれば，$\bar h=u^{-1}Hu$ が上の延長を与える．任意の無限基数 $\tau$ に対し，ノルム距離 $d_2$ を持つHilbert空間 $\MetricSpace{\ell^2(\tau)}{d_2}$ での延長定理はAgeev--Repovš--Ščepin（\cite[Theorem~(2.8), p.~101]{AgeevRepovsScepin1999}）にある．

\begin{corollary}[{著者 \cite[Corollary~14.3]{Ishiki2026GH}}]\label{cit:unit-diameter-hilbert}

直径 $1$ の非空コンパクト距離空間の等長類全体は，Gromov--Hausdorff距離の制限 $\SliceDistance{1}$ について $\MetricSpace{\UnitDiameterGHSpace}{\SliceDistance{1}}\cong\MetricSpace{\SeparableHilbertSpace}{d_2}$ を満たす．
\end{corollary}

\begin{theorem}[冪空間作用素の像とHilbert空間の対]\label{cor:hilbert-pair}

実Hilbert空間 $\mathcal H=\SeparableHilbertSpace\oplus\SeparableHilbertSpace$ に $d_{\mathcal H}(u,v)=\norm{u-v}$ を入れ，$L=\SeparableHilbertSpace\oplus\{0\}$ とする．このとき対の同相写像
\[
 h\colon\bigl(\MetricSpace{\GHSpace}{\GHDistance},\hypImage\bigr)\to\bigl(\MetricSpace{\mathcal H}{d_{\mathcal H}},L\bigr),\qquad
 \norm{h(\IsometryClass{A}{d_A})}=\diam(A,d_A)/2
\]
が存在する．
\end{theorem}

\begin{proof}

著者の\NamedRef{系}{cit:unit-diameter-hilbert}により，$\MetricSpace{\UnitDiameterGHSpace}{\SliceDistance{1}}\cong\MetricSpace{\SeparableHilbertSpace}{d_2}$ である．$\HyperspaceOperator$ は直径を保つ閉埋込みなので，$\hypImage\cap\UnitDiameterGHSpace=\HyperspaceOperator(\UnitDiameterGHSpace)$ はそれと同相で，\NamedRef{命題}{prop:zset}よりZ集合である．Kleeの\NamedRef{定理}{cit:hilbert-sphere}により $\MetricSpace{S(\mathcal H)}{\RestrictionTo{d_{\mathcal H}}{S(\mathcal H)^2}},\MetricSpace{S(L)}{\RestrictionTo{d_{\mathcal H}}{S(L)^2}}$ も $\MetricSpace{\SeparableHilbertSpace}{d_2}$ に同相である．

$S(L)\subseteq S(\mathcal H)$ にNiemiecの\NamedRef{補題}{cit:z-set-test}を用いる．$g=(u,v)\colon\MetricSpace{Q}{d_Q}\to\MetricSpace{S(\mathcal H)}{\RestrictionTo{d_{\mathcal H}}{S(\mathcal H)^2}}$ を連続とする．無限次元の $L^\perp$ ではコンパクト集合 $-v(Q)$ の内部は空なので，任意の $\delta>0$ に対し $w\notin-v(Q)$，$\norm{w}<\delta$ と取れる．$g_w(q)=(u(q),v(q)+w)/\norm{(u(q),v(q)+w)}$ は $S(L)$ を避ける．$\norm{g_w(q)-g(q)}\le2\norm{w}$ であるから一様近似が得られ，$S(L)$ はZ集合である．

周囲の両空間を $\MetricSpace{\SeparableHilbertSpace}{d_2}$ に同一視し，二つのZ集合の間の同相写像をAndersonの\NamedRef{定理}{cit:z-set-unknotting}で延長する．得られた対の同相写像を
\[
 h_1\colon\bigl(\MetricSpace{\UnitDiameterGHSpace}{\SliceDistance{1}},\hypImage\cap\UnitDiameterGHSpace\bigr)
 \to\bigl(\MetricSpace{S(\mathcal H)}{\RestrictionTo{d_{\mathcal H}}{S(\mathcal H)^2}},S(L)\bigr)
\]
とする．$b=\diam(A,d_A)>0$ のとき $h(\IsometryClass{A}{d_A})=(b/2)h_1(\IsometryClass{A}{b^{-1}d_A})$，$h(\IsometryClass{\{0\}}{0})=0$ とおく．逆写像は $z\ne0$ に対し，$\IsometryClass{B}{d_B}=h_1^{-1}(z/\norm{z})$ と置いて $z\mapsto\IsometryClass{B}{2\norm{z}d_B}$ であり，正の伸縮は $\HyperspaceOperator$ と可換である．非空コンパクト距離空間 $\MetricSpace{U}{d_U},\MetricSpace{V}{d_V}$ と $s,t>0$ に対し，同じ倍率 $s$ による伸縮と $V$ の恒等対応から
\[
 \GHDistance(\IsometryClass{U}{s d_U},\IsometryClass{V}{t d_V})
 \le s\,\GHDistance(\IsometryClass{U}{d_U},\IsometryClass{V}{d_V})+\tfrac12\abs{s-t}\diam(V,d_V)
\]
を得る．直径の連続性とこの評価より，正の半径では $h$ とその逆写像はともに連続である．頂点では $\norm{h(\IsometryClass{A}{d_A})}=b/2=\GHDistance(\IsometryClass{A}{d_A},\IsometryClass{\{0\}}{0})$ より両向きの連続性を得る．\end{proof}

\begin{corollary}\label{cor:diameter-retraction}

$\MetricSpace{\GHSpace}{\GHDistance}$ から $\MetricSpace{\hypImage}{\RestrictionTo{\GHDistance}{\hypImage^2}}$ への直径を保つ強変形収縮が存在する．その終写像を $\HyperspaceOperator^{-1}\colon\MetricSpace{\hypImage}{\RestrictionTo{\GHDistance}{\hypImage^2}}\to\MetricSpace{\GHSpace}{\GHDistance}$ と合成すると，$\HyperspaceOperator$ の直径を保つ連続左逆を得る．
\end{corollary}

\begin{proof}

角谷の\NamedRef{定理}{cit:sphere-retraction}により，レトラクション
\[
 \kappa\colon\MetricSpace{B(L)}{\RestrictionTo{d_{\mathcal H}}{B(L)^2}}\to\MetricSpace{S(L)}{\RestrictionTo{d_{\mathcal H}}{S(L)^2}}
\]
を取る．$z=(x,y)\in S(\mathcal H)$ に対して
\[
 v_t(z)=((1-t)x+t\kappa(x),(1-t)y),\qquad u_t(z)=v_t(z)/\norm{v_t(z)}
\]
とおく．$y=0$ なら $v_t(z)=z$ であり，$y\ne0$ のとき $t<1$ では第二成分，$t=1$ では第一成分が零でない．従って $u_t$ は連続で，$u_0=\mathrm{id}$，$u_1(S(\mathcal H))\subseteq S(L)$ である．$z\ne0$ に対して $U_t(z)=\norm{z}u_t(z/\norm{z})$，$U_t(0)=0$ と置けば $\norm{U_t(z)}=\norm{z}$ なので原点でも連続である．\NamedRef{定理}{cor:hilbert-pair}の $h$ により $r_t=h^{-1}\circ U_t\circ h$ とおくと，$\hypImage$ を点ごとに固定し直径を保つ強変形収縮となる．$r_1$ は像上で恒等なので $(\HyperspaceOperator^{-1}\circ r_1)\circ \HyperspaceOperator=\mathrm{id}$ である．\end{proof}

\begin{corollary}\label{cor:hyperspace-complement}

$U=\GHSpace\setminus\hypImage$，$U_b=\DiameterSlice{b}\setminus\hypImage$ とおく．$\MetricSpace{U}{\RestrictionTo{\GHDistance}{U^2}}$ および各 $b>0$ に対する $\MetricSpace{U_b}{\RestrictionTo{\GHDistance}{U_b^2}}$ は $\MetricSpace{\SeparableHilbertSpace}{d_2}$ に同相である．
\end{corollary}

\begin{proof}

\NamedRef{定理}{cor:hilbert-pair}の $h$ により，全空間の補集合は $L\times(L^\perp\setminus\{0\})$ に同相である．$y\mapsto(\norm{y},y/\norm{y})$ を使うとこれは $L\times(0,\infty)\times S(L^\perp)$ となる．切片では半径 $b/2$ を $1$ に伸縮し，$(x,y)\mapsto(x,y/\norm{y})$ を用いる．その逆は
\[
 (x,v)\longmapsto (x,\sqrt{1-\norm{x}^2}\,v)
 \qquad(\norm{x}<1,\ v\in S(L^\perp))
\]
なので，球面の補集合は $L$ の開単位球と $S(L^\perp)$ の積である．開単位球は $x\mapsto x/(1-\norm{x})$ で $L$ に同相で，$S(L^\perp)\cong\SeparableHilbertSpace$ はKleeの\NamedRef{定理}{cit:hilbert-sphere}による．$(0,\infty)\cong\R$ と可分無限次元Hilbert空間の直交和分解から，両方の積が $\SeparableHilbertSpace$ に同相となる．\end{proof}
\subsection{冪空間測度からの点数と基礎測度の復元}\label{sec:cloud-invariants}

ここでは基礎の全台確率測度 $\mu$ を指定し，冪空間測度を保つ冪空間の同相写像を調べる．$0<a<b$ に対し，$F\Pushforward \HyperspaceMeasure{a\mu}=\HyperspaceMeasure{a\nu}$ かつ $F\Pushforward \HyperspaceMeasure{b\mu}=\HyperspaceMeasure{b\nu}$ を満たす同相写像 $F$ は，単点集合族上で $f\Pushforward\mu=\nu$ を満たす基礎の同相写像 $f$ を誘導する．有限集合の点数が保存される強度の範囲も求める．強度を一つに限ると，測度によっては単点集合も保たれない．また，一つの冪空間測度から，与えられた同相写像が基礎から誘導されるかを判定できる測度を求める．
有限集合の各点で基礎測度の局所次元が存在すれば，その和がその集合における冪空間測度の局所次元となる（\NamedRef{命題}{prop:cloud-local-dimension}）．比較先を固定し，同相写像を一様位相でコンパクトな族の可算和から取れば，一つの測度による判定を同時に満たす全台確率測度は稠密な $G_\delta$ 集合をなす．全ての双Lipschitz同相写像がその例である（\NamedRef{系}{cor:cloud-sigma-compact}と\NamedRef{系}{cor:cloud-bilipschitz}）．二つの区間の例で全ての自己同相写像を扱うと，判定を満たす全台測度の族は稠密かつ第一類になる（\NamedRef{系}{cor:one-cloud-meagre}）．
二つの確率測度 $\HyperspaceMeasure{a\mu},\HyperspaceMeasure{b\mu}$ から単点集合を識別するため，まずHausdorff閉球における確率比を計算し，次いで各 $s>0$ について符号付き測度 $s\HyperspaceMeasure{a\mu}-\HyperspaceMeasure{b\mu}$ の正の部分の台を求める．有限符号付き測度 $\sigma$ の\emph{正の部分}を $\sigma^+$ と書く．各Borel集合 $U$ に対して $\sigma^+(U)=\sup\{\sigma(B)\mid B\subseteq U,\ B\text{ はBorel集合}\}$ である．

非空コンパクト距離空間 $\MetricSpace{X}{d}$ 上の全台確率測度 $\mu$ と $0<a<b$ を固定する．集合の点数を与える函数は
\[
 \kappa\colon\ExtendedHyperspace(X)\to\Nzero\cup\{\infty\},
 \qquad \kappa(A)=\Card(A)
\]
である．ここで無限集合の値は $\infty$ とする．各 $k$ で $\{\kappa\le k\}$ は閉である．実際，相異なる $k+1$ 点を持つ集合には，それらの点を中心とする互いに素な開球を全ての元が横切る近傍がある．従って $\kappa$ は可測であり，点過程の台の点数は $\kappa\circ S_{(t\log 2)\mu}\colon\Omega\to\Nzero\cup\{\infty\}$ で与えられる．値域にはべき集合を可測集合族として入れる．$\lambda=b/a,\ h=2^{a-b},\ c=a\log 2$ とし，
\[
 f_\lambda(u)=\frac{\exp(\lambda u)-1}{\exp(u)-1}\quad(u>0),\qquad f_\lambda(0)=\lambda
\]
とおく．$\MetricSpace{X}{d}$ の孤立点全体を $I$ とする．空集合を含む有限集合 $A\subseteq X$ に対し
\[
 w_\mu(A)=h\lambda^{\Card(A\setminus I)}
               \prod_{x\in A\cap I}f_\lambda\bigl(c\mu(\{x\})\bigr)
\]
とおき，無限なコンパクト集合では $w_\mu(A)=+\infty$ とする．空積を $1$ とするので $w_\mu(\EmptySet)=h$ である．

\begin{proposition}[小球における確率比]\label{prop:cloud-cardinality}

$A\in\CompactHyperspace(X)$ とする．このとき
\begin{equation}\label{eq:cloud-local-ratio}
 \lim_{r\downarrow0}\frac{\HyperspaceMeasure{b\mu}(\yoclosedball{A}{r}{\HausdorffDistance{d}})}{\HyperspaceMeasure{a\mu}(\yoclosedball{A}{r}{\HausdorffDistance{d}})}
   =\begin{cases}
        h\displaystyle\prod_{x\in A} f_\lambda\bigl(c\mu(\{x\})\bigr),
             & A\text{ が有限のとき},\\
        +\infty, & A\text{ が無限のとき}
     \end{cases}
\end{equation}
が成り立つ．
\end{proposition}

\begin{proof}

全台性より $\yoclosedball{A}{r}{\HausdorffDistance{d}}$ は正の $\HyperspaceMeasure{a\mu}$-質量を持つ．$A$ が有限なら十分小さい $r$ に対し 閉球 $\yoclosedball{x}{r}{d}$ $(x\in A)$ は互いに素である．標本の値の集合が $\yoclosedball{A}{r}{\HausdorffDistance{d}}$ に入る条件は，$\setclosed{A}{r}{d}$ の外を避け，各 $\yoclosedball{x}{r}{d}$ に当たることである．$m_x(r)=\mu(\yoclosedball{x}{r}{d})$ とおく．Charatonik--Insallの積公式（\NamedRef{定理}{cit:hyperspace-measure}）と\NamedRef{補題}{lem:cloud-poisson}より，$t=a,b$ に対しその確率は $2^{-t}\prod_x(2^{tm_x(r)}-1)$ である．従って比は $h\prod_x f_\lambda(cm_x(r))$ となる．$m_x(r)\downarrow\mu(\{x\})$ と $f_\lambda$ の $0$ での連続性から第一の式を得る．

$A$ が無限なら，任意の $k$ に対して相異なる $x_1,\ldots,x_k\in A$ を取る．十分小さい $r$ でこれらの閉 $r$ 球は互いに素で，集合 $H_r=\{\supp\xi\in\yoclosedball{A}{r}{\HausdorffDistance{d}}\}$ 上では $\xi(X)\ge k$ となる．従ってLeskeläの\NamedRef{命題}{cit:poisson-likelihood}より
\[
 \HyperspaceMeasure{b\mu}(\yoclosedball{A}{r}{\HausdorffDistance{d}})=\int_{H_r}h\lambda^{\xi(X)}\,dP_a(\xi)
 \ge h\lambda^k \HyperspaceMeasure{a\mu}(\yoclosedball{A}{r}{\HausdorffDistance{d}})
\]
を得る．$\lambda>1$ で $k$ は任意なので比は無限大に収束する．\end{proof}

\begin{corollary}\label{cor:cloud-ratio-bounds}

$A\subseteq X$ を $k$ 点集合 $(k\ge1)$ とする．\eqref{eq:cloud-local-ratio}の極限は
\begin{equation}\label{eq:cloud-ratio-bounds}
 h\lambda^k\ \le\ h\prod_{x\in A} f_\lambda\bigl(c\mu(\{x\})\bigr)
       \ \le\ h\lambda^{k-1}f_\lambda(c)
\end{equation}
を満たす．もしも $X$ が二点以上を持つならば，右の不等号は厳密である．
\end{corollary}

\begin{proof}

$g=\log f_\lambda$ とおく．$g'(0)=(\lambda-1)/2>0$ であり，$u>0$ では
\[
 4g''(u)=\sinh^{-2}(u/2)-\lambda^2\sinh^{-2}(\lambda u/2)>0
\]
である．最後の不等式は $\sinh(\lambda v)>\lambda\sinh v$ $(v>0)$ から従う．$g'$ の単調性より $g(u+v)-g(u)\ge g(v)-g(0)$，$u,v>0$ なら真の不等号となる．指数を取ると $f_\lambda(u)f_\lambda(v)\le\lambda f_\lambda(u+v)$ を得る．$u_x=c\mu(\{x\})$ とし，$\sum_{x\in A}u_x\le c$ を用いれば
\[
 \lambda^k\le\prod_{x\in A}f_\lambda(u_x)
 \le\lambda^{k-1}f_\lambda\!\left(\sum_{x\in A}u_x\right)
 \le\lambda^{k-1}f_\lambda(c)
\]
を得る．$f_\lambda(0)=\lambda$ であり，$u,v>0$ なら $f_\lambda(u)f_\lambda(v)<\lambda f_\lambda(u+v)$ である．従って積を一つの因子にまとめる不等式の等号条件は $\Card(\{x\in A\mid u_x>0\})\le1$ である．また $g'(u)\ge g'(0)>0$ ゆえに $f_\lambda$ は狭義単調増加であり，最後の不等式の等号条件は $\sum_{x\in A}u_x=c$，すなわち $\mu(A)=1$ である．よって\eqref{eq:cloud-ratio-bounds}の上界に達するための必要十分条件は，ある $x\in A$ が $\mu(\{x\})=1$ を満たすことである．$\supp\mu=X$ で $X$ が二点以上を持てば，この等号は起こらない．$(a,b)=(1,2)$ では $f_2(u)=1+\exp(u)$ より区間 $[2^{k-1},3\cdot2^{k-2}]$ を得る．その上端は次の下端 $2^k$ より小さい．\end{proof}

\begin{proposition}[符号付き測度の正の部分の台]\label{prop:cloud-signed-support}

非空コンパクト距離空間 $\MetricSpace{X}{d}$ 上の全台確率測度 $\mu$ と $0<a<b$ に対して，上で定めた函数 $w_\mu$ を取る．任意の $s>0$ について
\begin{equation}\label{eq:cloud-signed-support}
 \supp\bigl((s\HyperspaceMeasure{a\mu}-\HyperspaceMeasure{b\mu})^+\bigr)
    =\{A\in\ExtendedHyperspace(X)\mid w_\mu(A)<s\}
\end{equation}
が成り立つ．従って $w_\mu(A)$ は $A$ が左辺の台に属するような $s>0$ の下限であり，冪空間の位相と $\HyperspaceMeasure{a\mu},\HyperspaceMeasure{b\mu}$ から定まる（$\inf\EmptySet=+\infty$）．
\end{proposition}

\begin{proof}

$\sigma_s=s\HyperspaceMeasure{a\mu}-\HyperspaceMeasure{b\mu}$ とし，まず $A$ を非空有限とする．$J=A\cap I$，$n=\Card(A\setminus I)$ とおく．各 $x\in J$ の閉 $r$ 球が $\{x\}$ となり，$A$ の点を中心とする閉 $r$ 球が互いに素となるように $r$ を取る．$\yoclosedball{A}{r}{\HausdorffDistance{d}}$ の元は $J$ を含み，その外で少なくとも $n$ 点を持つ．Last--Penroseの制限定理（\NamedRef{定理}{cit:poisson-restriction}）により，各 $\{x\}$ $(x\in J)$ と $X\setminus J$ への制限は独立である．$x\in J$ が選ばれる確率の強度間の比は $2^{(a-b)\mu(\{x\})}f_\lambda(c\mu(\{x\}))$ である．

$V=X\setminus J$，$m=\mu(V)$ とし，$V$ 上の配置の確率測度を $P_t^V=P_{(t\log 2)(\RestrictionTo{\mu}{V})}$ と書く．$m>0$ のとき，Leskeläの\NamedRef{命題}{cit:poisson-likelihood}に確率測度 $(\RestrictionTo{\mu}{V})/m$ とパラメータ $am,bm$ を代入すると，$V$ 上の配置 $\xi$ での尤度比 $dP_b^V/dP_a^V$ は $2^{(a-b)m}\lambda^{\xi(V)}$ である．$m=0$ のとき，両方の制限は零配置に集中し，尤度比は $1$ となる．任意のBorel集合 $H\subseteq\yoclosedball{A}{r}{\HausdorffDistance{d}}$ に対し，$J$ の各点が選ばれた下で残る条件は
\[
 \xi\in G_H=\{\xi\in\FiniteConfigurations(V)\mid J\cup\supp\xi\in H\}
\]
である．$G_H$ 上では $\xi(V)\ge n$ であり，$\lambda=b/a>1$ である．従って
\[
 P_b^V(G_H)=2^{(a-b)m}\int_{G_H}\lambda^{\xi(V)}\,dP_a^V(\xi)
             \ge 2^{(a-b)m}\lambda^n P_a^V(G_H)
\]
を得る．独立性より $\HyperspaceMeasure{t\mu}(H)=P_t^V(G_H)\prod_{x\in J}(1-2^{-t\mu(\{x\})})$ であるから，$t=a,b$ を代入すると
\[
 \HyperspaceMeasure{b\mu}(H)\ge 2^{a-b}\lambda^n
       \prod_{x\in J}f_\lambda(c\mu(\{x\}))\,\HyperspaceMeasure{a\mu}(H)
 =w_\mu(A)\HyperspaceMeasure{a\mu}(H)
\]
となる．ゆえに $s\le w_\mu(A)$ なら $\sigma_s^+(\yoclosedball{A}{r}{\HausdorffDistance{d}})=0$ である．

$s>w_\mu(A)$ とし，$A$ の開近傍 $\mathcal O$ を固定する．非孤立点 $x\in A\setminus I$ ごとに $x_j\to x$，$\mu(\{x_j\})\to0$ となる点を取る．正の質量下限以上の原子は有限で，各 $x$ の近傍は無限なので，相異なる $x$ には互いに素な近傍内で選べる．これらで置き換えた有限集合を $A_j$ とする．$A_j\to A$ であり，\eqref{eq:cloud-local-ratio}の $A_j$ における極限は $j\to\infty$ で $w_\mu(A)$ に収束する．そこで $j$ を選び，次いで $r>0$ を選ぶと $\yoclosedball{A_j}{r}{\HausdorffDistance{d}}\subseteq\mathcal O$ かつ $\HyperspaceMeasure{b\mu}(\yoclosedball{A_j}{r}{\HausdorffDistance{d}})<s\HyperspaceMeasure{a\mu}(\yoclosedball{A_j}{r}{\HausdorffDistance{d}})$ となる．従って $\sigma_s^+(\mathcal O)>0$ であり，$A$ は台に属する．

$\EmptySet$ での二質量の比は $2^{-b}/2^{-a}=h$ である．無限な $A$ に対しては $h\lambda^k\ge s$ となる $k$ を取り，\NamedRef{命題}{prop:cloud-cardinality}の互いに素な $k$ 球を使う．十分小さい球内の全ての集合で標本数は $k$ 以上なので，その球上で $\HyperspaceMeasure{b\mu}\ge s\HyperspaceMeasure{a\mu}$ が測度として成り立つ．従って無限集合は有限な $s$ に対する台に入らない．\end{proof}

小球の確率比には非孤立な原子の質量も現れる．これに対し，符号付き測度の正の部分の台は位相と $\HyperspaceMeasure{a\mu},\HyperspaceMeasure{b\mu}$ だけから定まり，\eqref{eq:cloud-signed-support}では孤立点の質量だけが残る．次の\NamedRef{命題}{cor:cloud-singletons}では，この台を使って単点集合族を識別する．

以下，非空コンパクト距離空間 $\MetricSpace{X}{d},\MetricSpace{Y}{\rho}$ と，それぞれの全台確率測度 $\mu,\nu$ を取る．$0<a<b$ とし，同相写像
\[
 F\colon\ExtendedKmetric{X}{d}\to\ExtendedKmetric{Y}{\rho}
\]
に課す二つの等式を
\begin{equation}\label{eq:two-cloud-laws}
 F\Pushforward \HyperspaceMeasure{a\mu}=\HyperspaceMeasure{a\nu},\qquad F\Pushforward \HyperspaceMeasure{b\mu}=\HyperspaceMeasure{b\nu}
\end{equation}
と書く．

\begin{proposition}[単点集合の識別]\label{cor:cloud-singletons}

もしも $F$ が \eqref{eq:two-cloud-laws} を満たすならば，$F(\SingletonEmbedding{d}(X))=\SingletonEmbedding{\rho}(Y)$ である．従って $f=\SingletonEmbedding{\rho}^{-1}\circ F\circ\SingletonEmbedding{d}$ は基礎の同相写像である．
\end{proposition}

\begin{proof}

$\sigma_s=s\HyperspaceMeasure{a\mu}-\HyperspaceMeasure{b\mu}$ とおく．同相写像による像は正の部分と可換で，$F(\supp\sigma_s^+)=\supp((F\Pushforward\sigma_s)^+)$ である．従って\eqref{eq:cloud-signed-support}より $w_\nu(F(A))=w_\mu(A)$ となる．最小値 $h$ を持つのは $\EmptySet$ だけである．値 $h\lambda$ を持つのは非孤立点の単点集合だけである．実際，孤立点は正質量を持ち $f_\lambda(c\mu(\{x\}))>\lambda$ であり，二点以上なら値は $h\lambda^2$ 以上である．

孤立点の単点集合も含めて判定するため，原子の質量を比較する．非空な $\HyperspaceMeasure{a\mu}$ の原子 $A$ は基礎の原子の有限集合である．有限個の標本で全点を取るためには各点の質量が正でなければならず，逆はCharatonik--Insallの積公式（\NamedRef{定理}{cit:hyperspace-measure}）と\NamedRef{補題}{lem:cloud-poisson}から従う．$u_x=2^{a\mu(\{x\})}-1$，$\varphi(u)=(1+u)^\lambda-1$ とすると
\[
 p_A=2^a\HyperspaceMeasure{a\mu}(\{A\})=\prod_{x\in A}u_x,\qquad
 q_A=2^b\HyperspaceMeasure{b\mu}(\{A\})=\prod_{x\in A}\varphi(u_x)
\]
となる．$u,v>0$ について $\varphi(u)\varphi(v)=\varphi(u+v+uv)-\varphi(u)-\varphi(v)>\varphi(uv)$ である．不等号は $\varphi(0)=0$ と狭義凸性から得る狭義の超加法性による．従って $q_A=\varphi(p_A)$ の非空原子はちょうど単点原子である．この条件と $w_\mu(A)=h\lambda$ を合わせれば全ての単点集合を識別できる．両条件を $F$ が両向きに保つので $F(\SingletonEmbedding{d}(X))=\SingletonEmbedding{\rho}(Y)$ となり，単点埋込みの像に制限して同相写像 $f$ を得る．\end{proof}

\begin{corollary}[基礎測度の復元]\label{cor:cloud-singleton-measure}

もしも $F$ が \eqref{eq:two-cloud-laws} を満たすならば，\NamedRef{命題}{cor:cloud-singletons}で得た基礎の同相写像 $f$ は $f\Pushforward\mu=\nu$ を満たす．
\end{corollary}

\begin{proof}

Charatonik--Insallの積公式（\NamedRef{定理}{cit:hyperspace-measure}）と\NamedRef{補題}{lem:cloud-poisson}を単点原子に適用すると
\[
 \mu(\{x\})=a^{-1}\log_2(1+2^a\HyperspaceMeasure{a\mu}(\{\{x\}\}))
\]
となる．従って $f$ は基礎原子とその質量を両向きに保つ．原子を除いた部分のBorel集合 $D$ を取る．積測度について $(\mu\otimes\mu)(\{(x,x)\mid x\in D\})=\int_D\mu(\{x\})\,d\mu(x)=0$ である．従って\NamedRef{定義}{def:cloud-law}に用いた可測写像 $S_{(a\log2)\mu}$ の値が $\SingletonEmbedding{d}(D)$ に入るには，確率零の集合を除いて，標本数がちょうど一で，その一点が $D$ に入ることが必要十分である．従って
\[
 2^{-a}(a\log 2)\mu(D)=\HyperspaceMeasure{a\mu}(\SingletonEmbedding{d}(D))
 =\HyperspaceMeasure{a\nu}(\SingletonEmbedding{\rho}(f(D)))=2^{-a}(a\log 2)\nu(f(D))
\]
となる．原子の集合は高々可算なので，任意のBorel集合を原子部分とその補集合に分ければ $f\Pushforward\mu=\nu$ を得る．\end{proof}

\begin{corollary}\label{cor:cloud-base-isometry}

もしも同相写像 $F$ が \eqref{eq:two-cloud-laws} を満たし，非空集合間のHausdorff距離を保つならば，\NamedRef{命題}{cor:cloud-singletons}の写像 $f\colon\MetricSpace{X}{d}\to\MetricSpace{Y}{\rho}$ は等長同型写像である．
\end{corollary}

\begin{proof}

\NamedRef{命題}{cor:cloud-singletons}より $F\circ\SingletonEmbedding{d}=\SingletonEmbedding{\rho}\circ f$ で $f$ は全射である．$u,v\in X$ にこの恒等式と仮定の等長性を適用すると
\[
 \rho(f(u),f(v))=\HausdorffDistance{\rho}(F(\{u\}),F(\{v\}))
 =\HausdorffDistance{d}(\{u\},\{v\})=d(u,v)
\]
であり，$f$ は等長である．\end{proof}

\begin{corollary}\label{cor:cloud-perfect-counts}

もしも $F$ が \eqref{eq:two-cloud-laws} を満たし，$X$ が孤立点を持たないならば，任意の有限集合 $A\subseteq X$ について $\Card(F(A))=\Card(A)$ である．
\end{corollary}

\begin{proof}

\NamedRef{命題}{cor:cloud-singletons}の同相写像により $Y$ にも孤立点はない．両空間で $w$ の孤立点に関する積は空積であり，\eqref{eq:cloud-signed-support}より $w_\nu(F(A))=w_\mu(A)=h\lambda^{\Card(A)}<\infty$ である．従って $F(A)$ は有限で，$\Card(F(A))=\log_\lambda(w_\nu(F(A))/h)=\Card(A)$ を得る．\end{proof}

\begin{corollary}[点数の変化の最良上界]\label{cor:cloud-intensity-threshold}

$\lambda=b/a$ とし，非負整数 $D$ を
\begin{equation}\label{eq:cloud-intensity-threshold}
                   \frac{2^b-1}{2^a-1}\le\lambda^{D+2}
\end{equation}
を満たす最小のものとする．もしも $F$ が \eqref{eq:two-cloud-laws} を満たすならば，有限集合の族は $F$ で有限集合の族に移り，各有限集合 $A$ に対して $\abs[\big]{\Card(F(A))-\Card(A)}\le D$ である．各 $1\le j\le D$ に対し，$(j+4)$ 点等距離空間 $\MetricSpace{V_{j+4}}{u_1}$ 上には全台確率測度 $\sigma$ が存在し，$\HyperspaceMeasure{a\sigma},\HyperspaceMeasure{b\sigma}$ をともに保つ冪空間の等長同型写像が二点集合と $(j+2)$ 点集合を交換する．従って $D$ は最良である．
\end{corollary}

\begin{proof}

\eqref{eq:cloud-signed-support}により $w_\nu(F(A))=w_\mu(A)$ で，その値が有限であることは集合が有限であることと同値である．空集合は値 $h$ で識別され，一点基礎でも結論は従う．二点以上の基礎で $\Card(A)=k\ge1$ とする．非孤立な原子の因子を $\lambda$ に替えると値は増えないので，\eqref{eq:cloud-ratio-bounds}と $f_\lambda(c)=(2^b-1)/(2^a-1)$ より
\[
 \lambda^{\Card(F(A))}\le w_\mu(A)/h
 <\lambda^{k-1}f_\lambda(c)\le\lambda^{k+D+1}
\]
を得る．点数は整数なので $\Card(F(A))\le k+D$ である．$F^{-1}$ から反対向きの上界も得る．$1\le j\le D$ なら最小性より $\lambda^{j+1}<f_\lambda(c)$ である．従って\NamedRef{例}{ex:intensity-sharp}を適用でき，$(j+2)-2=j$ の変化が生じる．\end{proof}

\begin{corollary}\label{cor:cloud-doubled-threshold}

もしも $b=2a$ ならば，\eqref{eq:two-cloud-laws}を満たすすべての $F$ がすべての基礎で有限集合の点数を保つための必要十分条件は $0<a\le\log_2 3$ である．
\end{corollary}

\begin{proof}

$b=2a$ ならば $\lambda=2$ で，$(2^b-1)/(2^a-1)=(2^a+1)(2^a-1)/(2^a-1)=2^a+1$ である．従って\NamedRef{系}{cor:cloud-intensity-threshold}の $D=0$ は $2^a+1\le 2^2$，すなわち $a\le\log_2 3$ と同値である．この条件が破れると同じ系で差 $j=1$ が実現する．\end{proof}

\begin{corollary}\label{cor:cloud-count-filtration}

非空コンパクト距離空間 $\MetricSpace{X}{d}$ 上の全台確率測度 $\mu$ と $k\in\Nzero$ について
\begin{equation}\label{eq:cloud-cardinality-support}
 \supp\bigl((2^k\HyperspaceMeasure{\mu}-\HyperspaceMeasure{2\mu})^+\bigr)
    =\{A\in\ExtendedHyperspace(X)\mid\Card(A)\le k\}
\end{equation}
が成り立つ．
\end{corollary}

\begin{proof}

$a=1,b=2$ では $h=1/2$，$\lambda=2$ である．$j=\Card(A)\ge1$ が有限なら，\eqref{eq:cloud-ratio-bounds}と $f_2(\log 2)=3$ より $2^{j-1}\le w_\mu(A)\le3\cdot2^{j-2}<2^j$ である．従って $j\le k$ なら $w_\mu(A)<2^k$，$j\ge k+1$ なら $w_\mu(A)\ge2^k$ となる．$w_\mu(\EmptySet)=1/2$，無限集合では $w_\mu(A)=+\infty$ であるから，\eqref{eq:cloud-signed-support}により右辺がちょうど求める台である．\end{proof}

\begin{corollary}\label{cor:cloud-diffuse-laws}

もしも $F$ が \eqref{eq:two-cloud-laws} を満たし，$\mu$ が非原子的ならば，任意の $t>0$ に対し $F\Pushforward \HyperspaceMeasure{t\mu}=\HyperspaceMeasure{t\nu}$ である．
\end{corollary}

\begin{proof}

\NamedRef{系}{cor:cloud-singleton-measure}の同相写像 $f$ により $\nu=f\Pushforward\mu$ も非原子的で，全台性から両空間に孤立点はない．Last--Penroseの\NamedRef{命題}{cit:poisson-simple}より，非原子的な強度では重複点が生じる確率は $0$ である．従って $P_a\{\xi\mid\xi(X)=\Card(\supp\xi)\}=1$ であり，$\nu$ についても同様である．Leskeläの\NamedRef{命題}{cit:poisson-likelihood}を $D(\xi)=\supp\xi$ で押し出すと，$\HyperspaceMeasure{a\mu}$ に関する $\HyperspaceMeasure{t\mu}$ の密度は，ほとんど全ての有限集合 $A$ で $g_t(A)=2^{a-t}(t/a)^{\Card(A)}$ に等しい．\NamedRef{系}{cor:cloud-perfect-counts}より $g_t(F(A))=g_t(A)$ なので，各Borel集合 $H$ に対し
\[
 (F\Pushforward \HyperspaceMeasure{t\mu})(H)=\int_{F^{-1}(H)}g_t\,d\HyperspaceMeasure{a\mu}
 =\int_H g_t\,d\HyperspaceMeasure{a\nu}=\HyperspaceMeasure{t\nu}(H)
\]
となる．\end{proof}

\begin{lemma}\label{lem:cloud-ball-rate}

$\MetricSpace{X}{d}$ を非空コンパクト距離空間，$\mu$ を全台確率測度とする．任意の $A\in\CompactHyperspace(X)$ と $r>0$ に対し
\[
       \lim_{t\to\infty} \HyperspaceMeasure{t\mu}(\yoclosedball{A}{r}{\HausdorffDistance{d}})^{1/t}
                      =2^{-\mu(X\setminus \setclosed{A}{r}{d})}\qquad(r>0)
\]
が成り立つ．
\end{lemma}

\begin{proof}

$D=\setclosed{A}{r}{d}$ とし，$A$ の有限な開 $r/2$-ネットの各点を中心とする開 $r/2$-球を $U_0,\ldots,U_{m-1}$ とする．各 $U_i\subseteq D$ は正の質量を持つ．標本の値の集合が $\yoclosedball{A}{r}{\HausdorffDistance{d}}$ に入るには $X\setminus D$ を避ける必要があり，さらに全ての $U_i$ に当たれば十分である．Last--Penroseの制限定理（\NamedRef{定理}{cit:poisson-restriction}）より $D$ の内外への制限は独立である．少なくとも一つの $U_i$ を避ける確率を，各 $U_i$ を避ける確率の和で抑えると，
\[
 1-\sum_{0\le i<m}2^{-t\mu(U_i)}
 \ \le\ \frac{\HyperspaceMeasure{t\mu}(\yoclosedball{A}{r}{\HausdorffDistance{d}})}{2^{-t\mu(X\setminus D)}}\ \le\ 1
\]
を得る．左辺は $1$ に収束する．従って比の $1/t$ 乗も $1$ に収束し，求める極限は $2^{-\mu(X\setminus D)}$ となる．\end{proof}

距離空間 $\MetricSpace{X}{d}$ における点 $x$ の\emph{近傍系}と\emph{閉近傍系}を
\[
 \begin{aligned}
 \NeighborhoodSystem{x}{d}&=\{U\subseteq X\mid \exists s>0,\ \yoopenball{x}{s}{d}\subseteq U\},\\
 \ClosedNeighborhoodSystem{x}{d}&=\{U\in\NeighborhoodSystem{x}{d}\mid U\text{ は閉集合}\}
 \end{aligned}
\]
とする．任意の $U\in\NeighborhoodSystem{x}{d}$ はある $s>0$ に対して $\yoclosedball{x}{s}{d}$ を含む．

\begin{corollary}\label{cor:cloud-compact-mass}

もしも $F$ が \eqref{eq:two-cloud-laws} を満たし，$\mu$ が非原子的ならば，任意のコンパクト集合 $A\subseteq X$ について $\mu(A)=\nu(F(A))$ である．
\end{corollary}

\begin{proof}

非空な $A$ と $U\in\ClosedNeighborhoodSystem{A}{\HausdorffDistance{d}}$ に対し $L_\mu(U)=\limsup_{t\to\infty}\HyperspaceMeasure{t\mu}(U)^{1/t}$ とおく．包含に関して $L_\mu$ は単調であり，$\{\yoclosedball{A}{r}{\HausdorffDistance{d}}\mid r>0\}$ は $A$ の閉近傍基である．\NamedRef{補題}{lem:cloud-ball-rate}と $\bigcap_{r>0}\setclosed{A}{r}{d}=A$ より
\[
 \inf_{U\in\ClosedNeighborhoodSystem{A}{\HausdorffDistance{d}}}L_\mu(U)=\lim_{r\downarrow0}2^{-\mu(X\setminus \setclosed{A}{r}{d})}
 =2^{\mu(A)-1}
\]
を得る．$F$ は閉近傍を両向きに移し，\NamedRef{系}{cor:cloud-diffuse-laws}より $L_\mu(U)=L_\nu(F(U))$ である．従って $2^{\mu(A)-1}=2^{\nu(F(A))-1}$ を得る．空集合は $F(\EmptySet)=\EmptySet$ より質量がともに零である．\end{proof}

\begin{example}\label{ex:intensity-sharp}

$0<a<b$，$\lambda=b/a$ とする．もしも正整数 $j$ が $(2^b-1)/(2^a-1)>\lambda^{j+1}$ を満たすならば，$(j+4)$ 点等距離空間 $\MetricSpace{V_{j+4}}{u_1}$ の上に全台確率測度 $\mu$ が存在し，二つの確率測度 $\HyperspaceMeasure{a\mu},\HyperspaceMeasure{b\mu}$ を保つ冪空間の等長同型写像が二点集合と $(j+2)$ 点集合を交換する．
\end{example}

\begin{proof}

$m=j+2>2$，$\varphi(u)=(1+u)^\lambda-1$ とおく．最初の二点の重み $2^{a\mu(\{x\})}-1$ を $u,v$，他の $m$ 点の重みを全て $t$ とする．両集合の強度 $a$ での質量が等しく，全質量が $1$ となる条件は
\[
 uv=t^m,\qquad (1+u)(1+v)(1+t)^m=2^a
\]
である．$t_*>0$ を $(1+t_*^{m/2})^2(1+t_*)^m=2^a$ の唯一の解とする（左辺は $1$ から無限大まで狭義に増加する）．$0<t\le t_*$ で $s(t)=2^a/(1+t)^m-1-t^m\ge2t^{m/2}$ だから，$u,v$ を $z^2-s(t)z+t^m=0$ の小さい根と大きい根に取ればよい．両者は連続で正である．

$g(z)=\varphi(z)/z$，$g(0)=\lambda$ とおく．$t\downarrow0$ で $(u,v)\to(0,2^a-1)$ だから
\[
 \lim_{t\downarrow0}\frac{g(u)g(v)}{g(t)^m}
 =\frac{2^b-1}{(2^a-1)\lambda^{m-1}}>1
\]
となる．$t=t_*$ では $u=v=t^{m/2}$ である．$t\le1$ なら，狭義凸性より $g$ は増加し $g(t)>1$ なので $g(t^{m/2})^2\le g(t)^2<g(t)^m$ となる．$t\ge1$ なら $k(z)=\varphi(z)/z^\lambda=(1+1/z)^\lambda-(1/z)^\lambda$ は減少し $1$ より大きいので $k(t^{m/2})^2<k(t)^m$ である．両方の場合に $\varphi(u)\varphi(v)<\varphi(t)^m$，従って比は $1$ 未満となる．Bolzanoの中間値定理により比が $1$ の $t$ を選ぶと，$uv=t^m$ より強度 $b$ でも二集合の質量が等しい．これらの重みを $\mu(\{x\})=a^{-1}\log_2(1+w_x)$ で質量に戻し，等距離冪空間でこの二集合だけを交換すればよい．\end{proof}

\begin{corollary}\label{cor:generic-intensities}

コンパクト距離空間 $\MetricSpace{X}{d}$ 上の全台確率測度 $\mu$ と強度比 $\lambda>1$ を固定する．高々可算個の例外を除く全ての $a>0$ に対し，$b=\lambda a$ とした \eqref{eq:two-cloud-laws} を満たす任意の $F$ は全ての有限集合の点数を保つ．
\end{corollary}

\begin{proof}

\NamedRef{系}{cor:cloud-singleton-measure}の $f$ によって $\MetricSpace{Y}{\rho}$ の孤立点を $\MetricSpace{X}{d}$ の孤立点に戻す．$A$ を有限とし，$J=A\cap I$，$K=f^{-1}(F(A)\cap f(I))$，$j=\Card(F(A))-\Card(A)$ とおく．$f$ は質量を保ち，$w_\nu(F(A))=w_\mu(A)$ なので，$g_x(a)=f_\lambda(a(\log 2)\mu(\{x\}))/\lambda$ と書けば
\[
 \frac{\prod_{x\in J}g_x(a)}{\prod_{x\in K}g_x(a)}=\lambda^j
\]
を得る．固定した $J,K$ について左辺は $(0,\infty)$ の実解析函数であり，$a\downarrow0$ では $1$ に近づく．$j\ne0$ なら恒等的に $\lambda^j$ とはならず，等式の解は離散的で高々可算である．$I$ は可算基を持つ空間の孤立点集合なので高々可算であり，有限な $J,K\subseteq I$ と非零整数 $j$ の組の全体も高々可算である．ゆえに全ての例外の和集合が高々可算となる．\end{proof}

一つの強度だけを指定する場合には，基礎測度と距離の双方が点数の識別に関わる．

\begin{example}\label{ex:one-cloud-permutations}

二点距離空間 $\MetricSpace{\{x,y\}}{u_1}$ では，冪空間の等長同型写像が全台確率測度から作った冪空間測度をどの冪空間測度にも移さないことがある．また，三点等距離空間 $\MetricSpace{\{a,b,c\}}{u_1}$ では，一つの冪空間測度を保つ等長同型写像が単点集合と二点集合を交換する．いずれの写像も $\EmptySet$ を固定して拡張する．
\end{example}

\begin{proof}

$\MetricSpace{X}{d}=\MetricSpace{\{x,y\}}{u_1}$ とし，$\tau$ を $\{x\}$ と $X$ の交換とする．$p=1-2^{-\mu(\{y\})}$ とおき，像測度 $\nu'=\tau\Pushforward \HyperspaceMeasure{\mu}$ を取る．$J_z=\{H\mid z\in H\}$ $(z=x,y)$ とおくと，Last--Penroseの\NamedRef{定理}{cit:poisson-restriction}と $\tau^{-1}(J_x)=J_x$ により
\[
 \nu'(J_y\mid J_x)=1-p,\qquad \nu'(J_y\mid J_x^c)=p
\]
を得る．全台確率測度では $0<p<1/2$ なので，$\nu'$ は $\HyperspaceMeasure{\nu}$ の形を持ち得ない．$\mu=\DiracProbability_x$ のときも $\nu'$ は $\EmptySet,X$ に各 $1/2$ を置き，二点の所属は独立でない．$\mu=\DiracProbability_y$ なら $\EmptySet,\{y\}$ は固定される．

$\MetricSpace{\{a,b,c\}}{u_1}$ では $(1+s^2)(1+s)^2=2$ の解 $0<s<1$ を取る．$(w_a,w_b,w_c)=(s^2,s,s)$ とし，質量を $\mu(\{i\})=\log_2(1+w_i)$ と置けば，方程式より和は $1$ である．$\HyperspaceMeasure{\mu}(\{\{a\}\})=w_a/2=s^2/2=w_bw_c/2=\HyperspaceMeasure{\mu}(\{\{b,c\}\})$ なので，等距離冪空間のこの二元を交換すると $\HyperspaceMeasure{\mu}$ が保たれる．\end{proof}

距離空間 $\MetricSpace{M}{h}$ 上の確率測度 $\eta$ と $z\in\supp\eta$ に対し，$\eta$ の $z$ における\emph{下局所次元}と\emph{上局所次元}を
\[
 \begin{aligned}
 \LowerLocalDimension(\eta,z)&=\liminf_{r\downarrow0}\frac{\log\eta(\yoclosedball{z}{r}{h})}{\log r},\\
 \UpperLocalDimension(\eta,z)&=\limsup_{r\downarrow0}\frac{\log\eta(\yoclosedball{z}{r}{h})}{\log r}
 \end{aligned}
\]
とする（Käenmäki--Rajala--Suomala~\cite[Sections~2.1--2.2, pp.~1318, 1321]{KaenmakiRajalaSuomala2016}）．両者が等しいとき，その共通値を\emph{局所次元} $\LocalDimension(\eta,z)$ と書き，値 $+\infty$ も許す．非空コンパクト距離空間 $\MetricSpace{X}{d}$ 上の全台確率測度 $\mu$ を固定する．\NamedRef{補題}{lem:cloud-law-support}により，$\ExtendedKmetric{X}{d}$ の各点は $\HyperspaceMeasure{\mu}$ の台に属する．

\begin{proposition}[有限集合における局所次元]\label{prop:cloud-local-dimension}

$A\subseteq X$ を非空有限集合とする．もしも各 $x\in A$ で $\LocalDimension(\mu,x)$ が存在するならば，
\[
 \LocalDimension(\HyperspaceMeasure{\mu},A)=\sum_{x\in A}\LocalDimension(\mu,x)
\]
である．
\end{proposition}

\begin{proof}

$r\in(0,1)$ を十分小さく取り，$B_x=\yoclosedball{x}{r}{d}$ $(x\in A)$ が互いに素であるとする．$u_x=\mu(B_x)>0$ とおく．\NamedRef{命題}{prop:cloud-cardinality}の証明で用いたCharatonik--Insallの積公式に $t=1$ を代入すると
\[
 \HyperspaceMeasure{\mu}(\yoclosedball{A}{r}{\HausdorffDistance{d}})
 =\tfrac12\prod_{x\in A}(2^{u_x}-1)
\]
である．$u\mapsto 2^u$ の凸性により $(\log 2)u\le 2^u-1\le u$ $(0\le u\le1)$ だから，
\[
 \log\HyperspaceMeasure{\mu}(\yoclosedball{A}{r}{\HausdorffDistance{d}})
 =\sum_{x\in A}\log\mu(B_x)+O_A(1)
 \qquad(r\downarrow0)
\]
となる．両辺を $\log r$ で割って極限を取ればよい．特に $\mu(\{x\})>0$ の点では $\mu(B_x)\to\mu(\{x\})$ であり，その点の寄与は $0$ となる．\end{proof}

\begin{proposition}[無限コンパクト集合における下局所次元]\label{prop:cloud-infinite-local-dimension}

無限な $A\in\CompactHyperspace(X)$ に対して
\[
 \LowerLocalDimension(\HyperspaceMeasure{\mu},A)\ \ge\
 \sup_{\substack{\EmptySet\ne S\subseteq A\\ \Card(S)<\infty}}
       \sum_{x\in S}\LowerLocalDimension(\mu,x)
\]
である．特に，もしも右辺が $+\infty$ ならば $\LocalDimension(\HyperspaceMeasure{\mu},A)=+\infty$ である．
\end{proposition}

\begin{proof}

非空有限集合 $S\subseteq A$ を固定し，$r\in(0,1)$ を十分小さく取って閉球 $B_x=\yoclosedball{x}{r}{d}$ $(x\in S)$ を互いに素にする．$\HausdorffDistance{d}(A,H)\le r$ ならば $H$ は各 $B_x$ に交わる．従ってLast--Penroseの\NamedRef{定理}{cit:poisson-restriction}より
\[
 0<\HyperspaceMeasure{\mu}(\yoclosedball{A}{r}{\HausdorffDistance{d}})
 \le\prod_{x\in S}(1-2^{-\mu(B_x)})
 \le(\log 2)^{\Card(S)}\prod_{x\in S}\mu(B_x)
\]
を得る．対数を取って $\log r<0$ で割ると不等号が逆になる．有限和の下極限は下極限の和以上であるから，左辺の下局所次元は $\sum_{x\in S}\LowerLocalDimension(\mu,x)$ 以上である．$S$ に関する上限を取ればよい．\end{proof}

例えば全ての $x\in X$ で $\LocalDimension(\mu,x)=s\in(0,\infty)$ ならば，$\LocalDimension(\HyperspaceMeasure{\mu},A)$ は，有限な $A$ では $s\Card(A)$，無限な $A$ では $+\infty$ である．

基礎測度の選択を許せば，一つの冪空間測度で，所与の写像 $F$ 自身が基礎の写像から誘導されるかどうかを判定できる．

\begin{theorem}[{Baireの定理，D.~Burago，Y.~Burago，S.~Ivanov \cite[Theorem~1.5.13, p.~13]{BBI2001}}]\label{cit:baire}

完備距離空間 $\MetricSpace{S}{d_S}$ の開稠密部分集合の列 $\{U_n\}_{n\in\Nzero}$ に対して，$\bigcap_{n\in\Nzero}U_n$ は $\MetricSpace{S}{d_S}$ で稠密である．
\end{theorem}

非空コンパクト距離空間 $\MetricSpace{X}{d}$ に対し，定値写像 $X\to\{*\}$ は開かつ閉な全射であり，その唯一のファイバー $\MetricSpace{X}{d}$ は完備可分である．この写像にValovの結果を適用すると，次の二つの系を得る．

\begin{corollary}[{Valov \cite[著者稿v2, Corollary~1.5, p.~4]{Valov2009}}]\label{cit:full-support}

非空コンパクト距離空間 $\MetricSpace{X}{d}$ に対し，全台確率測度の族
$\{\mu\in\ProbabilityMeasures(X)\mid\supp\mu=X\}$ は $\ProbabilityMeasures(X)$ の弱位相で稠密な $G_\delta$ 集合である．
\end{corollary}

\begin{corollary}[{Valov \cite[著者稿v2, Corollary~1.5, p.~4]{Valov2009}}]\label{cit:diffuse-full-support}

もしも非空コンパクト距離空間 $\MetricSpace{X}{d}$ が孤立点を持たないならば，
\[
 \{\mu\in\ProbabilityMeasures(X)\mid \supp\mu=X,\
                         \mu(\{x\})=0\ (x\in X)\}
\]
は弱位相で稠密な $G_\delta$ 集合である．
\end{corollary}

\begin{theorem}[一つの冪空間測度による誘導写像の判定]\label{prop:one-cloud-induced}

非空コンパクト距離空間 $\MetricSpace{X}{d}$ を固定する．
次の判定が全ての比較先と全ての冪空間の同相写像について成り立つような全台確率測度 $\mu$ は，$\ProbabilityMeasures(X)$ において稠密である．
そのような $\mu$ を一つ取る．任意の非空コンパクト距離空間 $\MetricSpace{Y}{\rho}$ と同相写像 $F\colon\Kmetric{X}{d}\to\Kmetric{Y}{\rho}$ を取り，$F(\EmptySet)=\EmptySet$ と拡張する．ある確率測度 $\nu$ に対して $F\Pushforward \HyperspaceMeasure{\mu}=\HyperspaceMeasure{\nu}$ となるための必要十分条件は，基礎の同相写像 $f\colon\MetricSpace{X}{d}\to\MetricSpace{Y}{\rho}$ が存在して，全ての $A\in\CompactHyperspace(X)$ で $F(A)=f(A)$ となることである．そのとき $\nu=f\Pushforward\mu$ である．さらに，もしも $F$ が等長同型写像ならば，$f$ も等長同型写像である．
\end{theorem}

\begin{proof}

一点空間では比較先も一点で，唯一の測度と写像について成り立つ．$\Card(X)\ge2$ とし，相異なる点からなる有限または可算な稠密集合 $\{x_i\}_{i\in J}$ を取る．$\MetricSpace{\ell^1(J)}{d_1}$，$d_1(u,v)=\sum_{i\in J}\abs{u_i-v_i}$ の閉じた非負確率単体
\[
 \Sigma=\left\{m\in\ell^1(J)\,\mid \,m_i\ge0\ (i\in J),\ \sum_{i\in J}m_i=1\right\}
\]
を考える．$\Sigma$ は完備であり，各 $m\in\Sigma$ に対して $u_i(m)=2^{m_i}-1$ と定める．$m_i>0$ は $\Sigma$ の開稠密条件である．実際，全座標が正の $b\in\Sigma$ を固定すると，任意の $m\in\Sigma$ は $(1-\eps)m+\eps b$ $(\eps\downarrow0)$ で正質量列から近似できる．

異なる有限部分集合 $S,T\subseteq J$ に対する $\prod_{i\in S}u_i(m)\ne\prod_{i\in T}u_i(m)$ も $\Sigma$ の開稠密条件である．連続性から開である．稠密性を調べるには上の近似により正質量列から始め，共通因子を消す．一方が空なら，もう一方の積は $1$ 未満である．両方が非空なら $i\in S\setminus T$，$j\in T\setminus S$ を取り，正性を保つ十分小さい $\delta>0$ について
\[
 m_i(\delta)=m_i+\delta,\qquad m_j(\delta)=m_j-\delta,\qquad
 m_k(\delta)=m_k\quad(k\notin\{i,j\})
\]
とする．一方の積は増え，他方は減るので，元の積が等しくても $m(\delta)$ では異なる．条件は高々可算個だから，完備距離空間 $\MetricSpace{\Sigma}{\RestrictionTo{d_1}{\Sigma^2}}$ にBaireの\NamedRef{定理}{cit:baire}を適用すると，正質量条件と全ての積の不等式を同時に満たす列は $\Sigma$ で稠密である．$\{x_i\}$ 上の有限支持確率測度は弱稠密で，質量列の $\ell^1$ 収束は弱収束を与える．ゆえにこうして得る $\mu=\sum_i m_i\DiracProbability_{x_i}$ は全台で，弱位相で稠密な族をなす．

この $\mu$ に対し $A_S=\{x_i\mid i\in S\}$ とおく．Poisson標本は有限なので，$\HyperspaceMeasure{\mu}$ はこれらの有限集合に集中し，$2\HyperspaceMeasure{\mu}(\{A_S\})=\prod_{i\in S}u_i$ である．$F\Pushforward \HyperspaceMeasure{\mu}=\HyperspaceMeasure{\nu}$ とする．$\HyperspaceMeasure{\nu}$ は高々可算個の集合に集中し，標本数が一の項は測度として $2^{-1}(\log 2)(\SingletonEmbedding{\rho})\Pushforward\nu\le \HyperspaceMeasure{\nu}$ を満たす．従って $\nu$ も高々可算個の原子に集中する．さらに\NamedRef{補題}{lem:cloud-law-support}と $F$ の全射性より $\supp\nu=Y$ である．全単射 $F$ は各原子の質量を保つから，像側でも有限積の値は全て異なる．

原子質量を二倍して得る値から各因子を復元する．空積 $1$ を除き，既に復元した因子だけで作れる積を除いた残りの最大値を取る．未復元の因子を含む二個以上の積はその因子より小さいので，この最大値は一つの未復元因子である．任意の $v>0$ 以上の因子は $\sum_i m_i=1$ より有限個で，$v$ 以上の積はそれらだけから作るのでやはり有限個である．従って各因子は有限回で回収される．像側でも $Y$ は二点以上で全台だから各重みは $1$ 未満で，同じ復元を適用できる．各 $i$ に $2^{\nu(\{y_i\})}-1=u_i$ となるただ一つの $y_i$ が対応し，積の一意性から $F(A_S)=\{y_i\mid i\in S\}$ である．

特に $F(\{x_i\})=\{y_i\}$ である．原子が両側で稠密であるから，この等式で閉包を取れば $F(\SingletonEmbedding{d}(X))=\SingletonEmbedding{\rho}(Y)$ となる．$f=\SingletonEmbedding{\rho}^{-1}\circ F\circ\SingletonEmbedding{d}$ は同相写像であり，$F$ と $\CompactHyperspace(f)$ は稠密な有限部分集合族で等しい．両者の連続性より $F(A)=f(A)$ は全域で成り立つ．逆向きはLast--Penroseの写像定理（\NamedRef{定理}{cit:poisson-mapping}）から $F\Pushforward \HyperspaceMeasure{\mu}=\HyperspaceMeasure{f\Pushforward\mu}$ である．\NamedRef{補題}{lem:cloud-law-embedding}の単射性から $\nu=f\Pushforward\mu$ となる．$F$ が等長なら，$d(x,z)=\HausdorffDistance{\rho}(\{f(x)\},\{f(z)\})=\rho(f(x),f(z))$ である．\end{proof}

\begin{theorem}[{Arzelà--Ascoliの定理，Munkres \cite[Theorem~47.1(a), p.~290]{Munkres2013}}]\label{cit:ascoli}

非空コンパクト距離空間 $\MetricSpace{U}{d_U}$ と $\MetricSpace{V}{d_V}$ を取る．$\MetricSpace{U}{d_U}$ から $\MetricSpace{V}{d_V}$ への連続写像全体に一様距離 $d_\infty(f,g)=\max_{u\in U}d_V(f(u),g(u))$ を入れる．このとき，同程度連続な写像族の閉包はコンパクトである．
\end{theorem}

非空コンパクト距離空間 $\MetricSpace{X}{d}$ の冪空間は，和集合を演算とするコンパクト半束である（Bell--Pelant~\cite[Section~3, p.~110]{BellPelant1987}）．この演算から基礎の点と各コンパクト集合への所属を読み取れる．

\begin{lemma}[和集合による誘導写像の特徴付け]\label{lem:hyperspace-union-induced}

非空コンパクト距離空間 $\MetricSpace{X}{d},\MetricSpace{Y}{\rho}$ と同相写像 $F\colon\Kmetric{X}{d}\to\Kmetric{Y}{\rho}$ を取る．$F$ が基礎の同相写像から誘導されるための必要十分条件は
\[
 F(A\cup B)=F(A)\cup F(B)\qquad(A,B\in\CompactHyperspace(X))
\]
である．
\end{lemma}

\begin{proof}

$F(A)=f(A)$ ならば和集合を保つ．逆に等式を仮定する．$F$ は全単射であり，$A\subseteq B\iff A\cup B=B$ なので $A\subseteq B\iff F(A)\subseteq F(B)$ である．包含順序の極小元は単点集合であるから，$F$ は両側の単点集合族を全単射に対応させる．単点埋込みへの制限 $f=\SingletonEmbedding{\rho}^{-1}\circ F\circ\SingletonEmbedding{d}$ は同相写像であり，
\[
 x\in A\iff\{x\}\subseteq A\iff\{f(x)\}\subseteq F(A)\iff f(x)\in F(A)
\]
より $F(A)=f(A)$ を得る．\end{proof}

\begin{lemma}\label{lem:cloud-exceptional-family}

$\MetricSpace{X}{d},\MetricSpace{Y}{\rho}$ を非空コンパクト距離空間とする．$\mathcal D$ を，基礎から誘導されない冪空間の同相写像の一様位相に関するコンパクトな族とし，各 $F\in\mathcal D$ を $F(\EmptySet)=\EmptySet$ と拡張する．このとき
\[
 \{\mu\in\ProbabilityMeasures(X)\mid
     \exists F\in\mathcal D,\ \exists\nu\in\ProbabilityMeasures(Y),\
                       F\Pushforward \HyperspaceMeasure{\mu}=\HyperspaceMeasure{\nu}\}
\]
は $\ProbabilityMeasures(X)$ の閉疎集合である．
\end{lemma}

\begin{proof}

$\mathcal Q_Y=\{\HyperspaceMeasure{\nu}\mid\nu\in\ProbabilityMeasures(Y)\}$ は\NamedRef{補題}{lem:cloud-law-embedding}よりコンパクトである．$\Phi(F,\mu)=F\Pushforward \HyperspaceMeasure{\mu}$ とおく．$F_n\to F$ が一様，$\mu_n\Rightarrow\mu$ なら，連続函数 $g$ について $g\circ F_n\to g\circ F$ が一様で，$\HyperspaceMeasure{\mu_n}\Rightarrow \HyperspaceMeasure{\mu}$ である．従って $\int g\circ F_n\,d\HyperspaceMeasure{\mu_n}\to\int g\circ F\,d\HyperspaceMeasure{\mu}$ となり，$\Phi$ は連続である．求める集合はコンパクト集合 $\Phi^{-1}(\mathcal Q_Y)\subseteq\mathcal D\times\ProbabilityMeasures(X)$ の第2射影なので閉である．\NamedRef{定理}{prop:one-cloud-induced}の稠密族はこの射影と交わらず，従って射影の内部は空である．\end{proof}

\begin{corollary}[$\sigma$-コンパクトな同相写像族に対する判定]\label{cor:cloud-sigma-compact}

非空コンパクト距離空間 $\MetricSpace{X}{d},\MetricSpace{Y}{\rho}$ を固定する．$\mathcal D$ を $\Kmetric{X}{d}$ から $\Kmetric{Y}{\rho}$ への同相写像の族とする．もしも $\mathcal D$ が一様位相に関してコンパクトな部分族の可算和ならば，
全ての $F\in\mathcal D$ について\NamedRef{定理}{prop:one-cloud-induced}の判定が同時に成り立つ全台確率測度 $\mu$ は，$\ProbabilityMeasures(X)$ の弱位相で稠密な $G_\delta$ 集合をなす．もしも $\MetricSpace{X}{d}$ が孤立点を持たないならば，このうち非原子的な測度も稠密な $G_\delta$ 集合をなす．
\end{corollary}

\begin{proof}

$\mathcal D=\bigcup_{j\in\Nzero} K_j$ と書き，各 $K_j$ を一様位相でコンパクトとする．一様距離 $d_\infty$ と，$F$ が和集合を保つ条件を測る量 $\delta(F)$ を
\[
 \begin{aligned}
 d_\infty(F,G)&=\max_{A\in\CompactHyperspace(X)}\HausdorffDistance{\rho}(F(A),G(A)),\\
 \delta(F)&=\max_{A,B\in\CompactHyperspace(X)}
        \HausdorffDistance{\rho}\bigl(F(A\cup B),F(A)\cup F(B)\bigr)
 \end{aligned}
\]
とする．和集合のHausdorff距離は各項のHausdorff距離の最大値以下であるから，和集合は連続であり，両式の最大値は存在する．また三角不等式から $\abs{\delta(F)-\delta(G)}\le2d_\infty(F,G)$ である．\NamedRef{補題}{lem:hyperspace-union-induced}より，基礎から誘導されない写像の族は
\[
 \{F\in\mathcal D\mid\delta(F)>0\}
 =\bigcup_{j,n\in\Nzero}\{F\in K_j\mid\delta(F)\ge2^{-n}\}
\]
であり，右辺の各集合はコンパクトである．

各 $j,n\in\Nzero$ について，コンパクトな族 $\{F\in K_j\mid\delta(F)\ge2^{-n}\}$に対する例外測度の集合を $E_{j,n}$ とおく．\NamedRef{補題}{lem:cloud-exceptional-family}より $E_{j,n}$ は閉疎集合である．$\mathcal G=\bigcap_{j,n\in\Nzero}(\ProbabilityMeasures(X)\setminus E_{j,n})$ とおくと，求める測度の族は $\{\mu\in\mathcal G\mid\supp\mu=X\}$ である．実際，基礎からの誘導写像 $\CompactHyperspace(f)$ についてはLast--Penroseの\NamedRef{定理}{cit:poisson-mapping}より $(\CompactHyperspace(f))\Pushforward\HyperspaceMeasure{\mu}=\HyperspaceMeasure{f\Pushforward\mu}$ であり，\NamedRef{補題}{lem:cloud-law-embedding}の単射性から像側の基礎測度は $f\Pushforward\mu$ に定まる．Parthasarathyの\NamedRef{補題}{cit:weak-compactness}より $\ProbabilityMeasures(X)$ の弱位相はコンパクト距離化可能であるから，Valovの\NamedRef{系}{cit:full-support}とBaireの\NamedRef{定理}{cit:baire}より，この族は稠密な $G_\delta$ 集合である．孤立点がないときは，Valovの\NamedRef{系}{cit:diffuse-full-support}により非原子的な全台測度の族も稠密な $G_\delta$ 集合なので，$\mathcal G$ との共通部分にも同じ結論が成り立つ．\end{proof}

\begin{corollary}[双Lipschitz同相写像に対する判定]\label{cor:cloud-bilipschitz}

非空コンパクト距離空間 $\MetricSpace{X}{d},\MetricSpace{Y}{\rho}$ を固定する．$\Kmetric{X}{d}$ から $\Kmetric{Y}{\rho}$ への全ての双Lipschitz同相写像に対し，\NamedRef{定理}{prop:one-cloud-induced}の判定を同時に満たす全台確率測度は稠密な $G_\delta$ 集合をなす．もしも $\MetricSpace{X}{d}$ が孤立点を持たないならば，このうち非原子的な測度も稠密な $G_\delta$ 集合をなす．
\end{corollary}

\begin{proof}

各整数 $L\ge1$ に対し，両方向のLipschitz定数が $L$ 以下の双Lipschitz同相写像の族を $\mathcal D_L$ とする．$F_n\in\mathcal D_L$ が $F$ に一様収束すると，
\[
 L^{-1}\HausdorffDistance{d}(A,B)\le\HausdorffDistance{\rho}(F(A),F(B))
                    \le L\HausdorffDistance{d}(A,B)
\]
が成り立つ．任意の $B\in\CompactHyperspace(Y)$ に対して $F_n(A_n)=B$ と選び，コンパクト性により $A_{n_j}\to A$ とすると，$F(A)=\lim_j F_{n_j}(A_{n_j})=B$ である．従って $\mathcal D_L$ は閉で，同程度連続であるからArzelà--Ascoliの\NamedRef{定理}{cit:ascoli}によりコンパクトである．双Lipschitz同相写像全体は $\bigcup_{L\ge1}\mathcal D_L$ なので，\NamedRef{系}{cor:cloud-sigma-compact}を適用すればよい．\end{proof}

\begin{example}\label{ex:diffuse-cloud-switch}

あるコンパクト距離空間 $\MetricSpace{X}{d}$ では，どの非原子的な全台確率測度 $\mu$ に対しても，全ての強度 $t>0$ の冪空間測度 $\HyperspaceMeasure{t\mu}$ を保ち，基礎の同相写像から誘導されない冪空間の同相写像が存在する．
\end{example}

\begin{proof}

$C_i=\{i\}\times[0,1]$ $(i=0,1)$，$X=C_0\sqcup C_1$ とおく．$\MetricSpace{X}{d}$ の距離は，同一区間では $d((i,s),(i,t))=\EuclideanMetric(s,t)$，異なる区間では $2$ とする．$\mu$ を $\MetricSpace{X}{d}$ 上の全台非原子確率測度とし，$\nu=\RestrictionTo{\mu}{C_0}/\mu(C_0)$ とおく．函数
\[
 H\colon\MetricSpace{C_0}{d_{C_0}}\to\MetricSpace{[0,1]}{\EuclideanMetric},
 \qquad H(0,s)=\nu(\{0\}\times[0,s])
\]
は第二座標について連続かつ狭義増加で，値域は $[0,1]$ である．各 $t\in[0,1]$ で $\nu(H^{-1}([0,t]))=t$ だから $H\Pushforward\nu$ は $[0,1]$ 上のLebesgue測度に等しい．従って $h=H^{-1}\circ(s\mapsto1-s)\circ H$ は $\RestrictionTo{\mu}{C_0}$ を保つ対合である．

$A$ が両区間に当たるときだけ $F(A)=h(A\cap C_0)\cup(A\cap C_1)$ とし，それ以外は固定する．支持を指定した各族は開閉で，両区間に当たる族は座標 $A\mapsto(A\cap C_0,A\cap C_1)$ に関して積となるので，$F$ は連続な対合である．$\Phi(A)=(A\cap C_0,A\cap C_1)$ とおくと，\NamedRef{補題}{lem:component-cloud}より $\Phi\Pushforward \HyperspaceMeasure{t\mu}=\HyperspaceMeasure{t(\RestrictionTo{\mu}{C_0})}\otimes \HyperspaceMeasure{t(\RestrictionTo{\mu}{C_1})}$ で，第一因子は $\CompactHyperspace(h)$ で不変である．$h$ は空非空を保つので，両座標が非空の集合に制限してもこの積測度は保たれる．他の集合では恒等だから $F\Pushforward \HyperspaceMeasure{t\mu}=\HyperspaceMeasure{t\mu}$ となる．ところが $F(\{u\})=\{u\}$ が全ての $u$ で成り立つ一方，$h(x)\ne x$，$y\in C_1$ なら $F(\{x,y\})=\{h(x),y\}\ne\{x,y\}$ である．従って $F$ は基礎から誘導されない．\end{proof}

\begin{corollary}[誘導写像を判定する測度の稠密性と第一類性]\label{cor:one-cloud-meagre}

\NamedRef{例}{ex:diffuse-cloud-switch}の二つの区間からなるコンパクト距離空間 $\MetricSpace{X}{d}$ を取る．
次の性質を持つ全台確率測度 $\mu$ の族 $\mathcal G$ は，$\ProbabilityMeasures(X)$ の弱位相で稠密かつ第一類である．
冪空間 $\Kmetric{X}{d}$ の任意の自己同相写像 $F$ を $F(\EmptySet)=\EmptySet$ と拡張する．
もしも $F\Pushforward\HyperspaceMeasure{\mu}=\HyperspaceMeasure{\nu}$ となる $\nu\in\ProbabilityMeasures(X)$ が存在するならば，
ある自己同相写像 $f\colon\MetricSpace{X}{d}\to\MetricSpace{X}{d}$ が全ての $A\in\CompactHyperspace(X)$ で $F(A)=f(A)$ を満たす．
\end{corollary}

\begin{proof}

\NamedRef{定理}{prop:one-cloud-induced}で全ての比較先について判定を満たす測度は $\mathcal G$ に属するので，$\mathcal G$ は稠密である．
$\MetricSpace{X}{d}$ は孤立点を持たないから，Valovの\NamedRef{系}{cit:diffuse-full-support}により非原子的な全台確率測度の族 $\mathcal D$ は稠密な $G_\delta$ 集合である．
各 $\mu\in\mathcal D$ に対し，\NamedRef{例}{ex:diffuse-cloud-switch}の自己同相写像は $F\Pushforward\HyperspaceMeasure{\mu}=\HyperspaceMeasure{\mu}$ を満たし，基礎から誘導されない．
従って $\mathcal G\subseteq\ProbabilityMeasures(X)\setminus\mathcal D$ である．右辺は閉疎集合の可算和なので $\mathcal G$ は第一類である．\end{proof}

\notepart{soft}{点集合の軟化と最小歪み}\label{part:soft}
\section{印を指定した変分問題}\label{sec:soft-introduction}

本部では，最小歪みの変分表示と分数パッキング数を用いて，非空コンパクト距離空間の等長類をその Hausdorff 冪空間の等長類から復元する．

冪空間の等長同型写像は，単点集合を単点集合に写すとは限らない．例えば，二点距離空間の冪空間は三点からなる等距離空間であり，単点集合と二点集合を交換する等長自己同型写像を持つ（Hida \cite[Lemma~4.14]{Hida2026}）．

本部では，点が集合に属するか否かを表す二値の函数を実数値函数に置き換えることを\emph{点集合の軟化}と呼ぶ．この操作を二度用いる．まず，二点が対応するという条件を，その点対での非負函数の値がある高さ以下であるという条件に置き換える．次に，互いに離れた点を数えるとき，各点に $0$ 以上 $1$ 以下の重みを許す．前者から最小歪みの変分表示を得る．後者から得られる分数パッキング数を用いて，冪空間の距離からもとの空間の近傍の包含関係を読み取る．

\subsection{印を保つ対応と最小歪み}\label{subsec:soft-marked}

非空コンパクト距離空間 $\MetricSpace{X}{d}$，$\MetricSpace{Y}{\rho}$ を取る．$p=(x,y),q=(z,w)\in X\times Y$ に対して
\[
 \Delta(p,q)=\abs{d(x,z)-\rho(y,w)}
\]
とおく．距離を保つ写像を\emph{等長埋め込み}と呼び，全射である等長埋め込みを\emph{等長同型写像}と呼ぶ．

\begin{definition}\label{def:soft-marks}

コンパクト集合 $E\subseteq X$，$L\subseteq Y$ の組 $(E,L)$ の族 $\markfam$ を取り，各組を\emph{印}と呼ぶ．$(X,Y)\in\markfam$ とし，全ての $(E,L)\in\markfam$ について $E=\EmptySet$ と $L=\EmptySet$ は同値であるとする．等長同型写像 $f\colon \MetricSpace{X}{d}\to\MetricSpace{Y}{\rho}$ が全ての $(E,L)\in\markfam$ について $f(E)=L$ を満たすとき，$f$ は\emph{印を保つ}という．

$X\times Y$ から $X,Y$ への座標射影をそれぞれ $\CoordinateProjection_1,\CoordinateProjection_2$ と書く．閉集合 $R\subseteq X\times Y$ が全ての印 $(E,L)$ に対して
\begin{equation}\label{eq:soft-hit}
 \CoordinateProjection_1(R\cap(E\times L))=E,\qquad
 \CoordinateProjection_2(R\cap(E\times L))=L
\end{equation}
を満たすとき，$R$ を\emph{印を保つ対応}と呼ぶ．このような対応全体を $\Cor(\markfam)$ と書き，$R$ の\emph{歪み}とその下限をそれぞれ
\[
 \dis R=\max_{p,q\in R}\Delta(p,q),\qquad
 \dmark=\inf_{R\in\Cor(\markfam)}\dis R
\]
と定める．ここで $X\times Y\in\Cor(\markfam)$ である．
\end{definition}

Miermont は，印が有限個で各印の両方の集合が空でない場合に，二つの空間を共通の距離空間に等長に埋め込んだ．各印について二つの像の Hausdorff 距離を求め，それらの最大値の下限を全ての等長埋め込みの組にわたって取る．この\emph{印付き Gromov--Hausdorff 距離}は $\dmark/2$ に等しい（\cite[Proposition~9(i)]{Miermont2009}）．Khezeli は，付加構造を備えた距離空間の間の距離を対応で表し，この場合にも下限を達成する対応が存在することを示した（\cite[著者稿v5，Theorem~2.6(ii)，Proposition~2.36，Example~2.38]{Khezeli2023}）．本部では印の個数を制限せず，対応を函数の劣位集合として求める．

\begin{definition}\label{def:soft-errors}

各変数について $1$-Lipschitz である函数 $k\colon X\times Y\to[0,\infty)$ の全体を $\kernels$ とする．$[u]_+=\max\{u,0\}$ とし，各 $k\in\kernels$ に対して
\begin{align}
 A(k)&=\max_{p,q\in X\times Y}[\Delta(p,q)-k(p)-k(q)]_+,\label{eq:soft-dist}\\
 \projerr(k)&=\sup_{\substack{(E,L)\in\markfam\\ E\ne\EmptySet}}
 \max\left\{\max_{x\in E}\min_{y\in L} k(x,y),
 \max_{y\in L}\min_{x\in E} k(x,y)\right\}\label{eq:soft-height}
\end{align}
と定める．$A(k)$ を\emph{距離の誤差}，$\projerr(k)$ を\emph{射影の誤差}と呼ぶ．前者は二つの点対にそれぞれ $k$ の値だけの誤差を許したときに残る距離の差を測る．後者は\emph{劣位集合} $\{p\in X\times Y\mid k(p)\le b\}$ が\eqref{eq:soft-hit}を満たす最小の高さ $b$ を表す（補題\ref{lem:soft-level}）．
\end{definition}

\begin{theorem}[最小歪みの変分表示]\label{thm:soft-penalty}

任意の $\lambda\ge0$ に対して
\begin{equation}\label{eq:soft-penalty}
 \min_{k\in\kernels}\{A(k)+\lambda \projerr(k)\}
 =\min\{1,\lambda/2\}\dmark
\end{equation}
が成り立つ．
\end{theorem}

定理\ref{thm:soft-penalty}を\hyperref[subsec:soft-proof-penalty]{第\ref*{subsec:soft-proof-penalty}小節}で証明する．補題\ref{lem:soft-error-distances}と補題\ref{lem:soft-projection-distance}では，各誤差を零にするために必要な函数値の変化量を一様距離で表す．また，系\ref{cor:soft-attain}で，歪みが $\dmark$ に等しい対応の存在を示す．以下では $\dmark$ を\emph{最小歪み}と呼ぶ．

\subsection{冪空間からの復元}\label{subsec:soft-hyperspace}

距離空間 $\MetricSpace{X}{d}$ の空でないコンパクト部分集合全体を $\CompactHyperspace(X)$ と書く．従って $\CompactHyperspace(\EmptySet)=\EmptySet$ である．$\CompactHyperspace(X)$ に\emph{Hausdorff 距離} $\HausdorffDistance{d}$ を入れた空間 $\Kmetric{X}{d}$ を $\MetricSpace{X}{d}$ の\emph{冪空間}と呼ぶ．部分集合 $E\subseteq X$ 上の制限距離 $\RestrictionTo{d}{E\times E}$ も $d$ と書く．$E$ がコンパクトであるとき，$\Kmetric{E}{d}$ を $\Kmetric{X}{d}$ の\emph{部分冪空間}と呼ぶ．

第\ref{subsec:soft-marked}小節の非空コンパクト距離空間 $\MetricSpace{X}{d}$，$\MetricSpace{Y}{\rho}$ に対し，等長同型写像 $F\colon\Kmetric{X}{d}\to\Kmetric{Y}{\rho}$ を取る．$E,L$ をそれぞれ $X,Y$ のコンパクト部分集合全体にわたって動かす．空集合も許し，
\[
 \SubspacePairs{F}=\{(E,L)\mid F(\CompactHyperspace(E))=\CompactHyperspace(L)\}
\]
と定める．各組の $E,L$ は制限写像 $\RestrictionTo{F}{\CompactHyperspace(E)}\colon\CompactHyperspace(E)\to\CompactHyperspace(L)$ の始域と終域を定める．そこで，$\SubspacePairs{F}$ を \emph{the set of domains and codomains} と呼ぶ．$\SubspacePairs{F}$ は $(X,Y)$ と $(\EmptySet,\EmptySet)$ を含む印の族である．

\begin{theorem}[冪空間からの復元]\label{thm:soft-recover}

任意の等長同型写像 $F\colon\Kmetric{X}{d}\to\Kmetric{Y}{\rho}$ に対して $D_{\SubspacePairs{F}}=0$ が成り立つ．すなわち，全ての $(E,L)\in\SubspacePairs{F}$ について同時に $f(E)=L$ を満たす一つの等長同型写像 $f\colon\MetricSpace{X}{d}\to\MetricSpace{Y}{\rho}$ が存在する．
\end{theorem}

最小歪みが零であることと，印を保つ等長同型写像が存在することの同値性は系\ref{cor:soft-zero}で示す．定理\ref{thm:soft-recover}は\hyperref[subsec:soft-proof-recover]{第\ref*{subsec:soft-proof-recover}小節}で証明する．

\subsection{分数パッキング数を用いる理由}\label{subsec:soft-outline}

第\ref{sec:soft-preliminaries}節では，部分冪空間までの距離の公式を述べ，開連鎖成分と連結成分の関係を確認する．第\ref{sec:soft-variation}節では，定理\ref{thm:soft-penalty}を証明するために，距離の誤差が零となる函数のうち，射影の誤差が最小となるものを取る（命題\ref{prop:soft-kat-min}）．この函数の値を一様に下げ，負の値を零に置き換えることにより，各 $\lambda\ge0$ に対して\eqref{eq:soft-penalty}の最小値を求める．

定理\ref{thm:soft-recover}の証明のために，第\ref{sec:soft-packing}節では，距離を連鎖の歩幅の上限で切り，冪空間の連鎖成分を最大積に分解してその分数パッキング数を求める．第\ref{sec:soft-overlap}節では，二点を一定の歩数で結ぶ鎖の最大歩幅を最小にして近傍を定める．冪空間で二つの近傍の共通部分と一方の近傍との分数パッキング数の比を調べると，もとの空間での近傍の包含を判定できる（命題\ref{prop:soft-overlap}）．第\ref{sec:soft-connected}節では，この判定を用いて指定した点を残したまま部分冪空間を小さくし，孤立点がない場合に単点集合を識別する．

第\ref{sec:soft-balls}節以降では，孤立点がある場合も扱う．任意の二点を歩幅 $r$ 未満の有限鎖で結べるような $r>0$ の下限を $c$ とする．単点集合を中心とする半径 $t>c$ の閉球の像を求め，これを用いて第\ref{sec:soft-main-results}節で $\max\{c,d(x,z)\}$ を保つ対応を作る．$c>0$ の場合には，歩幅が $c$ 未満の鎖で結ばれる点の集まりごとに，距離を $\min\{c,d(x,z)\}$ に替え，定理\ref{thm:soft-penalty}を適用する．二つの値の和から $c$ を引くともとの距離が得られるので，最初の対応と各成分の対応を組み合わせて最小歪みを評価できる．もしも最小歪みが正ならば，その正の下界を固定したまま連鎖成分の個数を真に減らせることを示し，矛盾を導く．

\medskip\noindent\textbf{規約と記法．}

自然数は $0$ から始める．集合 $S$ の濃度を $\Card(S)$ と書く．$\log$ は自然対数を表す．
\section{部分冪空間への距離と連結成分}\label{sec:soft-preliminaries}

冪空間の点から部分冪空間までの距離を，もとの空間での点と集合の距離で表す．この公式を第\ref{sec:soft-connected}節と第\ref{sec:soft-balls}節で用いる．また，第\ref{sec:soft-packing}節で冪空間を分解するために，距離の切断，最大積および開連鎖成分について述べる．

\subsection{冪空間と閉近傍}\label{subsec:soft-neighborhoods}

距離空間 $\MetricSpace{X}{d}$ を取る．$x\in X$ と $A\in\CompactHyperspace(X)$ に対し，$d(x,A)=\min_{a\in A}d(x,a)$ とおく．$A,B\in\CompactHyperspace(X)$ の Hausdorff 距離は
\[
 \HausdorffDistance{d}(A,B)=\max\{\max_{a\in A}d(a,B),\max_{b\in B}d(b,A)\}
\]
である．以下この小節では，$\MetricSpace{X}{d}$ を非空コンパクト距離空間とする．Blaschke の選択定理（D.~Burago，Y.~Burago，S.~Ivanov \cite[Theorem~7.3.8]{BBI2001}）により，$\Kmetric{X}{d}$ もコンパクトである．

$t\ge0$ とする．$x\in X$ を中心とする半径 $t$ の閉球を $\yoclosedball{x}{t}{d}$ と書く．$A\in\CompactHyperspace(X)$ に対し，
\[
 \uball{t}(A)=\yoclosedball{A}{t}{\HausdorffDistance{d}},\qquad
 \setclosed{A}{t}{d}=\{x\in X\mid d(x,A)\le t\}
\]
とおく．$\uball{t}(A)$ は冪空間の閉球であり，$\setclosed{A}{t}{d}$ は $X$ における $A$ の\emph{閉 $t$ 近傍}である．距離が明らかなときは $A^t=\setclosed{A}{t}{d}$ と略記する．$\EmptySet^t=\EmptySet$ とする．

\begin{lemma}[{Mikhailov \cite[Proposition~7，Corollary~2]{Mikhailov2018}}]\label{lem:soft-distance}

$A,E\in\CompactHyperspace(X)$ に対し，
\begin{equation}\label{eq:soft-point-to-hyp}
 \min_{B\in\CompactHyperspace(E)}\HausdorffDistance{d}(A,B)
 =\max_{a\in A}d(a,E)
\end{equation}
が成り立つ．
\end{lemma}
\begin{proof}

Mikhailov の命題と系を $\MetricSpace{X}{d}$ のコンパクト部分集合 $A,E$ に適用すると，
\[
 \inf_{B\in\CompactHyperspace(E)}\HausdorffDistance{d}(A,B)
 =\sup_{a\in A}d(a,E)
\]
を得る．左辺では $\Kmetric{E}{d}$ がコンパクトなので下限が達成され，右辺では $A$ がコンパクトなので上限が達成される．\end{proof}

第\ref{sec:soft-connected}節と第\ref{sec:soft-balls}節では，ある等長埋め込みが全射であることを示すため，次の補題を用いる．

\begin{lemma}[{Freudenthal--Hurewicz \cite[Satz~VI]{FreudenthalHurewicz1936}}]\label{lem:soft-self}

コンパクト距離空間 $\MetricSpace{X}{d}$ の等長自己埋め込み $g\colon \MetricSpace{X}{d}\to \MetricSpace{X}{d}$ は全射である．
\end{lemma}

\subsection{最大積と開連鎖成分}\label{subsec:soft-metric-products}

距離空間 $\MetricSpace{X}{d}$ の直径を $\diam(X,d)=\sup_{x,y\in X}d(x,y)$ と書き，空集合の直径は $0$ とする．$r>0$ に対し，$d$ を $r$ で上から切った距離を
\[
 (\capped{d}{r})(x,y)=\min\{d(x,y),r\}\qquad(x,y\in X)
\]
と定める．

空でない有限集合 $I$ と距離空間の族 $\{\MetricSpace{X_i}{d_i}\}_{i\in I}$ を取る．直積 $\prod_{i\in I}X_i$ の二点 $x=(x_i)_{i\in I}$，$y=(y_i)_{i\in I}$ の距離を
\[
 \left(\IndexedMaxProduct_{i\in I}d_i\right)(x,y)=\max_{i\in I}d_i(x_i,y_i)
\]
と定める．この距離を入れた直積を\emph{最大積}と呼び，$\IndexedMaxProduct_{i\in I}\MetricSpace{X_i}{d_i}$ と書く．二つの距離空間 $\MetricSpace{X}{d}$，$\MetricSpace{Y}{\rho}$ の最大積は
\[
 \MetricSpace{X}{d}\bp\MetricSpace{Y}{\rho}=\MetricSpace{X\times Y}{d\bp\rho}
\]
と書く．

以下，$\MetricSpace{X}{d}$ を非空コンパクト距離空間とする．次の同値関係を第\ref{sec:soft-packing}節で $\MetricSpace{X}{d}$ と $\Kmetric{X}{d}$ の両方に用いる．

\begin{definition}\label{def:soft-chains}

$r>0$ とする．$\MetricSpace{X}{d}$ の二点 $x,y$ が，隣り合う点の距離が全て $r$ 未満の有限列で結ばれるとき $x\sim_r y$ と書く．このような列を\emph{開 $r$ 連鎖}と呼ぶ．$\sim_r$ は同値関係であり，$x$ の同値類 $\OpenChainComponent{x}{r}{d}$ を\emph{開 $r$ 連鎖成分}，略して\emph{$r$ 成分}と呼ぶ．同値類全体を $\OpenChainComponents{X}{r}{d}$ と書く．距離が明らかなときは，それぞれ $C_r(x)$，$\chains{r}(X)$ と略記する．
\end{definition}

\begin{lemma}\label{lem:soft-partition}

$r>0$ とする．$\chains{r}(X)$ は $X$ の有限開閉分割であり，異なる二つの成分は $r$ 以上離れている．
\end{lemma}
\begin{proof}

Alonso-Morón，Cuchillo-Ibáñez，Luzón の系（\cite[著者稿，第4節，Corollary~12]{AlonsoMoronEtAl2008}）を $\MetricSpace{X}{d}$ と $r$ に適用すれば，有限開閉分割を得る．距離が $r$ 未満の二点は一歩の開 $r$ 連鎖で結ばれるから，異なる成分は $r$ 以上離れている．\end{proof}

\begin{lemma}[{Franz \cite[第24節，Theorem~24.6]{Franz1965}}]\label{lem:soft-chain}

任意の $x\in X$ の連結成分は $\bigcap_{n\in\Nzero}C_{2^{-n}}(x)$ に等しい．
\end{lemma}
\begin{proof}

Franz の定理によれば，コンパクト距離空間 $\MetricSpace{X}{d}$ において $x$ の連結成分は $\bigcap_{r>0}C_r(x)$ である．各 $r>0$ に対して $2^{-n}\le r$ となる $n\in\Nzero$ を取れば，$C_{2^{-n}}(x)\subseteq C_r(x)$ となる．従って
\[
 \bigcap_{r>0}C_r(x)=\bigcap_{n\in\Nzero}C_{2^{-n}}(x)
\]
を得る．\end{proof}
\section{最小歪みの変分表示}\label{sec:soft-variation}

第\ref{subsec:soft-marked}小節の非空コンパクト距離空間 $\MetricSpace{X}{d}$，$\MetricSpace{Y}{\rho}$ と印の族 $\markfam$ を取る．印を保つ対応の歪みを，函数の二つの誤差で上から評価する．逆に，印を保つ対応から距離の誤差が零となる函数を作り，その射影の誤差を対応の歪みで表す．

\subsection{二つの誤差と近似等長写像}\label{subsec:soft-katetov}

まず，印を保つために必要な劣位集合の高さを決定する．この高さは第\ref{sec:soft-main-results}節で，各成分で得た函数から一つの対応を作るときにも用いる．

\begin{lemma}\label{lem:soft-level}

$k\in\kernels$ とし，$R_u=\{p\in X\times Y\mid k(p)\le u\}$ とおく．$R_u$ が印を保つ対応となる最小の $u$ は $b=\projerr(k)$ である．
\end{lemma}
\begin{proof}

$x,z\in X$ と $y,w\in Y$ を取る．$k$ は各変数について $1$-Lipschitz なので，$k(z,y)$ を介して差を評価すると
\[
 \abs{k(x,y)-k(z,w)}\le d(x,z)+\rho(y,w)
\]
を得る．従って $k$ は連続であり，$R_u$ は閉である．空でない $E,L$ からなる印 $(E,L)$ を取る．各 $x\in E$ に対して $k(x,\cdot)$ は $L$ 上で最小値を取るから，
\[
 \CoordinateProjection_1(R_u\cap(E\times L))
 =\{x\in E\mid\min_{y\in L}k(x,y)\le u\}
\]
である．従って第一射影の像が $E$ となるための必要十分条件は $\max_{x\in E}\min_{y\in L}k(x,y)\le u$ である．第二射影についても同様であり，空集合の組は $u$ に制限を課さない．\eqref{eq:soft-height}より，全ての印で\eqref{eq:soft-hit}が成り立つことと $b\le u$ は同値である．\end{proof}

$h\in\kernels$ とする．任意の $x,z\in X$ と $y,w\in Y$ について
\[
 d(x,z)\le h(x,y)+h(z,y),\qquad
 \rho(y,w)\le h(x,y)+h(x,w)
\]
が成り立つとき，$h$ を \emph{bi-Katětov 函数}と呼び，その全体を $\BiKat$ と書く．Ben Yaacov はこのような函数を\emph{近似等長写像}と呼んだ（\cite[著者稿v4，Definition~1.1，Remark~1.2]{BenYaacov2015}）．ここでは有限値の函数だけを考える．系\ref{cor:soft-ambient}では，$h$ を用いて $X$ と $Y$ の非交和に擬距離を定める．

\begin{lemma}\label{lem:soft-bi-katetov}

$k\in\kernels$ とする．$A(k)=0$ となるための必要十分条件は $k\in\BiKat$ となることである．
\end{lemma}
\begin{proof}

$A(k)=0$ とする．\eqref{eq:soft-dist}で二つの点対の第二座標を等しくすると $d(x,z)\le k(x,y)+k(z,y)$ を得る．第一座標を等しくすると $\rho$ についての不等式を得る．逆に $k\in\BiKat$ とする．$x,z\in X$ と $y,w\in Y$ に対し，
\[
 \begin{aligned}
 d(x,z)&\le k(x,y)+k(z,y)\le k(x,y)+\rho(y,w)+k(z,w),\\
 \rho(y,w)&\le k(x,y)+k(x,w)\le k(x,y)+d(x,z)+k(z,w)
 \end{aligned}
\]
となる．従って $A(k)=0$ である．\end{proof}

$\ZeroProjection=\{g\in\kernels\mid\projerr(g)=0\}$ とおく．補題\ref{lem:soft-level}より，$\ZeroProjection$ は零点集合が印を保つ対応となる函数の全体である．$\kernels$ 上の一様距離を $\norm{k-v}_\infty=\max_{p\in X\times Y}\abs{k(p)-v(p)}$ と書く．まず $\BiKat$ までの距離を求める．

\begin{lemma}\label{lem:soft-error-distances}

任意の $k\in\kernels$ に対して
\begin{equation}\label{eq:soft-error-distances}
 \min_{h\in\BiKat}\norm{k-h}_\infty=\frac{A(k)}{2}
\end{equation}
が成り立つ．
\end{lemma}
\begin{proof}

$h\in\BiKat$ とする．補題\ref{lem:soft-bi-katetov}より，任意の $p,q\in X\times Y$ に対して
\[
 \Delta(p,q)-k(p)-k(q)
 \le h(p)-k(p)+h(q)-k(q)\le2\norm{k-h}_\infty
\]
となる．従って $A(k)/2\le\norm{k-h}_\infty$ である．逆に $h=k+A(k)/2$ とおけば $h\in\kernels$ である．\eqref{eq:soft-dist}より $\Delta(p,q)\le h(p)+h(q)$ となるので $A(h)=0$ である．従って $h\in\BiKat$ であり，この $h$ が下界を達成する．\end{proof}

\begin{lemma}\label{lem:soft-projection-distance}

任意の $k\in\kernels$ に対して
\[
 \min_{g\in\ZeroProjection}\norm{k-g}_\infty=\projerr(k)
\]
が成り立つ．
\end{lemma}
\begin{proof}

$g\in\ZeroProjection$ とする．$g$ の零点集合では $k\le\norm{k-g}_\infty$ となる．この零点集合は全ての印を保つので，補題\ref{lem:soft-level}より $b=\projerr(k)\le\norm{k-g}_\infty$ である．一方，$g(p)=[k(p)-b]_+$ と定めると $g\in\kernels$ である．その零点集合は $R_b$ であるから $g\in\ZeroProjection$ であり，$\norm{k-g}_\infty\le b$ となる．\end{proof}

次の補題で，二つの誤差から印を保つ対応の歪みを評価する．

\begin{lemma}\label{lem:soft-round}

$k\in\kernels$ に対して $b=\projerr(k)$ とおく．このとき，補題\ref{lem:soft-level}の対応 $R_b$ について
\begin{equation}\label{eq:soft-round}
 \dmark\le\dis R_b\le A(k)+2b
\end{equation}
が成り立つ．
\end{lemma}
\begin{proof}

$R_b\in\Cor(\markfam)$ であるから $\dmark\le\dis R_b$ である．任意の $p,q\in R_b$ に対し，\eqref{eq:soft-dist}より $\Delta(p,q)\le A(k)+k(p)+k(q)\le A(k)+2b$ を得る．$p,q$ に関する最大値を取ればよい．\end{proof}

Nies は，$(X,Y)$ だけを印とする場合に，$h\in\BiKat$ の誤差を $\projerr(h)$ で測り，その下限が Gromov--Hausdorff 距離に等しいと述べている（\cite[p.~4]{Nies2013}）．ここでは任意個の印についてこの下限を求め，下限を達成する近似等長写像を構成する．

\begin{proposition}[印と近似等長写像]\label{prop:soft-kat-min}

印の族 $\markfam$ に対して
\begin{equation}\label{eq:soft-kat-min}
 \min_{h\in\BiKat}\projerr(h)=\frac{\dmark}{2}
\end{equation}
が成り立つ．
\end{proposition}
\begin{proof}

$h\in\BiKat$ とすれば，補題\ref{lem:soft-bi-katetov}と\eqref{eq:soft-round}より $\dmark\le2\projerr(h)$ である．以下，等号を満たす $h$ を求める．

$R\in\Cor(\markfam)$ を取る．各 $(x,y)\in X\times Y$ に対して
\[
 k_R(x,y)=\min_{(z,w)\in R}\{d(x,z)+\rho(y,w)\}
\]
とおく．$R$ は空でないコンパクト集合なので最小値は存在する．各 $(z,w)\in R$ に対して $d(x,z)+\rho(y,w)$ は $x,y$ の各変数について $1$-Lipschitz であり，最小値を取ってもこの性質は保たれる．従って $k_R\in\kernels$ である．$k_R$ の零点集合は $R$ なので，補題\ref{lem:soft-level}より $\projerr(k_R)=0$ である．$p=(x,y),q=(z,w)\in X\times Y$ を取る．任意の $(x_0,y_0),(z_0,w_0)\in R$ に対して，$d,\rho$ の三角不等式と歪みの定義より
\[
 \Delta(p,q)\le d(x,x_0)+\rho(y,y_0)+\dis R+d(z,z_0)+\rho(w,w_0)
\]
が成り立つ．右辺で二つの点対を独立に動かして最小値を取ると，$\Delta(p,q)\le k_R(p)+\dis R+k_R(q)$ となる．従って $A(k_R)\le\dis R$ である．一方，$p,q\in R$ ならば $k_R(p)=k_R(q)=0$ なので，\eqref{eq:soft-dist}より $A(k_R)\ge\dis R$ である．

各 $n\in\Nzero$ に対し，$\dis R_n\le\dmark+2^{-n}$ となる $R_n\in\Cor(\markfam)$ を取る．補題\ref{lem:soft-level}の証明で得た差の上界は $k\in\kernels$ によらないので，$\{k_{R_n}\}_{n\in\Nzero}$ は $X\times Y$ 上で同程度連続である．また $0\le k_{R_n}\le\diam(X,d)+\diam(Y,\rho)$ である．従って Arzelà--Ascoli の定理により，ある部分列 $\{k_{R_{n_j}}\}_{j\in\Nzero}$ は $X\times Y$ 上で一様に収束する．その極限を $k_*$ とすれば $k_*\in\kernels$ である．空でない集合までの距離は $1$-Lipschitz なので，補題\ref{lem:soft-error-distances}と補題\ref{lem:soft-projection-distance}より $A$ と $\projerr$ は一様距離に関して連続である．従って
\[
 A(k_*)=\lim_{j\to\infty}\dis R_{n_j}=\dmark,\qquad
 \projerr(k_*)=\lim_{j\to\infty}\projerr(k_{R_{n_j}})=0
\]
を得る．

$h=k_*+\dmark/2$ とおく．\eqref{eq:soft-dist}より $A(h)=0$ なので $h\in\BiKat$ である．また\eqref{eq:soft-height}の各函数値には同じ定数を加えたから，$\projerr(h)=\projerr(k_*)+\dmark/2=\dmark/2$ となる．\end{proof}

共通の距離空間への埋め込みを用いると，Miermont の有限個の印に対する表示（\cite[Proposition~9(i)]{Miermont2009}）を任意個の印に拡張できる．

\begin{corollary}\label{cor:soft-ambient}

距離空間 $\MetricSpace{Z}{\eta}$ と等長埋め込み $i\colon\MetricSpace{X}{d}\to\MetricSpace{Z}{\eta}$，$j\colon\MetricSpace{Y}{\rho}\to\MetricSpace{Z}{\eta}$ の全ての組にわたって最小値を取ると，
\[
 \min_{(Z,\eta,i,j)}
 \sup_{\substack{(E,L)\in\markfam\\ E\ne\EmptySet}}
 \HausdorffDistance{\eta}(i(E),j(L))=\dmark/2
\]
が成り立つ．
\end{corollary}
\begin{proof}

各組に対して $h(x,y)=\eta(i(x),j(y))$ とおけば，三角不等式より $h\in\BiKat$ である．Hausdorff 距離の定義から，左辺で最小にする量は $\projerr(h)$ に等しい．逆に $h\in\BiKat$ を取り，$X\sqcup Y$ 上で $d,\rho$ を延長し，$x\in X$ と $y\in Y$ の間の距離を $h(x,y)$ とおく．三点のうち二点が $X$ に，残る一点が $Y$ に属する場合の三角不等式は，$d(x,z)\le h(x,y)+h(z,y)$ と第一変数についての $1$-Lipschitz 条件から従う．二点が $Y$ にある場合も同様であり，擬距離を得る．距離零の点を同一視し，得られる距離空間を $\MetricSpace{Z}{\eta}$ とする．商写像の $X,Y$ への制限 $i,j$ は等長埋め込みであり，$\eta(i(x),j(y))=h(x,y)$ となる．従って命題\ref{prop:soft-kat-min}より結論を得る．\end{proof}

\Needspace{9\baselineskip}
\subsection{定理\ref*{thm:soft-penalty}の証明}\label{subsec:soft-proof-penalty}

\eqref{eq:soft-kat-min}の最小化函数の値を一様に下げ，零より小さくなる部分を零に置き換える．このとき二つの誤差がどれだけ変わるかを求める．

\begin{proof}[定理\ref{thm:soft-penalty}の証明]

まず，任意の $k\in\kernels$ について目的函数を下から評価する．$0\le\lambda\le2$ ならば，\eqref{eq:soft-round}と $A(k)\ge0$ より
\[
 A(k)+\lambda\projerr(k)
 =\frac{\lambda}{2}\bigl(A(k)+2\projerr(k)\bigr)
  +\left(1-\frac{\lambda}{2}\right)A(k)
 \ge\frac{\lambda}{2}\dmark
\]
となる．$\lambda\ge2$ ならば，\eqref{eq:soft-round}より $A(k)+\lambda\projerr(k)\ge\dmark+(\lambda-2)\projerr(k)\ge\dmark$ となる．

命題\ref{prop:soft-kat-min}により，$\projerr(h)=\dmark/2$ を満たす $h\in\BiKat$ を取る．$0\le u\le\dmark/2$ に対し $k_u(p)=[h(p)-u]_+$ と定める．$k_u\in\kernels$ であり，単調非減少な連続函数 $v\mapsto[v-u]_+$ は\eqref{eq:soft-height}の最小値，最大値および上限を取る操作と可換である．従って $\projerr(k_u)=[\projerr(h)-u]_+=\dmark/2-u$ である．一方，$k_u\ge h-u$ および $A(h)=0$ より $A(k_u)\le2u$ となる．\eqref{eq:soft-round}に代入すれば
\[
 \dmark\le A(k_u)+2\projerr(k_u)=A(k_u)+\dmark-2u\le\dmark
\]
となるから，
\begin{equation}\label{eq:soft-segment}
 A(k_u)=2u,\qquad \projerr(k_u)=\dmark/2-u
\end{equation}
が成り立つ．従って $A(k_u)+\lambda\projerr(k_u)=\lambda\dmark/2+(2-\lambda)u$ となる．$0\le\lambda\le2$ のときは $u=0$，$\lambda\ge2$ のときは $u=\dmark/2$ とすれば，それぞれ所要の最小値を得る．\end{proof}

\begin{corollary}\label{cor:soft-attain}

$\lambda=2$ に対する\eqref{eq:soft-penalty}の最小化函数 $k$ を任意に取る．このとき
\[
 R=\{p\in X\times Y\mid k(p)\le\projerr(k)\}
\]
は，歪みが $\dmark$ に等しい印を保つ対応である．
\end{corollary}
\begin{proof}

補題\ref{lem:soft-level}より $R\in\Cor(\markfam)$ であり，\eqref{eq:soft-round}と定理\ref{thm:soft-penalty}より $\dmark\le\dis R\le A(k)+2\projerr(k)=\dmark$ となる．\end{proof}

\begin{corollary}\label{cor:soft-gh}

もしも $\markfam=\{(X,Y)\}$ ならば，任意の $\lambda\ge0$ について
\[
 \min_{k\in\kernels}\{A(k)+\lambda \projerr(k)\}
 =\min\{2,\lambda\}\GHDistance\bigl(\MetricSpace{X}{d},\MetricSpace{Y}{\rho}\bigr)
\]
が成り立つ．
\end{corollary}
\begin{proof}

両座標への射影が全射である任意の部分集合 $R\subseteq X\times Y$ を取る．その閉包も両座標に全射であり，$\Delta$ の連続性より $\dis\cl(R)=\sup_{p,q\in R}\Delta(p,q)$ である．従って D.~Burago，Y.~Burago，S.~Ivanov の著書にある対応による表示（\cite[Theorem~7.3.25]{BBI2001}）では，対応をその閉包に取り替えてよい．よって $\dmark=2\GHDistance\bigl(\MetricSpace{X}{d},\MetricSpace{Y}{\rho}\bigr)$ となり，定理\ref{thm:soft-penalty}より結論を得る．\end{proof}

\subsection{最小化函数と等長同型写像}\label{subsec:soft-minimizers}

最小化函数の劣位集合から印を保つ対応を作るとき，射影の誤差が零ならば零点集合を取ればよい．まず，この誤差が全ての最小化函数で零となるための係数の条件を調べる．

\begin{corollary}\label{cor:soft-exact}

もしも $\lambda>2$ ならば，\eqref{eq:soft-penalty}の全ての最小化函数 $k$ について $\projerr(k)=0$ となる．
\end{corollary}
\begin{proof}

\eqref{eq:soft-round}と定理\ref{thm:soft-penalty}より $(\lambda-2)\projerr(k)\le A(k)+\lambda \projerr(k)-\dmark=0$ である．\end{proof}

\begin{example}\label{ex:soft-threshold}

$\lambda=2$ のとき，\eqref{eq:soft-penalty}の最小化函数 $k$ を動かすと，$\projerr(k)$ の値域は $[0,\dmark/2]$ となる．従って系\ref{cor:soft-exact}の仮定を $\lambda\ge2$ に弱めることはできない．
\end{example}
\begin{proof}

最小化函数 $k$ について $A(k)+2\projerr(k)=\dmark$ なので $0\le\projerr(k)\le\dmark/2$ である．一方，\eqref{eq:soft-segment}の各 $k_u$ は最小化函数であり，$u$ が $0$ から $\dmark/2$ まで動くと $\projerr(k_u)=\dmark/2-u$ はこの区間の全ての値を取る．例えば，$\MetricSpace{X}{d}$ を二点間の距離が $a>0$ の二点空間，$\MetricSpace{Y}{\rho}$ を一点空間とし，$\markfam=\{(X,Y)\}$ とする．対応は $X\times Y$ に限るので $\dmark=a$ である．このとき定数函数 $k=a/2$ でも $A(k)=0$，$\projerr(k)=a/2>0$ となり，最小値 $a$ を与える．\end{proof}

最小歪みが零で $\lambda>0$ の場合には，最小化函数の零点集合が一つの等長同型写像を定める．この写像から函数の全ての値を取り戻す式は，Ben Yaacov による部分等長写像の函数表示（\cite[著者稿v4，Definition~1.4]{BenYaacov2015}）の全域で定義された写像に対する形である．

\begin{corollary}\label{cor:soft-zero}

$\dmark=0$ となるための必要十分条件は，印を保つ等長同型写像 $f\colon \MetricSpace{X}{d}\to\MetricSpace{Y}{\rho}$ が存在することである．
\end{corollary}
\begin{proof}

$\dmark=0$ とする．系\ref{cor:soft-attain}により歪み零の $R\in\Cor(\markfam)$ を取る．$(x,y),(z,w)\in R$ に対して $d(x,z)=\rho(y,w)$ となる．従って一方の座標が等しければ他方も等しい．両射影は全射なので $R$ は等長同型写像 $f$ のグラフである．各印 $(E,L)$ について，\eqref{eq:soft-hit}の第一の等式より $f(E)\subseteq L$，第二の等式より $L\subseteq f(E)$ である．逆に，このような $f$ のグラフは印を保つ歪み零の対応である．\end{proof}

\begin{corollary}[最小化函数の空間]\label{cor:soft-kernel}

もしも $\dmark=0$ かつ $\lambda>0$ ならば，印を保つ等長同型写像 $f\colon \MetricSpace{X}{d}\to\MetricSpace{Y}{\rho}$ 全体から\eqref{eq:soft-penalty}の最小化函数全体への写像
\[
 f\longmapsto k_f,\qquad k_f(x,y)=\rho(f(x),y)
\]
は，両空間に一様距離を入れると等長同型写像である．
\end{corollary}
\begin{proof}

まず，全ての最小化函数が $k_f$ の形であることを示す．最小化函数 $k$ を一つ取る．定理\ref{thm:soft-penalty}より $A(k)=\projerr(k)=0$ である．補題\ref{lem:soft-level}と\eqref{eq:soft-round}より零点集合は歪み零の対応であり，系\ref{cor:soft-zero}の証明により印を保つ等長同型写像 $f$ のグラフである．$k(x,f(x))=0$ と Lipschitz 条件から $k(x,y)\le\rho(f(x),y)$ となる．一方，\eqref{eq:soft-dist}において二つの点対を $(x,y),(x,f(x))$ と取れば
\[
 \rho(y,f(x))\le k(x,y)+k(x,f(x))=k(x,y)
\]
である．よって $k=k_f$ となる．

逆に，印を保つ等長同型写像 $f$ に対し，三角不等式より $k_f\in\kernels$ かつ $A(k_f)=0$ であり，グラフ上で消えるので $\projerr(k_f)=0$ となる．従って $k_f$ は最小化函数である．最後に，印を保つ二つの等長同型写像 $f,g$ に対して
\[
 \norm{k_f-k_g}_\infty=\max_{x\in X}\rho(f(x),g(x))
\]
が成り立つ．実際，上界は逆三角不等式から従い，下界は $y=f(x)$ として得られる．\end{proof}
\section{分数パッキング数と連鎖成分}\label{sec:soft-packing}

本節では，分数パッキング数が最大積について乗法的であることを示す．次に，Hausdorff 距離を $r>0$ で上から切ると，冪空間の各 $r$ 成分がどのような最大積に分解されるかを調べる．この分解と積公式から，各成分の分数パッキング数を求める．

\subsection{分数パッキング数の積公式}\label{subsec:soft-packing}

$e>0$ とする．相異なる二点の距離が常に $e$ 以上となるように点を選ぶと，直径 $e$ 未満の各集合からは高々一点しか選べない．そこで各点に重みを与え，そのような集合での重みの和を $1$ 以下に抑える．

\begin{definition}\label{def:soft-packing}

全有界距離空間 $\MetricSpace{X}{d}$ と $e>0$ を取る．有限個の点を除いて零となる函数 $w\colon X\to[0,\infty)$ が，直径 $e$ 未満の任意の $V\subseteq X$ に対して $\sum_{x\in V}w(x)\le1$ を満たすとき，$w$ を\emph{許容重み}と呼ぶ．許容重み全体にわたる
\[
 \pack(X,d)=\sup_w\sum_{x\in X}w(x)
\]
を\emph{分数パッキング数}と呼ぶ．距離が明らかなときは $\pack(X)$ と略記する．特に $\pack(\EmptySet)=0$ である．
\end{definition}

有限グラフ $G$ の相異なるどの二頂点も隣接するような頂点集合を\emph{クリーク}と呼ぶ．各クリーク上での和が $1$ 以下となる非負の頂点重みを考える．その総和の最大値が $G$ の\emph{分数パッキング数} $\alpha^*(G)$ である（Acín，Duan，Roberson，Sainz，Winter \cite[著者稿v2，p.~2，式~(2)]{AcinEtAl2017}）．空でない有限集合 $S\subseteq X$ に対し，$S$ の相異なる二点を距離が $e$ 未満のときに限り辺で結んだグラフを $G_e(S)$ と書く．

\begin{lemma}\label{lem:soft-finite-graph}

もしも $X\ne\EmptySet$ ならば，
\[
 \pack(X)=\sup_{\substack{S\subseteq X\\0<\Card(S)<\infty}}\alpha^*(G_e(S))
\]
が成り立つ．
\end{lemma}
\begin{proof}

有限集合 $S$ の部分集合が $G_e(S)$ のクリークであることと，その直径が $e$ 未満であることは同値である．$X$ 上の許容重み $w$ に対し，$w$ が正となる点を全て含む空でない有限集合 $S$ を取れば，$\sum_{x\in X}w(x)\le\alpha^*(G_e(S))$ である．逆に，$G_e(S)$ 上で最大値を達成する重みを $S$ の外で零として延長すれば，総和が $\alpha^*(G_e(S))$ の許容重みを得る．\end{proof}

\begin{lemma}\label{lem:soft-cover}

$A\subseteq X$ とその有限被覆 $\{V_i\}_{i\in I}$，$V_i\subseteq X$ に対して
\[
 \pack(A)\le\sum_{i\in I}\pack(V_i)
\]
が成り立つ．
\end{lemma}
\begin{proof}

$A$ 上の許容重みを $A$ の外で零として延長すると，各 $V_i$ への制限は許容重みである．各点の重みが少なくとも一度数えられるので，総和の上限を取ればよい．\end{proof}

\begin{lemma}\label{lem:soft-growth}

もしも $X$ が無限集合ならば $\lim_{e\downarrow0}\pack(X)=\infty$ である．
\end{lemma}
\begin{proof}

任意の整数 $m\ge2$ に対し，$X$ の相異なる $m$ 点を選び，これらの点の間の最小正距離を $a$ とする．$0<e\le a$ ならば，選んだ各点に重み $1$ を置き，他の点に重み $0$ を置くと許容重みになる．従って $\pack(X)\ge m$ となる．\end{proof}

\begin{lemma}\label{lem:soft-cut}

もしも $r\ge e$ ならば，$\pack(X,\capped{d}{r})=\pack(X,d)$ である．
\end{lemma}
\begin{proof}

二つの距離で直径が $e$ 未満となる部分集合は同じなので，許容重み全体が一致する．\end{proof}

全有界距離空間 $\MetricSpace{X}{d}$，$\MetricSpace{Y}{\rho}$ を取り，$X\times Y$ に最大距離 $d\bp\rho$ を入れる．二つのグラフの頂点集合の直積において，相異なる二頂点を，各座標で値が等しいか隣接するときに限り辺で結んだグラフを，二つのグラフの\emph{強積}と呼ぶ．$X,Y$ が空でない有限集合のとき，$G_e(X\times Y)$ は $G_e(X)$ と $G_e(Y)$ の強積である．次の等式は，有限の場合には分数パッキング数の強積に関する積公式である（Acín ら \cite[著者稿v2，p.~2]{AcinEtAl2017}）．ここでは全有界空間について直接証明する．

\begin{lemma}\label{lem:soft-weight}

任意の $e>0$ に対して
\[
 \pack(X\times Y,d\bp\rho)=\pack(X,d)\pack(Y,\rho)
\]
が成り立つ．
\end{lemma}
\begin{proof}

全有界性より各因子は直径 $e$ 未満の集合で有限に覆える．各被覆要素上の許容重みの総和は $1$ 以下なので，補題\ref{lem:soft-cover}より両因子の分数パッキング数は有限である．空の因子があれば両辺は零なので両因子を非空とする．各因子の許容重み $v_1,v_2$ を取る．直径 $e$ 未満の集合は，その二つの射影像の積に含まれ，両射影像の直径も $e$ 未満である．従って $(x,y)\mapsto v_1(x)v_2(y)$ は許容重みである．総和の上限を取れば $\pack(X\times Y)\ge\pack(X)\pack(Y)$ を得る．

\Needspace{3\baselineskip}

上界を示すため，積上の許容重み $w$ に対し，$v(x)=\sum_{y\in Y}w(x,y)$ とおく．直径 $e$ 未満の $V\subseteq X$ を取る．$Y$ の直径 $e$ 未満のどの部分集合 $D$ に対しても $V\times D$ の直径は $e$ 未満なので，$y\mapsto\sum_{x\in V}w(x,y)$ は許容重みである．従って
\[
 \sum_{x\in V}v(x)=\sum_{y\in Y}\sum_{x\in V}w(x,y)\le \pack(Y)
\]
を得る．$\pack(Y)\ge1$ なので $v/\pack(Y)$ は $X$ 上の許容重みである．従って
\[
 \sum_{(x,y)\in X\times Y}w(x,y)=\sum_{x\in X}v(x)\le \pack(X)\pack(Y)
\]
となる．\end{proof}

\subsection{冪空間の連鎖成分の積分解}\label{subsec:soft-support}

この小節では $\MetricSpace{X}{d}$ を非空コンパクト距離空間とし，$r>0$ とする．二つのコンパクト集合が冪空間の同じ $r$ 成分に属するかどうかは，それぞれが $X$ のどの $r$ 成分と交わるかによって決まる．

\begin{definition}\label{def:soft-support}

尺度 $r$ における $A\in\CompactHyperspace(X)$ の\emph{支持}を $\ChainSupport{A}{r}{d}=\{C\in\chains{r}(X)\mid C\cap A\ne\EmptySet\}$ と定める．空でない $S\subseteq\chains{r}(X)$ に対して $P_S=\{A\in\CompactHyperspace(X)\mid \ChainSupport{A}{r}{d}=S\}$ とおく．
\end{definition}

\begin{lemma}\label{lem:soft-support}

$\Kmetric{X}{d}$ の $r$ 成分はちょうど $P_S$（$\EmptySet\ne S\subseteq\chains{r}(X)$）である．
\end{lemma}
\begin{proof}

$A,B\in\CompactHyperspace(X)$ の Hausdorff 距離が $r$ 未満ならば，$A$ の各点は同じ $r$ 成分内に $B$ の点を持つ．$A,B$ を交換しても同様なので，開 $r$ 連鎖に沿って支持は変わらない．

逆に，支持 $S$ を固定し，各 $C\in S$ から一点 $x_C$ を取る．$A\in P_S$ に対し，$\HausdorffDistance{d}(A,A_0)<r$ を満たす空でない有限集合 $A_0\subseteq A$ を取る．各 $a\in A_0\cap C$ について $a$ から $x_C$ への開 $r$ 連鎖を選び，末項を繰り返して全ての鎖の歩数を $m$ に揃える．$a$ からの鎖の第 $j$ 項を $z_j(a)$ とし，$A_j=\{z_j(a)\mid a\in A_0\}$ とおく．各 $0\le j<m$ に対して
\[
 \HausdorffDistance{d}(A_j,A_{j+1})
 \le\max_{a\in A_0}d(z_j(a),z_{j+1}(a))<r
\]
である．$A_m=\{x_C\mid C\in S\}$ は $A$ によらないので，$P_S$ の任意の二点は開 $r$ 連鎖で結ばれる．\end{proof}

Bandt の積補題（\cite[第2節，Product lemma，p.~176]{Bandt1986}）によれば，正に離れた二つの部分の両方に交わるコンパクト集合どうしの Hausdorff 距離がその分離距離より小さいとき，この距離は各部分での Hausdorff 距離の最大値に等しい．ここでは距離を $r$ で上から切ることで，一つの $r$ 成分の全体を最大積として表す．

\begin{lemma}\label{lem:soft-product}

$\EmptySet\ne S\subseteq\chains{r}(X)$ とする．写像 $A\mapsto(A\cap C)_{C\in S}$ は $\MetricSpace{P_S}{\capped{\HausdorffDistance{d}}{r}}$ から最大積 $\IndexedMaxProduct_{C\in S}\Kmetric{C}{\capped{d}{r}}$ への等長同型写像である．
\end{lemma}
\begin{proof}

逆写像は $(A_C)_{C\in S}\mapsto\bigcup_{C\in S}A_C$ である．$A,B\in P_S$ とし，$C\in S$ と $a\in A\cap C$ を取る．$B\cap C$ は空でなく，$B\setminus C$ の各点は $a$ から $r$ 以上離れている．従って
\[
 \min\{d(a,B),r\}=\min\{d(a,B\cap C),r\}
\]
である．$A$ と $B$ を交換しても同様である．各成分で最大値を取り，さらに $C\in S$ にわたる最大値を取れば，
\[
 \min\{\HausdorffDistance{d}(A,B),r\}
 =\max_{C\in S}\HausdorffDistance{\capped{d}{r}}(A\cap C,B\cap C)
\]
となる．ここで距離を $r$ で上から切ってから Hausdorff 距離を取ることと，その逆の順序で計算することは，最小値と最大値の定義より同じ結果を与える．\end{proof}

以下，空でない全有界距離空間 $\MetricSpace{Z}{\eta}$ に対して $\wgt(Z)=\log \pack(Z)$ と書き，これを $Z$ の\emph{重み}と呼ぶ．

\begin{corollary}\label{cor:soft-sum}

$0<e<r$ とする．空でない $S\subseteq\chains{r}(X)$ に対して
\begin{equation}\label{eq:soft-sum}
 \wgt(P_S)=\sum_{C\in S}\wgt(\CompactHyperspace(C))
\end{equation}
が成り立つ．
\end{corollary}
\begin{proof}

補題\ref{lem:soft-cut}，\ref{lem:soft-weight}，\ref{lem:soft-product}より $\pack(P_S)=\prod_{C\in S}\pack(\CompactHyperspace(C))$ である．両辺の対数を取ればよい．\end{proof}

\begin{lemma}\label{lem:soft-positive}

$r>0$ を固定する．十分小さい全ての $e>0$ に対し，$C\in\chains{r}(X)$ について $\wgt(\CompactHyperspace(C))=0$ となるための必要十分条件は $C$ が一点集合となることである．
\end{lemma}
\begin{proof}

一点集合の重みは零である．二点以上を含む各 $C$ で相異なる二点を選ぶ．補題\ref{lem:soft-partition}より有限個の選択なので，$e$ を全ての選んだ二点間の距離より小さくできる．各 $C$ で選んだ二点をそれぞれ単点集合とみなし，これらに重み $1$ を置けば $\pack(\CompactHyperspace(C))\ge2$ となる．\end{proof}

\begin{lemma}\label{lem:soft-extreme-counts}

$r>0$ とし，$\chains{r}(X)$ の部分族 $\mathcal S$ が二点以上を含む成分を少なくとも一つ含むとする．$\mathcal S$ に属する一点成分の個数を $j$ とする．十分小さい全ての $e>0$ に対して，空でない $S\subseteq\mathcal S$ を動かしたとき，$\wgt(P_S)$ の最大値を与える $S$ の個数は $2^j$，値が零となる $S$ の個数は $2^j-1$ である．
\end{lemma}
\begin{proof}

補題\ref{lem:soft-positive}が成り立つように $0<e<r$ を十分小さく取る．\eqref{eq:soft-sum}より，最大値を与えるには，$\mathcal S$ のうち二点以上を含む成分を全て選ぶことが必要十分である．一点成分は自由に選べるので $2^j$ 通りある．一方，重みが零となるのは一点成分だけを一つ以上選ぶ場合であり，$2^j-1$ 通りある．\end{proof}
\section{鎖で定めた近傍の包含判定}\label{sec:soft-overlap}

本節の目標は，もとの空間の近傍の包含関係を，冪空間の距離から判定することである．そのために，二点を結ぶ鎖の歩数を固定して近傍を定める．歩数と半径を適切に選ぶと，どの二点の近傍の共通部分にも空でない開集合が含まれる．

\subsection{鎖の最小歩幅と半径の選択}\label{subsec:soft-steps}

非空コンパクト距離空間 $\MetricSpace{X}{d}$ と正整数 $n$ を取る．$x,y\in X$ に対して $n$ 歩の鎖の\emph{最小歩幅}を
\[
 \delta_n(x,y)=\min_{z_0=x,\ z_n=y}\max_{0\le i<n}d(z_i,z_{i+1})
\]
と定める．中間点は $X$ を走り，停止を許す．$\Kmetric{X}{d}$ 上で同じ操作をした函数を $\Delta_n$ と書く．

次の補題は，閉関係の Vietoris 持ち上げが合成を保つという Goy，Petrişan，Aiguier の定理（\cite[Theorem~6，Propositions~18--19]{GoyPetrisanAiguier2021}）の特別な場合である．Abbadini，Bezhanishvili，Carai の論文（\cite[Definition~2.4，Theorem~2.8(2)，p.~247 の追記]{AbbadiniEtAl2024}）も参照されたい．$R\subseteq X^2$ に対し，$A,B\in\CompactHyperspace(X)$ が $(A,B)\in\VietorisRelation{R}$ を満たすとは，$R\cap(A\times B)$ の両射影像がそれぞれ $A,B$ となることと定める．この関係を $R$ の\emph{Vietoris 持ち上げ}と呼ぶ．$R_u=\{(x,y)\in X^2\mid d(x,y)\le u\}$ とし，関係の $n$ 回合成を上付きの $n$ で表す．次の等式の両辺がそれぞれ $u$ 以下となる条件は，左辺では $(A,B)\in(\VietorisRelation{R_u})^n$，右辺では $(A,B)\in\VietorisRelation{R_u^n}$ となることである．ここでは鎖の全体を用いて直接示す．

\begin{lemma}\label{lem:soft-steps}

$A,B\in\CompactHyperspace(X)$ とする．$x\in X$ に対して $\delta_n(x,B)=\min_{y\in B}\delta_n(x,y)$ とおくと，
\[
 \Delta_n(A,B)=\max\{\max_{x\in A}\delta_n(x,B),\max_{y\in B}\delta_n(y,A)\}
\]
が成り立つ．
\end{lemma}
\begin{proof}

中間点の組が動く空間はコンパクトなので，最小歩幅は達成される．両端だけを取り替えても最大歩幅の変化は両端の移動距離の和以下である．従って $\delta_n$ は連続である．冪空間もコンパクトなので，$\Delta_n$ についても最小値は達成される．$\Delta_n(A,B)$ を達成する集合の鎖を取る．$A$ の各点から次の集合の最近点を順に選ぶと，歩幅が $\Delta_n(A,B)$ 以下の鎖で $B$ に達する．$B$ から逆向きに辿っても同様なので，右辺は左辺以下である．

逆向きの不等式を示す．右辺を $u$ とし，
\[
 K=\{(z_0,\ldots,z_n)\in X^{n+1}\mid z_0\in A,\ z_n\in B,\
 d(z_i,z_{i+1})\le u\ (0\le i<n)\}
\]
とおく．$K$ はコンパクトである．$u$ の取り方より，$A$ の各点はある鎖の始点となり，$B$ の各点はある鎖の終点となる．従って $C_i=\CoordinateProjection_i(K)$ とおくと，$C_0=A$，$C_n=B$ である．$C_i$ と $C_{i+1}$ の各点には，同じ鎖の隣り合う項を対応させられる．従って $\HausdorffDistance{d}(C_i,C_{i+1})\le u$ であり，$\Delta_n(A,B)\le u$ を得る．\end{proof}

空でない有限集合 $I$ と非空連結コンパクト距離空間の族 $\{\MetricSpace{Y_i}{\rho_i}\}_{i\in I}$ を取る．それらの冪空間の最大積を
\[
 \MetricSpace{M}{h}=\IndexedMaxProduct_{i\in I}\Kmetric{Y_i}{\rho_i}
\]
と書く．すなわち，$A=(A_i)_{i\in I},B=(B_i)_{i\in I}\in M$ に対して
\[
 h(A,B)=\max_{i\in I}\HausdorffDistance{\rho_i}(A_i,B_i)
\]
である．$\MetricSpace{M}{h}$ 上の最小歩幅も $\Delta_n$ と書き，$a_n=\max_{A,B\in M}\Delta_n(A,B)$ とおく．

\begin{lemma}\label{lem:soft-window}

もしも $M$ が二点以上を含むならば，ある正整数 $n$ と実数 $t$ について
\begin{equation}\label{eq:soft-window}
 a_{2n}<t<a_n
\end{equation}
が成り立つ．
\end{lemma}
\begin{proof}

各座標の鎖を同時に動かせるので，最大積の最小歩幅は各座標の最小歩幅の最大である．第 $i$ 座標のもとの空間での最小歩幅を $\delta_{n,i}$ と書けば，補題\ref{lem:soft-steps}とその単点集合への適用から
\begin{equation}\label{eq:soft-max-step}
 a_n=\max_{i\in I}\max_{x,y\in Y_i}\delta_{n,i}(x,y)
\end{equation}
を得る．任意の $\varepsilon>0$ について，連結性より各 $Y_i$ の任意の二点は開 $\varepsilon$ 連鎖で結ばれる．$\{\delta_{n,i}<\varepsilon\}$ は $n$ とともに増大する開集合であるから，$Y_i^2$ のコンパクト性と $I$ の有限性より，十分大きい $n$ で $a_n<\varepsilon$ となる．$a_1>0$ かつ $a_n\to0$ なので，$n=2^j$（$j\in\Nzero$）のうちに $a_{2n}<a_n$ となるものがある．\end{proof}

\subsection{近傍の分数パッキング数の比}\label{subsec:soft-inclusion}

以下，\eqref{eq:soft-window}を満たす $n,t$ を固定する．まず，一つの $i\in I$ を取り，$\MetricSpace{Y_i}{\rho_i}$ を $\MetricSpace{X}{d}$ と書く．$B\in\CompactHyperspace(X)$ と $u\ge0$ に対して
\[
 N_u(B)=\{z\in X\mid\delta_n(z,B)\le u\},\qquad
 V_u(B)=\{C\in\CompactHyperspace(X)\mid\Delta_n(B,C)\le u\}
\]
とおく．$\delta_n$ に三角不等式は仮定しない．$N_u(B)$ の一部を除くと，その冪空間の分数パッキング数がどれだけ減るかを調べる．

\begin{lemma}\label{lem:soft-loss}

$L\in\CompactHyperspace(X)$ とし，$D\subseteq L$ をコンパクト集合とする．もしも $L\setminus D$ が無限コンパクト集合 $W$ を含むならば，
\begin{equation}\label{eq:soft-loss}
 \lim_{e\downarrow0}\frac{\pack(\CompactHyperspace(D))}{\pack(\CompactHyperspace(L))}=0
\end{equation}
が成り立つ．
\end{lemma}
\begin{proof}

$D=\EmptySet$ ならば分子は零である．$D\ne\EmptySet$ とし，$0<e<\min_{z\in D,w\in W}d(z,w)$ と取る．$C,H\in\CompactHyperspace(D)$，$w,v\in W$ とする．距離が $e$ 未満の点対では，一方が $D$ に属し，他方が $W$ に属することはない．従って
\[
 \begin{aligned}
 &\min\{\HausdorffDistance{d}(C\cup\{w\},H\cup\{v\}),e\}\\
 &\qquad=\min\{\max\{\HausdorffDistance{d}(C,H),d(w,v)\},e\}
 \end{aligned}
\]
となる．よって $(C,w)\mapsto C\cup\{w\}$ は，最大積 $\Kmetric{D}{d}\bp\MetricSpace{W}{d}$ と $\Kmetric{L}{d}$ の距離をそれぞれ $e$ で上から切ると，前者から後者への等長埋め込みになる．補題\ref{lem:soft-cover}，\ref{lem:soft-cut}，\ref{lem:soft-weight}より
\[
 0\le\frac{\pack(\CompactHyperspace(D))}{\pack(\CompactHyperspace(L))}
 \le\frac{1}{\pack(W)}
\]
である．$W$ は無限なので，補題\ref{lem:soft-growth}より右辺は零に収束する．\end{proof}

\begin{lemma}\label{lem:soft-full-balls}

$A,B\in\CompactHyperspace(X)$，$u,s>t$ とし，$L=N_u(B)$ とおく．もしも $L\subseteq N_s(A)$ ならば，
\begin{equation}\label{eq:soft-full-balls}
 \lim_{e\downarrow0}
 \frac{\pack(V_u(B)\cap V_s(A))}{\pack(\CompactHyperspace(L))}=1
\end{equation}
が成り立つ．
\end{lemma}
\begin{proof}

$X$ が一点集合ならば比は $1$ である．以下，$X$ は二点以上を含むとする．$C\in\CompactHyperspace(L)$ を取る．$C\subseteq N_u(B)\cap N_s(A)$ なので，補題\ref{lem:soft-steps}より，$C$ が $V_u(B)\cap V_s(A)$ に属するには，全ての $a\in A\cup B$ について $\delta_n(a,C)<t$ となれば十分である．

$b\in B$ を一つ固定する．各 $a\in A\cup B$ に対し，\eqref{eq:soft-window}と\eqref{eq:soft-max-step}より，$a$ と $b$ を結ぶ歩幅 $t$ 未満の $2n$ 歩の鎖を取れる．その第 $n$ 項を $z$ とすれば $\delta_n(a,z)<t$ かつ $\delta_n(b,z)<t$ である．連続性より $a,z$ の開近傍 $O_a,W_a$ をそれぞれ取り，$W_a\subseteq L$ かつ $O_a\times W_a$ 上で $\delta_n<t$ とできる．$A\cup B$ はコンパクトなので，有限集合 $J\subseteq A\cup B$ で $A\cup B\subseteq\bigcup_{a\in J}O_a$ となるものがある．

$C$ が全ての $W_a$（$a\in J$）と交われば，所要の条件が成り立つ．従って
\[
 \CompactHyperspace(L)\setminus(V_u(B)\cap V_s(A))
 \subseteq\bigcup_{a\in J}\CompactHyperspace(L\setminus W_a)
\]
を得る．$X$ は連結で二点以上を含むから孤立点を持たない．各 $W_a$ は正の半径の閉球を含み，その閉球は無限である．従って補題\ref{lem:soft-cover}と補題\ref{lem:soft-loss}より
\[
 0\le 1-\frac{\pack(V_u(B)\cap V_s(A))}{\pack(\CompactHyperspace(L))}
 \le\sum_{a\in J}\frac{\pack(\CompactHyperspace(L\setminus W_a))}
                         {\pack(\CompactHyperspace(L))}
 \longrightarrow0
\]
となる．\end{proof}

最大積 $\MetricSpace{M}{h}$ に戻る．$B=(B_i)_{i\in I}\in M$ と $u\ge0$ に対し，$N_u(B)=(N_u(B_i))_{i\in I}$ とおく．このような組の包含は各座標での包含を表す．また，$V_u(B)=\{C\in M\mid\Delta_n(B,C)\le u\}$ とおく．

\begin{proposition}[近傍の包含判定]\label{prop:soft-overlap}

$A,B\in M$ とする．$N_t(B)\subseteq N_t(A)$ となるための必要十分条件は，任意の $s>t$ に対し，ある $u>t$ について
\begin{equation}\label{eq:soft-ratio}
 \lim_{e\downarrow0}\frac{\pack(V_u(B)\cap V_s(A))}{\pack(V_u(B))}=1
\end{equation}
となることである．
\end{proposition}
\begin{proof}

各座標の鎖を同時に動かすことにより $V_u(B)=\prod_{i\in I}V_u(B_i)$ となる．従って補題\ref{lem:soft-weight}より\eqref{eq:soft-ratio}の比は各座標の比の積である．分母は中心を含む集合の分数パッキング数なので $1$ 以上であり，各比は $0$ 以上 $1$ 以下である．また，補題\ref{lem:soft-full-balls}で両中心を $B_i$，両半径を $u>t$ とすると
\begin{equation}\label{eq:soft-relative}
 \lim_{e\downarrow0}
 \frac{\pack(V_u(B_i))}{\pack(\CompactHyperspace(N_u(B_i)))}=1
\end{equation}
を得る．

まず $N_t(B)\subseteq N_t(A)$ と仮定し，$s>t$ を任意に取る．各 $i\in I$ について
\[
 \bigcap_{j\in\Nzero}N_{t+2^{-j}}(B_i)=N_t(B_i)
 \subseteq\{z\in Y_i\mid\delta_{n,i}(z,A_i)<s\}
\]
である．左辺はコンパクト集合の減少交差で，右辺は開集合である．従ってある $u_i>t$ について $N_{u_i}(B_i)\subseteq N_s(A_i)$ となる．$u=\min_{i\in I}u_i$ とすれば $u>t$ で，全ての座標でこの包含が成り立つ．各座標で\eqref{eq:soft-full-balls}の比を\eqref{eq:soft-relative}の比で割れば，\eqref{eq:soft-ratio}を得る．

逆に $N_t(B)\not\subseteq N_t(A)$ と仮定する．ある $i\in I$，$z\in Y_i$ および $s>t$ に対して
\[
 \delta_{n,i}(z,B_i)\le t<s<\delta_{n,i}(z,A_i)
\]
が成り立つ．この $s$ を固定し，任意の $u>t$ に対して $L=N_u(B_i)$，$D=L\cap N_s(A_i)$ とおく．$L\setminus D$ は $z$ の開近傍を含む．$Y_i$ は一点集合ではなく連結なので，この近傍に無限個の点を含む閉球を取れる．$V_u(B_i)\cap V_s(A_i)\subseteq\CompactHyperspace(D)$ であるから，\eqref{eq:soft-loss}と\eqref{eq:soft-relative}より
\[
 0\le\frac{\pack(V_u(B_i)\cap V_s(A_i))}{\pack(V_u(B_i))}
 \le\frac{\pack(\CompactHyperspace(D))}{\pack(\CompactHyperspace(L))}
    \frac{\pack(\CompactHyperspace(L))}{\pack(V_u(B_i))}
 \longrightarrow0
\]
である．他の座標の比は $1$ 以下なので，この $s$ についてはどの $u>t$ に対しても\eqref{eq:soft-ratio}は成り立たない．\end{proof}

\begin{corollary}\label{cor:soft-rectangle}

$A\in M$ とする．\eqref{eq:soft-ratio}を満たす $u>t$ が各 $s>t$ に対して存在するような $B\in M$ の全体を $\BallTest_t(A)$ とおく．このとき
\begin{equation}\label{eq:soft-rectangle}
 \prod_{i\in I}\CompactHyperspace(N_t(A_i))
 =\bigcup_{B\in\BallTest_t(A)}V_t(B)
\end{equation}
が成り立つ．特に右辺は $\MetricSpace{M}{h}$ と $A,n,t$ だけから定まる．
\end{corollary}
\begin{proof}

命題\ref{prop:soft-overlap}より，$B\in\BallTest_t(A)$ となるための必要十分条件は $N_t(B)\subseteq N_t(A)$ である．右辺から左辺への包含は補題\ref{lem:soft-steps}による．左辺の $C$ に対して $B_i=A_i\cap N_t(C_i)$ と取る．各 $z\in C_i$ に対して $\delta_{n,i}(z,a)\le t$ となる $a\in A_i$ があり，その $a$ は $B_i$ に属する．従って $B_i$ は非空で $C_i\subseteq N_t(B_i)$ である．定義から $B_i\subseteq N_t(C_i)$ でもあるから，補題\ref{lem:soft-steps}より $C\in V_t(B)$ となる．また $B_i\subseteq A_i$ より $N_t(B_i)\subseteq N_t(A_i)$ である．右辺で用いる最小歩幅も分数パッキング数も $M$ の距離から定まる．\end{proof}
\section{孤立点のない空間の復元}\label{sec:soft-connected}

本節では，孤立点がない場合に単点集合を識別する．そのために，無限コンパクト距離空間の冪空間が二つ以上の非自明な冪空間の最大積に分解できないことを示す．非空コンパクト距離空間 $\MetricSpace{X}{d}$，空でない有限集合 $I$ および非空コンパクト距離空間の族 $\{\MetricSpace{Y_i}{\rho_i}\}_{i\in I}$ を取る．第\ref{sec:soft-overlap}節と同様に
\[
 \MetricSpace{M}{h}=\IndexedMaxProduct_{i\in I}\Kmetric{Y_i}{\rho_i}
\]
とおく．第\ref{subsec:soft-indecomposable}小節の終わりまで，等長同型写像 $G\colon\Kmetric{X}{d}\to\MetricSpace{M}{h}$ を固定する．ここでは各空間の連結性を仮定しない．

\subsection{部分冪空間の縮小と拡大}\label{subsec:soft-restriction}

連結な場合には，指定した点を各座標に残しながら，$G$ で対応する部分冪空間を小さくできる．一方，対応する部分集合を同じ半径の閉近傍に広げるときには連結性を必要としない．

\begin{lemma}\label{lem:soft-shrink}

もしも $\MetricSpace{X}{d}$ と全ての $\MetricSpace{Y_i}{\rho_i}$ が連結であり，$M$ が二点以上を含むならば，任意の $(x_i)_{i\in I}\in\prod_{i\in I} Y_i$ に対し，非空コンパクト集合 $H\subseteq X$ と $x_i\in H_i\subseteq Y_i$ なるコンパクト集合 $H_i$ が存在し，
\[
 G(\CompactHyperspace(H))=\prod_{i\in I}\CompactHyperspace(H_i)
\]
が成り立ち，少なくとも一つの $H_i$ は $Y_i$ の真部分集合である．
\end{lemma}
\begin{proof}

$G$ は各歩数の最小歩幅を保つので，補題\ref{lem:soft-window}により両側で共通に\eqref{eq:soft-window}を満たす $n,t$ を取れる．各 $i\in I$ で
\[
 H_i=\bigcap_{z\in N_t(\{x_i\})}N_t(\{z\})
\]
と定める．対称性より $x_i\in H_i$ で，$z=x_i$ の項から $H_i\subseteq N_t(\{x_i\})$ である．従って $v,w\in H_i$ に対し，交わりの中で $z=v$ と取れば $w\in N_t(\{v\})$，すなわち $\delta_{n,i}(v,w)\le t$ を得る．ところが\eqref{eq:soft-max-step}と $a_n>t$ より，ある $i\in I$ について $\delta_{n,i}(v,w)>t$ となる $v,w\in Y_i$ が存在する．従ってこの $i$ で $H_i\subsetneq Y_i$ である．

次に，これらの $H_i$ に対応する $H$ を求める．$\Lambda=\prod_{i\in I} N_t(\{x_i\})$ とし，$z=(z_i)_{i\in I}\in\Lambda$ に対し $A_z=G^{-1}((\{z_i\})_{i\in I})$ とおく．$G$ は最小歩幅と分数パッキング数を保つので，系\ref{cor:soft-rectangle}の\eqref{eq:soft-rectangle}を両側に適用すると
\[
 G(\CompactHyperspace(N_t(A_z)))
 =\prod_{i\in I}\CompactHyperspace(N_t(\{z_i\}))
\]
となる．$H=\bigcap_{z\in\Lambda}N_t(A_z)$ とおけば，$G$ の単射性より
\[
 \begin{aligned}
 G(\CompactHyperspace(H))
 &=\bigcap_{z\in\Lambda}G(\CompactHyperspace(N_t(A_z)))\\
 &=\bigcap_{z\in\Lambda}\prod_{i\in I}\CompactHyperspace(N_t(\{z_i\}))
 =\prod_{i\in I}\CompactHyperspace(H_i)
 \end{aligned}
\]
を得る．最後の等号では，各座標 $z_i$ が $N_t(\{x_i\})$ 全体を動くことを用いた．右辺は $(\{x_i\})_{i\in I}$ を含むので $H$ は非空である．また，$H,H_i$ はいずれもコンパクト集合の共通部分なのでコンパクトである．\end{proof}

\begin{lemma}\label{lem:soft-thicken}

$E\in\CompactHyperspace(X)$ と各 $i\in I$ に対する $E_i\in\CompactHyperspace(Y_i)$ を取る．もしも $G(\CompactHyperspace(E))=\prod_{i\in I}\CompactHyperspace(E_i)$ ならば，全ての $b>0$ に対して $G(\CompactHyperspace(E^b))=\prod_{i\in I}\CompactHyperspace(E_i^b)$ が成り立つ．
\end{lemma}
\begin{proof}

Mikhailov の距離公式\eqref{eq:soft-point-to-hyp}より，$\CompactHyperspace(E)$ の閉 $b$ 近傍は $\CompactHyperspace(E^b)$ である．一方，$A=(A_i)_{i\in I}\in M$ に対し，各座標で $A_i$ に最も近い $B_i\in\CompactHyperspace(E_i)$ を同時に選べるので，
\[
 \min_{B\in\prod_{i\in I}\CompactHyperspace(E_i)}h(A,B)
 =\max_{i\in I}\min_{B_i\in\CompactHyperspace(E_i)}\HausdorffDistance{\rho_i}(A_i,B_i)
\]
である．各座標に\eqref{eq:soft-point-to-hyp}を適用すると，右辺が $b$ 以下になるための必要十分条件は全ての $i\in I$ で $A_i\subseteq E_i^b$ となることである．$G$ は等長同型写像であるから，$\CompactHyperspace(E)$ の閉 $b$ 近傍の像は $\prod_{i\in I}\CompactHyperspace(E_i^b)$ である．\end{proof}

\begin{lemma}\label{lem:soft-radii}

$E\in\CompactHyperspace(X)$ とする．もしも $\MetricSpace{X}{d}$ に孤立点がなければ，高々可算個の $b>0$ を除き $\MetricSpace{E^b}{d}$ にも孤立点はない．
\end{lemma}
\begin{proof}

$E^b$ の孤立点 $p$ があれば，$d(p,E)<b$ では $p$ が $X$ の孤立点となるので $d(p,E)=b$ である．$\MetricSpace{X}{d}$ はコンパクト距離空間なので可算開基を持つ．その一つを固定し，開基の元 $O$ で $O\cap E^b=\{p\}$ となるものを取ると $b=\inf_{z\in O}d(z,E)$ となる．従ってそのような $b$ は高々可算個である．\end{proof}

\subsection{最大積への分解の排除}\label{subsec:soft-indecomposable}

まず，孤立点がなく因子が二つ以上あれば，成分の重みから連結性が従うことを示す．次に重みの重複度を調べ，孤立点がある場合を含めて最大積への分解を排除する．

\begin{lemma}\label{lem:soft-product-connected}

$\Card(I)\ge2$ とする．もしも $\MetricSpace{X}{d}$ と全ての $\MetricSpace{Y_i}{\rho_i}$ に孤立点がなければ，これらの空間は全て連結である．
\end{lemma}
\begin{proof}

背理法で示す．ある $\MetricSpace{Y_i}{\rho_i}$ が非連結であると仮定する．補題\ref{lem:soft-chain}よりその $r$ 成分が二個以上となる $r>0$ がある．最大積の $r$ 成分は各座標の $r$ 成分の積である．実際，各座標の鎖の歩数を停止によって揃えればよい．従って補題\ref{lem:soft-support}と $G$ の等長性より $\MetricSpace{X}{d}$ の $r$ 成分も二個以上ある．補題\ref{lem:soft-positive}により $X$ と各 $Y_i$ のどの $r$ 成分についてもその冪空間の重みが正となる $0<e<r$ を取る．

$\CompactHyperspace(X)$ の $r$ 成分の重みは，\eqref{eq:soft-sum}により，正の数 $\wgt(\CompactHyperspace(C))$（$C\in\chains{r}(X)$）の空でない部分和である．従って最大値とそれに次ぐ相異なる値との差は，最小の項を一つ除いたときの減少量，すなわち最小値に等しい．一方，各 $i\in I$ に対して $m_i=\min_{C\in\chains{r}(Y_i)}\wgt(\CompactHyperspace(C))$ とおく．最大積の $r$ 成分の重みの最小値は，補題\ref{lem:soft-weight}より $\sum_{i\in I}m_i$ である．$r$ 成分が二個以上ある座標 $i$ を一つ取る．この座標だけで最小の項を一つ除けば，最大値からの減少量は $m_i$ である．ところが $\Card(I)\ge2$ より $m_i<\sum_{j\in I}m_j$ である．これは $G$ が成分の重みを保つことに反する．従って全ての $\MetricSpace{Y_i}{\rho_i}$ は連結である．任意の $r>0$ について $M$ の $r$ 成分は一つなので，補題\ref{lem:soft-support}と補題\ref{lem:soft-chain}より $\MetricSpace{X}{d}$ も連結である．\end{proof}

\begin{proposition}[最大積の排除]\label{prop:soft-no-product}

もしも $X$ が無限で，全ての $Y_i$ が二点以上を含むならば，$\Card(I)=1$ である．
\end{proposition}
\begin{proof}

背理法で示す．$\Card(I)\ge2$ と仮定する．まず，どの空間にも孤立点がないことを示す．$r>0$ に対し，$X,Y_i$ の一点からなる $r$ 成分の個数をそれぞれ $z,z_i$ とする．$X$ は無限で $r$ 成分は有限個なので，少なくとも一つの $r$ 成分は無限である．補題\ref{lem:soft-extreme-counts}より，十分小さい $e>0$ に対して $\CompactHyperspace(X)$ で最大の重みを持つ $r$ 成分の個数は $2^z$ である．

もしもある $Y_i$ が有限ならば，その最小正距離より小さい $r$ を選ぶ．このとき $\CompactHyperspace(Y_i)$ の $r$ 成分は全て一点集合であり，その個数は $2^{\Card(Y_i)}-1$ である．最大積で重みが最大となるには各座標で重みが最大となればよく，第 $i$ 座標では全ての選択が可能である．従って $2^z$ は $1$ より大きい奇数 $2^{\Card(Y_i)}-1$ の倍数となり，矛盾する．

\Needspace{3\baselineskip}

従って全ての $Y_i$ は無限である．改めて $r>0$ を任意に取り，補題\ref{lem:soft-extreme-counts}を $X$ と全ての $Y_i$ に共通の $e$ で適用する．最大積の成分の重みは各座標の重みの和なので，最大値を与える成分の個数は $2^z=\prod_{i\in I}2^{z_i}$ である．重みが零となる場合も同様に数えると，
\[
 z=\sum_{i\in I} z_i,\qquad 2^z-1=\prod_{i\in I}(2^{z_i}-1)
\]
を得る．もしも $z>0$ ならば，第二の等式の左辺は，各因子の一点成分を合わせた $z$ 個から一つ以上を選ぶ場合の数である．右辺は各因子から一つ以上を選ぶ場合だけを数える．一点成分を一つだけ選ぶ場合は右辺に含まれず，矛盾する．従って $z=0$ であり，全ての $r>0$ について一点成分は存在しない．孤立点は十分小さい $r$ に対して一点成分をなすので，どの空間にも孤立点はない．

次に，$G(\CompactHyperspace(E))=\prod_{i\in I}\CompactHyperspace(E_i)$ を満たす任意の $E\in\CompactHyperspace(X)$，$E_i\in\CompactHyperspace(Y_i)$ が全て連結であることを示す．$E$ および全ての $E_i$ について補題\ref{lem:soft-radii}の高々可算個の例外を避け，$0<b_j<2^{-j}$ かつ $b_{j+1}<b_j$ となる列 $\{b_j\}_{j\in\Nzero}$ を取る．補題\ref{lem:soft-thicken}より制限写像
\[
 \RestrictionTo{G}{\CompactHyperspace(E^{b_j})}\colon
 \CompactHyperspace(E^{b_j})\to\prod_{i\in I}\CompactHyperspace(E_i^{b_j})
\]
は等長同型写像である．$E^{b_j}$ および全ての $E_i^{b_j}$ に孤立点がないので，補題\ref{lem:soft-product-connected}よりこれらは全て連結である．従って
\[
 E=\bigcap_{j\in\Nzero}E^{b_j},\qquad E_i=\bigcap_{j\in\Nzero}E_i^{b_j}\quad(i\in I)
\]
はそれぞれ連結コンパクト集合の減少交差であり，連結である．

$x=(x_i)_{i\in I}\in\prod_{i\in I} Y_i$ を固定し，$G(\CompactHyperspace(E))=\prod_{i\in I}\CompactHyperspace(E_i)$ を満たす組のうち，全ての $i\in I$ について $x_i\in E_i$ となるものの全体を $\Lambda_x$ とする．この族はもとの空間の組を含む．$\alpha\in\Lambda_x$ を $\alpha=(E_\alpha,(E_{\alpha,i})_{i\in I})$ と書く．$\Lambda_x$ には各集合の包含による順序を入れる．$G$ の全単射性より
\[
 G\left(\CompactHyperspace\left(\bigcap_{\alpha\in\Lambda_x}E_\alpha\right)\right)
 =\prod_{i\in I}\CompactHyperspace\left(\bigcap_{\alpha\in\Lambda_x}E_{\alpha,i}\right)
\]
が成り立つ．右辺に $(\{x_i\})_{i\in I}$ が残るので，得られる組は $\Lambda_x$ の最小元である．もしも右辺が二点以上を含めば，最小元も上で扱った組の一つであり，各集合は連結なので，この組への制限に補題\ref{lem:soft-shrink}を適用できる．各 $x_i$ を残したまま，少なくとも一つの交わりを真に小さくでき，最小性に反する．従って右辺は一点である．左辺でも $\bigcap_{\alpha\in\Lambda_x}E_\alpha$ は一点であり，その点を $f(x)$ と書く．

もとの空間の最大積を $\MetricSpace{Y}{\rho}=\IndexedMaxProduct_{i\in I}\MetricSpace{Y_i}{\rho_i}$ とおく．各 $x\in Y$ について $G(\{f(x)\})=(\{x_i\})_{i\in I}$ なので，任意の $x,y\in Y$ に対し
\[
 d(f(x),f(y))
 =h\bigl((\{x_i\})_{i\in I},(\{y_i\})_{i\in I}\bigr)
 =\max_{i\in I}\rho_i(x_i,y_i)=\rho(x,y)
\]
となる．従って $f$ は $\MetricSpace{Y}{\rho}$ から $\MetricSpace{X}{d}$ への等長埋め込みである．

写像 $J\colon\MetricSpace{M}{h}\to\Kmetric{Y}{\rho}$ を $J((A_i)_{i\in I})=\prod_{i\in I} A_i$ と定める．$p=(p_i)_{i\in I}\in Y$ に対し，各座標で最近点を取れば
\[
 \rho\left(p,\prod_{i\in I}A_i\right)=\max_{i\in I}\rho_i(p_i,A_i)
\]
となる．二つの直積集合について両方向にこの式を使えば，$J$ は等長埋め込みである．また $f$ は点間の距離を保つので，$A\mapsto f(A)$ は Hausdorff 距離を保つ．従って
\[
 T\colon\Kmetric{Y}{\rho}\to\MetricSpace{M}{h},\qquad T(A)=G(f(A))
\]
は等長埋め込みである．$T\circ J$ はコンパクト距離空間 $\MetricSpace{M}{h}$ の等長自己埋め込みなので，Freudenthal--Hurewicz の補題\ref{lem:soft-self}より全射である．任意の $B\in\CompactHyperspace(Y)$ に対し $T(J(A))=T(B)$ となる $A\in M$ があり，$T$ の単射性から $J(A)=B$ となる．

一方，異なる二つの座標で値の異なる二点 $p,q\in Y$ を取る．$p,q$ を含む直積集合は，その二座標の一方だけを $p$ の値から $q$ の値に取り替えた点も含む．従って $\{p,q\}$ は $J$ の像に属さず，矛盾する．\end{proof}

\subsection{単点集合の識別}\label{subsec:soft-perfect}

ここからは定理\ref{thm:soft-recover}の非空コンパクト距離空間 $\MetricSpace{X}{d}$，$\MetricSpace{Y}{\rho}$ と等長同型写像 $F\colon\Kmetric{X}{d}\to\Kmetric{Y}{\rho}$ を取る．この小節では $X$ に孤立点がないと仮定する．$y\in Y$ を固定し，$y\in L$ を満たす印 $(E,L)\in\SubspacePairs{F}$ のうち最小のものを求める．

\begin{theorem}[孤立点のない場合]\label{thm:soft-perfect}

もしも $\MetricSpace{X}{d}$ に孤立点がなければ，$F$ は単点集合全体を単点集合全体に写す．
\end{theorem}
\begin{proof}

無限集合は有限部分集合で近似でき，有限集合には近い別の点を付加できるので $\Kmetric{X}{d}$ に孤立点はない．もしも $Y$ に孤立点があればその単点集合は冪空間の孤立点となるので，$\MetricSpace{Y}{\rho}$ にも孤立点はない．$y\in Y$ を固定し，$\Lambda_y=\{(E,L)\in\SubspacePairs{F}\mid y\in L\}$ とおく．この族には両座標の包含による順序を入れる．$(X,Y)\in\Lambda_y$ である．
\[
 E_0=\bigcap_{(E,L)\in\Lambda_y}E,\qquad
 L_0=\bigcap_{(E,L)\in\Lambda_y}L
\]
とすれば，$F$ の全単射性から
\[
 F(\CompactHyperspace(E_0))=\bigcap_{(E,L)\in\Lambda_y}F(\CompactHyperspace(E))
 =\bigcap_{(E,L)\in\Lambda_y}\CompactHyperspace(L)=\CompactHyperspace(L_0)
\]
が成り立つ．従って $(E_0,L_0)$ は $\Lambda_y$ の最小元である．

背理法で $L_0$ が連結であることを示す．$L_0$ は非連結であると仮定する．$L_0$ を互いに素な二つの空でない開閉集合 $L_1,L_2$ に分け，$y\in L_1$ とする．両者の距離を $\tau>0$ とする．補題\ref{lem:soft-radii}により $0<b<\tau/4$ で $\MetricSpace{E_0^b}{d}$ と $\MetricSpace{L_0^b}{\rho}$ がともに孤立点を持たないものを選ぶ．$L_1^b$ と $L_2^b$ は少なくとも $\tau-2b>\tau/3$ だけ離れている．従って $L_0^b$ で $y$ の属する $\tau/3$ 成分 $D$ は $L_1^b$ に含まれ，$L_2$ と交わらない．補題\ref{lem:soft-thicken}より $F(\CompactHyperspace(E_0^b))=\CompactHyperspace(L_0^b)$ である．補題\ref{lem:soft-support}より $\CompactHyperspace(D)$ の逆像は $\CompactHyperspace(E_0^b)$ の一つの $\tau/3$ 成分である．この成分の支持を $S$ とし，$r=\tau/3$ とおく．補題\ref{lem:soft-product}より，$F^{-1}$ の制限は距離を $r$ で切ると
\[
 \Kmetric{D}{\capped{\rho}{r}}\to
 \IndexedMaxProduct_{C\in S}\Kmetric{C}{\capped{d}{r}},\qquad
 H\longmapsto(F^{-1}(H)\cap C)_{C\in S}
\]
という最大積への等長同型写像を誘導する．$D$ および各 $C\in S$ は，孤立点のない空間の空でない開集合なので無限である．従って命題\ref{prop:soft-no-product}より $S$ は一つの成分 $C$ だけからなる．従って $F(\CompactHyperspace(C))=\CompactHyperspace(D)$ である．$F$ は単射なので
\[
 F(\CompactHyperspace(E_0\cap C))
 =F(\CompactHyperspace(E_0))\cap F(\CompactHyperspace(C))
 =\CompactHyperspace(L_0\cap D)
\]
を得る．$y\in L_0\cap D$ より $(E_0\cap C,L_0\cap D)\in\Lambda_y$ となり，$L_0\cap D\subsetneq L_0$ は最小性に反する．

従って $L_0$ は連結である．任意の $r>0$ について $\CompactHyperspace(L_0)$ の $r$ 成分は一つなので，これに等長な $\CompactHyperspace(E_0)$ も同様である．補題\ref{lem:soft-support}と補題\ref{lem:soft-chain}より $E_0$ も連結である．もしも $L_0$ が二点以上を含めば，$F$ の $\CompactHyperspace(E_0)$ への制限に補題\ref{lem:soft-shrink}を一因子の場合で適用すると，$y$ を残したまま $L_0$ を真に小さくでき，最小性に反する．よって $L_0=\{y\}$ である．従って $\{y\}$ の逆像は単点集合である．$F^{-1}$ にも同じ議論を適用すれば各単点集合の像も単点集合となる．\end{proof}
\section{単点集合を中心とする閉球の復元}\label{sec:soft-balls}

以下では孤立点を許す．この場合には $F(\{x\})$ が二点以上を含むことがある．本節では，半径 $t$ が十分大きければ，任意の $x\in X$ と $y\in F(\{x\})$ に対して $F(\uball{t}(\{x\}))=\uball{t}(\{y\})$ となることを示す（命題\ref{prop:soft-balls}）．

\subsection{閉球に交わる連鎖成分の重み}\label{subsec:soft-multiplicity}

冪空間の閉球に交わる連鎖成分を，その重みに従って数える．特に，重みが零となる成分と重みが最大となる成分の個数を比較する．

\begin{definition}\label{def:soft-multiplicity}

$r>0$，$0<e<r$ とし，冪空間の閉球 $U$ に交わる $r$ 成分全体を $\hitcomponents(U)$ とする．
\[
 \sumweights(U,\theta)=\sum_{P_0\in\hitcomponents(U)}\exp(\theta\wgt(P_0))\qquad(\theta\in\R)
\]
とおく．$M=\max_{P_0\in\hitcomponents(U)}\wgt(P_0)$ とし，重み零と最大重みの\emph{重複度}をそれぞれ
\[
 \begin{aligned}
 \ell&=\Card\{P_0\in\hitcomponents(U)\mid\wgt(P_0)=0\},\\
 h&=\Card\{P_0\in\hitcomponents(U)\mid\wgt(P_0)=M\}
 \end{aligned}
\]
と定める．
\end{definition}

\begin{lemma}\label{lem:soft-counts}

三つの個数 $\Card(\hitcomponents(U)),\ell,h$ は函数 $\theta\mapsto \sumweights(U,\theta)$ から定まる．
\end{lemma}
\begin{proof}

補題\ref{lem:soft-partition}より和は有限である．$\theta=0$ で各項が $1$ となるので $\sumweights(U,0)=\Card(\hitcomponents(U))$ である．$\theta\to-\infty$ とすると，正の重みに対応する項のみが零に収束するから $\ell=\lim_{\theta\to-\infty}\sumweights(U,\theta)$ となる．一方，$\theta>0$ に対して
\[
 \exp(\theta M)\le\sumweights(U,\theta)
 \le\Card(\hitcomponents(U))\exp(\theta M)
\]
なので，$M=\lim_{\theta\to+\infty}\theta^{-1}\log\sumweights(U,\theta)$ である．さらに $\exp(-\theta M)$ を掛けた和では，$\theta\to+\infty$ のとき最大重みを持つ項だけが残る．よって $h=\lim_{\theta\to+\infty}\exp(-\theta M)\sumweights(U,\theta)$ となる．\end{proof}

\begin{lemma}\label{lem:soft-hit}

$A\in\CompactHyperspace(X)$，$t\ge0$，$r>0$ とする．$A^t$ に交わる $\MetricSpace{X}{d}$ の $r$ 成分の空でない部分族 $S$ を取る．$P_S$ が $\uball{t}(A)$ に交わるための必要十分条件は
\[
 A\subseteq\left(\bigcup_{C\in S} C\right)^t
\]
である．
\end{lemma}
\begin{proof}

$B\in P_S\cap\uball{t}(A)$ とすれば，$A\subseteq B^t\subseteq(\bigcup_{C\in S}C)^t$ である．逆に，$A\subseteq(\bigcup_{C\in S}C)^t$ を仮定し，$B=A^t\cap\bigcup_{C\in S}C$ とおく．$S$ の各成分は $A^t$ と交わるから $\ChainSupport{B}{r}{d}=S$ である．各 $a\in A$ は $\bigcup_{C\in S}C$ に距離 $t$ 以下の点を持ち，その点は $B$ に属する．従って $A\subseteq B^t$ であり，$B\subseteq A^t$ と合わせて $B\in\uball{t}(A)$ を得る．\end{proof}

\begin{corollary}\label{cor:soft-difference}

$t\ge0$，$r>0$ とする．もしも $x\in X$ が非孤立点ならば，$U=\uball{t}(\{x\})$ について十分小さい全ての $e>0$ で $h-\ell=1$ が成り立つ．
\end{corollary}
\begin{proof}

補題\ref{lem:soft-hit}より，$\yoclosedball{x}{t}{d}$ と交わる $r$ 成分の全ての空でない部分族が，$U$ の元の支持として現れる．$x$ を含む成分は $x$ の開近傍なので二点以上を含む．従って補題\ref{lem:soft-extreme-counts}より $h-\ell=1$ を得る．\end{proof}

\subsection{連結成分の冪空間の像}\label{subsec:soft-components}

二点以上を含む連結成分 $C$ に対し，$F(\CompactHyperspace(C))$ の全ての元に共通する孤立点が有限個であることを示したい．そのために，まず一つの非孤立点 $x$ に着目し，$F(\{x\})$ に含まれる一点成分が他の点の位置をどのように制限するかを調べる．

\begin{lemma}\label{lem:soft-forced}

$x\in X$ を非孤立点とし，$A=F(\{x\})$ とおく．$r>0$，$t>0$ とし，$A^t$ と交わる $Y$ の $r$ 成分のうち二点以上を含むものの和集合を $V$ とする．もしも $p\in A\cap V^t$ かつ $C_r(p)=\{p\}$ ならば，
\[
 A\cap V\subseteq\yoclosedball{p}{t}{\rho}
\]
が成り立つ．
\end{lemma}
\begin{proof}

$A\cap V\ne\EmptySet$ としてよい．$A^t$ と交わる一点成分の和集合を $I$ とする．補題\ref{lem:soft-positive}と系\ref{cor:soft-difference}がともに成り立つよう $0<e<r$ を十分小さく選ぶ．$F$ は $\uball{t}(\{x\})$ を $\uball{t}(A)$ に写し，$r$ 成分の重みを保つ．従って補題\ref{lem:soft-counts}と系\ref{cor:soft-difference}より，$\uball{t}(A)$ に対しても $h-\ell=1$ となる．

$A\subseteq V\cup I$ なので，補題\ref{lem:soft-hit}より $A^t$ と交わる全成分を支持とする元が球に属する．\eqref{eq:soft-sum}より，最大重みを得るには $V$ の全成分を選ぶ必要があり，重み零を得るには一点成分だけを選ぶ必要がある．従って再び補題\ref{lem:soft-hit}より
\[
 h=\Card\{J\subseteq I\mid A\subseteq(V\cup J)^t\},\qquad
 \ell=\Card\{J\subseteq I\mid A\subseteq J^t\}
\]
となる．第二の族は第一の族に含まれ，第一の族に属して第二の族に属さない集合は一つだけである．

$J_0=A\setminus V^t$ とおく．$J_0\subseteq I$ であり，$A\subseteq(V\cup J_0)^t$ である．一方，$J_0$ のどの点も $V$ から距離 $t$ より遠く，$A\cap V$ は空でないので，$A\not\subseteq J_0^t$ である．従って第一の族にのみ属する元は $J_0$ である．仮定より $p\in I\setminus J_0$ だから，$J_0\cup\{p\}$ は第一の族に属し，$J_0$ と異なる．よって $A\subseteq(J_0\cup\{p\})^t$ となる．$J_0^t\cap V=\EmptySet$ なので，$A\cap V\subseteq\yoclosedball{p}{t}{\rho}$ を得る．\end{proof}

\begin{proposition}\label{prop:soft-tail}

$C$ を $\MetricSpace{X}{d}$ の二点以上を含む連結成分とする．このとき $\MetricSpace{Y}{\rho}$ の二点以上を含む連結成分 $D$ と，$D$ の外の孤立点からなる有限集合 $T$ が存在して
\[
 F(\CompactHyperspace(C))=\{H\cup T\mid H\in\CompactHyperspace(D)\}
\]
が成り立つ．
\end{proposition}
\begin{proof}

$r$ を $\dyadic=\{2^{-n}\mid n\in\Nzero\}$ の元とし，$C$ を含む $r$ 成分を $C_r$ とする．$C_r$ は無限である．補題\ref{lem:soft-support}より $F(\CompactHyperspace(C_r))$ は一つの $r$ 成分である．距離を $r$ で切り，補題\ref{lem:soft-product}と命題\ref{prop:soft-no-product}を一点因子を除いた積に適用する．像は無限なので，その支持には非一点成分がちょうど一つあり，それは無限である．これを $D_r$ とし，残る一点成分の和を $T_r$ とすれば
\[
 F(\CompactHyperspace(C_r))=\{H\cup T_r\mid H\in\CompactHyperspace(D_r)\}
\]
となる．各 $T_r$ の点は $Y$ の孤立点である．

$s,r\in\dyadic$，$s<r$ とする．$C_s\subseteq C_r$ なので右辺の族も包含関係を満たす．その全ての元の共通部分は，$D_r$ が二点以上を含むことから $T_r$ であり，和集合は $D_r\cup T_r$ である．従って
\[
 T_r\subseteq T_s,\qquad D_s\cup T_s\subseteq D_r\cup T_r
\]
となる．$D_s$ は一つの $r$ 成分に含まれ，無限であるから $T_r$ のどの一点成分にも含まれない．よって $D_s\subseteq D_r$ かつ $T_s\setminus T_r\subseteq D_r$ である．

$D=\bigcap_{r\in\dyadic} D_r$，$T=\bigcup_{r\in\dyadic} T_r$ とおく．コンパクト性より $D$ は非空であり，補題\ref{lem:soft-chain}より連結成分である．各 $r$ で $T\setminus T_r\subseteq D_r$ かつ $T_r$ は有限だから，$T$ の集積点は全て $D$ に属する．特に $D\cup T$ はコンパクトである．$D\cap T=\EmptySet$ であり，
\begin{equation}\label{eq:soft-tail}
 F(\CompactHyperspace(C))=\{H\in\CompactHyperspace(D\cup T)\mid T\subseteq H,\ H\cap D\ne\EmptySet\}
\end{equation}
が成り立つ．実際，補題\ref{lem:soft-chain}と $F$ の全単射性より
\[
 F(\CompactHyperspace(C))=\bigcap_{r\in\dyadic}F(\CompactHyperspace(C_r))
\]
である．各段階の像に属する $H$ は $T$ を含み，$T$ の外の点は全ての $D_r$ に属する．また $H\cap D_r$ の減少交差は非空である．逆向きは $T\setminus T_r\subseteq D_r$ から従う．

背理法で $T$ の有限性を示す．$T$ が無限であると仮定する．$Y$ はコンパクトなので，$T$ の相異なる点からなる収束列 $\{s_j\}_{j\in\Nzero}$ を取れる．その極限を $z$ とすれば $z\in D$ である．この列を固定し，任意の $x\in C$ に対して $A=F(\{x\})$ とおく．\eqref{eq:soft-tail}より $T\subseteq A$ かつ $A\cap D\ne\EmptySet$ である．

各 $j\in\Nzero$ で，$s_j\in T_r$ となる $r\in\dyadic$ を取り，$t=\rho(s_j,z)>0$ とおく．$D_r$ は $A$ と交わる無限の $r$ 成分であるから，補題\ref{lem:soft-forced}の $V$ は $D_r$ を含む．$s_j$ は一点成分をなし，$z\in D\subseteq V$ なので $s_j\in V^t$ である．$x$ は非孤立点であるから，同補題を $p=s_j$ に適用すると
\[
 A\cap D\subseteq A\cap V\subseteq\yoclosedball{s_j}{\rho(s_j,z)}{\rho}
\]
を得る．よって任意の $w\in A\cap D$ に対して $\rho(w,z)\le2\rho(s_j,z)\to0$ である．従って $A\cap D=\{z\}$ となる．\eqref{eq:soft-tail}より，全ての $x\in C$ に対して $F(\{x\})=T\cup\{z\}$ となり，$F$ の単射性に反する．

これで $T$ は有限である．もしも $D$ が一点ならば\eqref{eq:soft-tail}の右辺も一点となるので，$D$ は二点以上を含む．\eqref{eq:soft-tail}で $H$ を $(H\cap D)\cup T$ と書けば結論を得る．\end{proof}

\begin{corollary}\label{cor:soft-tail-map}

命題\ref{prop:soft-tail}の $C,D,T$ を取る．ある $b>0$ に対し，$\Phi(H)=F(H)\setminus T$ は単点集合全体を単点集合全体に写す等長同型写像
\[
 \Phi\colon\Kmetric{C}{\capped{d}{b}}\to\Kmetric{D}{\capped{\rho}{b}}
\]
となる．
\end{corollary}
\begin{proof}

$T=\EmptySet$ のときは任意の $b>0$ を取る．$T\ne\EmptySet$ のときは，互いに素な二つのコンパクト集合 $T,D$ の距離より小さい $b>0$ を取る．命題\ref{prop:soft-tail}より $\Phi$ は全単射であり，$B,L\in\CompactHyperspace(D)$ に対して
\[
 \min\{\HausdorffDistance{\rho}(B\cup T,L\cup T),b\}
 =\min\{\HausdorffDistance{\rho}(B,L),b\}
\]
が成り立つ．実際，$D$ の点から $b$ 未満の距離に $T$ の点はなく，$T$ は両集合に共通である．従って両側の距離を $b$ で切ると $\Phi$ は等長同型写像となる．切断しても連結性は変わらず，二点以上を含む連結空間に孤立点はないので，定理\ref{thm:soft-perfect}を適用できる．\end{proof}

\begin{lemma}\label{lem:soft-slice}

$E\in\CompactHyperspace(X)$ とし，$U=F(\CompactHyperspace(E))$ とおく．$D$ を $\MetricSpace{Y}{\rho}$ の連結成分とし，$H\in U\cap\CompactHyperspace(D)$，$w\in D$ とする．もしも $U$ が有限個の集合の和集合を取る操作で閉じ，$H\cup\{w\}\in U$ ならば $\{w\}\in U$ である．
\end{lemma}
\begin{proof}

$D$ が一点なら結論は明らかである．それ以外の場合，命題\ref{prop:soft-tail}と系\ref{cor:soft-tail-map}を $F^{-1}$ と $D$ に適用し，像側の成分を $C$，固定集合を $T$ とする．$F^{-1}(H)\subseteq E$ より $T\subseteq E$ である．従って $\Phi(B)=F^{-1}(B)\setminus T$ とおけば
\[
 \Phi(U\cap\CompactHyperspace(D))=\CompactHyperspace(C\cap E)
\]
が成り立つ．実際，$B\in\CompactHyperspace(D)$ について $F^{-1}(B)\subseteq E$ となることと $\Phi(B)\subseteq C\cap E$ となることは同値である．

\Needspace{5\baselineskip}

$\Phi(\{y\})=\{\phi(y)\}$ として等長同型写像 $\phi\colon\MetricSpace{D}{\capped{\rho}{b}}\to\MetricSpace{C}{\capped{d}{b}}$ を定め，$L=\phi^{-1}(C\cap E)$ とおく．$L$ の各単点集合は $U$ に属する．$U$ はコンパクトで有限和集合を取る操作で閉じるから，$L$ の空でない有限部分集合は全て $U$ に属する．これらは $\CompactHyperspace(L)$ に稠密なので $\CompactHyperspace(L)\subseteq U$ となる．切断後の距離に関して
\[
 B\longmapsto(\CompactHyperspace(\phi^{-1})\circ\Phi)(B)=\phi^{-1}(\Phi(B))
\]
は $U\cap\CompactHyperspace(D)$ をその部分空間 $\CompactHyperspace(L)$ に写す等長同型写像である．これを $U\cap\CompactHyperspace(D)$ の等長自己埋め込みとみなし，Freudenthal--Hurewicz の補題\ref{lem:soft-self}を適用すれば  $U\cap\CompactHyperspace(D)=\CompactHyperspace(L)$ となる．$H\cup\{w\}$ は左辺に属するので $w\in L$ であり，$\{w\}\in U$ を得る．\end{proof}
\subsection{閉球に交わる成分数の最小値}\label{subsec:soft-minimum}

次に，冪空間で閉球の半径を固定し，中心を動かす．閉球に交わる連鎖成分の個数が最小となる中心の一つを単点集合に取れることを示す．半径の範囲を定めるため，
\[
 c=\inf\{r>0\mid\Card(\chains{r}(X))=1\}
\]
とおく．

\begin{lemma}\label{lem:soft-scale}

任意の $r>0$ について $\Card(\chains{r}(X))=\Card(\chains{r}(Y))$ が成り立つ．
\end{lemma}
\begin{proof}

補題\ref{lem:soft-support}より両冪空間の $r$ 成分数はそれぞれ $2^{\Card(\chains{r}(X))}-1$，$2^{\Card(\chains{r}(Y))}-1$ である．$F$ はこれらの成分を一対一に対応させるので結論を得る．\end{proof}

補題\ref{lem:soft-scale}より，$c$ は両空間に共通である．この節の終わりまで $t>c$ を固定する．各 $r>0$ に対して次の二つの個数を比較する．$A\in\CompactHyperspace(X)$ に対し
\[
 \hitbase(A)=\{C\in\chains{r}(X)\mid C\cap A^t\ne\EmptySet\},\qquad
 m_r=\min_{x\in X}\Card(\hitbase(\{x\}))
\]
とおく．$m_r$ は $1$ から $\Card(\chains{r}(X))$ までの整数値を取る函数の最小値なので達成される．$0<e<r$ を一つ取り，$p_r(A)=\log_2(1+\sumweights(\uball{t}(A),0))$ と定める．$\sumweights(\uball{t}(A),0)$ はこの閉球に交わる $r$ 成分の個数であるから，$p_r(A)$ は $e$ によらない．$\MetricSpace{Y}{\rho}$ でも同様に定める．
\begin{lemma}\label{lem:soft-minimum}

任意の $r>0$ について $\min_{A\in\CompactHyperspace(X)}p_r(A)=m_r$ が成り立つ．
\end{lemma}
\begin{proof}

$A\in\CompactHyperspace(X)$ を取り，$n=\Card(\hitbase(A))$ とする．各 $a\in A$ に対して $\hitbase(\{a\})\subseteq\hitbase(A)$ であり，$\Card(\hitbase(\{a\}))\ge m_r$ である．従って $n\ge m_r$ であり，$\hitbase(A)$ から高々 $m_r-1$ 個を除いても，各 $a\in A$ の閉 $t$ 球には残った成分の少なくとも一つが交わる．補題\ref{lem:soft-hit}より，選ばなかった成分の数を $j$ として
\begin{equation}\label{eq:soft-count-bound}
 2^{p_r(A)}-1\ge\sum_{j=0}^{m_r-1}\binom{n}{j}\ge 2^{m_r}-1
\end{equation}
となる．最後の不等式は $\binom{n}{j}\ge\binom{m_r}{j}$ による．一方，補題\ref{lem:soft-hit}より，単点集合を中心とする閉球では全ての非空部分族が支持として現れるので $p_r(\{x\})=\Card(\hitbase(\{x\}))$ となり，最小値は単点集合で達成される．\end{proof}

\begin{corollary}\label{cor:soft-all-supports}

$A\in\CompactHyperspace(X)$ とする．もしも $m_r\ge2$ かつ $p_r(A)=m_r$ ならば，$\hitbase(A)$ の全ての非空部分族が $\uball{t}(A)$ の元の支持として現れる．
\end{corollary}
\begin{proof}

$n=\Card(\hitbase(A))>m_r$ ならば $j=1$ の項により\eqref{eq:soft-count-bound}の後の不等式は真の不等式になる．従って $n=m_r$ である．現れる支持の個数は $2^{m_r}-1=2^n-1$ なので結論を得る．\end{proof}

次に補題\ref{lem:soft-minimum}と系\ref{cor:soft-all-supports}を有限グラフに適用する．Hida は最小次数が正である連結局所有限グラフに対して次の結果を示した（\cite[Theorem~4.7]{Hida2026}）．

\begin{example}[有限グラフの閉単位球]\label{ex:soft-graph-balls}

二頂点以上を持つ有限連結単純グラフの頂点集合 $X$ に道距離 $d$ を入れ，最小次数を $k$ とする．$A\in\CompactHyperspace(X)$ に対して
\[
 \Card(\uball{1}(A))\ge 2^{k+1}-1
\]
が成り立つ．等号が成り立つための必要十分条件は，$A$ の頂点が全て次数 $k$ を持ち，それらの閉単位球が一致することである．
\end{example}
\begin{proof}

$c=1$ なので $1<t<2$，$0<r\le1$ と取る．道距離もその Hausdorff 距離も整数値を取るから，いずれの空間でも閉 $t$ 球は閉単位球と一致し，$r$ 成分は全て一点である．従って
\[
 m_r=k+1,\qquad p_r(A)=\log_2(1+\Card(\uball{1}(A)))
\]
であり，補題\ref{lem:soft-minimum}より不等式を得る．等号が成り立つとき，$m_r\ge2$ なので，系\ref{cor:soft-all-supports}の証明より $\Card(\hitbase(A))=k+1$ となる．すなわち $A$ の各頂点の閉単位球の和集合は $k+1$ 点からなる．各閉単位球は少なくとも $k+1$ 点を持つので全て一致する．逆にこれらが同じ $k+1$ 点集合であれば，$\uball{1}(A)$ はその冪空間であるから等号が成り立つ．\end{proof}

\subsection{半径が十分大きい閉球の像}\label{subsec:soft-ball-image}

引き続き $t>c$ とする．閉球の中心が動く場合にも使えるように，まず，連鎖成分の中にあるコンパクト集合の列から単点集合を得るための補題を示す．

\begin{lemma}\label{lem:soft-limit-point}

$X$ の点列 $\{x_j\}_{j\in\Nzero}$ が $x$ に収束し，正の数列 $\{r_j\}_{j\in\Nzero}$ が零に収束するとする．$A_j=F(\{x_j\})$ とおく．$w\in Y$ を取る．もしも十分大きな全ての $j$ で $w\in A_j^t$ であり，ある $H_j\in\uball{t}(A_j)$ について
\[
 H_j\subseteq\OpenChainComponent{w}{r_j}{\rho}
\]
が成り立つならば，$\{w\}\in\uball{t}(F(\{x\}))$ である．
\end{lemma}
\begin{proof}

$E_j=\yoclosedball{x_j}{t}{d}$，$U_j=\uball{t}(A_j)$ とおく．$\uball{t}(\{x_j\})=\CompactHyperspace(E_j)$ なので $U_j=F(\CompactHyperspace(E_j))$ である．両冪空間のコンパクト性により，同じ部分列を取って $E_j\to E$，$H_j\to H$ としてよい．$U=F(\CompactHyperspace(E))$ とおく．\eqref{eq:soft-point-to-hyp}を $E_j$ と $E$ について両方向に用いると
\[
 \begin{aligned}
 \HausdorffDistance{\HausdorffDistance{\rho}}(U_j,U)
 &=\HausdorffDistance{\HausdorffDistance{d}}(\CompactHyperspace(E_j),\CompactHyperspace(E))\\
 &=\HausdorffDistance{d}(E_j,E)\longrightarrow0
 \end{aligned}
\]
となる．

$A=F(\{x\})$ とする．任意の $B\in U$ に対し $B_j\in U_j$ で $B_j\to B$ となるものを取れる．$A_j\to A$ なので $\HausdorffDistance{\rho}(A,B)=\lim_{j\to\infty}\HausdorffDistance{\rho}(A_j,B_j)\le t$ となり，$U\subseteq\uball{t}(A)$ を得る．また $B,C\in U$ に対して $B_j,C_j\in U_j$ を同じ添字で選び，それぞれ $B,C$ に収束させる．$B_j\cup C_j\subseteq A_j^t$ かつ $A_j\subseteq(B_j\cup C_j)^t$ なので $B_j\cup C_j\in U_j$ である．さらに
\[
 \HausdorffDistance{\rho}(B_j\cup C_j,B\cup C)
 \le\max\{\HausdorffDistance{\rho}(B_j,B),\HausdorffDistance{\rho}(C_j,C)\}\longrightarrow0
\]
である．従って $B\cup C\in U$ であり，$U$ は有限和集合を取る操作で閉じている．

\Needspace{3\baselineskip}

各 $r>0$ について，十分大きな $j$ では $H_j\subseteq C_r(w)$ である．$C_r(w)$ は閉じているので $H\subseteq C_r(w)$ となり，補題\ref{lem:soft-chain}より $H$ は $w$ の連結成分に含まれる．また $w\in A_j^t$ なので $H_j$ と $H_j\cup\{w\}$ はともに $U_j$ に属する．極限を取れば $H,H\cup\{w\}\in U$ である．従って補題\ref{lem:soft-slice}より $\{w\}\in U\subseteq\uball{t}(A)$ を得る．\end{proof}

\begin{lemma}\label{lem:soft-one-ball}

$x\in X$ とし，$A=F(\{x\})$ とおく．もしもある $v\in Y$ で $A\subseteq \yoclosedball{v}{t}{\rho}$ ならば，全ての $y\in A$ について $\uball{t}(A)=\CompactHyperspace(\yoclosedball{y}{t}{\rho})$ が成り立つ．
\end{lemma}
\begin{proof}

$r>0$ とし，$n=\Card(\hitbase(A))$ とおく．補題\ref{lem:soft-hit}より $v$ の成分を選ぶ全ての支持が可能なので
\[
 2^{n-1}<2^{p_r(A)}\le2^n
\]
である．$F$ は球に交わる成分数を保ち，補題\ref{lem:soft-minimum}の証明より $p_r(A)=p_r(\{x\})$ は整数なので，$p_r(A)=n$ である．従って全ての非空支持が可能である．

任意の $w\in A^t$ を取る．各 $j\in\Nzero$ に対し，$w$ の $2^{-j}$ 成分だけを支持とする $H_j\in\uball{t}(A)$ を取れる．補題\ref{lem:soft-limit-point}を定数列 $x_j=x$ と $r_j=2^{-j}$ に適用すると $\{w\}\in\uball{t}(A)$ となる．従って全ての $w\in A^t$ と $y\in A$ について $\rho(w,y)\le t$ である．これより各 $y\in A$ について $A^t=\yoclosedball{y}{t}{\rho}$ となる．また $A^t$ の空でないコンパクト部分集合は全て $A$ と Hausdorff 距離 $t$ 以下にある．逆に $\uball{t}(A)$ の元は全て $A^t$ に含まれるから，$\uball{t}(A)=\CompactHyperspace(A^t)$ である．\end{proof}

\begin{proposition}\label{prop:soft-balls}

任意の $x\in X$ と $y\in F(\{x\})$ について
\begin{equation}\label{eq:soft-balls}
 F(\CompactHyperspace(\yoclosedball{x}{t}{d}))=\CompactHyperspace(\yoclosedball{y}{t}{\rho})
\end{equation}
が成り立つ．
\end{proposition}
\begin{proof}

一つの $x$ で\eqref{eq:soft-balls}が成立すれば，$y\in F(\{x\})$ を一つ固定して，$d(x,z)<t$ を満たす $z$ について
\[
 F(\{z\})\in \uball{t}(F(\{x\}))=\CompactHyperspace(\yoclosedball{y}{t}{\rho})
\]
である．補題\ref{lem:soft-one-ball}より $z$ でも結論が成立する．$c$ の定義より $c<s<t$ で $X$ の $s$ 成分が一つとなる $s$ がある．従って任意の二点を開 $t$ 連鎖で結べるから，あとは\eqref{eq:soft-balls}が成り立つ $x$ を一つ見つければよい．

まず，ある $r>0$ で $m_r\ge2$ とする．各 $j\in\Nzero$ に対し $r_j=2^{-j}r$ とおく．各 $r_j$ 成分は一つの $r$ 成分に含まれるので $m_{r_j}\ge m_r$ である．$p_{r_j}(\{x_j\})=m_{r_j}$ となる $x_j\in X$ を取り，$A_j=F(\{x_j\})$ とおく．$F$ は $p_{r_j}$ を保つから，補題\ref{lem:soft-minimum}より $Y$ でも最小値は $m_{r_j}$ であり，$A_j$ はこの最小値を与える．$X$ のコンパクト性により収束部分列 $x_{j_k}\to x$ を取り，$A=F(\{x\})$ とおく．

$w\in A$ を一つ取る．$A_{j_k}\to A$ より，十分大きな $k$ で $w\in A_{j_k}^t$ となる．このとき $p_{r_{j_k}}(A_{j_k})=m_{r_{j_k}}\ge2$ だから，系\ref{cor:soft-all-supports}より $w$ の $r_{j_k}$ 成分だけを支持とする $H_k\in\uball{t}(A_{j_k})$ がある．補題\ref{lem:soft-limit-point}を点列 $\{x_{j_k}\}_{k\in\Nzero}$ と数列 $\{r_{j_k}\}_{k\in\Nzero}$ に適用すれば $\{w\}\in\uball{t}(A)$ となる．従って $A\subseteq\yoclosedball{w}{t}{\rho}$ であり，補題\ref{lem:soft-one-ball}よりこの $x$ で\eqref{eq:soft-balls}が成り立つ．

\Needspace{3\baselineskip}

最後に全ての $r>0$ で $m_r=1$ とする．各 $j\in\Nzero$ に対し，閉 $t$ 球が一つの $2^{-j}$ 成分に入る $x_j$ を取り，収束部分列 $x_{j_k}\to x$ を取る．$c<s<t$ を固定する．十分大きな $k$ で $d(x,x_{j_k})<t-s$ だから，$x$ も $x_{j_k}$ の閉 $t$ 球に属する．この閉球を含む $2^{-j_k}$ 成分は $x$ の属する成分である．従って
\[
 \yoclosedball{x}{s}{d}\subseteq \yoclosedball{x_{j_k}}{t}{d}\subseteq C_{2^{-j_k}}(x)
\]
となり，補題\ref{lem:soft-chain}より $\yoclosedball{x}{s}{d}$ は $x$ の連結成分 $C$ に入る．$X$ が一点ならば $Y$ も一点であり，結論は明らかである．それ以外では，$x$ から他の点への開 $s$ 連鎖で最初に $x$ と異なる点も $\yoclosedball{x}{s}{d}$ に入るから，$C$ は二点以上を含む．

命題\ref{prop:soft-tail}と系\ref{cor:soft-tail-map}より $F(\{x\})=\{y\}\cup T$ と書ける．
\[
 \uball{s}(F(\{x\}))=F(\CompactHyperspace(\yoclosedball{x}{s}{d}))\subseteq F(\CompactHyperspace(C))
\]
なので，この球の全ての元は $T$ を含む．背理法で $T=\EmptySet$ を示す．$p\in T$ と仮定する．$p$ は孤立点なので $F(\{x\})\setminus\{p\}$ はコンパクトである．補題\ref{lem:soft-scale}より $Y$ でも開 $s$ 連鎖で他点に進めるので，$0<\rho(p,q)<s$ となる $q$ を取れる．$(F(\{x\})\setminus\{p\})\cup\{q\}$ は球に属して $p$ を含まず，矛盾する．従って $F(\{x\})=\{y\}$ であり，補題\ref{lem:soft-one-ball}を適用できる．\end{proof}
\section{最小歪みの評価と定理\ref*{thm:soft-recover}の証明}\label{sec:soft-main-results}

$m(F)=D_{\SubspacePairs{F}}$ とおく．本節では，まず半径が $c$ より大きい閉球の像から，距離を $c$ で下から切った値を保つ対応 $H$ を作る．$c>0$ の場合には，各 $c$ 成分で距離を $c$ で上から切り，定理\ref{thm:soft-penalty}を用いて最小歪みを達成する対応を取る．これらの対応の和集合と $H$ との共通部分を用いて $m(F)$ を評価する．

\subsection{閉球の像から定まる対応}\label{subsec:soft-large}

二つの閉球が一致する半径に着目し，
\[
 H=\{(x,y)\in X\times Y\mid
 \uball{t}(F(\{x\}))=\uball{t}(\{y\})\text{ が全ての }t>c\text{ で成り立つ}\}
\]
とおく．

\begin{lemma}\label{lem:soft-global}

$H$ は $\SubspacePairs{F}$ の印を保つ対応である．
\end{lemma}
\begin{proof}

$(x,y)\in X\times Y$ を固定する．$u\ge0$ に対して $\max\{c,u\}=\inf\{t>c\mid u\le t\}$ である．従って全ての $B\in\CompactHyperspace(Y)$ に対して
\[
 \max\{c,\HausdorffDistance{\rho}(F(\{x\}),B)\}
 =\max\{c,\HausdorffDistance{\rho}(\{y\},B)\}
\]
が成り立つことが $(x,y)\in H$ の必要十分条件である．両辺は $(x,y)$ の連続函数なので，$H$ は閉である．$(E,L)\in\SubspacePairs{F}$ と $x\in E$ を取る．$F(\{x\})\subseteq L$ であり，任意の $y\in F(\{x\})$ について命題\ref{prop:soft-balls}より $(x,y)\in H$ となる．逆に $y\in L$ から出発し，$x\in F^{-1}(\{y\})\subseteq E$ を取れば，命題\ref{prop:soft-balls}を $F^{-1}$ に適用して各 $t>c$ で $F^{-1}(\uball{t}(\{y\}))=\uball{t}(\{x\})$ を得る．従って $(x,y)\in H$ であり，\eqref{eq:soft-hit}が成り立つ．\end{proof}

\begin{lemma}\label{lem:soft-high}

もしも $(x,y),(z,w)\in H$ ならば
\begin{equation}\label{eq:soft-high}
 \max\{c,d(x,z)\}=\max\{c,\rho(y,w)\}
\end{equation}
が成り立つ．
\end{lemma}
\begin{proof}

$t>c$ を取る．$F$ は等長同型写像であり，$(x,y)\in H$ なので
\[
 d(x,z)\le t
 \quad\Longleftrightarrow\quad
 F(\{z\})\in\uball{t}(F(\{x\}))=\uball{t}(\{y\})
\]
が成り立つ．Hausdorff 距離の対称性より右辺は $\{y\}\in\uball{t}(F(\{z\}))$ と同値である．さらに $(z,w)\in H$ よりこの閉球は $\uball{t}(\{w\})$ に等しいから，右辺は $\rho(y,w)\le t$ と同値である．従って両条件を満たす $t>c$ の下限を取れば\eqref{eq:soft-high}を得る．\end{proof}

\begin{lemma}\label{lem:soft-rectangles}

$H$ は $\SubspacePairs{F}$ に属する印の直積の和集合である．すなわち，
\[
 H=\bigcup_{\substack{(E,L)\in\SubspacePairs{F}\\E\times L\subseteq H}} E\times L
\]
が成り立つ．
\end{lemma}
\begin{proof}

全ての $t>c$ で二点の閉 $t$ 球が一致することは同値関係である．$x\in X$ の同値類を $[x]$ とする．これは各点までの距離を $c$ で下から切った値の一致により定まるのでコンパクトである．$\MetricSpace{Y}{\rho}$ でも同様の記法を用いる．
\[
 \CompactHyperspace([x])=\{A\in\CompactHyperspace(X)\mid \uball{t}(A)=\uball{t}(\{x\})\text{ が全ての }t>c\text{ で成り立つ}\}
\]
を示す．実際，$\uball{t}(A)=\CompactHyperspace(\yoclosedball{x}{t}{d})$ ならば $\bigcup_{B\in \uball{t}(A)}B=A^t=\yoclosedball{x}{t}{d}$ である．最初の等号は $z\in A^t$ に対し $A\cup\{z\}\in \uball{t}(A)$ となることによる．各 $a\in A$ について $\yoclosedball{a}{t}{d}\subseteq A^t=\yoclosedball{x}{t}{d}$ である．一方，$z\in\yoclosedball{x}{t}{d}$ ならば $\{z\}\in\uball{t}(A)$ なので，全ての $a\in A$ について $d(a,z)\le t$ である．これで逆の包含も得た．逆に各 $a\in A$ が $x$ と閉 $t$ 球を共有すれば，その球の空でないコンパクト部分集合は全て $A$ と Hausdorff 距離 $t$ 以下にあり，$\uball{t}(A)=\uball{t}(\{x\})$ となる．

\Needspace{3\baselineskip}

$(x,y)\in H$ を取る．任意の $A\in\CompactHyperspace(X)$ と $t>c$ について
\[
 \uball{t}(A)=\uball{t}(\{x\})
 \quad\Longleftrightarrow\quad
 \uball{t}(F(A))=\uball{t}(F(\{x\}))=\uball{t}(\{y\})
\]
が成り立つ．実際，$F$ と $F^{-1}$ はともに閉球を同じ半径の閉球に写す．従って $F(\CompactHyperspace([x]))=\CompactHyperspace([y])$ である．また $x$ と $y$ をそれぞれ同値類の任意の点に取り替えても上の閉球は変わらないから，$(x,y)\in[x]\times[y]\subseteq H$ となる．\end{proof}

\subsection{印付き因子の識別}\label{subsec:soft-factors}

この小節では $c>0$ とし，距離を $c$ で上から切る．冪空間の $c$ 成分の積分解を用いて，まず有限個の印について，次に全ての印について同時に，両空間の $c$ 成分を対応させる．

\begin{lemma}\label{lem:soft-critical}

もしも $c>0$ ならば，$\Card(\chains{c}(X))\ge2$ である．
\end{lemma}
\begin{proof}

背理法で示す．$c$ 成分が一つだけであると仮定する．各 $(x,y)\in X^2$ に対し，$x$ から $y$ への開 $c$ 連鎖を取る．両端を少し動かせるので，$(x,y)$ のある開近傍の全ての点対は，共通の $r_{x,y}<c$ に対する開 $r_{x,y}$ 連鎖で結ばれる．$X^2$ の有限部分被覆を取れば，対応する有限個の $r_{x,y}$ の最大値は $c$ 未満であり，$c$ の定義に反する．\end{proof}

\begin{definition}\label{def:soft-type}

添字集合 $\Lambda$ を固定する．コンパクト距離空間 $\MetricSpace{Z}{\eta}$ に閉集合族 $\{K_\alpha\}_{\alpha\in\Lambda}$ を指定する．このような二つの空間の間に，指定された閉集合を添字ごとに保つ等長同型写像があるとき，両者は同じ\emph{型}を持つという．空の閉集合も許す．最大積では各添字について対応する閉集合の直積を指定する．
\end{definition}

\begin{lemma}\label{lem:soft-finite-marks}

$\Lambda\subseteq\SubspacePairs{F}$ を有限集合とする．このとき，全単射 $\sigma\colon\chains{c}(X)\to\chains{c}(Y)$ と，各 $C\in\chains{c}(X)$ に対する等長同型写像
\[
 G_C\colon\Kmetric{C}{\capped{d}{c}}\to\Kmetric{\sigma(C)}{\capped{\rho}{c}}
\]
が存在し，全ての $(E,L)\in\Lambda$ と全ての $C\in\chains{c}(X)$ について
\begin{equation}\label{eq:soft-factor-marks}
 G_C(\CompactHyperspace(E\cap C))=\CompactHyperspace(L\cap\sigma(C))
\end{equation}
が成り立つ．
\end{lemma}
\begin{proof}

各 $(E,L)\in\Lambda$ に対し，$C\in\chains{c}(X)$ ごとに因子 $\CompactHyperspace(C)$ に閉集合 $\CompactHyperspace(E\cap C)$ を指定する．同様に，$D\in\chains{c}(Y)$ ごとに因子 $\CompactHyperspace(D)$ に閉集合 $\CompactHyperspace(L\cap D)$ を指定する．空でない $S\subseteq\chains{c}(X)$ を取る．補題\ref{lem:soft-support}より $F(P_S)=P_T$ となる支持 $T\subseteq\chains{c}(Y)$ がただ一つ存在する．$F$ の単射性と $(E,L)\in\SubspacePairs{F}$ より
\[
 F(P_S\cap\CompactHyperspace(E))=P_T\cap\CompactHyperspace(L)
\]
となる．一方，補題\ref{lem:soft-product}の等長同型写像を $J_S$ と書けば
\[
 J_S(P_S\cap\CompactHyperspace(E))=\prod_{C\in S}\CompactHyperspace(E\cap C)
\]
であり，右側でも同様である．従って距離を $c$ で上から切ると，$S$ と $T$ に対応する部分積は同じ型を持つ．$F^{-1}$ についても同様なので，両側で空でない支持を全て動かして得られる部分積の型の多重集合は一致する．

この多重集合から個々の因子の型を重複度も含めて求める．各 $C\in\chains{c}(X)$ と $D\in\chains{c}(Y)$ に対し，
\[
 \begin{aligned}
 \Lambda_1(C)&=\{(E,L)\in\Lambda\mid E\cap C\ne\EmptySet\},\\
 \Lambda_2(D)&=\{(E,L)\in\Lambda\mid L\cap D\ne\EmptySet\}
 \end{aligned}
\]
とおく．$J\subseteq\Lambda$ を固定し，$J$ の各添字に対する指定集合が空でない部分積だけを残し，$J$ の外の指定を忘れる．直積が空でないための必要十分条件は各因子が空でないことだから，左側に残るのは $J\subseteq\Lambda_1(C)$ を満たす因子だけから作った全ての非空部分積である．右側では $J\subseteq\Lambda_2(D)$ を満たす因子について同様である．ここでは異なる添字に対する指定集合どうしの共通部分は問わない．

補題\ref{lem:soft-positive}により，両側の全ての非一点因子で $\wgt$ が正となるように $0<e<c$ を取る．残った一点因子では，$J$ の各指定集合は因子全体なので，どの一点因子を掛けても型は変わらない．一点因子が $z$ 個ならば重み零の部分積は $2^z-1$ 個あり，この個数から $z$ が分かる．非一点因子を一つ以上選んだとき，一点因子の選び方は $2^z$ 通りある．従って正の重みを持つ各型の重複度を $2^z$ で割ると，非一点因子だけからなる非空部分積の型の多重集合を得る．

正の重みを小さい順に調べる．補題\ref{lem:soft-weight}より，二因子以上の積の重みが $a$ ならば，各因子の重みは $a$ 未満である．そこで既に求めた重み $a$ 未満の因子から，重みの和が $a$ となる二個以上の因子を選ぶ．同じ型の因子も区別し，選び方ごとに積の型を一回ずつ多重集合から除く．重み $a$ の型として残るのは単独の因子の型である．これで $J\subseteq \Lambda_1(C)$ を満たす各因子の $J$ 上の型が重複度も含めて分かる．

次に $J$ の元の個数が多い順に，$\Lambda_1(C)=J$ となる因子の $\Lambda$ 上の型を求める．$J$ を真に含む $\Lambda_1(C)$ を持つ因子の型は既に分かっている．これらを $J$ に制限した型を，先に求めた多重集合から重複度だけ取り除く．残った因子では $J$ の外の指定集合は全て空なので，$J$ 上の型から $\Lambda$ 上の型が定まる．$J=\EmptySet$ までこの操作を行えば，両側で因子の $\Lambda$ 上の型と重複度が一致する．同じ型の因子を一対一に対応させ，各対で指定集合を保つ等長同型写像を選べば\eqref{eq:soft-factor-marks}を得る．\end{proof}

\begin{proposition}\label{prop:soft-factors}

補題\ref{lem:soft-finite-marks}の全単射 $\sigma$ と等長同型写像族 $\{G_C\}_{C\in\chains{c}(X)}$ を，全ての $(E,L)\in\SubspacePairs{F}$ と $C\in\chains{c}(X)$ について同時に
\[
 G_C(\CompactHyperspace(E\cap C))=\CompactHyperspace(L\cap\sigma(C))
\]
が成り立つように選べる．
\end{proposition}
\begin{proof}

各 $C\in\chains{c}(X)$ と $D\in\chains{c}(Y)$ に対し，$\Kmetric{C}{\capped{d}{c}}$ から $\Kmetric{D}{\capped{\rho}{c}}$ への等長同型写像全体を $\Isom(C,D)$ と書く．この空間は一様距離に関してコンパクトである．実際，始域と終域はコンパクトであり，写像族は同程度連続なので，Arzelà--Ascoli の定理より任意の列は一様収束する部分列を持つ．$\Isom(C,D)$ の列 $\{G_j\}_{j\in\Nzero}$ が一様に $G$ に収束するとする．距離の等式で極限を取れば $G$ は等長埋め込みである．任意の $B\in\CompactHyperspace(D)$ に対して $G_j(A_j)=B$ となる $A_j$ を取り，収束部分列 $A_{j_k}\to A$ を取ると，一様収束と $G$ の連続性より $G(A)=\lim_{k\to\infty}G_{j_k}(A_{j_k})=B$ となる．従って $G\in\Isom(C,D)$ である．

$\chains{c}(X)$ から $\chains{c}(Y)$ への全単射全体を $\Sigma$ とおく．有限直和
\[
 \Omega=\coprod_{\sigma\in\Sigma}\prod_{C\in\chains{c}(X)}\Isom(C,\sigma(C))
\]
はコンパクトである．各 $(E,L)\in\SubspacePairs{F}$ について，全ての $C$ で\eqref{eq:soft-factor-marks}を満たす $\Omega$ の元全体を $K_{E,L}$ とする．$\sigma,C$ を固定する．両側の指定集合が非空ならば，左側の指定集合を二つの写像で写した像の Hausdorff 距離は一様距離以下なので，等式の条件は閉である．両側が空ならば条件は常に成り立ち，一方だけが空ならば成り立たない．従って $K_{E,L}$ は閉である．補題\ref{lem:soft-finite-marks}よりこれらは有限交差性を持つから，
\[
 \bigcap_{(E,L)\in\SubspacePairs{F}}K_{E,L}\ne\EmptySet
\]
となる．この共通部分の任意の元が求める全単射と写像族を与える．\end{proof}

\subsection{成分ごとの最小歪み}\label{subsec:soft-bound}

補題\ref{lem:soft-rectangles}を用いて各成分の対応を結び付ける．

\begin{proposition}[最小歪みの評価]\label{prop:soft-descent}

$c>0$ とし，命題\ref{prop:soft-factors}の $\sigma$ と写像族 $\{G_C\}_{C\in\chains{c}(X)}$ を取る．このとき
\begin{equation}\label{eq:soft-descent}
 m(F)\le\max_{C\in\chains{c}(X)}m(G_C)\le c
\end{equation}
が成り立つ．
\end{proposition}
\begin{proof}

各 $C$ で，定理\ref{thm:soft-penalty}の $\lambda=2$ に対する最小化函数 $k_C$ を $G_C$ の印の族について取る．$b_C=B_{\SubspacePairs{G_C}}(k_C)$ とし，
\[
 R_C=\{p\in C\times\sigma(C)\mid k_C(p)\le b_C\},\qquad
 S=H\cap\bigcup_{C\in\chains{c}(X)}R_C
\]
とおく．系\ref{cor:soft-attain}より $R_C$ は $\SubspacePairs{G_C}$ の印を保ち，$c$ で上から切った距離に関して $\dis R_C=m(G_C)$ を満たす．

$S$ は有限個の閉集合の和集合と閉集合 $H$ との共通部分なので閉である．印 $(E,L)\in\SubspacePairs{F}$ を固定し，\eqref{eq:soft-hit}を示す．$E_0\times L_0\subseteq H$ となる印 $(E_0,L_0)\in\SubspacePairs{F}$ に対し，$F$ の単射性より
\[
 F(\CompactHyperspace(E\cap E_0))=\CompactHyperspace(L\cap L_0)
\]
となる．各 $C\in\chains{c}(X)$ に対し，
\[
 E_C=E\cap E_0\cap C,\qquad L_C=L\cap L_0\cap\sigma(C)
\]
とおく．命題\ref{prop:soft-factors}より $(E_C,L_C)\in\SubspacePairs{G_C}$ なので，$R_C\cap(E_C\times L_C)$ の両射影像は $E_C,L_C$ である．また $E_C\times L_C\subseteq H$ より
\[
 R_C\cap(E_C\times L_C)\subseteq S\cap(E\times L)
\]
が成り立つ．

$x\in E$ を取る．補題\ref{lem:soft-global}と補題\ref{lem:soft-rectangles}より $x\in E_0$ かつ $E_0\times L_0\subseteq H$ となる印を取れる．$C$ を $x$ の $c$ 成分とすれば $x\in E_C$ なので，$x$ は $S\cap(E\times L)$ の第一射影像に属する．同様に $y\in L$ に対し，$y\in L_0$ かつ $E_0\times L_0\subseteq H$ となる印を選ぶ．$\sigma(C)$ が $y$ の $c$ 成分となる $C$ を取れば $y\in L_C$ なので，$y$ は第二射影像に属する．

最後に $S$ の歪みを評価する．$(x,y),(z,w)\in S$ を取る．$S\subseteq H$ なので，\eqref{eq:soft-high}と $u=\min\{u,c\}+\max\{u,c\}-c$ より
\[
 \abs{d(x,z)-\rho(y,w)}
 =\abs{(\capped{d}{c})(x,z)-(\capped{\rho}{c})(y,w)}
\]
となる．$x,z$ が同じ $c$ 成分 $C$ にあれば，両点対は $R_C$ に属するから右辺は $m(G_C)$ 以下である．異なる成分にあれば，$\sigma$ の単射性より $y,w$ も異なる成分にあり，右辺は $c-c=0$ である．よって $m(F)\le\dis S\le\max_{C\in\chains{c}(X)}m(G_C)$ となる．また直積 $C\times\sigma(C)$ は全ての印を保ち，切断後の歪みは $c$ 以下なので $m(G_C)\le c$ を得る．\end{proof}

\Needspace{9\baselineskip}
\subsection{定理\ref*{thm:soft-recover}の証明}\label{subsec:soft-proof-recover}

最小歪みの正の下界を保ちながら連鎖成分の個数を減らす．

\begin{proof}[定理\ref{thm:soft-recover}の証明]

背理法で示す．ある $\delta>0$ について $m(F)\ge\delta$ となる例があると仮定する．この $\delta$ を固定し，条件を満たす非空コンパクト距離空間 $\MetricSpace{X}{d}$，$\MetricSpace{Y}{\rho}$ と等長同型写像 $F\colon\Kmetric{X}{d}\to\Kmetric{Y}{\rho}$ の組のうち，$\Card(\chains{\delta}(X))$ が最小のものを取る．補題\ref{lem:soft-partition}よりこの個数は正整数なので，最小値は存在する．この組に対して $c$ を定める．$c=0$ ならば補題\ref{lem:soft-high}より $H$ の歪みは零であり，補題\ref{lem:soft-global}より $m(F)=0$ となって矛盾する．

従って $c>0$ である．命題\ref{prop:soft-descent}の\eqref{eq:soft-descent}より $c\ge\delta$ であり，$m(G_C)\ge\delta$ となる成分 $C$ がある．$c=\delta$ の場合も含め，任意の $u\ge0$ について $\min\{u,c\}<\delta$ と $u<\delta$ は同値である．従って距離を $c$ で上から切っても開 $\delta$ 連鎖は変わらない．各開 $\delta$ 連鎖成分は一つの開 $c$ 連鎖成分に含まれ，補題\ref{lem:soft-critical}より $C$ 以外にも開 $c$ 連鎖成分がある．従って
\[
 \Card\bigl(\OpenChainComponents{C}{\delta}{\capped{d}{c}}\bigr)
 =\Card\{D\in\chains{\delta}(X)\mid D\subseteq C\}
 <\Card(\chains{\delta}(X))
\]
となる．命題\ref{prop:soft-factors}の $G_C$ は$\MetricSpace{C}{\capped{d}{c}}$ と $\MetricSpace{\sigma(C)}{\capped{\rho}{c}}$ の冪空間の間の等長同型写像なので，これは最小性に反する．従って任意の $F$ について $m(F)=0$ であり，系\ref{cor:soft-zero}より全ての印を保つ等長同型写像が存在する．\end{proof}
\Needspace{16\baselineskip}

\notepart{energy}{閉球のエネルギーと輸送計画}\label{part:energy}
\section{閉球の像と距離の二つの部分}\label{sec:ball-intro}
前部では閉対応を一つの函数の劣位集合として求めた．本部では距離を二つの部分に分ける．大きい距離の差は，冪空間の閉球の像から求める．小さい距離を比較するには，開閉分割の各部分に制限した問題に戻る．この二つの操作のうち，どこまでを実数値函数の構成と輸送計画の構成に共用できるかを述べる．

以下では定理\ref{thm:reconstruction}の記号を用いる．$F$ が等長同型写像であるとき，全ての印を保つ基礎等長同型写像を改めて構成する．

\subsection{単点集合と閉球}\label{subsec:ball-singles}
$x\in X$ に対して $F(\{x\})$ が単点集合であれば，その唯一の点を $x$ の像の候補にできる．ところが，単点集合族とその像が交わらない場合さえある．

\begin{example}\label{ex:ball-three}
相異なる二点の距離が全て $1$ である三点距離空間 $\MetricSpace{X}{d}$ の冪空間には，全ての単点集合を二点集合に写す等長自己同型写像が存在する．
\end{example}
\begin{proof}
冪空間でも異なる二元の距離は常に $1$ である．従って各単点集合とその補集合を交換し，$X$ を固定する写像は等長自己同型写像である．\end{proof}

単点集合を中心とする閉球は，もとの空間の閉球の部分冪空間である．このことを用いて，単点集合の像に含まれる全ての点に共通する性質を求める．
$x$ を中心とする半径 $t$ の閉球を $\yoclosedball{x}{t}{d}$ と書く．
非空コンパクト距離空間 $\MetricSpace{X}{d}$ と $r>0$ に対して，$X$ から $\{0,r\}$ への非定数の $1$-Lipschitz 函数全体を $\mathcal L_r(X,d)$ と書き，
\begin{equation}\label{eq:ball-threshold}
 c(X,d)=\sup\bigl(\{0\}\cup\{r>0\mid \mathcal L_r(X,d)\ne\EmptySet\}\bigr)
\end{equation}
と定める．$\{0,r\}$ には実数直線からの距離を入れる．この値は，$X$ を二つの空でない開閉集合に分けたときの両者の距離の上限を表す．そのような分割がないときは $0$ とする．

\begin{theorem}[閉球の像]\label{thm:ball-balls}
定理\ref{thm:reconstruction}の $\MetricSpace{X}{d}$，$\MetricSpace{Y}{\rho}$ と $F$ を取る．もしも $t>c(X,d)$ ならば，任意の $x\in X$ と $y\in F(\{x\})$ に対して
\begin{equation}\label{eq:ball-ballmark}
 F\bigl(\CompactHyperspace(\yoclosedball{x}{t}{d})\bigr)
   =\CompactHyperspace(\yoclosedball{y}{t}{\rho})
\end{equation}
が成り立つ．
\end{theorem}

定理\ref{thm:ball-balls}を\hyperref[subsec:ball-proof-balls]{第\ref*{subsec:ball-proof-balls}小節}で証明する．例\ref{ex:ball-three}では $c(X,d)=1$ である．半径 $1$ 未満では，\eqref{eq:ball-ballmark}の左辺の唯一の元は二点集合，右辺の唯一の元は単点集合である．連結空間では正の半径をいくらでも小さくでき，単点集合の像も単点集合になる（系\ref{cor:ball-connected}）．

\subsection{証明の概略}\label{subsec:ball-plan}
$c=c(X,d)$ とおく．距離のうち $c$ を超える部分を定理\ref{thm:ball-balls}で求め，残る部分を開閉分割の各要素の上で求める．この二つを合わせる式は
\begin{equation}\label{eq:ball-split}
 u=\min\{u,c\}+[u-c]_+,\qquad [v]_+=\max\{v,0\}
\end{equation}
である．

第\ref{sec:ball-prelim}節で二値函数の定める分割を調べる．第\ref{sec:ball-energy}節では，近い二点に大きい値を与える核を用い，確率測度のエネルギーの下限の逆数で集合の大きさを測る．第\ref{sec:ball-balls}節では，閉球の中の各集合に同じ点を加える．この点が各集合から一様に離れていれば，小さい距離は変わらない．この操作で閉球の中に互いに離れた像を複数作り，その大きさを比較することにより，まず一つの単点集合の像を一つの球に収める．次に，二つの閉球の共通部分と差集合に同じ比較を用いて，\eqref{eq:ball-ballmark}を得る．

第\ref{sec:ball-factors}節では，距離を $c$ で上から切り，分割の各要素の冪空間を印とともに対応させる．第\ref{sec:ball-recovery}節では，\eqref{eq:ball-split}の二項に対する誤差を別々の実数値函数で抑える．二つの函数を加え，その劣位集合から全ての印を保つ閉対応を取る．この対応の歪みを零に近づけて定理\ref{thm:reconstruction}を得る．第\ref{sec:ball-category}節では，各段階で孤立点と非孤立点の相手を別々に指定する場合を調べる．
\section{切断距離と開閉分割}\label{sec:ball-prelim}
本節では，冪空間の閉球と距離の切断について述べる．また，二値函数を用いて，もとの空間の有限開閉分割から冪空間の有限開閉分割を求める．

\subsection{Hausdorff 距離と点の付加}\label{subsec:ball-hausdorff}
距離空間 $\MetricSpace{X}{d}$ を取る．$x\in X$ と空でない部分集合 $B\subseteq X$ に対して $d(x,B)=\inf_{z\in B}d(x,z)$ とおく．空でない部分集合 $A,B\subseteq X$ の間の距離を $d(A,B)=\inf_{a\in A}d(a,B)$ と書く．
$A,B\in\CompactHyperspace(X)$ の\emph{Hausdorff 距離}は
\[
 \HausdorffDistance{d}(A,B)
 =\max\left\{\max_{a\in A}d(a,B),\ \max_{z\in B}d(z,A)\right\}
\]
である．$\MetricSpace{X}{d}$ がコンパクトならば，Blaschke の選択定理（D.~Burago，Y.~Burago，S.~Ivanov \cite[Theorem~7.3.8]{BBI2001}）により，$\Kmetric{X}{d}$ もコンパクトである．

$t\ge0$，$A\in\CompactHyperspace(X)$ に対して
\[
 \uball{t}(A)=\yoclosedball{A}{t}{\HausdorffDistance{d}}
\]
とおく．$B\in\uball{t}(A)$ となるための必要十分条件は，$A$ の各点から距離 $t$ 以下に $B$ の点があり，$B$ の各点から距離 $t$ 以下に $A$ の点があることである．特に $x\in X$ に対して
\begin{equation}\label{eq:ball-single}
 \HausdorffDistance{d}(\{x\},B)=\max_{z\in B}d(x,z),\qquad
 \uball{t}(\{x\})=\CompactHyperspace(\yoclosedball{x}{t}{d})
\end{equation}
が成り立つ．

$r>0$ に対して $(\capped{d}{r})(x,z)=\min\{d(x,z),r\}$ と定め，$\capped{d}{r}$ を $d$ の\emph{切断距離}と呼ぶ．

\begin{lemma}\label{lem:ball-cut}
任意の $A,B\in\CompactHyperspace(X)$ と $r>0$ について
\[
 \HausdorffDistance{\capped{d}{r}}(A,B)
 =\min\{\HausdorffDistance{d}(A,B),r\}
\]
が成り立つ．
\end{lemma}
\begin{proof}
各 $a\in A$ について
$(\capped{d}{r})(a,B)=\min\{d(a,B),r\}$ である．両辺で $a\in A$ に関する最大値を取り，$A$ と $B$ を交換して得た値と合わせればよい．\end{proof}

\begin{lemma}[集合の付加]\label{lem:ball-add}
$\mathcal B\subseteq\CompactHyperspace(X)$，$T\in\CompactHyperspace(X)$，$e>0$ とする．もしも全ての $B\in\mathcal B$ について $d(B,T)\ge e$ ならば，
\[
 B\longmapsto B\cup T
\]
は $\MetricSpace{\mathcal B}{\capped{\HausdorffDistance{d}}{e}}$ から $\MetricSpace{\CompactHyperspace(X)}{\capped{\HausdorffDistance{d}}{e}}$ への等長埋め込みである．
\end{lemma}
\begin{proof}
$B,C\in\mathcal B$ を取る．任意の $z\in B$ に対して
\[
 \min\{d(z,C\cup T),e\}
 =\min\{d(z,C),d(z,T),e\}=\min\{d(z,C),e\}
\]
であり，$z\in T$ ならば $d(z,C\cup T)=0$ である．$B,C$ を交換した等式と補題\ref{lem:ball-cut}より結論を得る．\end{proof}

\subsection{二値函数と開閉分割}\label{subsec:ball-partition}
以下，$\MetricSpace{X}{d}$ を非空コンパクト距離空間とする．式\eqref{eq:ball-threshold}に現れる全ての函数を使い，それらが区別できる点を調べる．

\begin{definition}\label{def:ball-parts}
$r>0$ とする．任意の $1$-Lipschitz 函数 $g\colon X\to\{0,r\}$ について $g(x)=g(z)$ となるとき，$x$ と $z$ は\emph{尺度 $r$ で同値}であるといい，$x\sim_r z$ と書く．この同値関係による分割を $\parts{r}(X,d)=X/{\sim_r}$ と書く．距離が明らかなときは $\parts{r}(X)$ と略記する．
\end{definition}

\begin{lemma}\label{lem:ball-partition}
$\parts{r}(X)$ は異なる二要素の間の距離が $r$ 以上である有限開閉分割のうち最も細かいものである．
\end{lemma}
\begin{proof}
異なる類の二点では，ある $1$-Lipschitz 函数の値の差が $r$ なので，二点間の距離は $r$ 以上である．各類はその各点の半径 $r$ の開球を含み，補集合も開である．コンパクト性により類は有限個である．一方，条件を満たす任意の分割の各要素 $C$ について，その指示函数を $r$ 倍した函数は $1$-Lipschitz である．従って $\parts{r}(X)$ の各類はその分割の一つの要素に含まれる．\end{proof}

\begin{lemma}\label{lem:ball-critical}
もしも $c=c(X,d)>0$ ならば，$\Card(\parts{c}(X))\ge2$ である．
\end{lemma}
\begin{proof}
$c/2<r\le c$ で非定数の $1$-Lipschitz 函数 $X\to\{0,r\}$ が存在するような $r$ を $c$ に近づける．補題\ref{lem:ball-partition}より $\parts{c/2}(X)$ の各要素は $\parts{r}(X)$ のある要素に含まれる．この範囲の $\parts{r}(X)$ は有限通りなので，$c$ に収束する列 $\{r_j\}_{j\in\Nzero}$ で，$\parts{r_j}(X)$ が同一の非自明な分割となるものを取れる．その異なる二要素の間の距離は各 $r_j$ 以上なので $c$ 以上である．再び補題\ref{lem:ball-partition}を用いればよい．\end{proof}

\begin{definition}\label{def:ball-support}
$A\in\CompactHyperspace(X)$ の尺度 $r>0$ における\emph{支持}を
$\supportset{r}(A)=\{C\in\parts{r}(X)\mid A\cap C\ne\EmptySet\}$ と定める．空でない $S\subseteq\parts{r}(X)$ に対し，
\[
 P_S=\{A\in\CompactHyperspace(X)\mid\supportset{r}(A)=S\}
\]
とおく．
\end{definition}

\begin{proposition}\label{prop:ball-support}
$\parts{r}(\CompactHyperspace(X),\HausdorffDistance{d})$ の要素は，ちょうど空でない $S\subseteq\parts{r}(X)$ に対する $P_S$ である．
\end{proposition}
\begin{proof}
各 $C\in\parts{r}(X)$ の代表点 $x_C\in C$ を一つ選ぶ．$\{x_C\mid C\in S\}$ は $P_S$ に属する．$A$ が $C$ に交わるときに $r$，交わらないときに $0$ を取る函数は，補題\ref{lem:ball-partition}より Hausdorff 距離に関して $1$-Lipschitz である．従って支持の異なる二元は異なる類に属する．

逆に，$1$-Lipschitz 函数 $g\colon\CompactHyperspace(X)\to\{0,r\}$ を任意に取る．正整数 $k$ に対して
\[
 (z_1,\ldots,z_k)\longmapsto g(\{z_1,\ldots,z_k\})
\]
は各変数について $1$-Lipschitz である．一つの座標を動かしたときの Hausdorff 距離はその座標の移動距離以下だからである．従って各座標を順にその類の代表点に取り替えても値は変わらない．特に有限集合 $A\in P_S$ に対して
\[
 g(A)=g(\{x_C\mid C\in S\})
\]
が成り立つ．一般の $A\in P_S$ についても，各 $C\in S$ との交わりから一点ずつ残して，$A$ をその有限部分集合で近似できる．$g$ の連続性より同じ等式を得る．\end{proof}

\begin{corollary}\label{cor:ball-scale}
定理\ref{thm:reconstruction}の仮定の下で，任意の $r>0$ について $\Card(\parts{r}(X))=\Card(\parts{r}(Y))$ が成り立つ．
\end{corollary}
\begin{proof}
$F$ と $F^{-1}$ でそれぞれ二値の $1$-Lipschitz 函数を引き戻せるので，両冪空間での類の個数は一致する．命題\ref{prop:ball-support}よりこの個数はそれぞれ
$2^{\Card(\parts{r}(X))}-1$ と $2^{\Card(\parts{r}(Y))}-1$ である．従って結論を得る．\end{proof}

以後，定理\ref{thm:reconstruction}の仮定の下で，系\ref{cor:ball-scale}と\eqref{eq:ball-threshold}による共通の値を $c=c(X,d)=c(Y,\rho)$ と書く．
\section{エネルギーによる集合の比較}\label{sec:ball-energy}
閉球の中に，ある集合族と等長な集合族がいくつ入るかを調べる．無限集合の場合にも一つ多く入ることを検出するために，尺度 $e>0$ ごとに有限の値を取る量を用いる．

\subsection{有限台確率測度のエネルギー}\label{subsec:ball-kernel}
$\MetricSpace{Z}{\eta}$ を全有界距離空間とする．以下の定義では $Z$ の完備性を仮定しない．後で二つの閉球の差集合にも適用するためである．

\begin{definition}\label{def:ball-energy}
$e>0$ とする．$Z$ 上の有限台確率測度 $\mu$ の\emph{エネルギー}を
\[
 \pairenergy{e}(\mu)=
 \iint \pos{1-\frac{\eta(u,v)}{e}}\,d\mu(u)\,d\mu(v)
\]
と定める．$Z\ne\EmptySet$ のとき，$Z$ 上の有限台確率測度全体にわたって下限を取り，
\[
 \capnum{e}(Z,\eta)=\frac{1}{\inf_\mu\pairenergy{e}(\mu)}
\]
とおく．空集合に対する値は $0$ とする．距離が明らかなときは $\capnum{e}(Z)$ と書く．
\end{definition}

相異なる $z_0,\ldots,z_{k-1}$ に質量 $p_0,\ldots,p_{k-1}$ を置くと，エネルギーは
\[
 \sum_{0\le i<k}\sum_{0\le j<k}
 p_i p_j\pos{1-\frac{\eta(z_i,z_j)}{e}}
\]
となる．この式の逆数は，角括弧の値を成分とする類似度行列に対する Leinster と Meckes の次数 $2$ の多様度である（\cite[式~(3)]{LeinsterMeckes2016}）．ここでは質量とその台の両方を動かす．

\begin{lemma}\label{lem:ball-finite}
もしも $Z\ne\EmptySet$ ならば，$1\le\capnum{e}(Z)<\infty$ が成り立つ．
\end{lemma}
\begin{proof}
一点に全質量を置くとエネルギーは $1$ である．一方，全有界性により $Z$ を直径が $e/2$ 未満の有限個の集合に分割できる．任意の有限台確率測度 $\mu$ が各集合に与える質量を $p_0,\ldots,p_{k-1}$ とする．同じ集合に入る二点の寄与だけを数えると
\[
 \pairenergy{e}(\mu)\ge\frac12\sum_{0\le i<k} p_i^2\ge\frac{1}{2k}
\]
となるので，$\capnum{e}(Z)\le 2k$ である．\end{proof}

\begin{lemma}\label{lem:ball-monotone}
$\MetricSpace{W}{\sigma}$ を全有界距離空間とする．もしも $\MetricSpace{W}{\capped{\sigma}{e}}$ から $\MetricSpace{Z}{\capped{\eta}{e}}$ への等長埋め込みが存在するならば，$\capnum{e}(W,\sigma)\le\capnum{e}(Z,\eta)$ である．
\end{lemma}
\begin{proof}
$W$ が空のときは明らかである．核の値は距離を $e$ で切っても変わらない．従って $W$ の有限個の点に置いた質量をそのまま像に移せば，$Z$ 上で同じエネルギーを得る．両空間で下限を取って逆数を比較すればよい．\end{proof}

\subsection{離れた部分の寄与}\label{subsec:ball-sum}
次の二つの命題のうち，等号を示すときには，二つの部分が $e$ 以上離れているとき，一方の点と他方の点がエネルギーの和に寄与しないことを使う．

\begin{proposition}\label{prop:ball-sum}
$Z_0,\ldots,Z_{k-1}\subseteq Z$ について
\[
 \capnum{e}\Bigl(\bigcup_{0\le i<k} Z_i\Bigr)\le\sum_{0\le i<k}\capnum{e}(Z_i)
\]
が成り立つ．
\end{proposition}
\begin{proof}
空の集合は除いてよい．全てが空のときは明らかなので，残りを $Z_0,\ldots,Z_{k-1}$ と書き，$k\ge1$ とする．和集合上の有限台確率測度 $\mu$ の各質点を，その点を含む部分の一つに割り当てる．$Z_i$ に割り当てた質量を $p_i$ とする．$p_i>0$ ならば割り当てた測度を $p_i$ で割ることにより，$Z_i$ 上の確率測度 $\mu_i$ を得る．核の非負性と Cauchy--Schwarz の不等式より
\[
 \pairenergy{e}(\mu)
 \ge\sum_{i:p_i>0}p_i^2\pairenergy{e}(\mu_i)
 \ge\sum_{0\le i<k}\frac{p_i^2}{\capnum{e}(Z_i)}
 \ge\frac{1}{\sum_{0\le i<k}\capnum{e}(Z_i)}
\]
となる．左辺について下限を取り，両辺の逆数を比較すると主張を得る．
\end{proof}

\begin{proposition}\label{prop:ball-separated-sum}
$Z_0,\ldots,Z_{k-1}\subseteq Z$ を取る．もしも $i\ne j$ かつ $Z_i,Z_j\ne\EmptySet$ となる全ての $i,j$ について $\eta(Z_i,Z_j)\ge e$ ならば，
\[
 \capnum{e}\Bigl(\bigcup_{0\le i<k}Z_i\Bigr)=\sum_{0\le i<k}\capnum{e}(Z_i)
\]
が成り立つ．
\end{proposition}
\begin{proof}
\NamedRef{命題}{prop:ball-sum}により，左辺が右辺以上であることを示せばよい．全てが空ならば両辺とも零である．以下，空の集合を除き，残りを $Z_0,\ldots,Z_{k-1}$ と書き直す．各 $Z_i$ 上で有限台確率測度 $\mu_i$ を取り，
\[
 p_i=\frac{\capnum{e}(Z_i)}{\sum_{0\le j<k}\capnum{e}(Z_j)},\qquad
 \mu=\sum_{0\le i<k} p_i\mu_i
\]
とおく．異なる部分の間で核は零なので，$\pairenergy{e}(\mu)=\sum_i p_i^2\pairenergy{e}(\mu_i)$ である．各 $\pairenergy{e}(\mu_i)$ を $1/\capnum{e}(Z_i)$ に近づけると，右辺は $1/\sum_i\capnum{e}(Z_i)$ に収束する．従って等号を得る．\end{proof}

\begin{corollary}\label{cor:ball-copies}
$\MetricSpace{W}{\sigma}$ を空でない全有界距離空間とする．もしも $\MetricSpace{W}{\capped{\sigma}{e}}$ から $\MetricSpace{Z}{\capped{\eta}{e}}$ への $k$ 個の等長埋め込みが存在し，異なる二つの像の間の距離が全て $e$ 以上ならば，$\capnum{e}(Z)\ge k\capnum{e}(W)$ である．
\end{corollary}
\begin{proof}
補題\ref{lem:ball-monotone}を各埋め込みとその像上の逆写像に適用すると，各像での値は $\capnum{e}(W)$ に等しい．命題\ref{prop:ball-separated-sum}を像の和集合に適用し，補題\ref{lem:ball-monotone}を包含写像に適用すればよい．\end{proof}

同じ比較には分数パッキング数も使える．このことを以下で確かめておく．

$Z$ 上の有限台非負函数 $w$ で，直径が $e$ 未満の全ての部分集合 $D$ について $\sum_{z\in D}w(z)\le1$ となるものを取る．このような $w$ に対する $\sum_{z\in Z}w(z)$ の上限を\emph{分数パッキング数}と呼ぶ．

\begin{proposition}\label{prop:ball-fractional}
$\capnum{e}$ をこの分数パッキング数に置き換えても，補題\ref{lem:ball-finite}，\ref{lem:ball-monotone}，命題\ref{prop:ball-sum}，\ref{prop:ball-separated-sum}および系\ref{cor:ball-copies}が成り立つ．
\end{proposition}
\begin{proof}
一点に重み $1$ を置ける．また，直径 $e$ 未満の集合による有限被覆の要素数が重みの総和の上界となる．距離を $e$ で切っても直径が $e$ 未満となる集合は変わらず，埋め込みの像の外で重みを零とすればよい．和集合上の重みを各部分に制限すれば劣加法性を得る．部分間の距離が $e$ 以上ならば，直径 $e$ 未満の集合は高々一つの部分にしか交わらない．従って各部分の重みを合わせることができ，等号が従う．系\ref{cor:ball-copies}の証明もそのまま通用する．\end{proof}
\subsection{分離した部分集合の最大濃度}\label{subsec:plan-packing}
全有界距離空間 $\MetricSpace{W}{\eta}$ と $e>0$ を取る．相異なるどの二点の距離も $e$ 以上であるような $W$ の部分集合を \emph{$e$-分離集合}と呼び，その濃度の上限を $\sepnum{e}(W,\eta)$ と書く．距離が明らかなときは $\sepnum{e}(W)$ と略記する．特に $\sepnum{e}(\EmptySet)=0$ である．

\begin{lemma}\label{lem:plan-packing}
$\sepnum{e}(W,\eta)$ は有限の最大値であり，$\eta$ を $\capped{\eta}{e}$ に取り替えても変わらない．
\end{lemma}
\begin{proof}
直径が $e$ 未満である有限個の集合で $W$ を覆う．各集合に $e$-分離集合の点は高々一つしかないので，濃度は上に有界な整数値を取り，最大値を持つ．$\eta(u,v)\ge e$ と $(\capped{\eta}{e})(u,v)\ge e$ は同値なので，分離集合の全体は切断によって変わらない．\end{proof}

\begin{lemma}\label{lem:plan-sum}
$W$ の部分集合の有限族 $\{W_i\}_{i\in I}$ に対し，
\[
 \sepnum{e}\Bigl(\bigcup_{i\in I} W_i\Bigr)\le\sum_{i\in I}\sepnum{e}(W_i)
\]
が成り立つ．
\end{lemma}
\begin{proof}
和集合の $e$-分離集合 $A$ と各 $W_i$ の共通部分は $e$-分離集合なので，
\[
 \Card(A)\le\sum_{i\in I}\Card(A\cap W_i)\le\sum_{i\in I}\sepnum{e}(W_i)
\]
となる．左辺の最大値を取ればよい．
\end{proof}

\begin{lemma}\label{lem:plan-separated-sum}
$W$ の部分集合の有限族 $\{W_i\}_{i\in I}$ を取る．もしも相異なる $i,j\in I$ と任意の $u\in W_i$，$v\in W_j$ について $\eta(u,v)\ge e$ ならば，
\[
 \sepnum{e}\Bigl(\bigcup_{i\in I}W_i\Bigr)=\sum_{i\in I}\sepnum{e}(W_i)
\]
が成り立つ．
\end{lemma}
\begin{proof}
\NamedRef{補題}{lem:plan-sum}により，逆向きの不等式を示せばよい．
\NamedRef{補題}{lem:plan-packing}により各 $W_i$ に最大濃度の $e$-分離集合 $A_i$ を取る．仮定より $A_i$ は互いに素であり，その和集合も $e$-分離集合である．従って
\[
 \sepnum{e}\Bigl(\bigcup_{i\in I}W_i\Bigr)
 \ge\Card\Bigl(\bigcup_{i\in I}A_i\Bigr)=\sum_{i\in I}\sepnum{e}(W_i)
\]
を得る．
\end{proof}

\begin{proposition}\label{prop:plan-unify}
$e>0$ とする．もしもエネルギーの逆数 $\capnum{e}$ を分離集合の最大点数 $\sepnum{e}$ に置き換えるならば，補題\ref{lem:ball-finite}，補題\ref{lem:ball-monotone}，命題\ref{prop:ball-sum}，\ref{prop:ball-separated-sum}および系\ref{cor:ball-copies}の結論が成り立つ．
\end{proposition}
\begin{proof}
空集合には値 $0$ を，一点集合には値 $1$ を与える．全有界性により，半径 $e/3$ の有限個の開球で空間を覆える．各開球は $e$-分離集合の高々一点を含むので，最大点数は有限である．距離を上から $e$ で切る操作は，二点間の距離が $e$ 以上であるという条件を変えない．従って切断後の等長埋め込みは $e$-分離集合を同じ点数の $e$-分離集合に移す．和集合の上界と，部分間の距離が $e$ 以上の場合の等号はそれぞれ\NamedRef{補題}{lem:plan-sum}と\NamedRef{補題}{lem:plan-separated-sum}による．特に，互いに距離が $e$ 以上の $k$ 個の像の和集合では，最大点数はもとの最大点数の $k$ 倍である．
\end{proof}
\section{単点集合を中心とする閉球の像}\label{sec:ball-balls}
以下の比較で $\capnum{e}$ に必要な性質は，空集合と一点集合での値，有限性，切断後の等長埋め込みに関する単調性，有限和に対する劣加法性，および互いに $e$ 以上離れた部分上での加法性である．従って，命題\ref{prop:ball-fractional}と命題\ref{prop:plan-unify}により，分数パッキング数でも分離集合の最大点数でも同じ証明が通る．ただし，分離条件では等号を許す．

まず一つの $x\in X$ について $F(\{x\})$ が半径 $c$ の閉球に含まれることを示す．次に，半径を少し大きくすれば，この包含から閉球の像を決定できることを示す．

\subsection{単点中心の閉球との比較}\label{subsec:ball-comparison}
$\MetricSpace{Y}{\rho}$ を二点以上を含むコンパクト距離空間とし，$t>c(Y,\rho)$ とする．どの $w\in Y$ に対しても $0<\rho(w,v)<t$ となる $v\in Y$ が存在する．実際，そのような点がなければ，$\{w\}$ の指示函数を $t$ 倍した函数は $\mathcal L_t(Y,\rho)$ に属し，$t>c(Y,\rho)$ に反する．

\begin{lemma}\label{lem:ball-gain}
$\CompactHyperspace(Y)$ の列 $\{A_j\}_{j\in\Nzero}$ が $A$ に収束し，正の実数列 $\{e_j\}_{j\in\Nzero}$ が $0$ に収束するとする．もしも $A$ が半径 $t$ のどの閉球にも含まれないならば，十分大きい各 $j$ に対して，ある $a_j\in A_j$ が存在して
\begin{equation}\label{eq:ball-gain}
 \capnum{e_j}(\uball{t}(A_j))
 \ge\capnum{e_j}(\uball{t}(\{a_j\}))+1
\end{equation}
が成り立つ．
\end{lemma}
\begin{proof}
まず $A$ が $Y$ の非孤立点 $u$ を含むとする．$A$ は $\yoclosedball{u}{t}{\rho}$ に含まれないので，$\rho(a,u)>t$ となる $a\in A$ を取れる．$a_j\in A_j$ を $a_j\to a$ となるように選び，
\[
 D_j=\yoclosedball{a_j}{t}{\rho},\qquad
 W_j=\CompactHyperspace(D_j)=\uball{t}(\{a_j\})
\]
とおく．$W_j$ の元 $B$ の各点は $A_j$ から距離 $t$ 以下にある．逆に $A_j$ の各点からも距離 $t$ 以下に相手があるように，$B$ に有限個の点を加える．

$A$ の各点から距離 $t/8$ 未満に少なくとも一つがあるように $p_1,\ldots,p_k\in A$ を取る．各 $B\in W_j$ について
\[
 S(B)=\{i\in\{1,\ldots,k\}\mid \rho(p_i,B)\ge t/4\}
\]
とおく．$S(B)$ の値は高々 $2^k$ 通りなので，命題\ref{prop:ball-sum}より，ある $S_j$ について
\[
 \mathcal B_j=\{B\in W_j\mid S(B)=S_j\},\qquad
 \capnum{e_j}(\mathcal B_j)\ge 2^{-k}\capnum{e_j}(W_j)
\]
となる．この集合族には同じ点 $p_i$（$i\in S_j$）を加えればよい．

さらに，$u$ の近くで加える点を変えることにより，互いに離れた像を作る．
$0<\delta<\min\{t/8,(\rho(a,u)-t)/3\}$ を取る．$u$ は非孤立点なので，$\yoopenball{u}{\delta}{\rho}=\{z\in Y\mid\rho(u,z)<\delta\}$ から $p_1,\ldots,p_k$ を除いても，相異なる $2^{k+1}$ 点 $v_1,\ldots,v_{2^{k+1}}$ を選べる．$\rho(a_j,a)<\delta$ ならば全ての $\ell$ について $\rho(v_\ell,D_j)>\delta$ である．各 $\ell$ について
\begin{equation}\label{eq:ball-padding}
 B\longmapsto B\cup\{p_i\mid i\in S_j\}\cup\{v_\ell\}
 \qquad(B\in\mathcal B_j)
\end{equation}
を考える．

$\HausdorffDistance{\rho}(A_j,A)<t/8$ とする．加えた各点から $A_j$ までの距離は $t/4$ 未満である．一方，$A_j$ の各点から距離 $t/4$ 未満にある $p_i$ が存在する．この $p_i$ は像に属するか，$B$ から距離 $t/4$ 未満にある．従って\eqref{eq:ball-padding}の像は $\uball{t}(A_j)$ に含まれる．

$j$ を十分大きく取り，$e_j$ が $\delta$，$t/4$，各 $\rho(v_\ell,p_i)$ および $\ell\ne m$ に対する各 $\rho(v_\ell,v_m)$ より小さいとする．加える点はどれも $B$ から $e_j$ 以上離れているので，補題\ref{lem:ball-add}より\eqref{eq:ball-padding}は $e_j$ で切った距離を保つ．さらに $v_\ell$ は $m\ne\ell$ に対する像のどの元からも $e_j$ 以上離れている．従って系\ref{cor:ball-copies}より
\[
 \capnum{e_j}(\uball{t}(A_j))
 \ge 2^{k+1}\capnum{e_j}(\mathcal B_j)
 \ge 2\capnum{e_j}(W_j)
\]
である．補題\ref{lem:ball-finite}より $\capnum{e_j}(W_j)\ge1$ なので\eqref{eq:ball-gain}を得る．

次に $A$ の各点が $Y$ の孤立点であるとする．$A$ はコンパクトなので有限である．各点を孤立させる正の半径の最小値を取れば，$A$ 自身が冪空間の孤立点であることが分かる．従って十分大きい $j$ について $A_j=A$ である．

有限族 $\{\yoclosedball{z}{t}{\rho}\mid z\in A\}$ の包含に関する極小元 $D=\yoclosedball{a}{t}{\rho}$ を取り，$a_j=a$ とする．$A\not\subseteq D$ なので，この族には $D$ と異なる元がある．$\yoclosedball{z}{t}{\rho}\ne D$ となる各 $z\in A$ に対して，極小性より
\[
 w_z\in\yoclosedball{z}{t}{\rho}\setminus D
\]
を選べる．これらの点の全体を $T$ とする．$T$ は空でない有限集合で，$\rho(D,T)>0$ である．

$B\in\CompactHyperspace(D)$ に対し，$B\cup T\in\uball{t}(A)$ である．実際，$z\in A$ の閉球が $D$ ならば $B$ のどの点も，そうでなければ $w_z$ が，$z$ から距離 $t$ 以下にある．逆向きには $B\subseteq\yoclosedball{a}{t}{\rho}$ と $w_z\in\yoclosedball{z}{t}{\rho}$ を用いればよい．

この像全体から離れた元をもう一つ取る．$w\in T$ を固定する．$w\notin A$ のとき $H=A$ とおく．$w\in A$ のときは小節の冒頭で見たように $0<\rho(w,v)<t$ となる $v$ を選び，$H=(A\setminus\{w\})\cup\{v\}$ とおく．いずれの場合も $H\in\uball{t}(A)$ かつ $\rho(w,H)>0$ である．全ての $B\cup T$ が $w$ を含むので，
\[
 \HausdorffDistance{\rho}(B\cup T,H)\ge\rho(w,H)
\]
となる．$e_j<\min\{\rho(D,T),\rho(w,H)\}$ のとき，補題\ref{lem:ball-add}と命題\ref{prop:ball-separated-sum}より
\[
 \capnum{e_j}(\uball{t}(A))
 \ge\capnum{e_j}(\CompactHyperspace(D))+\capnum{e_j}(\{H\})
 =\capnum{e_j}(\uball{t}(\{a\}))+1
\]
を得る．これで両方の場合に\eqref{eq:ball-gain}が示された．\end{proof}

\subsection{単点集合族の間の最短距離}\label{subsec:ball-nearest}
以下，定理\ref{thm:reconstruction}の $\MetricSpace{X}{d}$，$\MetricSpace{Y}{\rho}$ と $F$ を取る．$X$ と $Y$ の単点集合族を $F$ によって同じ冪空間内に置いて比較する．

\begin{proposition}\label{prop:ball-nearest}
二つの単点集合族の間の最短距離について
\[
 \min_{x\in X,\,y\in Y}\HausdorffDistance{\rho}(F(\{x\}),\{y\})\le c
\]
が成り立つ．
\end{proposition}
\begin{proof}
単点集合を取る写像は等長埋め込みなので，左辺の最小値 $b$ はコンパクト性により達成される．$F$ は等長同型写像なので，$F$ を $F^{-1}$ に替え，二つの空間を交換しても $b$ は変わらない．一方が一点空間ならば他方もそうであり，$b=0$ となる．以下，いずれも二点以上を含むとする．

$b>c$ と仮定して $c<t<b$ を取る．各 $j\in\Nzero$ に対し $e_j=2^{-j}$ とおき，
\[
 q_j=\min\left\{
  \inf_{x\in X}\capnum{e_j}(\uball{t}(\{x\})),
  \inf_{y\in Y}\capnum{e_j}(\uball{t}(\{y\}))
 \right\}
\]
と定める．両空間の単点集合のうち，対応する値が $q_j+1/2$ 未満であるものを一つ選ぶ．無限個の添字で同じ側から選ばれるので，必要ならば二つの空間を交換して部分列を取り，選んだ単点集合を $\{x_j\}$，$x_j\in X$ と書く．以下，部分列でも添字を変えない．

$A_j=F(\{x_j\})$ とおく．$F$ は閉球を同じ半径の閉球に写すので，
\[
 \capnum{e_j}(\uball{t}(A_j))
 =\capnum{e_j}(\uball{t}(\{x_j\}))<q_j+1/2
\]
である．さらに部分列を取って $A_j\to A\in\CompactHyperspace(Y)$ とする．任意の $y\in Y$ に対し\eqref{eq:ball-single}より
\[
 \max_{a\in A}\rho(a,y)
 =\lim_j\HausdorffDistance{\rho}(A_j,\{y\})\ge b>t
\]
である．そこで補題\ref{lem:ball-gain}を適用すると，十分大きい $j$ で $\capnum{e_j}(\uball{t}(A_j))\ge q_j+1$ となり，矛盾を得る．\end{proof}

\subsection{閉球の共通部分と差集合}\label{subsec:ball-inside}
次の補題は，単点集合の像が開球に含まれるという条件を，部分冪空間の等式に変える．この補題では半径と $c$ の大小は問わない．

\begin{lemma}\label{lem:ball-inside}
$x\in X$，$A=F(\{x\})$，$t>0$ とする．もしもある $v\in Y$ について $\max_{a\in A}\rho(a,v)<t$ ならば，任意の $y\in A$ に対して
\[
 \uball{t}(A)=\CompactHyperspace(\yoclosedball{y}{t}{\rho})
\]
が成り立つ．
\end{lemma}
\begin{proof}
$y\in A$ を任意に取り，$V=\uball{t}(A)$，$W=\uball{t}(\{y\})$ とおく．
$\gamma=t-\max_{a\in A}\rho(a,v)>0$ とする．$B\in W$ の各点は $y$ から距離 $t$ 以下にある．もしも $\rho(v,B)\le\gamma$ ならば，$v$ に最も近い $B$ の点は $A$ の全ての点から距離 $t$ 以下にあるので $B\in V$ となる．従って
\[
 B\in W\setminus V\quad\Longrightarrow\quad
 \rho(v,B)>\gamma,\qquad B\cup\{v\}\in W\cap V
\]
である．$\{v\}$ 自身も $W\cap V$ に属し，各 $B\cup\{v\}$ から Hausdorff 距離で $\gamma$ 以上離れている．補題\ref{lem:ball-add}と命題\ref{prop:ball-separated-sum}より，$0<e<\gamma$ ならば
\begin{equation}\label{eq:ball-strict}
 \capnum{e}(W\cap V)\ge\capnum{e}(W\setminus V)+1
\end{equation}
を得る．

ここで $W\setminus V\ne\EmptySet$ と仮定する．$D=\yoclosedball{x}{t}{d}$，$C=F^{-1}(\{y\})$ とおくと，\eqref{eq:ball-single}より
\[
 F^{-1}(V)=\CompactHyperspace(D),\qquad F^{-1}(W)=\uball{t}(C)
\]
である．$F^{-1}(W\setminus V)$ の元を一つ取り，その中から $D$ に属さない点 $z$ を取る．$d(z,C)\le t$ なので，$F^{-1}(W\cap V)$ の各元に $z$ を加えても $\uball{t}(C)$ にとどまる．しかも，得られた集合は $D$ に含まれない．従って点 $z$ の付加は $F^{-1}(W\cap V)$ を $F^{-1}(W\setminus V)$ に写す．$0<e<\min\{\gamma,d(z,D)\}$ を取れば，補題\ref{lem:ball-add}と\ref{lem:ball-monotone}より
\[
 \capnum{e}(W\cap V)\le\capnum{e}(W\setminus V)
\]
となる．両辺は有限なので，これは\eqref{eq:ball-strict}に反する．

以上より全ての $y\in A$ について $\uball{t}(\{y\})\subseteq V$ である．従って $z\in\yoclosedball{y}{t}{\rho}$ ならば $\{z\}\in V$ であり，どの $a\in A$ に対しても $\rho(a,z)\le t$ となる．よって $A$ の各点を中心とする半径 $t$ の閉球は全て一致する．$V$ の各元はこの共通の閉球に含まれるので，逆の包含も従う．\end{proof}

\subsection{定理\ref*{thm:ball-balls}の証明}\label{subsec:ball-proof-balls}
命題\ref{prop:ball-nearest}で得た一つの単点集合から出発する．補題\ref{lem:ball-inside}を少し小さい半径に適用して，開球に含まれるという条件を保つ．

\begin{proof}[定理\ref{thm:ball-balls}の証明]
$t>c$ を固定し，
\[
 G_t=\{x\in X\mid
 \text{ある }v\in Y\text{ について }
 \HausdorffDistance{\rho}(F(\{x\}),\{v\})<t\}
\]
とおく．命題\ref{prop:ball-nearest}より $G_t$ は空でない．$x\in G_t$ を取り，この条件を満たす $v$ を固定する．$d(x,z)<t$ であるような $z\in X$ を任意に取る．
\[
 \max\{d(x,z),\HausdorffDistance{\rho}(F(\{x\}),\{v\})\}<r<t
\]
となる $r$ を取る．$y\in F(\{x\})$ を一つ選べば，補題\ref{lem:ball-inside}より
\[
 F(\{z\})\in\uball{r}(F(\{x\}))
 =\CompactHyperspace(\yoclosedball{y}{r}{\rho})
\]
となる．従って $\HausdorffDistance{\rho}(F(\{z\}),\{y\})\le r<t$ であり，$z\in G_t$ を得る．

これより $G_t$ の指示函数を $t$ 倍した函数は $1$-Lipschitz である．$t>c$ なのでこの函数は定数であり，$G_t=X$ となる．各 $x\in X$ で改めて半径 $t$ に補題\ref{lem:ball-inside}を適用し，\eqref{eq:ball-single}を用いれば\eqref{eq:ball-ballmark}を得る．\end{proof}

\begin{corollary}\label{cor:ball-connected}
もしも $X$ が連結ならば，$F$ は $X$ の単点集合族を $Y$ の単点集合族の上に写す．
\end{corollary}
\begin{proof}
$X$ の連結性と系\ref{cor:ball-scale}より $c(X,d)=c(Y,\rho)=0$ である．$x\in X$ と $y\in F(\{x\})$ を取る．定理\ref{thm:ball-balls}より，全ての $t>0$ で $F(\{x\})\subseteq\yoclosedball{y}{t}{\rho}$ なので $F(\{x\})=\{y\}$ である．$F^{-1}$ にも同じ議論を適用すればよい．\end{proof}
\section{部分冪空間と積の因子}\label{sec:ball-factors}
$c>0$ の場合には，定理\ref{thm:ball-balls}で半径を零まで小さくすることができない．そこで距離を $c$ で切り，$\parts{c}(X)$ の各要素の冪空間を調べる．$F$ が一つの類だけに交わる集合族を同じ形の集合族に写すとは限らない．このため，複数の類に交わる集合族も全て使う．

\subsection{支持を固定した積分解}\label{subsec:ball-product}
有限個の距離空間の直積には，各座標の距離の最大値を取る\emph{最大距離}を入れる．以下の分解は，離れた部分に関する Bandt の積の補題（\cite[第2節，Product lemma，p.~176]{Bandt1986}）に対応する．ここでは各部分の直径に上限を課さず，あらかじめ距離を切る．

\begin{lemma}\label{lem:ball-product}
$\MetricSpace{X}{d}$ を非空コンパクト距離空間とし，$r>0$，$\EmptySet\ne S\subseteq\parts{r}(X)$ とする．このとき
\[
 \MetricSpace{P_S}{\capped{\HausdorffDistance{d}}{r}}
 \to\prod_{C\in S}\Kmetric{C}{\capped{d}{r}},
 \qquad A\longmapsto(A\cap C)_{C\in S}
\]
は等長同型写像である．この写像は各コンパクト部分集合 $E\subseteq X$ に対し $P_S\cap\CompactHyperspace(E)$ を $\prod_{C\in S}\CompactHyperspace(E\cap C)$ の上に写す．
\end{lemma}
\begin{proof}
各 $C$ は閉であり，逆写像は有限個のコンパクト集合の和集合を取る写像である．$A,B\in P_S$，$C\in S$，$a\in A\cap C$ とする．$B\cap C$ は空でなく，$C$ の外の点は $a$ から距離 $r$ 以上にあるので，
\[
 \min\{d(a,B),r\}=\min\{d(a,B\cap C),r\}
\]
である．$a$ に関して最大値を取り，逆向きにも同じ計算をすれば，補題\ref{lem:ball-cut}より
\[
 \min\{\HausdorffDistance{d}(A,B),r\}
 =\max_{C\in S}\HausdorffDistance{\capped{d}{r}}(A\cap C,B\cap C)
\]
を得る．また $A\subseteq E$ は全ての $C\in S$ に対する $A\cap C\subseteq E\cap C$ と同値なので，後半も従う．\end{proof}

\subsection{全ての部分積からの因子の決定}\label{subsec:ball-types}
一つの積の分解を一意に決める必要はない．例えば因子が二つならば，各因子とその積の計三つが，順序を忘れた形で与えられる．以下では，このような情報から各因子に指定された閉集合も合わせて求める．

\begin{definition}\label{def:ball-type}
添字集合 $\Lambda$ を固定する．非空コンパクト距離空間 $M$ に対し，各 $\alpha\in\Lambda$ ごとに $M$ の閉部分集合 $M_\alpha$ を一つ指定する．空集合も許す．二つの空間 $M,W$ の間に全ての $\alpha$ について $M_\alpha$ を $W_\alpha$ の上に写す等長同型写像があるとき，両者は\emph{同じ型}であるという．有限個のこのような空間の積では，各 $\alpha$ について指定された集合の積を指定する．
\end{definition}

有限族 $(M_i)_{i\in I}$ に対し，空でない $S\subseteq I$ ごとの積 $\prod_{i\in S}M_i$ を\emph{部分積}と呼ぶ．部分積の型を数えるときは，一つの $S$ につき一回ずつ数え，同じ型の出現回数をその\emph{重複度}とする．

\begin{lemma}\label{lem:ball-nonempty-types}
もしも全ての因子の全ての指定集合が空でないならば，部分積の型とその重複度から，各因子の型とその重複度が定まる．
\end{lemma}
\begin{proof}
部分積の型が重複度も含めて一致する二つの有限族を取る．一点からなる因子が一方に $l$ 個あるとすると，一点からなる部分積は $2^l-1$ 個である．よって他方にも一点からなる因子が $l$ 個ある．このような因子では全ての指定集合が空間全体なので，これを掛けても型は変わらない．従って一点からなる部分積を除き，残った各型の重複度を $2^l$ で割れば，一点からなる因子を全て除いた後の部分積の型と重複度を得る．

残った因子がなければ証明は終わる．そうでないとき，両側の残った各因子から相異なる二点を一組ずつ選び，それらの距離の最小値を $e>0$ とする．二つ以上の因子からなる部分積を $W$ とし，その中の任意の一因子を $M$ とする．$M$ とは別の座標で，先に選んだ二点を $v,w$ とする．この座標の値を $v$ とする場合と $w$ とする場合のそれぞれで，残りの座標を共通に固定して $M$ の座標だけを動かす．こうして得られる二つの像はそれぞれ $M$ と等長であり，互いに距離 $e$ 以上離れている．従って系\ref{cor:ball-copies}と補題\ref{lem:ball-finite}より
\[
 \capnum{e}(W)\ge 2\capnum{e}(M)>\capnum{e}(M)
\]
となる．

部分積に現れる $\capnum{e}$ の値を小さい順に調べる．最小値を取る部分積は一因子からなる．ある値までに現れる因子の型と重複度が両側で一致したとする．次の値を取る部分積のうち二つ以上の因子からなるものは，既に求めた因子だけで作られる．それらを因子の選び方ごとに数え，その型の重複度を両側から差し引く．残るのはこの値を取る一因子の型と重複度であり，両側で一致する．値は有限個なので，これで全ての因子を得る．\end{proof}

\begin{proposition}\label{prop:ball-types}
指定集合に空集合を許しても，部分積の型とその重複度から，各因子の型とその重複度が定まる．
\end{proposition}
\begin{proof}
部分積の型と重複度の一致する二つの有限族を取る．指定集合を持つ空間 $M$ に対し
\[
 J(M)=\{\alpha\in\Lambda\mid M_\alpha\ne\EmptySet\}
\]
とおく．$\Lambda$ が無限でも，両側の因子に現れる $J(M)$ は合わせて有限種類である．

その一つ $J$ を固定し，$J\subseteq J(W)$ となる部分積 $W$ だけを残す．積の指定集合が空でないための必要十分条件は，各因子の対応する指定集合が空でないことである．従って残るのは $J\subseteq J(M)$ となる因子 $M$ から作られる全ての部分積である．$J$ の外の指定を忘れると，補題\ref{lem:ball-nonempty-types}により，これらの因子の $J$ 上の型は重複度も含めて両側で一致する．

実際に現れる $J$ を包含に関して極大なものから順に取り除きながら調べる．$J(M)\supsetneq J$ となる因子の型は既に全ての添字について求まっているので，それらの指定を $J$ に制限し，直前に得た型の重複度から差し引く．残った因子は $J(M)=J$ を満たし，$J$ の外の指定集合は全て空である．従ってこれらの因子についても，全ての添字に関する型と重複度が両側で一致する．\end{proof}

\subsection{印を保つ因子の対応}\label{subsec:ball-matching}
定理\ref{thm:reconstruction}の仮定の下で，印全体を定義\ref{def:ball-type}の添字集合とする．

\begin{proposition}\label{prop:ball-factors}
もしも $c>0$ ならば，全単射 $\sigma\colon\parts{c}(X)\to\parts{c}(Y)$ と，各 $C\in\parts{c}(X)$ に対する等長同型写像
\[
 G_C\colon\Kmetric{C}{\capped{d}{c}}
 \to\Kmetric{\sigma(C)}{\capped{\rho}{c}}
\]
が存在し，任意の $(E,L)\in\SubspacePairs{F}$ と $C\in\parts{c}(X)$ に対して
\begin{equation}\label{eq:ball-factor-marks}
 G_C(\CompactHyperspace(E\cap C))
 =\CompactHyperspace(L\cap\sigma(C))
\end{equation}
が成り立つ．
\end{proposition}
\begin{proof}
各 $C\in\parts{c}(X)$ に対して $\Kmetric{C}{\capped{d}{c}}$ を一因子とし，印 $(E,L)$ ごとに $\CompactHyperspace(E\cap C)$ を指定する．$Y$ 側では各 $D\in\parts{c}(Y)$ に対して $\Kmetric{D}{\capped{\rho}{c}}$ を一因子とし，同じ印に対して $\CompactHyperspace(L\cap D)$ を指定する．

命題\ref{prop:ball-support}より，$F$ は $X$ 側の支持を固定した集合族 $P_S$ の全体と $Y$ 側のそのような集合族の全体との間に全単射を誘導する．$F(P_S)=P_T$ ならば，$F$ は $c$ で切った距離を保ち，任意の印 $(E,L)$ について
\[
 F(P_S\cap\CompactHyperspace(E))=P_T\cap\CompactHyperspace(L)
\]
となる．従って補題\ref{lem:ball-product}より，両側の部分積の型は重複度も含めて一致する．命題\ref{prop:ball-types}より，同じ型の因子を一対一に対応させることができる．その対応を $\sigma$ とし，同じ型であることを与える写像を各組で一つ選んで $G_C$ とすれば，\eqref{eq:ball-factor-marks}を得る．\end{proof}
\section{距離の差を抑える関数と定理\ref*{thm:reconstruction}の別証明}\label{sec:ball-recovery}
以下，定理\ref{thm:reconstruction}の $\MetricSpace{X}{d}$，$\MetricSpace{Y}{\rho}$ と $F$ を取る．式\eqref{eq:ball-split}の二項に対する評価を合わせるには，二つの評価を同じ点の組で小さくする必要がある．このために，大きい距離について同じ値を与える点の集合が印を定めることを示す．

\subsection{距離のうち \texorpdfstring{$c$}{c} を超える部分}\label{subsec:ball-large}
$x\in X$，$y\in Y$ に対し，$\CompactHyperspace(X)$ 上の二つの連続函数を
\[
 u_x(A)=\pos{\HausdorffDistance{d}(\{x\},A)-c},\qquad
 v_y(A)=\pos{\HausdorffDistance{\rho}(\{y\},F(A))-c}
\]
と定める．これらの一様距離を
\[
 \Gamma(x,y)=\norm{u_x-v_y}_\infty
 =\max_{A\in\CompactHyperspace(X)}\abs{u_x(A)-v_y(A)}
\]
と書く．三角不等式より $\norm{u_x-u_z}_\infty\le d(x,z)$，$\norm{v_y-v_w}_\infty\le\rho(y,w)$ である．従って $\Gamma$ は各変数について $1$-Lipschitz である．

\begin{lemma}\label{lem:ball-same}
もしも $y\in F(\{x\})$ または $x\in F^{-1}(\{y\})$ ならば，$u_x=v_y$ である．特に $\{u_x\mid x\in X\}=\{v_y\mid y\in Y\}$ が成り立つ．
\end{lemma}
\begin{proof}
$y\in F(\{x\})$ とする．任意の $A\in\CompactHyperspace(X)$ と $r>0$ について，\eqref{eq:ball-single}と定理\ref{thm:ball-balls}より
\[
 \begin{aligned}
 u_x(A)\le r
 &\ \Longleftrightarrow\ A\in\CompactHyperspace(\yoclosedball{x}{c+r}{d})\\
 &\ \Longleftrightarrow\ F(A)\in\CompactHyperspace(\yoclosedball{y}{c+r}{\rho})
 \ \Longleftrightarrow\ v_y(A)\le r
 \end{aligned}
\]
となる．両者は非負なので値が一致する．$x\in F^{-1}(\{y\})$ の場合は $F^{-1}$ と $F(A)$ に同じ議論を適用する．各単点集合の像も逆像も空でないので，函数族の一致を得る．\end{proof}

\begin{lemma}\label{lem:ball-large}
任意の $x,z\in X$，$y,w\in Y$ について
\begin{equation}\label{eq:ball-large}
 \abs*{\pos{d(x,z)-c}-\pos{\rho(y,w)-c}}
 \le\Gamma(x,y)+\Gamma(z,w)
\end{equation}
が成り立つ．
\end{lemma}
\begin{proof}
$B=F^{-1}(\{y\})$ とおく．$F$ の等長性と距離の対称性より
\[
 v_y(\{z\})=\pos{\HausdorffDistance{\rho}(\{y\},F(\{z\}))-c}=u_z(B)
\]
である．従って\eqref{eq:ball-large}の左辺は
\[
 \abs{u_x(\{z\})-v_w(B)}
 \le\abs{u_x(\{z\})-v_y(\{z\})}+\abs{u_z(B)-v_w(B)}
\]
と評価できる．右辺の各項に $\Gamma$ の定義を用いればよい．\end{proof}

\subsection{同じ函数を与える点の集合}\label{subsec:ball-level}
補題\ref{lem:ball-same}の共通の函数族から $g$ を一つ取り，
\[
 E_g=\{x\in X\mid u_x=g\},\qquad L_g=\{y\in Y\mid v_y=g\}
\]
とおく．これらは空でないコンパクト集合である．次の補題では，$A\subseteq E_g$ を判定するために，単点集合と，$A$ に一点を加えた集合を使う．

\begin{lemma}\label{lem:ball-tests}
$A\in\CompactHyperspace(X)$ に対して，$A\subseteq E_g$ となるための必要十分条件は，全ての $B\in\CompactHyperspace(X)$ について
\begin{equation}\label{eq:ball-tests}
 \pos{\HausdorffDistance{d}(A,B)-c}=g(B)
\end{equation}
が成り立つことである．
\end{lemma}
\begin{proof}
$x\in E_g$ を一つ固定する．$A\subseteq E_g$ とすると，任意の $z\in X$ に対して
\[
 \pos{d(a,z)-c}=g(\{z\})=\pos{d(x,z)-c}\qquad(a\in A)
\]
である．左辺は $a$ によらないので，任意の $B\in\CompactHyperspace(X)$ に対して，$a\in A$ に関する最小値を取り，次に $z\in B$ に関する最大値を取ると
\[
 \max_{z\in B}\pos{d(z,A)-c}
 =\max_{z\in B}\pos{d(x,z)-c}=g(B)
\]
となる．逆向きにも，各 $a\in A$ に対する $\pos{d(a,B)-c}$ はこの最大値以下である．従って\eqref{eq:ball-tests}が成り立つ．

逆に\eqref{eq:ball-tests}を仮定する．$B=A$ とすれば $g(A)=0$ である．$z\in X$ を取り，$B=\{z\}$ と $B=A\cup\{z\}$ を順に代入すると
\[
 \begin{aligned}
 \max_{a\in A}\pos{d(a,z)-c}&=g(\{z\}),\\
 \min_{a\in A}\pos{d(a,z)-c}&=g(A\cup\{z\})
 =\max\{g(A),g(\{z\})\}=g(\{z\})
 \end{aligned}
\]
を得る．第二式では $\HausdorffDistance{d}(A,A\cup\{z\})=d(z,A)$ と $g=u_x$ を用いた．よって各 $a\in A$ について $u_a$ と $u_x$ は全ての単点集合で一致する．式\eqref{eq:ball-single}より一般のコンパクト集合での値はその各点での値の最大値であるから，$u_a=u_x$ となる．従って $A\subseteq E_g$ である．\end{proof}

\begin{proposition}\label{prop:ball-level}
任意の $g\in\{u_x\mid x\in X\}$ に対して $(E_g,L_g)\in\SubspacePairs{F}$ である．
\end{proposition}
\begin{proof}
$\CompactHyperspace(Y)$ 上の函数 $g\circ F^{-1}$ を考える．$g=v_y$ となる $y$ を取れば，これは $B\mapsto\pos{\HausdorffDistance{\rho}(\{y\},B)-c}$ であり，同じ函数を与える点全体は $L_g$ である．$F$ は全射で距離を保つので，\eqref{eq:ball-tests}は全ての $B\in\CompactHyperspace(Y)$ について
\[
 \pos{\HausdorffDistance{\rho}(F(A),B)-c}=(g\circ F^{-1})(B)
\]
となることと同値である．両空間で補題\ref{lem:ball-tests}を用いれば $A\subseteq E_g$ と $F(A)\subseteq L_g$ は同値であり，結論を得る．\end{proof}

\subsection{二つの距離の差の評価}\label{subsec:ball-function}
次の命題で $k(x,y)$ は，$x$ と $y$ を対応させたときの距離の誤差を抑える．各印の中で $k$ の値が小さい相手を両側から選べるようにする．

\begin{proposition}\label{prop:ball-function}
任意の $\varepsilon>0$ に対して，以下を満たす函数 $k\colon X\times Y\to[0,\infty)$ が存在する．
\begin{enumerate}
\renewcommand{\theenumi}{(\arabic{enumi})}
\renewcommand{\labelenumi}{\textup{(\arabic{enumi})}}
 \item\label{cond:ball-lipschitz} $k$ は各変数について $1$-Lipschitz である．
 \item\label{cond:ball-error} 任意の $x,z\in X$ と $y,w\in Y$ について
 \begin{equation}\label{eq:ball-error}
  \abs{d(x,z)-\rho(y,w)}\le k(x,y)+k(z,w)
 \end{equation}
 が成り立つ．
 \item\label{cond:ball-mark} 任意の $(E,L)\in\SubspacePairs{F}$ について，各 $x\in E$ に対して $k(x,y)\le\varepsilon/2$ となる $y\in L$ が存在し，各 $y\in L$ に対して $k(x,y)\le\varepsilon/2$ となる $x\in E$ が存在する．
\end{enumerate}
\end{proposition}
\begin{proof}
$\varepsilon$ を固定する．空間と冪空間の等長同型写像を動かして，$\Card(\parts{\varepsilon}(X))$ に関する強い帰納法を用いる．

まず $c\le\varepsilon$ とする．この場合には
\[
 k(x,y)=\Gamma(x,y)+c/2
\]
とおく．$\Gamma$ は各変数について $1$-Lipschitz である．式\eqref{eq:ball-split}で切断した二つの距離の差の絶対値は高々 $c$ なので，\eqref{eq:ball-large}と合わせて\eqref{eq:ball-error}を得る．印 $(E,L)$ と $x\in E$ に対して $y\in F(\{x\})\subseteq L$ を取ると，補題\ref{lem:ball-same}より $\Gamma(x,y)=0$ である．逆向きには $y\in L$ に対して $x\in F^{-1}(\{y\})\subseteq E$ を取ればよい．いずれも $k(x,y)=c/2\le\varepsilon/2$ となる．特に $\Card(\parts{\varepsilon}(X))=1$ ならば $c\le\varepsilon$ なので，帰納法の最初の場合が示された．

次に $c>\varepsilon$ とし，類の個数が真に少ない場合に結論が成り立つと仮定する．補題\ref{lem:ball-critical}より $\parts{c}(X)$ は二つ以上の要素を持つ．各 $C\in\parts{c}(X)$ について
\[
 \parts{\varepsilon}(C,\capped{d}{c})
 =\{B\in\parts{\varepsilon}(X)\mid B\subseteq C\}
\]
である．実際，距離を $c$ で切っても $\{0,\varepsilon\}$ に値を取る $1$-Lipschitz 函数は変わらない．また $C$ 上のそのような函数は $C$ の外で零とおけば $X$ に延長できる．逆に $X$ 上の函数は $C$ に制限でき，補題\ref{lem:ball-partition}より $\parts{\varepsilon}(X)$ の各要素は一つの $c$ の類に含まれる．他の $c$ の類にも $\varepsilon$ の類があるので，左辺の要素数は $\Card(\parts{\varepsilon}(X))$ より真に小さい．

命題\ref{prop:ball-factors}で得た各 $G_C$ に帰納仮定を適用し，$C\times\sigma(C)$ 上の函数 $k_C$ を取る．$k_C$ は $c$ を超える値を全て $c$ に置き換えてよい．実際，切断距離に対する\eqref{eq:ball-error}の左辺は高々 $c$ であり，右辺の一項でも $c$ になれば不等式が成り立つ．この置き換えで条件 (1)，(3) も保たれる．

$x\in C$ のとき
\[
 a(x,y)=
 \begin{cases}
 k_C(x,y)&\text{もしも }y\in\sigma(C)\text{ ならば},\\
 c&\text{もしも }y\notin\sigma(C)\text{ ならば}
 \end{cases}
\]
と定める．任意の $x,z\in X$，$y,w\in Y$ に対して
\begin{equation}\label{eq:ball-small}
 \abs*{\min\{d(x,z),c\}-\min\{\rho(y,w),c\}}
 \le a(x,y)+a(z,w)
\end{equation}
となる．実際，二つの点対の一方でも対応する類の積に入らなければ，右辺は $c$ 以上である．両方が同じ $C\times\sigma(C)$ に入るときは帰納仮定を用いる．異なる二つの類の積にそれぞれ入るときは $\sigma$ の単射性より二つの切断距離がともに $c$ となる．

$\ell=a+\Gamma$ とおく．式\eqref{eq:ball-split}，\eqref{eq:ball-large}と\eqref{eq:ball-small}より $\ell$ は条件 (2) を満たす．次に，$\ell$ が条件 (3) を満たすことを示す．印 $(E,L)$ を一つ取り，$x\in E\cap C$ とする．$g=u_x$ とおくと，命題\ref{prop:ball-level}より $(E_g,L_g)$ も印である．$F$ は全単射であり，$\CompactHyperspace(E\cap E_g)=\CompactHyperspace(E)\cap\CompactHyperspace(E_g)$ なので，$(E\cap E_g,L\cap L_g)$ も印となる．式\eqref{eq:ball-factor-marks}より
\[
 (E\cap E_g\cap C,\ L\cap L_g\cap\sigma(C))\in\SubspacePairs{G_C}
\]
である．左側に $x$ が属するので，帰納仮定の条件 (3) より，右側に $k_C(x,y)\le\varepsilon/2$ となる $y$ が存在する．この $y$ は $L_g$ にも属するので，$\Gamma(x,y)=0$ である．従って $\ell(x,y)\le\varepsilon/2$ となる．逆向きには，$y\in L$ に対して $y\in\sigma(C)$ となる $C$ と $g=v_y$ を取る．同じ印の右側に $y$ が属するので，左側に $k_C(x,y)\le\varepsilon/2$ となる $x$ があり，やはり $\Gamma(x,y)=0$ である．

最後に，条件 (1) を得るため
\[
 k(x,y)=\inf_{u\in X,\,v\in Y}
 \bigl(\ell(u,v)+d(x,u)+\rho(y,v)\bigr)
\]
とおく．下限を取る各函数は各変数について $1$-Lipschitz なので $k$ もそうであり，$0\le k\le\ell$ より条件 (3) も保たれる．任意の $u,p\in X$ と $v,q\in Y$ について，三角不等式と $\ell$ に対する条件 (2) から
\[
 \begin{aligned}
 \abs{d(x,z)-\rho(y,w)}
 &\le\abs{d(u,p)-\rho(v,q)}+d(x,u)+d(z,p)+\rho(y,v)+\rho(w,q)\\
 &\le\ell(u,v)+d(x,u)+\rho(y,v)\\
 &\quad+\ell(p,q)+d(z,p)+\rho(w,q)
 \end{aligned}
\]
が成り立つ．$(u,v)$ と $(p,q)$ について独立に下限を取れば\eqref{eq:ball-error}を得る．以上で帰納法が完了する．\end{proof}

\subsection{定理\ref*{thm:reconstruction}の証明}\label{subsec:ball-proof-recover}
命題\ref{prop:ball-function}で得た函数の値が小さい点対を集める．$X\times Y$ には最大距離を入れ，二つの座標射影をそれぞれ $\projection_X,\projection_Y$ と書く．

\begin{definition}\label{def:ball-correspondence}
$R\subseteq X\times Y$ が $\projection_X(R)=X$ と $\projection_Y(R)=Y$ を満たすとき，$R$ を $X$ と $Y$ の間の\emph{対応}と呼ぶ．閉集合である対応を\emph{閉対応}と呼び，その\emph{歪み}を
\[
 \dis R=\max_{(x,y),(z,w)\in R}\abs{d(x,z)-\rho(y,w)}
\]
と定める．$E\subseteq X$ と $L\subseteq Y$ に対し
\begin{equation}\label{eq:ball-hit}
 \projection_X(R\cap(E\times L))=E,\qquad
 \projection_Y(R\cap(E\times L))=L
\end{equation}
が成り立つとき，$R$ は $E$ と $L$ を\emph{結ぶ}という．全ての印の両集合を結ぶ閉対応の全体を $\markedrel{F}$ と書く．
\end{definition}

\begin{lemma}\label{lem:ball-compact}
$\markedrel{F}$ は $\CompactHyperspace(X\times Y)$ の空でないコンパクト部分集合である．
\end{lemma}
\begin{proof}
$X\times Y$ 自身が全ての印の両集合を結ぶ．固定したコンパクト集合と交わるという条件は Hausdorff 距離に関して閉である．実際，その集合と交わらないコンパクト集合は，その集合が空でなければそこから正の距離だけ離れている．各印 $(E,L)$ に対して\eqref{eq:ball-hit}は，各 $x\in E$ について $\{x\}\times L$ と交わり，各 $y\in L$ について $E\times\{y\}$ と交わることと同値である．$(X,Y)$ も印なので，これら全ての閉条件の共通部分が $\markedrel{F}$ である．従って冪空間のコンパクト性より $\markedrel{F}$ はコンパクトである．\end{proof}

\begin{lemma}\label{lem:ball-distortion}
閉対応全体の上で歪みを与える函数 $\dis$ は Hausdorff 距離に関して $4$-Lipschitz である．
\end{lemma}
\begin{proof}
二つの閉対応の Hausdorff 距離を $b$ とする．一方の二つの点対を他方の点対でそれぞれ距離 $b$ 以内に近似すると，各座標の二点間の距離は高々 $2b$ しか変わらない．逆向きにも同じ評価を使えば，二つの歪みの差の絶対値は高々 $4b$ である．\end{proof}

\begin{proof}[定理\ref{thm:reconstruction}の証明]
各 $n\in\Nzero$ に対し，命題\ref{prop:ball-function}で $\varepsilon=2^{-n}$ として得た函数を $k_n$ とする．その劣位集合
\[
 R_n=\{(x,y)\in X\times Y\mid k_n(x,y)\le 2^{-n-1}\}
\]
を取る．条件 (1) より $k_n$ は連続なので $R_n$ は閉である．条件 (3) より $R_n$ は全ての印の両集合を結び，特に $(X,Y)$ について両射影が全射である．従って $R_n\in\markedrel{F}$ である．条件 (2) より $\dis R_n\le 2^{-n}$ を得る．

補題\ref{lem:ball-compact}より，ある部分列 $\{R_{n_j}\}_{j\in\Nzero}$ は $\markedrel{F}$ の元 $R$ に収束する．補題\ref{lem:ball-distortion}より
\[
 \dis R=\lim_{j\to\infty}\dis R_{n_j}=0
\]
となる．従って $(x,y),(z,w)\in R$ ならば $d(x,z)=\rho(y,w)$ となる．特に $x=z$ と $y=w$ は同値である．両射影が全射なので，各 $x\in X$ と対になる唯一の $y\in Y$ を $f(x)$ と定めれば，$f$ は $X$ から $Y$ への等長同型写像である．

任意の印 $(E,L)$ に対し，$R$ が $E$ と $L$ を結ぶので $f(E)\subseteq L$ と $L\subseteq f(E)$ が同時に成り立つ．よってこの一つの $f$ が\eqref{eq:marks}を満たす．\end{proof}

\section{孤立点と非孤立点を結ぶ対応}\label{sec:ball-category}
Baire 空間の空でない開閉集合は，どのコミーガー集合とも交わる．従って孤立点に関する条件が空でない開閉集合を定め，非孤立点に関する条件がコミーガー集合を定めれば，両条件を同時に満たす元を取れる．ここでは $\markedrel{F}$ において，この二つの条件がそれぞれどのような集合を定めるかを調べる．

\subsection{孤立点についての条件}\label{subsec:ball-isolated}
非空コンパクト距離空間 $\MetricSpace{Z}{\eta}$ の孤立点全体を $I(Z)$，非孤立点全体を $\noniso(Z)$ と書く．$p\in I(X)$ と $q\in I(Y)$ を固定すると，
\[
 \{R\in\markedrel{F}\mid (p,q)\in R\}
\]
は開閉集合である．実際，固定した一点集合と交わるという条件は閉であり，この一点集合が開でもあることから，交わるという条件も開である．無限個の開閉集合の共通部分は開とは限らない．しかし，孤立点どうしを結ぶことは以下の印から直接従う．

\begin{lemma}\label{lem:ball-isolated}
$r>0$ に対して
\[
 \iso{r}(Z)=\{z\in Z\mid
 \text{全ての }v\in Z\setminus\{z\}\text{ について }\eta(z,v)\ge r\}
\]
とおく．このとき $\iso{r}(\CompactHyperspace(Z))=\CompactHyperspace(\iso{r}(Z))$ である．
\end{lemma}
\begin{proof}
$\iso{r}(Z)$ は全有界性により有限である．$A\in\CompactHyperspace(\iso{r}(Z))$ とし，$\HausdorffDistance{\eta}(A,B)<r$ とする．$A$ の各点から距離 $r$ 未満にある点はその点自身に限るので，$A\subseteq B$ と $B\subseteq A$ がともに従う．

逆に $A\in\CompactHyperspace(Z)$ が $\iso{r}(Z)$ の外の点 $a$ を含むとする．$0<\eta(a,v)<r$ となる $v$ を取る．$A$ が無限ならば，$A$ の有限部分集合で $A$ を Hausdorff 距離 $r$ 未満に近似できる．$A$ が有限で $v\notin A$ ならば $A\cup\{v\}$ を，$v\in A$ ならば $A\setminus\{a\}$ を取る．いずれの場合も $A$ と異なる冪空間の元で，$A$ から距離 $r$ 未満にあるものが得られる．\end{proof}

\begin{corollary}\label{cor:ball-isolated}
全ての $R\in\markedrel{F}$ は $I(X)$ と $I(Y)$ を結ぶ．
\end{corollary}
\begin{proof}
等長同型写像 $F$ は両冪空間の $\iso{r}$ を対応させるので，補題\ref{lem:ball-isolated}より $(\iso{r}(X),\iso{r}(Y))$ は印である．従って $R$ は各 $r>0$ でこの二つの集合を結ぶ．$I(Z)=\bigcup_{n\in\Nzero}\iso{2^{-n}}(Z)$ より結論を得る．\end{proof}

\subsection{非孤立点についての閉条件}\label{subsec:ball-nonisolated}
$\varepsilon>0$ を固定し，$\markedrel{F}$ の中で歪みが $\varepsilon$ 未満のものを考える．補題\ref{lem:ball-compact}と\ref{lem:ball-distortion}より，この部分空間はコンパクト距離空間の開部分空間なので Baire 空間である．歪みが $\varepsilon$ 以下のものを取ればコンパクトであり，やはり Baire 空間である．ここで\emph{コミーガー集合}とは，補集合が可算個の疎集合の和集合であるような集合をいう．\emph{疎集合}とは閉包の内部が空の集合のことである．

$\noniso(X)$ と $\noniso(Y)$ はコンパクトなので，これらを結ぶという条件は補題\ref{lem:ball-compact}の証明と同じ理由で閉である．Baire 空間ではコミーガー集合は稠密である．従ってこの条件がコミーガー集合を定めるには，考えている部分空間の全ての元がこの条件を満たす必要がある．次の例では，空間と写像を固定したまま，どれほど歪みを小さく制限してもこの条件を満たさない閉対応が残る．

\begin{example}\label{ex:ball-category}
ある非空コンパクト距離空間 $\MetricSpace{Z}{\eta}$ とその冪空間の等長自己同型写像 $F$ が存在し，各 $n\in\Nzero$ に対して以下を満たす $R_n\in\markedrel{F}$ が存在する．
\begin{enumerate}
\renewcommand{\theenumi}{(\arabic{enumi})}
\renewcommand{\labelenumi}{\textup{(\arabic{enumi})}}
 \item\label{cond:ball-category-distortion} $\dis R_n=2^{-n}$ である．
 \item\label{cond:ball-category-diagonal} 全ての $p\in I(Z)$ に対して $(p,p)\in R_n$ である．
 \item\label{cond:ball-category-nonisolated} $R_n$ は $\noniso(Z)$ と $\noniso(Z)$ を結ばない．
\end{enumerate}
\end{example}
\begin{proof}
各 $n\in\Nzero$ について $r_n=2^{-n}$ とおく．長さ $r_n$ の閉区間 $C_n$ に一点 $p_n$ を加え，$p_n$ から $C_n$ の各点までの距離を $r_n$ とした空間を $Z_n$ とする．互いに素な $Z_n$ の和集合にさらに一点 $o$ を加えた集合を $Z$ とする．各 $Z_n$ の中では上の距離を使い，
\[
 \begin{aligned}
  \eta(x,o)&=r_n &&(x\in Z_n),\\
  \eta(x,y)&=\max\{r_n,r_m\} &&(x\in Z_n,\ y\in Z_m,\ n\ne m)
 \end{aligned}
\]
と定める．異なる部分に属する三点では最大値の定義から三角不等式が従う．二点が同じ $Z_n$ に属するときは，その直径が $r_n$ であり，外の点からの距離が一定で $r_n$ 以上であることを使えばよい．各 $Z_n$ はコンパクトであり，添字が無限大に向かう点列は $o$ に収束するので，$Z$ はコンパクトである．孤立点はちょうど各 $p_n$ である．

各 $Z_n$ の冪空間で，$\{p_n\}$ を固定し，空でないコンパクト集合 $B\subseteq C_n$ と $B\cup\{p_n\}$ を交換する．これは等長な対合である．実際，$\CompactHyperspace(C_n)$ の中の距離は両方の集合に $p_n$ を加えても変わらない．一方にだけ $p_n$ が入るときの距離も，$\{p_n\}$ とそれ以外の元との距離も $r_n$ である．

$A\in\CompactHyperspace(Z)$ の各 $A\cap Z_n$ が空でなければこの対合を施し，空の交わりと $o$ の所属は変えない．得られた集合を $F(A)$ とする．無限個の $Z_n$ に交わる閉集合は $o$ を含む．交わる添字の集合が変わらず，各 $Z_n$ 内の像はコンパクトなので，$F(A)$ はコンパクトである．また $F$ は対合である．

二つの集合がともに $Z_n$ に交わるとき，各交わりの点から相手までの距離を求めるには $Z_n$ の中だけを見ればよい．外の点までの距離は $r_n$ 以上だからである．片方だけが $Z_n$ に交わるとき，その交わりの各点から相手までの距離は，相手が交わる部分の添字と $o$ の所属だけで決まる．$o$ から相手までの距離も同様である．これらの距離の上限を両方向に取れば，各 $Z_n$ 内の対合の等長性から $F$ の等長性が従う．

次に印を求める．$(E,L)\in\SubspacePairs{F}$ とする．$F$ は $\{o\}$ と各 $\{p_n\}$ を固定し，$x\in C_n$ に対して $F(\{x\})=\{x,p_n\}$ である．従って $E\subseteq L$ であり，$F^{-1}=F$ より逆の包含も成り立つ．さらに
\begin{equation}\label{eq:ball-anchor}
 E\cap C_n\ne\EmptySet\quad\Longrightarrow\quad p_n\in E
 \qquad(n\in\Nzero)
\end{equation}
となる．逆に，コンパクト集合 $E$ が\eqref{eq:ball-anchor}を満たせば，$E$ の部分集合に上の交換を施しても $E$ に含まれる．対合性より $(E,E)$ は印である．

各 $n$ で
\[
 R_n=\{(z,z)\mid z\in Z\setminus C_n\}
 \cup(C_n\times\{p_n\})\cup(\{p_n\}\times C_n)
\]
とおく．$C_n$ は開閉集合なので $R_n$ は閉対応である．式\eqref{eq:ball-anchor}よりどの印の両集合も結ぶ．実際，$E$ のうち $C_n$ に属する各点には $p_n$ が，それ以外の各点にはその点自身が，両方向で相手となる．

$Z_n$ の外の点から $Z_n$ 内の点までの距離は一定であり，$Z_n$ の直径は $r_n$ なので，$\dis R_n\le r_n$ である．$x\in C_n$ に対して $(p_n,p_n)$ と $(x,p_n)$ で等号に達する．全ての孤立点は自分自身と対になるが，$C_n$ の各点の相手は孤立点 $p_n$ だけである．従って三条件が全て成り立つ．\end{proof}

例\ref{ex:ball-category}で $2^{-n}<\varepsilon$ となる $n$ を取る．非孤立点どうしを結ばない閉対応の全体は，この $R_n$ を含む空でない開集合である．従って歪みが $\varepsilon$ 未満のときも，$\varepsilon$ 以下のときも，非孤立点を結ぶ条件はコミーガー集合を定めない．他方，この例の $R_n$ は対角集合に収束する．定理\ref{thm:reconstruction}の証明でも，極限で得られる等長同型写像が孤立点と非孤立点をそれぞれ保つ．

\section{全台測度の族と閉球の半径}\label{sec:plan-intro}
定理\ref{thm:reconstruction}の別証明として，点 $x_i$ に一点を割り当てる前に，その像の候補の上の確率測度 $\gamma_i$ を割り当てる．二点間の距離の誤差を標本について平均し，最小値が零ならば全ての $\gamma_i$ が一点に集中することを用いる．

全ての印に対して $f(E)=L$ となる等長同型写像 $f$ の全体を $\BaseMaps{F}$ と書く．
この集合の元は，後で定める変分問題の最小値を与える確率測度の族と一対一に対応する（定理\ref{thm:plan-optimizers}）．

\subsection{輸送計画と閉球の確率}\label{subsec:plan-two-laws}
点対 $(x,y),(z,w)\in X\times Y$ の間で距離の差
\[
 \Delta((x,y),(z,w))=\abs{d(x,z)-\rho(y,w)}
\]
を考える．Mémoli は二つの周辺測度を指定した結合測度について，この差のべきの積分を用いて Gromov--Wasserstein 距離を調べた．特に，費用が零のときに台から等長同型写像を得る議論が，Mémoli の論文にある（\cite[Lemma~10.4，Theorem~5.1(a)の証明，pp.~474--475]{Memoli2011}）．

本部では各時刻に第一周辺測度を指定する．稠密列の各点 $x_i$ に確率測度 $\gamma_i$ を割り当て，印 $(E_i,L_i)$ と $x_i\in E_i$ が指定されたときには $\gamma_i$ の台を $L_i$ に含める．輸送計画から有限個の点対を取り，それらの間の $\Delta$ の最大値を測る．全ての時刻に同じ族を使い，印の条件の下でこの最大値の期待値を零にできることが定理\ref{thm:plan-zero}の内容である．第二周辺測度は最小値を与える族とともに決まる．

第二周辺測度から $f$ を求めるため，閉球の確率を求める．$t>0$ とし，$\MetricSpace{X}{d}$ 上の Borel 確率測度 $\mu$ に対して，$\CompactHyperspace(X)$ 上の確率測度を
\begin{equation}\label{eq:plan-lift}
 \liftlaw{t}(\mu)=\frac{1}{\exp(t)-1}
 \sum_{k=1}^\infty\frac{t^k}{k!}(s_k)\Pushforward\mu^{\otimes k},
 \qquad s_k(z_0,\ldots,z_{k-1})=\{z_0,\ldots,z_{k-1}\}
\end{equation}
と定める．ここで $s_k\colon X^k\to\CompactHyperspace(X)$ による像測度を $(s_k)\Pushforward\mu^{\otimes k}$ と書いた．この操作を確率測度の冪空間への\emph{持ち上げ}と呼ぶ．
$A\in\CompactHyperspace(X)$ を中心とする半径 $r$ の冪空間の閉球を $\uball{r}(A)$ と書く．
$\CompactHyperspace(X)$ 上の確率測度 $Q$ に対し
\begin{equation}\label{eq:plan-radius}
 \theta(t)=\frac{1}{1+\exp(t/2)},\qquad
 \obs{t}{d}(Q,A)=\inf\{r\ge0\mid Q(\uball{r}(A))>\theta(t)\}
\end{equation}
と定める．$Y$ 側でも同じ記号を用い，距離を $\rho$ として区別する．

\begin{theorem}[同じ時刻の二つの閉球の半径]\label{thm:plan-cross}
$\MetricSpace{X}{d}$ を非空コンパクト距離空間とする．このとき，$X$ 上の全台確率測度の族 $\{\mu_t\}_{t>0}$ で，全変動距離に関して連続であり，かつ次の性質を持つものが存在する．任意のコンパクト距離空間 $\MetricSpace{Y}{\rho}$ と等長同型写像 $f\colon\MetricSpace{X}{d}\to\MetricSpace{Y}{\rho}$ を取る．
$Q_t^X=\liftlaw{t}(\mu_t)$，$Q_t^Y=\liftlaw{t}(f\Pushforward\mu_t)$ とおくと，任意の $A\in\CompactHyperspace(X)$，$B\in\CompactHyperspace(Y)$ と $S>0$ に対して
\begin{equation}\label{eq:plan-cross}
 \min_{a\in A,\,b\in B}\rho(f(a),b)
 =\inf_{t>S}\bigl(\obs{t}{d}(Q_t^X,A)+\obs{t}{\rho}(Q_t^Y,B)\bigr)
\end{equation}
が成り立つ．
\end{theorem}

定理\ref{thm:plan-cross}を\hyperref[subsec:plan-proof-cross]{第\ref*{subsec:plan-proof-cross}小節}で証明する．
右辺を計算するには，二つの冪空間の距離と時刻を付けた二つの測度の族があればよい．測度 $\mu_t$ には第\ref{subsec:plan-enumerate}小節で構成する枚挙的確率測度流を用いる．各時刻にどの点を指定したかを知る必要はない．系\ref{cor:plan-decode}で単点集合と $f$ を求め，系\ref{cor:plan-isomobs}で二つの等長同型写像の一様距離を求める．
\section{有限点列と Poisson 標本の費用}\label{sec:plan-prelim}
\subsection{確率測度と有限標本}\label{subsec:plan-sample}
非空コンパクト距離空間 $\MetricSpace{W}{\eta}$ 上の確率測度全体を $\ProbabilityMeasures(W)$ と書き，連続実数値函数に対する積分で定まる弱位相を入れる．
$\lambda$ の\emph{台} $\supp\lambda$ は，どの開近傍も正の測度を持つ点の全体である．$\supp\lambda=W$ となるとき，$\lambda$ は\emph{全台}であるという．
可測写像 $h$ による像測度を $h\Pushforward\lambda$ と書く．すなわち，可測集合 $E$ に対して $(h\Pushforward\lambda)(E)=\lambda(h^{-1}(E))$ である．

非負有限測度 $\lambda$ に対し，$M=\lambda(W)$ とおく．長さの異なる標本を区別するため，$W^0$ を空列一つからなる空間とし，位相的直和
\[
 \omspace W=\coprod_{k\in\Nzero}W^k
\]
を取る．$k\ge1$ のとき $W^k$ には最大距離を入れる．

\begin{definition}\label{def:plan-sample}
$t>0$ に対し，$\omspace W$ 上の確率測度 $\samplelaw t\lambda$ を，各成分への制限
\begin{equation}\label{eq:plan-sample}
 \left.\samplelaw t\lambda\right|_{W^k}
  =\exp(-tM)\frac{t^k}{k!}\lambda^{\otimes k}\qquad(k\in\Nzero)
\end{equation}
によって定める．ここで $\lambda^{\otimes 0}$ は空列での Dirac 測度とし，$0^0=1$ とする．この確率空間の恒等写像を強度 $t\lambda$ の\emph{Poisson 標本}と呼ぶ．
標本の長さを表す写像を $N\colon\omspace W\to\Nzero$，その値全体を取る写像を
\[
 s\colon\omspace W\to\CompactHyperspace(W)\sqcup\{\EmptySet\}
\]
と書く．$s$ は空列に $\EmptySet$ を対応させ，正の長さ $k$ の成分上では\eqref{eq:plan-lift}の $s_k$ とする．値域では $\EmptySet$ を孤立点とする．
\end{definition}

\begin{lemma}\label{lem:plan-sample}
$N$ と $s$ は可測であり，\eqref{eq:plan-sample}の下で
\[
 (N\Pushforward\samplelaw t\lambda)(\{k\})=\exp(-tM)(tM)^k/k!
            \qquad(k\in\Nzero)
\]
が成り立つ．
\end{lemma}
\begin{proof}
各成分上で $N$ は定数である．長さ $k\ge1$ の二つの列に対し，同じ番号の点を対応させると
\[
 \HausdorffDistance{\eta}\bigl(s_k(z_0,\ldots,z_{k-1}),s_k(w_0,\ldots,w_{k-1})\bigr)
 \le \max_{0\le j<k}\eta(z_j,w_j)
\]
となるので，$s$ も各成分で連続である．$N^{-1}(\{k\})=W^k$ の質量は\eqref{eq:plan-sample}より $\exp(-tM)(tM)^k/k!$ であり，総和は $1$ である．\end{proof}

\begin{corollary}\label{cor:plan-conditional}
もしも $\lambda(W)=1$ ならば，$N>0$ に条件付けた確率測度の $s$ による像測度は $\liftlaw t(\lambda)$ である．
\end{corollary}
\begin{proof}
補題\ref{lem:plan-sample}により $\samplelaw t\lambda(N>0)=1-\exp(-t)$ である．従って
\[
 s\Pushforward\left(\frac{\samplelaw t\lambda|_{\{N>0\}}}{1-\exp(-t)}\right)
 =\frac{\exp(-t)}{1-\exp(-t)}
   \sum_{k=1}^{\infty}\frac{t^k}{k!}(s_k)\Pushforward\lambda^{\otimes k}
 =\liftlaw t(\lambda)
\]
を得る．\end{proof}

$N$ は同一点が重複した回数も数える．一方，以下で用いる標本の歪みは $s$ の値だけで定まる．
\section{輸送計画と標本の歪み}\label{sec:plan-plans}
本節では，印の第一成分から点を一つ指定し，第二成分の上で確率測度を選ぶ．各時刻に得られる輸送計画の台が，その第一射影上の等長埋め込みのグラフになるための条件を標本の歪みで表す．

\subsection{出発点と輸送先の指定}\label{subsec:plan-targets}
定理\ref{thm:reconstruction}の $\MetricSpace{X}{d}$，$\MetricSpace{Y}{\rho}$ と $F$ を取る．
$X\times Y$ には最大距離を入れ，二つの座標射影を $\projection_1,\projection_2$ と書く．
$X\times Y$ 上の非負有限測度 $\pi$ を，第一周辺測度 $(\projection_1)\Pushforward\pi$ から第二周辺測度 $(\projection_2)\Pushforward\pi$ への\emph{輸送計画}と呼ぶ．

\begin{definition}\label{def:plan-data}
空でない部分集合 $I\subseteq\Nzero$ を取る．各 $i\in I$ に対し，
\[
 (E_i,L_i)\in\SubspacePairs{F},\qquad x_i\in E_i
\]
を指定する．さらに，連続写像 $\coeff\colon(0,\infty)\to\ell^1(I)$ を取り，$\coeff(t)$ の第 $i$ 成分を $a_i(t)$ と書く．各 $t>0$ に対して
\begin{equation}\label{eq:plan-weights}
 a_i(t)>0\quad(i\in I),\qquad M(t)=\sum_{i\in I}a_i(t)\le1
\end{equation}
を仮定する．以上の空間，写像 $F$，添字集合，印，点および係数の組を $\data$ と書く．
各 $i\in I$ に対し $L_i$ は空でない．積
\[
 \targets{\data}=\prod_{i\in I}\ProbabilityMeasures(L_i)
\]
の元 $\family=\{\gamma_i\}_{i\in I}$ を\emph{輸送先の族}と呼ぶ．
\end{definition}

各 $\gamma_i$ は包含写像によって $Y$ 上の確率測度とみなす．
$\family\in\targets{\data}$ に対して
\begin{equation}\label{eq:plan-plan}
 \plan{t}(\family)=\sum_{i\in I}a_i(t)\,\DiracProbability_{x_i}\otimes\gamma_i
 \qquad(t>0)
\end{equation}
と定める．ここで $\DiracProbability_x$ は $x$ における Dirac 測度である．
この輸送計画の第一周辺測度は $\sum_{i\in I}a_i(t)\DiracProbability_{x_i}$ であり，第二周辺測度は $\sum_{i\in I}a_i(t)\gamma_i$ である．同じ点を異なる印で指定したときも，初めは別々に $\gamma_i$ を選んでよい．
後で $I$ を分割するときに各部分の係数をそのまま用いるため，\eqref{eq:plan-weights}では $M(t)<1$ を許した．

\subsection{標本の歪みとその期待値}\label{subsec:plan-cost}
コンパクト集合 $A\subseteq X\times Y$ の\emph{歪み}を
\[
 \dis A=\max_{p,q\in A}\Delta(p,q)\quad(A\ne\EmptySet),\qquad
 \dis\EmptySet=0
\]
と定める．空集合を孤立点とした冪空間上で，この函数は連続である．実際，空でない二つのコンパクト集合 $A,B$ の Hausdorff 距離を $r$ とすると，$A$ の二点 $p,q$ のそれぞれから距離 $r$ 以下にある $B$ の点 $u,v$ を取れる．三角不等式より
\[
 \Delta(p,q)\le\Delta(u,v)+4r\le\dis B+4r
\]
である．最大値を取り，$A,B$ を交換すれば $\abs{\dis A-\dis B}\le4r$ を得る．

$k\ge2$ 個の点対 $p_0,\ldots,p_{k-1}$ に対して
\[
 D_k(p_0,\ldots,p_{k-1})=\max_{0\le j,l<k}\Delta(p_j,p_l)
\]
とおく．$D_0$ と $D_1$ は恒等的に零とする．$k\ge2$ で $D_k$ は有限個の連続函数の最大値であり，標本に同じ点対が繰り返し現れても値は変わらない．

$X\times Y$ 上の非負有限測度 $\pi$ の全質量を $m$ とする．定義\ref{def:plan-sample}で $W=X\times Y$，$\lambda=\pi$ とした確率空間上で，標本にその歪みを対応させる確率変数を $D\colon\omspace{X\times Y}\to[0,\infty)$ と書く．各成分への制限を $D_k$ として定めると $D=\dis\circ s$ であり，補題\ref{lem:plan-sample}より $D$ は可測である．
$D\Pushforward\samplelaw t\pi$ に関する恒等函数の積分，すなわち標本の歪みの期待値は
\begin{equation}\label{eq:plan-J}
 \cloudcost{t}(\pi)=\int D\,d\samplelaw t\pi
 =\exp(-tm)\sum_{k=2}^\infty\frac{t^k}{k!}
           \int_{(X\times Y)^k}D_k\,d\pi^{\otimes k}
\end{equation}
である．

\begin{definition}\label{def:plan-value}
$\data$ に対して
\begin{equation}\label{eq:plan-normal}
 B(\data)=\int_0^\infty \exp(-t)tM(t)\,dt
\end{equation}
とおく．$\family\in\targets{\data}$ の\emph{費用}とその下限を
\begin{equation}\label{eq:plan-value}
 \begin{aligned}
 \Phi_{\data}(\family)
   &=\frac{1}{B(\data)}\int_0^\infty
      \exp(-t)\cloudcost{t}(\plan{t}(\family))\,dt,\\
 V(\data)&=\inf_{\family\in\targets{\data}}\Phi_{\data}(\family)
 \end{aligned}
\end{equation}
と定める．
\end{definition}

式\eqref{eq:plan-normal}の $B(\data)$ は各時刻の平均標本数を重み $\exp(-t)$ で積分したものである．式\eqref{eq:plan-weights}より $0<B(\data)\le1$ であり，$M(t)=1$ が全ての時刻で成り立つとき $B(\data)=1$ である．

\begin{lemma}\label{lem:plan-continuous}
$\targets{\data}$ に積位相を入れる．写像
\[
 (0,\infty)\times\targets{\data}\to[0,\infty),\qquad
 (t,\family)\longmapsto\cloudcost{t}(\plan{t}(\family))
\]
は連続である．
\end{lemma}
\begin{proof}
Parthasarathy による確率測度空間のコンパクト性（\cite[Chapter~II，Theorem~6.4]{Parthasarathy2005}）より，各 $\ProbabilityMeasures(L_i)$ はコンパクトで距離化可能である．積は可算積なので，列について連続性を示せばよい．

$t_n\to t>0$ とし，$\family^{(n)}=\{\gamma_i^{(n)}\}_{i\in I}$ が $\family$ に収束するとする．
$X\times Y$ 上の連続実数値函数 $\varphi$ に対して
\[
 \begin{aligned}
 &\abs*{\int\varphi\,d\plan{t_n}(\family^{(n)})
          -\int\varphi\,d\plan{t}(\family)}\\
 &\quad\le \norm{\varphi}_\infty\norm{\coeff(t_n)-\coeff(t)}_1\\
 &\qquad+\sum_{i\in I}a_i(t)
     \abs*{\int_{L_i}\varphi(x_i,y)\,d\gamma_i^{(n)}(y)
             -\int_{L_i}\varphi(x_i,y)\,d\gamma_i(y)}
 \end{aligned}
\]
が成り立つ．第一項は $\coeff$ の連続性により零に収束する．和の第 $i$ 項は $2a_i(t)\norm{\varphi}_\infty$ 以下であり，固定した $i$ で零に収束する．従って和も零に収束する．

全質量は $M(t_n)\to M(t)>0$ を満たす．そこで全質量で割り，可分距離空間上の確率測度の積の弱収束に関する Parthasarathy の補題（\cite[Chapter~III，Lemma~1.1]{Parthasarathy2005}）を繰り返し適用した後，全質量の $k$ 乗を掛ける．これにより各 $k\ge2$ で
\[
 \plan{t_n}(\family^{(n)})^{\otimes k}
     \longrightarrow \plan{t}(\family)^{\otimes k}
\]
と弱収束する．従って\eqref{eq:plan-J}の各項は対応する項に収束する．

二つの空間の直径のうち大きい方を
\[
 D_*=\max\{\diam(X,d),\diam(Y,\rho)\}
\]
と書く．$0<t\le T$ のとき，\eqref{eq:plan-J}の級数の第 $k$ 項は $D_*T^k/k!$ 以下である．この上界は $\family$ によらず，$k$ についての和が有限なので，級数の極限を項別に取れる．\end{proof}

\begin{proposition}\label{prop:plan-attain}
任意の $\data$ について，$\Phi_{\data}$ は $\targets{\data}$ 上で最小値 $V(\data)$ を取る．
\end{proposition}
\begin{proof}
補題\ref{lem:plan-continuous}と $0\le\cloudcost t(\plan t(\family))\le\max\{\diam(X,d),\diam(Y,\rho)\}$ より，優収束定理を用いると $\Phi_{\data}$ は連続である．各 $\ProbabilityMeasures(L_i)$ は空でないコンパクト空間なので，その積 $\targets{\data}$ も空でなくコンパクトである．従って下限は達成される．\end{proof}

\subsection{費用が零となる条件}\label{subsec:plan-zero}
費用が零かどうかは，標本数が $2$ の項だけで判定できる．$\family\in\targets{\data}$ に対して
\[
 R(\family)=\cl_{X\times Y}\left(\bigcup_{i\in I}
       \bigl(\{x_i\}\times\supp\gamma_i\bigr)\right)
\]
とおく．

\begin{proposition}\label{prop:plan-zero-test}
$\Phi_{\data}(\family)=0$ となるための必要十分条件は，全ての $p,q\in R(\family)$ について $\Delta(p,q)=0$ となることである．
\end{proposition}
\begin{proof}
各 $t>0$ について $\supp\plan t(\family)=R(\family)$ であることを示す．各 $a_i(t)$ は正なので，$\{x_i\}\times\supp\gamma_i$ の各点の任意の開近傍は $\plan t(\family)$ に関して正の測度を持つ．台は閉じているので $R(\family)\subseteq\supp\plan t(\family)$ である．逆に $R(\family)$ と交わらない開集合は各項の台と交わらない．第二可算性より台の補集合は測度零の開集合の可算和であるから，\eqref{eq:plan-plan}よりこの開集合は測度零である．

費用が零ならば，補題\ref{lem:plan-continuous}と被積分函数の非負性より，各 $t>0$ に対して $\cloudcost{t}(\plan t(\family))=0$ である．$\pi=\plan t(\family)$ とおき，\eqref{eq:plan-J}の $k=2$ の項を取ると
\[
 0\le\frac{t^2\exp(-tM(t))}{2}
       \iint\Delta(p,q)\,d\pi(p)\,d\pi(q)\le\cloudcost t(\pi)=0
\]
となる．もしも台の二点で $\Delta$ が正ならば，連続性により，それぞれの開近傍の積で $\Delta$ はある正の定数以上となる．両近傍の測度が正であることから，これは積分が零であることに反する．

逆に $R(\family)$ の全ての二点で $\Delta$ が零であるとする．任意の $t>0$ に対し $\pi=\plan t(\family)$ とおく．各 $k$ で $\pi^{\otimes k}$ は $R(\family)^k$ に集中し，その上で $D_k=0$ である．従って全ての $t>0$ について $\cloudcost t(\plan t(\family))=0$ であり，\eqref{eq:plan-value}より費用は零となる．\end{proof}

\subsection{部分ごとに取った標本の和集合}\label{subsec:plan-superposition}
輸送計画を足し合わせる際に，標本の長さを部分ごとに数える．次の補題は全質量が $1$ より小さい場合にも適用できる．

\begin{lemma}\label{lem:plan-superpose}
$\MetricSpace{W}{\eta}$ を非空コンパクト距離空間とし，$J$ を空でない有限集合とする．各 $j\in J$ に対し $W$ 上の非負有限測度 $\lambda_j$ を取り，$\lambda=\sum_{j\in J}\lambda_j$ とおく．積空間 $\prod_{j\in J}\omspace W$ の元 $\{\omega_j\}_{j\in J}$ に $\bigcup_{j\in J}s(\omega_j)$ を対応させる写像を $U$ とすると，任意の $t>0$ について
\begin{equation}\label{eq:plan-superpose}
 U\Pushforward\left(\bigotimes_{j\in J}\samplelaw t{\lambda_j}\right)
          =s\Pushforward\samplelaw t\lambda
\end{equation}
が成り立つ．
\end{lemma}
\begin{proof}
各成分で $U$ は有限個の列をつなげてから $s$ を施す写像であるから，補題\ref{lem:plan-sample}より可測である．
右辺の長さ $k$ の項で
\[
 \lambda^{\otimes k}
 =\sum_{\alpha\colon\{0,\ldots,k-1\}\to J}
          \bigotimes_{l=0}^{k-1}\lambda_{\alpha(l)}
\]
と展開する．$k=0$ のときは空写像の一項とする．$k_j=\Card(\alpha^{-1}(\{j\}))$ を固定すると，このような $\alpha$ は $k!/\prod_{j\in J}k_j!$ 個ある．$s$ は座標の置換で変わらないので，これらの項の像測度はいずれも $\bigotimes_{j\in J}\lambda_j^{\otimes k_j}$ を $U$ で移したものである．その係数の和は
\[
 \exp(-t\lambda(W))\frac{t^k}{k!}\frac{k!}{\prod_{j\in J}k_j!}
 =\prod_{j\in J}\left(\exp(-t\lambda_j(W))\frac{t^{k_j}}{k_j!}\right)
\]
に等しい．これは左辺の各成分の係数である．全ての長さについて足せば\eqref{eq:plan-superpose}を得る．\end{proof}
\section{最小費用と等長同型写像}\label{sec:plan-minimum}
本節では，第\ref{sec:plan-plans}節で定めた輸送先の族を第\ref{sec:ball-recovery}節で得た印に従って選ぶ．まず，最小費用に正の下界があれば，ある開閉集合に制限した問題にも同じ下界が残ることを示す．

\begin{theorem}[最小費用]\label{thm:plan-zero}
定義\ref{def:plan-data}の任意の $\data$ に対して $V(\data)=0$ である．
\end{theorem}

定理\ref{thm:plan-zero}を\hyperref[subsec:plan-proof-zero]{第\ref*{subsec:plan-proof-zero}小節}で証明する．この定理では $\{x_i\}_{i\in I}$ の稠密性を仮定しない．

\subsection{距離の超過分を保つ輸送先}\label{subsec:plan-restrict}
$\data$ を固定し，$c=c(X,d)=c(Y,\rho)$ とおく．
二つの印の各成分の共通部分を取る操作を用いる．

\begin{lemma}\label{lem:plan-intersect}
$(E,L),(H,K)\in\SubspacePairs{F}$ に対し，$(E\cap H,L\cap K)\in\SubspacePairs{F}$ である．
\end{lemma}
\begin{proof}
$F$ の単射性により
\[
 \begin{aligned}
 F(\CompactHyperspace(E\cap H))
 &=F(\CompactHyperspace(E)\cap\CompactHyperspace(H))\\
 &=\CompactHyperspace(L)\cap\CompactHyperspace(K)
   =\CompactHyperspace(L\cap K)
 \end{aligned}
\]
となる．\end{proof}

各 $i\in I$ に対して $g_i=u_{x_i}$ とおき，第\ref{subsec:ball-level}小節の $E_{g_i},L_{g_i}$ を用いて
\begin{equation}\label{eq:plan-tighten}
 \widehat E_i=E_i\cap E_{g_i},\qquad
 \widehat L_i=L_i\cap L_{g_i}
\end{equation}
と定める．

\begin{lemma}\label{lem:plan-cut-cost}
各 $i\in I$ について $(\widehat E_i,\widehat L_i)$ は $x_i\in\widehat E_i$ を満たす印であり，この印に従って選んだ任意の $i,j\in I$ と $y\in\widehat L_i$，$w\in\widehat L_j$ に対して
\begin{equation}\label{eq:plan-cut-cost}
 \Delta((x_i,y),(x_j,w))=
 \abs*{\min\{d(x_i,x_j),c\}-\min\{\rho(y,w),c\}}
\end{equation}
が成り立つ．
\end{lemma}
\begin{proof}
命題\ref{prop:ball-level}と補題\ref{lem:plan-intersect}より\eqref{eq:plan-tighten}は印を与える．$g_i=u_{x_i}$ なので $x_i\in\widehat E_i$ であり，$\widehat L_i$ は空でない．
$u_{x_i}=v_y$，$u_{x_j}=v_w$ であるから，補題\ref{lem:ball-large}の右辺は零であり，
\[
 \pos{d(x_i,x_j)-c}=\pos{\rho(y,w)-c}
\]
を得る．等式 $r=\min\{r,c\}+\pos{r-c}$ を両方の距離に用いれば，\eqref{eq:plan-cut-cost}が従う．\end{proof}

\begin{proposition}\label{prop:plan-bound}
$V(\data)\le c$ が成り立つ．
\end{proposition}
\begin{proof}
補題\ref{lem:plan-cut-cost}より，$\gamma_i\in\ProbabilityMeasures(\widehat L_i)$ を全ての $i\in I$ で選べる．このとき $\Delta$ は $\bigcup_{i\in I}(\{x_i\}\times\widehat L_i)$ の任意の二点で $c$ 以下である．
$\plan t(\family)$ はこの可算和に集中する．空列の歪みは零なので，補題\ref{lem:plan-sample}により
\[
 \cloudcost t(\plan t(\family))
 \le c\bigl(1-\exp(-tM(t))\bigr)\le ctM(t)
\]
を得る．両辺に $\exp(-t)$ を掛けて積分し，$B(\data)$ で割ると $V(\data)\le\Phi_{\data}(\family)\le c$ となる．\end{proof}

\subsection{部分への制限と費用の比較}\label{subsec:plan-glue}
$c>0$ とし，命題\ref{prop:ball-factors}の全単射 $\sigma$ と各 $G_C$ を一度選ぶ．
$C\in\parts{c}(X)$ に対して
\[
 I_C=\{i\in I\mid x_i\in C\},\qquad
 \mathcal C=\{C\in\parts{c}(X)\mid I_C\ne\EmptySet\}
\]
とおく．$C\in\mathcal C$ ごとに二つの空間と写像を
\[
 \MetricSpace{C}{\capped{d}{c}},\qquad
 \MetricSpace{\sigma(C)}{\capped{\rho}{c}},\qquad
 G_C\colon\Kmetric{C}{\capped{d}{c}}\to\Kmetric{\sigma(C)}{\capped{\rho}{c}}
\]
とし，$i\in I_C$ について
\begin{equation}\label{eq:plan-subdata}
 (\widehat E_i\cap C,\widehat L_i\cap\sigma(C)),\qquad x_i,\qquad a_i(t)
\end{equation}
を指定した組を $\data_C$ と書く．

\begin{lemma}\label{lem:plan-subdata}
各 $\data_C$ は定義\ref{def:plan-data}の条件を満たし，
\begin{equation}\label{eq:plan-splitB}
                  \sum_{C\in\mathcal C}B(\data_C)=B(\data)
\end{equation}
が成り立つ．
\end{lemma}
\begin{proof}
補題\ref{lem:plan-cut-cost}と\eqref{eq:ball-factor-marks}より，\eqref{eq:plan-subdata}の組は $G_C$ の印であり，その第一成分は $x_i$ を含む．従って第二成分も空でない．
係数列を $I_C$ に制限する写像は $\ell^1$ ノルムを増やさないので，制限した係数列は連続である．各係数は正であり，$M_C(t)=\sum_{i\in I_C}a_i(t)$ とおくと
\[
 0<M_C(t)\le1,\qquad \sum_{C\in\mathcal C}M_C(t)=M(t)
\]
となる．最後の等式を\eqref{eq:plan-normal}に適用すればよい．\end{proof}

\begin{proposition}\label{prop:plan-glue}
もしも $c>0$ ならば，
\begin{equation}\label{eq:plan-glue}
 V(\data)\le\sum_{C\in\mathcal C}
       \frac{B(\data_C)}{B(\data)}V(\data_C)
       \le\max_{C\in\mathcal C}V(\data_C)
\end{equation}
が成り立つ．
\end{proposition}
\begin{proof}
補題\ref{lem:plan-subdata}と命題\ref{prop:plan-attain}により，各 $C\in\mathcal C$ で最小値を与える族 $\family_C=\{\gamma_i\}_{i\in I_C}$ を取る．
$\widehat L_i\cap\sigma(C)\subseteq L_i$ であるから，これらを合わせた $\family=\{\gamma_i\}_{i\in I}$ は $\targets{\data}$ に属する．
$\pi_{C,t}=\sum_{i\in I_C}a_i(t)\DiracProbability_{x_i}\otimes\gamma_i$ を包含写像によって $X\times Y$ 上の測度とみなすと，
\[
                    \plan t(\family)=\sum_{C\in\mathcal C}\pi_{C,t}
\]
である．

各部分で切断距離を用いて計算した歪みとその期待値を $\dis_C$ と $J_{C,t}$ と書く．
各 $C$ で有限集合
\[
 A_C\subseteq\bigcup_{i\in I_C}
       \bigl(\{x_i\}\times(\widehat L_i\cap\sigma(C))\bigr)
\]
を取る．同じ $A_C$ の二点に対して，もとの距離で測った差は\eqref{eq:plan-cut-cost}により切断距離で測った差に等しい．異なる二つの部分では，補題\ref{lem:ball-partition}と $\sigma$ の単射性により，両側の距離がともに $c$ 以上である．よって\eqref{eq:plan-cut-cost}の右辺は零となる．従って
\begin{equation}\label{eq:plan-dis-union}
 \dis\Bigl(\bigcup_{C\in\mathcal C} A_C\Bigr)
 =\max_{C\in\mathcal C}\dis_C A_C
 \le\sum_{C\in\mathcal C}\dis_C A_C
\end{equation}
を得る．全ての $A_C$ が空の場合にも各辺は零である．

補題\ref{lem:plan-superpose}で $W=X\times Y$ とし，各 $\lambda_j$ に $\pi_{C,t}$ を取る．
各成分の標本の値全体を $A_C$ とすると，積測度に関してほとんど確実に上の包含が成り立つ．従って\eqref{eq:plan-superpose}と\eqref{eq:plan-dis-union}より
\[
 \cloudcost t(\plan t(\family))\le\sum_{C\in\mathcal C}J_{C,t}(\pi_{C,t})
\]
となる．両辺に $\exp(-t)$ を掛けて積分すると
\[
 B(\data)V(\data)\le B(\data)\Phi_{\data}(\family)
 \le\sum_{C\in\mathcal C} B(\data_C)V(\data_C)
\]
を得る．$B(\data)>0$ と\eqref{eq:plan-splitB}より\eqref{eq:plan-glue}が従う．\end{proof}

\subsection{定理\ref*{thm:plan-zero}の証明}\label{subsec:plan-proof-zero}
費用の正の下界は，分割の異なる二つの部分の間の距離にも下界を与える．

\begin{proof}[定理\ref{thm:plan-zero}の証明]
背理法で示す．$b=V(\data)>0$ と仮定する．
$\data_0=\data$ とおき，$V(\data_j)\ge b$ を満たす組を順に取る．
第 $j$ 段階の出発側の空間を $\MetricSpace{X_j}{d_j}$ とし，$c_j=c(X_j,d_j)$ とおく．
命題\ref{prop:plan-bound}より $c_j\ge b>0$ である．従って補題\ref{lem:ball-critical}より $\parts{c_j}(X_j,d_j)$ は二つ以上の類を持つ．
命題\ref{prop:plan-glue}により，制限した問題の最小費用が $b$ 以上である類を一つ選び，その類を $X_{j+1}$，対応する組を $\data_{j+1}$ とする．補題\ref{lem:plan-subdata}より次の段階でも同じ議論ができる．

各 $j$ で $X_{j+1}\subsetneq X_j$ であり，$d_{j+1}$ は $d_j$ を $c_j$ で切って $X_{j+1}$ に制限したものである．従って $d_j(x,z)\le d(x,z)$ が全ての $x,z\in X_j$ で成り立つ．
$z_j\in X_j\setminus X_{j+1}$ を取る．$k>j$ ならば $z_k\in X_{j+1}$ なので，補題\ref{lem:ball-partition}より
\[
                 d(z_j,z_k)\ge d_j(z_j,z_k)\ge c_j\ge b
\]
を得る．よって $X$ に無限の $b$-分離集合が存在し，補題\ref{lem:plan-packing}に反する．\end{proof}

\subsection{印と点の組の近似}\label{subsec:plan-dense}
一つの $f$ で全ての印を保つために，印とその第一成分の点を一緒に近似する．
\[
 \sourceset{F}=\{(E,L,x)\in\CompactHyperspace(X)\times\CompactHyperspace(Y)\times X
       \mid (E,L)\in\SubspacePairs{F},\ x\in E\}
\]
とおき，積の部分空間とみなす．
二つの冪空間はコンパクト距離空間であり，この積は第二可算である．$\sourceset{F}$ はその部分空間で，全ての $x\in X$ について $(X,Y,x)$ を含む．従って $\sourceset{F}$ の稠密列
\begin{equation}\label{eq:plan-dense}
 \{(E_i,L_i,x_i)\}_{i\in\Nzero}
\end{equation}
を取れる．同じ点の繰返しを許す．以下，この列と\eqref{eq:plan-weights}を満たす任意の連続な係数列を用いる．

\begin{lemma}\label{lem:plan-embed}
もしも $\family\in\targets{\data}$ が最小値を与えるならば，ある一意な等長埋め込み $f\colon\MetricSpace{X}{d}\to\MetricSpace{Y}{\rho}$ が存在して，全ての $i$ について $\gamma_i=\DiracProbability_{f(x_i)}$ であり，全ての $(E,L)\in\SubspacePairs{F}$ について $f(E)\subseteq L$ である．
\end{lemma}
\begin{proof}
定理\ref{thm:plan-zero}と命題\ref{prop:plan-zero-test}より，$R(\family)$ の任意の二点で $\Delta$ は零である．$R(\family)$ はコンパクトであり，その第一射影は各 $x_i$ を含む閉集合である．各 $(X,Y,x)$ を\eqref{eq:plan-dense}の列で近似できるので，この射影は $X$ に等しい．
$(x,y),(x,w)\in R(\family)$ ならば $\rho(y,w)=d(x,x)=0$ である．よって $R(\family)$ はある写像 $f\colon X\to Y$ のグラフである．
各 $x,z\in X$ について $\rho(f(x),f(z))=d(x,z)$ であり，また $\{x_i\}\times\supp\gamma_i\subseteq R(\family)$ より $\gamma_i=\DiracProbability_{f(x_i)}$ である．稠密集合上での値により $f$ は一意に決まる．

$(E,L)\in\SubspacePairs{F}$ と $x\in E$ を取る．各 $j\in\Nzero$ に対して，積の最大距離で $(E,L,x)$ から距離 $2^{-j}$ 未満にある $(E_{i_j},L_{i_j},x_{i_j})$ を選ぶ．$f(x_{i_j})\in L_{i_j}$ であるから
\[
 \rho(f(x),L)\le d(x,x_{i_j})+\HausdorffDistance{\rho}(L_{i_j},L)<2^{1-j}
\]
となる．$j\to\infty$ として $f(x)\in L$ を得る．\end{proof}

\begin{lemma}\label{lem:plan-self}
コンパクト距離空間 $\MetricSpace{W}{\eta}$ の自身への等長埋め込み $h$ は全射である．
\end{lemma}
\begin{proof}
背理法で示す．$z\in W\setminus h(W)$ を取れると仮定する．$h(W)$ はコンパクトなので $b=\eta(z,h(W))>0$ である．$0\le j<k$ について
\[
 \eta(h^j(z),h^k(z))=\eta(z,h^{k-j}(z))\ge b
\]
となり，補題\ref{lem:plan-packing}に反する．\end{proof}

\subsection{定理\ref*{thm:reconstruction}の別証明（最小費用）}\label{subsec:plan-proof-recover}
逆向きの等長埋め込みを一つ取ると，補題\ref{lem:plan-embed}の包含を全ての印について等式にできる．

\begin{proof}[定理\ref{thm:reconstruction}の証明]
\eqref{eq:plan-dense}の列と，例えば $a_i(t)=2^{-i-1}$ を用いる．命題\ref{prop:plan-attain}と補題\ref{lem:plan-embed}により，ある等長埋め込み $f\colon\MetricSpace{X}{d}\to\MetricSpace{Y}{\rho}$ が存在し，全ての印について $f(E)\subseteq L$ である．
$F^{-1}$ に同じ構成を施し，等長埋め込み $h\colon\MetricSpace{Y}{\rho}\to\MetricSpace{X}{d}$ で，全ての印について $h(L)\subseteq E$ となるものを取る．
各印に対して $h\circ f$ の $E$ への制限は $\MetricSpace{E}{d}$ の自身への等長埋め込みである．補題\ref{lem:plan-self}を用いると
\[
               E=h(f(E))\subseteq h(L)\subseteq E
\]
となる．$h$ は単射なので $f(E)=L$ を得る．特に $(X,Y)$ に適用すると $f$ は全射である．\end{proof}

\begin{theorem}[最小値を与える族]\label{thm:plan-optimizers}
\eqref{eq:plan-dense}の列と\eqref{eq:plan-weights}を満たす連続な係数列に対し，写像
\[
 \BaseMaps F\to
 \{\family\in\targets{\data}\mid\Phi_{\data}(\family)=V(\data)\},
 \qquad f\longmapsto\{\DiracProbability_{f(x_i)}\}_{i\in\Nzero}
\]
は全単射である．
\end{theorem}
\begin{proof}
$f\in\BaseMaps F$ ならば $f(x_i)\in L_i$ である．$f$ のグラフは閉じているので，この族の $R(\family)$ はグラフに含まれる．$f$ の等長性と命題\ref{prop:plan-zero-test}より，費用は零である．
逆に最小値を与える族を取る．補題\ref{lem:plan-embed}による $f$ に対し，定理\ref{thm:reconstruction}で得た写像の逆写像を $h$ とすると，各印で $h(L)=E$ である．再び補題\ref{lem:plan-self}により $h(f(E))=E=h(L)$ となる．従って $f\in\BaseMaps F$ である．一意性は補題\ref{lem:plan-embed}より従う．\end{proof}
\section{枚挙的確率測度流とグラフの復元}\label{sec:plan-flow}
第\ref{sec:plan-minimum}節の証明では，係数列を時刻によらず一定に取ることもできた．ここでは各点に繰り返し集中するように係数を動かす．目標は，輸送計画を二つの周辺測度に分け，さらにそれぞれを冪空間に持ち上げても，どの点がどの点に対応するかを求めることである．

\subsection{稠密列と精度の枚挙}\label{subsec:plan-enumerate}
非空コンパクト距離空間 $\MetricSpace{X}{d}$ の稠密列 $\{x_i\}_{i\in\Nzero}$ と $\mu\in\FullSupportProbabilities{X}$ を取る．ここで $\FullSupportProbabilities{X}$ は $X$ 上の全台確率測度全体である．
$i,n\in\Nzero$ に対し，
\[
 r_n=2^{-n}/16,\qquad p_n=\frac{r_n}{1+\diam(X,d)},\qquad
 \fillball i n=\yoopenball{x_i}{r_n}{d}
\]
とおき，$x_i$ の近くに質量を集めた測度を
\begin{equation}\label{eq:plan-focus}
 \sigma_{i,n}=(1-p_n)\frac{\mu|_{\fillball i n}}{\mu(\fillball i n)}+p_n\mu
\end{equation}
と定める．各 $n$ について，最初の $k_n$ 個の開球 $\fillball j n$ が $X$ を覆うように正整数 $k_n$ を取り，$b_n=\min_{0\le j<k_n}\mu(\fillball j n)$ とおく．コンパクト性と $\mu$ が全台であることにより，このような $k_n$ が存在し，$b_n>0$ である．

\begin{definition}\label{def:plan-flow}
組 $(i,n)\in\Nzero^2$ を $i+n$ の小さい順に，同じ和では $i$ の小さい順に並べる．零から数えて第 $\ell$ 番目の組 $(i,n)$ に時刻 $\timen i n\ge8$ を，直前の時刻より少なくとも $3$ だけ後で，かつ
\begin{equation}\label{eq:plan-time}
       (\timen i n-1)p_nb_n\ge\ell+1+\log(4k_n)
\end{equation}
となるように割り当てる．最初の時刻には間隔の条件を課さない．
$T=\timen i n$ とし，$\abs{t-T}\le1$ ならば
\begin{equation}\label{eq:plan-flow}
           \mu_t=\abs{t-T}\mu+(1-\abs{t-T})\sigma_{i,n}
\end{equation}
とし，これらの区間の外では $\mu_t=\mu$ とする．
このように定めた $\{\mu_t\}_{t>0}$ を\emph{枚挙的確率測度流}と呼ぶ．
\end{definition}

\begin{proposition}\label{prop:plan-flow}
定義\ref{def:plan-flow}は全変動距離に関して連続な写像 $(0,\infty)\to\FullSupportProbabilities{X}$ を定める．
\end{proposition}
\begin{proof}
$p_nb_n>0$ なので時刻は順に取れる．異なる二つの区間は互いに素であり，任意の有界な時間区間に交わるものは有限個である．各区間では $\mu$ と $\sigma_{i,n}$ を線分で結び，両端で $\mu$ に戻るので，全変動距離に関して連続である．また各区間で $\mu_t\ge p_n\mu$ であるから全台である．\end{proof}

\begin{lemma}\label{lem:plan-concentrate}
各 $i,n\in\Nzero$ に対し，
\begin{equation}\label{eq:plan-mean}
 \int_X d(x_i,z)\,d\mu_{\timen i n}(z)\le2r_n
\end{equation}
が成り立つ．
\end{lemma}
\begin{proof}
指定時刻における測度は\eqref{eq:plan-focus}の $\sigma_{i,n}$ である．第一項は半径 $r_n$ の開球に集中し，第二項の全質量は $p_n$ なので，左辺は $r_n+p_n\diam(X,d)\le2r_n$ である．\end{proof}

\subsection{輸送計画の二つの周辺測度}\label{subsec:plan-lift-plan}
定理\ref{thm:reconstruction}の $F$ を取り，\eqref{eq:plan-dense}の列の第三成分を $x_i$ とする．
$\mu=\sum_{j=0}^\infty 2^{-j-1}\DiracProbability_{x_j}$ とし，この稠密列と $\mu$ を使って定義\ref{def:plan-flow}の時刻を取る．

\begin{proposition}\label{prop:plan-flow-plan}
\eqref{eq:plan-weights}を満たす連続な係数列 $\coeff$ で，輸送計画\eqref{eq:plan-plan}の第一周辺測度が全ての $t>0$ で $\mu_t$ となるものが存在する．この係数列を用いると，最小値を与える各 $\family$ に対して定理\ref{thm:plan-optimizers}で対応する $f\in\BaseMaps F$ は
\begin{equation}\label{eq:plan-graph-plan}
 \plan t(\family)=(\diagmap f)\Pushforward\mu_t,\qquad
 \diagmap f\colon X\to X\times Y,\quad \diagmap f(x)=(x,f(x))
\end{equation}
を全ての $t>0$ で満たす．
\end{proposition}
\begin{proof}
時刻 $T=\timen i n$ の第 $j$ 成分を
\[
 a_j(T)=2^{-j-1}\left(p_n+
       (1-p_n)\frac{\ind_{\fillball i n}(x_j)}{\mu(\fillball i n)}\right)
\]
と定める．式\eqref{eq:plan-flow}と同じ係数で，$\abs{t-T}\le1$ のとき
\[
 a_j(t)=\abs{t-T}2^{-j-1}+(1-\abs{t-T})a_j(T)
\]
とし，区間の外では $a_j(t)=2^{-j-1}$ とする．各係数は正で，$\ell^1(\Nzero)$ の中で線分をつないでいるので $\coeff$ は連続である．式\eqref{eq:plan-focus}を各質点に適用すれば
\[
             \sum_{j=0}^\infty a_j(t)\DiracProbability_{x_j}=\mu_t
\]
を得る．従って係数の和は $1$ である．定理\ref{thm:plan-optimizers}より，最小値を与える族については
\[
 \plan t(\family)=\sum_{j=0}^\infty a_j(t)\DiracProbability_{(x_j,f(x_j))}
                 =(\diagmap f)\Pushforward\mu_t
\]
となる．\end{proof}

\begin{corollary}\label{cor:plan-pointpair}
命題\ref{prop:plan-flow-plan}の最小値を与える族と $f$ に対し，各 $i\in\Nzero$ について $\plan{\timen i n}(\family)$ は $n\to\infty$ のとき $\DiracProbability_{(x_i,f(x_i))}$ に弱収束する．
\end{corollary}
\begin{proof}
式\eqref{eq:plan-graph-plan}と $f$ の等長性および補題\ref{lem:plan-concentrate}より
\[
 \begin{aligned}
 &\int_{X\times Y}\bigl(d(x_i,x)+\rho(f(x_i),y)\bigr)\,d\plan{\timen i n}(\family)(x,y)\\
 &\qquad=2\int_X d(x_i,x)\,d\mu_{\timen i n}(x)\le4r_n
 \end{aligned}
\]
となる．従って最大距離で中心 $(x_i,f(x_i))$，半径 $\varepsilon>0$ の開球の外の質量は $4r_n/\varepsilon$ 以下である．任意の連続実数値函数の積分をこの開球の内外に分け，中心での連続性と有界性を用いれば結論を得る．\end{proof}

式\eqref{eq:plan-graph-plan}の第二周辺測度は $f\Pushforward\mu_t$ である．以下では，二つの周辺測度から各時刻に\eqref{eq:plan-lift}によって得られる測度だけを用いて $f$ を復元する．定理\ref{thm:plan-cross}の証明で，二つの持ち上げを結ぶ写像が $A\mapsto f(A)$ であることを確かめる．この写像は初めに与えた $F$ と一致するとは限らない（例\ref{ex:ball-three}）．

\subsection{閉球の確率と点までの距離}\label{subsec:plan-radius}
再び定義\ref{def:plan-flow}の任意の $\mu$ と稠密列を用いる．時刻 $t$ での値を $q_t(A)=\obs{t}{d}(\liftlaw t(\mu_t),A)$ と書く．
$A\in\CompactHyperspace(X)$ の閉近傍を $\setclosed{A}{r}{d}=\{x\in X\mid d(x,A)\le r\}$ と書く．

\begin{lemma}\label{lem:plan-half}
任意の $t>0$，$\nu\in\ProbabilityMeasures(X)$，$A\in\CompactHyperspace(X)$ と $r\ge0$ に対し，もしも $\liftlaw t(\nu)(\uball r(A))>\theta(t)$ ならば $\nu(\setclosed{A}{r}{d})>1/2$ である．
\end{lemma}
\begin{proof}
閉集合 $E\subseteq X$ に対して，$s_k^{-1}(\CompactHyperspace(E))=E^k$ が全ての正整数 $k$ で成り立つ．よって\eqref{eq:plan-lift}から
\[
 \liftlaw t(\nu)(\CompactHyperspace(E))
       =\frac{\exp(t\nu(E))-1}{\exp(t)-1}
\]
を得る．右辺は $\nu(E)$ について狭義単調増加であり，$\nu(E)=1/2$ のとき $\theta(t)$ に等しい．$\uball r(A)\subseteq\CompactHyperspace(\setclosed{A}{r}{d})$ より結論が従う．\end{proof}

\begin{proposition}\label{prop:plan-observe}
各 $i,n\in\Nzero$ に対し，全ての $A\in\CompactHyperspace(X)$ について
\begin{equation}\label{eq:plan-qest}
 d(x_i,A)-r_n\le q_{\timen i n}(A)
          \le\max\{d(x_i,A)+r_n,2r_n\}
\end{equation}
が成り立つ．
\end{proposition}
\begin{proof}
$T=\timen i n$ とおく．もしも $\liftlaw T(\mu_T)(\uball s(A))>\theta(T)$ ならば，補題\ref{lem:plan-half}より $\mu_T(\setclosed{A}{s}{d})>1/2$ となる．また $\mu_T(\fillball i n)\ge1-p_n>1/2$ であるから，$\setclosed{A}{s}{d}$ は $\fillball i n$ と交わる．交点を経由して $d(x_i,A)\le r_n+s$ を得る．このような $s$ の下限を取れば下界が従う．

上界を示すために
\[
 \begin{aligned}
 R&=\max\{d(x_i,A)+r_n,2r_n\},\qquad E=\setclosed{A}{R}{d},\\
 J&=\{j\in\Nzero\mid j<k_n,\ \fillball j n\cap A\ne\EmptySet\}
 \end{aligned}
\]
とおく．$\fillball i n\subseteq E$ なので $\mu_T(E)\ge1-p_n$ である．各 $j\in J$ では $\fillball j n$ は $A$ と交わり，直径は $2r_n$ 以下なので $\fillball j n\subseteq E$ である．さらに $\mu_T(\fillball j n)\ge p_nb_n$ である．

定義\ref{def:plan-sample}の確率空間で $W=X$，$\lambda=\mu_T$，$t=T$ とする．全ての標本点が $E$ に入り，かつ $j\in J$ ごとに $\fillball j n$ に少なくとも一点ある集合を取る．$J$ は空でないので標本数は正である．$A$ の各点は少なくとも一つの $\fillball j n$ に入るから，この集合で標本の値全体は $\uball R(A)$ に属する．

空列も許して全ての標本点が $E$ に入る確率は，\eqref{eq:plan-sample}の各項を $E^k$ 上で足して $\exp(-T(1-\mu_T(E)))$ となる．そのうち $\fillball j n$ を避ける確率は，$E$ を $E\setminus\fillball j n$ に取り替えると求まり，この値の $\exp(-T\mu_T(\fillball j n))$ 倍である．従って系\ref{cor:plan-conditional}より
\[
 \begin{aligned}
 \liftlaw T(\mu_T)(\uball R(A))
 &\ge\frac{\exp(-T(1-\mu_T(E)))}{1-\exp(-T)}
       \left(1-\sum_{j\in J}\exp(-T\mu_T(\fillball j n))\right)\\
 &\ge\exp(-Tp_n)\left(1-k_n\exp(-Tp_nb_n)\right)\\
 &\ge\tfrac34\exp(-Tp_n)>\theta(T)
 \end{aligned}
\]
となる．第三の不等式には\eqref{eq:plan-time}を用いた．最後の不等式は $T\ge8$，$p_n\le1/16$ と $\theta(T)<\exp(-T/2)$ から従う．従って $q_T(A)\le R$ である．\end{proof}

\subsection{定理\ref*{thm:plan-cross}の証明}\label{subsec:plan-proof-cross}
二つの冪空間で半径を測るとき，同じ時刻を使うことにより，質量が半分を超える二つの集合の交点を取れる．

\begin{proof}[定理\ref{thm:plan-cross}の証明]
可分性により $X$ の稠密列 $\{x_i\}_{i\in\Nzero}$ を取り，例えば $\mu=\sum_{i=0}^\infty 2^{-i-1}\DiracProbability_{x_i}$ とおく．この測度は全台なので，定義\ref{def:plan-flow}によって枚挙的確率測度流を取れる．命題\ref{prop:plan-flow}より連続性と全台性が成り立つ．
$f$ と $A,B$ を定理のように取り，$C=f^{-1}(B)$ とおく．
$\widehat f\colon\Kmetric{X}{d}\to\Kmetric{Y}{\rho}$ を $\widehat f(H)=f(H)$ によって定める．長さ $k\ge1$ の各成分で，$f$ の $k$ 個の直積 $f^{\times k}$ に対して $s_k\circ f^{\times k}=\widehat f\circ s_k$ であるから，\eqref{eq:plan-lift}より
\[
 Q_t^Y=\widehat f\Pushforward Q_t^X,\qquad
          \obs t\rho(Q_t^Y,B)=q_t(C)
\]
となる．第二式には $\widehat f^{-1}(\uball r(B))=\uball r(C)$ を用いた．
従って左辺を $d(A,C)$，右辺の和を $q_t(A)+q_t(C)$ として\eqref{eq:plan-cross}を示せばよい．

$t>0$ を固定する．$r>q_t(A)$，$s>q_t(C)$ を取れば，閉球の包含関係と下限の定義から，両方の閉球の測度は $\theta(t)$ を超える．補題\ref{lem:plan-half}より $\mu_t(\setclosed{A}{r}{d})>1/2$，$\mu_t(\setclosed{C}{s}{d})>1/2$ である．よって $\setclosed{A}{r}{d}\cap \setclosed{C}{s}{d}$ の一点を経由すると $d(A,C)\le r+s$ を得る．それぞれ下限を取ると
\begin{equation}\label{eq:plan-joint-lower}
                 d(A,C)\le q_t(A)+q_t(C)
\end{equation}
となる．

逆向きの評価を示す．コンパクト性により $d(a,z)=d(A,C)$ となる $a\in A$，$z\in C$ を取る．各 $n$ に対し $a\in\fillball i n$ となる $i<k_n$ を選ぶ．命題\ref{prop:plan-observe}より
\[
 \begin{aligned}
 \min_{0\le j<k_n}\bigl(q_{\timen j n}(A)+q_{\timen j n}(C)\bigr)
 &\le d(x_i,A)+d(x_i,C)+4r_n\\
 &\le d(A,C)+6r_n
 \end{aligned}
\]
となる．任意の $S>0$ に対して，時刻が $S$ 以下の組は有限個である．従って十分大きい $n$ では上の最小値を取る全ての時刻が $S$ より大きい．$n\to\infty$ として\eqref{eq:plan-joint-lower}と合わせると\eqref{eq:plan-cross}を得る．\end{proof}

\begin{corollary}[グラフの復元]\label{cor:plan-decode}
定理\ref{thm:plan-cross}の証明で構成した族について，両冪空間の距離と時刻を付けた二つの測度の族 $\{Q_t^X\}_{t>0}$，$\{Q_t^Y\}_{t>0}$ から，両側の単点集合全体とその間の写像 $\{x\}\mapsto\{f(x)\}$ が定まる．
\end{corollary}
\begin{proof}
一方の冪空間を二度用い，\eqref{eq:plan-cross}の右辺を計算する．$X$ 側では $f$ を恒等写像とした場合より，各 $A,H\in\CompactHyperspace(X)$ の最短距離 $d(A,H)$ が得られる．$Y$ 側でも，定理\ref{thm:plan-cross}の証明で得た $Q_t^Y=\widehat f\Pushforward Q_t^X$ により，同じ計算で $\rho(B,K)$ が得られる．

各 $A\in\CompactHyperspace(X)$ に対して
\begin{equation}\label{eq:plan-diameter}
 \diam(A,d)=
 \max_{H,K\in\CompactHyperspace(X)}\bigl(d(H,K)-d(H,A)-d(A,K)\bigr)
\end{equation}
が成り立つことを示す．$d(h,a)=d(H,A)$，$d(z,w)=d(A,K)$ となる $h\in H$，$a,z\in A$，$w\in K$ を取る．三角不等式から
\[
 d(H,K)\le d(h,w)\le d(H,A)+\diam(A,d)+d(A,K)
\]
である．逆に，$A$ の直径を与える二点の単点集合を $H,K$ とすれば等号となる．これで\eqref{eq:plan-diameter}を得た．
その零点が単点集合全体である．$Y$ 側にも同じ式を適用する．

最後に，両側から単点集合を一つずつ取り，$A=\{x\}$，$B=\{y\}$ と書く．\eqref{eq:plan-cross}の右辺が零であることは $\rho(f(x),y)=0$，すなわち $y=f(x)$ と同値である．従ってその零点全体が求める写像のグラフである．\end{proof}

二つの写像について同じ流を用いると，二つの半径の差から写像の間の距離も求まる．

\begin{corollary}[等長同型写像の一様距離]\label{cor:plan-isomobs}
定義\ref{def:plan-flow}の枚挙的確率測度流を一つ固定する．非空コンパクト距離空間 $\MetricSpace{Y}{\rho}$ と二つの等長同型写像 $f,g\colon\MetricSpace{X}{d}\to\MetricSpace{Y}{\rho}$ を取る．
$h=f,g$ に対し $q_t^h(B)=\obs t\rho(\liftlaw t(h\Pushforward\mu_t),B)$ とおく．このとき，任意の $S>0$ に対して
\[
 \max_{x\in X}\rho(f(x),g(x))
 =\sup_{\substack{t>S\\B\in\CompactHyperspace(Y)}}\abs{q_t^f(B)-q_t^g(B)}
\]
が成り立つ．
\end{corollary}
\begin{proof}
左辺を $b$，右辺を $a$ とする．$h=f,g$ について $\widehat h(H)=h(H)$ と書く．各 $H\in\CompactHyperspace(X)$ について $\HausdorffDistance{\rho}(f(H),g(H))\le b$ なので，
\[
 \widehat f^{-1}(\uball r(B))
 \subseteq\widehat g^{-1}(\uball{r+b}(B))
\]
が成り立つ．両辺を $\liftlaw t(\mu_t)$ で測り，定理\ref{thm:plan-cross}の証明の像測度の等式と\eqref{eq:plan-radius}を用いると $q_t^g(B)\le q_t^f(B)+b$ となる．$f,g$ を交換して $a\le b$ を得る．

逆に，$x\in X$ を固定し，$A=\{x\}$，$B=\{f(x)\}$ とする．各 $t>S$ で $q_t^g(B)\le q_t^f(B)+a$ である．両辺に $q_t(A)$ を加えて $t>S$ について下限を取ると，\eqref{eq:plan-cross}より
\[
                 \rho(g(x),f(x))\le \rho(f(x),f(x))+a=a
\]
となる．従って $b\le a$ である．\end{proof}

\notepart{tuple}{単点像の直径と有限点列の同時配置}\label{part:tuple}
\section{最大値集合へ帰着する方針}\label{sec:tuple-intro}
前部では輸送計画の二点標本を用いた．ここでは，初めから有限個の点の像を一度に選ぶ．$\MetricSpace{X}{d}$ と $\MetricSpace{Y}{e}$ を非空コンパクト距離空間とし，等長同型写像 $F\colon\Kmetric{X}{d}\to\Kmetric{Y}{e}$ を取る．定理\ref{thm:reconstruction}の第二の距離を $e$ と書き，以下では $\SubspacePairs{F}$ のうち空でない集合の組だけを\emph{印}と呼ぶ．\NamedRef{例}{ex:ball-three}では全ての単点集合の像が二点集合である．このような場合にも適用できる証明を第\ref{subsec:tuple-main-proof}小節で与える．

\(\MetricSpace{X}{d},\MetricSpace{Y}{e}\) をコンパクト連結距離空間とする．Illanes は，\(X\) の交わる任意の二つの部分連続体 \(A,C\) が \(A\subseteq C\) または \(C\subseteq A\) を満たすとき，任意の同相写像 \(J\colon\Kmetric{X}{d}\to\Kmetric{Y}{e}\) は
\[
 J\bigl(\{\{x\}\mid x\in X\}\bigr)=\{\{y\}\mid y\in Y\}
\]
を満たすことを示した（\cite[定理4.4の証明，53--55頁]{Illanes2011}）．この場合には，冪空間の等長同型写像を単点集合の族に制限すると基礎空間の等長同型写像が得られる．一般には\NamedRef{例}{ex:ball-three}のように単点集合の族が保存されないことがある．\NamedRef{定理}{thm:reconstruction} は，その場合も含めて全ての印を保つ \(f\) の存在を与える．

\subsection*{証明の概要}
各 \(x\in X\) に対して，\(x\in E\) を満たす全ての印 \((E,L)\) の \(L\) の共通部分を \(\TargetMark{F}(x)\) とする．全ての印を保つ \(f\) は \(f(x)\in\TargetMark{F}(x)\) を満たす．証明では，任意の有限列 \(x_0,\ldots,x_{m-1}\in X\) に対し，
\[
 y_i\in\TargetMark{F}(x_i)\quad(0\le i<m),\qquad
 e(y_i,y_j)\ge d(x_i,x_j)\quad(0\le i<j<m)
\]
を同時に満たす \(y_0,\ldots,y_{m-1}\) を選ぶ．有限個の点対に対するこれらの閉条件に有限交差性を用いると，一つの写像 \(f\colon X\to Y\) が全ての点対の距離を縮めず，各 \(x\in X\) で \(f(x)\in\TargetMark{F}(x)\) を満たす．\(F^{-1}\) に対する有限配置を合わせると，中島・塩谷の \NamedRef{定理}{cit:tuple-nakajima-shioya} により \(\MetricSpace{X}{d}\) と \(\MetricSpace{Y}{e}\) は等長同型である．この等長性を用いて，先に選んだ \(f\) が等長同型写像であり，各印で \(f(E)=L\) を満たすことを示す（\NamedRef{命題}{lem:tuple-global}）．

そこで \(\SingletonDiameter{F}(x)=\MetricDiameter{F(\{x\})}{e}\) とおき，\(F^{-1}\) に対しても \(\SingletonDiameter{F^{-1}}(y)\) を同様に定める．\SectionRef{sec:tuple-pre} の印の共通部分を用い，\SectionRef{sec:tuple-geometry} で，各 \(x_i\) に対して，\(\TargetMark{F}(x_i)\) の中に \(\SingletonDiameter{F^{-1}}(y_i)=\SingletonDiameter{F}(x_i)\) を満たす点があることを示す．このような点を選ぶと，\(\SingletonDiameter{F}(x_i)\ne\SingletonDiameter{F}(x_j)\) となる対では既に \(e(y_i,y_j)=d(x_i,x_j)\) が成り立つ．\SectionRef{sec:tuple-reduction} では各 \(y_i\) を独立に選び，有限列の配置を
\[
 B=\max_{x\in X}\SingletonDiameter{F}(x),\qquad H=\{x\in X\mid\SingletonDiameter{F}(x)=B\}
\]
で定まる \(H\) 内の有限列の配置に帰着する．帰納に用いる整数は，精度 \(\varepsilon>0\) を固定したとき，相互の距離が \(\varepsilon\) より大きい点を \(X\) から取れる最大個数である．

\(H\ne X\) の場合は，距離を上から \(B\) で切ると，\(H\) の各点から \(X\setminus H\) の各点までの距離は \(B\) になる．\SectionRef{sec:tuple-deletion} では \(X\setminus H\) を有限個の印の第一成分で覆う．それらを一つずつ除くとき，残った部分の冪空間に値を取る独立な \(m\) 個の確率変数について，相互の距離と各部分冪空間までの距離の同時分布を求める．著者の積測度の定理（\NamedRef{定理}{cit:tuple-product}）で測度を選ぶと，各距離に上限を課した集合の確率は，二因子でそれぞれ同じ上限を満たす確率の積になる．除く側の \(m\) 個の座標が全て空集合となる確率は正なので，その因子の確率で割れる．残った因子で得た同時分布に \NamedRef{定理}{cit:tuple-marked-law} を用い，一つの印を除いた補集合の冪空間と，そこに制限した全ての印を復元する（\NamedRef{定理}{lem:tuple-delete}）．これを被覆の各印に順に用いて \(H\) の冪空間を得る（\NamedRef{命題}{prop:tuple-top}）．\(B>\varepsilon\) ならば，\(H\) 内の分離集合に \(X\setminus H\) の一点を加えられるので，\(H\) に帰納法を適用できる．

\(H=X\) かつ \(B>0\) の場合，\SectionRef{sec:tuple-constant} では冪空間の閉球に確率測度を取り，独立な二つの集合間の距離が，両集合から独立に選んだ半径以下となる確率を比較する．\NamedRef{定理}{lem:tuple-isolated} により，両側に開 \(B\) 球が一点となる基礎点が存在する．そこから \NamedRef{命題}{lem:tuple-swap} の交換写像を構成する．この写像を切断後の \(F\) に合成すると，全ての印を保ったまま，少なくとも一つの単点集合が単点集合に写る．こうして単点像の直径が非定数または恒等的に零となる場合に帰着する．以上の二つの場合から \NamedRef{定理}{prop:tuple-finite} の有限配置を両方向に得て，\NamedRef{命題}{lem:tuple-global} を適用する．\NamedRef{定理}{thm:reconstruction} の証明は\hyperref[subsec:tuple-main-proof]{第\ref*{subsec:tuple-main-proof}小節}にある．その後，主定理と同値な確率条件を示し，五点空間でその確率を計算する．
\section{候補集合と二点の近接確率}\label{sec:tuple-pre}
以下，\(\MetricSpace{X}{d},\MetricSpace{Y}{e}\) と \(F\colon\Kmetric{X}{d}\to\Kmetric{Y}{e}\) を \NamedRef{定理}{thm:reconstruction} の通りに取る．
\(A\in\CompactHyperspace(X)\) に対して \(F(A)\in\CompactHyperspace(Y)\) であり，族 \(\mathscr{A}\subseteq\CompactHyperspace(X)\) の像は \(F(\mathscr{A})=\{F(A)\mid A\in\mathscr{A}\}\) と書く．
距離空間 \(\MetricSpace{Z}{h}\) の部分集合には \(h\) の制限を入れる．\(u\in Z,\ t\ge0\) に対して，閉球と開球を
\[
 \yoclosedball{u}{t}{h}=\{v\in Z\mid h(u,v)\le t\},\qquad
 \yoopenball{u}{t}{h}=\{v\in Z\mid h(u,v)<t\}
\]
と書く．\(E\in\CompactHyperspace(Z)\) とするとき，\(\MetricDiameter{E}{h}=\max_{u,v\in E}h(u,v)\)，
\(h(u,E)=\min_{v\in E}h(u,v)\) とし，\(E\) の閉 \(t\) 近傍を
\(\setclosed{E}{t}{h}=\{u\in Z\mid h(u,E)\le t\}\) とする．\(A,C\in\CompactHyperspace(Z)\) の Hausdorff 距離は
\[
 \HausdorffDistance{h}(A,C)
    =\max\left\{\max_{u\in A}h(u,C),\ \max_{v\in C}h(v,A)\right\}
\]
である．冪空間で \(A\) を中心とする閉球を \(\yoclosedball{A}{t}{\HausdorffDistance{h}}\) と書く．特に \(\HausdorffDistance{h}(\{u\},C)=\max_{v\in C}h(u,v)\) より
\[
 \yoclosedball{\{u\}}{t}{\HausdorffDistance{h}}
     =\CompactHyperspace(\yoclosedball{u}{t}{h})
\]
が成り立つ．\(\MetricSpace{Z}{h}\) がコンパクトならば \(\Kmetric{Z}{h}\) もコンパクトである（\cite[定理7.3.8]{BBI2001}）．\(\CompactHyperspace(\EmptySet)=\EmptySet\) と約束する．

\subsection{印の共通部分と閉近傍}
像 \(f(x)\) が属すべき最小の集合を得るため，\(x\in E\) を満たす全ての印 \((E,L)\) について，それぞれの成分の共通部分を取る．後で有限個の点を一つの印に含める際には，その両成分を同じ半径だけ拡げる．

\begin{lemma}\label{lem:tuple-marks}
\(F\) の印の任意の族 \(\{(E_i,L_i)\}_{i\in I}\) に対し，\(E=\bigcap_{i\in I}E_i,\ L=\bigcap_{i\in I}L_i\) とおく．両集合はともに空であるか，組 \((E,L)\) が \(F\) の印である．
\end{lemma}
\begin{proof}
\(F\) は全単射なので
\[
 F(\CompactHyperspace(E))=F\left(\bigcap_{i\in I}\CompactHyperspace(E_i)\right)
 =\bigcap_{i\in I}F(\CompactHyperspace(E_i))=\bigcap_{i\in I}\CompactHyperspace(L_i)=\CompactHyperspace(L)
\]
が成り立つ．\(\CompactHyperspace(E)=\EmptySet\) は \(E=\EmptySet\) と同値であり，\(L\) についても同様なので結論を得る．空の族では \(E=X,\ L=Y\) と読む．
\end{proof}

次の二つの距離公式を，順に印の閉近傍と印の極限に用いる．
\begin{proposition}[Mikhailov {\cite[著者稿，命題3.2・系3.5]{Mikhailov2018}}]\label{cit:tuple-point-subhyperspace}
非空コンパクト距離空間 \(\MetricSpace{X}{d}\) と \(A,E\in\CompactHyperspace(X)\) に対して
\begin{equation}\label{eq:tuple-parallel}
 \min_{C\in\CompactHyperspace(E)}\HausdorffDistance{d}(A,C)=\max_{a\in A}d(a,E)
\end{equation}
が成り立つ．
\end{proposition}

\begin{proposition}[Mikhailov {\cite[著者稿，定理3.6]{Mikhailov2018}}]\label{cit:tuple-subhyperspaces}
非空コンパクト距離空間 \(\MetricSpace{X}{d}\) と \(E,M\in\CompactHyperspace(X)\) に対して
\begin{equation}\label{eq:tuple-subhyperspace}
 \HausdorffDistance{\HausdorffDistance{d}}\bigl(\CompactHyperspace(E),\CompactHyperspace(M)\bigr)
 =\HausdorffDistance{d}(E,M)
\end{equation}
が成り立つ．
\end{proposition}

\begin{proposition}\label{lem:tuple-parallel}
もしも \((E,L)\) が \(F\) の印ならば，全ての \(t\ge0\) について \((\setclosed{E}{t}{d},\setclosed{L}{t}{e})\) も \(F\) の印である．
\end{proposition}
\begin{proof}
\NamedRef{命題}{cit:tuple-point-subhyperspace} の \eqref{eq:tuple-parallel} を \(X\) の各 \(A\in\CompactHyperspace(X)\) に適用すると
\[
 \CompactHyperspace(\setclosed{E}{t}{d})=\left\{A\in\CompactHyperspace(X)\ \mid \ \min_{C\in\CompactHyperspace(E)}\HausdorffDistance{d}(A,C)\le t\right\}
\]
となる．\(F(\CompactHyperspace(E))=\CompactHyperspace(L)\) と \(F\) の等長性から，この集合の像は \(\CompactHyperspace(\setclosed{L}{t}{e})\) である．
\end{proof}

各 \(x\in X\) について，\(x\in E\) を満たす \(F\) の印 \((E,L)\) 全体を \(\mathscr{I}_x\) とし，
\[
 \SourceMark{F}(x)=\bigcap_{(E,L)\in\mathscr{I}_x}E,\qquad
 \TargetMark{F}(x)=\bigcap_{(E,L)\in\mathscr{I}_x}L
\]
とおく．

\begin{corollary}\label{cor:tuple-minmark}
\((\SourceMark{F}(x),\TargetMark{F}(x))\) は \(\mathscr{I}_x\) に属し，両成分の包含に関して \(\mathscr{I}_x\) の最小元である．
\end{corollary}
\begin{proof}
\((X,Y)\in\mathscr{I}_x\) であり，\(x\in\SourceMark{F}(x)\) なので，\NamedRef{補題}{lem:tuple-marks} より共通部分の組は \(F\) の印である．各 \((E,L)\in\mathscr{I}_x\) に対する \(\SourceMark{F}(x)\subseteq E,\ \TargetMark{F}(x)\subseteq L\) は定義から従う．
\end{proof}

\subsection{分離集合と有限距離行列}
有限列の配置には，一定の間隔で取れる点の最大個数と，その点列の距離行列を用いる．

全有界な距離空間 \(\MetricSpace{Z}{h}\) と \(\varepsilon>0\) を取る．相異なる全ての \(u,v\in D\) で \(h(u,v)>\varepsilon\) となる \(D\subseteq Z\) を\emph{\(\varepsilon\)-分離集合}と呼ぶ．その最大点数を
\[
 \PackingNumber{\varepsilon}(Z,h)
   =\max\{\Card(D)\mid D\subseteq Z,\ D\text{ は有限な }\varepsilon\text{-分離集合}\}
\]
と書く．ここで \(\Card(D)\) は \(D\) の濃度である．半径 \(\varepsilon/2\) の球による \(Z\) の有限被覆を取ると，各球は \(D\) の点を高々一つ含む．従って最大値は有限であり，空間が非空ならば正，空ならば \(0\) である．

距離空間 \(\MetricSpace{Z}{h}\) と上限 \(B>0\) に対し，\((h\wedge B)(u,v)=\min\{h(u,v),B\}\) とおく．切断後の冪空間距離は次の公式で計算できる．
\begin{lemma}\label{lem:tuple-cut}
\(A,C\in\CompactHyperspace(Z)\) に対して
\begin{equation}\label{eq:tuple-cut}
 \HausdorffDistance{h\wedge B}(A,C)=\min\{\HausdorffDistance{h}(A,C),B\}
\end{equation}
が成り立つ．
\end{lemma}
\begin{proof}
写像 \(r\mapsto\min\{r,B\}\) は単調なので，\(h(u,C)=\min_{v\in C}h(u,v)\) の最小値と交換する．同様に Hausdorff 距離を定める各最大値とも交換するので，\eqref{eq:tuple-cut} を得る．
\end{proof}

距離空間の可測集合には Borel 集合族を用いる．可測写像 \(g\colon U\to V\) による測度 \(\mu\) の像を \(g\Pushforward\mu\) と書く．すなわち \(V\) の各 Borel 集合 \(C\) に対して \((g\Pushforward\mu)(C)=\mu(g^{-1}(C))\) である．点 \(z\) における Dirac 確率測度を \(\DiracProbability_z\) と書く．確率測度 \(\mu\) が\emph{全台}であるとは，任意の非空開集合 \(U\) で \(\mu(U)>0\) が成り立つことをいう．非空コンパクト距離空間の稠密列 \(\{z_j\}_{j\in\Nzero}\) を取れば，\(\sum_{j\in\Nzero}2^{-j-1}\DiracProbability_{z_j}\) は全台確率測度である．

\begin{proposition}[Mikhailov {\cite[著者稿，命題3.9(1)]{Mikhailov2018}}]\label{cit:tuple-mikhailov}
非空コンパクト距離空間 \(\MetricSpace{Z}{h}\) に対して
\[
 \MetricDiameter{\CompactHyperspace(Z)}{\HausdorffDistance{h}}=\MetricDiameter{Z}{h}
\]
が成り立つ．
\end{proposition}
\begin{theorem}[Freudenthal--Hurewicz {\cite[定理Va]{FreudenthalHurewicz1936}}]\label{lem:tuple-compactmap}
コンパクト距離空間 \(\MetricSpace{X}{d}\) と写像 \(T\colon\MetricSpace{X}{d}\to\MetricSpace{X}{d}\) を取る．もしも任意の \(u,v\in X\) で \(d(Tu,Tv)\ge d(u,v)\) が成り立つならば，\(T\) は等長同型写像である．
\end{theorem}

距離空間 \(\MetricSpace{X}{d}\) の \(m\) 点の距離行列を，対角より上の成分を用いて
\[
 \DistTuple{d}{m}\colon X^m\to[0,\infty)^{\binom m2},\qquad
 \DistTuple{d}{m}(x_0,\ldots,x_{m-1})=(d(x_i,x_j))_{0\le i<j<m}
\]
と表す．点の反復を許す．

塩谷は，全ての \(m\) に対する距離行列の集合 \(\DistTuple{d}{m}(X^m)\) がコンパクト距離空間の等長型を定めることを示した（\cite[著者稿，補題3.14]{Shioya}）．本部の有限配置からは距離の片側不等式が得られるので，次の結果を用いる．
\begin{theorem}[中島・塩谷 {\cite[著者稿，定義1.1・補題3.2]{NakajimaShioyaCompactification}}]\label{cit:tuple-nakajima-shioya}
非空コンパクト距離空間 \(\MetricSpace{X}{d},\MetricSpace{Y}{e}\) を取る．任意の正整数 \(m\) と任意の \(x_0,\ldots,x_{m-1}\in X\) に対し，\(Y^m\) の列 \(\{(y_{0,n},\ldots,y_{m-1,n})\}_{n\in\Nzero}\) が存在して
\[
 d(x_i,x_j)\le\liminf_{n\to\infty}e(y_{i,n},y_{j,n})\qquad(0\le i<j<m)
\]
が成り立つとする．もしも \(X,Y\) を入れ替えても同じ条件が成り立つならば，\(\MetricSpace{X}{d}\) と \(\MetricSpace{Y}{e}\) は等長同型である．
\end{theorem}
\section{単点像の直径と候補集合}\label{sec:tuple-geometry}
各 \(x,z\in X\) に対し，最小の印の第二成分から \(y\in\TargetMark{F}(x),\ v\in\TargetMark{F}(z)\) を選ぶ．本節では，\(\max\{\MetricDiameter{F(\{x\})}{e},\MetricDiameter{F(\{z\})}{e}\}<d(x,z)\) ならば \(e(y,v)=d(x,z)\) となることを示す（\NamedRef{命題}{lem:tuple-profile}）．

\subsection{単点集合を中心とする閉球}
各 \(x\in X,\ y\in Y\) について，単点集合の像の直径を
\[
 \SingletonDiameter{F}(x)=\MetricDiameter{F(\{x\})}{e},\qquad
 \SingletonDiameter{F^{-1}}(y)=\MetricDiameter{F^{-1}(\{y\})}{d}
\]
と書く．従って \(\SingletonDiameter{F}\colon X\to[0,\infty)\)，
\(\SingletonDiameter{F^{-1}}\colon Y\to[0,\infty)\) である．
\(A,C\in\CompactHyperspace(X)\) ならば \(\abs{\MetricDiameter{A}{d}-\MetricDiameter{C}{d}}\le2\HausdorffDistance{d}(A,C)\) であり，\(e\) についても同じ評価が成り立つ．単点への埋め込みと \(F,F^{-1}\) が距離を保つので，両函数は連続である．
\NamedRef{系}{cor:tuple-minmark} の最小の印は \(x\in \SourceMark{F}(x),\ F(\{x\})\subseteq \TargetMark{F}(x)\) を満たす．
\(\SingletonDiameter{F}(x)\) を閉球から読み取るため，\(A\in\CompactHyperspace(Y)\) を含む閉球の半径の最小値を \(\ChebyshevRadius{e}(A)=\min_{v\in Y}\max_{a\in A}e(v,a)\) と書く．

\begin{proposition}\label{lem:tuple-ballmark}
\(x\in X,\ a\in F(\{x\})\) とする．もしも \(t>\ChebyshevRadius{e}(F(\{x\}))\) ならば，\((\yoclosedball{x}{t}{d},\yoclosedball{a}{t}{e})\) は \(F\) の印である．
\end{proposition}
\begin{proof}
\(A=F(\{x\}),\ r=\ChebyshevRadius{e}(A)\) とし，\(\max_{c\in A}e(v,c)=r\) を満たす \(v\in Y\) を取る．
\(\mathscr{V}=\yoclosedball{A}{t}{\HausdorffDistance{e}},\ \mathscr{W}=\CompactHyperspace(\yoclosedball{a}{t}{e})\) とおく．\(F(\CompactHyperspace(\yoclosedball{x}{t}{d}))=\mathscr{V}\) なので \(\mathscr{V}=\mathscr{W}\) を示せばよい．

まず \(\mathscr{W}\subseteq\mathscr{V}\) を背理法で示す．\(\mathscr{W}\setminus\mathscr{V}\ne\EmptySet\) と仮定する．
\(D\in\mathscr{W}\setminus\mathscr{V}\) を任意に取る．もしも \(z\in D\cap\yoopenball{v}{t-r}{e}\) ならば，全ての \(c\in A\) で
\[
 e(c,D)\le e(c,z)\le e(c,v)+e(v,z)\le r+e(v,z)<t
\]
となる．他方，\(a\in A,\ D\subseteq\yoclosedball{a}{t}{e}\) なので，全ての \(w\in D\) で \(e(w,A)\le e(w,a)\le t\) である．従って \(\HausdorffDistance{e}(A,D)\le t\) となり，\(D\notin\mathscr{V}\) に反する．ゆえに \(e(v,D)\ge t-r\) である．

\(e(v,a)\le r<t\) と \(\max_{c\in A}e(c,v)=r\) より，\(D\cup\{v\}\) と \(\{v\}\) は \(\mathscr{W}\cap\mathscr{V}\) に属する．\(0<\varepsilon<t-r\) とする．\(D_0,D_1\in\mathscr{W}\setminus\mathscr{V}\) について \(\HausdorffDistance{e}(D_0,D_1)>\varepsilon\) ならば，必要に応じて番号を交換し，\(e(c,D_1)>\varepsilon\) となる \(c\in D_0\) を取れる．\(e(c,v)\ge t-r\) なので \(e(c,D_1\cup\{v\})>\varepsilon\) である．また \(\HausdorffDistance{e}(D\cup\{v\},\{v\})\ge e(v,D)\ge t-r\) である．従って
\[
 \PackingNumber{\varepsilon}(\mathscr{W}\cap\mathscr{V},\HausdorffDistance{e})
 \ge \PackingNumber{\varepsilon}(\mathscr{W}\setminus\mathscr{V},\HausdorffDistance{e})+1
\]
が成り立つ．

逆向きの評価を得るため，\(D\in\mathscr{W}\setminus\mathscr{V}\) を一つ固定する．\(F^{-1}(D)\not\subseteq\yoclosedball{x}{t}{d}\) なので，\(w\in F^{-1}(D)\setminus\yoclosedball{x}{t}{d}\) を取れる．\(K=F^{-1}(\{a\})\) とおくと \(F^{-1}(\mathscr{W})=\yoclosedball{K}{t}{\HausdorffDistance{d}}\) であり，\(d(w,K)\le t\) である．各 \(H\in F^{-1}(\mathscr{W}\cap\mathscr{V})\) に対し，\(\HausdorffDistance{d}(H\cup\{w\},K)\le t\) かつ \(H\cup\{w\}\not\subseteq\yoclosedball{x}{t}{d}\) となる．従って \(H\cup\{w\}\in F^{-1}(\mathscr{W}\setminus\mathscr{V})\) である．\(H\subseteq\yoclosedball{x}{t}{d}\) であるから，\(0<\varepsilon<d(w,\yoclosedball{x}{t}{d})\) ならば，任意の \(H_0,H_1\in F^{-1}(\mathscr{W}\cap\mathscr{V})\) と \(c\in H_0\) について，\(d(c,H_1)>\varepsilon\) ならば \(d(c,H_1\cup\{w\})=\min\{d(c,H_1),d(c,w)\}>\varepsilon\) である．従って \(H\mapsto H\cup\{w\}\) は \(\varepsilon\)-分離集合を \(\varepsilon\)-分離集合に写す．\(F\) の等長性より
\[
 \PackingNumber{\varepsilon}(\mathscr{W}\cap\mathscr{V},\HausdorffDistance{e})
 \le \PackingNumber{\varepsilon}(\mathscr{W}\setminus\mathscr{V},\HausdorffDistance{e})
\]
となる．\(\varepsilon\) を \(t-r\) と \(d(w,\yoclosedball{x}{t}{d})\) のいずれよりも小さく取れば矛盾する．従って \(\mathscr{W}\subseteq\mathscr{V}\) である．

この包含を単点集合に用いると，全ての \(c\in A\) について \(\yoclosedball{a}{t}{e}\subseteq\yoclosedball{c}{t}{e}\) が従う．\(a\in A\) は任意であるから，これらの閉球は全て等しい．\(D\in\mathscr{V},\ z\in D\) ならば \(e(z,A)\le t\) であり，ある \(c\in A\) に対して \(z\in\yoclosedball{c}{t}{e}=\yoclosedball{a}{t}{e}\) となる．従って \(D\in\mathscr{W}\) であり，\(\mathscr{V}=\mathscr{W}\) を得る．
\end{proof}

\begin{corollary}\label{lem:tuple-ball}
各 \(x\in X\) について \(\ChebyshevRadius{e}(F(\{x\}))=\SingletonDiameter{F}(x)\) が成り立つ．
\end{corollary}
\begin{proof}
\(A=F(\{x\})\) とおく．\NamedRef{命題}{lem:tuple-ballmark} で \(x\in \yoclosedball{x}{t}{d}\) とすれば，任意の \(a\in A,\ t>\ChebyshevRadius{e}(A)\) について \(A\subseteq \yoclosedball{a}{t}{e}\) を得る．従って \(\MetricDiameter{A}{e}\le \ChebyshevRadius{e}(A)\) である．逆に \(a\in A\) を中心に取ると \(\ChebyshevRadius{e}(A)\le\max_{c\in A}e(a,c)\le\MetricDiameter{A}{e}\) である．
\end{proof}

\begin{corollary}\label{cor:tuple-height}
任意の \(x,z\in X\) に対して
\begin{equation}\label{eq:tuple-height}
 \SingletonDiameter{F}(z)\le\max\{\SingletonDiameter{F}(x),d(x,z)\}
\end{equation}
が成り立つ．
\end{corollary}
\begin{proof}
\(t>\max\{\SingletonDiameter{F}(x),d(x,z)\}\) と \(a\in F(\{x\})\) を取る．\(z\in \yoclosedball{x}{t}{d}\) と \NamedRef{命題}{lem:tuple-ballmark} と \NamedRef{系}{lem:tuple-ball} より \(F(\{z\})\subseteq \yoclosedball{a}{t}{e}\) となる．従って \(\SingletonDiameter{F}(z)=\ChebyshevRadius{e}(F(\{z\}))\le t\) であり，\(t\) を \(\max\{\SingletonDiameter{F}(x),d(x,z)\}\) に近づけて \eqref{eq:tuple-height} を得る．
\end{proof}

\subsection{最小の印から選んだ二点の距離}
\(y\in\TargetMark{F}(x)\) と \(v\in\TargetMark{F}(z)\) を選ぶ．まず単点とコンパクト集合の距離を比較し，その結果を二度用いる．これにより，\(d(x,z)\) が両単点像の直径より大きいとき，この選び方にかかわらず \(e(y,v)=d(x,z)\) が成り立つ．

\begin{lemma}\label{lem:tuple-set-profile}
\(x\in X,\ y\in\TargetMark{F}(x)\) とする．全ての \(H\in\CompactHyperspace(X)\) に対して
\begin{equation}\label{eq:tuple-set-profile}
 \max\{\SingletonDiameter{F}(x),\HausdorffDistance{d}(\{x\},H)\}
 =\max\{\SingletonDiameter{F}(x),\HausdorffDistance{e}(\{y\},F(H))\}
\end{equation}
が成り立つ．
\end{lemma}
\begin{proof}
印 \((M,N)\) と \(t>0\) に対して，
\[
 U=\{u\in X\mid M\subseteq \yoclosedball{u}{t}{d}\},\qquad
 D=\{u\in X\mid \yoopenball{u}{t}{d}\subseteq M\}
\]
とおく．\(U=\bigcap_{a\in M}\yoclosedball{a}{t}{d}\)，\(X\setminus D=\bigcup_{w\notin M}\yoopenball{w}{t}{d}\) より両集合は閉じている．冪空間では
\[
 \begin{aligned}
 \CompactHyperspace(U)&=\bigcap_{C\in\CompactHyperspace(M)}\yoclosedball{C}{t}{\HausdorffDistance{d}},\\
 \CompactHyperspace(D)&=\{H\in\CompactHyperspace(X)\mid\yoopenball{H}{t}{\HausdorffDistance{d}}\subseteq\CompactHyperspace(M)\}
 \end{aligned}
\]
と書ける．第一の等式の右辺に属する \(H\) については，各 \(a\in M\) に対して \(C=\{a\}\) とおくと \(\max_{u\in H}d(u,a)\le t\) を得るので，\(H\subseteq U\) である．逆に \(H\subseteq U\) なら \(d(u,a)\le t\) が各 \(u\in H,\ a\in M\) で成り立つ．第二の等式では \(\HausdorffDistance{d}(H,H\cup\{w\})<t\) が \(u\in H,\ d(u,w)<t\) のときに成り立つ．逆に \(H\subseteq D\) ならば \(\yoopenball{H}{t}{\HausdorffDistance{d}}\) の各元は \(\bigcup_{u\in H}\yoopenball{u}{t}{d}\subseteq M\) に含まれる．従って \(F\) は両部分冪空間を，それぞれ \(N\) と \(e\) を用いて定めた二つの部分冪空間の上に写す．これらを定める閉集合が非空ならば，それぞれが \(F\) の印の成分になる．

\(a\in F(\{x\}),\ t>\SingletonDiameter{F}(x)\) を取り，\NamedRef{命題}{lem:tuple-ballmark} と \NamedRef{系}{lem:tuple-ball} による印 \(M=\yoclosedball{x}{t}{d},\,N=\yoclosedball{a}{t}{e}\) に適用する．\(x\) は上の両条件を満たすので，最小性により全ての \(y\in \TargetMark{F}(x)\) について \(\yoopenball{y}{t}{e}\subseteq N\subseteq \yoclosedball{y}{t}{e}\) である．従って \(H\in\CompactHyperspace(X)\) に対し，\(\HausdorffDistance{d}(\{x\},H)\le t\) ならば \(\HausdorffDistance{e}(\{y\},F(H))\le t\) であり，後者が \(t\) 未満ならば前者は \(t\) 以下である．従って，全ての \(t>\SingletonDiameter{F}(x)\) を動かせば \eqref{eq:tuple-set-profile} が成り立つ．
\end{proof}

\begin{proposition}\label{lem:tuple-profile}
\(x,z\in X,\ y\in \TargetMark{F}(x),\ v\in \TargetMark{F}(z)\) とし，\(c=\max\{\SingletonDiameter{F}(x),\SingletonDiameter{F}(z)\}\) とおく．このとき
\begin{equation}\label{eq:tuple-cross}
 \max\{c,e(y,v)\}=\max\{c,d(x,z)\}
\end{equation}
が成り立つ．
\end{proposition}
\begin{proof}
\NamedRef{補題}{lem:tuple-set-profile} の \eqref{eq:tuple-set-profile} を，まず \(x,y,H=\{z\}\) に，次に \(z,v,H=F^{-1}(\{y\})\) に用いる．二つの等式でさらに \(c\) との最大値を取ると
\[
 \begin{aligned}
 \max\{c,d(x,z)\}
 &=\max\{c,\HausdorffDistance{e}(\{y\},F(\{z\}))\}\\
 &=\max\{c,\HausdorffDistance{d}(F^{-1}(\{y\}),\{z\})\}\\
 &=\max\{c,e(y,v)\}
 \end{aligned}
\]
となり，\eqref{eq:tuple-cross} を得る．
\end{proof}

\begin{corollary}\label{cor:tuple-mindiam}
各 \(x\in X\) について \(\MetricDiameter{\SourceMark{F}(x)}{d}=\MetricDiameter{\TargetMark{F}(x)}{e}=\max_{z\in \SourceMark{F}(x)}\SingletonDiameter{F}(z)=\SingletonDiameter{F}(x)\) が成り立つ．
\end{corollary}
\begin{proof}
\eqref{eq:tuple-cross} で \(z=x\) とすると \(\MetricDiameter{\TargetMark{F}(x)}{e}\le \SingletonDiameter{F}(x)\) となる．\(F(\{x\})\subseteq \TargetMark{F}(x)\) が逆の不等式を与える．\NamedRef{命題}{cit:tuple-mikhailov} より部分冪空間の直径は基礎の直径に等しく，\(F(\CompactHyperspace(\SourceMark{F}(x)))=\CompactHyperspace(\TargetMark{F}(x))\) なので \(\MetricDiameter{\SourceMark{F}(x)}{d}=\SingletonDiameter{F}(x)\) である．各 \(z\in \SourceMark{F}(x)\) で \eqref{eq:tuple-height} の右辺は \(\SingletonDiameter{F}(x)\) 以下であり，\(x\in \SourceMark{F}(x)\) で等号を取る．
\end{proof}

\subsection{候補集合の非空性}
次に \(y\in\TargetMark{F}(x)\) を，逆向きの単点像にも \(\SingletonDiameter{F^{-1}}(y)=\SingletonDiameter{F}(x)\) が成り立つように選ぶ．そのために，まず任意の印の両成分でこれらの最大値を比較する．

\begin{proposition}\label{prop:tuple-level}
\(F\) の全ての印 \((E,L)\) について \(\max_{x\in E} \SingletonDiameter{F}(x)=\max_{y\in L} \SingletonDiameter{F^{-1}}(y)\) が成り立つ．
\end{proposition}
\begin{proof}
\(c=\max_L \SingletonDiameter{F^{-1}}\) とし，ある \(x\in E\) が \(r=\SingletonDiameter{F}(x)>c\) を満たすと仮定する．各 \(v\in L\) に対し \(u(v)\in F^{-1}(\{v\})\subseteq E\) を一つ取る．\(\HausdorffDistance{e}(\{v\},F(\{u(v)\}))=\HausdorffDistance{d}(F^{-1}(\{v\}),\{u(v)\})\le \SingletonDiameter{F^{-1}}(v)\) なので \NamedRef{系}{lem:tuple-ball} により \(\SingletonDiameter{F}(u(v))\le c\) である．\eqref{eq:tuple-height} より \(d(x,u(v))\ge r\) となる．\(u(v)\in F^{-1}(\{v\})\subseteq\TargetMark{F^{-1}}(v)\) なので，\eqref{eq:tuple-cross} を \(F^{-1}\) に適用すると，全ての \(v,w\in L\) で \(\max\{c,d(u(v),u(w))\}=\max\{c,e(v,w)\}\) である．
\(H\in\CompactHyperspace(E)\) に対し \(J(H)=\cl_E\!\bigl(\{u(v)\mid v\in F(H)\}\bigr)\) とおく．実数と \(c\) の最大値を取る操作は，非空族の上限，および下限と交換する．ここで \(\cl_E\) は \(E\) における閉包を表す．閉包を取っても Hausdorff 距離の式に現れる上限・下限は変わらない．従って \(H,D\in\CompactHyperspace(E)\) について
\[
 \begin{aligned}
 \max\{c,\HausdorffDistance{d}(J(H),J(D))\}&=\max\{c,\HausdorffDistance{e}(F(H),F(D))\}\\
                         &=\max\{c,\HausdorffDistance{d}(H,D)\}
 \end{aligned}
\]
が成り立つ．全ての \(J(H)\) は \(\yoopenball{x}{r}{d}\) を避ける．\(H_j=J^j(\{x\})\) とおくと \(j>0\) で \(\HausdorffDistance{d}(H_0,H_j)\ge r\) である．\(i<j\) では直前の等式により \(\max\{c,\HausdorffDistance{d}(H_i,H_j)\}=\max\{c,\HausdorffDistance{d}(H_0,H_{j-i})\}\ge r>c\) となるので，\(\HausdorffDistance{d}(H_i,H_j)\ge r\) を得る．これは \(\CompactHyperspace(E)\) の全有界性に反する．よって \(\max_E \SingletonDiameter{F}\le\max_L \SingletonDiameter{F^{-1}}\) であり，逆写像から等号を得る．
\end{proof}

各 \(x\in X\) の\emph{候補集合}を
\[
 \Candidates{F}(x)=\{y\in\TargetMark{F}(x)\mid\SingletonDiameter{F^{-1}}(y)=\SingletonDiameter{F}(x)\}
\]
と定める．以下，\(F\) を別の冪空間の等長同型写像 \(J\) に替えたときも，単点像の直径，最小の印と候補集合を，それぞれ \(\SingletonDiameter{J},(\SourceMark{J},\TargetMark{J}),\Candidates{J}\) で表す．
\begin{corollary}\label{cor:tuple-candidates}
任意の \(x\in X\) に対して \(\Candidates{F}(x)\) は非空コンパクトである．
\end{corollary}
\begin{proof}
\NamedRef{命題}{prop:tuple-level} と \NamedRef{系}{cor:tuple-mindiam} により \(\max_{y\in \TargetMark{F}(x)}\SingletonDiameter{F^{-1}}(y)=\max_{z\in \SourceMark{F}(x)} \SingletonDiameter{F}(z)=\SingletonDiameter{F}(x)\) である．\(\Candidates{F}(x)\) はコンパクト集合 \(\TargetMark{F}(x)\) 上で連続函数 \(\SingletonDiameter{F^{-1}}\) がこの最大値を取る点全体なので結論を得る．
\end{proof}
\section{有限配置による復元と最大値集合への帰着}\label{sec:tuple-reduction}
本節では，有限列を任意の精度で配置できれば，全ての印を保つ一つの等長同型写像が得られることを示す．次に，配置すべき有限列を，単点像の直径が最大となる点の列に絞る．

\subsection{有限配置と等長同型写像}
\(\varepsilon>0\) とする．有限列 \(\{x_i\}_{0\le i<m}\) が\emph{精度 \(\varepsilon\) で配置できる}とは，\(y_i\in \Candidates{F}(x_i)\) を同時に選んで，全ての \(0\le i<j<m\) に対して
\begin{equation}\label{eq:tuple-place}
 \max\{\varepsilon,e(y_i,y_j)\}\ge\max\{\varepsilon,d(x_i,x_j)\}
\end{equation}
とできることをいう．以下の帰納法で \(F\) を別の等長同型写像 \(J\) に替えるときは \(\Candidates{J}(x_i)\) を用いる．

すなわち，\(d(x_i,x_j)>\varepsilon\) である全ての対に同じ列 \((y_i)_{0\le i<m}\) を用い，\(e(y_i,y_j)\ge d(x_i,x_j)\) を要求する．

両向きの有限配置に \NamedRef{定理}{cit:tuple-nakajima-shioya} を適用する．さらに \(x\) の像を \(\Candidates{F}(x)\) の中に選び，全ての印を保つ等長同型写像を得る．

\begin{proposition}\label{lem:tuple-global}
もしも \(F\) と \(F^{-1}\) のそれぞれについて，各 \(\varepsilon>0\) で全ての有限列を精度 \(\varepsilon\) で配置できるならば，等長同型写像 \(f\colon\MetricSpace{X}{d}\to\MetricSpace{Y}{e}\) で，全ての \(x\in X\) に対して \(f(x)\in\Candidates{F}(x)\) を満たし，かつ全ての \(F\) の印 \((E,L)\) に対して \(f(E)=L\) を満たすものがある．
\end{proposition}
\begin{proof}
有限列 \(x_0,\ldots,x_{m-1}\in X\) を固定する．各 \(n\in\Nzero\) について，精度 \(2^{-n}\) の配置 \((y_{0,n},\ldots,y_{m-1,n})\) を取る．\(i<j\) で \(d(x_i,x_j)>0\) ならば，\(2^{-n}<d(x_i,x_j)\) を満たす全ての \(n\) について \eqref{eq:tuple-place} より \(e(y_{i,n},y_{j,n})\ge d(x_i,x_j)\) である．従って \(d(x_i,x_j)=0\) の場合も含めて
\[
 d(x_i,x_j)\le\liminf_{n\to\infty}e(y_{i,n},y_{j,n})
\]
を得る．\(F^{-1}\) の配置にこの議論を用いれば，\(X,Y\) を入れ替えた条件も成り立つ．中島・塩谷の \NamedRef{定理}{cit:tuple-nakajima-shioya} により，等長同型写像 \(j\colon\MetricSpace{Y}{e}\to\MetricSpace{X}{d}\) がある．

各 \(y_{i,n}\) は \(\Candidates{F}(x_i)\) に属し，これらの集合は \NamedRef{系}{cor:tuple-candidates} によりコンパクトである．従って一つの収束部分列の極限 \((y_i)_{0\le i<m}\) が全ての \(i<j\) で \(e(y_i,y_j)\ge d(x_i,x_j)\) を満たす．コンパクト積 \(\Omega_X=\prod_{x\in X}\Candidates{F}(x)\) において，各条件
\[
 C_{x,z}=\{u\in\Omega_X\mid e(u(x),u(z))\ge d(x,z)\}\qquad(x,z\in X)
\]
は閉である．有限個の条件に現れる相異なる点を一度ずつ並べれば，上の極限がそれらを同時に満たす．有限交差性より \(f\in\bigcap_{x,z\in X}C_{x,z}\) がある．\(j\circ f\colon\MetricSpace{X}{d}\to\MetricSpace{X}{d}\) は距離を縮めないので，\NamedRef{定理}{lem:tuple-compactmap} により等長同型写像である．従って \(f=j^{-1}\circ(j\circ f)\) も等長同型写像である．

任意の印 \((E,L)\) に対し，\(x\in E\) ならば \(f(x)\in \Candidates{F}(x)\subseteq \TargetMark{F}(x)\subseteq L\) である．従って \(f(E)\subseteq L\) である．逆の包含を得るため，各 \(A\in\CompactHyperspace(E)\) を \(F^{-1}(f(A))\) に写す．\(f(A)\subseteq L\) と \(F^{-1}(\CompactHyperspace(L))=\CompactHyperspace(E)\) により，これは \(\Kmetric{E}{d}\) からそれ自身への等長埋め込みである．\NamedRef{定理}{lem:tuple-compactmap} によるその全射性から \(\CompactHyperspace(f(E))=F(\CompactHyperspace(E))=\CompactHyperspace(L)\) を得る．単点集合の所属を比較すると \(f(E)=L\) が従う．
\end{proof}

\subsection{最大値集合への帰着}
有限個の候補点を独立に選ぶ．配置の不等式をわずかに緩めても同時に満たせないとき，どの添字に障害が生じるかを調べる．
有限列 \(\{x_i\}_{0\le i<m}\)，\(\varepsilon>0\) を固定する．
各 \(\Candidates{F}(x_i)\) 上の全台確率測度 \(\nu_i\) を取る（\NamedRef{系}{cor:tuple-candidates}）．積空間 \(\Omega=\prod_{i=0}^{m-1}\Candidates{F}(x_i)\) に \(\lambda=\bigotimes_{i=0}^{m-1}\nu_i\) を入れる．座標射影 \(Y_i\colon\Omega\to\Candidates{F}(x_i)\) は独立で，\((Y_i)\Pushforward\lambda=\nu_i\) である．
\(\delta>0,\ 0\le i<j<m\) に対して開集合
\[
 U_{ij}(\delta)=\{(y_0,\ldots,y_{m-1})\in\Omega\mid
  \max\{\varepsilon,e(y_i,y_j)\}>\max\{\varepsilon,d(x_i,x_j)\}-\delta\}
\]
を取る．\(U_{ij}(\delta)\) の有限交差は，非空ならば \(\lambda\) の全台性により正の測度を持つ．

\begin{lemma}\label{lem:tuple-minimal-pairs}
\(\delta>0\) とする．もしも \(\lambda(\bigcap_{(i,j)\in I}U_{ij}(\delta))=0\) となる添字対の集合 \(I\) が包含に関して極小ならば，ある \(R>\varepsilon\) が存在し，\(I\) に現れる相異なる添字を \(i_0,\ldots,i_{k-1}\) と並べて，
\[
 \SingletonDiameter{F}(x_{i_a})=R\quad(0\le a<k),\qquad
 \min_{0\le b<a}d(x_{i_a},x_{i_b})\le R\quad(1\le a<k)
\]
とできる．
\end{lemma}
\begin{proof}
\(\lambda(\Omega)=1\) なので \(I\ne\EmptySet\) である．\(\SingletonDiameter{F}(x_i)\ne \SingletonDiameter{F}(x_j)\) とする．任意の \(\omega\in\Omega\) に対し \(u_i=Y_i(\omega),\ u_j=Y_j(\omega)\) とおく．候補集合の定義より \(\SingletonDiameter{F^{-1}}(u_i)=\SingletonDiameter{F}(x_i)\) であり，\(j\) についても同様である．従って \eqref{eq:tuple-height} を両側に用いると，\(d(x_i,x_j)\) と \(e(u_i,u_j)\) はともに \(\max\{\SingletonDiameter{F}(x_i),\SingletonDiameter{F}(x_j)\}\) 以上である．\eqref{eq:tuple-cross} より \(e(u_i,u_j)=d(x_i,x_j)\) となるので \(U_{ij}(\delta)=\Omega\) である．\(\SingletonDiameter{F}(x_i)=\SingletonDiameter{F}(x_j)=R\) の場合も，\(R\le \varepsilon\) または \(d(x_i,x_j)>R\) ならば \eqref{eq:tuple-cross} より \(U_{ij}(\delta)=\Omega\) である．従って \((i,j)\in I\) ならば \(\SingletonDiameter{F}(x_i)=\SingletonDiameter{F}(x_j)>\varepsilon,\ d(x_i,x_j)\le \SingletonDiameter{F}(x_i)\) が成り立つ．

\(I\) の一対を取り，既に現れた添字を含む対を，それ以上加えられなくなるまで \(I\) から取る．得た対全体を \(I_0\) とし，\(I_1=I\setminus I_0\) とおく．もしも \(I_1\ne\EmptySet\) ならば，\(I_0\) に現れる添字と \(I_1\) に現れる添字は互いに素である．従って集合 \(A_h=\bigcap_{(i,j)\in I_h}U_{ij}(\delta)\)（\(h=0,1\)）は独立である．どちらの確率も \(I\) の極小性により正なので，
\[
 0=\lambda(A_0\cap A_1)=\lambda(A_0)\lambda(A_1)>0
\]
となって矛盾する．従って \(I_0=I\) である．各対の両端で \(\SingletonDiameter{F}\) の値が等しいことを，対を加えた順に用いると，\(I\) に現れる全ての添字 \(i\) で \(\SingletonDiameter{F}(x_i)\) は同じ値 \(R>\varepsilon\) を取る．
最初の対の両端から始め，新しく現れる添字を加えた順に並べると，二番目以降の各点は先に現れた一点と距離 \(R\) 以下で結ばれる．
\end{proof}

\begin{lemma}\label{lem:tuple-lower-mark}
\(B=\max_X\SingletonDiameter{F}\) とし，\(\varepsilon<R<B\) とする．もしも \(u_0,\ldots,u_{k-1}\in X\)（\(k\ge1\)）が全て \(\SingletonDiameter{F}(u_a)=R\) を満たし，各 \(1\le a<k\) に対して \(\min_{b<a}d(u_a,u_b)\le R\) ならば，\(F\) の印 \((M,N)\) で
\[
 \{u_a\mid 0\le a<k\}\subseteq M,\qquad
 \PackingNumber{\varepsilon}(M,d)<\PackingNumber{\varepsilon}(X,d)
\]
を満たすものがある．
\end{lemma}
\begin{proof}
\((M_0,N_0)=(\SourceMark{F}(u_0),\TargetMark{F}(u_0))\) として，閉近傍を反復する．すなわち，
\[
 (M_{h+1},N_{h+1})=(\setclosed{M_h}{R}{d},\setclosed{N_h}{R}{e})\qquad(0\le h<k-1)
\]
と定める．\NamedRef{命題}{lem:tuple-parallel} よりいずれも印である．新しい点 \(u_{h+1}\) は既出の点から距離 \(R\) 以下にあるので，\(\{u_0,\ldots,u_h\}\subseteq M_h\) が各 \(h\) で成り立つ．\NamedRef{系}{cor:tuple-mindiam} より \(\max_{M_0}\SingletonDiameter{F}=R\) であり，\eqref{eq:tuple-height} によって \(\max_{M_h}\SingletonDiameter{F}\le R\) が保たれる．\((M,N)=(M_{k-1},N_{k-1})\) とし，\(\SingletonDiameter{F}(w)=B\) を満たす \(w\in X\) を取る．各 \(z\in M\) で \(\SingletonDiameter{F}(z)\le R<B\) なので，同じ評価より \(d(w,z)\ge B>\varepsilon\) である．従って \(\PackingNumber{\varepsilon}(M,d)+1\le\PackingNumber{\varepsilon}(X,d)\) である．
\end{proof}

\begin{proposition}\label{prop:tuple-reduce}
\(\varepsilon>0\) を固定し，\(n=\PackingNumber{\varepsilon}(X,d)\)，\(B=\max_X \SingletonDiameter{F}\) とおく．\(\PackingNumber{\varepsilon}(U,p)<n\) を満たす任意の非空コンパクト距離空間 \(\MetricSpace{U}{p}\) と任意の冪空間の等長同型写像 \(J\colon \Kmetric{U}{p}\to\Kmetric{V}{q}\)（\(\MetricSpace{V}{q}\) は非空コンパクト）に対して，\(U\) の全ての有限列を精度 \(\varepsilon\) で配置できると仮定する．もしも \(F\) について \(\{x\in X\mid \SingletonDiameter{F}(x)=B\}\) の全ての有限列を精度 \(\varepsilon\) で配置できるならば，\(X\) の全ての有限列を精度 \(\varepsilon\) で配置できる．
\end{proposition}
\begin{proof}
有限列 \(\{x_i\}_{0\le i<m}\) について，上で定めた積測度 \(\lambda\) を取る．もしもある \(\delta>0\) で \(\lambda(\bigcap_{i<j}U_{ij}(\delta))=0\) ならば，そのような交わりを与える添字対の極小な集合 \(I\) がある．\NamedRef{補題}{lem:tuple-minimal-pairs} の \(R\) と \(i_0,\ldots,i_{k-1}\) を取る．
\(R=B\) ならば，最大値集合上の配置の仮定を \(x_{i_0},\ldots,x_{i_{k-1}}\) に適用する．残りの座標を任意に補うと \(\bigcap_{(i,j)\in I}U_{ij}(\delta)\) の一点を得る．
\(R<B\) ならば，\NamedRef{補題}{lem:tuple-lower-mark} をこれらの \(x_{i_a}\) に用い，\(\PackingNumber{\varepsilon}(M,d)<n\) である印 \((M,N)\) を取る．
\(J=\left.F\right|_{\CompactHyperspace(M)}\colon\Kmetric{M}{d|_{M^2}}\to\Kmetric{N}{e|_{N^2}}\) に分離点数が小さい空間に対する仮定を適用する．各添字に対応する \(x=x_{i_h}\) は \(M\) に属し，最小性から \(\SourceMark{F}(x)\subseteq M,\ \TargetMark{F}(x)\subseteq N\) である．従って \((\SourceMark{F}(x),\TargetMark{F}(x))\) は \(J\) の印でもあり，\(\TargetMark{J}(x)\subseteq \TargetMark{F}(x)\) を得る．\(M,N\) の各点における単点像は制限の前後で等しいので \(\Candidates{J}(x)\subseteq \Candidates{F}(x)\) となる．帰納法で得た配置に，残りの添字について任意の候補点を加えれば \(\bigcap_{(i,j)\in I}U_{ij}(\delta)\ne\EmptySet\) となる．いずれの場合にもこの交わりは非空開集合なので，\(\lambda\) の全台性より正の測度を持つ．これは \(I\) の選び方に反する．

各 \(k\in\Nzero\) について \(\delta=2^{-k}\) とし，共通部分 \(\bigcap_{0\le i<j<m}U_{ij}(2^{-k})\) に属する \(\omega_k\) を取る．\(\Omega\) のコンパクト性により \(\omega_{k_\ell}\to\omega\) となる部分列がある．\(2^{-k_\ell}\to0\) と距離の連続性から \(y_i=Y_i(\omega)\) は \eqref{eq:tuple-place} を満たす．
\end{proof}
\section{印の除去と最大値集合の冪空間}\label{sec:tuple-deletion}
\(\SingletonDiameter{F}\) が一定でない場合を扱う．目標は，この函数が最大となる点の集合 \(H\) と，\(\SingletonDiameter{F^{-1}}\) が最大となる点の集合 \(K\) の冪空間を，距離を切断した後で対応させることである．得られる写像には，各印 \((M,N)\) を \(H,K\) に制限してできる部分冪空間も対応させる必要がある．

\subsection{離れた二部分の冪空間の積表示}
距離空間 \(\MetricSpace{X}{d},\MetricSpace{Y}{e}\) の台集合の積は \(X\times Y\) と書き，その最大距離を
\[
 (d\bp e)((x,y),(w,z))=\max\{d(x,w),e(y,z)\}
\]
で定める．
\begin{lemma}[Bandt {\cite[第2節，Product lemma，176頁]{Bandt1986}}]\label{cit:tuple-bandt}
距離空間 \(\MetricSpace{X}{d}\) の二つの非空コンパクト部分集合 \(E_0,E_1\) について，\(s=\min_{x\in E_0,\,y\in E_1}d(x,y)>0\) とする．もしも \(A,C\in\CompactHyperspace(E_0\cup E_1)\) がいずれも \(E_0,E_1\) の両方と交わり，\(\HausdorffDistance{d}(A,C)<s\) ならば
\[
 \HausdorffDistance{d}(A,C)
    =\max_{0\le i\le1}\HausdorffDistance{d}(A\cap E_i,C\cap E_i)
\]
である．
\end{lemma}

非空コンパクト距離空間 \(\MetricSpace{X}{d}\) と \(B>0\) に対して \(\MetricDiameter{X}{d}\le B\) とする．非空な真のコンパクト部分集合 \(E\) を取り，\(D=X\setminus E\) とおく．\(\AugmentedHyperspace(E)=\CompactHyperspace(E)\cup\{\EmptySet\}\) 上で \(\HausdorffDistance{d}\) を拡張し，\(\EmptySet\) と各非空集合との距離を \(B\) とする．この距離を \(\delta_E\) と書く．

\begin{proposition}\label{lem:tuple-union-product}
もしも全ての \(x\in D,\ z\in E\) について \(d(x,z)=B\) ならば，和集合を取る写像
\[
 \begin{aligned}
 \Phi_X\colon
 \MetricSpace{\CompactHyperspace(D)\times\AugmentedHyperspace(E)}
             {\HausdorffDistance{d}\bp\delta_E}
 &\to
 \MetricSpace{\CompactHyperspace(X)\setminus\CompactHyperspace(E)}{\HausdorffDistance{d}},\\
 (A,C)&\longmapsto A\cup C
 \end{aligned}
\]
は等長同型写像である．
\end{proposition}
\begin{proof}
\(D\) と \(E\) は正に離れており，ともに閉集合である．従って \(H\mapsto(H\cap D,H\cap E)\) が \(\Phi_X\) の逆写像になる．\(A_0,A_1\in\CompactHyperspace(D),\ C_0,C_1\in\AugmentedHyperspace(E)\) を取る．
\[
 \HausdorffDistance{d}(A_0\cup C_0,A_1\cup C_1)
   =\max\{\HausdorffDistance{d}(A_0,A_1),\delta_E(C_0,C_1)\}
\]
が成り立つことを示す．\(C_0,C_1\) がともに非空ならば，和集合を取ることで Hausdorff 距離は座標ごとの距離の最大値以下になる．両辺は \(B\) 以下であり，左辺が \(B\) 未満ならば \NamedRef{補題}{cit:tuple-bandt} により等号が成り立つ．左辺が \(B\) のときも等号である．\(C_0,C_1\) の一方だけが空ならば両辺は \(B\) であり，ともに空ならば両辺は \(\HausdorffDistance{d}(A_0,A_1)\) である．
\end{proof}

\subsection{空集合を取る確率と補集合の復元}
各因子から独立に取った点の相互の距離と，それらの点から指定した閉集合までの距離を用いる．次の定理により，等長同型写像が左右の積測度を保つように，各因子上の全台確率測度を選べる．因子が一つの積はその因子と同一視する．
\begin{theorem}[著者 {\cite[系9.6]{IshikiCancellation}}]\label{cit:tuple-product}
非空コンパクト距離空間の高々可算な族を取り，その元を重複を許して正の有限個並べた全ての順序積に最大距離を入れる．各積 \(\MetricSpace{X}{d}\) に全台確率測度 \(\mu_{X,d}\) を同時に選び，積の間の任意の等長同型写像 \(J\colon\MetricSpace{X}{d}\to\MetricSpace{Y}{e}\) について \(J\Pushforward\mu_{X,d}=\mu_{Y,e}\) を満たし，任意の二つの積 \(\MetricSpace{X}{d},\MetricSpace{Y}{e}\) について
\[
 \mu_{X\times Y,\,d\bp e}=\mu_{X,d}\otimes\mu_{Y,e}
\]
を満たすようにできる．左辺の積は二つの因子列を順に並べた積と同一視する．
\end{theorem}

各点に \(k\) 個の閉集合までの距離を対応させると，\(\R^k\) に値を取る連続写像が得られる．点の相互の距離とこの写像の値の同時分布に，次の復元定理を用いる．

\begin{theorem}[Depperschmidt--Greven--Pfaffelhuber {\cite[定理1]{DepperschmidtGrevenPfaffelhuber2011}}]\label{cit:tuple-marked-law}
非空コンパクト距離空間 \(\MetricSpace{X}{d},\MetricSpace{Y}{e}\) にそれぞれ全台確率測度 \(\mu,\nu\) を取る．\(k\ge1\) とし，\(\varphi_X\colon X\to\R^k,\ \varphi_Y\colon Y\to\R^k\) を連続写像とする．各正整数 \(m\) に対し，連続写像
\[
 \begin{aligned}
 \SampleObservation{d}{\varphi_X}{m}\colon X^m&\to[0,\infty)^{\binom m2}\times(\R^k)^m,\\
 (x_i)_{0\le i<m}&\longmapsto
 \bigl(\DistTuple{d}{m}(x_0,\ldots,x_{m-1}),(\varphi_X(x_i))_{0\le i<m}\bigr)
 \end{aligned}
\]
を定め，\(\SampleObservation{e}{\varphi_Y}{m}\) も同様に定める．もしも全ての \(m\) で
\[
 (\SampleObservation{d}{\varphi_X}{m})\Pushforward\mu^{\otimes m}
   =(\SampleObservation{e}{\varphi_Y}{m})\Pushforward\nu^{\otimes m}
\]
ならば，\(g\Pushforward\mu=\nu,\ \varphi_Y\circ g=\varphi_X\) を満たす等長同型写像 \(g\colon\MetricSpace{X}{d}\to\MetricSpace{Y}{e}\) がある．
\end{theorem}
\begin{proof}
\(X\times\R^k,\ Y\times\R^k\) にそれぞれ確率測度
\[
 \alpha=(\mathrm{id}_X,\varphi_X)\Pushforward\mu,\qquad
 \beta=(\mathrm{id}_Y,\varphi_Y)\Pushforward\nu
\]
を入れる．仮定により，無限距離行列と付随する値の列の同時分布は円柱集合上で一致し，従って等しい．第一周辺はそれぞれ全台の \(\mu,\nu\) であるから，Depperschmidt，Greven および Pfaffelhuber の定理1により，等長同型写像 \(g\colon\MetricSpace{X}{d}\to\MetricSpace{Y}{e}\) で \((g\times\mathrm{id}_{\R^k})\Pushforward\alpha=\beta\) を満たすものがある．第一周辺を取ると \(g\Pushforward\mu=\nu\) である．連続性と全台性より，\(\alpha\) の台は \(\{(x,\varphi_X(x))\mid x\in X\}\)，\(\beta\) の台は \(\{(y,\varphi_Y(y))\mid y\in Y\}\) である．従って全ての \(x\in X\) で \(\varphi_Y(g(x))=\varphi_X(x)\) が成り立つ．
\end{proof}

\NamedRef{命題}{lem:tuple-max-law} では，独立な二つの確率ベクトルの座標ごとの最大値を取る．一方のベクトルが正の確率で零になるとき，その分布と最大値の分布から他方の分布を求める．
\begin{proposition}\label{lem:tuple-max-law}
\(B>0\)，正整数 \(n\) と \([0,B]^n\) 上の確率測度 \(\alpha,\beta,\gamma\) を取る．写像 \(T\colon[0,B]^n\times[0,B]^n\to[0,B]^n\) を \(T(u,v)=(\max\{u_i,v_i\})_{0\le i<n}\) と定める．もしも \(\gamma(\{\boldsymbol{0}\})>0\) であり，
\[
 T\Pushforward(\alpha\otimes\gamma)=T\Pushforward(\beta\otimes\gamma)
\]
ならば，\(\alpha=\beta\) である．
\end{proposition}
\begin{proof}
\(\mathbf t=(t_i)_{0\le i<n}\in[0,B]^n\) に対し \(R(\mathbf t)=\prod_{i<n}[0,t_i]\) とおく．\(T^{-1}(R(\mathbf t))=R(\mathbf t)\times R(\mathbf t)\) なので，仮定の両辺を \(R(\mathbf t)\) で評価すると
\[
 \alpha(R(\mathbf t))\,\gamma(R(\mathbf t))
 =\beta(R(\mathbf t))\,\gamma(R(\mathbf t))
\]
となる．\(\gamma(R(\mathbf t))\ge\gamma(\{\boldsymbol{0}\})>0\) で割れば \(\alpha(R(\mathbf t))=\beta(R(\mathbf t))\) を得る．これらの直方体は有限交差で閉じており，Borel 集合族を生成するので，\(\alpha=\beta\) が従う．
\end{proof}

以下この小節では，\(B>0\)，\(\max\{\MetricDiameter{X}{d},\MetricDiameter{Y}{e}\}\le B\) とし，\(E\ne X\) である \(F\) の印 \((E,L)\) を取る．\(D=X\setminus E,\ W=Y\setminus L\) とおき，
\[
 d(x,z)=B\quad(x\in D,\ z\in E),\qquad e(y,v)=B\quad(y\in W,\ v\in L)
\]
を仮定する．\(F\) は全単射であり \(E\ne X\) なので \(L\ne Y\) である．\(\MetricSpace{\AugmentedHyperspace(L)}{\delta_L}\) を \(\MetricSpace{\AugmentedHyperspace(E)}{\delta_E}\) と同様に定める．

\begin{lemma}\label{lem:tuple-trace-law}
\(\CompactHyperspace(D),\CompactHyperspace(W)\) 上にそれぞれ全台確率測度 \(\mu_0,\nu_0\) を選び，次の条件を満たすようにできる．\(k\ge1\) とし，\(D\cap M_a,\ W\cap N_a\) がともに非空となる \(F\) の印 \((M_a,N_a)\) を \(0\le a<k\) について取る．\(\mathscr{A}_a=\CompactHyperspace(D\cap M_a),\ \mathscr{B}_a=\CompactHyperspace(W\cap N_a)\) とおき，
\[
 \varphi_D(A)=(\HausdorffDistance{d}(A,\mathscr{A}_a))_{0\le a<k},\qquad
 \varphi_W(C)=(\HausdorffDistance{e}(C,\mathscr{B}_a))_{0\le a<k}
\]
と定めると，全ての正整数 \(m\) について
\[
 \bigl(\SampleObservation{\HausdorffDistance{d}}{\varphi_D}{m}\bigr)\Pushforward\mu_0^{\otimes m}
 =\bigl(\SampleObservation{\HausdorffDistance{e}}{\varphi_W}{m}\bigr)\Pushforward\nu_0^{\otimes m}
\]
が成り立つ．
\end{lemma}
\begin{proof}
\(F\) は全単射で \(F(\CompactHyperspace(E))=\CompactHyperspace(L)\) を満たすので，
\[
 F(\CompactHyperspace(X)\setminus\CompactHyperspace(E))
   =\CompactHyperspace(Y)\setminus\CompactHyperspace(L)
\]
である．従って \NamedRef{命題}{lem:tuple-union-product} の二つの和集合写像について \(G=\Phi_Y^{-1}\circ F\circ\Phi_X\) は積の間の等長同型写像である．さらに \(G_1(C)=F(C)\)（\(C\in\CompactHyperspace(E)\)），\(G_1(\EmptySet)=\EmptySet\) とすれば，\(G_1\colon\MetricSpace{\AugmentedHyperspace(E)}{\delta_E}\to\MetricSpace{\AugmentedHyperspace(L)}{\delta_L}\) も等長同型写像である．

各印 \((M,N)\) に対し，和集合写像の逆を用いると
\begin{equation}\label{eq:tuple-prodmark}
 \Phi_X^{-1}\bigl(\CompactHyperspace(M)\setminus\CompactHyperspace(E)\bigr)
   =\CompactHyperspace(D\cap M)\times\bigl(\CompactHyperspace(E\cap M)\cup\{\EmptySet\}\bigr)
\end{equation}
となる．\(G\) は右辺を \(W,L,N\) に対する積へ写す．また \(F(\CompactHyperspace(E)\cap\CompactHyperspace(M))=\CompactHyperspace(L)\cap\CompactHyperspace(N)\) なので \(G_1(\CompactHyperspace(E\cap M)\cup\{\EmptySet\})=\CompactHyperspace(L\cap N)\cup\{\EmptySet\}\) が成り立つ．

二つの積とその因子に著者の \NamedRef{定理}{cit:tuple-product} を適用する．\(\CompactHyperspace(D),\AugmentedHyperspace(E)\) 上の全台確率測度をそれぞれ \(\mu_0,\mu_1\)，\(\CompactHyperspace(W),\AugmentedHyperspace(L)\) 上のものを \(\nu_0,\nu_1\) と書くと，
\[
 G\Pushforward(\mu_0\otimes\mu_1)=\nu_0\otimes\nu_1,\qquad
 (G_1)\Pushforward\mu_1=\nu_1
\]
が成り立つ．これらの測度は印の族にも正整数 \(m\) にも依存しない．

正整数 \(m\) を固定する．\(\MetricSpace{Z}{h}\) を \(\Kmetric{D}{d}\) または \(\MetricSpace{\AugmentedHyperspace(E)}{\delta_E}\) とする．前者では \(\mathscr{C}_a=\mathscr{A}_a\)，後者では \(\mathscr{C}_a=\CompactHyperspace(E\cap M_a)\cup\{\EmptySet\}\) と置く．\(\varphi(z)=(h(z,\mathscr{C}_a))_{0\le a<k}\) の各成分は \(1\)-Lipschitz である．写像 \(\SampleObservation{h}{\varphi}{m}\) を二つの場合に順に \(\LeftObs_0,\LeftObs_1\) と書き，\(W,L,N_a\) について同様に定めた写像を \(\RightObs_0,\RightObs_1\) と書く．どの距離も \(B\) 以下である．

積空間 \(\Omega=(\CompactHyperspace(D)\times\AugmentedHyperspace(E))^m\) に確率測度 \(\lambda=(\mu_0\otimes\mu_1)^{\otimes m}\) を入れる．
\(U\colon\Omega\to\CompactHyperspace(D)^m,\ V\colon\Omega\to\AugmentedHyperspace(E)^m\) を，
\(\omega=((u_i,v_i))_{0\le i<m}\) に対して \(U(\omega)=(u_i)_{0\le i<m},\ V(\omega)=(v_i)_{0\le i<m}\) と定める．すると
\[
 (U,V)\Pushforward\lambda=\mu_0^{\otimes m}\otimes\mu_1^{\otimes m}
\]
であるから，\(U,V\) は独立である．積での二点間の距離は座標ごとの距離の最大値である．\eqref{eq:tuple-prodmark} の積集合までの距離も，各因子で最近点を一つずつ取れば，二つの因子での距離の最大値に等しい．従って \(m\) 点間の距離と各点からこれらの積集合までの距離を並べた確率変数は \(T(\LeftObs_0(U),\LeftObs_1(V))\) である．ここで \(T\) は \NamedRef{命題}{lem:tuple-max-law} の写像で，座標数は \(n=\binom m2+mk\) である．

\(\alpha=(\LeftObs_0)\Pushforward\mu_0^{\otimes m},\ \beta=(\RightObs_0)\Pushforward\nu_0^{\otimes m}\) とおく．第二因子の等長同型写像 \(G_1\) は測度と各指定閉集合を保つので，
\[
 \gamma=(\LeftObs_1)\Pushforward\mu_1^{\otimes m}
       =(\RightObs_1)\Pushforward\nu_1^{\otimes m}
\]
とおける．\(G\) も積測度と各積集合を保つから，\(U,V\) および右側の二つの座標射影の独立性により \(T\Pushforward(\alpha\otimes\gamma)=T\Pushforward(\beta\otimes\gamma)\) を得る．第二因子の各指定閉集合は \(\EmptySet\) を含む．\(V(\omega)=(\EmptySet,\ldots,\EmptySet)\) ならば \(\LeftObs_1(V(\omega))=\boldsymbol 0\) である．\(\EmptySet\) は孤立し \(\mu_1\) は全台なので
\begin{equation}\label{eq:tuple-empty}
 \gamma(\{\boldsymbol{0}\})\ge
 \lambda\bigl(V^{-1}(\{(\EmptySet,\ldots,\EmptySet)\})\bigr)
 =\mu_1(\{\EmptySet\})^m>0
\end{equation}
が成り立つ．\eqref{eq:tuple-empty} と \NamedRef{命題}{lem:tuple-max-law} より \(\alpha=\beta\) である．
\end{proof}

\begin{theorem}[印の補集合の復元]\label{lem:tuple-delete}
\(\max\{\MetricDiameter{X}{d},\MetricDiameter{Y}{e}\}\le B\) を満たす \(B>0\) と，\(E\ne X\) である \(F\) の印 \((E,L)\) を取る．\(D=X\setminus E,\ W=Y\setminus L\) とおく．もしも
\[
 d(x,z)=B\quad(x\in D,\ z\in E),\qquad
 e(y,v)=B\quad(y\in W,\ v\in L)
\]
ならば，等長同型写像 \(J\colon \Kmetric{D}{d}\to\Kmetric{W}{e}\) で，全ての \(F\) の印 \((M,N)\) について
\begin{equation}\label{eq:tuple-trace}
 J(\CompactHyperspace(D\cap M))=\CompactHyperspace(W\cap N)
\end{equation}
を満たすものがある．
\end{theorem}
\begin{proof}
任意の印 \((M,N)\) について，\(D\cap M=\EmptySet\) は \(M\subseteq E\) と同値である．\(F\) は部分冪空間の包含を保つので，これは \(N\subseteq L\)，従って \(W\cap N=\EmptySet\) と同値である．両交わりが非空である有限個の印 \((M_a,N_a)\) を取る．\NamedRef{補題}{lem:tuple-trace-law} の同時分布の等式に \NamedRef{定理}{cit:tuple-marked-law} を用いると，等長同型写像 \(J\colon\Kmetric{D}{d}\to\Kmetric{W}{e}\) で \(\varphi_W\circ J=\varphi_D\) を満たすものがある．各成分の零点集合を取れば，全ての \(a\) について
\[
 J(\mathscr{A}_a)=J\bigl(\{A\mid(\varphi_D(A))_a=0\}\bigr)
    =\{C\mid(\varphi_W(C))_a=0\}=\mathscr{B}_a
\]
となる．特に \((M_0,N_0)=(X,Y)\) と取れるので，この二つの冪空間の間の等長同型写像全体は非空である．

最後に，全ての印に共通な \(J\) を取る．連続写像 \(J_0,J_1\colon\CompactHyperspace(D)\to\CompactHyperspace(W)\) と非空コンパクト集合 \(\mathscr{T}\subseteq\CompactHyperspace(D)\) に対し，各 \(A\in\mathscr{T}\) の二つの像を対応させると
\[
 \HausdorffDistance{\HausdorffDistance{e}}(J_0(\mathscr{T}),J_1(\mathscr{T}))
 \le\max_{A\in\CompactHyperspace(D)}\HausdorffDistance{e}(J_0(A),J_1(A))
\]
を得る．等長同型写像は同程度連続であり，一様極限も距離を保つ．上の不等式で \(\mathscr{T}=\CompactHyperspace(D)\) とすれば，全射性も一様極限で保たれる．従って Arzelà--Ascoli の定理により，両冪空間の間の等長同型写像全体は一様距離に関してコンパクトである．\(\mathscr{T}=\CompactHyperspace(D\cap M)\ne\EmptySet\) とすれば \eqref{eq:tuple-trace} はその上の閉条件である．任意の有限個の条件は，上で選んだ一つの \(J\) によって同時に満たされる．従って，有限交差性により全ての条件を満たす \(J\) がある．\(D\cap M=\EmptySet\) の場合は \(W\cap N=\EmptySet\) であるから，この \(J\) は全ての印について \eqref{eq:tuple-trace} を満たす．
\end{proof}

\subsection{最大値集合への印の制限}
本小節では，単点像の直径が最大値 \(B\) を取らない点を印の各成分で覆う．切断後は，各成分の内外の任意の二点間の距離が \(B\) になるように印を選ぶ．そのような印を有限個取れば，\NamedRef{定理}{lem:tuple-delete} を順次適用できる．
\(B=\max_X\SingletonDiameter{F}\)，\(H=\{x\in X\mid\SingletonDiameter{F}(x)=B\}\)，
\(K=\{y\in Y\mid\SingletonDiameter{F^{-1}}(y)=B\}\) とおく．\(B>0\) のときは \(d_B=d\wedge B,\ e_B=e\wedge B\) と書く．

\begin{lemma}\label{lem:tuple-separated-cover}
もしも \(\SingletonDiameter{F}\) が一定でないならば，有限個の \(F\) の印 \(\{(E_j,L_j)\}_{0\le j<k}\) が存在して
\[
 X\setminus H=\bigcup_{j<k}E_j,\qquad Y\setminus K=\bigcup_{j<k}L_j
\]
となり，各 \(j\) で
\[
 d_B(x,z)=B\quad(x\notin E_j,\ z\in E_j),\qquad
 e_B(y,v)=B\quad(y\notin L_j,\ v\in L_j)
\]
が成り立つ．
\end{lemma}
\begin{proof}
\NamedRef{系}{cor:tuple-candidates} を \(F,F^{-1}\) に用いると \(\SingletonDiameter{F}(X)=\SingletonDiameter{F^{-1}}(Y)\) である．従って \(B>0\) で，\(H,K\) および \(G=X\setminus H,\ U=Y\setminus K\) は全て非空である．\eqref{eq:tuple-cut} により \(F\colon \Kmetric{X}{d_B}\to\Kmetric{Y}{e_B}\) は等長同型写像である．単点像の直径は全てもとから \(B\) 以下なので，印および \(\SingletonDiameter{F},\SingletonDiameter{F^{-1}}\) の値は保たれる．\eqref{eq:tuple-height} より \(d_B(x,z)=B\) が \(x\in H,\ z\in G\) で成り立ち，\(e_B(y,v)=B\) が \(y\in K,\ v\in U\) で成り立つ．従って \(G,U\) もコンパクトである．以下，\(G,U\) を，補集合までの距離が \(B\) である印の有限族で同時に覆う．

各 \(u\in G\) について \NamedRef{系}{cor:tuple-mindiam} と \NamedRef{命題}{prop:tuple-level} より
\(\max_{\SourceMark{F}(u)}\SingletonDiameter{F}=\max_{\TargetMark{F}(u)}\SingletonDiameter{F^{-1}}=\SingletonDiameter{F}(u)<B\) なので，\(\SourceMark{F}(u)\subseteq G,\ \TargetMark{F}(u)\subseteq U\) である．同様に，各 \(v\in U\) について \(\SourceMark{F^{-1}}(v)\subseteq U,\ \TargetMark{F^{-1}}(v)\subseteq G\) である．これらの組の一つを \(F\) の印として \((A,C)\) と書き，それを含む印の族を
\[
 \mathscr{M}=\{(E,L)\in\CompactHyperspace(G)\times\CompactHyperspace(U)\mid
     A\subseteq E,\ C\subseteq L,\ F(\CompactHyperspace(E))=\CompactHyperspace(L)\}
\]
とおく．\((A,C)\in\mathscr{M}\) である．Mikhailov の \NamedRef{命題}{cit:tuple-subhyperspaces} を \(d_B,e_B\) に用いると，\(E\mapsto\CompactHyperspace(E),\ L\mapsto\CompactHyperspace(L)\) はそれぞれ等長埋め込みである．従って印の条件は閉である．包含条件も閉なので \(\mathscr{M}\) はコンパクトである．\(\mathscr{M}\) から，各成分とその補集合との距離が \(B\) になる印を選ぶ．\(X,Y\) 上にそれぞれ全台確率測度 \(\mu,\nu\) を取り，\(\mathscr{M}\) 上で
\[
 (E,L)\longmapsto \int_X d_B(x,E)\,d\mu(x)+\int_Y e_B(y,L)\,d\nu(y)
\]
を考える．不等式 \(\abs{d_B(x,E)-d_B(x,M)}\le\HausdorffDistance{d_B}(E,M)\) と \(Y\) 側での同じ評価より，この函数は連続である．\(\mathscr{M}\) はコンパクトなので，その最小点 \((E,L)\) を取れる．\(0<t<B\) を固定し，\(E_t=\setclosed{E}{t}{d_B},\ L_t=\setclosed{L}{t}{e_B}\) とおく．\(E_t\subseteq G,\ L_t\subseteq U\) であり，\NamedRef{命題}{lem:tuple-parallel} より \((E_t,L_t)\in\mathscr{M}\) である．
もしも \(z\in E_t\setminus E\) ならば \(d_B(z,E_t)=0<d_B(z,E)\) となる．この狭義不等式は \(z\) のある開近傍で成り立ち，全域では \(d_B(x,E_t)\le d_B(x,E)\) である．\(\mu\) の全台性より \(X\) 上の積分は真に減少する．\(Y\) 上の積分も増加しないので，これは最小性に反する．\(L\) にも同じ議論を用いると，全ての \(0<t<B\) で \(E_t=E,\ L_t=L\) を得る．従って両集合は開であり，各集合の内外の距離は常に \(B\) である．

この構成は \(G\) と \(U\) の任意の点から始められる．両側で有限部分被覆を取り，その二族を合わせて \(\{(E_j,L_j)\}_{0\le j<k}\) とすれば \(G=\bigcup_{j<k}E_j,\ U=\bigcup_{j<k}L_j\) である．
\end{proof}

\begin{proposition}\label{prop:tuple-top}
\(B=\max_X \SingletonDiameter{F}\) とし，\(H=\{x\in X\mid \SingletonDiameter{F}(x)=B\}\)，\(K=\{y\in Y\mid \SingletonDiameter{F^{-1}}(y)=B\}\) とおく．もしも \(\SingletonDiameter{F}\) が一定でないならば，切断距離 \(d_B=d\wedge B,\ e_B=e\wedge B\) に関する等長同型写像 \(J\colon \Kmetric{H}{d_B}\to\Kmetric{K}{e_B}\) で，全ての \(F\) の印 \((M,N)\) に対して \(J(\CompactHyperspace(M\cap H))=\CompactHyperspace(N\cap K)\) を満たすものがある．
\end{proposition}
\begin{proof}
\NamedRef{補題}{lem:tuple-separated-cover} の印を選び，\(X_0=X,\ Y_0=Y,\ J_0=F\) とし，
\[
 X_{j+1}=X_j\setminus E_j,\qquad Y_{j+1}=Y_j\setminus L_j
 \qquad(0\le j<k)
\]
とおく．各 \(j\) について，\(J_j\colon\Kmetric{X_j}{d_B}\to\Kmetric{Y_j}{e_B}\) が
\[
 J_j(\CompactHyperspace(X_j\cap M))=\CompactHyperspace(Y_j\cap N)
 \qquad\bigl((M,N)\text{ は }F\text{ の印}\bigr)
\]
を満たすように帰納的に選ぶ．\(j=0\) では印の定義そのものである．\(J_j\) が得られたとし，\((M,N)=(E_j,L_j)\) に対する両交わりが空なら \(J_{j+1}=J_j\) とする．非空なら，この交わりの組は \(J_j\) の印であり，各側で内外の距離は \(B\) のままである．\(H\subseteq X_{j+1},\ K\subseteq Y_{j+1}\) なので両補集合は非空である．\NamedRef{定理}{lem:tuple-delete} を \(J_j\) に適用すると，\(X_j\cap M\ne\EmptySet\) である全てのもとの印の制限を保つ \(J_{j+1}\) を得る．\(X_j\cap M=\EmptySet\) ならば \(Y_j\cap N=\EmptySet\) であり，さらに除いた後も両辺は空である．最後に \(X_k=H,\ Y_k=K\) なので \(J=J_k\) が結論を与える．
\end{proof}
\section{単点像の直径が一定のときの孤立点}\label{sec:tuple-constant}
\(\SingletonDiameter{F}\) が正の定数 \(B\) の場合を扱う．両距離を \(B\) で切る．本節では，切断後の冪空間の間に，全てのもとの印を保ち，ある \(x\in X,\ y\in Y\) に対して \(G(\{x\})=\{y\}\) を満たす等長同型写像 \(G\) を構成する（\NamedRef{命題}{lem:tuple-swap}）．

距離空間 \(\MetricSpace{Z}{h}\) と \(s>0\) に対し，
\[
 \IsolationLayer{s}(Z,h)=\{z\in Z\mid \yoopenball{z}{s}{h}=\{z\}\}
\]
とおく．\(Z\) がコンパクトならば，相異なる二点間の距離が \(s\) 以上である \(\IsolationLayer{s}(Z,h)\) は有限である．

\subsection{冪空間の閉球上の確率測度と孤立点}
\begin{theorem}[孤立点の存在]\label{lem:tuple-isolated}
\(B>0\) とし，\(\MetricDiameter{X}{d}\le B,\ \MetricDiameter{Y}{e}\le B\) とする．もしも全ての \(x\in X,\ y\in Y\) について
\[
 \HausdorffDistance{e}(F(\{x\}),\{y\})=B
\]
ならば，\(\IsolationLayer{B}(X,d)\) と \(\IsolationLayer{B}(Y,e)\) はともに非空であり，
\[
 F\bigl(\CompactHyperspace(\IsolationLayer{B}(X,d))\bigr)
   =\CompactHyperspace(\IsolationLayer{B}(Y,e))
\]
が成り立つ．
\end{theorem}

\NamedRef{定理}{lem:tuple-isolated} の証明に先立ち，まず \(\IsolationLayer{s}(Z,h)\) の部分冪空間を任意の \(s>0\) について特徴付ける．

\begin{proposition}\label{lem:tuple-isolated-ball}
非空コンパクト距離空間 \(\MetricSpace{Z}{h}\) と \(s>0\) を取る．各 \(A\in\CompactHyperspace(Z)\) について
\begin{equation}\label{eq:tuple-isolation-ball}
 A\subseteq\IsolationLayer{s}(Z,h)
 \quad\Longleftrightarrow\quad \yoopenball{A}{s}{\HausdorffDistance{h}}=\{A\}
\end{equation}
が成り立つ．
\end{proposition}
\begin{proof}
左辺を仮定し，\(C\in\CompactHyperspace(Z)\setminus\{A\}\) を取る．\(a\in A\setminus C\) ならば \(h(a,C)\ge s\) であり，\(v\in C\setminus A\) ならば各 \(a\in A\) で \(h(v,a)\ge s\) なので \(h(v,A)\ge s\) である．従って \(\HausdorffDistance{h}(A,C)\ge s\) である．

逆に，\(a\in A\setminus\IsolationLayer{s}(Z,h)\) とし，\(0<h(a,v)<s\) を満たす \(v\in Z\) を取る．\(v\notin A\) ならば \(\HausdorffDistance{h}(A,A\cup\{v\})=h(v,A)<s\) である．\(v\in A\) ならば \(0<r<\min\{h(a,v),s-h(a,v)\}\) を取り，\(C=A\setminus\yoopenball{a}{r}{h}\) とおく．\(v\in C,\ a\notin C\) であり，各 \(z\in A\setminus C\) で \(h(z,C)\le h(z,v)<r+h(a,v)\) であるから，\(\HausdorffDistance{h}(A,C)\le r+h(a,v)<s\) を得る．
\end{proof}

非空コンパクト距離空間 \(\MetricSpace{Z}{h}\) 上の Borel 確率測度全体を \(\ProbabilityMeasures(Z)\) と書く．\(\varepsilon>0\) とし，区間 \([0,\varepsilon]\) 上の一様確率測度を \(u_\varepsilon\) とする．\(\lambda\in\ProbabilityMeasures(Z)\) に対して
\[
 \CloseProbability{h}{\varepsilon}(\lambda)
 =(\lambda^{\otimes2}\otimes u_\varepsilon)
   \bigl(\{(z,v,r)\in Z^2\times[0,\varepsilon]\mid h(z,v)\le r\}\bigr)
\]
と定める．これは，\(\lambda\) に従う独立な二点 \(z,v\) と，両点から独立で \(u_\varepsilon\) に従う半径 \(r\) に対して，\(h(z,v)\le r\) となる確率である．\(t>0,\ A\in\CompactHyperspace(Z)\) に対し，
\begin{equation}\label{eq:tuple-ball-probability}
 \BallProbability{h}{t,\varepsilon}(A)
 =\inf_{\lambda\in\ProbabilityMeasures(\yoclosedball{A}{t}{\HausdorffDistance{h}})}
        \CloseProbability{\HausdorffDistance{h}}{\varepsilon}(\lambda)
\end{equation}
とおく．等長同型写像は閉球上の確率測度を像測度に移し，\eqref{eq:tuple-ball-probability} の値を保つ．

\begin{lemma}\label{lem:tuple-probability-perfect}
\(\MetricSpace{Y}{e}\) を孤立点のない非空コンパクト距離空間とし，\(B>0,\ t=B/4\) とする．ある \(\eta>0\) が存在し，もしも \(A\in\CompactHyperspace(Y)\) と \(a,u\in A\) が \(e(a,u)=B\) を満たすならば，全ての \(0<\varepsilon<\eta\) について
\[
 \BallProbability{e}{t,\varepsilon}(A)
 \le \tfrac12\BallProbability{e}{t,\varepsilon}(\{a\})
\]
が成り立つ．
\end{lemma}
\begin{proof}
\(r=t/8\) とし，\(Y=\bigcup_{p\in P}\yoopenball{p}{r}{e}\) となる有限集合 \(P\subseteq Y\) を取る．各 \(p\in P,\ S\subseteq P,\ i\in\{0,1\}\) に対し，\(w_{p,S,i}\in\yoopenball{p}{r}{e}\setminus P\) を互いに異なるように選ぶ．各開球が無限集合なのでこの選択ができる．\(P\) とこれらの点を合わせた有限集合の異なる二点間の距離および \(r\) より小さい \(\eta>0\) を取る．

\(A,a,u\) を仮定の通りに取り，\(e(p,u)<r\) となる \(p\in P\) を固定する．\(D=\yoclosedball{a}{t}{e}\) とし，各 \(C\in\CompactHyperspace(D)\) と \(i\in\{0,1\}\) に対し，
\[
 \begin{aligned}
 S(C)&=\{v\in P\mid e(v,A)<r,\ e(v,C)\ge t/2\},\\
 H(C,i)&=C\cup S(C)\cup\{w_{p,S(C),i}\}
 \end{aligned}
\]
と定める．\(C\subseteq D\) であり，付け加えた各点から \(A\) までの距離は \(2r\) 未満である．逆に \(z\in A\) に対し \(e(z,v)<r\) となる \(v\in P\) を取る．\(v\in S(C)\) または \(e(v,C)<t/2\) であるから \(e(z,H(C,i))<r+t/2<t\) となる．従って \(H(C,i)\in\yoclosedball{A}{t}{\HausdorffDistance{e}}\) である．各 \(v\in P\) で \(C\mapsto e(v,C)\) は連続なので，\(S(C)=S\) は Borel 条件である．各 \(S,i\) を固定すると \(H(C,i)\) は \(C\) と一定の有限集合との和であり，\(C\) に関して連続である．従って \(H\) は Borel 可測である．

\(0\le s\le\varepsilon<\eta\) とし，\(\HausdorffDistance{e}(H(C_0,i_0),H(C_1,i_1))\le s\) とする．固定した \(p\) に対して \(e(w_{p,S,i},D)\ge B-2r-t>\eta\) である．また，\(w_{p,S,i}\) と \(P\) の各点との距離も，他の添字で選んだ点との距離も \(\eta\) より大きい．従って二つの集合に加えた \(w_{p,S,i}\) は等しく，\(i_0=i_1,\ S(C_0)=S(C_1)\) である．この共通集合の各点から \(C_0,C_1\) までの距離は \(t/2\) 以上なので，\(\HausdorffDistance{e}(C_0,C_1)\le s\) も成り立つ．

\(\lambda\in\ProbabilityMeasures(\CompactHyperspace(D))\) を任意に取り，\(\beta=(\DiracProbability_0+\DiracProbability_1)/2,\ \nu=H\Pushforward(\lambda\otimes\beta)\) とおく．\((\lambda\otimes\beta)^{\otimes2}\otimes u_\varepsilon\) に従う座標を \((C_0,i_0),(C_1,i_1),R\) と書く．集合 \(\{i_0=i_1\}\) は \(\{\HausdorffDistance{e}(C_0,C_1)\le R\}\) と独立であり，その確率は \(\beta(\{0\})^2+\beta(\{1\})^2=1/2\) である．\(s=R\) として上の含意を用いると
\[
 \CloseProbability{\HausdorffDistance{e}}{\varepsilon}(\nu)
 \le \tfrac12\CloseProbability{\HausdorffDistance{e}}{\varepsilon}(\lambda)
\]
を得る．\(\CompactHyperspace(D)=\yoclosedball{\{a\}}{t}{\HausdorffDistance{e}}\) なので，\(\lambda\) に関する下限を取れば結論が従う．
\end{proof}

\begin{lemma}\label{lem:tuple-probability-finite}
非空コンパクト距離空間 \(\MetricSpace{Y}{e}\)，非空有限集合 \(A\subseteq Y\)，\(t>0\) を取る．もしも全ての \(a\in A\) が \(\max_{v\in A}e(a,v)>t\) と \(\yoopenball{a}{t}{e}\setminus\{a\}\ne\EmptySet\) をともに満たすならば，ある \(a_0\in A,\ \eta>0\) が存在し，全ての \(0<\varepsilon<\eta\) について
\[
 \BallProbability{e}{t,\varepsilon}(A)
 \le\frac{\BallProbability{e}{t,\varepsilon}(\{a_0\})}
          {1+\BallProbability{e}{t,\varepsilon}(\{a_0\})}
\]
が成り立つ．
\end{lemma}
\begin{proof}
\(\{\yoclosedball{a}{t}{e}\}_{a\in A}\) の包含に関する極小元を \(D=\yoclosedball{a_0}{t}{e}\) とする．\(A\not\subseteq D\) なので \(D\) と異なる球がある．\(\yoclosedball{a}{t}{e}\ne D\) ならば極小性により \(\yoclosedball{a}{t}{e}\setminus D\ne\EmptySet\) である．その差から一点 \(w_a\) を取り，これらの点全体を \(W\) とする．写像 \(J\colon\CompactHyperspace(D)\to\CompactHyperspace(Y)\) を \(J(C)=C\cup W\) と定める．一定の集合との和を取る写像は Hausdorff 距離に関して \(1\)-Lipschitz なので，\(J\) は連続である．\(J(C)\) は各 \(a\in A\) の閉 \(t\) 球と交わり，これらの球の和集合に含まれる．従って \(\HausdorffDistance{e}(J(C),A)\le t\) である．

\(w\in W\) を固定する．\(w\notin A\) ならば \(T=A\) とおく．\(w\in A\) ならば \(0<e(w,z)<t\) を満たす \(z\) を取り，\(T=(A\setminus\{w\})\cup\{z\}\) とおく．いずれも \(\HausdorffDistance{e}(T,A)<t\) であり，\(T\) は \(w\) を含まない非空有限集合である．
\(\eta=\min\{e(w,T),\min_{v\in W}e(v,D)\}>0\) とすれば，各 \(C\) について \(\HausdorffDistance{e}(J(C),T)\ge\eta\) である．また \(0\le s<\eta\) では，\(\HausdorffDistance{e}(J(C_0),J(C_1))\le s\) ならば \(\HausdorffDistance{e}(C_0,C_1)\le s\) である．これは \(D\) の点と \(W\) の点の距離が \(\eta\) 以上であることによる．

\(0<\varepsilon<\eta,\ \lambda\in\ProbabilityMeasures(\CompactHyperspace(D))\) とし，\(p=\CloseProbability{\HausdorffDistance{e}}{\varepsilon}(\lambda)\) とおく．\(\theta=p/(1+p)\) として，閉球上の確率測度 \(\nu=(1-\theta)J\Pushforward\lambda+\theta\DiracProbability_T\) を取る．二点の一方だけが \(T\) ならばその距離は \(\varepsilon\) より大きいので，
\[
 \CloseProbability{\HausdorffDistance{e}}{\varepsilon}(\nu)
 \le (1-\theta)^2p+\theta^2=\frac{p}{1+p}
\]
となる．函数 \(p\mapsto p/(1+p)\) は連続かつ単調増加なので，\(\lambda\) に関する下限を取ればよい．
\end{proof}

\begin{proof}[\NamedRef{定理}{lem:tuple-isolated}の証明]
\NamedRef{命題}{lem:tuple-isolated-ball} より，全ての \(s>0\) で
\[
 F\bigl(\CompactHyperspace(\IsolationLayer{s}(X,d))\bigr)
   =\CompactHyperspace(\IsolationLayer{s}(Y,e))
\]
が成り立つ．背理法で示す．\(s=B\) に対する両辺が空であると仮定する．各 \(x\in X\) に対して \(A=F(\{x\})\) とおく．任意の \(a\in A\) について仮定を \(y=a\) に用いると \(\max_{u\in A}e(a,u)=\HausdorffDistance{e}(A,\{a\})=B\) を得る．逆向きにも \(\HausdorffDistance{d}(F^{-1}(\{y\}),\{x\})=\HausdorffDistance{e}(\{y\},F(\{x\}))=B\) により同じ仮定が成り立つ．

もしも全ての \(s>0\) で \(\IsolationLayer{s}(X,d)=\EmptySet\) ならば，両空間とも孤立点を持たない．このとき \(E=X,\ L=Y,\ t=B/4\) とおく．\NamedRef{補題}{lem:tuple-probability-perfect} を両空間に適用し，得た二つの \(\eta\) より小さい \(\varepsilon>0\) を取る．各 \(x\in E\) と任意の \(a\in F(\{x\})\) について \(q=\BallProbability{e}{t,\varepsilon}(\{a\})\le1\) とおけば，
\[
 \BallProbability{e}{t,\varepsilon}(F(\{x\}))\le q/2\le q/(1+q)
\]
であり，逆写像についても同じ評価が成り立つ．

次に，ある \(s>0\) で \(E=\IsolationLayer{s}(X,d)\ne\EmptySet\) とし，\(L=\IsolationLayer{s}(Y,e)\) とおく．\(E,L\) は非空有限である．\(\IsolationLayer{B}(X,d)=\IsolationLayer{B}(Y,e)=\EmptySet\) という仮定より，各 \(x\in E\) に対して \(0<d(x,v_x)<B\) となる \(v_x\in X\) を，各 \(y\in L\) に対して \(0<e(y,w_y)<B\) となる \(w_y\in Y\) を選べる．これら有限個の距離の最大値より大きい \(t<B\) を取る．各 \(x\in E\) に対して \(A=F(\{x\})\subseteq L\) は有限である．全ての \(a\in A\) について \(\max_{u\in A}e(a,u)=B>t\) であり，\(t\) の選び方により \(\yoopenball{a}{t}{e}\ne\{a\}\) である．従って \NamedRef{補題}{lem:tuple-probability-finite} を，\(x\in E\) に対する \(F(\{x\})\) と \(y\in L\) に対する \(F^{-1}(\{y\})\) に用いることができる．有限個の \(\eta\) より小さい \(\varepsilon>0\) はこれらの全てに使える．

いずれの場合も \(E,L,t,\varepsilon\) を以上の通りに固定し，
\[
 M=\sup\bigl(\{\BallProbability{d}{t,\varepsilon}(\{x\})\mid x\in E\}
          \cup\{\BallProbability{e}{t,\varepsilon}(\{y\})\mid y\in L\}\bigr)
\]
とおく．各閉球は全有界なので，直径 \(\varepsilon/2\) 以下の \(n\) 個の Borel 集合に分割できる．閉球上の任意の確率測度 \(\lambda\) による各集合の質量を \(p_i\)（\(0\le i<n\)）とする．独立な二点が同じ集合に属し，かつ独立な半径 \(r\) が \(\varepsilon/2\) 以上となる確率は \(\frac12\sum_{i<n}p_i^2\ge1/(2n)\) である．この集合では二点間の距離は \(r\) 以下であるから，\eqref{eq:tuple-ball-probability} の下限は正である．従って \(0<M\le1\) となる．

\(F\) は中心とその像の閉 \(t\) 球を等長に写す．従って各 \(x\in E\) について，上で得た \(a\in F(\{x\})\subseteq L\) を用いると
\[
 \BallProbability{d}{t,\varepsilon}(\{x\})
 =\BallProbability{e}{t,\varepsilon}(F(\{x\}))
 \le\frac{\BallProbability{e}{t,\varepsilon}(\{a\})}{1+\BallProbability{e}{t,\varepsilon}(\{a\})}
 \le\frac{M}{1+M}
\]
となる．\(F^{-1}\) にもこの評価を用いて両側の上限を取れば \(M\le M/(1+M)<M\) となり，矛盾する．従って \(\IsolationLayer{B}(X,d),\IsolationLayer{B}(Y,e)\) はともに非空である．
\end{proof}

\subsection{孤立した二つの集合の交換}
\NamedRef{定理}{lem:tuple-isolated} で得た有限な印の中に極小な印を選ぶ．その第二成分に含まれる集合どうしを交換すれば，他の印に属するかどうかも保てる．

\begin{proposition}\label{lem:tuple-swap}
もしも \(\SingletonDiameter{F}\) が正の定数 \(B\) ならば，両距離を \(B\) で上から切った冪空間の間に，もとの全ての印を保ち，少なくとも一つの単点集合を単点集合に写す等長同型写像 \(G\) がある．
\end{proposition}
\begin{proof}
\NamedRef{系}{cor:tuple-candidates} を \(F,F^{-1}\) に用いると \(\SingletonDiameter{F}(X)=\SingletonDiameter{F^{-1}}(Y)=\{B\}\) である．\(d_B=d\wedge B,\ e_B=e\wedge B\) とおく．\eqref{eq:tuple-cut} により \(F\colon\Kmetric{X}{d_B}\to\Kmetric{Y}{e_B}\) は等長同型写像である．印の条件は集合の等式であり，切断後も同じである．
\NamedRef{系}{lem:tuple-ball} より \(\ChebyshevRadius{e}(F(\{x\}))=B\) であるから，全ての \(y\in Y\) で \(\max_{a\in F(\{x\})}e(a,y)\ge B\) となる．従って
\[
 \HausdorffDistance{e_B}(F(\{x\}),\{y\})
 =\min\!\left\{B,\max_{a\in F(\{x\})}e(a,y)\right\}=B
 \qquad(x\in X,\ y\in Y)
\]
が成り立つ．\NamedRef{定理}{lem:tuple-isolated} の印 \((\IsolationLayer{B}(X,d_B),\IsolationLayer{B}(Y,e_B))\) に含まれる印 \((M,N)\) で，包含に関して極小なものを取る．これは \(\IsolationLayer{B}(X,d_B)\) が有限なので存在する．任意のもとの印 \((E,L)\) を取る．\NamedRef{補題}{lem:tuple-marks} と極小性より，\(M\cap E,N\cap L\) はともに空であるか，\(M\subseteq E,\ N\subseteq L\) である．

\(x\in M,\ y\in N\) を選ぶ．\(\SingletonDiameter{F}(x)=B>0\) より \(F(\{x\})\ne\{y\}\) である．\(F(\{x\})\subseteq N\) と直前の二つの場合から， \(F(\{x\})\in\CompactHyperspace(L)\) と \(\{y\}\in\CompactHyperspace(L)\) はどのもとの印についても同値である．両者は \(\CompactHyperspace(\IsolationLayer{B}(Y,e_B))\) の元なので，\eqref{eq:tuple-isolation-ball} を \(\MetricSpace{Y}{e_B}\) に用いると，他の全ての元までの距離が \(B\) である．従って，この二元を交換して他を固定する写像 \(\pi\) は等長同型写像で，\(\pi(\CompactHyperspace(L))=\CompactHyperspace(L)\) を満たす．\(G=\pi\circ F\) とおけば \(G(\CompactHyperspace(E))=\CompactHyperspace(L)\) かつ \(G(\{x\})=\{y\}\) を得る．
\end{proof}
\section{等長同型写像の構成と確率による判定}\label{sec:tuple-end}
この節では，切断距離の有限配置をもとの距離に戻して分離点数による帰納法を閉じる．主定理を示した後，最大値を取る点の配置を確率で表す．

\subsection{定理\ref*{thm:reconstruction}の証明}\label{subsec:tuple-main-proof}
\(\varepsilon>0\) とし，\(B=\max_X\SingletonDiameter{F}\) とおく．次の補題は，非定数の場合と定数の場合の双方で，切断後に得た不等式をもとの距離に戻す．

\begin{lemma}\label{lem:tuple-lift}
\(B>\varepsilon\) とし，\(x_i\in X,\ y_i\in\Candidates{F}(x_i)\)（\(0\le i<m\)）を取る．もしも全ての \(i<j\) で
\[
 \max\{\varepsilon,(e\wedge B)(y_i,y_j)\}\ge
 \max\{\varepsilon,(d\wedge B)(x_i,x_j)\}
\]
ならば，同じ列はもとの距離で \eqref{eq:tuple-place} を満たす．
\end{lemma}
\begin{proof}
\(d(x_i,x_j)\le B\) の対では \((d\wedge B)(x_i,x_j)=d(x_i,x_j)\) であり，仮定より
\[
 \max\{\varepsilon,e(y_i,y_j)\}\ge\max\{\varepsilon,(e\wedge B)(y_i,y_j)\}
 \ge\max\{\varepsilon,d(x_i,x_j)\}
\]
を得る．\(d(x_i,x_j)>B\) ならば両単点像の直径は \(B\) 以下なので，\eqref{eq:tuple-cross} から \(e(y_i,y_j)=d(x_i,x_j)\) が従う．
\end{proof}

\begin{lemma}\label{lem:tuple-nonconstant-step}
\(n=\PackingNumber{\varepsilon}(X,d)\) とする．\(\PackingNumber{\varepsilon}(U,p)<n\) である任意の非空コンパクト距離空間 \(\MetricSpace{U}{p}\) と，その冪空間から非空コンパクト距離空間の冪空間への任意の等長同型写像について，\(U\) の全ての有限列が精度 \(\varepsilon\) で配置できると仮定する．もしも \(B>\varepsilon\) で \(\SingletonDiameter{F}\) が一定でないならば，\(X\) の全ての有限列を精度 \(\varepsilon\) で配置できる．
\end{lemma}
\begin{proof}
\NamedRef{命題}{prop:tuple-reduce} により，\(H=\{x\in X\mid \SingletonDiameter{F}(x)=B\}\) の有限列を配置すれば十分である．\NamedRef{命題}{prop:tuple-top} の \(K=\{y\in Y\mid \SingletonDiameter{F^{-1}}(y)=B\}\) と \(J\colon \Kmetric{H}{d\wedge B}\to\Kmetric{K}{e\wedge B}\) を取る．\(w\in X\setminus H\) を取ると \eqref{eq:tuple-height} より \(d(x,w)\ge B>\varepsilon\) が各 \(x\in H\) で成り立つ．従って \(H\) 内の距離 \(>\varepsilon\) の分離集合に \(w\) を加えることができ，
\[
 \PackingNumber{\varepsilon}(H,d\wedge B)=\PackingNumber{\varepsilon}(H,d)\le \PackingNumber{\varepsilon}(X,d)-1=n-1
\]
を得る．最初の等号には \(B>\varepsilon\) を用いた．\(J\) に帰納の仮定を使い，切断距離で \eqref{eq:tuple-place} を満たす \(y_i\in \Candidates{J}(x_i)\) を得る．\NamedRef{命題}{prop:tuple-top} より \((\SourceMark{F}(x_i)\cap H,\TargetMark{F}(x_i)\cap K)\) は \(x_i\) を含む \(J\) の印である．最小性により
\[
 y_i\in \Candidates{J}(x_i)\subseteq \TargetMark{J}(x_i)\subseteq \TargetMark{F}(x_i)\cap K
\]
となる．特に \(\SingletonDiameter{F^{-1}}(y_i)=B=\SingletonDiameter{F}(x_i)\) なので \(y_i\in \Candidates{F}(x_i)\) である．\NamedRef{補題}{lem:tuple-lift} により，この列はもとの距離でも \eqref{eq:tuple-place} を満たす．従って \NamedRef{命題}{prop:tuple-reduce} より結論を得る．
\end{proof}

\begin{theorem}[有限点列の同時配置]\label{prop:tuple-finite}
非空コンパクト距離空間 \(\MetricSpace{X}{d},\MetricSpace{Y}{e}\) と等長同型写像 \(F\colon \Kmetric{X}{d}\to\Kmetric{Y}{e}\) を取る．任意の \(\varepsilon>0\) と任意の有限列 \(\{x_i\}_{0\le i<m}\)（\(x_i\in X\)）に対して，\(y_i\in \Candidates{F}(x_i)\) を同時に選び，
\[
 \max\{\varepsilon,e(y_i,y_j)\}\ge\max\{\varepsilon,d(x_i,x_j)\}\qquad(0\le i<j<m)
\]
を満たすようにできる．
\end{theorem}
\begin{proof}
\(\varepsilon>0\) を固定し，\(n=\PackingNumber{\varepsilon}(X,d)\) に関する強い帰納法を用いる．\(B=\max_X \SingletonDiameter{F}\le \varepsilon\) ならば \NamedRef{系}{cor:tuple-candidates} により各 \(y_i\in \Candidates{F}(x_i)\) を取れ，\eqref{eq:tuple-cross} が \eqref{eq:tuple-place} を与える．特に \(n=1\) ならば，\NamedRef{命題}{cit:tuple-mikhailov} と \(F\) の等長性により \(\MetricDiameter{X}{d}=\MetricDiameter{Y}{e}\le \varepsilon\) なので，これが帰納の初項を与える．以下，\(\PackingNumber{\varepsilon}(U,p)<n\) である全ての出発空間 \(\MetricSpace{U}{p}\) とその冪空間からの全ての等長同型写像について結論が成り立つと仮定する．

\(B>\varepsilon\) とする．\(\SingletonDiameter{F}\) が一定でない全ての \(F\) に対しては，今の \(n\) で \NamedRef{補題}{lem:tuple-nonconstant-step} により結論が成り立つ．
次に \(\SingletonDiameter{F}\equiv B\) であるとする．\NamedRef{系}{cor:tuple-candidates} を逆写像にも用いると \(\SingletonDiameter{F^{-1}}(Y)=\SingletonDiameter{F}(X)=\{B\}\) である．切断後に \NamedRef{命題}{lem:tuple-swap} の写像 \(G\) を取る．\(\PackingNumber{\varepsilon}(X,d\wedge B)=n\) であり，\(\SingletonDiameter{G}(x)=\MetricDiameter{G(\{x\})}{e\wedge B}\) は少なくとも一点で零になる．もしも \(\max_X\SingletonDiameter{G}\le\varepsilon\) ならば，\(G\) に対する \NamedRef{系}{cor:tuple-candidates} と \eqref{eq:tuple-cross} が配置を与える．もしも \(\max_X\SingletonDiameter{G}>\varepsilon\) ならば，\(\SingletonDiameter{G}\) は零と正の値をともに取るため一定でない．従って同じ \(n\) で \NamedRef{補題}{lem:tuple-nonconstant-step} を \(G\) に適用できる．いずれの場合も \(G\) に関して配置した点を \(y_i\in \Candidates{G}(x_i)\) とおける．\((\SourceMark{F}(x_i),\TargetMark{F}(x_i))\) は \(G\) の印でもあるから \(y_i\in \TargetMark{G}(x_i)\subseteq \TargetMark{F}(x_i)\) であり，\(\SingletonDiameter{F}(x_i)=B=\SingletonDiameter{F^{-1}}(y_i)\) なので \(y_i\in \Candidates{F}(x_i)\) を得る．\NamedRef{補題}{lem:tuple-lift} により同じ列がもとの距離で \eqref{eq:tuple-place} を満たす．これで帰納が閉じる．
\end{proof}

\begin{proof}[\NamedRef{定理}{thm:reconstruction}の証明]
\NamedRef{定理}{prop:tuple-finite} を \(F\) と \(F^{-1}\) に適用すると，どちらの向きでも任意の有限列を任意の精度で配置できる．従って \NamedRef{命題}{lem:tuple-global} により，等長同型写像 \(f\colon\MetricSpace{X}{d}\to\MetricSpace{Y}{e}\) で，全ての \(F\) の印 \((E,L)\) に対して \(f(E)=L\) を満たすものが存在する．
\end{proof}

\subsection{有限配置の確率と五点空間の例}
最大値 \(B\) が正ならば，距離を \(B\) で切ってから \(B\) で割ると，最大値を \(1\) にそろえられる．この正規化により，有限個の点を独立に選んだときに，全ての点対が距離の不等式を満たす確率で主定理を特徴付けられる．

\begin{proposition}[有限配置の確率による判定]\label{cor:tuple-criterion}
次の二条件は同値である．
\begin{enumerate}
\renewcommand{\theenumi}{(\roman{enumi})}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item\label{cond:tuple-all-marks} 任意の非空コンパクト距離空間 \(\MetricSpace{X}{d},\MetricSpace{Y}{e}\) とその冪空間の間の任意の等長同型写像 \(F\) に対して，等長同型写像 \(f\colon\MetricSpace{X}{d}\to\MetricSpace{Y}{e}\) で，全ての \(F\) の印 \((E,L)\) について \(f(E)=L\) を満たすものがある．
\item\label{cond:tuple-positive-law} 直径 \(1\) の任意の非空コンパクト距離空間 \(\MetricSpace{X}{d},\MetricSpace{Y}{e}\) とその冪空間の間の等長同型写像 \(F\) を取る．\(\SingletonDiameter{F}(x_i)=1\) である任意の有限列 \(\{x_i\}_{0\le i<m}\) と \(\Candidates{F}(x_i)\) 上の任意の全台確率測度 \(\nu_i\) に対して，\(\Omega=\prod_{i=0}^{m-1}\Candidates{F}(x_i)\) に \(\lambda=\bigotimes_{i=0}^{m-1}\nu_i\) を入れる．\(y=(y_0,\ldots,y_{m-1})\in\Omega\) と書くとき，全ての \(\eta>0\) について
\begin{equation}\label{eq:tuple-positive}
 \lambda\left(\bigcap_{0\le i<j<m}
         \{y\in\Omega\mid e(y_i,y_j)>d(x_i,x_j)-\eta\}\right)>0
\end{equation}
が成り立つ．
\end{enumerate}
\end{proposition}
\begin{proof}
\ref{cond:tuple-all-marks} を仮定し，全ての印を保つ等長同型写像 \(f\) を取る．各 \(x\) で \(f(x)\in \TargetMark{F}(x)\) である．\NamedRef{系}{cor:tuple-mindiam} より \(\SingletonDiameter{F}(x)=\min\{\MetricDiameter{E}{d}\mid (E,L)\text{ は印},\ x\in E\}\) である．\(f(E)=L\) だから \(x\in E\) と \(f(x)\in L\) は同値で，\(\MetricDiameter{E}{d}=\MetricDiameter{L}{e}\) である．\(F^{-1}\) にも同じ公式を使うと \(\SingletonDiameter{F^{-1}}(f(x))=\SingletonDiameter{F}(x)\) を得る．従って \((f(x_i))_{0\le i<m}\) は \eqref{eq:tuple-positive} の左辺で測る開集合に属し，\(\lambda\) の全台性によりその測度は正である．

逆に \ref{cond:tuple-positive-law} を仮定する．\(\varepsilon>0\) を固定し，\(\PackingNumber{\varepsilon}(X,d)\) に関して帰納する．\(B=\max_X \SingletonDiameter{F}\le \varepsilon\) ならば \NamedRef{系}{cor:tuple-candidates} と \eqref{eq:tuple-cross} が \eqref{eq:tuple-place} を与える．\(B>\varepsilon\) ならば \(d,e\) をそれぞれ \((d\wedge B)/B,(e\wedge B)/B\) に替える．\NamedRef{補題}{lem:tuple-cut} と距離の定数倍により Hausdorff 距離にも同じ操作を施したことになり，印は変わらない．\NamedRef{命題}{prop:tuple-level} を印 \((X,Y)\) に使うと両側の直径函数の値は \(B\) 以下なので，正規化後はそれぞれ \(\SingletonDiameter{F}/B,\ \SingletonDiameter{F^{-1}}/B\) となる．各側に元の直径が \(B\) の単点像があるので，新しい両空間の直径は \(1\) である．単点像の直径が最大となる点の列に \eqref{eq:tuple-positive} を適用し，\(\eta=2^{-k}\) に対する配置の収束部分列を取る．極限では \(\min\{e(y_i,y_j),B\}\ge\min\{d(x_i,x_j),B\}\) となる．正規化によって候補集合も変わらないので，\NamedRef{補題}{lem:tuple-lift} よりもとの精度 \(\varepsilon\) で配置できる．\NamedRef{命題}{prop:tuple-reduce} で帰納を閉じ，逆写像にも適用して \NamedRef{命題}{lem:tuple-global} を用いる．
\end{proof}

\eqref{eq:tuple-positive} の左辺は，各 \(\Candidates{F}(x_i)\) から独立に点 \(y_i\) を選んだとき，全ての \(i<j\) で \(e(y_i,y_j)>d(x_i,x_j)-\eta\) となる確率である．主定理の証明では，距離 \(B\) だけ離れた二部分に関する \NamedRef{命題}{lem:tuple-union-product} の積表示を用いた．この積表示を介さずに \eqref{eq:tuple-positive} を直接示すことは今後の課題である．次の有限例では，候補点の取り方を数えてこの確率を計算できる．

\begin{example}\label{ex:tuple-cycle}
ある五点距離空間とその冪空間の等長同型写像について，単点像の直径が最大となる相異なる四点について，各点の候補集合から一様分布に従って独立に一点ずつ選ぶと，\eqref{eq:tuple-positive} の確率は \(0<\eta\le 1/3\) で \(1/32\) である．
\end{example}
\begin{proof}
\(C=\{0,1,2,3\}\) に \(d(i,j)=\min\{\abs{i-j},4-\abs{i-j}\}/3\) を入れる．\(p\notin C\) を加え \(d(i,p)=1\) とし，\(X=Y=C\cup\{p\},\ e=d\) とおく．\(R\colon\MetricSpace{C}{d}\to\MetricSpace{C}{d}\) を \(R(i)=(i+1)\bmod 4\) で定める．\(F(\{p\})=\{p\}\) とし，非空な \(A\subseteq C\) について
\[
 F(A)=A\cup\{p\},\qquad F(A\cup\{p\})=R(A)
\]
とおく．\(F\) は全単射である．\(A,D\in\CompactHyperspace(C)\) を取ると，
\[
 \HausdorffDistance{d}(A,D\cup\{p\})=
 \HausdorffDistance{d}(\{p\},D)=
 \HausdorffDistance{d}(\{p\},D\cup\{p\})=1
\]
である．また \(\HausdorffDistance{d}(A\cup\{p\},D\cup\{p\})=\HausdorffDistance{d}(A,D)\) であり，\(R\) は \(C\) の距離を保つ．これらの等式から \(F\) は等長同型写像である．

印 \((E,L)\) を取り，\(x\in C\cap E\) とする．\(F(\{x\})=\{x,p\}\subseteq L\) より \(x,p\in L\) であり，\(F^{-1}(\{p\})=\{p\}\) より \(p\in E\) である．\(y\in C\cap L\) ならば \(\{y,p\}\subseteq L,\ F^{-1}(\{y,p\})=\{y\}\) より \(y\in E\) である．従って \(C\cap E=C\cap L\) を得る．各 \(x\in C\cap E\) について \(F(\{x,p\})=\{R(x)\}\subseteq L\) なので，この非空集合は巡回置換 \(R\) で不変であり，\(C\) に等しい．従って印は \((\{p\},\{p\})\) と \((X,X)\) である．\(\SingletonDiameter{F}(p)=\SingletonDiameter{F^{-1}}(p)=0\) であり，各 \(i\in C\) で \(\SingletonDiameter{F}(i)=\SingletonDiameter{F^{-1}}(i)=1\) となる．逆写像側では \(F^{-1}(\{y\})=\{R^{-1}(y),p\}\)（\(y\in C\)）を用いた．よって各 \(i\in C\) で \(\Candidates{F}(i)=C\) である．

出発列を \(0,1,2,3\) とし，\(C^4\) に一様積測度 \((\tfrac14\sum_{i\in C}\DiracProbability_i)^{\otimes4}\) を入れる．\(0<\eta\le1/3\) のとき，距離が \(1/3\) の整数倍であることから \eqref{eq:tuple-positive} の集合は \(d(y_i,y_j)\ge d(i,j)\) が全ての \(i<j\) で成り立つことである．この場合 \(i\mapsto y_i\) は置換であり，\(\sum_{i<j}d(y_i,y_j)=\sum_{i<j}d(i,j)\) なので各対で等号が成り立つ．\(y_0\) は四通り，隣の \(y_1\) は二通りで，\(y_2\) は \(y_0\) の対頂点，\(y_3\) は \(y_1\) の対頂点に決まる．従って求める確率は \(8/4^4=1/32\) である．
\end{proof}

\notepart{law}{単点像の同時確率と測度の復元}\label{part:law}
\section{二つの持ち上げと Haar 積分}\label{sec:law-intro}
二つのコンパクト距離空間の間で，距離と指定した部分集合を保つ写像があっても，その写像があらかじめ与えた確率測度を他方の確率測度に移すとは限らない．本部では，これら三つの条件を同時に満たす等長同型写像の存在を，Hausdorff 冪空間上の測度を用いて判定する．

\(\MetricSpace{X}{d},\MetricSpace{Y}{e}\) を非空コンパクト距離空間とする．\(X\) の非空コンパクト部分集合の全体を \(\K(X)\)，その Hausdorff 距離を \(\HD{d}\) と書く．\(Y\) にも同じ記法を用いる．等長同型写像 \(F\colon\Kmetric{X}{d}\to\Kmetric{Y}{e}\) を固定する．もしも \(E\in\K(X),\,L\in\K(Y)\) が
\[
 F(\K(E))=\K(L)
\]
を満たすならば，\((E,L)\) を \(F\) の\emph{印}という．全ての印 \((E,L)\) に対して \(\K(E)\) を集合として保つ \(\K(X)\) の等長自己同型群を \(\SourceGroup\) とする．同様に \(\K(L)\) を保つ群を \(\TargetGroup\) とする．

二点空間 \(X=Y=\{a,b\}\)，\(d(a,b)=1\) を考える．\(\K(X)\) の相異なる二元の距離は全て \(1\) である．そこで \(\{a\}\) と \(X\) を交換し \(\{b\}\) を固定する \(F\) は等長同型写像である．その印は \((X,X)\) と \((\{b\},\{b\})\) であり，\(F\in \SourceGroup\) となる．

一般に，全ての印に対して \(f(E)=L\) を満たす基礎等長同型写像 \(f\colon\MetricSpace{X}{d}\to\MetricSpace{Y}{e}\) の全体を \(\BaseMaps{F}\) と書く．本部では，孤立点を許して \(\BaseMaps{F}\ne\EmptySet\) を示す（\NamedRef{系}{cor:law-geometric}）．\(f\in\BaseMaps{F}\) に対し，\(A\mapsto f(A)\) で定まる冪空間の等長同型写像を \(I_f\) とする．二つの測度を指定すると，これらを対応させるように \(f\) を選べるかが問題になる．例えば上の二点空間では印から \(f(b)=b\) が従い，そのような \(f\) が二測度を対応させるのは両測度が等しい場合に限る．

コンパクト距離空間 \(\MetricSpace{M}{h}\) 上の Borel 確率測度の全体を \(\Prob(M)\)，一次 Wasserstein 距離を \(W_{1,M}\) と書く．\(A\in\K(M)\) に，台が \(A\) に等しい確率測度 \(\sigma_A\) を連続に対応させる（\NamedRef{系}{prop:law-selector}）．\(\alpha\in\Prob(\K(M))\) に対して \(b_M(\alpha)=\int_{\K(M)}\sigma_A\dd\alpha(A)\) とおく．\(\lambda\in\Prob(M),\,t\ge0\) を固定する．\(b_M(\alpha)=\lambda\) の下で，被覆情報量の多尺度和 \(\Phi_{\K(M)}(\alpha)\) から \(t\int_{\K(M)}\MetricDiameter{A}{h}\dd\alpha(A)\) を引いた函数の一意な最大点を \(\lambda\) の\emph{hyperspatial lift}と呼び，\(L_{M,t}(\lambda)\) と書く（\NamedRef{命題}{prop:law-penalty-limit}）．可測写像 \(T\) による像測度を \(T_*\alpha\) と書く．

\begin{theorem}[hyperspatial liftの同時対応]\label{thm:law-variational}
任意の \(f\in\BaseMaps{F}\) に対して，\(q=I_f^{-1}F\in \SourceGroup\) であり，\(U=f_*\) はアフィンな等長同型写像
\(U\colon(\Prob(X),W_{1,X})\to(\Prob(Y),W_{1,Y})\) である．\(J=F\circ q^{-1}=I_f\) とおくと，全ての \(\alpha\in\Prob(\K(X))\)，\(\lambda\in\Prob(X)\)，\(t\ge0\) に対して
\begin{equation}\label{eq:law-common-lifts}
 \begin{split}
 b_Y(J_*\alpha)&=U(b_X(\alpha)),\\
 J_*L_{X,t}(\lambda)&=L_{Y,t}(U(\lambda))
 \end{split}
\end{equation}
が成り立つ．
\end{theorem}

\(t\to\infty\) とすると，\(L_{M,t}(\lambda)\) は \(x\mapsto\{x\}\) による \(\lambda\) の像に弱収束する．逆に，\(q\in \SourceGroup,\ J=Fq^{-1}\) と全射 \(U\colon\Prob(X)\to\Prob(Y)\) が \eqref{eq:law-common-lifts} を満たすとき，\(\lambda=\delta_x\) の場合を全ての \(x\in X\) について調べると，一つの基礎等長同型写像 \(f\) が得られ，\(J(A)=f(A)\) と \(U(\lambda)=f_*\lambda\) が成り立つ（\NamedRef{系}{cor:law-limit}）．

有限点列については，積確率空間 \((M^m,\lambda^{\otimes m})\) の座標を用いる．長さ \(m\ge1\) の点列 \((x_i)_{0\le i<m}\) について，単点集合 \(\{x_i\}\) に質量 \(2^{i-m-1}\) を，列全体の値集合 \(\{x_i\mid 0\le i<m\}\) に残りの質量 \(1/2+2^{-m-1}\) を置く．長さ \(m\) に確率 \(2^{-m}\) を与え，\(b_M\) で取る平均が \(\lambda\) になるよう補正する．その後，全ての原子に \(\ActingGroup{M}\) の正規化 Haar 確率から選んだ同じ変換を施す．こうして得る法則を \(\Xi_M(\lambda)\in\Prob(\Prob(\K(M)))\) と書く．構成は \eqref{eq:law-code}，\eqref{eq:law-Gamma}，\eqref{eq:law-Xi} で与える．ここで \(M=X,Y\) であり，組 \((M,h,\Psi)\) を \((X,d,F)\) または \((Y,e,F^{-1})\) とし，以下では対応する群を \(\ActingGroup{M}\) と書く．連続写像 \(T\) に対し \(T\LawPushforward{}=(T_*)_*\) と書く．

\begin{theorem}[点列を記録した法則の一致]\label{thm:law-laws}
任意の \(f\in\BaseMaps{F}\) に対して \(U=f_*\) とすると，全ての \(\lambda\in\Prob(X)\) について
\begin{equation}\label{eq:law-all-laws}
 F\LawPushforward{}\Xi_X(\lambda)=\Xi_Y(U(\lambda))
\end{equation}
が成り立つ．
\end{theorem}

とくに \(\Omega_X\in\Prob(\K(X))\) が \(\SourceGroup\) 不変ならば，\(\mu=b_X(\Omega_X)\)，\(\nu=b_Y(F_*\Omega_X)\) に対して \(U(\mu)=\nu\) となる．各冪空間の被覆情報量を最大にすると，この条件を満たす全台確率測度を選べる（\NamedRef{系}{cor:law-coverpair}）．

以下では \(\mu\in\Prob(X),\ \nu\in\Prob(Y)\) を任意に固定し，\(\nu=U(\mu)\) は仮定しない．\(M=X,Y\) について，\(x\mapsto\{x\}\) による \(\lambda\in\Prob(M)\) の像測度を \(\kappa_M(\lambda)\) と書く．
\(t\ge0\) に対して
\begin{equation}\label{eq:law-orbit-cost}
 \begin{aligned}
 D_t(\mu,\nu)&=\min_{u\in \TargetGroup}
 W_{1,\K(Y)}\bigl(F_*L_{X,t}(\mu),u_*L_{Y,t}(\nu)\bigr),\\
 D_\infty(\mu,\nu)&=\min_{u\in \TargetGroup}
 W_{1,\K(Y)}\bigl(F_*\kappa_X(\mu),u_*\kappa_Y(\nu)\bigr)
 \end{aligned}
\end{equation}
とおく．最小値の存在と，全ての \(\mu,\nu\) に共通な評価
\begin{equation}\label{eq:law-orbit-bound}
 \bigl|D_t(\mu,\nu)-D_\infty(\mu,\nu)\bigr|\le 2/t\qquad(t>0)
\end{equation}
を \NamedRef{命題}{prop:law-orbit-cost} で示す．さらに \(D_\infty(\mu,\nu)\) は \(W_{1,Y}(f_*\mu,\nu)\) の \(f\in\BaseMaps{F}\) に関する最小値に等しい（\NamedRef{命題}{prop:law-base-cost}）．

\begin{theorem}[二つの持ち上げによる復元，著者の第1版 {\cite[定理1.3]{IshikiReconstruction2026}}]\label{thm:law-reconstruct}
任意の \(\mu\in\Prob(X),\ \nu\in\Prob(Y)\) について，次の四条件は同値である．
\begin{enumerate}
\renewcommand{\theenumi}{\roman{enumi}}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
 \item\label{cond:law-law} 有限点列を記録した法則について
 \begin{equation}\label{eq:law-goal}
    F\LawPushforward{}\Xi_X(\mu)=\Xi_Y(\nu)
 \end{equation}
 が成り立つ．
 \item\label{cond:law-zero} \(D_\infty(\mu,\nu)=0\) である．
 \item\label{cond:law-limit} \(t\to\infty\) のとき \(D_t(\mu,\nu)\to0\) である．
 \item\label{cond:law-map} ある等長同型写像 \(f\colon\MetricSpace{X}{d}\to\MetricSpace{Y}{e}\) が \(f_*\mu=\nu\) を満たし，かつ全ての印 \((E,L)\) について \(f(E)=L\) を満たす．
\end{enumerate}
\end{theorem}

条件 \textup{(\ref{cond:law-law})} の法則は，全ての長さの標本を混合して得たものである．\(\ActingGroup{M}\) の正規化 Haar 確率を \(g\mapsto g_*\kappa_M(\lambda)\) で移した法則を \(\Lambda_M(\lambda)\) と書く．\NamedRef{定理}{thm:law-orbit} で，\(\Xi_M(\lambda)\) から \(\Lambda_M(\lambda)\) を復元する写像が，固定した \(M\) と群に対してその定義域上で一様連続であることを示す．

\subsection*{一時刻での復元}
\NamedRef{定理}{thm:law-reconstruct} の条件 \textup{(\ref{cond:law-map})} が成り立てば，その \(f\) を用いて \eqref{eq:law-common-lifts} を満たす \(J=I_f\) を選べる．従って全ての \(t\ge0\) で \(D_t(\mu,\nu)=0\) となる．逆に，一つの正の時刻で \(D_t(\mu,\nu)=0\) であれば，条件 \textup{(\ref{cond:law-map})} は従うだろうか．

\begin{theorem}[一方の台が有限の場合]\label{thm:law-finite-time}
\(\mu,\nu\) を固定し，少なくとも一方の台が有限であるとする．もしも \(D_\infty(\mu,\nu)=0\) ならば，全ての \(t\ge0\) で \(D_t(\mu,\nu)=0\) である．もしも \(D_\infty(\mu,\nu)>0\) ならば，
\[
 \{t>0\mid D_t(\mu,\nu)=0\}
\]
は有限集合である．
\end{theorem}

従って，この場合には二測度を先に固定して正の時刻を無原子的な確率測度に従って一度選べば，確率 \(1\) で復元の可否を判定できる．さらに基礎空間が有限等距離空間ならば，全ての二測度と全ての正の時刻で判定できる（\NamedRef{系}{cor:law-equilateral-time}）．

有限な台を仮定しない場合，初めにどのような選択 \(\sigma\) を取っても，次の例がある．

\begin{theorem}[一つの正の時刻での反例]\label{thm:law-counterexample}
\NamedRef{系}{prop:law-selector} を満たす選択を任意に一つ固定する．非孤立点が二つだけで，等長自己同型群が自明である可算なコンパクト距離空間 \(\MetricSpace{X}{d}\) と，\(\Kmetric{X}{d}\) の全ての単点集合を固定する等長対合 \(F\) で，次の性質を満たすものが存在する．各 \(t\ge0\) に対し \(X\) 上の全台確率測度 \(\mu_t,\nu_t\) を
\begin{equation}\label{eq:law-failure}
 \begin{gathered}
 F_*L_{X,t}(\mu_t)=L_{X,t}(\nu_t),\\
 D_t(\mu_t,\nu_t)=0<D_\infty(\mu_t,\nu_t)=W_{1,X}(\mu_t,\nu_t)
 \end{gathered}
\end{equation}
となるように選べる．さらに，ある \(b_0>0\) があり，任意の \(b\ge b_0\) に対して，両測度は \(t\) について弱連続で
\[
          0<\lim_{t\to\infty}\exp(bt) W_{1,X}(\mu_t,\nu_t)<\infty
\]
となるように選べる．
\end{theorem}

この定理では \(X,F\) が時刻によらず，二測度が時刻に依存する．特に，両者の距離は任意の有界な時刻区間で正の下限を持つ．時刻を固定すれば，十分小さい任意の正の距離を指定することもできる（\NamedRef{系}{cor:law-prescribe-gap}）．基礎空間の等長自己同型写像は恒等写像だけなので，印を全て外しても二測度を移し合うことはできない．従って一つの正の時刻を指定して，全ての二測度に対する復元を判定することは一般にはできない．

\NamedRef{定理}{thm:law-cube} では，\(k\) に応じて基礎空間を選び，指定した一時刻で持ち上げが移り合う \(2^k\) 個の全台測度を構成する．二測度の間の一次 Wasserstein 距離は，異なる座標に付けた重みの和である．各重みには十分小さい任意の正数を指定できる．従って任意の有限 \(L^1\) 距離空間の十分小さい定数倍をこのような測度の間の距離として実現できる（\NamedRef{系}{cor:law-finite-l1}）．

\subsection*{単点集合の像に関する Haar 積分}
全ての印を保つ基礎等長同型写像の存在を示すため，冪空間の写像が全ての単点集合をどれだけ単点集合に近付けるかを調べる．\(M=X,Y\) について \(T_M=\{\{x\}\mid x\in M\}\) と書く．\(\TargetGroup\) の正規化 Haar 確率 \(m_Y\) を \(u\mapsto u^{-1}F\) で移し，
\[
 \mathscr J=\{u^{-1}F\mid u\in \TargetGroup\}
\]
上に確率測度 \(\gamma\) を入れる．\(x\in X,\ J\in\mathscr J\) に対して
\[
 \SingleError{x}(J)=\min_{y\in Y}\HD{e}(J(\{x\}),\{y\})
\]
とおく．これは \(J(\{x\})\) の直径に等しい（\NamedRef{系}{lem:tuple-ball}）．全ての \(x\) について \(\SingleError{x}(J)\le r\) となる確率は，各 \(r>0\) で正である（\NamedRef{系}{cor:law-haar-all}）．このことから \(\mathscr J\) のコンパクト性を用いて \NamedRef{系}{cor:law-geometric} を得る．

\(\xi\in\Prob(X),\ t>0\) と正整数 \(m\) に対して
\[
 Z_t(J)=\int_X\exp(-t\SingleError{x}(J))\dd\xi(x),\qquad
 P_{m,t}=\int_{\mathscr J}Z_t(J)^m\dd\gamma(J)
\]
とおく．\(z=(x,s)\in X\times(0,\infty)\) について \(\TestEvent{z}=\{J\mid\SingleError{x}(J)\le s\}\) とする．これらの集合を高々 \(m-1\) 個取った共通部分 \(E\) の全体について
\[
 B_{m,t}=\sup_E\gamma(E)^{1/m-1}\int_E Z_t\dd\gamma
\]
と定める．条件を課さない \(E=\mathscr J\) も含める．

\begin{theorem}[Haar 積分と有限個の条件]\label{thm:law-moment}
任意の \(\xi,t,m\) に対して
\begin{equation}\label{eq:law-moment-bound}
 B_{m,t}\le P_{m,t}^{1/m}\le B_{m,t}^{\,1-(1-1/m)^m}
\end{equation}
が成り立つ．
\end{theorem}
各 \(E\) の確率は有限個の整数の比の積で求まる（\NamedRef{定理}{thm:law-haar-flags}）．\eqref{eq:law-moment-bound} の上界で全ての正整数 \(m\) に共通に使える指数の最大値は \(1-\exp(-1)\) である．有限超距離空間と全台測度に限ってもこの値は変わらない（\NamedRef{命題}{prop:law-sharp-moment}）．

三次では，最良指数は条件の個数を増やしても変わらない．\(k\) を正整数または \(\infty\) とし，
\[
 \CubicTest{k}=\sup_E\gamma(E)^{-2/3}\int_E Z_t\dd\gamma
\]
とおく．ここで \(E\) は高々 \(k\) 個の \(\TestEvent{z}\) の共通部分であり，\(k=\infty\) のときは任意有限個を許す．特に \(\CubicTest{2}=B_{3,t}\) である．以下で用いる定数を
\begin{equation}\label{eq:law-cubic-value}
 \begin{gathered}
 r=2^{1/3},\qquad b_*=\frac23,\qquad m_*=\frac{34}{27},\\
 m_*+b_*(y_*-1)=r y_*^{1/3},\qquad y_*\ge1,\\
 H_*=\frac{16}{9}+2m_*(y_*-1)+\frac49\big((y_*-1)^2-(y_*-1)\big),\\
 s_*=\frac{\log H_*}{\log(2y_*)},\qquad \delta_*=1-\frac{s_*}{3}
 \end{gathered}
\end{equation}
と定める．第二行の左辺から右辺を引いた函数は \(1\) で負の値を取り，\(1\) 以上ではその微分が \(b_*-r/3>0\) 以上である．従って \(y_*\) は一意に定まる．

\begin{theorem}[三次の最良指数]\label{thm:law-cubic}
\(t>0\) と \(k\) を固定する．任意の \(\MetricSpace{X}{d},\MetricSpace{Y}{e},F,\xi\) に対して
\begin{equation}\label{eq:law-cubic-best}
             P_{3,t}^{1/3}\le \bigl(\CubicTest{k}\bigr)^{\delta}
\end{equation}
が成り立つような実数 \(\delta\) の最大値は \(\delta_*\) である．有限超距離空間 \(\MetricSpace{X}{d}=\MetricSpace{Y}{e}\) と全台確率測度に限っても同じ値である．
\end{theorem}
\(\delta_*=0.72287648174\ldots\) であり，\eqref{eq:law-moment-bound} から得る \(19/27\) より大きい．対数の比が最良指数に近付くとき，\(Z_t\) の法則は \(0,1/3,2/3,1\) の四点を台とする一つの法則に弱収束する（\NamedRef{定理}{thm:law-cubic-law}）．この法則までの一次 Wasserstein 距離は指数の差の平方根の定数倍以下であり，平方根の冪は最良である（\NamedRef{定理}{thm:law-cubic-stability}，\NamedRef{命題}{prop:law-cubic-exact-rate}）．

\subsection*{先行研究}
冪空間の距離について，Mikhailov は \(E\mapsto\K(E)\) が Hausdorff 距離を保つことと，\(\MetricSpace{X}{d}\mapsto\Kmetric{X}{d}\) が Gromov--Hausdorff 距離に関して \(1\)-Lipschitz であることを示した（\cite[著者稿，定理3.6・3.7]{Mikhailov2018}）．異なる二点間の距離がその非順序対を一意に定める距離空間を\emph{強剛}という．著者は，\(X,Y\) がともに有限強剛距離空間の場合と，ともに有限超距離空間の場合に，冪空間の等長性から基礎空間の等長性を導いた（\cite[定理3.3・4.2]{IshikiFiniteHyperspaces}）．Foertsch は，固有かつ測地的に完備な一意測地空間で測地線が分岐しないとき，冪空間の各等長自己同型写像が基礎空間の等長自己同型写像から誘導されることを示した（\cite[定理2]{Foertsch2005}）．本部で所与の \(F\) と基礎等長同型写像 \(f\) を結ぶ条件は，全ての印 \((E,L)\) についての \(f(E)=L\) である．

中島・塩谷の有限点列の比較では，点間距離の片側比較が両方向に成り立てば，コンパクト距離空間の等長型が定まる（\cite[著者稿，定義1.1・補題3.2]{NakajimaShioyaCompactification}）．測度付き距離空間については，Gromov の復元定理により，独立に取った点列の距離行列の像測度が測度を保つ等長型を定める（\cite[第\(3\frac12.5\)節，120頁]{Gromov2007MetricStructures}，\cite[著者稿，命題2.6・定義2.7]{GrevenPfaffelhuberWinter2009}）．Depperschmidt，Greven および Pfaffelhuber は，各点に完備可分距離空間の値を付けた場合に，点間距離とそれらの値の同時像測度から，測度と付随する値を保つ等長型を定めた（\cite[定理1]{DepperschmidtGrevenPfaffelhuber2011}）．本部でも各点から指定した閉集合までの距離を扱う．ただし印は \(F\) から定まり，基礎測度の台に含まれるとは限らない．

Meizis の二段の測度を備えた距離空間の復元定理を，完備可分距離空間 \(\MetricSpace{Z}{h}\) と \(\Theta\in\Prob(\Prob(Z))\) に適用する．\(\Theta\) に従って複数の測度を独立に取り，各測度から独立に選んだ点の距離行列による像測度を考える．選ぶ測度と点の個数を全て動かすと，これらの像測度は \(\Theta\) と平均測度 \(\int_{\Prob(Z)}\lambda\dd\Theta(\lambda)\) の台を，二段の測度を保つ等長同型の違いを除いて定める（\cite[著者稿，定義3.1・3.3，定理3.8]{Meizis2020}）．\(\Xi_X(\mu)\) においてこの \(Z\) に当たるのは，Hausdorff 距離を備えた \(\K(X)\) である．本部では，一つの標本に現れる原子の質量から各座標の位置を識別し，その経験測度の極限を取る．これにより，単点集合に移した基礎測度の軌道の法則と，基礎空間における点間距離と印までの距離の同時像測度が定まる（\NamedRef{定理}{thm:law-orbit}，\NamedRef{系}{prop:law-read-laws}）．

\subsection*{証明の概要}
第\ref{sec:law-height}節では単点集合を中心とする閉球の像を調べ，有限個の冪空間の積についても同じ議論を行う．第\ref{sec:law-deletion}節で，冪空間の連鎖成分を基礎の連鎖成分の冪空間の積として表す．第\ref{sec:law-prob}節では，この積のうち単点集合を含む成分の個数を等長型ごとに求める．交換できる成分を一様に置換すれば，点ごとに許容誤差を変えたときの同時確率が分かる．第\ref{sec:law-nets}節で全ての印を保つ基礎等長同型写像を取り，第\ref{subsec:law-moment-proof}小節で \eqref{eq:law-moment-bound} を示す．

第\ref{subsec:law-lift-proof}小節と第\ref{subsec:law-main-proof}小節では，同じ \(f\) を用いてhyperspatial lift と有限点列の法則を対応させる．第\ref{sec:law-decode}節では，二つの座標が異なるという条件の下で残りの座標から経験測度を取り，単点集合上の測度の軌道を復元する．第\ref{subsec:law-recover-proof}小節で，この軌道の一致と \eqref{eq:law-base-cost} を用いて \NamedRef{定理}{thm:law-reconstruct} を示す．

第\ref{subsec:law-finite-time-proof}小節では，有限個の実解析函数を用いて一致時刻の集積を調べる．次いで，台の冪空間上で二つの実数値函数を比較し，有限等距離空間で \NamedRef{系}{cor:law-equilateral-time} を示す．第\ref{sec:law-boundary}節で選択の連続性に合わせて収束列を作り，被覆情報量の最大化における極限点の質量を調べる．第\ref{sec:law-one-time}節で，この収束列を含む二つの部分の交換により質量が変わる三点集合を特定し，第\ref{subsec:law-counter-proof}小節で \eqref{eq:law-failure} を満たす二測度を構成する．続いて，有限個の収束列に対して同じ構成を行い，第\ref{subsec:law-cube-lengths}小節で，各組の内部で輸送を完結させて \eqref{eq:law-cube} を示す．

最後の三節では第\ref{sec:law-nets}節の積分に戻る．第\ref{sec:law-cubic-tree}節で，単点像の直径に課す各条件を有限木の一つの経路上の非復元抽出で表す．三次モーメントを経路に沿って評価し，最良指数に近付くときに重要な最初の三辺を求める．第\ref{sec:law-cubic-sharp}節では各辺の下で条件付き二次モーメントを用い，十個から五個を選ぶ一つの組に帰着して \NamedRef{定理}{thm:law-cubic} を示す．第\ref{sec:law-cubic-stability}節で，時刻と直径の積に十分大きい上限を課したときの最良指数を求め，指数の差で法則の距離を評価する．
\section{基礎測度の選択と重心}\label{sec:law-pre}
\subsection{距離と部分冪空間}
以下，\(\MetricSpace{X}{d},\MetricSpace{Y}{e}\) および \(F\) を第\ref{sec:law-intro}節の通りに取る．
距離空間 \(\MetricSpace{Z}{h}\) の部分集合には \(h\) の制限を入れる．\(u\in Z,\ t\ge0\) に対して，閉球と開球を
\[
 \yoclosedball{u}{t}{h}=\{v\in Z\mid h(u,v)\le t\},\qquad
 \yoopenball{u}{t}{h}=\{v\in Z\mid h(u,v)<t\}
\]
と書く．\(E\in\CompactHyperspace(Z)\) とするとき，\(\MetricDiameter{E}{h}=\max_{u,v\in E}h(u,v)\)，
\(h(u,E)=\min_{v\in E}h(u,v)\) とし，\(E\) の閉 \(t\) 近傍を
\(\setclosed{E}{t}{h}=\{u\in Z\mid h(u,E)\le t\}\) とする．\(A,C\in\CompactHyperspace(Z)\) の Hausdorff 距離は
\[
 \HausdorffDistance{h}(A,C)
    =\max\left\{\max_{u\in A}h(u,C),\ \max_{v\in C}h(v,A)\right\}
\]
である．冪空間で \(A\) を中心とする閉球を \(\yoclosedball{A}{t}{\HausdorffDistance{h}}\) と書く．特に \(\HausdorffDistance{h}(\{u\},C)=\max_{v\in C}h(u,v)\) より
\[
 \yoclosedball{\{u\}}{t}{\HausdorffDistance{h}}
     =\CompactHyperspace(\yoclosedball{u}{t}{h})
\]
が成り立つ．\(\MetricSpace{Z}{h}\) がコンパクトならば \(\Kmetric{Z}{h}\) もコンパクトである（\cite[定理7.3.8]{BBI2001}）．\(\CompactHyperspace(\EmptySet)=\EmptySet\) と約束する．
\(E\in\K(Z),\ r>0\) とする．非空有限集合 \(P\subseteq E\) が全ての \(u\in E\) に対して \(h(u,P)\le r\) を満たすとき，\(P\) を \(E\) の\emph{有限 \(r\)-ネット}という．
部分冪空間までの距離には，\NamedRef{命題}{cit:tuple-point-subhyperspace}の公式\eqref{eq:tuple-parallel}を用いる．

\subsection{分離集合と距離の切断}
単点集合の像を調べるため，閉球の中で一定の間隔を置いて取れる点の最大個数を用いる．

全有界な距離空間 \(\MetricSpace{Z}{h}\) と \(\varepsilon>0\) を取る．相異なる全ての \(u,v\in D\) で \(h(u,v)>\varepsilon\) となる \(D\subseteq Z\) を\emph{\(\varepsilon\)-分離集合}と呼ぶ．その最大点数を
\[
 \PackingNumber{\varepsilon}(Z,h)
   =\max\{\Card(D)\mid D\subseteq Z,\ D\text{ は有限な }\varepsilon\text{-分離集合}\}
\]
と書く．ここで \(\Card(D)\) は \(D\) の濃度である．半径 \(\varepsilon/2\) の球による \(Z\) の有限被覆を取ると，各球は \(D\) の点を高々一つ含む．従って最大値は有限であり，空間が非空ならば正，空ならば \(0\) である．

距離の切断には第\ref{sec:tuple-pre}節の記号を用いる．上限 \(B>0\) で距離 \(h\) を切断するとは，二点 \(u,v\) の間の距離が \(B\) 以下ならばそのままにし，\(B\) を超えるときだけ \(B\) に替えることである．\NamedRef{補題}{lem:tuple-cut}により，この距離 \(h\wedge B\) から作る Hausdorff 距離は，もとの Hausdorff 距離を同じ \(B\) で切断したものに等しい．

\subsection{集合内の確率測度の選択}
コンパクト距離空間 \(\MetricSpace{Z}{h}\) では，\(\lambda,\eta\in\Prob(Z)\) の結合全体を \(\Pi(\lambda,\eta)\) と書き，
\[
 W_{1,Z}(\lambda,\eta)=\inf_{\pi\in\Pi(\lambda,\eta)}
           \int_{Z^2}h(u,v)\dd\pi(u,v)
\]
とする．\(h\) は有界であるから，\(W_{1,Z}\) は弱位相を距離付ける（\cite[定理6.9]{Villani2009}）．単点集合への埋め込みとそれが誘導する写像を
\[
 \iota_Z\colon Z\to\K(Z),\quad z\mapsto\{z\},\qquad
 \kappa_Z\colon\Prob(Z)\to\Prob(\K(Z)),\quad \lambda\mapsto(\iota_Z)_*\lambda
\]
と書く．
集合 \(A\) の内部で点を選ぶ確率測度を定める．\(\delta_z\) は \(z\) における Dirac 確率測度，\(\Rightarrow\) は確率測度の弱収束を表す．確率測度が\emph{全台}であるとは，任意の非空開集合の測度が正であることをいう．\(C(Z)\) を \(Z\) 上の実数値連続函数の全体とする．

一つの完備可分距離空間 \(\MetricSpace{Z}{h}\) に対しては，Repovš，Semenov および Ščepin の系により，\(\operatorname{supp}\sigma_A=A\) を満たす \(\sigma_A\in\Prob(Z)\) を \(A\in\K(Z)\) に関して弱連続に選べる（\cite[系1.4]{RepovsSemenovScepin1997}）．本部では等長埋め込みと可換であり，かつ異なる空間を共通の空間に埋め込んだときにも連続であるようにするため，次の選択を用いる．

\begin{proposition}[著者 {\cite[第6版，定理5.9，40頁]{IshikiGHspace}}]\label{prop:law-original-selector}
非空コンパクト距離空間 \(\MetricSpace{A}{d}\) ごとに \(\SelectedMeasure{A}{d}\in\Prob(A)\) を，次の三条件を同時に満たすように選ぶことができる．
\begin{enumerate}
\renewcommand{\theenumi}{M\arabic{enumi}}
\renewcommand{\labelenumi}{\textup{(M\arabic{enumi})}}
 \item\label{cond:law-full-support} \(\supp\SelectedMeasure{A}{d}=A\) である．
 \item\label{cond:law-equivariant} 非空コンパクト距離空間の間の等長同型写像 \(u\colon\MetricSpace{A}{d}\to\MetricSpace{B}{e}\) に対して，\(u\Pushforward\SelectedMeasure{A}{d}=\SelectedMeasure{B}{e}\) である．
 \item\label{cond:law-embedding-limit} 非空コンパクト距離空間の列 \(\MetricSpace{A_n}{d_n}\) と非空コンパクト距離空間 \(\MetricSpace{A}{d}\) を取る．コンパクト距離空間 \(\MetricSpace{Z}{h}\) への等長埋め込み
 \[
 i_n\colon\MetricSpace{A_n}{d_n}\to\MetricSpace{Z}{h},
 \qquad i\colon\MetricSpace{A}{d}\to\MetricSpace{Z}{h}
 \]
 について，もしも \(\HD{h}(i_n(A_n),i(A))\to0\) ならば，\(\Prob(Z)\) で
 \[
  (i_n)\Pushforward\SelectedMeasure{A_n}{d_n}\Rightarrow i\Pushforward\SelectedMeasure{A}{d}
 \]
 が成り立つ．
\end{enumerate}
\end{proposition}

\begin{corollary}\label{prop:law-selector}
非空コンパクト距離空間 \(\MetricSpace{A}{h}\) ごとに全台確率測度 \(\sigma_A\) を選び，次の二条件を同時に満たすようにできる．
\begin{enumerate}
\renewcommand{\theenumi}{S\arabic{enumi}}
\renewcommand{\labelenumi}{\textup{(S\arabic{enumi})}}
 \item\label{cond:law-embedding} 距離空間 \(\MetricSpace{Z}{d}\) への任意の等長埋め込み \(i\colon\MetricSpace{A}{h}\to\MetricSpace{Z}{d}\) に対し，像に制限距離 \(d_{i(A)}\) を入れ，終域を像に限れば \(i\Pushforward\sigma_A=\sigma_{i(A)}\) である．
 \item\label{cond:law-subspace-limit} コンパクト距離空間 \(\MetricSpace{Z}{d}\) と \(A_n,A\in\K(Z)\) を取る．もしも \(\HD{d}(A_n,A)\to0\) ならば，包含写像で \(Z\) 上に移した測度について \(\sigma_{A_n}\Rightarrow\sigma_A\) となる．
\end{enumerate}
\end{corollary}
\begin{proof}
\NamedRef{命題}{prop:law-original-selector}の \(\SelectedMeasure{A}{h}\) を \(\sigma_A\) とする．条件 \textup{(\ref{cond:law-full-support})} により全台である．
条件 \textup{(\ref{cond:law-embedding})} について，\(i(A)\) はコンパクトなので，等長同型写像 \(i\colon\MetricSpace{A}{h}\to\MetricSpace{i(A)}{d_{i(A)}}\) に条件 \textup{(\ref{cond:law-equivariant})} を適用して
\[
 i\Pushforward\sigma_A=i\Pushforward\SelectedMeasure{A}{h}
 =\SelectedMeasure{i(A)}{d_{i(A)}}=\sigma_{i(A)}
\]
を得る．条件 \textup{(\ref{cond:law-subspace-limit})} については，包含写像 \(\iota_n\colon A_n\to Z\) と \(\iota\colon A\to Z\) に条件 \textup{(\ref{cond:law-embedding-limit})} を適用すると，
\[
 (\iota_n)\Pushforward\sigma_{A_n}\Rightarrow\iota\Pushforward\sigma_A
\]
が成り立つ．
\end{proof}

以後，\NamedRef{系}{prop:law-selector} の二条件を満たす選択を一つ固定する．任意の \(\beta\in\Prob(\K(Z))\) に対して \(b_Z(\beta)\) を
\begin{equation}\label{eq:law-b}
 \int_Z v\dd b_Z(\beta)=\int_{\K(Z)}\left(\int_A v\dd\sigma_A\right)\dd\beta(A)
 \qquad(v\in C(Z))
\end{equation}
によって定める．\(\sigma_{\{z\}}=\delta_z\) なので \(b_Z\kappa_Z(\lambda)=\lambda\) である．
\begin{proposition}\label{prop:law-bary}
\(b_Z\) はアフィンかつ弱位相について連続であり，等長埋め込み \(i\colon\MetricSpace{X}{d}\to\MetricSpace{Z}{h}\) が誘導する \(I(A)=i(A)\) に対して \(b_Z(I_*\beta)=i_*b_X(\beta)\) が成り立つ．
\end{proposition}
\begin{proof}
\NamedRef{系}{prop:law-selector} により，\(A\mapsto\int_A v\dd\sigma_A\) は連続であるから \eqref{eq:law-b} の右辺は \(\beta\) について連続で，凸結合を保つ．また \(\sigma_{i(A)}=i_*\sigma_A\) を同式に代入すると，両測度の \(v\) に対する積分は一致する．
\end{proof}

\begin{corollary}\label{cor:law-fullbase}
もしも \(\Omega\in\Prob(\K(X))\) が全台ならば，\(b_X(\Omega)\) も全台である．
\end{corollary}
\begin{proof}
任意の非空開集合 \(U\subseteq X\) に対して \(\mathscr A_U=\{A\in\K(X)\mid A\subseteq U\}\) は非空開集合である．\(A\in\mathscr A_U\) ならば \(\sigma_A(U)=1\) より，\(b_X(\Omega)(U)\ge\Omega(\mathscr A_U)>0\) である．
\end{proof}
\subsection{被覆情報量による基礎測度の選択}
\(W=\K(X),\K(Y)\) について \(\Omega_X,\Omega_Y\) を選ぶ方法を固定する．一般の非空コンパクト距離空間 \(\MetricSpace{W}{h}\) と \(\beta\in\Prob(W)\) に対して，\(H_r(W,\beta)\) を尺度 \(r>0\) の\emph{被覆情報量}とする．各要素の直径が \(r\) 未満の有限開被覆 \(\{U_j\}_{0\le j<l}\) と，\(w\) を含む要素の番号に集中する確率核 \(K(w,\cdot)\) を取る．\(k_j(w)=K(w,\{j\})\)，\(p_j=\int_W k_j\dd\beta\) とおく．このとき \(W\times\{0,\ldots,l-1\}\) 上の確率測度 \(\pi(\dd w,\{j\})=k_j(w)\beta(\dd w)\) の座標間の相互情報量は
\[
 \sum_{j<l\, :\, p_j>0}\int_W k_j(w)\log\frac{k_j(w)}{p_j}\dd\beta(w)
\]
である．\(k_j(w)=0\) のとき被積分函数を零とする．\(H_r(W,\beta)\) はこの値の全ての被覆と核にわたる下限である．\(N_j(W)\) を直径 \(2^{-j}\) 未満の開集合による被覆の最少個数とし，
\begin{equation}\label{eq:law-cover}
 \Phi_W(\beta)=\sum_{j\in\Nzero}
  \frac{2^{-j-1}}{1+\log N_j(W)}\,H_{2^{-j}}(W,\beta)
\end{equation}
と定める．
\begin{proposition}[著者 {\cite[命題8.11，補題9.1・9.2，系9.3，命題9.4]{IshikiCancellation}}]\label{cit:law-cover}
正の係数による被覆情報量の多尺度和を取り，尺度が零に収束し，級数が全確率測度に関して一様収束するとする．この和は上半連続かつ狭義凹であり，一意な最大化測度は全台である．等長同型写像は，同じ係数と尺度の和を保つ．
\end{proposition}
\begin{corollary}\label{cor:law-coverpair}
\(\Phi_{\K(X)},\Phi_{\K(Y)}\) の最大化測度 \(\Omega_X,\Omega_Y\) は全台であり，\(F_*\Omega_X=\Omega_Y\) と \(g_*\Omega_X=\Omega_X\)（\(g\in \SourceGroup\)）を満たす．
\end{corollary}
\begin{proof}
最少個数の被覆で，点を含む番号を可測に一つ選ぶと，相互情報量は \(\log N_j(W)\) 以下である．従って \eqref{eq:law-cover} の第 \(j\) 項は \(0\) と \(2^{-j-1}\) の間にある．\NamedRef{命題}{cit:law-cover} により両最大点は一意かつ全台である．等長性から \(N_j(\K(X))=N_j(\K(Y))\) となる．従って最大点の一意性より \(F_*\Omega_X=\Omega_Y\) であり，\(g_*\Omega_X=\Omega_X\) が全ての \(g\in \SourceGroup\) で成り立つ．
\end{proof}
\section{単点集合の像の直径と孤立点}\label{sec:law-height}
単点集合の像から最も近い単点集合までの距離を求める．後で，一つの冪空間をいくつかの冪空間の積と比較するので，まず積について閉球の像を調べる．

\subsection{単点集合の組を中心とする閉球}
有限個の非空コンパクト距離空間 \(\MetricSpace{X_i}{d_i}\)（\(i\in I\)）と \(\MetricSpace{Y_j}{e_j}\)（\(j\in J\)）を取る．\(I,J\) は空でないとする．以下，積には最大距離を入れる．
\[
 \mathscr X=\prod_{i\in I}\K(X_i),\qquad
 \mathscr Y=\prod_{j\in J}\K(Y_j)
\]
の距離をそれぞれ \(h,k\) とし，\(x=(x_i)_{i\in I}\in\prod_i X_i\) に対して \(\widehat x=(\{x_i\})_{i\in I}\) と書く．\(\mathscr Y\) にも同じ記法を用いる．等長同型写像 \(T\colon\MetricSpace{\mathscr X}{h}\to\MetricSpace{\mathscr Y}{k}\) を固定し，
\[
 A=T(\widehat x),\qquad a(x)=\min_{v\in\prod_jY_j}k(A,\widehat v)
\]
とおく．最小値はコンパクト性により存在する．

\begin{lemma}\label{lem:law-tuple-ball}
\(y=(y_j)_{j\in J}\in\prod_j A_j\) とする．もしも \(t>a(x)\) ならば
\begin{equation}\label{eq:law-tuple-ball}
 T\left(\prod_i\K(\yoclosedball{x_i}{t}{d_i})\right)
 =\yoclosedball{A}{t}{k}=\prod_j\K(\yoclosedball{y_j}{t}{e_j})
\end{equation}
が成り立つ．
\end{lemma}
\begin{proof}
第一の等号は \(T\) が閉球を閉球に移すことから従う．\(V=\yoclosedball{A}{t}{k}\) とし，\(a=a(x)\) を実現する \(v\) を取る．一つの \(j\in J\) を固定し，\(A\) の第 \(j\) 座標だけを \(\{y_j\}\) に替えた組を \(B\)，\(W=\yoclosedball{B}{t}{k}\) とする．\(W\setminus V\ne\EmptySet\) と仮定し，二つの分離点数を比較する．

\(D\in W\setminus V\) とする．もしも \(z\in D_j\) が \(e_j(z,v_j)<t-a\) を満たすならば，全ての \(c\in A_j\) に対して
\[
 e_j(c,D_j)\le e_j(c,v_j)+e_j(v_j,z)<t
\]
となる．しかも \(D_j\subseteq\yoclosedball{y_j}{t}{e_j}\) かつ \(y_j\in A_j\) なので，\(D\in V\) となり矛盾する．従って \(e_j(v_j,D_j)\ge t-a\) である．\(D_j\) に \(v_j\) を加え，他の座標は変えない写像を \(S\) とする．\(e_j(v_j,c)\le a\)（\(c\in A_j\)）より \(S(D)\in W\cap V\) である．\(0<\varepsilon<t-a\) ならば，加えた点はもとのどの \(D_j\) からも \(\varepsilon\) より遠い．従って
\[
 k(S(D),S(H))\le\varepsilon\ \Longrightarrow\ k(D,H)\le\varepsilon
 \qquad(D,H\in W\setminus V)
\]
となる．さらに，\(A\) の第 \(j\) 座標を \(\{v_j\}\) に替えた組は \(W\cap V\) に属し，全ての \(S(D)\) から距離 \(t-a\) 以上にある．これを分離集合の像に加えると
\[
 \PackingNumber{\varepsilon}(W\cap V,k)\ge
 \PackingNumber{\varepsilon}(W\setminus V,k)+1
\]
を得る．

一方，\(D\in W\setminus V\) を一つ固定する．\(T^{-1}(D)\) は \(\widehat x\) の閉 \(t\) 球に属さないので，ある \(i\in I\) について
\[
 w\in (T^{-1}(D))_i\setminus\yoclosedball{x_i}{t}{d_i}
\]
を選べる．\(K=T^{-1}(B)\) とおけば \(d_i(w,K_i)\le t\) である．各 \(H\in T^{-1}(W\cap V)\) の第 \(i\) 座標に \(w\) を加えた組を \(R(H)\) とすると，
\[
 h(R(H),K)\le t,\qquad h(R(H),\widehat x)>t
\]
なので \(R(H)\in T^{-1}(W\setminus V)\) である．全ての \(H_i\) は \(\yoclosedball{x_i}{t}{d_i}\) に含まれる．従って \(0<\varepsilon<d_i(w,\yoclosedball{x_i}{t}{d_i})\) ならば，\(R\) も \(\varepsilon\)-分離集合を \(\varepsilon\)-分離集合に移す．\(T\) の等長性から
\[
 \PackingNumber{\varepsilon}(W\cap V,k)\le
 \PackingNumber{\varepsilon}(W\setminus V,k)
\]
となり，十分小さい \(\varepsilon>0\) について先の不等式と矛盾する．

従って \(W\subseteq V\) である．第 \(j\) 座標が単点集合である \(W\) の元を取ると，\(\yoclosedball{y_j}{t}{e_j}\subseteq\yoclosedball{c}{t}{e_j}\) が全ての \(c\in A_j\) で成り立つ．\(y_j\in A_j\) は任意なのでこれらの球は等しい．従って \(\HD{e_j}(A_j,D_j)\le t\) と \(D_j\subseteq\yoclosedball{y_j}{t}{e_j}\) は同値である．これを各 \(j\) に用いると第二の等号を得る．
\end{proof}

\begin{corollary}\label{cor:law-tuple-height}
任意の \(x,z\in\prod_i X_i\) について
\[
 a(x)=\max_j\MetricDiameter{T(\widehat x)_j}{e_j},\qquad
 a(z)\le\max\{a(x),h(\widehat x,\widehat z)\}
\]
が成り立つ．
\end{corollary}
\begin{proof}
\eqref{eq:law-tuple-ball} より \(t>a(x)\) のとき各 \(A_j\) は任意の \(y_j\in A_j\) の閉 \(t\) 球に含まれる．\(t\downarrow a(x)\) とすれば各直径は \(a(x)\) 以下である．逆に各 \(A_j\) から一点ずつ取れば \(a(x)\) は直径の最大値以下である．さらに \(t>\max\{a(x),h(\widehat x,\widehat z)\}\) ならば，同じ式から \(k(T(\widehat z),\widehat y)\le t\) を得る．このような \(t\) の下限を取ればよい．
\end{proof}

\subsection{孤立点のない空間における分離点数}
\(t,\varepsilon>0\) と \(A\in\mathscr Y\) に対して
\[
 \BallPacking{k}{t,\varepsilon}(A)=
 \PackingNumber{\varepsilon}(\yoclosedball{A}{t}{k},k)
\]
とおく．\(\mathscr X\) でも同様に定める．次の補題では一つの座標で選んだ点によって，他の座標で付け加えた点の集合も識別する．

\begin{lemma}\label{lem:law-packing-perfect}
各 \(\MetricSpace{Y_j}{e_j}\) は孤立点を持たないとする．\(t>0\) を取る．ある \(\eta>0\) が存在し，全ての \(A\in\mathscr Y,\ y\in\prod_j A_j\) について，もしも \(k(A,\widehat y)\ge4t\) ならば，全ての \(0<\varepsilon<\eta\) に対して
\[
 \BallPacking{k}{t,\varepsilon}(A)\ge2\BallPacking{k}{t,\varepsilon}(\widehat y)
\]
が成り立つ．
\end{lemma}
\begin{proof}
\(s=t/8\) とする．各 \(j\) で \(Y_j\) を覆う半径 \(s\) の有限個の開球を取り，中心の集合を \(P_j\) とする．\(i\in J,\ p\in P_i,\ S=(S_j)_{j\in J},\ S_j\subseteq P_j,\ l\in\{0,1\}\) に対し，
\[
 w_{i,p,S,l}\in\yoopenball{p}{s}{e_i}\setminus P_i
\]
を，\(i\) ごとに他の添字が異なれば相異なるように取る．各開球が無限集合であるからこの選択ができる．各 \(P_i\) にこれらの点を加えた有限集合の相異なる二点間の距離と \(s\) より小さい \(\eta>0\) を取る．

\(A,y\) を仮定の通りに取り，\(e_i(y_i,u)\ge4t\) となる \(i\in J,\ u\in A_i\) と，\(e_i(p,u)<s\) となる \(p\in P_i\) を固定する．\(C\in\yoclosedball{\widehat y}{t}{k}\) と \(l=0,1\) について
\[
 S_j(C)=\{v\in P_j\mid e_j(v,A_j)<s,\ e_j(v,C_j)\ge t/2\}
\]
とおく．各 \(C_j\) に \(S_j(C)\) を加え，第 \(i\) 座標にはさらに \(w_{i,p,S(C),l}\) を加えた組を \(H(C,l)\) とする．追加した各点から対応する \(A_j\) までの距離は \(2s\) 未満である．逆に \(z\in A_j\) について，\(e_j(z,v)<s\) である \(v\in P_j\) は，\(S_j(C)\) に入るか，\(C_j\) から距離 \(t/2\) 未満にある．\(C_j\subseteq\yoclosedball{y_j}{t}{e_j}\) でもあるから \(k(H(C,l),A)\le t\) を得る．

\(0<\varepsilon<\eta\) とする．\(w_{i,p,S(C),l}\) は \(\yoclosedball{y_i}{t}{e_i}\) から距離 \(4t-2s-t\) 以上にある．従って
\[
 k(H(C,l),H(D,m))\le\varepsilon
\]
ならば，この点は \(w_{i,p,S(D),m}\) と一致し，\(l=m,\ S(C)=S(D)\) となる．共通の \(S_j(C)\) は \(C_j,D_j\) から距離 \(t/2\) 以上にあるので \(k(C,D)\le\varepsilon\) である．従って \(\widehat y\) の閉 \(t\) 球で最大点数の \(\varepsilon\)-分離集合を取り，その各元に対して \(l=0,1\) の両方を使うと求める評価を得る．
\end{proof}

\begin{proposition}\label{prop:law-connected-tuples}
もしも全ての \(\MetricSpace{X_i}{d_i},\MetricSpace{Y_j}{e_j}\) が連結で二点以上を持つならば，\(T\) は単点集合の組の全体を単点集合の組の全体に移す．
\end{proposition}
\begin{proof}
背理法で示す．二つの族 \(T(\{\widehat x\mid x\in\prod_iX_i\})\) と \(\{\widehat y\mid y\in\prod_jY_j\}\) が互いに素であると仮定する．コンパクト性より両者の間の最短距離を \(4t>0\) と書ける．各因子は孤立点を持たない．\NamedRef{補題}{lem:law-packing-perfect} を両側に用い，得られた二つの \(\eta\) より小さい \(\varepsilon>0\) を取る．各 \(x\) で \(y\in\prod_j T(\widehat x)_j\) を取れば
\[
 \BallPacking{h}{t,\varepsilon}(\widehat x)
 =\BallPacking{k}{t,\varepsilon}(T(\widehat x))
 \ge 2\BallPacking{k}{t,\varepsilon}(\widehat y)
\]
となる．逆写像 \(T^{-1}\) については，任意の \(\widehat y\) に対してある \(\widehat z\) が存在し，
\[
 \BallPacking{k}{t,\varepsilon}(\widehat y)
 =\BallPacking{h}{t,\varepsilon}(T^{-1}(\widehat y))
 \ge 2\BallPacking{h}{t,\varepsilon}(\widehat z)
\]
となる．従って，\(\BallPacking{h}{t,\varepsilon}(\widehat x)\) が最小となる \(\widehat x\) から始めると，その最小値の四分の一以下の値を取る \(\widehat z\) が得られる．分離点数は正整数なので矛盾する．

従って \(a(x)=0\) となる \(x\) がある．各 \(r>0\) に対し，連結な \(\prod_i X_i\) では任意の \(z\) まで \(x\) から距離 \(r\) 未満の有限歩で到達できる．実際，到達できる点の集合とその補集合はともに開である．\NamedRef{系}{cor:law-tuple-height} を一歩ずつ用いると \(a(z)\le r\) となり，\(r\downarrow0\) により \(a(z)=0\) を得る．逆写像にも同じ議論を用いれば結論が従う．
\end{proof}

\subsection{単点像の直径と閉球の対応}
第\ref{sec:law-intro}節の \(F\) に戻る．\(A\in\K(Y)\) と \(x\in X\) に対し，
\[
 \ChebyshevRadius{e}(A)=\min_{v\in Y}\max_{a\in A} e(v,a),\qquad
 \SingletonDiameter{F}(x)=\MetricDiameter{F(\{x\})}{e}
\]
とおく．\(T_Y=\iota_Y(Y)\) とすれば \(\ChebyshevRadius{e}(A)=\HD{e}(A,T_Y)\) である．ここで右辺は点 \(A\) と集合 \(T_Y\) の距離である．\(\SingletonDiameter{F}\) は連続である．実際，二つのコンパクト集合の直径の差の絶対値は Hausdorff 距離の二倍以下である．

両側で因子を一つずつ取ると，\NamedRef{補題}{lem:law-tuple-ball}から\NamedRef{命題}{lem:tuple-ballmark}が従う．また，\NamedRef{系}{cor:law-tuple-height}の第一式は\NamedRef{系}{lem:tuple-ball}を，第二式は\NamedRef{系}{cor:tuple-height}の評価\eqref{eq:tuple-height}を与える．従って第\ref{sec:tuple-geometry}節の閉球の議論は，積の各座標への射影を調べる方法でも証明できる．
\subsection{分離点数による孤立点の存在の別証明}
第\ref{sec:tuple-constant}節では二点の近接確率を用いた．ここでは閉球の分離点数を比べて，\NamedRef{定理}{lem:tuple-isolated}をもう一度証明する．
\(B>0\) とし，\(\MetricDiameter{X}{d}\le B\)，\(\MetricDiameter{Y}{e}\le B\) とする．等長同型写像 \(F\colon\Kmetric{X}{d}\to\Kmetric{Y}{e}\) について
\[
 \HD{e}(F(\{x\}),\{y\})=B\qquad(x\in X,\ y\in Y)
\]
を仮定する．他の全ての点から距離 \(s\) 以上離れた点の集合を \(\IsolationLayer{s}(Z,h)\) と書いた．その部分冪空間は \eqref{eq:tuple-isolation-ball} で特徴付けられる．

\begin{lemma}\label{lem:law-packing-finite}
非空コンパクト距離空間 \(\MetricSpace{Y}{e}\)，非空有限集合 \(A\subseteq Y\)，\(t>0\) を取る．もしも全ての \(a\in A\) が \(\max_{v\in A}e(a,v)>t\) と \(\yoopenball{a}{t}{e}\setminus\{a\}\ne\EmptySet\) をともに満たすならば，ある \(a_0\in A,\ \eta>0\) が存在し，全ての \(0<\varepsilon<\eta\) について
\[
 \BallPacking{\HD{e}}{t,\varepsilon}(A)\ge\BallPacking{\HD{e}}{t,\varepsilon}(\{a_0\})+1
\]
が成り立つ．
\end{lemma}
\begin{proof}
\(\{\yoclosedball{a}{t}{e}\}_{a\in A}\) の包含に関する極小元を \(D=\yoclosedball{a_0}{t}{e}\) とする．\(A\not\subseteq D\) なので \(D\) と異なる球がある．\(\yoclosedball{a}{t}{e}\ne D\) ならば極小性により \(\yoclosedball{a}{t}{e}\setminus D\ne\EmptySet\) である．その差から一点 \(w_a\) を取り，これらの点全体を \(W\) とする．写像 \(J\colon\CompactHyperspace(D)\to\CompactHyperspace(Y)\) を \(J(C)=C\cup W\) と定める．一定の集合との和を取る写像は Hausdorff 距離に関して \(1\)-Lipschitz なので，\(J\) は連続である．\(J(C)\) は各 \(a\in A\) の閉 \(t\) 球と交わり，これらの球の和集合に含まれる．従って \(\HausdorffDistance{e}(J(C),A)\le t\) である．

\(w\in W\) を固定する．\(w\notin A\) ならば \(T=A\) とおく．\(w\in A\) ならば \(0<e(w,z)<t\) を満たす \(z\) を取り，\(T=(A\setminus\{w\})\cup\{z\}\) とおく．いずれも \(\HausdorffDistance{e}(T,A)<t\) であり，\(T\) は \(w\) を含まない非空有限集合である．
\(\eta=\min\{e(w,T),\min_{v\in W}e(v,D)\}>0\) とすれば，各 \(C\) について \(\HausdorffDistance{e}(J(C),T)\ge\eta\) である．また \(0\le s<\eta\) では，\(\HausdorffDistance{e}(J(C_0),J(C_1))\le s\) ならば \(\HausdorffDistance{e}(C_0,C_1)\le s\) である．これは \(D\) の点と \(W\) の点の距離が \(\eta\) 以上であることによる．

\(0<\varepsilon<\eta\) を固定し，\(\K(D)\) の最大点数の \(\varepsilon\)-分離集合 \(\mathscr{C}\) を取る．上の含意を \(s=\varepsilon\) で用いると，\(\{J(C)\mid C\in\mathscr{C}\}\cup\{T\}\) は \(A\) を中心とする閉 \(t\) 球内の \(\Card(\mathscr{C})+1\) 点の \(\varepsilon\)-分離集合である．
\end{proof}

\begin{proof}[\NamedRef{定理}{lem:tuple-isolated}の別証明]
\NamedRef{命題}{lem:tuple-isolated-ball} より，全ての \(s>0\) で
\[
 F\bigl(\CompactHyperspace(\IsolationLayer{s}(X,d))\bigr)
   =\CompactHyperspace(\IsolationLayer{s}(Y,e))
\]
が成り立つ．背理法で示す．\(s=B\) に対する両辺が空であると仮定する．各 \(x\in X\) に対して \(A=F(\{x\})\) とおく．任意の \(a\in A\) について仮定を \(y=a\) に用いると \(\max_{u\in A}e(a,u)=\HausdorffDistance{e}(A,\{a\})=B\) を得る．逆向きにも \(\HausdorffDistance{d}(F^{-1}(\{y\}),\{x\})=\HausdorffDistance{e}(\{y\},F(\{x\}))=B\) により同じ仮定が成り立つ．

もしも全ての \(s>0\) で \(\IsolationLayer{s}(X,d)=\EmptySet\) ならば，両空間とも孤立点を持たない．このとき \(E=X,\ L=Y,\ t=B/4\) とおく．\NamedRef{補題}{lem:law-packing-perfect} を因子数一の場合に両空間に適用し，得た二つの \(\eta\) より小さい \(\varepsilon>0\) を取る．各 \(x\in E\) と任意の \(a\in F(\{x\})\) について
\[
 \BallPacking{\HD{e}}{t,\varepsilon}(F(\{x\}))\ge 2\BallPacking{\HD{e}}{t,\varepsilon}(\{a\})
 >\BallPacking{\HD{e}}{t,\varepsilon}(\{a\})
\]
となり，逆写像にも同じ比較が成り立つ．

次に，ある \(s>0\) で \(E=\IsolationLayer{s}(X,d)\ne\EmptySet\) とし，\(L=\IsolationLayer{s}(Y,e)\) とおく．\(E,L\) は非空有限である．\(\IsolationLayer{B}(X,d)=\IsolationLayer{B}(Y,e)=\EmptySet\) という仮定より，各 \(x\in E\) に対して \(0<d(x,v_x)<B\) となる \(v_x\in X\) を，各 \(y\in L\) に対して \(0<e(y,w_y)<B\) となる \(w_y\in Y\) を選べる．これら有限個の距離の最大値より大きい \(t<B\) を取る．各 \(x\in E\) に対して \(A=F(\{x\})\subseteq L\) は有限である．全ての \(a\in A\) について \(\max_{u\in A}e(a,u)=B>t\) であり，\(t\) の選び方により \(\yoopenball{a}{t}{e}\ne\{a\}\) である．従って \NamedRef{補題}{lem:law-packing-finite} を，\(x\in E\) に対する \(F(\{x\})\) と \(y\in L\) に対する \(F^{-1}(\{y\})\) に用いることができる．有限個の \(\eta\) より小さい \(\varepsilon>0\) はこれらの全てに使える．

いずれの場合も，両側で同じ \(t,\varepsilon\) を用いた．\(F\) は閉 \(t\) 球を等長に写すので，各 \(x\in E\) に対して，ある \(a\in F(\{x\})\subseteq L\) が
\[
 \BallPacking{\HD{d}}{t,\varepsilon}(\{x\})
 =\BallPacking{\HD{e}}{t,\varepsilon}(F(\{x\}))
 >\BallPacking{\HD{e}}{t,\varepsilon}(\{a\})
\]
を満たす．\(F^{-1}\) により，各 \(y\in L\) に対しても \(E\) のある点での値がそれより小さい．これは，両側の単点集合での値を合わせた非空な正整数の集合が最小元を持つことに反する．従って \(\IsolationLayer{B}(X,d),\IsolationLayer{B}(Y,e)\) はともに非空である．
\end{proof}
\section{連鎖成分の積表示と冪空間の直積分解}\label{sec:law-deletion}
正の数 \(b\) に対し，歩幅 \(b\) 未満で結べる点の集合を考える．冪空間では，この集合が単点集合を含むかどうかを，その像の直径から判定できる．また，二つ以上の基礎の成分に出会う集合をまとめると，いくつかの冪空間の積が現れる．

\subsection{連鎖成分と単点集合}
非空コンパクト距離空間 \(\MetricSpace{Z}{h}\) に対し，隣り合う二点の距離が \(b\) 未満である有限列で結べる二点を同値とする．その同値類を\emph{歩幅 \(b\) 未満の連鎖成分}といい，類の全体を \(\ChainParts{<b}(Z)\) と書く．同様に，隣り合う二点の距離を \(b\) 以下として \(\ChainParts{\le b}(Z)\) を定める．各成分は開かつ閉であり，コンパクト性から成分は有限個である．冪空間の連鎖成分のうち，単点集合を含むものを\emph{単点成分}と呼ぶ．

\NamedRef{補題}{cit:tuple-bandt}により，正の距離だけ離れた二つの部分の両方に交わる集合どうしでは，Hausdorff 距離がその分離距離より小さいとき，各部分での Hausdorff 距離の最大値を取ればよい．

\begin{lemma}\label{lem:law-chain-product}
\(\mathcal D\) を \(\ChainParts{<b}(Z)\) の空でない部分族とする．
\[
 \mathscr A(\mathcal D)=
 \{A\in\K(Z)\mid \{C\in\ChainParts{<b}(Z)\mid C\cap A\ne\EmptySet\}=\mathcal D\}
\]
とおくと，これらの集合がちょうど \(\K(Z)\) の歩幅 \(b\) 未満の連鎖成分である．また
\begin{equation}\label{eq:law-chain-product}
 \MetricSpace{\mathscr A(\mathcal D)}{\HD{h}\wedge b}
 \ \to\ \prod_{C\in\mathcal D}\Kmetric{C}{h\wedge b},
 \qquad A\longmapsto(A\cap C)_{C\in\mathcal D}
\end{equation}
は等長同型写像である．歩幅 \(b\) 以下の連鎖成分についても同じ結論が成り立つ．
\end{lemma}
\begin{proof}
一歩で移り合う二集合は，最近点の存在により同じ基礎の成分に出会う．逆に各 \(C\) に代表点を選んでおく．\(A\) からその有限 \(b/2\)-ネットに移り，ネットの点を一つずつその属する成分の代表点まで動かす．各点を動かす間も他の点を固定し，反復を許した列の値集合を取れば，冪空間の各歩の距離は動かした点の距離以下である．最後は \(\mathcal D\) の各成分の代表点からなる集合になる．

\eqref{eq:law-chain-product} の逆写像は和集合を取る写像である．和集合どうしの距離は座標ごとの距離の最大値以下である．この距離が \(b\) 未満ならば，異なる成分間の距離は \(b\) 以上なので，\NamedRef{補題}{cit:tuple-bandt} を一成分と残りに順次適用して等号を得る．\(b\) 以上ならば両辺を \(b\) で切ると等しい．\NamedRef{補題}{lem:tuple-cut} によりこれは求める等長性である．歩幅 \(b\) 以下についても，一歩の移動の判定に弱い不等号を用いれば同じ証明ができる．
\end{proof}

従って基礎の成分数が \(l\) ならば，冪空間の成分数は \(2^l-1\) である．このうち単点成分は \(l\) 個であり，それぞれ一つの \(C\) に対する \(\K(C)\) である．特に両側の基礎の成分数は \(F\) の等長性により等しい．

\begin{proposition}\label{prop:law-chain-height}
\(x\in X\) とし，\(x\) の属する歩幅 \(b\) 未満の連鎖成分を \(C\) とする．このとき
\begin{equation}\label{eq:law-chain-height}
 F(\K(C))\text{ が単点成分である}
 \quad\Longleftrightarrow\quad \SingletonDiameter{F}(x)<b
\end{equation}
が成り立つ．歩幅 \(b\) 以下の場合は右辺が \(\SingletonDiameter{F}(x)\le b\) となる．
\end{proposition}
\begin{proof}
右辺を仮定すると \(F(\{x\})\) はその一点からなる集合と一歩で結べるので左辺を得る．逆に \(F(\K(C))=\K(D)\) とする．制限した等長同型写像
\[
 F_C\colon\Kmetric{C}{d}\to\Kmetric{D}{e}
\]
に \NamedRef{系}{cor:tuple-height} を用いる．もしも \(\SingletonDiameter{F}(x)=a\ge b\) ならば，一歩ごとに \eqref{eq:tuple-height} を両方向に使うと \(\SingletonDiameter{F_C}\) は \(C\) 上で定数 \(a\) となる．\NamedRef{系}{lem:tuple-ball} より全ての \(z\in C,\ y\in D\) について \(\HD{e}(F_C(\{z\}),\{y\})\ge a\) である．\(d,e\) を \(a\) で切ると，\NamedRef{補題}{lem:tuple-cut} により \(F_C\) は等長同型写像のままであり，今の距離は全て \(a\) となる．\NamedRef{定理}{lem:tuple-isolated} により \(C\) に他の全ての点から距離 \(a\) 以上離れた点がある．\(a>0\) なので \(D\) は二点以上を持ち，従って \(C\) も二点以上を持つ．これは \(C\) が歩幅 \(b\) 未満の一成分であることに反する．歩幅 \(b\) 以下の場合，逆向きでは \(a>b\) と仮定すればよい．
\end{proof}

\subsection{無限な冪空間と最大距離を入れた積}
\eqref{eq:law-chain-product} により，単点成分が単点成分に移らない場合には，一つの冪空間が有限個の冪空間の積と等長になる．基礎が無限集合ならば，この積のうち二点以上を持つ因子は一つに限られる．これを示すため，まずコンパクト性の帰結を記しておく．

\begin{lemma}\label{lem:law-compact-embedding}
非空コンパクト距離空間 \(\MetricSpace{Z}{h}\) の等長自己埋め込みは全射である．
\end{lemma}
\begin{proof}
等長自己埋め込み \(g\) の像の外に \(z\) があれば，\(a=h(z,g(Z))>0\) である．\(0\le i<j\) に対して \(h(g^i(z),g^j(z))=h(z,g^{j-i}(z))\ge a\) となり，全有界性に反する．
\end{proof}

従って二つのコンパクト距離空間が互いに等長に埋め込めれば，それらは等長同型である．また非空コンパクト距離空間の有限積から二点以上を持つ因子を一つでも除けば，残った積はもとの積と等長同型にならない．除いた座標を固定する等長埋め込みが全射でないからである．

\begin{theorem}\label{thm:law-indecomposable}
\(\MetricSpace{C}{d}\) を無限コンパクト距離空間とし，\(\MetricSpace{D_i}{e_i}\)（\(0\le i<s\)）をそれぞれ二点以上を持つコンパクト距離空間とする．もしも \(s\ge2\) ならば，\(\Kmetric{C}{d}\) と \(\prod_{i<s}\Kmetric{D_i}{e_i}\) の間に等長同型写像は存在しない．
\end{theorem}
\begin{proof}
等長同型写像があると仮定する．任意に \(b>0\) を取り，歩幅 \(b\) 未満の連鎖成分を考える．\(C,D_i\) の成分数を \(l,l_i\) とし，\(m=2^l-1,\ m_i=2^{l_i}-1\) とおく．積の成分は各座標の成分の積である．実際，各座標への射影は距離を増やさず，逆に各座標を順に動かすことができる．従って \NamedRef{補題}{lem:law-chain-product} より
\[
 m=\prod_{i<s}m_i
\]
である．以下，成分の距離を \(b\) で切る．等長同型写像は切断した成分も重複度を含めて対応させる．

\(C\) の全成分の冪空間を一度ずつ掛けた積を \(A\) とし，\(D_i\) についての同じ積を \(B_i\) とする．\eqref{eq:law-chain-product} より，左側のどの成分も \(A\) に等長に埋め込め，\(A\) 自身も一成分である．右側では \(\prod_{i<s}B_i\) が同じ性質を持つ．従って \NamedRef{補題}{lem:law-compact-embedding} により
\begin{equation}\label{eq:law-max-component}
 A\cong\prod_{i<s}B_i
\end{equation}
となる．ここで \(\cong\) は等長同型であることを表す．

\(C\) は無限集合なので，少なくとも一つの成分は二点以上を持つ．\(C\) の一点成分が \(z\) 個ならば，\(A\) と等長同型になる冪空間の成分は \(2^z\) 個ある．実際，二点以上の全成分を選ぶことが必要で，一点成分は自由に選べる．もしも \(D_i\) の一つが有限ならば，\(b\) を十分小さくしてその全成分を一点にできる．このとき右側で \(\prod_{i<s}B_i\) と等長同型な成分の個数は \(2^{\Card(D_i)}-1\) の倍数である．この数は \(1\) より大きい奇数なので \(2^z\) と等しくなり得ない．従って全ての \(D_i\) が無限で，どの \(b>0\) でも全ての \(B_i\) は二点以上を持つ．

再び任意の \(b>0\) を取る．両側で冪空間の全成分を重複も含めて掛ける．一つの基礎の成分は \(l\) 個の成分の非空部分族のうち \(2^{l-1}\) 個に現れる．右側の第 \(i\) 座標では他の座標の選び方が \(m/m_i\) 通りあるので
\[
 A^{(m+1)/2}\cong
 \prod_{i<s} B_i^{\,m(m_i+1)/(2m_i)}
\]
を得る．右辺の各指数と \((m+1)/2\) との差は \((m/m_i-1)/2\) である．もしも \(m>1\) ならば，この差は全て非負で，\(s\ge2\) より少なくとも一つは正である．これは \eqref{eq:law-max-component} と \NamedRef{補題}{lem:law-compact-embedding} に反する．

よって任意の \(b>0\) で \(m=m_i=1\) である．従って \(C,D_i\) は全て連結である．実際，二つの非空閉集合に分離できれば両者の間の距離は正となる．\NamedRef{命題}{prop:law-connected-tuples} から単点集合の組を対応させることにより，\(\MetricSpace{C}{d}\cong\prod_{i<s}\MetricSpace{D_i}{e_i}\) を得る．一方，
\[
 \prod_{i<s}\K(D_i)\to\K\left(\prod_{i<s}D_i\right),
 \qquad (A_i)_{i<s}\longmapsto\prod_{i<s}A_i
\]
は等長埋め込みである．各座標への射影で一方の不等式を得て，各座標で最近点を取ることにより他方を得る．少なくとも二つの座標で異なる二点だけからなる集合は積でない．従ってこの埋め込みは全射でないが，仮定と今得た基礎の等長同型から始域と終域は等長同型である．これは \NamedRef{補題}{lem:law-compact-embedding} に反する．
\end{proof}
\section{単点集合を含む成分の交換と Haar 確率}\label{sec:law-prob}
\subsection{単点成分の対応と距離の切断}
以後，\(F\) の全ての印 \((E,L)\) について \(J(\K(E))=\K(L)\) を満たす等長同型写像 \(J\colon\Kmetric{X}{d}\to\Kmetric{Y}{e}\) の全体を \(\mathscr J\) と書く．\(J\) 自身の印はさらに多くてもよい．\(\SourceGroup,\TargetGroup\) には一様距離を入れる．コンパクト距離空間の等長自己同型群は Arzelà--Ascoli の定理と \NamedRef{補題}{lem:law-compact-embedding} によりコンパクトで，各部分冪空間を保つ条件は閉である．従って \(\SourceGroup,\TargetGroup\) はコンパクト群である．それぞれの正規化 Haar 確率を \(m_X,m_Y\) とする．\(F \SourceGroup F^{-1}=\TargetGroup\) であり，
\[
 \mathscr J=\{u^{-1}F\mid u\in \TargetGroup\}=\{Fg\mid g\in \SourceGroup\}
\]
である．確率空間 \((\TargetGroup,m_Y)\) 上の連続写像 \(u\mapsto u^{-1}F\) による像測度を \(\gamma\) とする．コンパクト群の Haar 確率は左右の移動と逆元を取る写像で不変なので，\(\gamma\) は \(\TargetGroup\) の左作用と \(\SourceGroup\) の右作用で不変である．

\(J\in\mathscr J\) に対して
\[
 \SingleError{x}(J)=\HD{e}(J(\{x\}),T_Y)=\SingletonDiameter{J}(x),\qquad
 \MaxError(J)=\max_{x\in X}\SingleError{x}(J)
\]
とおく．第一式には \NamedRef{系}{lem:tuple-ball} を用いた．\((x,J)\mapsto\SingleError{x}(J)\) は連続であり，\(X\) はコンパクトなので \(\MaxError\) も連続である．\(b>0\) に対して
\[
 \MatchEvent{\le b}=\{J\in\mathscr J\mid\MaxError(J)\le b\},\qquad
 \MatchEvent{<b}=\{J\in\mathscr J\mid\MaxError(J)< b\}
\]
と書く．\NamedRef{命題}{prop:law-chain-height} と単点成分数の一致により，\(\MatchEvent{\le b}\) は歩幅 \(b\) 以下で単点成分の族をちょうど対応させる写像の全体である．\(\MatchEvent{<b}\) についても歩幅 \(b\) 未満で同じことが成り立つ．特にどちらの条件も逆写像で保たれる．

\(\ChainParts{<b}(X)\ne\ChainParts{\le b}(X)\) となる \(b>0\) の全体を \(\JumpLevels\) とする．これは \(X\) を \(Y\) に替えても同じである．実際，各分割の成分数は両側で等しく，歩幅 \(b\) 未満の分割は歩幅 \(b\) 以下の分割の細分である．各 \(r>0\) に対し，\(r\) より大きい \(\JumpLevels\) の元は有限個である．それらは \(\ChainParts{\le r}(X)\) の相異なる二成分の間の最短距離に限られるからである．また \NamedRef{命題}{prop:law-chain-height} より，全ての \(J,x\) について
\begin{equation}\label{eq:law-jump-values}
 \SingleError{x}(J)\in\JumpLevels\cup\{0\}
\end{equation}
が成り立つ．実際，分割が変わらなければ \(\SingleError{x}(J)\le b\) と \(\SingleError{x}(J)<b\) は同値である．

\subsection{大きい距離が一致する点の類}
\(b>0\) を一つ固定する．\(X\) の二点 \(x,z\) が
\begin{equation}\label{eq:law-row-relation}
 \max\{b,d(x,w)\}=\max\{b,d(z,w)\}\qquad(w\in X)
\end{equation}
を満たすとき \(x\sim_b z\) と書く．これは全ての \(t>b\) について二点を中心とする閉 \(t\) 球が等しいことと同値である．各同値類 \(P\) は閉であり，\(w=x\) とすれば直径は \(b\) 以下である．\(Y\) と両冪空間でも同じ同値関係を考える．

\begin{lemma}\label{lem:law-row-class}
\(x\in X\) の属する \(\sim_b\) の類を \(P\) とする．\(\K(X)\) で \(\{x\}\) の属する \(\sim_b\) の類は \(\K(P)\) である．
\end{lemma}
\begin{proof}
\(A\in\K(X)\) と \(t>b\) に対し，\(\mathscr V=\yoclosedball{A}{t}{\HD{d}}\) とおく．
\[
 \{z\mid \{z\}\in\mathscr V\}=\bigcap_{a\in A}\yoclosedball{a}{t}{d},
 \qquad
 \bigcup_{H\in\mathscr V}H=\bigcup_{a\in A}\yoclosedball{a}{t}{d}
\]
となる．後者の右辺から左辺への包含は，右辺の点を \(A\) に加えればよい．\(A\sim_b\{x\}\) ならば，左辺は二つとも \(\yoclosedball{x}{t}{d}\) に等しい．従って各 \(a\in A\) で \(\yoclosedball{a}{t}{d}=\yoclosedball{x}{t}{d}\) となり，\(t>b\) は任意なので \(A\subseteq P\) を得る．逆に \(A\subseteq P\) ならば，任意の \(t>b\) について \(\mathscr V=\K(\yoclosedball{x}{t}{d})\) が Hausdorff 距離の定義から従う．
\end{proof}

\(J\in\MatchEvent{\le b}\) とする．任意の \(x\in X,\ a\in J(\{x\})\) について，\NamedRef{命題}{lem:tuple-ballmark} より
\[
 \yoclosedball{J(\{x\})}{t}{\HD{e}}
   =J(\K(\yoclosedball{x}{t}{d}))
   =\K(\yoclosedball{a}{t}{e})\qquad(t>b)
\]
である．従って \(J(\{x\})\sim_b\{a\}\) である．等長同型写像 \(J\) は同値類を同値類に移し，逆写像にも同じ議論ができる．\NamedRef{補題}{lem:law-row-class} によって，\(X\) と \(Y\) の \(\sim_b\) の類の間に
\begin{equation}\label{eq:law-row-bijection}
 P\longmapsto Q,\qquad J(\K(P))=\K(Q)
\end{equation}
を満たす全単射が定まる．

\begin{lemma}\label{lem:law-crossing}
\(J\in\MatchEvent{\le b},\ C\in\ChainParts{<b}(X)\) とする．もしも \(C\) が二つ以上の \(\sim_b\) の類に出会うならば，\(J(\K(C))\) は歩幅 \(b\) 未満の単点成分である．
\end{lemma}
\begin{proof}
背理法で示す．\(J(\K(C))\) が \(\ChainParts{<b}(Y)\) のうち \(D_0,\ldots,D_{s-1}\) にちょうど出会う集合の全体であり，\(s\ge2\) と仮定する．\(C\) に出会う類 \(P\) ごとに，\eqref{eq:law-row-bijection} の相手を \(Q\) とする．\(x\in C\cap P\) を取ると \(J(\{x\})\subseteq Q\) は各 \(D_i\) と交わる．従って各 \(D_i\) は少なくとも二点を持つ．\eqref{eq:law-chain-product} より
\[
 \Kmetric{C}{d\wedge b}\cong
 \prod_{i<s}\Kmetric{D_i}{e\wedge b}
\]
となるので，\(C\) が無限ならば \NamedRef{定理}{thm:law-indecomposable} に反する．

\(C\) が有限ならば全ての \(D_i\) も有限である．\(C\) と交わる類を \(P_0,\ldots,P_{l-1}\)，対応する類を \(Q_0,\ldots,Q_{l-1}\) と書き，
\[
 n_j=\Card(C\cap P_j),\qquad z_{ij}=2^{\Card(D_i\cap Q_j)}-1
\]
とおく．全ての \(z_{ij}\) は正である．\(J\) によって \(\K(C)\cap\K(P_j)\) が \(J(\K(C))\cap\K(Q_j)\) に移ることから，\(2^{n_j}-1=\prod_{i<s}z_{ij}\) を得る．一方，
\[
 \begin{aligned}
  2^{\Card(C)}-1
   &=\prod_{i<s}(2^{\Card(D_i)}-1)\\
   &\ge\prod_{i<s}\left(\prod_{j<l}(1+z_{ij})-1\right)\\
   &>\prod_{j<l}\left(1+\prod_{i<s}z_{ij}\right)-1
    =2^{\Card(C)}-1
 \end{aligned}
\]
となる．実際，二行目を展開すると，各 \(i\) について列の添字の空でない部分集合を選ぶ．そのうち全ての \(i\) で同じ部分集合を選んだ項の和が三行目である．\(s,l\ge2\) より他にも正の項があり，矛盾を得る．
\end{proof}

\subsection{部分積の個数から因子の個数を求める}
一つの \(\K(P)\) に全体が含まれる成分のうち，どれが単点成分に移るかには選択の余地がある．その個数を求めるとき，成分と各印との共通部分も記録する．

非空コンパクト距離空間 \(\MetricSpace{Z}{h}\) と，空集合を許す閉部分集合の族 \((Z_\lambda)_{\lambda\in I}\) を考える．各添字の閉集合を対応する閉集合へ移す等長同型写像でこれらの組を同一視したものを\emph{印付き等長型}という．積には各 \(\lambda\) でその添字の閉集合の積を付ける．

\begin{lemma}\label{lem:law-factor-count}
同じ添字集合 \(I\) の閉集合族を備えた非空コンパクト距離空間を有限個取る．空でない部分族の積の印付き等長型を重複度を含めて知れば，もとの因子の印付き等長型とその個数が定まる．
\end{lemma}
\begin{proof}
二つの有限族で積の印付き等長型が重複度を含めて一致すると仮定する．一点の積は一点の因子だけからなる．\(I_0\subseteq I\) に属する全ての添字の閉集合が非空である一点の因子が \(j\) 個ならば，同じ条件の一点の積は \(2^j-1\) 個である．従って \(j\) が両側で等しい．二つの族に現れる一点の型は有限個なので，相異なる二つの型を区別する添字を各対から一つずつ選べる．その有限個の添字について包除原理を用いれば，一点の各型の因子数が一致する．

個数の分かった因子だけで作れる部分積の個数を，型ごとに両側から引く．未決定の因子が残れば，両側を合わせ，閉集合族を忘れた等長型のうち等長埋め込みに関して極小なものを選ぶ．\NamedRef{補題}{lem:law-compact-embedding} によりこれは半順序である．その等長型を持つ未決定の因子の中で，閉集合が非空である添字の集合 \(I_1\) が包含に関して極大となる因子を一つ取り，その印付き等長型を \(\tau\) とする．

残った部分積で型 \(\tau\) を持つものを考える．その未決定の因子は積に等長に埋め込めるので，極小性により閉集合族を忘れれば積と等長同型である．従って \NamedRef{補題}{lem:law-compact-embedding} より他の因子は全て一点である．この未決定の因子の非空の添字集合は \(I_1\) を含み，極大性より \(I_1\) に等しい．一点の因子はいずれも \(I_1\) の全ての添字で閉集合が非空なので，積を未決定の因子に射影すれば印付き等長型も保たれる．逆に型 \(\tau\) の因子にはこれらの一点の因子を自由に加えられる．従って残った型 \(\tau\) の積の個数は
\[
 (\text{型 \(\tau\) の未決定の因子数})\,2^j
\]
である．ここで \(j\) は上で \(I_0=I_1\) としたときの個数である．この式から型 \(\tau\) の因子数の一致が従う．以上を繰り返せば全ての型を尽くす．
\end{proof}

\subsection{一つの歩幅における成分の交換}
\(b\in\JumpLevels\) とする．\(X\) の \(\sim_b\) の類 \(P\) ごとに，\(\K(P)\) に全体が含まれる \(\K(X)\) の歩幅 \(b\) 未満の連鎖成分 \(\mathscr A\) を集める．\(\mathscr A\) にはもとの Hausdorff 距離と，全ての \(F\) の印 \((E,L)\) で添字付けた閉集合 \(\mathscr A\cap\K(E)\) を付ける．\(Y\) 側には \(\K(L)\) との共通部分を付ける．
\[
 a=(b,P,\tau)
\]
に対し，集めた成分のうち印付き等長型が \(\tau\) であるものの族を \(\mathscr A_a\)，その中の単点成分の族を \(\mathscr T_a\) とし，
\[
 M_a=\Card(\mathscr A_a),\qquad k_a=\Card(\mathscr T_a)
\]
とおく．以後，\(M_a>0\) となる \(a\) だけを考える．\(b\) を固定すると，成分の数が有限なのでこのような \(a\) も有限個である．

\begin{proposition}\label{prop:law-exchange-count}
\(J\in\MatchEvent{\le b}\) とする．\eqref{eq:law-row-bijection} で対応する \(P,Q\) について，\(a=(b,P,\tau)\) の二つの個数 \(M_a,k_a\) は，\(Y\) 側で \((b,Q,\tau)\) について定めた個数に等しい．
\end{proposition}
\begin{proof}
\(J\) が各成分と各印との共通部分を保つので，\(M_a\) は一致する．\(\K(P)\) に含まれる成分は，\(P\) に全体が含まれる \(C\in\ChainParts{<b}(X)\) の空でない部分族 \(\mathcal D\) ごとに \(\mathscr A(\mathcal D)\) を取ったものである．実際，\(\mathcal D\) に属するどの成分のどの一点も，\(\mathscr A(\mathcal D)\) のある元に含まれる．\(P\) の直径は \(b\) 以下なので，\eqref{eq:law-chain-product} の距離の切断は不要である．この写像は
\[
 \mathscr A(\mathcal D)\cap\K(E)
 \ \to\ \prod_{C\in\mathcal D}\K(C\cap E)
\]
を与え，右辺の全体に移す．従って比較しているのは，全ての単点成分にそれぞれの閉集合族を付けたときの，空でない部分積の印付き等長型である．\NamedRef{補題}{lem:law-factor-count} から \(k_a\) の一致を得る．
\end{proof}

\(\mathscr T\) を歩幅 \(b\) 未満の出発側の単点成分全体とし，\(J\in\MatchEvent{\le b}\) に対して
\[
 \mathscr S(J)=\{\mathscr A\in\ChainParts{<b}(\K(X))\mid
                     J(\mathscr A)\text{ は単点成分である}\}
\]
とおく．\(\mathscr A_a\) のどれにも入らない成分では，\(\mathscr S(J)\) への所属と \(\mathscr T\) への所属は一致する．実際，\eqref{eq:law-row-bijection} により，どの \(\K(P)\) にも含まれないという条件は両側で対応する．そこで \NamedRef{補題}{lem:law-crossing} を \(J\) と \(J^{-1}\) に用いればよい．一方，\(\mathscr A_a\) 内では \NamedRef{命題}{prop:law-exchange-count} によりちょうど \(k_a\) 個が \(\mathscr S(J)\) に入る．

\begin{lemma}\label{lem:law-haar-exchange}
\(\mathscr T\) のうち各 \(\mathscr T_a\) を \(\mathscr A_a\) の任意の \(k_a\) 元部分集合に置き換えて得る族を \(S\) とする．ある \(v_S\in \SourceGroup\) が存在し，\(\mathscr T\cap S\) に属する各成分の各点を固定し，
\begin{equation}\label{eq:law-haar-exchange}
 \{J\in\MatchEvent{\le b}\mid\mathscr S(J)=S\}\to\MatchEvent{<b},
 \qquad J\longmapsto Jv_S
\end{equation}
は \(\gamma\) を保つ全単射となる．
\end{lemma}
\begin{proof}
各 \(a\) で，\(\mathscr T_a\setminus S\) と \((S\cap\mathscr A_a)\setminus\mathscr T_a\) の元を一対ずつ組み合わせる．各対の間に印付き等長型を実現する写像を取り，それとその逆写像で二成分を交換する．他の点では恒等写像とし，全体を \(v_S\) とする．同一成分内では等長である．異なる成分の二点間の距離は交換の前後とも \(b\) 以上である．動かした点は \(\K(P)\) 内で動き，\NamedRef{補題}{lem:law-row-class} により任意の点までの距離を下から \(b\) で切った値は変わらない．これを二点に順に用いると
\[
 \HD{d}(v_S(A),v_S(H))=\HD{d}(A,H)
 \qquad(A,H\text{ は異なる成分の元})
\]
となる．各印との共通部分を保つので \(v_S\in \SourceGroup\) である．

\(v_S\) の各点の移動距離は \(b\) 以下なので，歩幅 \(b\) 以下の各成分は集合として保たれる．従って \(\MatchEvent{\le b}\) は右からの \(v_S\) の合成で不変である．しかも \(v_S(\mathscr T)=S\) であり，\(\mathscr S(Jv_S)=v_S^{-1}(\mathscr S(J))\) である．\(\mathscr S(Jv_S)=\mathscr T\) と \(Jv_S\in\MatchEvent{<b}\) は同値なので，\eqref{eq:law-haar-exchange} の逆写像は \(H\mapsto Hv_S^{-1}\) である．各集合は有限開閉分割の対応で定まり，開かつ閉である．\(\gamma\) の右不変性から結論を得る．
\end{proof}

\subsection{点ごとに許す誤差を変えたときの確率}
\(q,n\in\Nzero,\ q\le n\) について \((n)_q=\prod_{0\le i<q}(n-i)\) と書く．空積は \(1\) とする．

\begin{theorem}\label{thm:law-haar-flags}
正整数 \(m\) と \(x_i\in X,\ r_i>0\)（\(0\le i<m\)）を取る．\(a=(b,P,\tau)\) に対して
\[
 q_a=\Card\{\mathscr A\in\mathscr T_a\mid
           \text{ある \(i<m\) で } r_i<b,\ \{x_i\}\in\mathscr A\}
\]
とおく．このとき
\begin{equation}\label{eq:law-haar-flags}
 \gamma\{J\mid\SingleError{x_i}(J)\le r_i\ (0\le i<m)\}
   =\prod_a\frac{(k_a)_{q_a}}{(M_a)_{q_a}}
\end{equation}
が成り立つ．右辺で \(1\) と異なる因子は有限個である．
\end{theorem}
\begin{proof}
\(r=\min_{i<m}r_i\) より大きい \(\JumpLevels\) の元だけを大きい順に考える．そのような元がなければ，\eqref{eq:law-jump-values} より両辺は \(1\) である．最大の元 \(b\) では \(\MatchEvent{\le b}=\mathscr J\) であり，相続く二元 \(b>c\) について \(\MatchEvent{<b}=\MatchEvent{\le c}\) である．

\(\gamma(\MatchEvent{\le b})>0\) とする．\NamedRef{補題}{lem:law-haar-exchange} の各 \(S\) に対する \eqref{eq:law-haar-exchange} の始域は，\(\MatchEvent{\le b}\) を分割し，いずれも測度が \(\gamma(\MatchEvent{<b})\) に等しい．従って
\begin{equation}\label{eq:law-haar-level}
 \frac{\gamma(\MatchEvent{<b})}{\gamma(\MatchEvent{\le b})}
   =\prod_{a=(b,P,\tau)}\binom{M_a}{k_a}^{-1}>0
\end{equation}
となる．これで次の歩幅でも条件付き確率を取れる．また，\(\MatchEvent{\le b}\) の下で \(J\mapsto\mathscr S(J)\) による像測度は，各 \(\mathscr A_a\) の \(k_a\) 元部分集合を一様に取る確率の積である．

この段で \(r_i\ge b\) の条件は既に満たされている．\(r_i<b\) ならば，\NamedRef{命題}{prop:law-chain-height} より \(\{x_i\}\) の入る単点成分が \(S\) に属することが必要である．一つの \(\mathscr A_a\) で指定した \(q_a\) 個が全て選ばれる確率は
\[
 \binom{M_a-q_a}{k_a-q_a}\bigg/\binom{M_a}{k_a}
    =\frac{(k_a)_{q_a}}{(M_a)_{q_a}}
\]
である．同じ成分を指定する点がいくつあっても一度しか数えない．

これらの指定を満たす \(S\) を固定する．\(r_i<b\) である各 \(i\) の成分は \(\mathscr T\cap S\) に入るので \(Jv_S(\{x_i\})=J(\{x_i\})\) である．一方，\eqref{eq:law-haar-exchange} は始域に制限して正規化した \(\gamma\) を，\(\MatchEvent{<b}\) に制限して正規化した \(\gamma\) に移す．従って残った条件の確率は \(S\) によらず，次の歩幅での条件付き確率に等しい．最後の歩幅の後では \(\MaxError\le r\) である．各段の因子を掛けると \eqref{eq:law-haar-flags} を得る．
\end{proof}

\begin{corollary}\label{cor:law-haar-all}
\(r>0\) とし，歩幅 \(r\) 以下の \(Y\) の連鎖成分の個数を \(l(r)\)，\(\K(Y)\) の単点成分の族を \(\mathscr T_r(Y)\) とする．族全体の軌道の大きさを
\[
 N(r)=\Card\{u(\mathscr T_r(Y))\mid u\in \TargetGroup\}
\]
とおけば
\begin{equation}\label{eq:law-all-haar}
 \gamma(\MatchEvent{\le r})=\prod_{a=(b,P,\tau),\,b>r}\binom{M_a}{k_a}^{-1}
 =\frac{1}{N(r)}\ge \binom{2^{l(r)}-1}{l(r)}^{-1}
\end{equation}
が成り立つ．
\end{corollary}
\begin{proof}
\eqref{eq:law-haar-level} を \(b>r\) の全ての段について掛ければ第一の等号を得る．特にこの集合は空でない．\(J=u^{-1}F\) について \(J\in\MatchEvent{\le r}\) と \(u(\mathscr T_r(Y))=F(\mathscr T_r(X))\) は同値である．軌道上の各値を取る \(u\) の集合は固定部分群の左剰余類なので，それらの Haar 確率は全て等しい．最後の不等式は，\(2^{l(r)}-1\) 個の成分から \(l(r)\) 個を選ぶ方法の数による．
\end{proof}
\section{全ての印の保存と Haar 積分の評価}\label{sec:law-nets}
\subsection{全ての印を保つ等長同型写像}
\NamedRef{系}{cor:law-haar-all} から一つの写像による全単点の対応が従う．ここで取る極限では基礎空間上の点列を選ぶ必要がない．

\begin{corollary}\label{cor:law-geometric}
任意の等長同型写像 \(F\colon\Kmetric{X}{d}\to\Kmetric{Y}{e}\) に対して，ある等長同型写像 \(f\colon\MetricSpace{X}{d}\to\MetricSpace{Y}{e}\) が全ての \(F\) の印 \((E,L)\) について \(f(E)=L\) を満たす．
\end{corollary}
\begin{proof}
\(\mathscr J\) はコンパクトである．\eqref{eq:law-all-haar} より \(\MatchEvent{\le 2^{-n}}\)（\(n\in\Nzero\)）は非空閉集合の減少列なので
\[
 J\in\bigcap_{n\in\Nzero}\MatchEvent{\le 2^{-n}}
\]
を取れる．\(\MaxError(J)=0\) であり，逆写像にも同じ評価が成り立つので \(J(T_X)=T_Y\) である．従って \(J(\{x\})=\{f(x)\}\) により全単射 \(f\colon X\to Y\) が定まり，
\[
 e(f(x),f(z))=\HD{e}(J(\{x\}),J(\{z\}))=d(x,z)
\]
が成り立つ．各印に対し \(J(\K(E))=\K(L)\) であるから \(x\in E\) と \(f(x)\in L\) は同値である．よって \(f(E)=L\) を得る．
\end{proof}

ここで得た \(J\) は，単点集合以外では \(A\mapsto f(A)\) と異なってもよい．例えば三点等距離空間の冪空間で単点集合を全て固定し，二つの二点集合だけを交換する等長同型写像がある．第\ref{sec:law-lift}節では \(f\) から改めて冪空間の写像を作る．

\begin{corollary}[有限点列の同時配置]\label{cor:law-finite-exact}
任意の正整数 \(m\) と \(x_0,\ldots,x_{m-1}\in X\) に対し，\(y_0,\ldots,y_{m-1}\in Y\) を
\[
 e(y_i,y_j)=d(x_i,x_j),\qquad
 x_i\in E\ \Longleftrightarrow\ y_i\in L
 \quad\text{（全ての印 \((E,L)\)）}
\]
となるように選べる．
\end{corollary}
\begin{proof}
\NamedRef{系}{cor:law-geometric} の \(f\) により全ての \(i<m\) で \(y_i=f(x_i)\) とすればよい．
\end{proof}

\begin{proposition}[印における有限ネットの同時選択]\label{prop:law-nets}
任意の有限個の印 \((E_a,L_a)\)（\(0\le a<k,\ k\ge1\)）と \(r>0\) に対して，各 \(E_a,L_a\) に有限 \(r\)-ネット \(P_a,D_a\) を選び，和集合の間の等長同型写像 \(p\colon\bigcup_{a<k}P_a\to\bigcup_{a<k}D_a\) で，全ての \(a\) で \(p(P_a)=D_a\) を満たすものを取れる．
\end{proposition}
\begin{proof}
コンパクト性から \(P_a\) を取り，\NamedRef{系}{cor:law-geometric} の同じ \(f\) で \(D_a=f(P_a)\) とすれば，\(D_a\) は \(f(E_a)=L_a\) の有限 \(r\)-ネットである．\(p\) は \(f\) の制限とすればよい．
\end{proof}

\subsection{定理\ref*{thm:law-moment}の証明（有限個の条件と積分の比較）}\label{subsec:law-moment-proof}
\(\xi\in\Prob(X)\) と \(t>0\) を固定する．\(\mathscr J\) 上で
\[
 Z_t(J)=\int_X\exp(-t\SingleError{x}(J))\dd\xi(x),\qquad
 P_{m,t}=\int_{\mathscr J}Z_t(J)^m\dd\gamma(J)
\]
とおく．\(Z_t\) は正の連続函数で \(1\) 以下である．\(P_{0,t}=1\) とする．正整数 \(m\) に対し，積確率空間 \((X^m,\xi^{\otimes m})\) の各座標 \(x_i\) は独立であり，\((\mathscr J,\gamma)\) から取る \(J\) は全座標に共通である．これらの積空間で積分すると
\[
 P_{m,t}=\int_{X^m}\int_{\mathscr J}
      \exp\left(-t\sum_{i<m}\SingleError{x_i}(J)\right)
      \dd\gamma(J)\dd\xi^{\otimes m}(x)
\]
となる．\eqref{eq:law-all-haar} の集合に積分を限れば，各 \(r>0\) で
\begin{equation}\label{eq:law-haar-basic}
 P_{m,t}\ge\frac{\exp(-mtr)}{N(r)}
 \ge\frac{\exp(-mtr)}{\binom{2^{l(r)}-1}{l(r)}}
\end{equation}
を得る．従って \(t\) を固定すれば，\(m\) 乗根を取り \(m\to\infty\) とした後 \(r\downarrow0\) とすることにより \(P_{m,t}^{1/m}\to1\) が従う．

\(X\) の一部分に大きい質量があるときは，その部分のみに条件を課すこともできる．\(S=X\times(0,\infty)\) 上に確率測度 \(\lambda(\dd x,\dd s)=\xi(\dd x)t\exp(-ts)\dd s\) を入れ，\(z=(x,s)\in S\) に対して
\[
 \TestEvent{z}=\{J\in\mathscr J\mid\SingleError{x}(J)\le s\}
\]
とおく．\((J,z)\mapsto\ind_{\TestEvent{z}}(J)\) は Borel 可測であり，
\[
 Z_t(J)=\int_S\ind_{\TestEvent{z}}(J)\dd\lambda(z)
\]
である．従って \NamedRef{定理}{thm:law-haar-flags} と Tonelli の定理により
\begin{equation}\label{eq:law-moment-identity}
 P_{m,t}=\int_{S^m}\gamma\left(\bigcap_{i<m}\TestEvent{z_i}\right)
           \dd\lambda^{\otimes m}(z)
        =\int_{S^m}\prod_a\frac{(k_a)_{q_a}}{(M_a)_{q_a}}\dd\lambda^{\otimes m}(z)
\end{equation}
となる．ここで \(q_a\) には \(z_i=(x_i,s_i)\) の \(s_i\) を許容誤差として用いる．

\(0\le j<m\) と \(z_0,\ldots,z_{j-1}\in S\) に対し \(E=\bigcap_{i<j}\TestEvent{z_i}\) とおく．\(j=0\) ならば \(E=\mathscr J\) とする．全てのこのような \(E\) について \(\gamma(E)>0\) である．次の量を用いると，条件に一点だけ加えたときの確率から積分の上下を評価できる．
\begin{equation}\label{eq:law-moment-test}
 \begin{aligned}
 B_{m,t}
  &=\sup_E\gamma(E)^{1/m-1}\int_E Z_t\dd\gamma\\
  &=\sup_E\gamma(E)^{1/m-1}\int_S\gamma(E\cap\TestEvent{z})\dd\lambda(z)
 \end{aligned}
\end{equation}
と定める．

\begin{proof}[定理\ref{thm:law-moment}の証明]
各 \(E\) 上で \(\gamma\) を正規化し，Jensen の不等式を用いると
\[
 P_{m,t}\ge\int_E Z_t^m\dd\gamma
 \ge\gamma(E)\left(\frac{1}{\gamma(E)}\int_E Z_t\dd\gamma\right)^m
\]
であり，下界を得る．\(m=1\) では \(E=\mathscr J\) により等号が成り立つ．以下 \(m>1\) とする．

\(0\le j<m\) について，\((S^j,\lambda^{\otimes j})\) の独立な座標 \(z_i\) から上の \(E\) を作る．\(j=0\) では一点確率空間を用いる．\eqref{eq:law-moment-identity} と同様にして
\[
 P_{j,t}=\int_{S^j}\gamma(E)\dd\lambda^{\otimes j},\qquad
 P_{j+1,t}=\int_{S^j}\left(\int_E Z_t\dd\gamma\right)\dd\lambda^{\otimes j}
\]
となる．第二式に \eqref{eq:law-moment-test} と \(v\mapsto v^{1-1/m}\) の凹性を用いれば
\[
 P_{j+1,t}\le B_{m,t}\int_{S^j}\gamma(E)^{1-1/m}\dd\lambda^{\otimes j}
 \le B_{m,t}P_{j,t}^{1-1/m}
\]
を得る．\(P_{0,t}=1\) からこの不等式を \(m\) 回用いると
\[
 P_{m,t}\le B_{m,t}^{\sum_{j<m}(1-1/m)^j}
 =B_{m,t}^{\,m(1-(1-1/m)^m)}
\]
となり，上界が従う．
\end{proof}

\subsection{全ての正整数に共通の指数}
\(1-(1-1/m)^m\ge 1-\exp(-1)\) より，\NamedRef{定理}{thm:law-moment} の上界には \(m\) に依存しない指数 \(1-\exp(-1)\) が使える．その最良性を示す．

\begin{proposition}\label{prop:law-sharp-moment}
\(t>0\) を任意に固定する．全ての正整数 \(m\)，全ての有限超距離空間 \(\MetricSpace{X}{d}=\MetricSpace{Y}{e}\)，その冪空間の全ての等長自己同型写像 \(F\) および全ての全台確率測度 \(\xi\in\Prob(X)\) について
\[
 P_{m,t}^{1/m}\le B_{m,t}^{\alpha}
\]
が成り立つような実数 \(\alpha\) の最大値は \(1-\exp(-1)\) である．
\end{proposition}

\begin{proof}
整数 \(k\ge3\) に対し，\(m=k^2,\ q=1/(k+1)\) とし，
\[
 c=q^3/t,\qquad b=3\log(1/q)/t
\]
とおく．\(m\) 個の互いに素な有限集合 \(Z_i\)（\(0\le i<m\)）を取り，各 \(Z_i\) を \(k\) 個の六点集合と，二点，二点，三点からなる三つの集合に分割する．同じ部分の異なる二点の距離を \(c\)，同じ \(Z_i\) 内の異なる部分の間の距離を \(b\)，異なる \(Z_i\) の間の距離を \(2b\) とする．\(Z=\bigcup_{i<m}Z_i\) に，\(Z\) の各点から距離 \(3b\) の一点 \(o\) を加えると，\(0<c<b\) より有限超距離空間 \(\MetricSpace{X}{d}\) を得る．

各 \(\K(Z_i)\) 内で，六点集合の各冪空間と，残りの三つの部分だけに全て出会う集合の族とを取る．これらは歩幅 \(b\) 未満の相異なる \(k+1\) 個の連鎖成分で，全て辺長 \(c\) の等距離空間である．実際，
\[
 2^6-1=63=(2^2-1)(2^2-1)(2^3-1)
\]
であり，この点数になるのはこれらの成分に限る．これらを一巡するように成分間に全単射を取り，他の元は固定して \(g\colon\K(Z)\to\K(Z)\) を定める．同じ \(\K(Z_i)\) 内の異なる成分間の距離は \(b\) であり，\(\K(Z_i)\) とその外の元との距離は \(2b\) なので \(g\) は等長同型写像である．\(A\in\K(Z)\) に対して
\[
 F(\{o\})=\{o\},\qquad F(A)=A\cup\{o\},\qquad F(A\cup\{o\})=g(A)
\]
と定める．歩幅 \(3b\) 未満の三成分のうち一点の成分を固定し，他の二成分を等長に交換するので，\(F\) は \(\K(X)\) の等長自己同型写像である．

全ての印は \(o\in E=L\) かつ \(g(\K(E\cap Z))=\K(E\cap Z)\) を満たす対に限り，この条件は十分でもある．実際，\(o\notin E\) ならば \(F(\K(E))\) の元は全て \(o\) を含み，\(\{o\}\) 自身は含まれないので部分冪空間にならない．\(o\in E\) ならば \(o\) を含む像を比べて \(L=E\) が従い，残りの像を比べて \(g\) の条件を得る．

\eqref{eq:law-haar-flags} をこの空間に用いる．歩幅 \(3b\) では \(\K(Z)\) と各元に \(o\) を加えた族とが同じ印付き等長型なので，\(\K(Z)\) が単点成分に移る確率は \(1/2\) である．このとき像は \(\K(Z)\) 自身である．この条件の下で歩幅 \(2b\) を考える．\(Z_i\cup\{o\}\) はそれぞれ印の両成分となり，\(\K(Z)\) と \(\K(Z_i\cup\{o\})\) の交わりは \(\K(Z_i)\) なので，これらの成分は全て保たれる．歩幅 \(b\) では，\(Z_i\) が一つの \(\sim_b\) の類である．各印の制限を \(g\) が保つので，巡回させた \(k+1\) 成分は全て同じ印付き等長型である．そのうち \(k\) 個が単点成分である．

以後の計算の確率空間を明示する．各 \(a\) で \(\mathscr A_a\) の \(k_a\) 元部分集合を一様に選ぶ有限確率空間を取り，それらの積を取る．点 \(x\) について，\(\{x\}\) を含む単点成分が選ばれなかった最大の歩幅を \(R_x\) とする．どの \(\mathscr A_a\) にも入らない成分は常に選ばれたものとし，選ばれなかった歩幅がなければ \(R_x=0\) とする．この積確率による \((R_x)_{x\in X}\) の像測度は，\(\gamma\) による \((\SingleError{x})_{x\in X}\) の像測度と等しい．実際，有限個の条件 \(R_x\le r\) の同時確率を計算すると \eqref{eq:law-haar-flags} の右辺になり，\(r=0\) については \(r\downarrow0\) とすればよい．このため \(P_{m,t}\) と \(B_{m,t}\) の計算にこの積確率空間を使える．

各 \(Z_i\) で六点集合の一つを指定し，その一点 \(x_i\) を取る．これら \(m\) 点に合計 \(1-q^3\)，残りの点に合計 \(q^3\) の質量をそれぞれ等分して \(\xi\) とする．\eqref{eq:law-moment-test} の \(E\) について，歩幅 \(b\) で \(x_i\) に対応する成分の選択を要求している添字の個数を \(h\) とする．異なる \(i\) に対する選択は独立なので，\(\gamma(E)\le(1-q)^h\) である．選択を要求していない添字では，\(E\) の下でその成分が選ばれない条件付き確率は \(q\) 以上となる．実際，\(E\) は各段で指定した成分を全て選ぶ条件の交わりであり，同じ \(Z_i\) で他の成分の選択を要求すると，選ばれない一成分の候補が減る．このとき \(R_{x_i}\ge b\) なので \(1-\exp(-tR_{x_i})\ge1-q^3\) となる．従って
\[
 \begin{aligned}
 -\log\left(\gamma(E)^{1/m-1}\int_E Z_t\dd\gamma\right)
 &\ge \frac{hq}{m}+\frac{1}{\gamma(E)}\int_E(1-Z_t)\dd\gamma\\
 &\ge \frac{hq}{m}+(1-q^3)^2q\frac{m-h}{m}
 \ge (1-q^3)^2q
 \end{aligned}
\]
であり，\(-\log B_{m,t}\ge(1-q^3)^2q\) を得る．

一方，歩幅 \(3b\) で \(\K(Z)\) が選ばれたという条件の下で，歩幅 \(b\) で指定した \(m\) 個の成分のうち選ばれないものの個数を \(N\) とする．積測度の異なる座標で選択を行うので，この条件を付けても \(N\) の法則は二項分布 \(\operatorname{Bin}(m,q)\) である．選ばれた成分の各 \(x_i\) では \(R_{x_i}\le c\) となる．従ってこの二項法則に関する平均を \(\mathbb E\) と書けば
\[
 P_{m,t}\ge \frac12\bigl((1-q^3)\exp(-q^3)\bigr)^m
                 \mathbb E(1-N/m)^m
\]
である．\(\alpha_0=1-\exp(-1)\) とおく．二項法則に \(\exp(-N)\) を掛けると，総質量は \((1-\alpha_0q)^m\) であり，正規化すれば第二の母数が \(q\exp(-1)/(1-\alpha_0q)\le q\) の二項法則となる．その下で \(N\le2mq\) となる確率は Markov の不等式より \(1/2\) 以上である．この範囲で \(N/m\le 2q\le1/2\) なので \(\log(1-N/m)\ge-N/m-(N/m)^2\) を用いると
\[
 \mathbb E(1-N/m)^m\ge\tfrac12(1-\alpha_0q)^m\exp(-4mq^2)
\]
を得る．\(k\to\infty\) とすると \(1/m=O(q^2)\) なので，以上から
\[
 -\log P_{m,t}^{1/m}\le\alpha_0q+O(q^2),\qquad
 \limsup_{k\to\infty}\frac{-\log P_{m,t}^{1/m}}{-\log B_{m,t}}\le\alpha_0
\]
が従う．従って全ての \(m\) に共通の指数は \(\alpha_0\) 以下である．
\end{proof}
\section{hyperspatial lift と基礎空間での輸送費}\label{sec:law-lift}
\subsection{平均を指定した変分問題}
\(t\ge0\) と \(\lambda\in\Prob(X)\) に対して，\eqref{eq:law-b} の \(b_X\) と \eqref{eq:law-cover} の \(\Phi_{\K(X)}\) を用いる．\(b_X(\beta)=\lambda\) の下で目的函数
\begin{equation}\label{eq:law-penalty}
  \Phi_{\K(X)}(\beta)-t\int_{\K(X)}\MetricDiameter{A}{d}\dd\beta(A)
\end{equation}
を最大にする測度が第\ref{sec:law-intro}節で定めた \(L_{X,t}(\lambda)\) である．
\begin{proposition}\label{prop:law-penalty-limit}
各 \(\lambda,t\) で \(L_{X,t}(\lambda)\) は一意に存在し，\(t>0\) において
\begin{equation}\label{eq:law-penalty-bound}
 W_{1,\K(X)}\bigl(L_{X,t}(\lambda),\kappa_X(\lambda)\bigr)
 \le \frac{\sup_{\beta\in\Prob(\K(X))}\Phi_{\K(X)}(\beta)}{t}\le\frac1t
\end{equation}
が成り立つ．
\end{proposition}
\begin{proof}
制約集合は \NamedRef{命題}{prop:law-bary} によりコンパクトかつ凸である．\(b_X(\kappa_X(\lambda))=\lambda\) であるから空でない．\NamedRef{命題}{cit:law-cover} の上半連続性と狭義凹性に，直径の連続性を合わせると最大点の存在と一意性を得る．\(Q=L_{X,t}(\lambda)\) とおく．\(\kappa_X(\lambda)\) を比較相手に取ると，その直径項が零であり，\(\Phi_{\K(X)}\ge0\) なので
\[
 t\int_{\K(X)}\MetricDiameter{A}{d}\dd Q(A)\le\Phi_{\K(X)}(Q)
\]
となる．\(\K(X)\times X\) に結合 \(Q(\dd A)\sigma_A(\dd x)\) を入れると，その二つの周辺は \(Q,\lambda\) であり，\(x\in A\) が確率一で成り立つ．\((A,x)\mapsto (A,\{x\})\) による像は所要の測度の結合で，\(\HD{d}(A,\{x\})\le\MetricDiameter{A}{d}\) より第一の不等式を得る．\eqref{eq:law-cover} の第 \(j\) 項は \(2^{-j-1}\) 以下であるから，\(\sup\Phi_{\K(X)}\le1\) である．
\end{proof}

基礎測度を動かしながら一点に集中させる場合にも，同じ評価が使える．\(x\in X\) と \(t>0\) に対し，\(\iota_X\) の等長性と三角不等式により
\[
 W_{1,\K(X)}(L_{X,t}(\lambda),\delta_{\{x\}})
 \le t^{-1}+W_{1,X}(\lambda,\delta_x)
 =t^{-1}+\int_X d(x,z)\dd\lambda(z)
\]
である．従って \(t_n\to\infty,\ \lambda_n\Rightarrow\delta_x\) ならば \(L_{X,t_n}(\lambda_n)\Rightarrow\delta_{\{x\}}\) となる．

\subsection{定理\ref*{thm:law-variational}の証明（平均測度間の Wasserstein 距離）}\label{subsec:law-lift-proof}
\(F\) の全ての印を保つ基礎等長同型写像全体を \(\BaseMaps{F}\) と書く．\NamedRef{系}{cor:law-geometric} より \(\BaseMaps{F}\ne\EmptySet\) である．任意に \(f\in\BaseMaps{F}\) を取り，\(I_f\colon\K(X)\to\K(Y)\) を \(I_f(A)=f(A)\) で定める．
\[
 q=I_f^{-1}F,\qquad J=Fq^{-1}=I_f,\qquad U=f_*
\]
とおく．\(I_f\) は等長同型写像であり，各印 \((E,L)\) で \(I_f(\K(E))=\K(L)=F(\K(E))\) なので \(q\in \SourceGroup\) である．

\begin{proposition}[平均測度の対応]\label{prop:law-affine}
\(U\colon(\Prob(X),W_{1,X})\to(\Prob(Y),W_{1,Y})\) はアフィンな等長同型写像であり，
\begin{equation}\label{eq:law-affine}
 U(b_X(\alpha))=b_Y(J_*\alpha)\qquad(\alpha\in\Prob(\K(X)))
\end{equation}
を満たす．
\end{proposition}
\begin{proof}
像測度を取る写像は凸結合を保つ．二測度の結合を \(f\times f\) で移せば費用は等しく，任意の像測度の結合も \(f^{-1}\times f^{-1}\) で引き戻せる．従って \(U\) は等長であり，逆写像は \((f^{-1})_*\) である．\NamedRef{命題}{prop:law-bary} を \(f\) に適用すると \eqref{eq:law-affine} を得る．
\end{proof}

\begin{proof}[定理\ref{thm:law-variational}の証明]
\eqref{eq:law-affine} と \(U\) の単射性から \(b_X(\alpha)=\lambda\) と \(b_Y(J_*\alpha)=U(\lambda)\) は同値なので，\(J_*\) は両制約集合の間の全単射である．\(J(A)=f(A)\) より \(\MetricDiameter{J(A)}{e}=\MetricDiameter{A}{d}\) であり，\NamedRef{命題}{cit:law-cover} より \(\Phi_{\K(Y)}(J_*\alpha)=\Phi_{\K(X)}(\alpha)\) である．従って \eqref{eq:law-penalty} の値は両側で等しい．\NamedRef{命題}{prop:law-penalty-limit} の一意性より \(J_*L_{X,t}(\lambda)=L_{Y,t}(U(\lambda))\) を得る．\(f\) は \(\lambda,t\) によらず選んだものである．
\end{proof}

\begin{corollary}[測度と時刻を指定した同時法則]\label{cor:law-haar}
正整数 \(k\) と \((\lambda_j,t_j)\in\Prob(X)\times[0,\infty)\)（\(0\le j<k\)）を取る．確率空間 \((\SourceGroup,m_X),(\TargetGroup,m_Y)\) から \(\Prob(\K(Y))^k\) への連続写像を
\[
 P(g)=((F\circ g)_* L_{X,t_j}(\lambda_j))_{j<k},\qquad
 R(u)=(u_* L_{Y,t_j}(U(\lambda_j)))_{j<k}
\]
と定めると，\(P_*m_X=R_*m_Y\) が成り立つ．
\end{corollary}
\begin{proof}
\(u=FgJ^{-1}=FgqF^{-1}\) とおくと，\eqref{eq:law-common-lifts} により \(P(g)=R(u)\) である．\(g\mapsto gq\) は \(m_X\) を保ち，共役 \(g\mapsto FgF^{-1}\) は \(\SourceGroup\) から \(\TargetGroup\) への連続群同型として \(m_X\) を \(m_Y\) に移す．従って全ての \(j\) に同じ \(u\) を用いたときに二つの像測度が一致する．
\end{proof}

\subsection{二つの指定測度に対する軌道間の距離}
ここでは \(X,Y\) の基礎測度を別々に選ぶ．\eqref{eq:law-orbit-cost} の各時刻で最小値を与える群の元は，時刻によって異なってもよい．

\begin{proposition}\label{prop:law-orbit-cost}
全ての \(\mu\in\Prob(X),\ \nu\in\Prob(Y)\) に対して \eqref{eq:law-orbit-cost} の最小値は存在し，\(t>0\) で \eqref{eq:law-orbit-bound} が成り立つ．
\end{proposition}
\begin{proof}
\(\beta\in\Prob(\K(Y))\) と \(u,v\in \TargetGroup\) に対して，\(C\mapsto(u(C),v(C))\) による \(\beta\) の像を結合に用いると
\[
 W_{1,\K(Y)}(u_*\beta,v_*\beta)
 \le\sup_{C\in\K(Y)}\HD{e}(u(C),v(C))
\]
となる．従って \eqref{eq:law-orbit-cost} の二つの函数は \(u\) について連続であり，\(\TargetGroup\) のコンパクト性よりそれぞれ最小値を取る．

\(u\) を固定し，両函数の値をそれぞれ \(c_t(u),c_\infty(u)\) と書く．三角不等式と \(F,u\) の等長性により，\(t>0\) で
\[
 \begin{aligned}
 |c_t(u)-c_\infty(u)|
 &\le W_{1,\K(X)}\bigl(L_{X,t}(\mu),\kappa_X(\mu)\bigr)\\
 &\quad+W_{1,\K(Y)}\bigl(L_{Y,t}(\nu),\kappa_Y(\nu)\bigr)
 \le 2/t
 \end{aligned}
\]
を得る．最後の不等式は \eqref{eq:law-penalty-bound} による．この上界は \(u\) によらないので，\(c_\infty(u)-2/t\le c_t(u)\le c_\infty(u)+2/t\) の各辺の最小値を取ればよい．
\end{proof}

\subsection{単点集合上の輸送費を基礎空間で計算する}
\(J\in\mathscr J\) に対し \(J\) 自身の全ての印を保つ基礎等長同型写像全体を \(\BaseMaps{J}\) とする．\NamedRef{系}{cor:law-geometric} を \(J\) に適用すると
\[
 \EmptySet\ne\BaseMaps{J}\subseteq\BaseMaps{F}
\]
を得る．以下，\(\mu,\nu\) を固定し，\(\mathscr J\) の各元に対して
\[
 \begin{aligned}
  C_t(J)&=W_{1,\K(Y)}(J_*L_{X,t}(\mu),L_{Y,t}(\nu)),\\
  C_\infty(J)&=W_{1,\K(Y)}(J_*\kappa_X(\mu),\kappa_Y(\nu))
 \end{aligned}
\]
とおく．\(J=u^{-1}F\) と書けば，これらは \eqref{eq:law-orbit-cost} における最小化の前の費用である．また \(f\in\BaseMaps{F}\) に対して \(W(f)=W_{1,Y}(f_*\mu,\nu)\) と書く．

\begin{lemma}\label{lem:law-cross-cost}
\(J\in\mathscr J,\ f\in\BaseMaps{J}\) とする．全ての \(x\in X,\ y\in Y\) に対して
\begin{equation}\label{eq:law-cross-cost}
 \HD{e}(J(\{x\}),\{y\})=\max\{\SingleError{x}(J),e(f(x),y)\}
\end{equation}
が成り立つ．
\end{lemma}
\begin{proof}
左辺は \(\SingleError{x}(J)\) 以上である．\(r>\SingleError{x}(J)\) を任意に取り，\(a\in J(\{x\})\) とする．\NamedRef{命題}{lem:tuple-ballmark} による \(J\) の印を \(f\) が保つので
\[
 \yoclosedball{f(x)}{r}{e}=f(\yoclosedball{x}{r}{d})
       =\yoclosedball{a}{r}{e}
\]
となる．\(a\) は任意なので，\(e(f(x),y)\le r\) と \(\max_{a\in J(\{x\})} e(a,y)\le r\) は同値である．以上から \eqref{eq:law-cross-cost} が従う．
\end{proof}

\(X\) 上の非負連続函数 \(l\) と \(f\in\BaseMaps{F}\) に対し
\[
 A_\mu(l)=\int_X l\dd\mu,\qquad
 C(l,f)=\inf_{\pi\in\Pi(\mu,\nu)}
 \int_{X\times Y}\max\{l(x),e(f(x),y)\}\dd\pi(x,y)
\]
とおく．\(l_J(x)=\SingleError{x}(J)\) と書く．二つの等長埋め込み \(J\iota_X,\iota_Y\) の像上の結合は，\(\mu,\nu\) の結合と一対一に対応する．従って \eqref{eq:law-cross-cost} より
\begin{equation}\label{eq:law-cost-comparison}
 \begin{gathered}
 C_\infty(J)=C(l_J,f)\qquad(f\in\BaseMaps{J}),\\
 \max\{A_\mu(l),W(f)\}\le C(l,f)\le A_\mu(l)+W(f)
                  \qquad(f\in\BaseMaps{F})
 \end{gathered}
\end{equation}
を得る．第二式では被積分函数を \(l(x)\) と \(e(f(x),y)\) でそれぞれ下から，両者の和で上から評価した．

\begin{proposition}\label{prop:law-base-cost}
任意の \(\mu,\nu\) に対して
\begin{equation}\label{eq:law-base-cost}
 D_\infty(\mu,\nu)=\min_{f\in\BaseMaps{F}} W_{1,Y}(f_*\mu,\nu)
\end{equation}
が成り立つ．
\end{proposition}
\begin{proof}
\NamedRef{命題}{prop:law-orbit-cost} により \(C_\infty\) の最小点 \(J\) を取り，\(f\in\BaseMaps{J}\) を選ぶ．\eqref{eq:law-cost-comparison} より \(W(f)\le D_\infty(\mu,\nu)\) である．逆に任意の \(g\in\BaseMaps{F}\) に対し \(I_g\in\mathscr J\) であり，\(l_{I_g}=0\) なので \(D_\infty(\mu,\nu)\le C_\infty(I_g)=W(g)\) である．これで右辺の最小値の存在も従う．
\end{proof}

\begin{corollary}\label{cor:law-invariant-cost}
\(\Omega_X\in\Prob(\K(X))\) を \(\SourceGroup\) 不変とし，\(\mu=b_X(\Omega_X),\ \nu=b_Y(F_*\Omega_X)\) とする．このとき各 \(J\in\mathscr J\) について
\[
 C_\infty(J)=\int_X\SingleError{x}(J)\dd\mu(x)
\]
である．
\end{corollary}
\begin{proof}
任意の \(f\in\BaseMaps{F}\) に対して \(I_f^{-1}F\in \SourceGroup\) なので
\[
 (I_f)_*\Omega_X=F_*\Omega_X,\qquad f_*\mu=b_Y((I_f)_*\Omega_X)=\nu
\]
である．従って \(f\in\BaseMaps{J}\) を取れば，\eqref{eq:law-cost-comparison} において \(W(f)=0\) となる．
\end{proof}

\subsection{単点像の直径と輸送費の同時法則}
\(\MetricSpace{Y}{e}\) の等長自己同型写像で，\(F\) の各印 \((E,L)\) に対し \(a(L)=L\) を満たすものの群を \(H\) とする．これはコンパクト群である．その正規化 Haar 確率を \(\eta\) とし，一つの \(f_0\in\BaseMaps{F}\) を固定する．
\[
 \theta=(a\mapsto af_0)_*\eta,\qquad
 \zeta=(J\mapsto l_J)_*\gamma
\]
とおく．前者は \(\BaseMaps{F}=Hf_0\) 上の確率測度で，右不変性から \(f_0\) の選択によらない．後者は一様距離を備えた非負連続函数の空間 \(C_+(X)\) 上の確率測度である．これは \eqref{eq:law-haar-flags} により定まる．実際，像はコンパクトで，\(X\) の可算稠密集合での点評価の列はこの像を可算積に埋め込む．

\begin{theorem}\label{thm:law-cost-law}
積確率空間 \((C_+(X)\times\BaseMaps{F},\zeta\otimes\theta)\) の独立な座標を \(l,f\) とする．このとき
\begin{equation}\label{eq:law-cost-law}
 (J\mapsto(l_J,C_\infty(J)))_*\gamma
   =((l,f)\mapsto(l,C(l,f)))_*(\zeta\otimes\theta)
\end{equation}
が成り立つ．
\end{theorem}
\begin{proof}
費用函数を一様に \(\varepsilon\) 以下だけ変えると，各結合による積分もそれらの下限も \(\varepsilon\) 以下しか変わらない．従って \((l,f)\mapsto C(l,f)\) は一様距離について連続である．\(C_+(X)\times\R\) 上の有界連続函数 \(\varphi\) を取る．\(a\in H\) に対し \(I_a\in \TargetGroup\) かつ \(l_{I_aJ}=l_J\) であるから，\(\gamma\) の左不変性と Fubini の定理により
\[
 \int_{\mathscr J}\varphi(l_J,C_\infty(J))\dd\gamma(J)
 =\int_{\mathscr J}\left(\int_H\varphi(l_J,C_\infty(I_aJ))\dd\eta(a)\right)\dd\gamma(J)
\]
を得る．内側の積分で \(J\) を固定し，\(f_J\in\BaseMaps{J}\) を取る．\eqref{eq:law-cross-cost} において \(y\) を \(a^{-1}(y)\) に替えると
\[
 \HD{e}(I_aJ(\{x\}),\{y\})=\max\{l_J(x),e(af_J(x),y)\}
\]
となる．従って \(C_\infty(I_aJ)=C(l_J,af_J)\) である．\(a\mapsto af_J\) による \(\eta\) の像は \(\theta\) なので，内側の積分は
\[
 \int_{\BaseMaps{F}}\varphi(l_J,C(l_J,f))\dd\theta(f)
\]
に等しい．この値は \(l_J\) の連続函数であり，\(J\) に関して \(f_J\) を可測に選ぶ必要はない．外側で \(J\mapsto l_J\) による像測度を取れば \eqref{eq:law-cost-law} が従う．
\end{proof}

\begin{corollary}\label{cor:law-haar-cost}
任意の \(r,t>0,\ v\in\R\) について
\[
 \gamma\{J\mid C_t(J)\le v+r+2/t\}
 \ \ge\ \frac{\theta\{f\mid W(f)\le v\}}{N(r)}
\]
が成り立つ．
\end{corollary}
\begin{proof}
\NamedRef{命題}{prop:law-orbit-cost} の証明より，全ての \(J\) で \(|C_t(J)-C_\infty(J)|\le2/t\) である．\(\max l\le r\) かつ \(W(f)\le v\) ならば \eqref{eq:law-cost-comparison} より \(C(l,f)\le v+r\) である．従って \eqref{eq:law-cost-law} により
\[
 \gamma(\MatchEvent{\le r}\cap\{C_\infty\le v+r\})
 \ge \gamma(\MatchEvent{\le r})\theta\{W\le v\}
\]
となり，\eqref{eq:law-all-haar} を用いればよい．
\end{proof}

特に \NamedRef{系}{cor:law-invariant-cost} の場合には \(v=0\) として右辺が \(1/N(r)\) となる．また，任意に指定した二測度に対しても \(v>D_\infty(\mu,\nu)\) ならば \eqref{eq:law-base-cost} と \(\theta\) の全台性により右辺が正となる．
\section{点列の順序を記録した測度の法則の一致}\label{sec:law-laws}
\subsection{各単点と列全体の値集合に付ける質量}
非空コンパクト距離空間 \(\MetricSpace{Z}{h}\) と \(\lambda\in\Prob(Z)\) を取る．Charatonik と Insall は，基礎測度から冪空間上の測度を構成した（\cite[定義2.1(2)，定理3.1]{CharatonikInsall2016}）．その測度を非空コンパクト集合に制限して \(C_\lambda\) と書くと，
\[
 C_\lambda(\K(E))=2^{\lambda(E)}-1\qquad(E\in\K(Z))
\]
である．従って部分冪空間 \(\K(E)\) が与えられれば，その質量から \(\lambda(E)\) を求められる．各座標に異なる質量を与えると，一つの原子に合流した座標についても，その添字を読み取ることができる．

長さ \(m\ge1\) の点列 \(z=(z_i)_{0\le i<m}\in Z^m\) に対し，\(A(z)=\{z_i\mid 0\le i<m\}\) とおき，
\begin{equation}\label{eq:law-code}
 Q_m(z)
 =\sum_{i=0}^{m-1}2^{i-m-1}\delta_{\{z_i\}}
  +\left(\frac12+2^{-m-1}\right)\delta_{A(z)}
 \ \in\Prob(\K(Z))
\end{equation}
と定める．第一項の係数の和は \(1/2-2^{-m-1}\) である．もしも \(A(z)=\{v\}\) ならば \(Q_m(z)=\delta_{\{v\}}\) となる．異なる座標値が二つ以上あれば，\(A(z)\) に置いた質量 \(1/2+2^{-m-1}\) から長さ \(m\) が決まる．例えば
\[
 Q_2(z_0,z_1)=\tfrac18\delta_{\{z_0\}}+\tfrac14\delta_{\{z_1\}}
                       +\tfrac58\delta_{\{z_0,z_1\}}
\]
である．\(z,v\in Z^m\) について，\(\{z_i\}\) と \(\{v_i\}\) に置いた項どうし，および \(A(z)\) と \(A(v)\) に置いた項どうしを結合する．各対の Hausdorff 距離は \(\max_{i<m}h(z_i,v_i)\) 以下なので，
\begin{equation}\label{eq:law-code-lipschitz}
 W_{1,\K(Z)}(Q_m(z),Q_m(v))\le\max_{0\le i<m}h(z_i,v_i)
\end{equation}
を得る．正整数 \(m\) に確率 \(2^{-m}\) を与え，その長さの像測度を混合して
\[
 \CodedMixture_Z(\lambda)=\sum_{m=1}^{\infty}2^{-m}(Q_m)_*\lambda^{\otimes m},
 \qquad
 \MeanCode_Z(\lambda)=\int_{\Prob(\K(Z))}\beta\dd\CodedMixture_Z(\lambda)(\beta)
\]
と定める．\(\MeanCode_Z(\lambda)\) は \(\K(Z)\) 上の確率測度である．\(j_Z(z)=\delta_{\{z\}}\) とおき，
\begin{equation}\label{eq:law-Gamma}
 \RawLaw_Z(\lambda)=\tfrac12\CodedMixture_Z(\lambda)
       +(j_Z)_*\bigl(\lambda-\tfrac12 b_Z(\MeanCode_Z(\lambda))\bigr)
\end{equation}
と定める．

\begin{proposition}\label{prop:law-correct}
\(\RawLaw_Z(\lambda)\) は \(\Prob(\K(Z))\) 上の確率測度であり，
\[
  \int_{\Prob(\K(Z))} b_Z(\beta)\dd\RawLaw_Z(\lambda)(\beta)=\lambda
\]
が成り立つ．
\end{proposition}
\begin{proof}
\(D\subseteq Z\) を Borel 集合とし，その指示函数を \(\ind_D\) とする．\(Q_m(z)\) が質量を置く集合は全て \(A(z)\) の部分集合である．従って
\[
 b_Z(Q_m(z))(D)\le\sum_{i<m}\ind_D(z_i)
\]
が成り立つ．\(\lambda^{\otimes m}\) で積分し，\(\sum_{m\ge1}m2^{-m}=2\) を用いると \(b_Z(\MeanCode_Z(\lambda))\le2\lambda\) を得る．\eqref{eq:law-Gamma} の括弧の中は質量 \(1/2\) の正測度である．\(b_Z(j_Z(z))=\delta_z\) と \eqref{eq:law-b} の線形性によって，二つの項の平均の和は \(\lambda\) となる．
\end{proof}

\(M=X,Y\) とする．\NamedRef{系}{cor:law-haar} の Haar 確率 \(m_M\) と \(\Theta\in\Prob(\Prob(\K(M)))\) を用いて
\begin{equation}\label{eq:law-Xi}
 \av_M\Theta=((g,\beta)\mapsto g_*\beta)_*(m_M\otimes\Theta),
 \qquad \Xi_M(\lambda)=\av_M\RawLaw_M(\lambda)
\end{equation}
と定める．同じ \(g\) が \(\beta\) の全原子を移す．

\subsection{基礎測度に関する連続性}
基礎測度の弱収束を，\eqref{eq:law-Gamma} の法則の弱収束に移す．
\begin{proposition}[点列を記録した法則の連続性]\label{prop:law-ties}
任意の非空コンパクト距離空間 \(\MetricSpace{Z}{h}\) で \(\RawLaw_Z\colon\Prob(Z)\to\Prob(\Prob(\K(Z)))\) は弱連続である．\(M=X,Y\) では，\(\Xi_M\) も弱連続である．
\end{proposition}
\begin{proof}
\(\lambda_n\Rightarrow\lambda\) とする．各 \(m\ge1\) に対し，\(\lambda_n^{\otimes m}\Rightarrow\lambda^{\otimes m}\) と \eqref{eq:law-code-lipschitz} より
\[
 (Q_m)_*\lambda_n^{\otimes m}\Rightarrow (Q_m)_*\lambda^{\otimes m}
\]
となる．長さ \(m>l\) の重みの和は \(2^{-l}\) であるから，任意の連続函数を積分して \(\CodedMixture_Z(\lambda_n)\Rightarrow\CodedMixture_Z(\lambda)\) を得る．\(\beta\mapsto\int_{\K(Z)} v\dd\beta\) は各 \(v\in C(\K(Z))\) について連続なので，\(\MeanCode_Z(\lambda_n)\Rightarrow\MeanCode_Z(\lambda)\) である．\(b_Z,j_Z\) の連続性を \eqref{eq:law-Gamma} に用いると \(\RawLaw_Z(\lambda_n)\Rightarrow\RawLaw_Z(\lambda)\) となる．さらに \(\ActingGroup{M}\) の Haar 確率との積を取り，連続写像 \((g,\beta)\mapsto g_*\beta\) で移せば，\eqref{eq:law-Xi} より \(\Xi_M\) の連続性が従う．
\end{proof}

\subsection{定理\ref*{thm:law-laws}の証明（群平均と法則の一致）}\label{subsec:law-main-proof}
\NamedRef{定理}{thm:law-variational} の証明で選んだ \(f\in\BaseMaps{F}\) と \(J=I_f\) を用いる．

\begin{proposition}[二段の像測度の比較]\label{prop:law-transfer}
\(\Theta_M\in\Prob(\Prob(\K(M)))\)（\(M=X,Y\)）を取る．もしも \(J\LawPushforward{}\Theta_X=\Theta_Y\) ならば
\[
 F\LawPushforward{}\av_X\Theta_X=\av_Y\Theta_Y
\]
が成り立つ．
\end{proposition}
\begin{proof}
\NamedRef{系}{cor:law-haar} の証明と同じく \(g\mapsto FgJ^{-1}\) は \(m_X\) を \(m_Y\) に移す．従って \((g,\beta)\mapsto(FgJ^{-1},J_*\beta)\) による \(m_X\otimes\Theta_X\) の像は \(m_Y\otimes\Theta_Y\) である．\((FgJ^{-1})_*J_*\beta=(Fg)_*\beta\) と \eqref{eq:law-Xi} から結論を得る．
\end{proof}

\begin{proof}[定理\ref{thm:law-laws}の証明]
任意の \(\lambda\in\Prob(X)\) を取る．\(x=(x_i)_{i<m}\) に対し \(\{f(x_i)\}=J(\{x_i\})\) かつ \(A((f(x_i))_{i<m})=J(A(x))\) である．従って
\[
 Q_m((f(x_i))_{i<m})=J_*Q_m(x),\qquad
 \CodedMixture_Y(f_*\lambda)=J\LawPushforward{}\CodedMixture_X(\lambda)
\]
を得る．第二式では \(f\) を各座標に施すと \(\lambda^{\otimes m}\) が \((f_*\lambda)^{\otimes m}\) に移ることを用いた．平均を取ると
\[
 \MeanCode_Y(f_*\lambda)=J_*\MeanCode_X(\lambda),\qquad
 b_Y(\MeanCode_Y(f_*\lambda))=f_* b_X(\MeanCode_X(\lambda))
\]
である．\(j_Y\circ f=J_*\circ j_X\) であるから \eqref{eq:law-Gamma} により
\[
 \RawLaw_Y(f_*\lambda)=J\LawPushforward{}\RawLaw_X(\lambda)
\]
となる．\(U=f_*\) なので \NamedRef{命題}{prop:law-transfer} を用いれば \eqref{eq:law-all-laws} が従う．
\end{proof}
\section{単点集合上の測度とその軌道からの復元}\label{sec:law-decode}
\subsection{hyperspatial liftの極限}
\eqref{eq:law-common-lifts} では，測度 \(\lambda\) を一点に集中させた場合にも，同じ \(J,U\) が使える．
\begin{corollary}[全ての持ち上げを移す基礎等長同型写像]\label{cor:law-limit}
もしも \(J\in\mathscr J\) と全射 \(U\colon\Prob(X)\to\Prob(Y)\) が全ての \(\alpha,\lambda,t\) に対して \eqref{eq:law-common-lifts} を満たすならば，一つの等長同型写像 \(f\colon\MetricSpace{X}{d}\to\MetricSpace{Y}{e}\) が存在して，
\[
 J(A)=f(A)\quad(A\in\K(X)),\qquad U(\lambda)=f_*\lambda\quad(\lambda\in\Prob(X))
\]
が成り立つ．この \(f\) は全ての印 \((E,L)\) について \(f(E)=L\) を満たす．
\end{corollary}
\begin{proof}
\eqref{eq:law-common-lifts} で \(t\to\infty\) とし，\eqref{eq:law-penalty-bound} を用いると
\begin{equation}\label{eq:law-singleton-limit}
 J_*\kappa_X(\lambda)=\kappa_Y(U(\lambda))\qquad(\lambda\in\Prob(X))
\end{equation}
を得る．\(\lambda=\delta_x\) のとき，左辺は \(J(\{x\})\) での点質量である．右辺は閉集合 \(\iota_Y(Y)\) に集中するので，\(J(\{x\})=\{f(x)\}\) である \(f(x)\in Y\) が一意に定まる．逆に任意の \(y\in Y\) に対し，\(U\) の全射性により \(U(\lambda)=\delta_y\) となる \(\lambda\) を取れる．このとき \((J\circ\iota_X)_*\lambda=\delta_{\{y\}}\) であり，コンパクトな像 \(J(\iota_X(X))\) は \(\{y\}\) を含む．従って \(f\) は全射である．単点間の Hausdorff 距離により
\[
 e(f(x),f(v))=\HD{e}(J(\{x\}),J(\{v\}))=d(x,v)
\]
が成り立つ．

\(J\iota_X=\iota_Y f\) と \eqref{eq:law-singleton-limit} から \(\kappa_Y(f_*\lambda)=\kappa_Y(U(\lambda))\) となる．\(\kappa_Y\) は単射なので \(U(\lambda)=f_*\lambda\) である．\eqref{eq:law-common-lifts} の第一式に \(\alpha=\delta_A\) を用いると \(\sigma_{J(A)}=f_*\sigma_A\) であり，\NamedRef{系}{prop:law-selector} によって両辺の台は \(J(A),f(A)\) である．各印について \(\K(f(E))=J(\K(E))=\K(L)\) であるから \(f(E)=L\) を得る．
\end{proof}

測度を指定しないときの結論は既に \NamedRef{系}{cor:law-geometric} で得た．ここでは \eqref{eq:law-common-lifts} を満たす任意の組 \(J,U\) が同じ \(f\) から誘導されることまで分かる．

\subsection{原子の質量と単点測度の軌道}

\begin{proposition}[各座標に対応する原子]\label{prop:law-decode}
非空コンパクト距離空間 \(\MetricSpace{Z}{h}\) と \(\K(Z)\) の等長自己同型写像 \(g\) を取る．点列 \(z\in Z^m\) を取る．もしもこの列に二つ以上の異なる値があるならば，\(\beta=g_*Q_m(z)\) から \(m\) と列 \((g(\{z_i\}))_{0\le i<m}\) が一意に定まる．長さと各位置は \(\beta\) の Borel 可測な函数である．
\end{proposition}
\begin{proof}
\(g(A(z))\) は各 \(g(\{z_i\})\) と異なるので，最大の原子質量は \(1/2+2^{-m-1}\) である．ここから \(m\) が決まる．他の各原子 \(C\) について
\[
 2^{m+1}\beta(\{C\})=\sum_{\{i\mid g(\{z_i\})=C\}}2^i
\]
である．従ってこの整数の二進表示の第 \(i\) 桁が \(1\) となる唯一の位置 \(C\) が \(g(\{z_i\})\) である．最下位を第 \(0\) 桁とする．

\(m\ge2\) を固定して，連続写像 \(H_m\colon\K(Z)^{m+1}\to\Prob(\K(Z))\) を
\[
 H_m(C_0,\ldots,C_m)=\sum_{i<m}2^{i-m-1}\delta_{C_i}
                   +(1/2+2^{-m-1})\delta_{C_m}
\]
で定める．質量が \(1/2\) を超える唯一の位置が \(C_m\) である．その位置から \(1/2+2^{-m-1}\) を引けば，各位置での残りの質量の二進表示から \(C_i\)（\(i<m\)）が決まる．従って \(H_m\) はコンパクトな定義域から像への同相写像である．全ての \(i<m\) で \(C_i\ne C_m\) となる開集合の像を \(O_m\) と書く．これは二つのコンパクト集合の差であり，最大の原子質量によって異なる \(m\) の間で互いに素である．\(\bigcup_{m\ge2}O_m\) 上で \(m\) は Borel 可測で，各 \(O_m\) 上で \(H_m^{-1}\) の第 \(i\) 座標 \(c_{m,i}\) は連続である．
\end{proof}

\(M=X,Y\) とする．第\ref{sec:law-intro}節で定めた単点集合上の測度は \(\kappa_M(\lambda)=(\iota_M)_*\lambda\) である．この測度を \(\ActingGroup{M}\) の作用で移した法則を
\begin{equation}\label{eq:law-singleton-orbit}
 \Lambda_M(\lambda)=\bigl(g\mapsto g_*\kappa_M(\lambda)\bigr)_*m_M
 \ \in\Prob(\Prob(\K(M)))
\end{equation}
と定める．

正整数 \(k\) について，積確率空間 \((\ActingGroup{M}\times M^k,m_M\otimes\lambda^{\otimes k})\) 上で
\begin{equation}\label{eq:law-fixed-law}
 \begin{aligned}
 V_k(g,x)&=\frac1k\sum_{i<k}\delta_{g(\{x_i\})},\\
 \FixedLaw{M}{k}(\lambda)&=(V_k)_*(m_M\otimes\lambda^{\otimes k})
 \end{aligned}
\end{equation}
とおく．\(\FixedLaw{M}{k}(\lambda)\) は長さ \(k\) の経験測度を単点集合に移し，さらに同じ \(g\) で動かした法則である．定数列も含んでいる．

\begin{proposition}\label{prop:law-two-coordinates}
任意の正整数 \(k\) について，\(\Xi_M(\lambda)\) から \(\FixedLaw{M}{k}(\lambda)\) が定まる．
\end{proposition}
\begin{proof}
\(j=k+2\) とする．\NamedRef{命題}{prop:law-decode} の \(O_j\) において
\[
 B_j=\{\beta\in O_j\mid c_{j,0}(\beta)\ne c_{j,1}(\beta)\},\qquad
 R_k(\beta)=\frac1k\sum_{2\le i<j}\delta_{c_{j,i}(\beta)}
\]
とおく．\(B_j\) は Borel 集合で，\(R_k\) はその上で連続である．\eqref{eq:law-Gamma} の補正項は \(\mathscr D_M=\{\delta_C\mid C\in\K(M)\}\) に集中し，群平均を取っても \(B_j\) に質量を置かない．長さ \(j\) の係数は \(2^{-j-1}\) である．
\begin{equation}\label{eq:law-empirical-section}
 (R_k)_*\bigl(\Xi_M(\lambda)|_{B_j}\bigr)=
 2^{-j-1}\lambda^{\otimes2}\{(x_0,x_1)\mid x_0\ne x_1\}\,\FixedLaw{M}{k}(\lambda)
\end{equation}
が成り立つ．実際，標本が \(B_j\) に入るのは，長さが \(j\) で最初の二座標が異なる場合に限る．この条件は \(g\) と残りの \(k\) 座標に独立である．これが初めの二座標を用意した理由である．

右辺の係数は左辺の総質量なので，正ならば正規化すればよい．零ならば \(\lambda\) は一点に集中する．実際，台に異なる二点があれば，それらの互いに素な開近傍に各一点が入る確率は正である．\(\lambda=\delta_x\) ならば各長さで \(Q_j(x,\ldots,x)=\delta_{\{x\}}\) となり，補正項も同じ位置に集中する．このときは
\[
 \Xi_M(\delta_x)=\FixedLaw{M}{k}(\delta_x)=\Lambda_M(\delta_x)
\]
であり，入力そのものが求める法則である．
\end{proof}

\subsection{経験測度の近似誤差と軌道の法則}
\(\Prob(\K(M))\) には \(W_{1,\K(M)}\) を入れ，その上の確率測度の距離には \(W_{1,\Prob(\K(M))}\) を用いる．いずれも弱位相を定める．

\begin{proposition}\label{prop:law-empirical-rate}
\(D\) を \(M\) の直径とし，\(r>0\) に対して \(M\) の有限 \(r\)-ネットを一つ取り，その点数を \(n_r\) とする．全ての \(\lambda\in\Prob(M)\) と正整数 \(k\) について
\begin{equation}\label{eq:law-empirical-rate}
 W_{1,\Prob(\K(M))}\bigl(\FixedLaw{M}{k}(\lambda),\Lambda_M(\lambda)\bigr)
    \le 2r+\frac D2\sqrt{\frac{n_r}{k}}
\end{equation}
が成り立つ．
\end{proposition}
\begin{proof}
\eqref{eq:law-fixed-law} の積確率空間で \(V_k(g,x)\) と \(g_*\kappa_M(\lambda)\) を組にする．\(g\iota_M\) は等長埋め込みであり，像上の結合を引き戻せるから
\[
 W_{1,\K(M)}(V_k(g,x),g_*\kappa_M(\lambda))
   =W_{1,M}\left(\frac1k\sum_{i<k}\delta_{x_i},\lambda\right)
\]
となる．ネットの点を順序付け，\(M\) の各点を最近点のうち最初のものに移す．この写像は Borel 可測であり，両測度をそれぞれ移す費用の和は \(2r\) 以下である．ネットの第 \(i\) 点の質量を \(\lambda\) の像で \(p_i\)，経験測度の像で \(q_i\) とする．共通の質量を動かさずに残りを移すと費用は \(D\sum_{i<n_r}|p_i-q_i|/2\) 以下である．独立性により \(q_i\) の平均は \(p_i\) で分散は \(p_i(1-p_i)/k\) なので，Cauchy--Schwarz の不等式から
\[
 \int_{M^k}\sum_{i<n_r}|p_i-q_i|\dd\lambda^{\otimes k}
 \le\sum_{i<n_r}\sqrt{\frac{p_i(1-p_i)}{k}}\le\sqrt{\frac{n_r}{k}}
\]
を得る．以上を合わせれば \eqref{eq:law-empirical-rate} が従う．
\end{proof}

このように経験測度の弱収束を使う箇所では，コンパクト性から全ての基礎測度に共通の評価が得られる．\(M\) と \(\ActingGroup{M}\) を固定し，\(\LawImage_M=\Xi_M(\Prob(M))\) とおく．

\begin{theorem}[単点集合上の測度の軌道の連続な復元]\label{thm:law-orbit}
写像 \(\RecoverLaw_M\colon\LawImage_M\to\Prob(\Prob(\K(M)))\) で
\begin{equation}\label{eq:law-recovery}
 \RecoverLaw_M(\Xi_M(\lambda))=\Lambda_M(\lambda)
 \qquad(\lambda\in\Prob(M))
\end{equation}
を満たすものが一意に存在し，この写像は一様連続である．もしも \(T\colon\Kmetric{X}{d}\to\Kmetric{Y}{e}\) が等長同型写像で，\(\Theta\in\LawImage_X,\ T\LawPushforward{}\Theta\in\LawImage_Y\) ならば
\[
 \RecoverLaw_Y(T\LawPushforward{}\Theta)=T\LawPushforward{}\RecoverLaw_X(\Theta)
\]
が成り立つ．
\end{theorem}
\begin{proof}
\NamedRef{命題}{prop:law-two-coordinates} により入力から各 \(\FixedLaw{M}{k}(\lambda)\) が定まる．\eqref{eq:law-empirical-rate} で \(k\to\infty\) とし，次に \(r\downarrow0\) とすれば
\[
 \FixedLaw{M}{k}(\lambda)\Rightarrow\Lambda_M(\lambda)
\]
を得る．従って \(\Xi_M(\lambda)\) が等しければ \(\Lambda_M(\lambda)\) も等しく，\eqref{eq:law-recovery} により \(\RecoverLaw_M\) が一意に定まる．冪空間の等長同型写像で移すと，各原子の質量は変わらず，位置はその像に移る．従って \eqref{eq:law-empirical-section} の制限，像測度，正規化，および総質量零の場合の操作はその写像による像と可換である．弱極限を取っても可換性は保たれる．

最後に連続性を示す．\(\lambda\mapsto\kappa_M(\lambda)\) は連続であり，\((g,\beta)\mapsto g_*\beta\) も連続である．従って \eqref{eq:law-singleton-orbit} より \(\Lambda_M\) は連続である．\(\Prob(\Prob(\K(M)))\) の閉集合 \(K\) に対し，
\[
 \RecoverLaw_M^{-1}(K)=\Xi_M\bigl(\Lambda_M^{-1}(K)\bigr)
\]
である．右辺はコンパクト集合の連続像であるからコンパクトである（\NamedRef{命題}{prop:law-ties}）．従って \(\RecoverLaw_M\) は連続であり，\(\LawImage_M\) もコンパクトなので一様連続である．
\end{proof}

この連続性は法則の像 \(\LawImage_M\) 上での結論である．個々の標本では，点が合流して一つの原子になると，もとの列の長さが分からなくなる．

\begin{corollary}[点間距離と印までの距離の同時像測度]\label{prop:law-read-laws}
\(\mu\in\Prob(X)\)，\(m\ge1\) とし，印の第一成分を有限個 \(E_0,\ldots,E_{k-1}\) 指定する（\(k=0\) も許す）．\(\K(X)\) の距離，部分冪空間 \(\K(E_a)\) と \(\Xi_X(\mu)\) から，\(\mu^{\otimes m}\) による
\[
  \bigl((d(x_i,x_j))_{i<j<m},\ (d(x_i,E_a))_{i<m,\,a<k}\bigr)
\]
の像測度が定まる．
\end{corollary}
\begin{proof}
\NamedRef{定理}{thm:law-orbit} の \(\Lambda_X(\mu)\) に従って \(\beta\) を取り，\(\beta^{\otimes m}\) に従う \(C_0,\ldots,C_{m-1}\) の相互の距離と，各 \(C_i\) から各 \(\K(E_a)\) までの距離を測る．\eqref{eq:law-singleton-orbit} より，これは一つの \(g\in \SourceGroup\) と \(\mu^{\otimes m}\) に従う列について \(C_i=g(\{x_i\})\) としたときの像測度である．\(g\) は各 \(\K(E_a)\) を保つので，\NamedRef{命題}{cit:tuple-point-subhyperspace} より
\[
 \HD{d}(C_i,C_j)=d(x_i,x_j),\qquad
 \min_{B\in\K(E_a)}\HD{d}(C_i,B)=d(x_i,E_a)
\]
が成り立つ．
\end{proof}

\subsection{定理\ref*{thm:law-reconstruct}の証明（軌道間の距離と基礎測度）}\label{subsec:law-recover-proof}
軌道の法則の間の距離は，\eqref{eq:law-base-cost} の最小値に等しい．

\begin{proposition}\label{prop:law-orbit-equality}
任意の \(\mu,\nu\) に対し
\begin{equation}\label{eq:law-orbit-equality}
 W_{1,\Prob(\K(Y))}\bigl(F\LawPushforward{}\Lambda_X(\mu),\Lambda_Y(\nu)\bigr)
       =D_\infty(\mu,\nu)
\end{equation}
が成り立つ．
\end{proposition}
\begin{proof}
\(F \SourceGroup F^{-1}=\TargetGroup\) なので，左辺の二法則は \(F_*\kappa_X(\mu)\) と \(\kappa_Y(\nu)\) をそれぞれ \(m_Y\) で動かした法則である．両軌道の任意の二点間の距離は \eqref{eq:law-orbit-cost} より \(D_\infty(\mu,\nu)\) 以上である．逆に，最小値を実現する \(u\in \TargetGroup\) を取り，\((\TargetGroup,m_Y)\) 上の写像
\[
 v\longmapsto\bigl(v_*F_*\kappa_X(\mu),(vu)_*\kappa_Y(\nu)\bigr)
\]
による像測度を取る．右不変性からこれは両法則の結合であり，各対の距離は \(D_\infty(\mu,\nu)\) である．
\end{proof}

\begin{proof}[定理\ref{thm:law-reconstruct}の証明]
\textup{(\ref{cond:law-law})} を仮定する．\NamedRef{定理}{thm:law-orbit} により \(F\LawPushforward{}\Lambda_X(\mu)=\Lambda_Y(\nu)\) なので，\eqref{eq:law-orbit-equality} から \textup{(\ref{cond:law-zero})} を得る．\textup{(\ref{cond:law-zero})} は \eqref{eq:law-orbit-bound} より \textup{(\ref{cond:law-limit})} と同値であり，\eqref{eq:law-base-cost} より \textup{(\ref{cond:law-map})} とも同値である．

最後に \textup{(\ref{cond:law-map})} の \(f\) を取る．第\ref{subsec:law-main-proof}小節の証明は任意の \(f\in\BaseMaps{F}\) に適用できるので
\[
 F\LawPushforward{}\Xi_X(\mu)=\Xi_Y(f_*\mu)=\Xi_Y(\nu)
\]
となり，\textup{(\ref{cond:law-law})} を得る．
\end{proof}

\begin{corollary}\label{cor:law-recover}
\(\Omega_X\in\Prob(\K(X))\) を \(\SourceGroup\) 不変とする．\(\mu=b_X(\Omega_X),\ \nu=b_Y(F_*\Omega_X)\) とすれば，ある一つの \(u\in \TargetGroup\) について，全ての \(t\ge0\) で
\[
 F_*L_{X,t}(\mu)=u_*L_{Y,t}(\nu)
\]
が成り立つ．
\end{corollary}
\begin{proof}
\((q^{-1})_*\Omega_X=\Omega_X\) なので，\eqref{eq:law-common-lifts} の第一式は \(U(\mu)=\nu\) を与える．同じ式の第二式を用いると \(u=FJ^{-1}\in \TargetGroup\) が求める元である．
\end{proof}

\subsection{順序を記録せずに経験測度を得る方法}
\NamedRef{命題}{prop:law-decode} では，反復する値がどの添字に現れたかまで求めた．軌道の復元には，各値の出現回数だけで足りる．長さ \(m\ge1\) に対し
\begin{equation}\label{eq:law-empirical-code}
 a_m=1-m2^{-m-1},\qquad
 \EmpiricalCode_m(z)=2^{-m-1}\sum_{i<m}\delta_{\{z_i\}}+a_m\delta_{A(z)}
\end{equation}
とおく．第\ref{sec:law-laws}節の混合，\eqref{eq:law-Gamma} の補正，\eqref{eq:law-Xi} の群平均において，\(Q_m\) を \(\EmpiricalCode_m\) に替えたときの法則を \(\EmpiricalLaw_M(\lambda)\) とする．補正に用いる平均測度も \(\EmpiricalCode_m\) から作る．

順序を省いたときは，座標の置換で法則が変わらないことを用いる．

\begin{lemma}\label{lem:law-empirical-permutation}
任意の非空コンパクト距離空間 \(\MetricSpace{Z}{h}\) と正整数 \(m\) を取る．\(Z^m\) 上で座標の全ての置換に関して不変な有限 Borel 測度は，経験測度を取る写像
\[
 V\colon Z^m\to\Prob(Z),\qquad V(z)=m^{-1}\sum_{i<m}\delta_{z_i}
\]
による像測度から一意に定まる．
\end{lemma}
\begin{proof}
任意の \(\varphi\in C(Z^m)\) を全ての座標置換で平均した函数を \(\psi\) とする．二列の経験測度が等しいのは一方が他方の座標置換で得られるときに限るので，\(\psi\) は \(V\) の各ファイバーで一定である．\(V\) はコンパクト空間から像への連続全射なので，像上の連続函数 \(w\) によって \(\psi=w\circ V\) と書ける．従って仮定を満たす測度 \(\alpha\) に対して
\[
 \int\varphi\dd\alpha=\int\psi\dd\alpha=\int w\dd V_*\alpha
\]
となり，結論が従う．
\end{proof}

\begin{proposition}\label{prop:law-empirical-code}
\(\EmpiricalLaw_M\) は弱連続である．\NamedRef{定理}{thm:law-orbit} は \(\Xi_M\) とその像を \(\EmpiricalLaw_M\) とその像に替えても成り立つ．従って \NamedRef{定理}{thm:law-reconstruct} の \textup{(\ref{cond:law-law})} は \(F\LawPushforward{}\EmpiricalLaw_X(\mu)=\EmpiricalLaw_Y(\nu)\) に替えてよい．
\end{proposition}
\begin{proof}
係数は正で和が \(1\) である．質量を置く集合は全て \(A(z)\) の部分集合であり，\(\sum_{m\ge1}m2^{-m}=2\) であるから，\NamedRef{命題}{prop:law-correct} と同じく補正項は質量 \(1/2\) の正測度である．同じ添字の項どうしと値集合の項どうしを結合すると \eqref{eq:law-code-lipschitz} が成り立つ．従って \NamedRef{命題}{prop:law-ties} の証明により弱連続性を得る．

二つ以上の値があるとき，\(\beta=g_*\EmpiricalCode_m(z)\) で質量が \(1/2\) を超える唯一の位置は \(C=g(A(z))\) である．その質量 \(a_m\) から \(m\) が決まる．実際 \(a_1=a_2=3/4\) であるが，長さ \(1\) の標本は必ず一点に集中し，\(m\ge2\) ならば \(a_{m+1}-a_m=(m-1)2^{-m-2}>0\) である．このとき
\begin{equation}\label{eq:law-empirical-read}
 \ReadEmpirical_m(\beta)=\frac{\beta-a_m\delta_C}{1-a_m}
 =\frac1m\sum_{i<m}\delta_{g(\{z_i\})}
\end{equation}
となる．同じ点が何度現れても，その回数に比例した質量が残る．

可測性を確かめる．\(m\ge2\) と \(n\in\Nzero\) に対し，\(\K(M)^{m+1}\) のうち全ての \(i<m\) で \(C_i\) と \(C_m\) の Hausdorff 距離が \(2^{-n}\) 以上となる部分はコンパクトである．これを連続写像
\[
 (C_0,\ldots,C_m)\longmapsto
 2^{-m-1}\sum_{i<m}\delta_{C_i}+a_m\delta_{C_m}
\]
で移した像を \(K_{m,n}\) とする．各像の上で最後の座標 \(C_m\) は最大質量の位置として一意である．コンパクト空間からこの像への連続全射は商写像なので，\(C_m\) は像上で連続に決まる．従って \(\EmpiricalRange_m=\bigcup_{n\in\Nzero}K_{m,n}\) は Borel 集合であり，\(\ReadEmpirical_m\) はその上で Borel 可測である．これらの集合は \(m\) ごとに互いに素で，Dirac 測度を含まない．

従って \(\EmpiricalLaw_M(\lambda)\) を \(\EmpiricalRange_m\) に制限し，\(\ReadEmpirical_m\) で移した測度は，長さ \(m\) の非定数列から得る経験測度の法則に長さの係数を掛けたものである．このときの \((g(\{z_i\}))_{i<m}\) の法則は非定数列に制限しても座標の置換で不変である．\NamedRef{補題}{lem:law-empirical-permutation} を \(Z=\K(M)\) に適用すれば，この制限の下で順序付きの法則が定まる．特に \(m=k+2\) として最初の二座標が異なるものに限り，残りの \(k\) 座標を取ると \eqref{eq:law-empirical-section} と同じ右辺を得る．質量が零ならば一点集中であり，入力がそのまま \(\Lambda_M(\lambda)\) となる．

以上の操作は位置を等長同型写像で移す操作と可換であり，\eqref{eq:law-empirical-rate} により極限は \(\Lambda_M(\lambda)\) である．\NamedRef{定理}{thm:law-orbit} の証明と同じ閉集合の議論から復元写像の一様連続性を得る．これで新しい法則の一致から \eqref{eq:law-orbit-equality} により \textup{(\ref{cond:law-zero})} が従う．逆に \textup{(\ref{cond:law-map})} の \(f\) は \eqref{eq:law-empirical-code} の各項を対応する項に移す．従って補正後の法則も \((I_f)\LawPushforward{}\) で移り，\NamedRef{命題}{prop:law-transfer} より群平均後の法則の一致を得る．
\end{proof}

\subsection{一方の台が有限のときの一つの長さによる判定}
\eqref{eq:law-fixed-law} は長さ \(k\) を固定しているので，点列の値集合には質量を置かずに済む．一方の台が有限ならば，その点数から一つの長さを指定できる．

\begin{theorem}\label{thm:law-finite-length}
もしも \(\mu,\nu\) の少なくとも一方の台が \(n\) 点ならば，任意の整数 \(k\ge\max\{2,n(n+1)/2\}\) に対して
\begin{equation}\label{eq:law-finite-length}
 F\LawPushforward{}\FixedLaw{X}{k}(\mu)=\FixedLaw{Y}{k}(\nu)
 \quad\Longleftrightarrow\quad D_\infty(\mu,\nu)=0
\end{equation}
が成り立つ．
\end{theorem}
\begin{proof}
右辺を仮定すると，\NamedRef{定理}{thm:law-reconstruct} により \(\Xi\) の法則が一致する．\NamedRef{命題}{prop:law-two-coordinates} とその操作の可換性から左辺を得る．

左辺を仮定する．必要ならば \(F\) を \(F^{-1}\) に替え，\(\mu\) の台が \(n\) 点とする．\(\K(Y)\) 上の確率測度
\[
 P=F_*\kappa_X(\mu),\qquad Q=\kappa_Y(\nu)
\]
を取る．\(R=P,Q\) について，\((\TargetGroup\times\K(Y)^k,m_Y\otimes R^{\otimes k})\) 上の写像
\[
 (g,z)\longmapsto(g(z_0),\ldots,g(z_{k-1}))
\]
の像測度を考える．\(F \SourceGroup F^{-1}=\TargetGroup\) なので，これら二つの法則から経験測度を取ると \eqref{eq:law-finite-length} の左辺の二法則になる．両者は座標の置換に関して不変であるから，\NamedRef{補題}{lem:law-empirical-permutation} により順序付きの法則も等しい．

\(k\ge n+1\) なので，列に現れる点がちょうど \(n\) 個である確率は正で，\(n\) 個を超える確率は零である．従って \(Q\) の台も \(n\) 点である．実際，台に \(n+1\) 点があれば，それらの互いに素な開近傍に各一点が入る確率が正である．最初の \(j\) 座標が全て等しい確率は，原子の質量の \(j\) 乗和である．\(1\le j\le n\) についてこの和が両側で等しいので，原子の質量が重複度を含めて一致する．実際，質量を \(p_0,\ldots,p_{n-1}\) とし，\(B(t)=\prod_{i<n}(1-p_i t)\) とおけば
\[
 -t\frac{\mathrm dB}{\mathrm dt}(t)
 =B(t)\sum_{j\ge1}\left(\sum_{i<n}p_i^j\right)t^j
\]
が原点の近傍で成り立ち，\(B(0)=1\) から \(B\) の係数が順に定まる．

\(P\) の台を一度順序付け，その列 \(z=(z_i)_{i<n}\) の \(\TargetGroup\) 軌道を \(O\) とする．これは \(\K(Y)^n\) のコンパクト部分集合である．\(R=P,Q\) と \(w\in O\cap(\supp R)^n\) について \(v_i(w)=R(\{w_i\})\) とおく．各 \(w\) の座標は相異なる．全次数 \(k-n\) 以下の多項式 \(U\) に対して，順序付きの法則から
\begin{equation}\label{eq:law-list-moment}
 \sum_{w\in O\cap(\supp R)^n}\left(\prod_{i<n}v_i(w)\right)U(v(w))
\end{equation}
が定まる．実際，単項式 \(U(v)=\prod_{i<n}v_i^{a_i}\) について，最初の \(n\) 座標が \(O\) に入ることを要求する．続く \(\sum_i a_i\) 座標を順に長さ \(a_i\) ずつに分け，各部分の座標が全て先頭の列の第 \(i\) 座標に等しいことを要求する．これらの条件は共通の \(g\) で保たれるので，独立性によりこの確率が \eqref{eq:law-list-moment} に等しい．

ここで \(p_i=P(\{z_i\})\) とし，\(T_i=\{p_j\mid i\le j<n\}\) とおく．
\[
 U(v)=\prod_{i<n}\ \prod_{a\in T_i\setminus\{p_i\}}
                   \frac{v_i-a}{p_i-a}
\]
とおく．各 \(i\) に対する因子は高々 \(n-1-i\) 個であるから，\(U\) の全次数は \(n(n-1)/2\) 以下であり，これは \(k-n\) 以下である．\(v\) が \(p\) の並べ替えならば，\(v=p\) で \(U(v)=1\) であり，それ以外では最初に異なる \(i\) で \(v_i\in T_i\setminus\{p_i\}\) なので \(U(v)=0\) である．従って \eqref{eq:law-list-moment} は \(P\) で正であり，\(Q\) でも正となる．ゆえに \(Q\) の台を \(w_i=g(z_i)\) と順序付けて \(Q(\{w_i\})=p_i\) とできる \(g\in \TargetGroup\) が存在する．これは \(g_*P=Q\) を意味するので \(D_\infty(\mu,\nu)=0\) を得る．
\end{proof}
\notepart{time}{正の一時刻における復元の限界}\label{part:time}
\section{一方の台が有限の場合の一致時刻}\label{sec:law-finite-time}
hyperspatial liftに戻る．\NamedRef{定理}{thm:law-reconstruct} で \(D_\infty(\mu,\nu)=0\) ならば，\(f_*\mu=\nu\) となる \(f\in\BaseMaps{F}\) を取れる．\NamedRef{定理}{thm:law-variational} の証明で \(J=I_f\) とすれば，全ての \(t\ge0\) について \(D_t(\mu,\nu)=0\) となる．この節では，二測度を先に固定し，一方の台が有限のときに \(D_t(\mu,\nu)=0\) となる時刻の集合を調べる．

\subsection{平均を固定した最大点の台}
有限な確率ベクトル \(p\) の \emph{Shannon エントロピー}を \(\Shannon(p)=-\sum_i p_i\log p_i\) と書く．\(0\log0=0\) とする．確率ベクトル \(p,q\) に対し，\emph{相対エントロピー}を
\[
 \RelEntropy(p\Vert q)=\sum_{i:p_i>0}p_i\log(p_i/q_i)
\]
と書く．\(p_i>0=q_i\) の項があれば値を \(+\infty\) とする．\(\log v\le v-1\) より \(\RelEntropy(p\Vert q)\ge0\) である．

\begin{lemma}\label{lem:law-feasible-support}
\(t\ge0,\ \mu\in\Prob(X),\ \pi\in\Prob(\K(X))\) とする．もしも \(b_X(\pi)=\mu\) ならば
\begin{equation}\label{eq:law-feasible-support}
 \supp\pi\subseteq\supp L_{X,t}(\mu)\subseteq\K(\supp\mu)
\end{equation}
が成り立つ．
\end{lemma}
\begin{proof}
\(\beta=L_{X,t}(\mu),\ S=\supp\mu\) とする．\(0=\mu(X\setminus S)=\int\sigma_A(X\setminus S)\dd\beta(A)\) である．\(A\not\subseteq S\) ならば \(\supp\sigma_A=A\) により被積分函数は正なので，\(\beta\) は閉集合 \(\K(S)\) に集中する．

第一の包含が成り立たないと仮定する．\(\supp\beta\) から正の距離 \(\delta\) 以上離れた集合に \(\pi\) が質量 \(a>0\) を置くように \(\delta\) を取れる．\(0<s<1\) として \(\beta_s=(1-s)\beta+s\pi\) とおく．\(\beta_s\) も平均が \(\mu\) である．尺度 \(2^{-j}<\delta\) を一つ取り，その任意の許容開被覆と核について，番号の周辺確率を \(\beta,\pi,\beta_s\) の順に \(p,q,w=(1-s)p+sq\) とする．この核による相互情報量を \(I(\cdot)\) と書くと，定義式により
\[
 I(\beta_s)=(1-s) I(\beta)+sI(\pi)
          +(1-s)\RelEntropy(p\Vert w)+s\RelEntropy(q\Vert w)
\]
となる．最後の二項の和は，\(w_i>0\) の各番号で
\[
 w_i\,\RelEntropy\left(
       \left(\frac{(1-s)p_i}{w_i},\frac{s q_i}{w_i}\right)
       \,\middle\Vert\,(1-s,s)\right)
\]
を足したものである．先の集合に出会う被覆要素の番号では \(p_i=0\) であり，それらの \(w_i\) の和は少なくとも \(sa\) である．従って最後の二項の和は \(sa\log(1/s)\) 以上となる．下限を取れば，この尺度の被覆情報量は二つの被覆情報量の凸結合より \(sa\log(1/s)\) 以上大きい．他の尺度でも同じ等式と相対エントロピーの非負性から，凸結合以上である．

\eqref{eq:law-penalty} の目的函数を \(V\)，今選んだ尺度の \eqref{eq:law-cover} の係数を \(a_j>0\) と書く．
\[
 V(\beta_s)-V(\beta)\ge s(V(\pi)-V(\beta))+a_j sa\log(1/s)
\]
となり，十分小さい \(s>0\) で右辺が正となる．これは最大性に反する．
\end{proof}

\begin{corollary}\label{cor:law-finite-support}
全ての \(\mu\in\Prob(X)\) と \(t\ge0\) に対し，\(S=\supp\mu\) とすれば
\[
 \iota_X(S)\subseteq\supp L_{X,t}(\mu)
\]
である．もしも \(S\) が有限ならば \(\supp L_{X,t}(\mu)=\K(S)\) である．
\end{corollary}
\begin{proof}
\eqref{eq:law-feasible-support} に \(\pi=\kappa_X(\mu)\) を用いると最初の包含が従う．\(S\) が有限ならば，各 \(A\in\K(S)\) に正の質量 \(\varepsilon\) を置き，残りの平均を単点集合で補う．実際，十分小さい \(\varepsilon>0\) で
\[
 \eta=\mu-\varepsilon\sum_{A\in\K(S)}\sigma_A\ge0,\qquad
 \pi=\varepsilon\sum_{A\in\K(S)}\delta_A+(\iota_X)_*\eta
\]
とすれば，\(\pi\) は平均 \(\mu\) の確率測度であり，その台は \(\K(S)\) である．再び \eqref{eq:law-feasible-support} を用いればよい．
\end{proof}

\subsection{直径の指数函数の積分}
\eqref{eq:law-penalty-bound} では持ち上げの全体を単点集合上に移した．ここではその一部を移し，直径の大きい集合に置く質量を調べる．\(Z=\K(X)\) とし，\eqref{eq:law-cover} の第 \(j\) 項の係数を \(a_j\)，その和を \(\omega=\sum_{j\ge0}a_j\) とする．各尺度での被覆情報量は \(\log N_j(Z)\) 以下なので，
\[
 0\le\Phi_Z\le\sum_{j\ge0}a_j\log N_j(Z)=1-\omega
\]
となる．

\begin{proposition}\label{prop:law-diameter-moment}
任意の \(\mu\in\Prob(X),\ t>0\) に対して \(\beta=L_{X,t}(\mu)\) とおくと
\begin{equation}\label{eq:law-diameter-moment}
 \int_Z\exp\left(\frac{t}{\omega}\MetricDiameter{A}{d}\right)\dd\beta(A)
             \le \exp\left(\frac{1-\omega}{\omega}\right)
\end{equation}
が成り立つ．
\end{proposition}
\begin{proof}
有界な非負の Borel 函数 \(h\) を \(\int h\dd\beta=1\) となるように取り，\(\eta=h\beta\) と書く．\(0<u<1,\ u\|h\|_\infty<1/2\) とし，
\[
 \xi=\frac{\beta-u\eta}{1-u},\qquad
 R_u=\int_Z\left(uh\log h+(1-uh)\log\frac{1-uh}{1-u}\right)\dd\beta
\]
とおく．任意の尺度 \(r>0\) について
\[
 H_r(Z,\beta)\le(1-u)H_r(Z,\xi)+uH_r(Z,\eta)+R_u
\]
である．実際，\(\xi,\eta\) について別々に許容される有限開被覆と核を選ぶ．\(\beta\) に従う \(A\) を取り，確率 \(uh(A)\) で \(\eta\) の側を，残る確率で \(\xi\) の側を選び，選んだ核で番号を取る．二つの被覆を合わせ，番号にはどちらを選んだかも記す．このとき \(\eta\) の側を選ぶ確率は \(u\) であり，それぞれを選んだ下での \(A\) の条件付き分布は \(\eta,\xi\) である．相互情報量を定める式で対数を，側を選ぶ確率の比と各側で番号を選ぶ確率の比の二項に分ける．前者の寄与が \(R_u\)，後者が選んだ二つの核による相互情報量の重み付き和である．両側の下限を取ればよい．

\(\pi=\kappa_X(b_X(\eta))\) とする．\(\beta\) のうち \(u\eta\) を \(u\pi\) に替えても平均は同じである．\eqref{eq:law-penalty} の最大性，上の評価，および凹性から
\[
 \begin{aligned}
 tu\int_Z\MetricDiameter{A}{d}\dd\eta(A)
 &\le\Phi_Z(\beta)-\Phi_Z((1-u)\xi+u\pi)\\
 &\le u(\Phi_Z(\eta)-\Phi_Z(\pi))+\omega R_u
 \end{aligned}
\]
となる．\((1-uh)/(1-u)\) は一様に \(1+O(u)\) で，その積分は \(1\) である．従って \(v\log v\) を \(v=1\) で展開すると，\(R_u=u\int h\log h\dd\beta+O(u^2)\) である．先の不等式を \(u\) で割り，\(u\downarrow0\) とすると
\[
 t\int_Z\MetricDiameter{A}{d}\dd\eta(A)
      \le1-\omega+\omega\int_Z h\log h\dd\beta
\]
を得る．ここで \eqref{eq:law-diameter-moment} の左辺を \(M\) とし，\(h(A)=\exp(t\MetricDiameter{A}{d}/\omega)/M\) を代入すると \(\omega\log M\le1-\omega\) が従う．
\end{proof}

\begin{corollary}\label{cor:law-finite-decay}
\(\mu\) の台が二点以上の有限集合であり，その直径を \(D\)，相異なる二点の距離の最小値を \(\delta\) とする．このとき
\[
 W_{1,\K(X)}(L_{X,t}(\mu),\kappa_X(\mu))
       \le D\exp((1-\omega-t\delta)/\omega)
                       \qquad(t>0)
\]
である．この指数率は距離 \(1\) の二点空間上の一様確率測度で達せられる．
\end{corollary}
\begin{proof}
\NamedRef{系}{cor:law-finite-support} により単点集合でないものの直径は \(\delta\) 以上であり，その確率は \eqref{eq:law-diameter-moment} より \(\exp((1-\omega-t\delta)/\omega)\) 以下である．\NamedRef{命題}{prop:law-penalty-limit} の結合では単点集合での移動距離は零で，他の集合でも \(D\) 以下なので上の不等式を得る．

最後に，距離 \(1\) の二点空間上で \(\mu\) を一様とする．平均が \(\mu\) で，二点集合の質量が \(v\) であれば，各単点集合の質量は \((1-v)/2\) である．どの尺度でも情報量はこの三つの質量の Shannon エントロピーである．従って最大点では \(\omega\log((1-v)/(2v))=t\) を得る．二点集合にある質量だけを二つに等分して単点集合に移せばよく，この質量は全て距離 \(1\) だけ動かす必要がある．従って単点集合上に移す最小費用はちょうど \(v=(1+2\exp(t/\omega))^{-1}\) となる．
\end{proof}

\subsection{有限個の記号による被覆情報量の表示}
次の節でも使えるように，許される二点の組が有限個の記号で決まる場合の被覆情報量を求める．非空コンパクト距離空間 \(\MetricSpace{W}{h}\) の非空閉集合 \(Z\) と，有限集合 \(I\) への Borel 可測な全射 \(s\colon Z\to I\) を取る．\(r>0\) に対し \(h(z,w)<r\) となるかどうかが \(s(z),s(w)\) だけから決まるとする．この不等式が成り立つとき二つの記号は\emph{両立する}という．同じ記号どうしは両立する．どの二つも両立する空でない記号の集合全体を \(\mathcal Q\) とし，
\[
 K=\operatorname{conv}\{\ind_Q\mid Q\in\mathcal Q\}\subseteq[0,1]^I
\]
とおく．ここで \(\ind_Q\) は \(Q\) の指示ベクトルで，\(\operatorname{conv}\) は凸包を表す．

\begin{lemma}\label{lem:law-cover-symbols}
\(\beta\in\Prob(W)\) が \(Z\) に集中するとし，\(p_i=\beta(s^{-1}(i))\) とおく．このとき
\begin{equation}\label{eq:law-symbols}
 H_r(W,\beta)=\min_{v\in K}\sum_{i:p_i>0}p_i\log(1/v_i)
\end{equation}
が成り立つ．\(p_i>0=v_i\) の項は \(+\infty\) とする．右辺は \(p\) について連続かつ凹であり，\(\mathcal Q\) の極大元だけを用いても値は変わらない．
\end{lemma}
\begin{proof}
許容される有限開被覆 \((U_j)_j\) に番号の確率ベクトル \(w\) を一つ与える．各 \(z\) で \(z\in U_j\) となる番号に集中する確率核を \(k(z)\)，その周辺確率を \(u\) とする．相互情報量を \(I(k)\) と書くと
\[
 \int_W\RelEntropy(k(z)\Vert w)\dd\beta(z)
       = I(k)+\RelEntropy(u\Vert w)
\]
である．従って左辺で \(k\) を固定して \(w\) について下限を取ると， \(w=u\) で相互情報量となる．逆に \(w\) を固定すれば，\(w\) を各点を覆う番号に制限して正規化することにより
\begin{equation}\label{eq:law-cover-weights}
 \inf_k\int_W\RelEntropy(k(z)\Vert w)\dd\beta(z)
      =\int_W\log\frac{1}{\sum_{j:z\in U_j}w_j}\dd\beta(z)
\end{equation}
を得る．実際，正規化した確率に対する相対エントロピーが点ごとの余分な項である．分母が零の点ではその点を覆う最初の番号を選ぶ．この選択は可測であり，分母が零の点では両被積分函数を \(+\infty\) と読む．

各 \(U_j\) が \(Z\) 上で含む記号は，ある \(Q_j\in\mathcal Q\) に含まれる．\(v=\sum_j w_j\ind_{Q_j}\) とおけば，\(s(z)=i\) のとき \eqref{eq:law-cover-weights} の分母は \(v_i\) 以下である．これで \eqref{eq:law-symbols} の右辺は左辺以下である．

逆に \(v=\sum_Q w_Q\ind_Q\) を取り，右辺の目的函数が有限とする．\(s^{-1}(Q)\) の任意の二点間の距離は \(r\) 未満であるが，その上限が \(r\) に達することがある．そこで \(\delta>0\) ごとに測度の内部正則性から
\[
 K_Q\subseteq s^{-1}(Q),\qquad \sum_Q\beta(s^{-1}(Q)\setminus K_Q)<\delta
\]
となるコンパクト集合を取る．空でない \(K_Q\) の直径は \(r\) 未満なので，直径 \(r\) 未満の開近傍を取れる．\(0<\varepsilon<1\) とし，これらの近傍に \((1-\varepsilon)w_Q\) を配り，あらかじめ固定した \(W\) の許容開被覆 \(l\) 個の要素に \(\varepsilon/l\) ずつ配る．\(K_Q=\EmptySet\) の分は固定した被覆の任意の要素に加える．\eqref{eq:law-cover-weights} の分母は常に \(\varepsilon/l\) 以上である．除いた集合の和の外では \(s(z)=i\) のとき \((1-\varepsilon)v_i\) 以上である．従って
\[
 H_r(W,\beta)\le\sum_{i:p_i>0}p_i\log(1/v_i)
             -\log(1-\varepsilon)+\delta\log(l/\varepsilon)
\]
となる．先に \(\delta\downarrow0\)，次に \(\varepsilon\downarrow0\) とすれば逆の不等式を得る．

各項は \((p_i,v_i)\) について非負かつ下半連続なので，\(K\) のコンパクト性から最小値の存在と \(p\) に関する下半連続性を得る．各一元集合に正の確率を配ったベクトルを少し混ぜれば，全座標が正の \(v\) に限った下限でも同じ値となる．従って連続な一次函数の下限として上半連続かつ凹である．各 \(Q\) を含む極大元にその重みを移せば \(v_i\) は減らないので，最後の主張も従う．
\end{proof}

\subsection{一時刻で選んだ最小点を使う実解析函数}
\(S=\supp\mu,\ T=\supp\nu\) とし，\(S\) が \(n\) 点とする．ある \(t>0\) で \(D_t(\mu,\nu)=0\) ならば，\NamedRef{命題}{prop:law-orbit-cost} により
\begin{equation}\label{eq:law-one-time}
 J_*L_{X,t}(\mu)=L_{Y,t}(\nu)
\end{equation}
を満たす \(J\in\mathscr J\) が存在する．\NamedRef{系}{cor:law-finite-support} より左辺の台は \(J(\K(S))\) で有限である．右辺の台は \(\iota_Y(T)\) を含むので \(T\) も有限で，再び同じ系により \(J(\K(S))=\K(T)\) となる．\(2^{\Card(S)}-1=2^{\Card(T)}-1\) なので \(T\) も \(n\) 点である．

\(\K(S)\) での制限 \(J|_{\K(S)}\colon\K(S)\to\K(T)\) は有限通りしかない．そのうち一つと，それを実現する一つの \(J\) を固定する．\(N=2^n-1\) として \(\K(S)\) の元を \(A_i\)（\(0\le i<N\)）とし，\(B_i=J(A_i)\) とする．\(v>0\) はベクトルの全座標が正であることを表す．確率単体を \(\Delta_N\) とし，
\[
 \begin{array}{ll}
 M_Xp=\sum_{i<N}p_i\sigma_{A_i},&
 d_{X,i}=\MetricDiameter{A_i}{d},\\
 M_Yp=\sum_{i<N}p_i\sigma_{B_i},&
 d_{Y,i}=\MetricDiameter{B_i}{e}
 \end{array}
\]
とおく．各行列は単点集合に対応する列が標準基底をなすので階数 \(n\) で，各列の和は \(1\) である．\(M_Xp=\mu,\ M_Yp=\nu\) はそれぞれ正の解を持つ（\NamedRef{系}{cor:law-finite-support}）．

各尺度について \NamedRef{補題}{lem:law-cover-symbols} を \(Z=\K(S)\) とし，一点を一つの記号として用いる．\(\K(T)\) についても \(J\) で対応させれば記号間の関係は同じである．また \eqref{eq:law-cover} の係数は周囲の冪空間の被覆数で定まり，\(F\) の等長性から一致する．同じ関係を与える尺度の係数を足し合わせて正数 \(a_j\)（\(0\le j<l\)）とし，\eqref{eq:law-symbols} の凸包を \(K_j\) とする．有限集合の二点間の距離は有限通りなので \(l\) は有限である．両側で共通の函数は
\begin{equation}\label{eq:law-finite-entropy}
 \Phi(p)=\sum_{j<l}a_jH_j(p),\qquad
 H_j(p)=\inf_{v\in K_j,\,v>0}\sum_{i<N}p_i\log(1/v_i)
\end{equation}
となる．最も細かい尺度では \(K_j=\Delta_N\) であり，相対エントロピーの非負性から \(H_j(p)=\Shannon(p)\) である．

\begin{lemma}\label{lem:law-analytic-faces}
\(\Delta_N\) 上の有界な上半連続凹函数を有限個選び，次の性質を満たすようにできる．各函数は単体の相対内部で実解析的であり，座標の和が零の方向に制限した Hessian は負定値である．各 \(p^0\in\Delta_N,\ p^0>0\) において，これらのうち少なくとも一つは \(\Phi\) と値および微分が一致する．
\end{lemma}
\begin{proof}
\(j\) を一つ固定する．\(p>0\) のとき \eqref{eq:law-finite-entropy} の最小点 \(v(p)\) は正で，狭義凸性から一意である．\(p\) の近傍では正の候補との比較により各座標が零から離れるので，コンパクト性と一意性から \(v(p)\) は連続である．\(\sum_i u_i=0\) として
\[
 \sum_i u_i\log(1/v_i(p+u))\le H_j(p+u)-H_j(p)
       \le \sum_i u_i\log(1/v_i(p))
\]
である．これは二つの最小点を互いの最小化に使えばよい．従って \(H_j\) の微分は \((\log(1/v_i(p)))_i\) で表される．

\(v^0=v(p^0)\) を \(K_j\) を定める指示ベクトルの凸結合で表し，正の係数で現れるベクトルのアフィン包を \(E_j\) とする．その方向空間内の各方向には \(v^0\) から両側に少し動ける．実際，係数の和を保ったまま各係数を十分小さく増減すればよい．従って停留条件により
\[
 \sum_i (p_i^0/v_i^0)v_i=1\qquad(v\in E_j)
\]
となる．係数は全て正なので \(E_j\) の正の部分は有界である．\eqref{eq:law-finite-entropy} で \(K_j\) を \(E_j\) に替えた函数を \(\widetilde H_j\) とする．\(v^0\) を試せば上に有界で，\(v_i\) の上界から下にも有界である．また連続な一次函数の下限なので上半連続かつ凹である．

任意の \(p>0\) について，ある \(v_i\) が零に近づけば目的函数は \(+\infty\) に発散する．\(v\) に関する Hessian は対角成分が \(p_i/v_i^2\) の正定値行列である．従ってこの最小点は一意に存在し，\(E_j\) の方向空間の基底に関する停留条件に実解析的陰函数定理を適用すれば \(p\) の実解析函数になる．\(E_j\) が一点ならば定数である．特に \(\widetilde H_j\) も実解析的であり，\(p^0\) では停留条件により最小点が \(v^0\) なので，先の微分の式から値も微分も \(H_j\) と一致する．

最も細かい尺度では \(v^0=p^0\) なので \(E_j\) は \(\Delta_N\) のアフィン包であり，\(\widetilde H_j=\Shannon\) である．従って
\[
 \widetilde\Phi=\sum_{j<l}a_j\widetilde H_j
\]
の Hessian は，この項の方向 \(u\) での二階微分が \(-\sum_i u_i^2/p_i\) であることと他の項の凹性から負定値である．各 \(E_j\) の選び方は有限通りなので，\(p^0\) を動かして得る函数は有限個である．
\end{proof}

\subsection{定理\ref*{thm:law-finite-time}の証明（例外時刻の有限性）}\label{subsec:law-finite-time-proof}
証明では補助函数を固定したまま時刻を動かす．元の最小点 \(v(p)\) が属する面が変わる時刻を求める必要はない．

\begin{proof}[定理\ref{thm:law-finite-time}の証明]
\(D_\infty(\mu,\nu)=0\) の場合は本節の初めに示した．以下 \(D_\infty(\mu,\nu)>0\) とする．必要ならば \(F^{-1}\) を用いて \(S\) が有限としてよい．実際，\(J\mapsto J^{-1}\) は両向きの印を保つ写像全体を対応させ，費用は変わらない．

正の一致時刻が無限個あると仮定する．\eqref{eq:law-orbit-bound} よりその全てが閉区間 \([0,2/D_\infty(\mu,\nu)]\) に入る．前小節の制限 \(J|_{\K(S)}\) が共通の時刻を無限個取る．これらの時刻ごとに，\eqref{eq:law-one-time} の両側で共通の正の確率ベクトルを \(p^0\) とし，\NamedRef{補題}{lem:law-analytic-faces} で値と微分が一致する函数を取る．一つの \(\widetilde\Phi\) が無限個の時刻で使える．

この \(\widetilde\Phi\) について，任意の \(s\in\R\) に対し \(\Delta_N\) 内で
\[
 \begin{aligned}
 p_X(s)&=\operatorname*{arg\,max}_{M_Xp=\mu}
               \{\widetilde\Phi(p)-s\,d_X\cdot p\},\\
 p_Y(s)&=\operatorname*{arg\,max}_{M_Yp=\nu}
               \{\widetilde\Phi(p)-s\,d_Y\cdot p\}
 \end{aligned}
\]
を定める．両最大点は一意に存在し，全座標が正である．実際，制約集合のコンパクト性と上半連続性から最大点がある．零座標があれば正の許容点を割合 \(u>0\) で混ぜると，Shannon エントロピーの項は正の定数倍の \(u\log(1/u)\) と \(O(u)\) との和だけ増える．他の凹函数の減少は両端の値を用いて \(O(u)\) で抑えられる．従って最大点の全座標は正であり，一意性は負定値性による．各制約の方向空間 \(\ker M_X,\ker M_Y\) の基底に関する停留条件の微分は，制限した Hessian である．ゆえに実解析的陰函数定理と一意性により \(p_X,p_Y\) は \(\R\) 上で実解析的である．方向空間が零ならば解は定数である．

選んだ各一致時刻 \(t\) で，\(p^0\) は元の制約付き最大化の停留条件を両側で満たす．微分が一致するので，凹性より \(p_X(t)=p_Y(t)=p^0\) である．このような時刻は上の閉区間に集積点を持つ．従って実解析函数の一致定理により \(p_X(s)=p_Y(s)\) が全ての \(s\in\R\) で成り立つ．ここで \(s=0\) も実解析性の成立する開区間の内点である．

一方，直径の期待値を零にする許容点は，各側で \(\kappa_X(\mu),\kappa_Y(\nu)\) に対応するものだけである．実際，直径が零の非空集合は単点集合で，その質量は平均から決まる．これらと比較すれば，\(s>0\) で
\[
 0\le s\,d_X\cdot p_X(s)\le\sup_{\Delta_N}\widetilde\Phi-\inf_{\Delta_N}\widetilde\Phi
\]
となり，\(Y\) 側も同様である．従って \(s\to\infty\) で各最大点の全ての集積点は対応する単点集合上の測度を与える．共通の座標で両最大点が等しいので \(J_*\kappa_X(\mu)=\kappa_Y(\nu)\) を得る．これは \(D_\infty(\mu,\nu)>0\) に反する．
\end{proof}

\begin{corollary}\label{cor:law-atomless-time}
\(\mu,\nu\) を固定し，少なくとも一方の台が有限とする．\((0,\infty)\) 上の無原子的な Borel 確率測度に従って \(t\) を一度選べば，確率 \(1\) で
\[
 D_t(\mu,\nu)=0\quad\Longleftrightarrow\quad D_\infty(\mu,\nu)=0
\]
となる．
\end{corollary}
\begin{proof}
\NamedRef{定理}{thm:law-finite-time} により同値性が成り立たない時刻は有限個なので，その集合の測度は零である．
\end{proof}

\subsection{有限な台での実数値函数の比較}
一つの時刻を指定し，その時刻に全ての測度を判定できるかを考える．非空有限集合 \(S\subseteq X\) と実数値函数 \(a\colon S\to\R\) について
\begin{equation}\label{eq:law-finite-function}
 h_a(A)=\int_A a\dd\sigma_A-\MetricDiameter{A}{d}
                    \qquad(A\in\K(S))
\end{equation}
とおく．\(Y\) でも同じ記法を使う．

\begin{proposition}\label{prop:law-finite-function}
\(t>0\) と非空有限集合 \(S\subseteq X\) を固定する．次の二条件は同値である．
\begin{enumerate}
\renewcommand{\theenumi}{\roman{enumi}}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
 \item\label{cond:law-fixed-test} \(\supp\mu=S\) となる任意の \(\mu\in\Prob(X)\) と任意の \(\nu\in\Prob(Y)\) について，もしも \(D_t(\mu,\nu)=0\) ならば \(D_\infty(\mu,\nu)=0\) である．
 \item\label{cond:law-fixed-function} \(J\in\mathscr J\) と，\(J(\K(S))=\K(T)\) となる非空有限集合 \(T\subseteq Y\) を任意に取る．もしも \(a\colon S\to\R,\ b\colon T\to\R\) が
 \[
  h_a(A)=h_b(J(A))\qquad(A\in\K(S))
 \]
 を満たすならば，ある \(f\in\BaseMaps{F}\) が \(f(S)=T\) および \(a=b\circ f\) を満たす．
\end{enumerate}
特に，条件 \textup{(\ref{cond:law-fixed-test})} の成否は正の時刻 \(t\) の選び方によらない．
\end{proposition}
\begin{proof}
\(J,S,T\) を \textup{(\ref{cond:law-fixed-function})} の通りとする．\(\K(S)\) 上で各点の質量が正である確率測度 \(\beta\) に対し，\eqref{eq:law-finite-entropy} の微分を表すベクトルを
\[
 g_\beta(A)=\sum_{j<l}a_j\log(1/v_{j,A}(\beta))
\]
と取る．ここで \(v_j(\beta)\) は \(H_j(\beta)\) の一意な最小点であり，微分の式は \NamedRef{補題}{lem:law-analytic-faces} の証明で得た．\(\gamma=J_*\beta\) とすれば，最小点の一意性から \(g_\gamma\circ J=g_\beta\) である．この式は \(\K(S)\) を \(\K(T)\) に移す他の冪空間の等長同型写像についても成り立つ．

\(\pi\in\Prob(\K(S))\) を変数として
\begin{equation}\label{eq:law-finite-free}
 \Phi_{\K(X)}(\pi)+t\int_{\K(S)}h_a\dd\pi
\end{equation}
を考える．ここでは包含写像により \(\pi\) を \(\K(X)\) 上の測度ともみなす．\NamedRef{命題}{cit:law-cover} より最大点は一意に存在する．\NamedRef{定理}{thm:law-finite-time} の証明と同じく全座標が正の点と混合すれば，最も細かい尺度の Shannon エントロピーの項により，最大点の各座標は正である．従って \(\beta\) がこの最大点であることと，\(g_\beta+t h_a\) が一定であることは同値である．実際，単体内の任意の方向で両側の微分が取れ，逆に停留条件から凹性によって最大性が従う．

\textup{(\ref{cond:law-fixed-function})} を仮定し，\(D_t(\mu,\nu)=0,\ \supp\mu=S\) とする．\eqref{eq:law-one-time} を満たす \(J\) を取り，\(T=\supp\nu\) とすると，\(T\) は有限で \(J(\K(S))=\K(T)\) である．\(\beta=L_{X,t}(\mu),\ \gamma=L_{Y,t}(\nu)\) とする．各 \(A\in\K(S)\) に対し
\[
 \delta_A-\sum_{x\in A}\sigma_A(\{x\})\delta_{\{x\}}
\]
の方向に動かすと平均は変わらない．\NamedRef{系}{cor:law-finite-support} より両側に動けるので，\eqref{eq:law-penalty} の微分を取ると
\[
  g_\beta(A)-t\MetricDiameter{A}{d}
       =\sum_{x\in A}\sigma_A(\{x\})g_\beta(\{x\})
\]
となる．\(a(x)=-g_\beta(\{x\})/t,\ b(y)=-g_\gamma(\{y\})/t\) とおけば \(h_a=-g_\beta/t,\ h_b=-g_\gamma/t\) である．従って \(h_a=h_b\circ J\) であり，\(\beta,\gamma\) はそれぞれ \eqref{eq:law-finite-free} とその \(Y\) 側の最大点である．仮定の \(f\) によって \(h_a=h_b\circ I_f\) なので，最大点の一意性により \((I_f)_*\beta=\gamma\) を得る．平均を取れば \(f_*\mu=\nu\) となる．

次に \textup{(\ref{cond:law-fixed-test})} を仮定して，\textup{(\ref{cond:law-fixed-function})} の \(J,S,T,a,b\) を取る．\eqref{eq:law-finite-free} とその \(Y\) 側の最大点を \(\beta,\gamma\) とする．\(h_a=h_b\circ J\) より \(J_*\beta=\gamma\) である．\(\mu=b_X(\beta),\ \nu=b_Y(\gamma)\) とおく．各単点集合にも正の質量があるので \(\supp\mu=S,\ \supp\nu=T\) となる．平均が \(\mu\) の測度は全て \(\K(S)\) に集中し，平均を固定すると \eqref{eq:law-finite-free} と \eqref{eq:law-penalty} の差は定数 \(t\int_S a\dd\mu\) になる．よって \(\beta=L_{X,t}(\mu)\) であり，同様に \(\gamma=L_{Y,t}(\nu)\) である．これで \(D_t(\mu,\nu)=0\) を得る．

仮定と \NamedRef{定理}{thm:law-reconstruct} より \(f_*\mu=\nu\) である \(f\in\BaseMaps{F}\) が存在する．従って \(f(S)=T\) であり，\eqref{eq:law-common-lifts} より \((I_f)_*\beta=\gamma\) である．\(g_\beta+t h_a\) と \(g_\gamma+t h_b\) は \(J\) で対応するから同じ定数である．しかも \(g_\beta=g_\gamma\circ I_f\) なので \(h_a=h_b\circ I_f\) となる．これを各単点集合に使うと \(a=b\circ f\) を得る．
\end{proof}

\begin{corollary}[有限等距離空間での一時刻による判定]\label{cor:law-equilateral-time}
もしも \(X\) が有限等距離空間ならば，全ての \(\mu,\nu\) と全ての \(t>0\) について，\(D_t(\mu,\nu)=0\) と \(D_\infty(\mu,\nu)=0\) は同値である．
\end{corollary}
\begin{proof}
\NamedRef{系}{cor:law-geometric} により \(X,Y\) は等長同型である．一点の場合は明らかなので，二点以上とし，共通の辺長を \(c>0\) とする．\NamedRef{命題}{prop:law-finite-function} の \textup{(\ref{cond:law-fixed-function})} を示す．

等距離空間では，任意の置換が等長なので \(\sigma_A\) は一様である．従って \(h_a(A)\) は一点ならばその点での値，二点以上ならばそれらの値の平均から \(c\) を引いたものである．任意の非空集合 \(D\subseteq S\) に対し，\(\K(D)\) 上の \(h_a\) の値の多重集合から，\(D\) 上の \(a\) の値の多重集合が定まることを示す．

既に大きい方から取り出した値を，重複する値も区別して \(w_i\)（\(0\le i<k\)）とする．これらだけで作る全ての値を重複度込みで除く．まだ値が残っていれば，残った値の最大値 \(M\) と，未回収の \(a\) の値の最大値 \(z\) の間に
\[
 M=\max\left(\{z\}\cup
    \left\{\frac{z+\sum_{i\in U}w_i}{1+\Card(U)}-c
         \ \mid \ \EmptySet\ne U\subseteq\{i\mid 0\le i<k\}\right\}\right)
\]
が成り立つ．右辺の各項は実際に残っている．逆に，\(z\) より大きい値には回収済みの点も現れる．未回収の点を一つだけ残して他の未回収の点を取り除けば，取り除く値は全て平均未満なので平均は下がらない．最後の一点を値 \(z\) の点に替えても同様である．右辺は \(z\) に関して狭義増加なので，\(M\) から \(z\) が定まる．\(k=0\) から始めて全ての値を得る．

\(F\) の印の任意の部分族について，両側の交わりを \(E,L\) とする．空の族では \(E=X,\ L=Y\) とする．\(J\) は \(\K(E)\) を \(\K(L)\) に移し，\(\K(E\cap S)\) を \(\K(L\cap T)\) に移す．従って \(\Card(E)=\Card(L)\) であり，上の議論より \(E\cap S\) での \(a\) と \(L\cap T\) での \(b\) の値の多重集合は等しい．空の交わりについては両方とも空である．印は有限個なので，包除原理により，どの印に属するかを指定した上でも，各値の出現回数と台の外の点数は両側で等しい．各組の中で全単射を取り，合わせれば，全ての印と台と値を保つ全単射を得る．この写像は等長なので結論が従う．
\end{proof}

一般の有限な台で，選択にも二測度にもよらず全ての正の時刻で同値性が成り立つかどうかは，ここでの議論からは分からない．
\section{収束列の極限点に置く質量と被覆情報量}\label{sec:law-boundary}
任意に固定した \NamedRef{系}{prop:law-selector} の選択に対し，一つの正の時刻で持ち上げが対応しても基礎測度が対応しない例を構成する．基礎の等長自己同型群は自明にしておく．二つの収束列を取り，それぞれの列と一点を合わせた二つの部分に同時に出会う集合の一部を動かす．この交換を持ち上げに反映させるため，極限点に置く質量に応じて目的函数を変える．

\subsection{選択に応じた収束列の構成}
\(i=0,1\) として
\[
 \begin{gathered}
 U_i=\{p_i\}\cup\{x_{i,n}\mid n\in\Nzero\},\qquad
 P_i=U_i\cup\{z_i\},\qquad B_i=P_i\cup\{y_i\},\\
 X=B_0\cup B_1\cup\{o\}
 \end{gathered}
\]
とおく．ここに現れた点は全て異なるとする．\(j_n\ge3(n+1)\) を満たす狭義増加整数列を取り，\(b_n=2^{-j_n},\ 0<\delta_n\le b_n/2\) とする．\(X\) に
\begin{equation}\label{eq:law-boundary-space}
 \begin{gathered}
 d(p_i,x_{i,n})=b_n,\qquad d(x_{i,l},x_{i,n})=b_l\quad(l<n),\\
 d(z_i,u)=9/16\quad(u\in U_i),\qquad d(y_i,v)=5/8\quad(v\in P_i),\\
 d(v_0,v_1)=3/4\quad(v_0\in B_0,\ v_1\in B_1),\\
 d(o,p_i)=d(o,z_i)=1,\qquad d(o,x_{i,n})=1-\delta_n,\\
 d(o,y_0)=7/8,\qquad d(o,y_1)=13/16
 \end{gathered}
\end{equation}
で距離を定める．実際，\(B_0\cup B_1\) の距離は超距離で，この部分の任意の二点から \(o\) までの距離の差の絶対値は二点間の距離以下であり，和は二点間の距離以上である．\(x_{i,n}\to p_i\) より \(\MetricSpace{X}{d}\) はコンパクトであり，非孤立点は \(p_0,p_1\) だけである．

\(i=0,1,\ n\in\Nzero\) に対し
\[
 D_{i,n}=\{p_i\}\cup\{x_{i,l}\mid l\ge n\},\qquad r_n=2^{-n-1}
\]
とおく．\(X^{(n)}\) は両側で \(l\ge n\) の \(x_{i,l}\) を除いた有限部分空間とし，\(\pi_n\colon X\to X^{(n)}\) は各 \(D_{i,n}\) を \(p_i\) に移し，他の点を固定する写像とする．有限集合上の符号付き測度について \(\|\cdot\|_1\) は各点での質量の絶対値の和を表す．

\begin{lemma}\label{lem:law-select-tail}
\(j_n,\delta_n\) を，全ての \(A\in\K(X),\ n\in\Nzero\) および \(i=0,1\) について
\begin{align}
 \|(\pi_n)_*\sigma_A-\sigma_{\pi_n(A)}\|_1 &\le r_n^2,\label{eq:law-select-tail}\\
 p_i,x_{i,n}\in A\quad&\Longrightarrow\quad
 \abs{\sigma_A(D_{i,n+1})-\sigma_A(\{x_{i,n}\})}\le r_n
 \label{eq:law-select-pair}
\end{align}
となるように選べる．
\end{lemma}
\begin{proof}
\(X^{(n)}\) まで定めたとする．まず \(b_n\) を十分小さく選べば，以後の選び方と \(A\) によらず \eqref{eq:law-select-tail} が成り立つことを示す．そうでなければ \(b_n\to0\) となる反例の列がある．ここで \(n\) は固定している．これらの空間を共通の \(X^{(n)}\) で貼り合わせる．異なる空間の点の間の距離は，共通部分の一点を経由する長さの最小値とする．共通部分で距離が一致するので，三角不等式が成り立ち各空間の距離は保たれる．また各空間の全点が有限集合 \(X^{(n)}\) から距離 \(b_n\) 以下にあるので，貼り合わせた空間はコンパクトである．実際，空間の番号が発散する列は共通部分の一点に収束する部分列を持つ．

各反例の集合を \(A\) と書く．部分列を取って \(\pi_n(A)=B\) を一定とすれば，\(A\) は共通空間で \(B\) に Hausdorff 収束する．\NamedRef{系}{prop:law-selector} より \(\sigma_A\Rightarrow\sigma_B\) となり，\(\pi_n\) の移動距離も零に収束するので \((\pi_n)_*\sigma_A\Rightarrow\sigma_B\) を得る．固定した有限集合上ではこの収束は \(\|\cdot\|_1\) での収束であり，矛盾する．

次に \(b_n\) を固定し，\(X^{(n+1)}\) で一時的に \(\delta_n=0\) とする．\(p_i,x_{i,n}\) をともに含むどの部分集合でも両点の交換は等長自己同型写像であり，両点の質量は等しい．\(\delta_n>0\) を十分小さくすれば，全てのそのような部分集合で両質量の差の絶対値は \(r_n/2\) 以下になる．実際，各点から全点への距離を並べたベクトルを用いると，各有限空間は同じ有限次元の最大ノルム空間の有界閉集合に等長に埋め込まれ，\(\delta_n\downarrow0\) のとき各点が対応する点に収束する．極限で相異なる点は分離しているから，\NamedRef{系}{prop:law-selector} より各点の質量が収束する．部分集合は有限個しかない．

この手順を繰り返す．\(\pi_{n+1}^{-1}(\{p_i\})=D_{i,n+1}\) であり，次の段での \eqref{eq:law-select-tail} による誤差は \(r_{n+1}^2\le r_n/2\) なので \eqref{eq:law-select-pair} を得る．
\end{proof}

\begin{corollary}\label{cor:law-split}
\(A\in\K(X),\ p_i\in A\) とする．もしも \(p_i\) が \(A\) の非孤立点ならば \(\sigma_A(\{p_i\})=0\) である．もしも \(p_i\) が \(A\) の孤立点ならば，\(A_n=A\cup\{x_{i,n}\}\) とおくと
\begin{equation}\label{eq:law-split-atom}
 \lim_{n\to\infty}\sigma_{A_n}(\{x_{i,n}\})=\tfrac12\sigma_A(\{p_i\})>0
\end{equation}
が成り立つ．
\end{corollary}
\begin{proof}
非孤立の場合は \(x_{i,n}\in A\) となる添字が無限個ある．その添字に沿って \eqref{eq:law-select-pair} で \(\sigma_A(\{x_{i,n}\})\to0\) となり，\(D_{i,n+1}\) が \(p_i\) を含むので結論が従う．孤立する場合は \(A\cap D_{i,l}=\{p_i\}\) となる \(l\) を固定する．\(n\ge l\) のとき \(A_n\cap D_{i,l}=\{p_i,x_{i,n}\}\) である．\(D_{i,l}\) は開かつ閉なので，弱連続性によりこの二点の質量の和は \(\sigma_A(\{p_i\})\) に収束する．\eqref{eq:law-select-pair} を \(A_n\) に使うと差は零に収束する．\(\supp\sigma_A=A\) より極限の質量は正である．
\end{proof}

\subsection{基礎空間と冪空間の等長自己同型}
\(P_0\cup P_1\) に限れば，二つの写しを入れ替える等長対合 \(\tau\) がある．\(Z=\K(X)\) とし，
\begin{equation}\label{eq:law-counter-map}
 \begin{gathered}
 \mathscr Q=\{A\in\K(P_0\cup P_1)\mid A\cap P_i\ne\EmptySet\ (i=0,1)\},\\
 F(A)=
 \begin{cases}
   \tau(A)&(A\in\mathscr Q),\\
   A&(A\notin\mathscr Q)
 \end{cases}
 \end{gathered}
\end{equation}
と定める．

\begin{lemma}\label{lem:law-rigid-base}
\(\MetricSpace{X}{d}\) の等長自己同型写像は恒等写像だけである．
\end{lemma}
\begin{proof}
等長自己同型写像は二つの非孤立点を置換する．両点から距離 \(1\) にある唯一の点 \(o\) は固定される．\(p_i\) から距離 \(5/8\) の点は \(y_i\) だけなので，\(p_0,p_1\) を交換すれば \(y_0,y_1\) も交換することになる．しかし \(d(o,y_0)\ne d(o,y_1)\) なのでこれはできない．各 \(p_i\) の開 \(3/4\) 球は \(B_i\) であり，その中の点から \(p_i\) までの距離は互いに異なる．従って全点が固定される．
\end{proof}

\begin{lemma}\label{lem:law-partial-swap}
\eqref{eq:law-counter-map} の \(F\) は \(\Kmetric{X}{d}\) の全ての単点集合を固定する等長対合である．
\end{lemma}
\begin{proof}
\(\tau\) は \(\mathscr Q\) を保ち，単点集合は \(\mathscr Q\) に入らないので，\(A\in\mathscr Q,\ D\notin\mathscr Q\) のときの距離だけを調べればよい．\(o\notin D\) とする．\(D\) が \(B_0,B_1\) の一方だけに出会えば距離は \(3/4\) である．両方に出会えば少なくとも一つの \(y_i\) が \(D\) に属すので，距離は \(5/8\) である．従ってどちらも \(A\) によらない．

\(D=\{o\}\) のとき距離は \(\max_{a\in A}d(o,a)\) である．\(o\in D,\ D\ne\{o\}\) ならば，\(o\) 以外の各点から相手までの距離が \(3/4\) 以下なので距離は \(\min_{a\in A}d(o,a)\) である．\(d(o,\tau(a))=d(o,a)\) より，いずれも \(A\) を \(\tau(A)\) に替えて変わらない．
\end{proof}

\subsection{二点間の距離が尺度に等しい場合の被覆情報量}
第零尺度で用いる二つの集合を
\[
 H=\{p_0,z_0,p_1,z_1\},\qquad V=X\setminus(H\cup\{o\})
\]
とおく．各 \(A\in Z\) が \(H,\{o\},V\) のどれに出会うかにより記号 \(s(A)\) を次の表のように定める．
\[
\begin{array}{c|l}
 s(A)& A\text{ の条件}\\ \hline
 \mathsf L&A\subseteq H\\
 \mathsf R&A=\{o\}\\
 \mathsf B&o\notin A,\quad A\cap H\ne\EmptySet,\quad A\cap V\ne\EmptySet\\
 \mathsf C&o\in A,\quad A\cap H=\EmptySet,\quad A\cap V\ne\EmptySet\\
 \mathsf D&o\in A,\quad A\cap H\ne\EmptySet\\
 \mathsf N&A\subseteq V
\end{array}
\]
この写像は Borel 可測であり，\(s(F(A))=s(A)\) が全ての \(A\in Z\) で成り立つ．

\begin{lemma}\label{lem:law-six-symbols}
\(Z\) の二点の Hausdorff 距離が \(1\) 未満であることは，二つの記号の組が順序を除き次の五組
\begin{equation}\label{eq:law-incompatible}
 \mathsf L\mathsf R,\quad\mathsf L\mathsf C,\quad\mathsf L\mathsf D,\quad
 \mathsf R\mathsf B,\quad\mathsf R\mathsf D
\end{equation}
のいずれにも当たらないことと同値である．
\end{lemma}
\begin{proof}
距離 \(1\) の二点は \(o\) と \(H\) の一点に限られる．二集合の Hausdorff 距離が \(1\) となるのは，一方のある点が他方の全点から距離 \(1\) にある場合に限る．その点が \(o\) ならば他方は \(\mathsf L\) で，一方は \(\mathsf R,\mathsf C,\mathsf D\) のいずれかである．その点が \(H\) の点ならば他方は \(\mathsf R\) で，一方は \(\mathsf L,\mathsf B,\mathsf D\) のいずれかである．これらの組では実際に距離が \(1\) なので \eqref{eq:law-incompatible} を得る．
\end{proof}

以上により \(H_1\) は \NamedRef{補題}{lem:law-cover-symbols} で \(s(A)\) の確率から計算できる．\(j\ge1\) では，基礎の距離が \(2^{-j}\) 未満であることは同値関係である．\(o\) と各 \(z_i,y_i\) および \(j_n\le j\) を満たす各 \(x_{i,n}\) が一点ずつの類となり，各 \(U_i\) の残りが一つずつの類となる．従って基礎の類の個数は
\[
 m_j=7+2\Card\{n\mid j_n\le j\}\le7+2j/3
\]
である．冪空間で距離が \(2^{-j}\) 未満となる条件は，出会う基礎の類が一致することである．この有限開閉分割を \(\mathcal P_j\) とし，\(A\) の属する類を \(\mathcal P_j(A)\) と書く．\NamedRef{補題}{lem:law-cover-symbols} により \(H_{2^{-j}}(Z,\beta)=\Shannon(\beta_{\mathcal P_j})\) である．ここで \(\beta_{\mathcal P_j}\) は各類の質量を並べたベクトルである．

\eqref{eq:law-cover} での \(Z\) の係数を \(a_j\) とし，
\[
 \rho_j=a_j/a_0\quad(j\ge1),\qquad \rho=\sum_{j\ge1}\rho_j
\]
とおく．\(N_j(Z)\ge N_0(Z)\) より \(\rho_j\le2^{-j}\) であり，\(0<\rho\le1\) である．

\subsection{三点集合に置く質量と外点に対する係数}
ここで選ぶ係数は有限個の点からなる空間における質量で決める．\(A_i=\{p_i,z_0,z_1\}\)（\(i=0,1\)）とし，
\begin{equation}\label{eq:law-two-masses}
 \alpha=\sigma_{A_0}(\{p_0\}),\qquad
 \zeta=\max_{D\in\K(H)}\sigma_{D\cup\{o\}}(\{o\})
\end{equation}
とおく．\(A_i\) の二点 \(p_i,z_i\) と，二つの三点集合の間の対称性により
\[
 0<\sigma_{A_i}(\{p_i\})=\sigma_{A_i}(\{z_i\})=\alpha<1/2
\]
である．一方，\(\{z_0,o\}\) では両点の質量は等しい．どの \(D\cup\{o\}\) でも \(D\) の質量が正で，\(D\) は有限通りなので \(1/2\le\zeta<1\) である．

そこで，正の数 \(c_0,c_1\) を
\[
        \frac{2\zeta}{1+\rho}<c_0<c_1<\frac{\zeta}{(1+\rho)\alpha}
\]
となるように固定し，\(\varepsilon>0\) を
\begin{equation}\label{eq:law-two-prices}
 \alpha c_1<\frac{\zeta-\varepsilon}{1+\rho},\qquad
 \frac{\zeta+\varepsilon}{1+\rho}<\frac{c_0}{2},\qquad
 2\varepsilon<\frac{1-\zeta}{1+\rho}
\end{equation}
となるように取る．最初の二条件は二つの三点集合における費用の比較に，最後の条件は \(o\) を含む集合を覆う確率の評価に使う．

\begin{lemma}\label{lem:law-reward}
\(X\) 上の連続函数 \(\psi\) を，\(\psi(o)=1,\ \psi|_H=0\) で，他の点では非正となり，次の条件を満たすように選べる．
\begin{enumerate}
 \item\label{cond:law-reward-tail} \(P_0\cup P_1\) 上で \(\psi\circ\tau=\psi\) であり，十分大きい \(n\) で \(\psi(x_{i,n})=0\) である．
 \item\label{cond:law-reward-bound} もしも \(A\in Z\) が \(o\) とそれ以外の点を含むならば
 \begin{equation}\label{eq:law-reward}
  \int_X\psi\dd\sigma_A\le\zeta+\varepsilon
 \end{equation}
 である．
\end{enumerate}
\end{lemma}
\begin{proof}
\(E_m=\{y_0,y_1\}\cup\{x_{i,n}\mid i=0,1,\ 0\le n<m\}\) とおく．ある \(m\) を取れば，\(o\) と他の点を含み \(E_m\) に出会わない全ての \(A\) に対して \(\sigma_A(\{o\})\le\zeta+\varepsilon\) となる．実際，そうでなければ \(m\to\infty\) として反例の収束部分列を取る．極限は \(D\in\K(H)\) により \(D\cup\{o\}\) と書ける．各 \(E_m\) と \(\{o\}\) が開かつ閉であることを用いた．弱連続性から \(\sigma_{D\cup\{o\}}(\{o\})\ge\zeta+\varepsilon\) となり，矛盾する．

この \(m\) で \(E_m\) に出会う集合の全体はコンパクトで，その上で \(A\mapsto\sigma_A(E_m)\) は連続かつ正である．従って十分大きい \(b>0\) を取り，\(\psi=\ind_{\{o\}}-b\ind_{E_m}\) とすればよい．
\end{proof}

\subsection{極限点に置く質量を含む変分問題}
\NamedRef{補題}{lem:law-reward} の \(\psi\) を固定する．\(X\) 上の連続函数 \(w\) を \(w(x_{i,n})=r_n/100\)，他の点では \(w=0\) と定める．\(t\ge0,\ T=t/a_0,\ r>0\) とする．\(\mathbf c=(c_0,c_1)\) に対し
\begin{equation}\label{eq:law-point-cost}
 b_{\mathbf c}(A)=T\MetricDiameter{A}{d}
       +r\sum_{i=0,1} c_i\sigma_A(\{p_i\})-\int_X (w+r\psi)\dd\sigma_A
\end{equation}
とおく．以下では \(b_{\mathbf c}\) とこれを用いる目的函数の記号で \(T,r\) を省く．二係数を交換した \(\mathbf d=(c_1,c_0)\) についても同様に定める．

\(Z\) 上の確率測度について
\begin{equation}\label{eq:law-point-objective}
 \mathcal V_{\mathbf c}(\beta)=H_1(Z,\beta)
       +\sum_{j\ge1}\rho_j\Shannon(\beta_{\mathcal P_j})
       -\int_Z b_{\mathbf c}\dd\beta
\end{equation}
を最大化する．平均 \(b_X(\beta)\) を固定すれば，\eqref{eq:law-point-cost} の後二項の積分が一定なので，\eqref{eq:law-point-objective} の最大化は \eqref{eq:law-penalty} の最大化に等しい．ここでは平均の制約を課さずに最大点を求め，後でその平均を取る．

\(\sigma_A(\{p_i\})\) は \(A\) の連続函数とは限らない．そこで記号の有限集合を離散空間とし，グラフの閉包
\[
 \widetilde Z=\cl(\{(A,s(A))\mid A\in Z\})
\]
を用いる．その第一射影を \(\varpi\) とする．\((A,s)\in\widetilde Z\) では \(s\) は \(s(A)\) と異なることがある．例えば \(\{p_i,x_{i,n}\}\to\{p_i\}\) より \((\{p_i\},\mathsf B)\in\widetilde Z\) である．\eqref{eq:law-point-cost} で \(\sigma_A(\{p_i\})\) を
\begin{equation}\label{eq:law-relaxed-atom}
 l_i(A,s)=\ind_{\{s=\mathsf L\}}\sigma_A(U_i)
\end{equation}
に替えた函数を \(\widetilde b_{\mathbf c}\) とする．\(U_i\) が開かつ閉なので \(\widetilde b_{\mathbf c}\) は連続である．また \(s=\mathsf L\) ならば \(A\subseteq H\) なので，常に \(l_i(A,s)\le\sigma_A(\{p_i\})\) である．

\(\widetilde Z\) 上の確率測度 \(\widetilde\beta\) に対し，\eqref{eq:law-point-objective} の第零尺度では添えた記号 \(s\) の質量を \eqref{eq:law-symbols} に使い，細かい尺度では \(\beta=\varpi_*\widetilde\beta\) の分割質量を使い，最後に \(\int\widetilde b_{\mathbf c}\dd\widetilde\beta\) を引く．こうして定めた函数を \(\widetilde{\mathcal V}_{\mathbf c}\) とする．

\begin{lemma}\label{lem:law-relaxed-existence}
\(\widetilde{\mathcal V}_{\mathbf c}\) は弱位相で連続で，最大点を持つ．各最大点の第一射影による像は \(Z\) 上で全台である．
\end{lemma}
\begin{proof}
第零尺度の項は \NamedRef{補題}{lem:law-cover-symbols} により連続である．細かい尺度の各項は有限開閉分割によるので連続であり，
\[
 \sum_{j\ge1}\rho_j\log\Card(\mathcal P_j)
 \le\sum_{j\ge1}2^{-j}m_j\log 2<\infty
\]
より一様収束する．従って連続性とコンパクト性により最大点が存在する．

各 \(\mathcal P_j\) の類は直径が \(2^{-j}\) 未満なので，これらの類の全体は位相の基をなす．射影後の質量が零の類があれば，その一点に実際の記号を添え，その点質量を割合 \(u\in(0,1)\) で混ぜる．当該尺度の Shannon エントロピーはもとの値の \(1-u\) 倍に \(\Shannon(1-u,u)\) を加えたものとなる．他の情報量は凹性からもとの値の \(1-u\) 倍以上であり，費用の変化も \(O(u)\) である．\(\Shannon(1-u,u)\ge u\log(1/u)\) であるから最大性に反する．
\end{proof}

\begin{lemma}\label{lem:law-relaxed-contact}
もしも \(\widetilde\beta\) が \(\widetilde{\mathcal V}_{\mathbf c}\) の最大点ならば，\(i=0,1\) について
\begin{equation}\label{eq:law-contact}
 l_i(A,s)=\sigma_A(\{p_i\})
 \qquad\widetilde\beta\text{ に関してほとんど至るところ}
\end{equation}
が成り立つ．
\end{lemma}
\begin{proof}
\(s=\mathsf L\) のときは等号が成り立ち，\(p_i\notin A\) または \(p_i\) が \(A\) で非孤立のときも \NamedRef{系}{cor:law-split} により両辺は零である．そこで \(p_i\) が \(A\) の孤立点で，\(s\ne\mathsf L\) となる集合が正の質量を持つと仮定する．このとき \(A\cap P_i\) は有限集合であり，その取り方は高々可算個である．従って \(A\cap P_i\) を一つの集合 \(B\) に固定し，さらに \(s\) を固定して，質量 \(a>0\) の Borel 集合 \(E\) を取れる．

\(n\) を \(B\) に属する \(x_{i,l}\) の全ての添字 \(l\) より大きく取る．さらに \(k=0,1,\ l\ge n\) ならば \(\psi(x_{k,l})=0\) となるように取る．\(E\) の各点を
\[
 (A,s)\longmapsto(A_n,s),\qquad A_n=A\cup\{x_{i,n}\}
\]
で移す．\(p_i\in A\) なので閉包上でも \(s=\mathsf R\) は起こらない．従って \(s\) は \(\mathsf B,\mathsf C,\mathsf D,\mathsf N\) のいずれかであり，いずれの記号を持つ集合に \(x_{i,n}\) を付け加えてもその記号は変わらない．実際の記号を添えた近似列の各集合にこの点を加えれば，\((A_n,s)\in\widetilde Z\) を得る．

\(\pi_n(A_n)=\pi_n(A)\) より \eqref{eq:law-select-tail} を二度使うと
\[
 \|(\pi_n)_*\sigma_{A_n}-(\pi_n)_*\sigma_A\|_1\le2r_n^2
\]
である．\eqref{eq:law-relaxed-atom} の各 \(U_k\) の質量，\(\psi\) の積分および番号が \(n\) 未満の点での \(w\) の積分は，この有限空間上で計算できる．\(R_n=\{x_{k,l}\mid k=0,1,\ l\ge n\}\) とおく．直径の増加は \(b_n\) 以下であり，\(R_n\) における \(w\) は \(r_n/100\) 以下なので
\begin{align*}
 \widetilde b_{\mathbf c}(A_n,s)-\widetilde b_{\mathbf c}(A,s)
 &\le T b_n+2(1+r(c_0+c_1+\|\psi\|_\infty))r_n^2\\
 &\quad+\frac{r_n}{100}
     \bigl(\sigma_A(R_n)-\sigma_{A_n}(\{x_{i,n}\})\bigr)
\end{align*}
を得る．\(R_n\downarrow\EmptySet\)，\(b_n/r_n\to0\) および \eqref{eq:law-split-atom} より，優収束定理を使うと
\begin{equation}\label{eq:law-contact-cost}
 \begin{aligned}
 &\limsup_{n\to\infty}\frac1{r_n}\int_E
   \bigl(\widetilde b_{\mathbf c}(A_n,s)-\widetilde b_{\mathbf c}(A,s)\bigr)
   \dd\widetilde\beta(A,s)\\
 &\hspace{35mm}\le-\frac1{200}\int_E \sigma_A(\{p_i\})\dd\widetilde\beta(A,s)<0
 \end{aligned}
\end{equation}
となる．

次に \(E\) の質量のうち割合 \(h\in[0,1]\) を上の写像で移す．添えた記号の分布は変わらない．\(1\le j<j_n\) では，\(x_{i,n}\) は \(p_i\) と同じ類に入るから分割質量も変わらない．\(j\ge j_n\) では \(x_{i,n}\) だけで基礎の一つの類をなす．従って移動元の \(\mathcal P_j\) の各類には移動先の類が一つ定まり，これらの移動先は互いに素で，かつ全ての移動元と交わらない．実際，出会う類の一覧に \(\{x_{i,n}\}\) を加えるだけであり，移動先ではそれを除けば移動元が分かる．

\(B\) に現れる全ての添字より大きい最小の非負整数を \(l_0\) とする．全ての移動先で，\(l\ge l_0\) のうち \(x_{i,l}\) に出会う最初の番号は \(n\) である．この条件は \(j\ge j_n\) の各分割から判定できる．この集合の \(\beta=\varpi_*\widetilde\beta\) に関する確率を \(q_n\) とすると，相異なる \(n\) について集合が互いに素なので \(q_n\to0\) である．

移動元と移動先の各対を \(\lambda\) で添字付け，両類のもとの質量を \(u_\lambda,v_\lambda\)，移動元にある \(E\) の質量を \(a_\lambda>0\) とする．\NamedRef{補題}{lem:law-relaxed-existence} より \(v_\lambda>0\) である．第 \(j\) 分割の Shannon エントロピーの \(h=0\) での右微分は
\[
 \sum_\lambda a_\lambda\log\frac{u_\lambda}{v_\lambda}
 \ge\sum_\lambda a_\lambda\log\frac{a_\lambda}{v_\lambda}
 \ge a\log\frac a{q_n}
\]
である．最後の不等式には \(\sum_\lambda v_\lambda\le q_n\) と \(-\log\) の凸性を用いた．よって十分大きい \(n\) を固定すれば全尺度で右微分は非負である．各差商は凹性により \(h=1\) での差以上であるから，\(-\log\Card(\mathcal P_j)\) で下から押さえられる．この下界は \(\rho_j\) を掛けると絶対総和可能なので，Fatou の補題より和の差商の下極限も非負である．一方 \eqref{eq:law-contact-cost} により，十分大きい \(n\) では費用の積分の微分は負である．従って十分小さい \(h>0\) で目的函数が増え，最大性に反する．
\end{proof}

\begin{proposition}\label{prop:law-point-max}
各 \(T\ge0,\ r>0\) について \eqref{eq:law-point-objective} は一意な最大点を持つ．最大点は \(Z\) 上で全台であり，\((T,r)\) について弱連続に変わる．この最大点に実際の記号を添えた測度は \(\widetilde{\mathcal V}_{\mathbf c}\) を最大にし，\eqref{eq:law-contact} を満たす．
\end{proposition}
\begin{proof}
任意の \(\beta\in\Prob(Z)\) に \(A\mapsto(A,s(A))\) で実際の記号を添えると，情報量は変わらず費用は増えない．従って緩和した最大値はもとの上限以上である．

逆に \NamedRef{補題}{lem:law-relaxed-existence} の最大点 \(\widetilde\beta\) を取り，\(\beta=\varpi_*\widetilde\beta\) とする．\NamedRef{補題}{lem:law-relaxed-contact} より費用の積分は変わらず，細かい情報量も変わらない．添えた記号が両立しない二点の射影の間の距離は \(1\) 以上である．実際，それぞれの記号を持つ近似列でこの不等式が成り立ち，極限でも保たれる．従って \(Z\) の直径 \(1\) 未満の開被覆の各要素を引き戻すと，その中の記号は互いに両立する．\eqref{eq:law-cover-weights} の右辺を射影で引き戻し，\NamedRef{補題}{lem:law-cover-symbols} の下界の証明を適用すれば，\(H_1(Z,\beta)\) は緩和した第零尺度の値以上である．よって射影後に元の最大値を得る．

各 \(\mathcal P_j\) はその前の分割を細分し，それらの類は位相の基をなす．従って異なる二測度の分割質量は少なくとも一つの尺度で異なる．Shannon エントロピーの狭義凹性と他の項の凹性から射影後の最大点は一意である．全台性は \NamedRef{補題}{lem:law-relaxed-existence} による．上の二方向の不等式で等号が成り立つから，実際の記号を添えても緩和した最大点となる．

最後に，\((T,r)\) を \((T+h,r+v)\) に替えるときの緩和した目的函数の変化の絶対値は \(|h|+|v|(c_0+c_1+\|\psi\|_\infty)\) 以下である．従ってパラメータが収束するとき，緩和した最大点の列のどの集積点も，連続性により極限での緩和した最大点となる．確率測度の空間はコンパクトで，どの集積点を射影しても同じ測度を得るので，射影後の列はその測度に弱収束する．
\end{proof}
\section{全ての単点集合を固定する対合による一時刻の反例}\label{sec:law-one-time}
第\ref{sec:law-boundary}節で得た最大点のうち，\(\mathscr Q\) の外では極限点に質量を置かず，\(\mathscr Q\) の中では左右の極限点を区別するものを選ぶ．このため，第零尺度で記号を替えたときの情報量の変化と，\eqref{eq:law-point-cost} における費用の変化を比較する．

\subsection{第零尺度での最適な配分}
\(T\ge0,\ r>0\) を固定し，\eqref{eq:law-point-objective} の最大点を \(\beta\)，最大値を \(\Lambda\) とする．各記号 \(s\) の質量を \(m_s=\beta(\{A\mid s(A)=s\})\) と書く．\eqref{eq:law-incompatible} から，互いに両立する記号を集めた集合の極大元は
\[
 \{\mathsf L,\mathsf B,\mathsf N\},\qquad
 \{\mathsf R,\mathsf C,\mathsf N\},\qquad
 \{\mathsf B,\mathsf C,\mathsf D,\mathsf N\}
\]
である．この順に確率 \(\ell,u,v\) を配ると，\eqref{eq:law-symbols} の最小化で各記号を覆う確率は
\begin{equation}\label{eq:law-six-weights}
 (q_{\mathsf L},q_{\mathsf R},q_{\mathsf B},q_{\mathsf C},q_{\mathsf D},q_{\mathsf N})
   =(\ell,u,1-u,1-\ell,v,1),\qquad \ell+u+v=1
\end{equation}
である．

\begin{lemma}\label{lem:law-six-weights}
\(\sum_s m_s\log(1/q_s)\) を最小にする配分 \((\ell,u,v)\) は一意に存在し，各座標は正である．この配分は
\begin{equation}\label{eq:law-price-stationary}
 \begin{aligned}
 1&=\frac{m_{\mathsf L}}{\ell}+\frac{m_{\mathsf B}}{q_{\mathsf B}}+m_{\mathsf N}\\
  &=\frac{m_{\mathsf R}}{u}+\frac{m_{\mathsf C}}{q_{\mathsf C}}+m_{\mathsf N}\\
  &=\frac{m_{\mathsf B}}{q_{\mathsf B}}+\frac{m_{\mathsf C}}{q_{\mathsf C}}
              +\frac{m_{\mathsf D}}{v}+m_{\mathsf N}
 \end{aligned}
\end{equation}
を満たす．
\end{lemma}
\begin{proof}
\(\{z_0\},\{o\},\{z_0,o\}\) は \(Z\) の孤立点なので，\NamedRef{命題}{prop:law-point-max} より \(m_{\mathsf L},m_{\mathsf R},m_{\mathsf D}\) は正である．よって目的函数は確率単体の境界で発散し，内部で狭義凸である．従って最小点は内部に一意に存在する．三つの極大元に配る重みを独立な正の変数とし，各記号を含む極大元の重みの和を \(q_s\) とする．目的函数の三つの偏微分の符号を替えたものが \eqref{eq:law-price-stationary} の右辺である．重みの和を保つ方向での停留条件より三つは等しい．さらに \(\ell,u,v\) で重みを付けて足すと \(\sum_s m_s=1\) になる．
\end{proof}

以下，この配分を用い，
\[
 h=\log(q_{\mathsf B}/\ell)=\log(1+v/\ell),\qquad
 M=\exp(\Lambda/\rho)\,\beta
\]
とおく．記号を \(s\) とする集合の \(M\) による質量を \(M_s\) とする．また
\[
 \chi(A,s)=\log(1/q_s)-\widetilde b_{\mathbf c}(A,s)
\]
とおく．

\begin{lemma}\label{lem:law-contact-test}
どの \((A,s)\in\widetilde Z\) に対しても，次の右辺の級数は有限の実数に収束し，
\begin{equation}\label{eq:law-price-test}
 \chi(A,s)\le\sum_{j\ge1}\rho_j\log M(\mathcal P_j(A))
\end{equation}
が成り立つ．\(s=s(A)\) とすれば \(\beta\) に関してほとんど至るところ等号である．
\end{lemma}
\begin{proof}
実際の記号を添えた最大点に \((A,s)\) での点質量を割合 \(a\in(0,1)\) で混ぜる．第零尺度の情報量の \(a=0\) での右微分は \(\log(1/q_s)-H_1(Z,\beta)\) である．実際，混合比が零に近い間は三つの記号 \(\mathsf L,\mathsf R,\mathsf D\) の質量が正の下限を持つので，最適配分はもとの最適配分に収束する．差商を混合前後の最適配分で評価すれば，両側から同じ値を得る．

第 \(j\) 分割の全ての類の質量は正であるから，Shannon エントロピーの右微分は
\[
 \log\frac1{\beta(\mathcal P_j(A))}-\Shannon(\beta_{\mathcal P_j})
\]
である．差商は \(-\log\Card(\mathcal P_j)\) 以上なので，\NamedRef{補題}{lem:law-relaxed-contact} と同様に Fatou の補題を使える．従って緩和した目的函数の差商の下極限は
\[
 \log(1/q_s)-\widetilde b_{\mathbf c}(A,s)
       -\sum_{j\ge1}\rho_j\log\beta(\mathcal P_j(A))-\Lambda
\]
以上である．最大性からこれは非正なので，級数は有限であり，\(M\) の定義により \eqref{eq:law-price-test} を得る．\(s=s(A)\) として両辺を \(\beta\) で積分すると，\eqref{eq:law-contact} と \eqref{eq:law-point-objective} により等しい．従ってほとんど至るところ等号である．
\end{proof}

正の定数
\[
 K=1+\log6+\sum_{j\ge1}\rho_j\log\Card(\mathcal P_j)
\]
を用いる．\(\{o\}\) での点質量を \eqref{eq:law-point-objective} に代入して下から，それぞれの情報量を記号の個数または類の個数の対数で上から抑えると
\begin{equation}\label{eq:law-value-range}
                 r\le\Lambda\le r+K
\end{equation}
となる．上界では \(w\le1,\ \psi\le1\) も用いた．

\begin{lemma}\label{lem:law-mass-bounds}
全ての \((A,s)\in\widetilde Z\) と \(M(E)>0\) である全ての Borel 集合 \(E\subseteq Z\) に対し
\begin{equation}\label{eq:law-mass-bounds}
 \begin{aligned}
 \chi(A,s)&\le\rho\log M(\mathcal P_1(A)),\\
 \rho\log M(E)&\le K+\sup_{A\in E} \chi(A,s(A))
 \end{aligned}
\end{equation}
が成り立つ．
\end{lemma}
\begin{proof}
第一式は \eqref{eq:law-price-test} における分割の類が減少することから従う．第二式では \(\eta=M|_E/M(E)\) とおく．\(\eta\) に関してほとんど至るところ \eqref{eq:law-price-test} は実際の記号で等号となる．\(M(\mathcal P_j(A))\) を \(M(E\cap\mathcal P_j(A))\) に替えて下から評価すると
\[
 \int_Z\log M(\mathcal P_j(A))\dd\eta(A)
       \ge\log M(E)-\Shannon(\eta_{\mathcal P_j})
\]
となる．各項に \(\rho_j\) を掛けて足すと，エントロピーの和は \(K\) 以下であり，対数の正の部分の和は \(\rho\max\{0,\log M(Z)\}\) 以下である．従って積分と和の交換ができ，第二式を得る．
\end{proof}

\subsection{二つの記号を覆う確率の比}
以下，\(0\le T\le\varepsilon r\) の範囲で \(r\to\infty\) とする．\(O(1)\) はこの範囲で一様に有界な量，\(o(1)\) は一様に零に収束する量を表す．

\begin{proposition}\label{prop:law-weights-bounds}
第零尺度の配分と最大値について
\begin{align}
 \frac{\zeta r-T}{1+\rho}-O(1)
        &\le h\le\frac{(\zeta+\varepsilon)r-T}{1+\rho}+O(1),
                                                   \label{eq:law-h-bounds}\\
 \Lambda&=r+o(1),                                  \label{eq:law-value-limit}\\
 \ell&=\bigl((2+\exp(-3T/(4\rho)))^{\rho/(1+\rho)}+o(1)\bigr)
            \exp(-r/(1+\rho))                      \label{eq:law-ell-limit}
\end{align}
が成り立つ．
\end{proposition}
\begin{proof}
\(\{o\}\) と両方の \(\{z_i\}\) は \(\mathcal P_1\) で既に一点の類をなす．\eqref{eq:law-price-test} の等号により
\[
 M_{\mathsf R}=\exp(r/\rho)u^{-1/\rho},\qquad
 M(\{\{z_i\}\})=\ell^{-1/\rho}
\]
である．\eqref{eq:law-price-stationary} から \(\ell\ge m_{\mathsf L}\) と \(u\ge m_{\mathsf R}\) を得るので，
\begin{equation}\label{eq:law-weights-lower}
 \ell\ge 2^{\rho/(1+\rho)}\exp(-\Lambda/(1+\rho)),\qquad
 u\ge m_{\mathsf R}\ge\exp(-K/\rho)
\end{equation}
となる．また \eqref{eq:law-price-stationary} の三式より
\begin{equation}\label{eq:law-r-balance}
 \frac{M_{\mathsf R}}u
    =\frac{M_{\mathsf B}}{q_{\mathsf B}}+\frac{M_{\mathsf D}}v
    \le\frac{M_{\mathsf B}+M_{\mathsf L}}\ell
\end{equation}
である．以下，\(C_i\) は \(T,r\) によらない正の定数とする．\(o\) を含まない集合では \(\psi\) は非正なので，\eqref{eq:law-mass-bounds} より
\[
 M_{\mathsf L}\le C_0\ell^{-1/\rho},\qquad
 M_{\mathsf B}\le C_0 q_{\mathsf B}^{-1/\rho}
\]
となる．従って \eqref{eq:law-r-balance} と \(q_{\mathsf B}\ge\ell\) より
\begin{equation}\label{eq:law-ell-upper}
 \ell\le C_1\exp(-r/(1+\rho))
\end{equation}
を得る．

次に \eqref{eq:law-two-masses} の \(\zeta\) を実現する \(D\in\K(H)\) を取り，\(A=D\cup\{o\}\) とおく．記号は \(\mathsf D\) で，\(\mathcal P_1(A)\) に入る集合の記号は \(\mathsf C,\mathsf D\) のいずれかである．\(\int\psi\dd\sigma_A=\zeta\) なので \eqref{eq:law-mass-bounds} の第一式から
\[
 v^{-1/\rho}\exp((\zeta r-T)/\rho)\le M_{\mathsf C}+M_{\mathsf D}
\]
である．\(q_{\mathsf C}\ge u\) であるから，\eqref{eq:law-reward} と \eqref{eq:law-mass-bounds} の第二式で \(M_{\mathsf C}\) を抑えられる．また \(m_{\mathsf D}\le v\) なので
\[
 M_{\mathsf C}+M_{\mathsf D}
 \le C_2\exp((\zeta+\varepsilon)r/\rho)+C_3v\exp(r/\rho)
\]
を得る．右辺の第一項が \(v^{-1/\rho}\exp((\zeta r-T)/\rho)\) の半分以上ならば \(v\ge C_4\exp(-\varepsilon r-T)\) である．第二項が半分以上ならば
\[
 v\ge C_5\exp(-((1-\zeta)r+T)/(1+\rho))
\]
である．\eqref{eq:law-two-prices} と \(T\le\varepsilon r\) より，\(C_5\) を小さくすれば前者でもこの下界が使える．従って \eqref{eq:law-ell-upper} と \(h=\log(1+v/\ell)\) から \eqref{eq:law-h-bounds} の下界が従う．

特に \(h\to\infty\) である．\(q_{\mathsf B}=\ell\exp(h)\) と \eqref{eq:law-weights-lower} により
\[
 \frac{m_{\mathsf B}}{q_{\mathsf B}}
 \le C_0\exp(-\Lambda/\rho)q_{\mathsf B}^{-1-1/\rho}
 \le C_6\exp(-(1+1/\rho)h)\longrightarrow0
\]
となる．\eqref{eq:law-r-balance} の等号と \(m_{\mathsf R}\) の下界より，\(m_{\mathsf D}/v\) は十分大きい \(r\) で正の下限を持つ．記号が \(\mathsf D\) ならば直径は \(1\) なので，\eqref{eq:law-reward} と \eqref{eq:law-mass-bounds} より
\[
 C_7 v\exp(r/\rho)\le M_{\mathsf D}
    \le C_8v^{-1/\rho}\exp(((\zeta+\varepsilon)r-T)/\rho)
\]
である．これから得た \(v\) の上界を \eqref{eq:law-weights-lower} と合わせると \eqref{eq:law-h-bounds} の上界を得る．

最後に \eqref{eq:law-value-range} の証明で \(\psi\) の積分を残せば
\[
 1-\int_Z\left(\int_X\psi\dd\sigma_A\right)\dd\beta(A)\le K/r
\]
である．内側の積分は \(A\) の連続函数であり，\(\supp\sigma_A=A\) より最大値 \(1\) を取るのは \(A=\{o\}\) だけである．従って \(\beta\) の弱集積点は \(\delta_{\{o\}}\) に限られる．この点質量での被覆情報量と \(w\) の積分は零なので，上半連続性から \eqref{eq:law-value-limit} が従う．\(\{o\}\) は孤立点なので \(m_{\mathsf N}\to0\) である．従って \eqref{eq:law-price-stationary} より \(m_{\mathsf L}/\ell\to1\) となる．

記号 \(\mathsf L\) の点で \(p_0,p_1\) の一方でも含むものは有限個である．それぞれ \eqref{eq:law-point-cost} の \(r\) の係数が正なので，\eqref{eq:law-mass-bounds} よりその合計の \(M\) 質量は \(o(\ell^{-1/\rho})\) である．残る三点のうち \(\{z_0,z_1\}\) は第1分割で一点の類をなし，その \(M\) 質量は \(\ell^{-1/\rho}\exp(-3T/(4\rho))\) である．初めの二つの単点での値と合わせると
\[
 \frac{m_{\mathsf L}}\ell=
 \exp(-\Lambda/\rho)\ell^{-1-1/\rho}
 \bigl(2+\exp(-3T/(4\rho))+o(1)\bigr)
\]
となる．左辺は \(1\) に収束するので，\eqref{eq:law-value-limit} を用いて \eqref{eq:law-ell-limit} を得る．
\end{proof}

\subsection{対合で移り合う二つの最大点}
\eqref{eq:law-two-prices} と \eqref{eq:law-h-bounds} より，ある \(\delta>0\) と \(r_0>0\) が存在し，\(r\ge r_0,\ 0\le T\le\varepsilon r\) のとき
\begin{equation}\label{eq:law-prices-strict}
           \alpha c_1r+\delta r<h<c_0r/2-\delta r
\end{equation}
が成り立つ．以下ではこの範囲で考える．

\begin{lemma}\label{lem:law-inactive-price}
もしも \(A\in\K(H)\) が \(\sum_{i=0,1}\sigma_A(\{p_i\})\ge1/2\) を満たすならば，\(\beta(\{A\})=0\) である．特に \(\mathscr Q\) の外では，\(\beta\) に関してほとんど至るところ \(\sigma_A(\{p_i\})=0\)（\(i=0,1\)）となる．
\end{lemma}
\begin{proof}
\(p_i\in A\) である \(i\) を取る．\(x_{i,n}\) を加えた集合の記号は \(\mathsf B\) なので，極限を取ると \((A,\mathsf B)\in\widetilde Z\) である．実際の記号は \(\mathsf L\) であり，
\begin{equation}\label{eq:law-price-loss}
 \chi(A,\mathsf L)-\chi(A,\mathsf B)
 =h-r\sum_{i=0,1}c_i\sigma_A(\{p_i\})\le h-rc_0/2<0
\end{equation}
である．\eqref{eq:law-price-test} の右辺は記号によらないので，実際の記号では等号が成り立たず，\(\beta(\{A\})=0\) である．

\eqref{eq:law-contact} より \(\sigma_A(\{p_i\})>0\) となるのは零集合を除いて \(A\subseteq H\) の場合だけである．さらに \(A\notin\mathscr Q\) ならば \(A=\{p_i\}\) または \(A=\{p_i,z_i\}\) であり，どちらでも \(\sigma_A(\{p_i\})\ge1/2\) である．これで後半も従う．
\end{proof}

\begin{proposition}\label{prop:law-swap-max}
\(\mathcal V_{\mathbf d}\) の最大点は \(F_*\beta\) である．
\end{proposition}
\begin{proof}
記号が保たれるので \((A,s)\mapsto(F(A),s)\) は \(\widetilde Z\) の自己同相写像である．また \NamedRef{補題}{lem:law-partial-swap} より \(F\) は各 \(\mathcal P_j\) の類を置換する．\(M_*=F_*M\) とし，任意の \((A,s)\in\widetilde Z\) について
\begin{equation}\label{eq:law-swap-test}
 \log(1/q_s)-\widetilde b_{\mathbf d}(F(A),s)
     \le\sum_{j\ge1}\rho_j\log M_*(\mathcal P_j(F(A)))
\end{equation}
を示す．右辺は \eqref{eq:law-price-test} の右辺と等しい．

\(A\in\mathscr Q\) ならば \(\tau\) は \(P_0\cup P_1\) で距離と \(w,\psi\) を保ち，\(U_0,U_1\) を交換する．従って \(\sigma_{\tau(A)}=\tau_*\sigma_A\) より \(\widetilde b_{\mathbf d}(F(A),s)=\widetilde b_{\mathbf c}(A,s)\) である．\(A\notin\mathscr Q\) の場合，\(s\ne\mathsf L\) または \(A\cap\{p_0,p_1\}=\EmptySet\) ならば，両方の係数に掛かる質量が零なので同じ等号が成り立つ．

残るのは \(A\notin\mathscr Q,\ s=\mathsf L,\ p_i\in A\) の場合である．このとき \(A=\{p_i\}\) または \(A=\{p_i,z_i\}\) なので，係数を交換しても \eqref{eq:law-price-loss} は負である．従って \eqref{eq:law-swap-test} の左辺は \(s\) を \(\mathsf B\) に替えたものより小さい．\((A,\mathsf B)\in\widetilde Z\) より，この場合も \eqref{eq:law-price-test} が使える．これで \eqref{eq:law-swap-test} が従う．この最後の場合は \NamedRef{補題}{lem:law-inactive-price} により \(\beta\) に関して零集合であるから，実際の記号を添えれば \(\beta\) に関してほとんど至るところ等号である．

この不等式から最大性を確かめる．任意の \(\eta\in\Prob(Z)\) について，\eqref{eq:law-symbols} で上の配分を試すと
\[
 H_1(Z,\eta)\le\int_Z\log(1/q_{s(D)})\dd\eta(D)
\]
である．また相対エントロピーの非負性から
\[
 \Shannon(\eta_{\mathcal P_j})
 \le-\int_Z\log((F_*\beta)(\mathcal P_j(D)))\dd\eta(D)
\]
を得る．\(D=F(A)\) として実際の記号で \eqref{eq:law-swap-test} を使い，\(\widetilde b_{\mathbf d}(D,s(D))\le b_{\mathbf d}(D)\) に注意すると，
\[
 \begin{aligned}
 \mathcal V_{\mathbf d}(\eta)
 &\le\int_Z\bigg(\log(1/q_{s(D)})-\widetilde b_{\mathbf d}(D,s(D))\\
 &\hspace{20mm}-\sum_{j\ge1}\rho_j\log((F_*\beta)(\mathcal P_j(D)))\bigg)\dd\eta(D)
 \le\Lambda
 \end{aligned}
\]
となる．最後に \(M_*=\exp(\Lambda/\rho)F_*\beta\) を用いた．\(\eta=F_*\beta\) では配分が最適であり，分割質量も一致する．さらに \eqref{eq:law-contact} の等号は \(\mathscr Q\) の中では添字を交換し，その外では点を固定することで保たれる．従って全ての不等式で等号が成り立ち，\(F_*\beta\) は最大点である．
\end{proof}

\subsection{二つの三点集合の質量と基礎測度の差}
ここまでの最大点を用い，
\begin{equation}\label{eq:law-counter-pair}
 \mu_{T,r}=b_X(\beta),\qquad \nu_{T,r}=b_X(F_*\beta)
\end{equation}
とする．\NamedRef{命題}{prop:law-point-max}，\NamedRef{系}{cor:law-fullbase} と \NamedRef{命題}{prop:law-bary} より，両測度は全台で \((T,r)\) について弱連続である．平均を固定すれば \eqref{eq:law-point-objective} と \eqref{eq:law-penalty} の最大点は同じである．従って \NamedRef{命題}{prop:law-swap-max} より
\begin{equation}\label{eq:law-pair-lifts}
 \beta=L_{X,t}(\mu_{T,r}),\qquad F_*\beta=L_{X,t}(\nu_{T,r})
                        \qquad(t=a_0T)
\end{equation}
である．

次に \(F\) で移る集合の質量を求める．\eqref{eq:law-two-masses} の三点集合に対し
\[
 D_*=\frac{1}{1+\rho}+\frac{\alpha c_0}{\rho},\qquad
 W_*=W_{1,X}(\sigma_{A_0},\sigma_{A_1})>0
\]
とおく．最後の不等式は台が異なるためである．

\begin{proposition}\label{prop:law-counter-rate}
\(0\le T\le\varepsilon r\) の範囲で \(r\to\infty\) とすると
\begin{equation}\label{eq:law-counter-rate}
 \begin{aligned}
 &\exp\bigl(D_*r+3T/(4\rho)\bigr)
             W_{1,X}(\mu_{T,r},\nu_{T,r})\\
 &\qquad=(2+\exp(-3T/(4\rho)))^{-1/(1+\rho)}W_*+o(1)
 \end{aligned}
\end{equation}
である．
\end{proposition}
\begin{proof}
\(\mathscr Q\) では記号が \(\mathsf L,\mathsf B\) のいずれかで，直径は全て \(3/4\) である．記号 \(\mathsf L\) の点のうち，\(p_0,p_1\) の一方でも含むもので \(A_0,A_1\) と異なる点では，両極限点に置く質量の和は \(1/2\) 以上である．実際，二点では少なくとも一方が極限点である．三点では両極限点を含み，残る \(z_i\) の質量は \(\alpha<1/2\) である．四点では全ての点の質量が \(1/4\) である．従って \NamedRef{補題}{lem:law-inactive-price} によりこれらの点の \(\beta\) 質量は零である．どちらの極限点も含まない \(\{z_0,z_1\}\) は \(F\) で固定される．

\[
 U=\ell^{-1/\rho}\exp\bigl((-3T/4-\alpha c_0 r)/\rho\bigr)
\]
とおく．\(\mathscr Q\) のうち記号 \(\mathsf B\) の部分の \(M\) 質量は，\eqref{eq:law-mass-bounds} の第二式で \(w\le1,\ \psi\le0\) を使うと
\[
 C_9 q_{\mathsf B}^{-1/\rho}\exp(-3T/(4\rho))
   =C_9U\exp(-(h-\alpha c_0r)/\rho)=o(U)
\]
以下である．最後に \eqref{eq:law-prices-strict} を用いた．一方，\(M(\{A_i\})>0\) ならば \eqref{eq:law-price-test} は \(A_i\) で等号であり，各分割質量をこの点の質量で下から抑えられる．従って，質量零の場合も合わせて
\[
 M(\{A_i\})\le U\exp(-\alpha(c_i-c_0)r/\rho)
\]
となる．特に \(M(\{A_1\})=o(U)\) である．逆に \eqref{eq:law-mass-bounds} の第一式を \(A_0\) に用いると \(M(\mathcal P_1(A_0))\ge U\) である．この類の各点は \(z_0,z_1\) と \(U_0\) の非空コンパクト部分集合との和集合である．よってこの類は \(\mathscr Q\) に含まれ，\(A_0\) 以外の点の記号は全て \(\mathsf B\) である．以上より
\begin{equation}\label{eq:law-dominant-atom}
 M(\{A_0\})=(1+o(1))U,\qquad
 M(\{A\mid F(A)\ne A,\ A\ne A_0\})=o(U)
\end{equation}
を得る．

\(F(A_0)=A_1\) なので，\eqref{eq:law-counter-pair} で \(A_0\) に対して \(\sigma_{A_0},\sigma_{A_1}\) の最適な結合を取る．\(F\) の固定点では \(\sigma_A\) の対角上の結合を，その他の点では \(\sigma_A\otimes\sigma_{F(A)}\) を取る．これらを \(\beta\) で平均すると，\eqref{eq:law-dominant-atom} と \(X\) の直径が \(1\) であることから
\[
 W_{1,X}(\mu_{T,r},\nu_{T,r})
       \le\exp(-\Lambda/\rho)U(W_*+o(1))
\]
となる．

逆の評価には，\(\sigma_{A_0}-\sigma_{A_1}\) による積分が \(W_*\) となる \(1\)-Lipschitz 函数を用いる．\(p_0,p_1,z_0,z_1\) の順に質量の差を並べると，\(a=1-3\alpha\) として \((\alpha,-\alpha,-a,a)\) である．この順で \(H\) 上の函数 \(\varphi\) の値を
\[
 \begin{cases}
 (12,0,12,0)/16 & (a\le0),\\
 (12,0,3,9)/16  & (0<a\le\alpha),\\
 (9,3,0,12)/16  & (\alpha<a)
 \end{cases}
\]
とする．どの場合でも同じ \(P_i\) に属する二点では値の差の絶対値は \(9/16\) 以下，全ての二点では \(3/4\) 以下である．もしも \(a\le0\) ならば，共通の質量を残して \(P_0\) から \(P_1\) へ運ぶ．もしも \(a>0\) ならば，\(p_0\) から \(z_0\) へ，\(z_1\) から \(p_1\) へそれぞれ \(\min\{a,\alpha\}\) を運び，残りは異なる側へ運ぶ．移動させた各対で \(\varphi\) の値の減少は移動距離に等しい．従って，この結合の費用は \(\int_H\varphi\dd(\sigma_{A_0}-\sigma_{A_1})\) に等しい．この積分はどの結合の費用以下でもあるから \(W_*\) に等しい．

\(\varphi(x)=\min_{y\in H}(\varphi(y)+d(x,y))\) によって \(X\) 上に \(1\)-Lipschitz に延長する．\eqref{eq:law-dominant-atom} をもう一度使うと
\[
 \begin{aligned}
 W_{1,X}(\mu_{T,r},\nu_{T,r})
 &\ge\int_X\varphi\dd(\mu_{T,r}-\nu_{T,r})\\
 &=\exp(-\Lambda/\rho)U(W_*+o(1))
 \end{aligned}
\]
となる．最後に \eqref{eq:law-value-limit} と \eqref{eq:law-ell-limit} を \(\exp(-\Lambda/\rho)U\) に代入して \eqref{eq:law-counter-rate} を得る．
\end{proof}

\subsection{定理\ref*{thm:law-counterexample}の証明（全台の二測度の構成）}\label{subsec:law-counter-proof}
\begin{proof}[定理\ref{thm:law-counterexample}の証明]
\eqref{eq:law-counter-rate} の右辺の第一項は \(3^{-1/(1+\rho)}W_*\) 以上である．そこで \(r_0\) を大きく取り直せば，\(r\ge r_0,\ 0\le T\le\varepsilon r\) の全域で右辺はこの正の下界の半分以上となる．\(B\ge1/\varepsilon\) を取り，
\[
 T=t/a_0,\qquad r=r_0+BT,\qquad
 \mu_t=\mu_{T,r},\qquad \nu_t=\nu_{T,r}
\]
とおく．\eqref{eq:law-pair-lifts} より \(F_*L_{X,t}(\mu_t)=L_{X,t}(\nu_t)\) であり，両基礎測度は全台で \(t\) について弱連続である．\NamedRef{補題}{lem:law-rigid-base} より基礎の等長自己同型写像は恒等写像に限られる．従って \eqref{eq:law-base-cost} より \eqref{eq:law-failure} を得る．

\(b=(D_*B+3/(4\rho))/a_0\) とおく．\eqref{eq:law-counter-rate} より
\[
 \lim_{t\to\infty}\exp(bt) W_{1,X}(\mu_t,\nu_t)
        =2^{-1/(1+\rho)}W_*\exp(-D_*r_0)>0
\]
である．\(B=1/\varepsilon\) に対応する \(b\) を \(b_0\) とすれば，\(b_0\) 以上の任意の \(b\) を指定できる．
\end{proof}

\begin{corollary}\label{cor:law-prescribe-gap}
\NamedRef{定理}{thm:law-counterexample} と同じ空間，対合，\(b_0\) に対して，次の性質を満たす \(c>0\) が存在する．任意の \(t\ge0,\ 0<v\le c\exp(-b_0t)\) について，\eqref{eq:law-failure} を満たす二つの全台測度を，さらに \(W_{1,X}(\mu_t,\nu_t)=v\) となるように取れる．
\end{corollary}
\begin{proof}
上の証明において \(B=1/\varepsilon\) での距離は
\[
 c\exp(-b_0t),\qquad
 c=\tfrac12\,3^{-1/(1+\rho)}W_*\exp(-D_*r_0)
\]
以上である．\(t\) を固定し，\(r\) を \(r_0+T/\varepsilon\) から無限大へ動かす．\eqref{eq:law-counter-pair} の二測度の距離は連続であり，\eqref{eq:law-counter-rate} より零に収束する．中間値の定理から結論を得る．
\end{proof}

最後の系では一つの時刻での距離を指定した．二測度を先に固定した場合には，\eqref{eq:law-orbit-bound} により，発散する時刻列での一致だけで \(D_\infty=0\) が従う．
\subsection{全ての単点集合を固定する有限群の作用}\label{subsec:law-cube-action}
一つの時刻で持ち上げが移り合うとき，基礎測度どうしの距離をどこまで指定できるかを調べる．先に交換する部分を増やし，次に二つずつの交換で移る質量を別々に調整する．

\NamedRef{系}{prop:law-selector} を満たす選択を一つ固定する．\(m\ge2\) を整数とする．これ以降，添字 \(i\) を \(0\le i<m\) に広げ，第\ref{sec:law-boundary}節と同様に
\[
 \begin{gathered}
 U_i=\{p_i\}\cup\{x_{i,n}\mid n\in\Nzero\},\quad
 P_i=U_i\cup\{z_i\},\quad B_i=P_i\cup\{y_i\},\\
 X=\{o\}\cup\bigcup_{i<m}B_i,\qquad
 H=\{p_i,z_i\mid i<m\},\\
 Z_0=\{z_i\mid i<m\},\quad
 A_i=Z_0\cup\{p_i\}
 \end{gathered}
\]
とおく．\eqref{eq:law-boundary-space} の距離 \(9/16,5/8\) を順に \(d',d''\) に替え，\(1/2<d'<d''<3/4\) とする．異なる \(B_i\) に属する二点の距離は \(3/4\) とし，\(d(o,y_i)\) は \((13/16,7/8)\) の互いに異なる数とする．他の距離は \eqref{eq:law-boundary-space} の通りである．\(o\) 以外での超距離と，二点から \(o\) までの距離の差の絶対値がその二点間の距離以下であることから，これで距離が定まる．

\begin{lemma}\label{lem:law-cube-masses}
\(d'\) を十分 \(3/4\) に近く取れば，\(A_i\) での \(p_i\) の質量 \(\alpha\) は \(i\) によらず，
\begin{equation}\label{eq:law-cube-masses}
 \begin{aligned}
 0<\alpha<\kappa,\qquad
 \kappa=\min\Big\{&\sum_{i<m}\sigma_A(\{p_i\})\ \Big|
  A\subseteq H,\ A\cap\{p_i\mid i<m\}\ne\EmptySet,\\
 & A\notin\{A_i\mid i<m\}\Big\}
 \end{aligned}
\end{equation}
が成り立つ．
\end{lemma}
\begin{proof}
\(P_i\) の添字の置換はそれらの合併で距離を保つので，\(\alpha\) は共通である．有限集合 \(H\) を共通の最大値ノルムの空間に
\[
 x\longmapsto(d(x,y))_{y\in H}\in\R^H
\]
で等長に埋め込む．\(d'\to3/4\) のとき相異なるラベルの極限点は距離 \(3/4\) にある．従って各非空部分集合の像は等距離空間に Hausdorff 収束する．選択の連続性と等距離空間の対称性により，各点の質量はその部分集合の点数の逆数に収束する．実際，各ラベルの極限点のまわりに互いに交わらない開球を取り，小さい同心球上で \(1\)，開球の外で \(0\) となる連続函数を積分すればよい．

よって \(\alpha\to1/(m+1)\) である．右辺の最小値を取る候補で \(p_i\) が一つならば点数は \(m\) 以下である．\(p_i\) が \(l\ge2\) 個ならば，その質量の和の極限は \(l/(m+l)\ge1/m\) である．候補は有限個なので \eqref{eq:law-cube-masses} を得る．
\end{proof}

以上の \(d'\) を固定して \(d''\) を取る．\(\bigcup_{i<m}P_i\) 上で添字を置換 \(\pi\) により移す写像を \(\tau_\pi\) とし，
\begin{equation}\label{eq:law-cube-action}
 \begin{gathered}
 \mathscr Q=\Big\{A\in\K\Big(\bigcup_{i<m}P_i\Big)\ \Big|\
                            A\cap P_i\ne\EmptySet\ (i<m)\Big\},\\
 F_\pi(A)=
 \begin{cases}
   \tau_\pi(A)&(A\in\mathscr Q),\\
   A&(A\notin\mathscr Q)
 \end{cases}
 \end{gathered}
\end{equation}
と定める．

\begin{lemma}\label{lem:law-cube-action}
上で定めた可算なコンパクト距離空間 \(\MetricSpace{X}{d}\) の等長自己同型群は自明であり，\(\pi\mapsto F_\pi\) は \(\Kmetric{X}{d}\) 上の全ての単点集合を固定する対称群の忠実な等長作用である．
\end{lemma}
\begin{proof}
非孤立点は \(p_i\) だけで，全ての非孤立点から距離 \(1\) の唯一の点 \(o\) は固定される．\(p_i\) から距離 \(d''\) の点は \(y_i\) だけで，\(d(o,y_i)\) は互いに異なる．従って各 \(p_i\) が固定される．その開 \(3/4\) 球内では \(p_i\) までの距離が各点で異なるので，全点が固定される．

\(\mathscr Q\) は全ての \(\tau_\pi\) で保たれ，単点集合を含まない．\(F_\pi(A_i)=A_{\pi(i)}\) より作用は忠実である．\(A\in\mathscr Q,\ D\notin\mathscr Q\) とする．\(o\notin D\) のとき，\(D\) がある \(B_i\) と交わらなければ Hausdorff 距離は \(3/4\) である．全てと交われば \(D\) は少なくとも一つの \(y_i\) を含むので距離は \(d''\) である．\(D=\{o\}\) ならば \(\max_{a\in A}d(o,a)\)，\(o\in D,\ D\ne\{o\}\) ならば \(\min_{a\in A}d(o,a)\) が距離である．実際，最後の場合は \(o\) 以外の各点から相手までの距離が \(3/4\) 以下となる．いずれの値も \(A\) を \(\tau_\pi(A)\) に替えて変わらない．
\end{proof}

\subsection{各極限点の係数の置換}
第\ref{sec:law-boundary}節の構成で，\(\pi_n\) は全ての \(i<m\) について \(D_{i,n}\) を \(p_i\) に移す．\NamedRef{補題}{lem:law-select-tail} の証明で，まず \eqref{eq:law-select-tail} を満たすまで \(b_n\) を小さくする．\(\delta_n=0\) の有限段では各 \(i\) で \(p_i,x_{i,n}\) の交換が可能である．従って \eqref{eq:law-select-pair} のための条件を満たす正の \(\delta_n\) が有限個の \(i\) に共通に取れ，\NamedRef{系}{cor:law-split} も各列で成り立つ．こうして \(b_n,\delta_n\) を先に固定する．

\(Z=\K(X)\) とし，\(H,\{o\},X\setminus(H\cup\{o\})\) への所属から第\ref{sec:law-boundary}節の六記号を定める．\(Z\) の被覆情報量に対し，\(a_j,\rho_j,\rho\) と \(T=t/a_0\) を同節と同様に定める．
\[
 \zeta=\max_{D\in\K(H)}\sigma_{D\cup\{o\}}(\{o\}),\qquad
        \frac{\zeta}{(1+\rho)\kappa}<c_\circ<\frac{\zeta}{(1+\rho)\alpha}
\]
とする．\eqref{eq:law-two-masses} と同じく \(1/2\le\zeta<1\) である．\(\varepsilon>0\) を
\begin{equation}\label{eq:law-cube-window}
 \alpha c_\circ<\frac{\zeta-\varepsilon}{1+\rho},\qquad
 \frac{\zeta+\varepsilon}{1+\rho}<\kappa c_\circ,\qquad
             2\varepsilon<\frac{1-\zeta}{1+\rho}
\end{equation}
となるように固定する．\NamedRef{補題}{lem:law-reward} の証明で全ての \(y_i\) と各列の共通の番号までを取れば，\(\psi\) は各 \(\tau_\pi\) で不変に取れる．\(w(x_{i,n})=r_n/100\) とし，他の点で \(w=0\) とする．

\(r>0,\ \theta\in[0,1]^m\) に対し，\eqref{eq:law-point-cost} の極限点に関する項を
\[
                \sum_{i<m}(c_\circ r+\theta_i)\sigma_A(\{p_i\})
\]
に替える．\eqref{eq:law-point-objective} の最大点を \(\beta_\theta\) と書き，\(\Lambda,M,\ell,h,q_s\) はこの最大点に対する記号とする．

\begin{lemma}\label{lem:law-cube-window}
\(\beta_\theta\) は一意に存在し，全台で，\((T,r,\theta)\) について弱連続である．\(0\le T\le\varepsilon r\) で \(r\to\infty\) のとき，\(T,\theta\) に関して一様に
\begin{equation}\label{eq:law-cube-bounds}
 \begin{gathered}
 \Lambda=r+O(1),\qquad \log\ell=-r/(1+\rho)+O(1),\\
 \frac{\zeta r-T}{1+\rho}-O(1)\le h\le
                 \frac{(\zeta+\varepsilon)r-T}{1+\rho}+O(1)
 \end{gathered}
\end{equation}
が成り立つ．
\end{lemma}
\begin{proof}
距離 \(1\) の対は \(o\) と \(H\) の点だけなので，\NamedRef{補題}{lem:law-six-symbols} での非両立の組は同じである．\(j\ge1\) で基礎の分割の類の個数は
\[
 m_j=1+3m+m\Card\{n\mid j_n\le j\}\le1+3m+mj/3
\]
であり，\(\sum_{j\ge1}\rho_j\log\Card(\mathcal P_j)\le(\log 2)\sum_{j\ge1}\rho_jm_j<\infty\) である．従って \NamedRef{補題}{lem:law-relaxed-existence} の証明が適用できる．\NamedRef{補題}{lem:law-relaxed-contact} の証明では一つの \(p_i\) に対して \(x_{i,n}\) を加える．記号 \(\mathsf L\) 以外では緩和された極限点の項が全て零であり，この変分における費用と分割質量の評価は変わらない．よって全ての \(i<m\) で \eqref{eq:law-contact} を得る．\NamedRef{命題}{prop:law-point-max} の証明より最大点は一意かつ全台となる．緩和費用は \(\theta\) についても連続なので，極限を取る同じ議論が \((T,r,\theta)\) についての弱連続性を与える．

\(\{z_0\},\{o\},\{z_0,o\}\) は孤立しているので，\NamedRef{補題}{lem:law-six-weights}，\NamedRef{補題}{lem:law-contact-test} と \NamedRef{補題}{lem:law-mass-bounds} の証明から \eqref{eq:law-price-stationary}，\eqref{eq:law-price-test}，\eqref{eq:law-mass-bounds} が成り立つ．\eqref{eq:law-value-range} の上下界は変わらない．各 \(\{z_i\}\) の \(M\) 質量は \(\ell^{-1/\rho}\) なので，\eqref{eq:law-weights-lower} の第一の下界は
\[
              \ell\ge m^{\rho/(1+\rho)}\exp(-\Lambda/(1+\rho))
\]
となる．\eqref{eq:law-r-balance} と \eqref{eq:law-ell-upper} は極限点の係数が非負であれば同じ証明で成り立つ．従って \(\log\ell\) の評価を得る．\NamedRef{命題}{prop:law-weights-bounds} で \eqref{eq:law-h-bounds} を示した際には，\(\zeta\) を与える集合を一つ使い，記号 \(\mathsf C,\mathsf D\) での費用を評価した．これらの記号では緩和された極限点の項は零である．また \eqref{eq:law-cube-window} の最後の条件は \eqref{eq:law-two-prices} の最後の条件と同じである．従って同じ上下界が \(\theta\) によらず成り立つ．
\end{proof}

置換の作用を \((\pi\theta)_{\pi(i)}=\theta_i\) と書く．以下では \(0\le T\le\varepsilon r\) とする．

\begin{proposition}\label{prop:law-cube-equivariance}
十分大きい \(r\) に対し，全ての \(\theta,\pi\) について
\begin{equation}\label{eq:law-cube-equivariance}
       \beta_{\pi\theta}=(F_\pi)_*\beta_\theta,\qquad
             L_{X,t}(b_X(\beta_\theta))=\beta_\theta
\end{equation}
が成り立つ．
\end{proposition}
\begin{proof}
\eqref{eq:law-cube-window} と \eqref{eq:law-cube-bounds} より，ある \(\delta>0\) について
\begin{equation}\label{eq:law-cube-margin}
      \alpha(c_\circ r+1)+\delta r<h<\kappa c_\circ r-\delta r
\end{equation}
となる．\(A\subseteq H\) が極限点を含み，どの \(A_i\) とも違うとする．その極限点に近づく列の点を加えれば \((A,\mathsf B)\in\widetilde Z\) であり，\eqref{eq:law-price-loss} に当たる差は
\[
      h-\sum_{i<m}(c_\circ r+\theta_i)\sigma_A(\{p_i\})
                       \le h-\kappa c_\circ r<0
\]
となる．\eqref{eq:law-price-test} の右辺は記号によらないため，実際の記号 \(\mathsf L\) で等号は成立せず，\(\beta_\theta(\{A\})=0\) である．

\(\mathscr Q\) では \(\tau_\pi\) が選択を移し，直径と \(w,\psi\) を保つ．従って \(\theta\) を \(\pi\theta\) に替えた緩和費用の \(F_\pi(A)\) での値は元の \(A\) での値に等しい．\(\mathscr Q\) の外で緩和費用が変わり得るのは，極限点を含む集合に記号 \(\mathsf L\) が付く場合だけである．この場合は全ての \(A_i\) が \(\mathscr Q\) に属すため，上の狭義不等式が係数を置換した後にも使える．よって \eqref{eq:law-price-test} で \(M\) を \((F_\pi)_*M\) に，係数を置換後のものに替えた不等式が成り立ち，実際の記号では \((F_\pi)_*\beta_\theta\) に関してほとんど至るところ等号となる．各分割と記号が保たれるので，\NamedRef{命題}{prop:law-swap-max} の証明の交差エントロピーによる評価から第一式を得る．重心を固定すれば \eqref{eq:law-point-cost} の直径項以外の積分は一定である．従って第二式も従う．
\end{proof}

\begin{lemma}\label{lem:law-cube-atoms}
\(U=\ell^{-1/\rho}\exp((-3T/4-\alpha c_\circ r)/\rho)\) とおく．\(r\to\infty\) のとき \(T,\theta\) に関して一様に
\begin{equation}\label{eq:law-cube-atoms}
 \begin{aligned}
 M(\{A_i\})&=U\big(\exp(-\alpha\theta_i/\rho)+o(1)\big),\\
 M\big(\mathscr Q\setminus(\{Z_0\}\cup\{A_i\mid i<m\})\big)&=o(U)
 \end{aligned}
\end{equation}
となる．
\end{lemma}
\begin{proof}
\(\mathscr Q\) で記号は \(\mathsf L,\mathsf B\) に限られ，直径は \(3/4\) である．記号 \(\mathsf L\) の点で正の質量を持ち得るのは，前の証明により \(Z_0\) と各 \(A_i\) だけである．記号 \(\mathsf B\) の部分を \(E\) とすれば，\eqref{eq:law-mass-bounds} と \eqref{eq:law-cube-margin} により，ある定数 \(C>0\) について
\[
 M(E)\le Cq_{\mathsf B}^{-1/\rho}\exp(-3T/(4\rho))
      =CU\exp(-(h-\alpha c_\circ r)/\rho)=o(U)
\]
となる．一方，
\[
 \mathcal P_1(A_i)=\{Z_0\cup D\mid D\in\K(U_i)\}
                       \subseteq \{A_i\}\cup E
\]
である．\eqref{eq:law-mass-bounds} の第一式を \(A_i\) に用い，\eqref{eq:law-price-test} が正の質量を持つ点では等号となることを使うと，
\[
 M(\{A_i\})\le U\exp(-\alpha\theta_i/\rho)
       \le M(\mathcal P_1(A_i))\le M(\{A_i\})+M(E)
\]
を得る．従って \eqref{eq:law-cube-atoms} が成り立つ．
\end{proof}

\subsection{一次 Wasserstein 距離の同時指定}\label{subsec:law-cube-lengths}
正整数 \(k\) を取り，\(m=2k\) とする．\(G=(\Z/2\Z)^k\) の各座標を \(0,1\) で表す．\(e\in G\) に対し，\(e_j=1\) となる各 \(j\) で \(2j,2j+1\) を交換し，残りを固定する置換を \(\pi_e\) とする．以下では \(F_{\pi_e}\) を \(F_e\) と略記する．\(x\in[0,1]^k\) に対し
\[
 \theta_{2j}=0,\qquad\theta_{2j+1}=x_j\quad(0\le j<k),\qquad
 \mu_e=b_X((F_e)_*\beta_\theta)
\]
とおく．\(j\) 番目だけが \(1\) の元を \(g_j\) とし，\(W_j(x)=W_{1,X}(\mu_0,\mu_{g_j})\) と書く．

\begin{lemma}\label{lem:law-cube-transport}
任意の \(e,f\in G\) について
\begin{equation}\label{eq:law-cube-transport}
 W_{1,X}(\mu_e,\mu_f)=\sum_{j<k}|e_j-f_j|W_j(x)
\end{equation}
である．
\end{lemma}
\begin{proof}
\(C_j=P_{2j}\cup P_{2j+1}\) とおく．\(\mathscr Q\) の外で \(F_e\) は恒等写像であり，中では \(\sigma_{F_e(A)}=(\tau_{\pi_e})_*\sigma_A\) である．従って
\[
 \mu_e|_{C_j}=\int_{Z\setminus\mathscr Q}\sigma_A|_{C_j}\dd\beta_\theta(A)
    +\int_{\mathscr Q}(\tau_{\pi_e})_*(\sigma_A|_{C_j})\dd\beta_\theta(A)
\]
は \(e_j\) だけに依存し，その総質量は \(e\) によらない．\(\bigcup_{j<k}C_j\) の外での制限は全て共通である．

各 \(C_j\) の中で輸送を完結できることを示す．任意の結合 \(\lambda\) の \(C_j\times C_j\) への制限を \(\lambda_j\) とする．その二つの周辺測度を \(\mu_e|_{C_j},\mu_f|_{C_j}\) からそれぞれ引いた残りは等しい質量
\[
 a_j^{\circ}=\lambda(C_j\times(X\setminus C_j))
       =\lambda((X\setminus C_j)\times C_j)
\]
を持つ．この残りを \(C_j\) 内で結合する費用は高々 \(3a_j^{\circ}/4\) である．元の \(\lambda\) で \(C_j\) から外へ出る部分の費用は \(3a_j^{\circ}/4\) 以上であり，各 \(j\) のこの部分は互いに素である．よって各 \(\lambda_j\) を残して結合し直し，どの \(C_j\) にも入らない部分では対角上で結合すれば，費用は増えない．従って費用の下限は各 \(C_j\) 内での下限の和となる．\(e_j=f_j\) のときは零であり，\(e_j\ne f_j\) のときは \(0,g_j\) だけを比べたときと同じ下限を得る．これで \eqref{eq:law-cube-transport} が従う．
\end{proof}

\begin{lemma}\label{lem:law-cube-faces}
十分大きい \(r_0>0\) を固定し，\(r=r_0+T/\varepsilon\) とする．\(W_j\) は \([0,1]^k\) 上の連続函数である．\(t,x,j\) によらない \(b,c>0\) があり，
\[
 x_j=0\ \Longrightarrow\ W_j(x)=0,\qquad
 x_j=1\ \Longrightarrow\ W_j(x)\ge 2c\exp(-bt)
\]
が成り立つ．
\end{lemma}
\begin{proof}
\NamedRef{補題}{lem:law-cube-window} と \NamedRef{命題}{prop:law-bary} による重心の弱連続性と，コンパクト距離空間上で \(W_{1,X}\) が弱位相を与えることから連続性を得る．\(x_j=0\) ならば交換しても \(\theta\) は変わらず，\eqref{eq:law-cube-equivariance} より \(\mu_0=\mu_{g_j}\) である．

\(x_j=1\) とする．\(U_{2j}\) とその補集合の距離は \(d'>1/2\) であるから，\(\varphi=\mathbf1_{U_{2j}}/2\) は \(1\)-Lipschitz である．各 \(A_i\) で \(\int_X\varphi\dd\sigma_{A_i}\) は \(i=2j\) のとき \(\alpha/2\)，それ以外では零である．\(Z_0\) と \(\mathscr Q\) の外は動かないので，\eqref{eq:law-cube-atoms} により
\[
 \begin{aligned}
 W_j(x)&\ge\int_X\varphi\dd(\mu_0-\mu_{g_j})\\
 &=\exp(-\Lambda/\rho)U
        \Big(\frac{\alpha}{2}(1-\exp(-\alpha/\rho))+o(1)\Big)
 \end{aligned}
\]
となる．\eqref{eq:law-cube-bounds} から \(D=1/(1+\rho)+\alpha c_\circ/\rho\) として
\[
 \log\big(\exp(-\Lambda/\rho)U\big)=-Dr-3T/(4\rho)+O(1)
\]
を得る．従って \(b=(D/\varepsilon+3/(4\rho))/a_0\) とし，\(r_0\) を十分大きく取って \(c>0\) を十分小さく取ればよい．
\end{proof}

同時に値を指定するために用いる中間値の性質を，単体の細分から確認しておく．

\begin{lemma}\label{lem:law-cube-intermediate}
\(j=0,\ldots,k-1\) に対して \(h_j\colon[0,1]^k\to\R\) を連続函数とする．もしも全ての \(j\) で \(x_j=0\) の面上で \(h_j(x)<0\)，\(x_j=1\) の面上で \(h_j(x)>0\) ならば，\(h_j\) は共通零点を持つ．
\end{lemma}
\begin{proof}
\(p(s)=\max\{0,\min\{1,s\}\}\) とし，各座標に \(p\) を施す写像を \(P\) とする．\(h=(h_j)_{j<k}\) と書く．立方体を含む \(k\) 次元単体 \(D\) を取り，連続写像
\[
          G_D(y)=P\big(P(y)-h(P(y))\big)\qquad(y\in D)
\]
を考える．不動点は立方体内にあり，面上の符号条件により内部に限られるので，共通零点である．

\(D\) の重心座標を \(\lambda_0,\ldots,\lambda_k\) とする．背理法で \(G_D\) の不動点の存在を示す．\(G_D\) が不動点を持たないと仮定する．重心細分を繰り返し，各細分の各頂点 \(y\) で \(\lambda_i(y)>\lambda_i(G_D(y))\) となる番号 \(i\) を一つ付ける．座標の和が両側で \(1\) なのでこの番号は取れ，\(y\) の属するどの面に対してもその面の頂点の番号となる．

この面の条件を満たす番号付けでは，全番号を持つ小単体の個数は奇数である．実際，次元零では一つである．\(k\) 次元の各小単体で \(0,\ldots,k-1\) を持つ余次元一の面を数える．内部の面は二回数えられ，境界で数える面は番号 \(k\) の頂点の対面に限られる．帰納法により境界での個数は奇数である．一方，各小単体でこの個数は全番号があれば一つ，一つの番号を重ねて \(0,\ldots,k-1\) がそろえば二つ，それ以外では零である．よって主張を得る．

重心細分で最大直径は一回ごとに \(k/(k+1)\) 倍以下になる．実際，同じ小単体の二頂点は包含関係のある二面の重心であり，大きい面の重心では小さい面の重心に少なくとも \(1/(k+1)\) の重みがある．各細分で全番号を持つ小単体を一つ選び，番号 \(i\) の頂点を \(y_{n,i}\) と書く．コンパクト性と直径の評価から，共通の部分列に沿って全ての \(y_{n,i}\) が同じ \(y\) に収束する．極限を取ると
\[
             \lambda_i(y)\ge\lambda_i(G_D(y))\qquad(0\le i\le k)
\]
となる．和が等しいので全て等号であり，\(y=G_D(y)\) となって矛盾する．
\end{proof}

\begin{theorem}[一時刻での距離の同時指定]\label{thm:law-cube}
\NamedRef{系}{prop:law-selector} を満たす選択を一つ固定し，\(k\) を正整数とする．非孤立点が \(2k\) 個で，等長自己同型群が自明である可算なコンパクト距離空間 \(\MetricSpace{X}{d}\)，\(\Kmetric{X}{d}\) の全ての単点集合を固定する \(G=(\Z/2\Z)^k\) の等長作用 \(e\mapsto F_e\) および正定数 \(b,c\) で次の性質を満たすものが存在する．任意の \(t\ge0\) と \(0<v_j\le c\exp(-bt)\ (0\le j<k)\) に対し，\(X\) 上の全台確率測度 \(\{\mu_e\}_{e\in G}\) を
\begin{equation}\label{eq:law-cube}
 \begin{aligned}
      L_{X,t}(\mu_e)&=(F_e)_*L_{X,t}(\mu_0),\\
      W_{1,X}(\mu_e,\mu_f)&=\sum_{j<k}v_j|e_j-f_j|
                         \qquad(e,f\in G)
 \end{aligned}
\end{equation}
となるように選べる．
\end{theorem}
\begin{proof}
\NamedRef{補題}{lem:law-cube-action} で構成した作用を \(G\) に制限し，\NamedRef{補題}{lem:law-cube-faces} の \(r_0,b,c\) を取る．各 \(h_j=W_j-v_j\) に \NamedRef{補題}{lem:law-cube-intermediate} を用いれば，全ての \(j\) について \(W_j(x)=v_j\) となる \(x\) を得る．この \(x\) から定めた \(\mu_e\) は \NamedRef{補題}{lem:law-cube-window} と \NamedRef{系}{cor:law-fullbase} により全台である．\eqref{eq:law-cube-equivariance} を \(\theta\) と \(\pi_e\theta\) に用いれば第一式が，\eqref{eq:law-cube-transport} から第二式が従う．
\end{proof}

各対 \(e,f\) について対応を \(F_{e+f}\) に取ると，\((F_{e+f})_*L_{X,t}(\mu_e)=L_{X,t}(\mu_f)\) である．全ての印を用いたとき \(D_t(\mu_e,\mu_f)=0\) であり，基礎では恒等写像だけが使えるため \(D_\infty(\mu_e,\mu_f)\) は \eqref{eq:law-cube} の第二式の値である．

\begin{corollary}\label{cor:law-finite-l1}
選択を \NamedRef{定理}{thm:law-cube} と同様に固定し，\(\MetricSpace{S}{h}\) を有限距離空間とする．もしも \(\MetricSpace{S}{h}\) が実 \(L^1\) 空間に等長に埋め込めるならば，等長自己同型群が自明である一つの可算なコンパクト距離空間 \(\MetricSpace{X}{d}\) と正定数 \(b,c\) で，次の性質を満たすものがある．任意の \(t\ge0,\ 0<\lambda\le c\exp(-bt)\) に対して，\(X\) 上の全台確率測度 \(\{\mu_s\}_{s\in S}\) を
\[
             W_{1,X}(\mu_s,\mu_{s'})=\lambda h(s,s')
                    \qquad(s,s'\in S)
\]
となるように選べ，持ち上げ \(L_{X,t}(\mu_s)\) は全て単点集合を一つずつ固定する冪空間の等長自己同型写像で移り合う．
\end{corollary}
\begin{proof}
一点以下ならば \NamedRef{定理}{thm:law-cube} の一頂点でよい．二点以上とし，埋め込みを表す可積分函数 \(f_s\) を共通の測度空間上で取る．空でない真部分集合 \(E\subsetneq S\) ごとに
\[
 u_E=\max\Big\{0,\min_{s\notin E}f_s-\max_{s\in E}f_s\Big\}
\]
とおく．各 \(u_E\) は可積分である．各点で有限個の値を小さい順に並べ，隣接する異なる値の差を足せば
\[
 |f_s-f_{s'}|=\sum_E u_E\,|\mathbf1_E(s)-\mathbf1_E(s')|
\]
となる．実際，正の差ごとにその下側の添字集合が一意に定まり，二つの値の間の差だけが右辺に残る．積分して係数が零の項を除き，残りを \(E_j\)，その係数を \(w_j>0\ (0\le j<k)\) とする．\NamedRef{定理}{thm:law-cube} の定数 \(b\) はそのままにし，\(c\) を \(\max_j w_j\) で割ったものをこの系の定数に取れば，\(v_j=\lambda w_j\) と指定できる．\(s\) に座標 \((\mathbf1_{E_j}(s))_{j<k}\) の測度を対応させると結論を得る．
\end{proof}
\notepart{moments}{Haar 積分の最良指数と安定性}\label{part:moments}
\section{非復元抽出の木と三次モーメント}\label{sec:law-cubic-tree}
\NamedRef{定理}{thm:law-moment} では一つずつ条件を増やした．三次では，一点の条件だけで最良の評価ができる．まず \NamedRef{定理}{thm:law-haar-flags} の積を木に沿う非復元抽出の確率とみなす．次に抽出の結果を順次与え，そのたびに条件付き期待値の三次モーメントがどれだけ増えるかを計算する．

\subsection{最初の抽出}
第\ref{sec:law-prob}節の \(a=(b,P,\tau)\) のうち，\(0<k_a<M_a\) となるものだけを使う．\(x\in X\) を取り，\(\{x\}\) を含む成分が \(\mathscr T_a\) に属するとき，この成分を \(x\) が \(a\) で指定する\emph{位置}と呼ぶ．\(x\) が位置を指定する \(a\) を \(b\) の大きい順に並べる．同じ \(b\) では高々一つである．

\begin{lemma}\label{lem:law-first-draw}
もしも \(a\) がある \(x\) についてこの列の最初の項ならば，\(M_a\ge2k_a\) である．
\end{lemma}
\begin{proof}
\NamedRef{定理}{thm:law-haar-flags} より \(\SingleError{x}\le b\) となる確率は \(1\) である．\(\gamma\) は全台で \(\SingleError{x}\) は連続なので，\(\SingleError{x}(F)\le b\) である．\(y\in F(\{x\})\) を取り，\(y\) の属する \(\sim_b\) の類を \(Q\) とする．\NamedRef{命題}{lem:tuple-ballmark} と \NamedRef{補題}{lem:law-row-class} より
\[
          F(\K(P))=\K(Q)
\]
を得る．実際，\eqref{eq:law-row-bijection} をこの一つの類について得るには \(F(\{x\})\sim_b\{y\}\) だけでよい．\NamedRef{命題}{prop:law-exchange-count} の証明もこの二つの類の間の対応だけを使うので，\((b,Q,\tau)\) の二つの個数も \(M_a,k_a\) である．

もしも \(\mathscr T_a\) の一つの元 \(\K(C)\) が \(F\) で単点成分 \(\K(D)\) に移るならば，\((C,D)\) は \(F\) の印である．\(\K(C)\) はそれ自身と交わり，他の成分はこれと交わらない．従って印付き等長型が同じ成分はほかになく，\(k_a=M_a=1\) となり矛盾する．よって \(k_a\) 個の像は全て単点成分以外の \(M_a-k_a\) 個に含まれる．
\end{proof}

\subsection{木の上での表示}
\(\varepsilon>0\) を固定し，\(b>\varepsilon\) の段だけを残す．各 \(a\) について \(M_a\) 個の成分から \(k_a\) 個を一様に選ぶ有限確率空間を取り，その積を \((\Omega,\mathbb P)\) とする．指定した位置が選ばれることを，その位置を\emph{通過する}という．\(x\in X,\ h>0\) に対し，\(x\) の指定する位置のうち \(b>\max\{h,\varepsilon\}\) のものを順に並べて有限列を作る．これを\emph{語}と呼び，語の全ての位置を通過する集合を考える．空の語には全空間を対応させる．

\begin{proposition}\label{prop:law-cubic-tree}
上の全ての語は空の語を根とする有限木の頂点となる．一つの \(a\) に属する位置は同じ頂点から出る辺を与える．各語 \(z\) の通過集合を \(E_z\) とすると，非負の重み \(\omega_z\) を \(\sum_z\omega_z=1\) となるように取って
\[
 Z_\varepsilon=\sum_z\omega_z\ind_{E_z}
\]
とおくことにより，
\begin{equation}\label{eq:law-cubic-tree-approx}
 \begin{aligned}
  \left|\CubicExpect Z_\varepsilon^3-P_{3,t}\right|&\le 3t\varepsilon,\\
  B_\varepsilon:=\max_z\mathbb P(E_z)^{1/3}
         \CubicExpect[Z_\varepsilon\mid E_z]&\le \CubicTest{1}+t\varepsilon
 \end{aligned}
\end{equation}
を得る．ここで \(\CubicExpect\) は \(\mathbb P\) に関する期待値である．
\end{proposition}
\begin{proof}
各語の末尾を除いたものも \(h\) を大きくすれば得られる．末尾を除く操作で辺を定めればよい．一つの \(a\) の位置を指定する二点は同じ \(P\) に属し，距離が \(b\) 以下である．従ってより大きいどの歩幅でも同じ成分に属し，それまでの指定は等しい．これで位置と辺の対応が従う．

\(X\times(0,\infty)\) から頂点集合へ，\((x,h)\) をその語に移す写像を取る．これは有限開閉分割と \(h\) の区間で定まる Borel 写像である．\eqref{eq:law-moment-identity} の \(\lambda\) の像測度を \((\omega_z)_z\) とする．\NamedRef{定理}{thm:law-haar-flags} から，任意有限個の語の同時通過確率は対応する条件
\[
          \SingleError{x}\le\max\{h,\varepsilon\}
\]
の同時確率と等しい．従って全ての語の指示函数の同時法則が等しい．同じ語に対応する条件どうしは確率 \(1\) で一致するので，各語の代表を一つずつ選んでよい．Tonelli の定理より，\(Z_\varepsilon\) の法則は \((\mathscr J,\gamma)\) 上の函数
\[
         J\longmapsto\int_{X\times(0,\infty)}
               \ind_{\{\SingleError{x}(J)\le\max\{h,\varepsilon\}\}}
                     \dd\lambda(x,h)
\]
の像測度に等しく，各代表の条件の下でも同じことがいえる．この函数と \(Z_t\) の差の絶対値は \(1-\exp(-t\varepsilon)\le t\varepsilon\) 以下である．両函数は \([0,1]\) に値を取るから \eqref{eq:law-cubic-tree-approx} を得る．
\end{proof}

\subsection{三次モーメントの増分}
以下では有限木を一つ取り，各頂点から出る辺を組に分ける．各組 \(g\) ごとに \(M\) 個の位置から \(k\) 個を一様に抽出し，辺を相異なる高々 \(k\) 個の位置に対応させる．\(1\le k<M\) とし，\(p=k/M\) とおく．根から出る組に限り \(p\le1/2\) を仮定する．確率空間はこれらの有限確率空間の積とする．\NamedRef{命題}{prop:law-cubic-tree} の木は \NamedRef{補題}{lem:law-first-draw} によりこの仮定を満たす．

各頂点 \(z\) に非負の重み \(w_z\) を置き，
\begin{equation}\label{eq:law-tree-normalization}
 \begin{gathered}
 \TreeSum=\sum_z w_z\ind_{E_z},\quad L=\sum_z w_z,\quad
 \mu=\CubicExpect\TreeSum>0,\quad \TreeReciprocal{z}=1/\mathbb P(E_z),\\
 \TreeMean{z}=\CubicExpect[\TreeSum\mid E_z]\le\TreeReciprocal{z}^{1/3},
 \qquad \TreeMass{z}=w_z/\TreeReciprocal{z},\qquad \eta(z)=\TreeMass{z}/\mu
 \end{gathered}
\end{equation}
とする．ここから第\ref{sec:law-cubic-sharp}節まで \(\mu\) は実数である．根の条件より \(\mu\le1\) であり，\(\eta\) は頂点集合上の確率である．\NamedRef{命題}{prop:law-cubic-tree} で \(w_z=\omega_z/B_\varepsilon\) とすれば \eqref{eq:law-tree-normalization} が成り立ち，\(L=1/B_\varepsilon\) である．目標は \(\CubicExpect\TreeSum^3\le L^{s_*}\) を示すことである．

頂点 \(v\) から出る一組 \(g\) を取り，\(\mathbb P\) の下で位置 \(i\) の抽出の指示函数を \(X_i\) とする．対応する子を \(vi\) と書く．\(z\succeq vi\) は \(z\) が \(vi\) またはその子孫であることを表す．
\begin{equation}\label{eq:law-tree-branch}
 \begin{gathered}
 b_i=\sum_{z\succeq vi}w_z\frac{\TreeReciprocal{v}}{p\TreeReciprocal{z}},
 \quad \bar b=M^{-1}\sum_{i<M}b_i,\quad
 W_g=\sum_{i<M}b_iX_i,\quad U_g=p\sum_{i<M}b_i,\\
 d_i=\frac{(1-p)M}{M-1}(b_i-\bar b),\qquad
 V_g=\CubicExpect(W_g-U_g)^2,\quad K_g=\CubicExpect(W_g-U_g)^3
 \end{gathered}
\end{equation}
とおく．辺に対応しない位置では \(b_i=0\) とする．\(b_i\) は \(vi\) に到達したときの，その下の部分木から来る寄与の平均である．位置 \(i\) を通過したとき他の各位置を通過する条件付き確率は \((k-1)/(M-1)\) なので，
\begin{equation}\label{eq:law-tree-change}
 \begin{gathered}
 d_i=\CubicExpect[W_g\mid X_i=1]-U_g,\qquad V_g=p\sum_{i<M}b_i d_i,\\
 \TreeMean{vi}-\TreeMean{v}=d_i\qquad(vi\text{ が子であるとき})
 \end{gathered}
\end{equation}
となる．第二式は \(V_g=\CubicExpect[W_g(W_g-U_g)]\) による．第三式では，\(E_v\) の下でこの組の外の平均は \(X_i\) によらないことを用いた．

\begin{lemma}\label{lem:law-cubic-identity}
各組 \(g\) の出発頂点を \(v(g)\) と書き，
\[
              Q_g=K_g-\tfrac32 p\sum_{i<M}b_i d_i^2+V_g
\]
とおく．このとき
\begin{equation}\label{eq:law-cubic-identity}
 \CubicExpect\TreeSum^3
  =\sum_z\TreeMass{z}\left(\tfrac32\TreeMean{z}^2-\TreeMean{z}
       -\tfrac12\mu^2+\mu\right)+\sum_g\frac{Q_g}{\TreeReciprocal{v(g)}}
\end{equation}
が成り立つ．
\end{lemma}
\begin{proof}
根に近い方から組ごとに抽出の結果を与える．\(g\) の結果を与える直前の \(\TreeSum\) の条件付き期待値を \(W\) とすると，直後のものは \(v=v(g)\) として
\[
                   W+\ind_{E_v}(W_g-U_g)
\]
である．実際，\(E_v\) でなければ寄与は変わらず，\(E_v\) では \(vi\) の下の抽出の結果はどれもまだ与えていない．\(W_g\) はそれまでの情報から独立である．\(\CubicExpect[W\ind_{E_v}]=\TreeMean{v}/\TreeReciprocal{v}\) なので，三乗の期待値の増分を足すと
\begin{equation}\label{eq:law-cubic-mart}
         \CubicExpect\TreeSum^3=\mu^3+
           \sum_g\frac{3\TreeMean{v(g)}V_g+K_g}{\TreeReciprocal{v(g)}}
\end{equation}
となる．\eqref{eq:law-tree-change} を使い，
\[
 3\TreeMean{v}d_i=\tfrac32(\TreeMean{vi}^2-\TreeMean{v}^2)-\tfrac32 d_i^2
\]
と書く．辺 \(vi\) を通る語の \(\nu\) 質量は \(p b_i/\TreeReciprocal{v}\) である．根から語 \(z\) までの経路の辺を \(vi\preceq z\) と書く．途中の頂点の項が打ち消し合うので，
\[
 \sum_{vi\preceq z}\bigl(\TreeMean{vi}^2-\TreeMean{v}^2\bigr)=\TreeMean{z}^2-\mu^2,\qquad
 \sum_{vi\preceq z}d_i=\TreeMean{z}-\mu
\]
が成り立つ．この二つの式を \eqref{eq:law-cubic-mart} に代入し，\(\sum_z\TreeMass{z}=\mu\) を用いればよい．
\end{proof}

\subsection{一組の寄与}
\(x=(1-p)/p,\ A(x)=1/x+1/2\) と書く．一つの組の中では添字を省略し，\(U=U_g,\ V=V_g,\ K=K_g\) とする．

\begin{lemma}\label{lem:law-cubic-group}
もしも \(p\le1/2\) ならば
\begin{equation}\label{eq:law-tree-low}
 Q_g\le p\sum_{i<M}b_i\{d_i-A(x)d_i^2\}\le\frac{U}{4A(x)}
\end{equation}
となり，\(p=1/2\) のとき第一の不等式は等号である．もしも \(p>1/2\) ならば
\begin{equation}\label{eq:law-tree-high}
       Q_g\le Ux\max\left\{\frac14,\frac47\left(\frac12+\frac U4\right)^2\right\}
\end{equation}
となる．
\end{lemma}
\begin{proof}
\(p=1/2\) ならば抽出した位置全体をその補集合に替えると \(W_g-U\) の符号が反転するので \(K=0\) である．以下 \(M\ge3\) としてよい．\(y_i=b_i-\bar b,\ \ell=(1-p)M/(M-1)\) とおく．\(\sum_i y_i=0\) より
\[
 \begin{aligned}
 V&=p\ell\sum_i y_i^2,\\
 K&=p(1-p)(1-2p)\frac{M^2}{(M-1)(M-2)}\sum_i y_i^3\\
  &=\frac{(1-2p)(M-1)}{(1-p)(M-2)}
                   \left(p\sum_i b_i d_i^2-\ell\bar b V\right)
 \end{aligned}
\]
を得る．実際，\((\sum_i y_i X_i)^3\) で三添字が全て同じ，二つだけ同じ，全て異なる項に分けると，係数の和は順に \(\sum_i y_i^3\) の \(1,-3,2\) 倍である．各々に同時確率 \(p,(k)_2/(M)_2,(k)_3/(M)_3\) を掛けて足せばよい．ただし \(j>k\) のとき \((k)_j=0\) とする．

非負な \(b_i\) に対し
\[
                  \sum_i y_i^3\le(M-2)\bar b\sum_i y_i^2
\]
である．実際，右辺から左辺を引けば \(\sum_{i<j}b_i b_j(b_i+b_j-2\bar b)\) となる．これを \(M\) 倍して三つ組ごとに集めると，各三つ組の値を \(a,b,c\) として
\[
                 ab(a+b)+bc(b+c)+ca(c+a)-6abc\ge0
\]
を足したものとなる．従って \(p<1/2\) のときは \(K\le ((1-2p)/(1-p))p\sum_i b_i d_i^2\) となり，平方完成により \eqref{eq:law-tree-low} を得る．

\(p>1/2\) のときは \(h=(1-x)/(M-2)\) とおく．\(K\) の式より
\[
 \begin{aligned}
 Q_g&=p\sum_i b_i\left\{(1+hU)d_i-(A(x)+h/x)d_i^2\right\}\\
    &\le Ux\,\frac{(1/2+hU/2)^2}{1+x/2+h}
 \end{aligned}
\]
である．\(M-k\ge1\) より \(0\le h\le x\) であり，\(1/2<x<1\) ならば \(M\ge5\) なので \(h\le1/6\) である．\(0<x\le1/2\) では最後の分数は \(h\) の凸函数なので \(h=0,x\) を調べればよい．前者では \(1/4\) 以下，後者では \(x\) の凸函数となり，\(x=0,1/2\) での値が \eqref{eq:law-tree-high} の二候補である．\(1/2<x<1\) では分数は \((4/5)(1/2+U/12)^2\) 以下である．\(U\le2/3\) ならこれは \(1/4\) 以下であり，\(U\ge2/3\) なら \((1/2+U/4)/(1/2+U/12)\ge6/5\) より第二の候補以下である．
\end{proof}

\begin{lemma}\label{lem:law-outside-mean}
\(D=(\max\{2\mu-r,0\})^2/r\) とおく．もしも \(v=v(g)\) が根でなければ
\[
                    U_g\le \TreeReciprocal{v}^{1/3}-D
\]
が成り立つ．
\end{lemma}
\begin{proof}
\(v\) に至る最初の辺を \(i\) とし，その組の \(M,k,p,U,b_i,d_i\) を使う．\(T=1/p\ge2,\ d_0^*=T^{1/3}-\mu\) とすると，この組の各辺で \(d_i\le d_0^*\) なので
\[
 \begin{aligned}
 b_i&\le\frac{1-p/k}{1-p}d_0^*+\frac Uk,\\
 b_i-d_i&\le\frac{p(1-1/k)}{1-p}d_0^*+\frac Uk,\\
 \frac Uk&\le\min\left\{\frac\mu k,\frac{p(1-p/k)}{(1-p)^2}d_0^*\right\}
 \end{aligned}
\]
である．初めの二式では \eqref{eq:law-tree-branch} の \(d_i\) の式を使った．第三式では \(U\le\mu\) と，第一式を高々 \(k\) 個の位置で足して \(p\) 倍したものを使った．

\(d_0^*/(T-1)\) と \((T-1/k)/(T-1)\) は \(T\) について非増加なので，後二式で \(T=2\) の上界が使える．\(d_*=r-\mu,\ z=1/k\) とすれば
\[
      b_i-d_i\le (1-z)d_*+\min\{\mu z,(2-z)d_*\}
\]
となる．\(\mu\ge r/2\) なら右辺は \(0\le z\le1\) で \(z=2d_*/r\) のとき最大となり，その値は \(3d_*-4d_*^2/r\) である．よって \(\mu+d_i-b_i\ge D\) となる．\(\mu<r/2\) なら左辺の非負性で十分である．この左辺は最初の辺を通ったとき，その部分木の外から来る寄与の平均である．\(E_v\) を条件にしても，その先の抽出は外から独立なのでこの値は変わらない．従って \(U_g\le\TreeMean{v}-D\) となる．
\end{proof}

\subsection{経路に沿う評価}
次の二つの補題で，\eqref{eq:law-cubic-identity} の \(Q_g\) の項を経路に沿って足す．上からの評価に用いる函数を
\[
 \begin{aligned}
 f_\tau(t)&=(\mu^{s-1}-\tau)t^s-\tfrac32 t^{2/3}+t^{1/3},
       &s&=s_*,\\
 G(t)&=f_0(t)+\tfrac12\mu^2-\mu,
       &e_*&=3r-2-2^s
 \end{aligned}
\]
とおく．ここで \(t\) は正の実変数である．この選び方は，\eqref{eq:law-cubic-identity} の括弧内の \(\TreeMean{z}\) を上界 \(\TreeReciprocal{z}^{1/3}\) に替えた値に \(G(\TreeReciprocal{z})\) を足せば \(\mu^{s-1}\TreeReciprocal{z}^{s}\) になることによる．

以下の小数は有理数として用いる．\eqref{eq:law-cubic-value} より
\begin{equation}\label{eq:law-cubic-decimals}
 \begin{aligned}
 1.25992104989&<r<1.25992104990,\\
 1.0026785833480&<y_*<1.0026785833481,\\
 0.83137055476&<s<0.83137055478,\\
 0.000388&<e_*<0.000389
 \end{aligned}
\end{equation}
である．初めの二行では両端を三乗して比較する．後二行および以下で対数を用いる数値の比較は，\(a>0,\ v=(a-1)/(a+1)\) として
\[
 \left|\log a-2\sum_{j<30}\frac{v^{2j+1}}{2j+1}\right|
              \le\frac{2|v|^{61}}{61(1-v^2)}
\]
で確かめられる．これは等比級数の積分による．例えば最終行では \(e_*\) の各候補 \(c\) に対する \(\log(3r-2-c)\) と \(s\log 2\) を比べる．また \(t\ge2,\ 0\le\tau\le0.04\) で
\begin{equation}\label{eq:law-cubic-derivative}
  t\frac{\dd f_\tau}{\dd t}(t)
     \ge(1-\tau)s t^s-t^{2/3}+\tfrac13 t^{1/3}>0.25
\end{equation}
である．右辺の式は \(t=2\) で \(0.25\) より大きい．また \(0.96s^2 2^{s-2/3}>2/3\) なので，\(\log t\) に関する微分は \((1-\tau)s^2 t^s-(2/3)t^{2/3}+t^{1/3}/9>0\) である．

\begin{lemma}\label{lem:law-cubic-later}
\(T=1/p\) とし，\(\mu>0.994\) ならば \(\tau=0.013\)，それ以外では \(\tau=0\) とする．もしも \(v=v(g)\) が根でなければ
\begin{equation}\label{eq:law-cubic-later}
         Q_g\le U_g\{f_\tau(\TreeReciprocal{v}T)
                                      -f_\tau(\TreeReciprocal{v})\}
\end{equation}
が成り立つ．
\end{lemma}
\begin{proof}
\(C=\TreeReciprocal{v}^{1/3}\ge r,\ x=T-1\) とする．\(x\ge1\) では \eqref{eq:law-tree-low} を使う．\(1/(4A(x))=x/(4+2x)\) は \(x=0\) で零であり，\(\log(1+x)\) に関する微分は \(1/4\) 以下である．よって \eqref{eq:law-cubic-derivative} で十分である．

\(0<x<1\) とし，\(g_j(x)=((1+x)^j-1)/x\) と書く．\eqref{eq:law-tree-high} と \NamedRef{補題}{lem:law-outside-mean} より，
\[
 \begin{aligned}
  \frac{f_\tau(C^3(1+x))-f_\tau(C^3)}{x C^2}
    &=(\mu^{s-1}-\tau)C^{3s-2}g_s(x)
                      -\tfrac32g_{2/3}(x)+\frac1C g_{1/3}(x)\\
    &\ge\frac1{C^2}\max\left\{\frac14,
                        \frac47\left(\frac12+\frac{C-D}4\right)^2\right\}
 \end{aligned}
\]
を示せばよい．第一行の右辺の \(\log C\) に関する微分は
\[
       0.987(3s-2)\frac{2^s}{r^2}(2^s-1)-\frac1{3r}>0
\]
以上である．第二行の右辺は \(D\le r<2\) より非増加である．従って \(C=r\) で比較する．以下，両辺に \(r^2\) を掛ける．

まず \(\mu=1\) として \(2\le t\le4\) で
\[
        t^{4/3}\frac{\dd^2f_\tau}{\dd t^2}(t)
         =\tfrac13-(1-\tau)s(1-s)t^{s-2/3}-(2/9)t^{-1/3}
\]
を調べる．右辺は \(\log t\) について凹で，両端で \(\tau=0.013\) なら正，\(\tau=0\) なら \(-0.0003\) より大きい．従って前者では \((f_\tau(2+2x)-f_\tau(2))/x\) は \(2(\dd f_\tau/\dd t)(2)>0.292\) 以上である．後者では二階微分が \(-0.00015\) より大きいので，この差を \(x\) で割ったものは \(0.3118-0.0003 x>0.311\) より大きい．

もとの \(\mu\) に戻すと，\(\mu>0.994\) では左辺は今の下界 \(0.292\) 以上であり，右辺は \(r-D<0.84\) により \(0.289\) 未満である．\(\mu\le0.994\) では左辺は
\[
 \begin{aligned}
  0.311+2^s(2^s-1)(\mu^{s-1}-1)
       &\ge 0.311+0.233(1-\mu)+0.136(1-\mu)^2\\
       &=:P(\mu)
 \end{aligned}
\]
以上である．ここでは \(g_s(x)\ge 2^s-1\) と
\[
    \mu^{s-1}-1\ge(1-s)(1-\mu)+\tfrac12(1-s)(2-s)(1-\mu)^2
\]
を用いた．一方，\(Q(\mu)=(4/7)(1/2+(r-D)/4)^2\) とおく．これは \(\mu\le r/2\) で定数，\(\mu\ge r/2\) で \((4/7)(1/2+\mu-\mu^2/r)^2\) となる凹函数である．実際，接続点での微分は零で，後半では
\[
          (1-2\mu/r)^2<0.35<1<(2/r)(1/2+\mu-\mu^2/r)
\]
である．凸函数 \(P-Q\) は \(\mu=0.827\) での値が \(0.0039\) より大きく，そこでの微分の絶対値は \(0.001\) 未満である．接線で下から抑えると \(P>\max\{1/4,Q\}\) を得る．
\end{proof}

以後，根の重みを \(w\)，最初の辺 \(i\) を通る語の \(\nu\) 質量を \(u_i=p b_i\) と書く．辺が属する組ごとに \(T_i=1/p\) とし，
\[
      v_i=\frac{M u_i-U_g}{M-1},\qquad
         \epsilon_i=r-\mu-v_i,\qquad c=1-3(r-\mu)
\]
とおく．同じ組で各 \(i\) を動かすとき，\(M,p,U_g\) は共通である．添字 \(i\) は異なる組の位置を区別するものとする．

\begin{lemma}\label{lem:law-cubic-first}
最初の辺 \(i\) について \(\epsilon_i\ge0\) であり，
\begin{equation}\label{eq:law-cubic-first}
 \begin{aligned}
  G(T_i)-d_i+A(T_i-1)d_i^2
    &\ge -e_*+0.079(1-\mu)+0.04(T_i^s-2^s)\\
    &\quad+c\epsilon_i+1.5\epsilon_i^2
 \end{aligned}
\end{equation}
が成り立つ．もしも \(\mu\le0.994\) ならば，左辺は \(0.00008\) より大きい．
\end{lemma}
\begin{proof}
\eqref{eq:law-tree-branch} より \(d_i=(T_i-1)v_i\) である．従って
\[
        v_i\le\frac{T_i^{1/3}-\mu}{T_i-1}\le r-\mu
\]
となる．最後は立方根の凹性と \(\mu\le1\) による．\(v_i\) を固定し \(T=T_i\) を変数とすると，
\[
 d_i-A(T-1)d_i^2=(T-1)v_i-\tfrac12(T^2-1)v_i^2
\]
の \(\log T\) に関する微分は \(T v_i-T^2v_i^2\le1/4\) である．\eqref{eq:law-cubic-derivative} で \(\tau=0.04\) とすれば \(T=2\) で示せばよい．そのとき左辺は
\[
       2^s\mu^{s-1}+2\mu^2-3r\mu+c\epsilon_i+1.5\epsilon_i^2
\]
である．初めの三項の和は \(\mu=1\) で \(-e_*\)，微分は \(4-3r-(1-s)2^s<-0.079\) 以下である．これで \eqref{eq:law-cubic-first} を得る．\(r-1/3\le\mu\le0.994\) ならば \(c\ge0\) であるから後半も従う．\(\mu<r-1/3\) では \(G(2)\) はさらに大きく，\(v_i-1.5v_i^2\) の上界には \(\mu=r-1/3\) と同じ \(1/6\) を使える．
\end{proof}

\subsection{寄与の大きい三辺}
\begin{proposition}\label{prop:law-cubic-three}
\eqref{eq:law-tree-normalization} の有限木で根以外に正の重みがあるとする．もしも \(\CubicExpect\TreeSum^3\ge L^s\) ならば，\(u_i>1/5\) となる最初の辺はちょうど三本あり，\(M=10,\ k=5\) の同じ組に属する．この三辺を\emph{主な三辺}と呼ぶ．この組の \(U_g\) を \(U\)，主な三辺以外の最初の辺の \(u_i\) の和を \(z_0\) とおく．主な三辺の各々を \(i\) とすれば，
\begin{equation}\label{eq:law-cubic-local}
 \begin{gathered}
 0.999<\mu\le1,\qquad 0.994<U\le1,\\
      1-\mu+w+z_0<0.006,\qquad 1.98<L<2.041,\\
 0.327<u_i<0.335,\qquad
      0\le r-\mu-(10u_i-U)/9<0.006
 \end{gathered}
\end{equation}
が成り立つ．
\end{proposition}
\begin{proof}
\eqref{eq:law-cubic-identity} の括弧内で \(\TreeMean{z}\) を \(\TreeReciprocal{z}^{1/3}\) に替えれば上界となる．実際，\(0\le y\le C,\ C\ge1\) のとき \(1.5y^2-y\) は \(y=C\) で最大になる．根では括弧内は \(\mu^2\le\mu^{s-1}\) である．各組 \(g\) について，その組を通る語の \(\nu\) 質量が \(U_g/\TreeReciprocal{v(g)}\) であることに注意する．根からの各経路に沿って \eqref{eq:law-tree-low} と \eqref{eq:law-cubic-later} を使う．最初の辺には \(G(T_i)\) から \eqref{eq:law-cubic-first} の左辺を引いた値，その後には \(f_\tau\) の差を割り当てる．最初の項を \(G(T_i)\)，それ以降を \(f_0\) の差とした和は \(G(\TreeReciprocal{z})\) である．従って \(\mu\le0.994\) ならば \NamedRef{補題}{lem:law-cubic-first} と Jensen の不等式より
\[
       \CubicExpect\TreeSum^3<\mu^s\CubicExpect_\eta\TreeReciprocal{z}^s
          \le\mu^s\big(\CubicExpect_\eta\TreeReciprocal{z}\big)^s=L^s
\]
となり，矛盾する．ここで \(\CubicExpect_\eta\) は \(z\) を \(\eta\) に従って取るときの期待値である．

よって \(\mu>0.994,\ c>0.20\) である．\(N=\mu-w>0\) とおくと，同じ計算で
\begin{equation}\label{eq:law-cubic-deficits}
 \begin{aligned}
 \CubicExpect\TreeSum^3
 &\le\mu^s\CubicExpect_\eta\TreeReciprocal{z}^s
                 +N(e_*-0.079(1-\mu))\\
 &\quad-\sum_i u_i\{0.04(T_i^s-2^s)+c\epsilon_i+1.5\epsilon_i^2\}\\
 &\quad-0.013\sum_i\sum_{z\succeq i}\TreeMass{z}
                              (\TreeReciprocal{z}^s-T_i^s)
 \end{aligned}
\end{equation}
を得る．最終行の \(T_i^s\) を \(2^s\) に替え，その分は前の行の \(0.04\) の項を用いる．根では \(\TreeReciprocal{z}=1\) なので，最終行の和に根の項を加えても上界である．よって
\[
  L^s\le(\mu^s-0.013\mu)\CubicExpect_\eta\TreeReciprocal{z}^s
                                      +0.013\mu 2^s+Ne_*
\]
を得る．ここで \(\CubicExpect_\eta\TreeReciprocal{z}^s\le(L/\mu)^s\) を用いると
\[
           L\le\mu(2^s+e_*/0.013)^{1/s}<2.041
\]
となる．

また \(L^s-\mu^s\CubicExpect_\eta\TreeReciprocal{z}^s\ge0.031wN\) である．実際，根と他の語に分け，根での \(\TreeReciprocal{z}\) の値 \(1\) と，他の語での平均 \(t\ge2\) を使う．二つの値に対する Jensen の不等式の両辺の差は \(t\) について非減少である．区間 \([1,2]\) では \(s(1-s)t^{s-2}/2>0.031\) なので，\(t^s+0.031t^2\) の凹性により，差は \(0.031wN/\mu^2\) 以上である．これに \(\mu^s\) を掛ければよい．従って
\begin{equation}\label{eq:law-cubic-budget}
 \begin{aligned}
   0.031w+0.079(1-\mu)
    +\frac1N\sum_i u_i\{0.04(T_i^s-2^s)+c\epsilon_i+1.5\epsilon_i^2\}
          \le e_*
 \end{aligned}
\end{equation}
を得る．特に \(w<0.013,\ \mu>0.995,\ N>0.982\) である．

\(u_i\le0.2\) ならば \(v_i\le u_i\) より \(\epsilon_i>0.0599\) であり，\(c\epsilon_i+1.5\epsilon_i^2>0.017\) となる．従ってこれらの辺にわたる \(u_i\) の和 \(z_0\) は \(0.023\) 未満である．\(u_i>0.2\) ならば \eqref{eq:law-cubic-budget} により
\[
      0.20\epsilon_i+1.5\epsilon_i^2<0.000389/0.2
\]
なので \(\epsilon_i<0.0092\)，従って \(u_i\ge v_i>0.2507\) である．ゆえに \(u_i>0.2\) となる辺は高々三本であり，少なくとも一本ある．これらの辺で再び \eqref{eq:law-cubic-budget} より \(T_i<2.06\) を得る．従って \(M<30\) の組であれば \(k=M/2\) である．

一組のうち \(u_i>0.2\) となる辺数を \(l\ge1\)，その合計質量を \(H_g\)，残りの辺の質量の和を \(z_g\) とする．\(v_i\) の式を足すと
\[
        H_g=\frac{M-1}{M-l}\sum_{i\in g,\ u_i>0.2}v_i
                              +\frac l{M-l}z_g
\]
である．これらの組にわたり \(A=\sum_g l(M-1)/(M-l)\) とおく．\(l\le M/2\) なので
\[
            0.2507 A<\mu-w-z_0\le(r-\mu) A+z_0
\]
である．よって \(A<4\) を得る．もしも \(A\le11/3\) ならば
\[
  1-\tfrac{11}3(r-1)\le w+\tfrac{14}3(1-\mu)+2z_0
                      \le(2/0.017)e_*
\]
である．最後の不等式では \eqref{eq:law-cubic-budget} を用いた．左辺は \(0.04695\) より大きく，右辺は \(0.04577\) より小さいので矛盾する．

\(l=1\) ならば寄与は \(1\) であり，\(l=2\) ならば \(2+2/(M-2)\) である．後者は \(M=4\) ならば \(3\)，\(M\ge6\) ならば \(5/2\) 以下で，\(M=5\) は起こらない．従って \(11/3<A<4\) となるには，同じ組で \(l=3\) となる必要がある．このとき \(A=3+6/(M-3)\) より \(9<M<12\) で，\(M=10,\ k=5\) を得る．

この組で \(\sigma=1-\mu+w+z_0\) とおくと，主な三辺における \(u_i\) の和は \(1-\sigma\) であり，\(U=1-\sigma+z_g\) なので
\begin{equation}\label{eq:law-cubic-remainder}
 \sum_{i\text{ 主}}\epsilon_i
     =3(r-34/27)+3(1-\mu)+(7/9)\sigma+z_g/3
\end{equation}
である．左辺は \eqref{eq:law-cubic-budget} より \(0.000389/(0.20\cdot0.25)=0.00778\) 以下なので，\(\sigma<0.0075,\ 1-\mu<0.00154\) を得る．従って主な三辺で \(u_i=0.9v_i+0.1U>0.324\)，また \(c>0.215\) である．改めて \eqref{eq:law-cubic-budget} と \eqref{eq:law-cubic-remainder} を合わせると
\[
 0.079(1-\mu)+0.324\cdot0.215\{3(r-34/27)+3(1-\mu)+(7/9)\sigma\}
                         <0.000389
\]
となり，\(\sigma<0.0047,\ 1-\mu<0.00075\) を得る．各 \(\epsilon_i\) は \(0.000389/(0.324\cdot0.215)<0.0056\) である．これらを \(u_i=0.9(r-\mu-\epsilon_i)+0.1U\) に用いると \eqref{eq:law-cubic-local} の評価が従う．なお \(L\ge2\mu-w>1.98\) である．
\end{proof}
\section{三次の最良指数と極限法則}\label{sec:law-cubic-sharp}
前節で得た三辺の各々について，その下で抽出を何度繰り返すかは分かっていない．ここでは，部分木の重みの総和と条件付き二次モーメントを比べる．この比較により，最良指数を決めるには各辺の下でもう一度だけ抽出すれば十分であることが分かる．

\subsection{主な辺の下での評価}
\eqref{eq:law-tree-normalization} の有限木に対して次を示す．
\begin{theorem}\label{thm:law-cubic-finite}
任意の \eqref{eq:law-tree-normalization} の重みに対し
\begin{equation}\label{eq:law-cubic-finite}
                      \CubicExpect\TreeSum^3\le L^s
\end{equation}
が成り立つ．ただし \(s=s_*\) は \eqref{eq:law-cubic-value} で与えた数である．
\end{theorem}

根だけに正の重みがあれば \(L=\mu\le1\) であり，\eqref{eq:law-cubic-finite} は明らかである．以下，\NamedRef{命題}{prop:law-cubic-three} の仮定の下で考える．
\begin{equation}\label{eq:law-cubic-tangent}
 \lambda=s L^{s-1},\qquad K=(1-s)L^s,\qquad
              0.737<\lambda<0.746,\quad K/\mu<0.31
\end{equation}
とおく．数値の範囲は \eqref{eq:law-cubic-decimals}，\eqref{eq:law-cubic-local} による．\(q\ge0\) で \(q^s-\lambda q\) の最大値は \(K\) である．そこで \(\CubicExpect\TreeSum^3-\lambda L\) を \(K\) で上から抑える．

主な三辺の一つ \(i\) について
\[
  u=u_i,\quad b=2u,\quad v=\frac{10u-U}{9},\quad
                  m=\mu+v,\quad c=m-b
\]
とする．部分木の語 \(z\succeq i\) から最初の辺だけを取り除いた列の通過集合を \(E_z^-\) とし，積確率空間上で
\[
 W=\sum_{z\succeq i}w_z\ind_{E_z^-},\quad
          bq=\sum_{z\succeq i}w_z,\quad
          t_z=\frac1{\mathbb P(E_z^-)}=\frac{\TreeReciprocal{z}}2
\]
とおく．\(W\) は最初の組の抽出と独立であり，
\[
    \CubicExpect W=b,\qquad 0\le W\le bq,\qquad
       1\le q\le 1+\frac{L-(2\mu-w)}{2u}<1.1
\]
である．実際，根以外では \(\TreeReciprocal{z}\ge2\) であり，\(L\) に対するこの部分木の寄与は \(2u q\) である．また \(c\) は最初の辺 \(i\) を通ったとき，この部分木の外から来る寄与の平均である．

\begin{lemma}\label{lem:law-cubic-branch}
\begin{equation}\label{eq:law-cubic-contact}
                       by+c=r y^{1/3},\qquad y\ge1
\end{equation}
を満たす \(y\) は一意に存在し，\(y-1<0.03\) である．この \(y\) に対し
\begin{equation}\label{eq:law-cubic-branch}
        \frac{\CubicExpect[W^3+3cW^2]}b-2\lambda q
                    \le (by)^2+3cby-2\lambda y
\end{equation}
が成り立つ．
\end{lemma}
\begin{proof}
\eqref{eq:law-cubic-local} より \(0.654<b<0.67,\ 0.252<v<0.262,\ 1.251<m\le r\) である．\eqref{eq:law-cubic-contact} の左辺から右辺を引くと，\(1\) での値は \((-0.006,0]\) に入り，\(y\ge1\) で微分は \(0.654-r/3>0.234\) より大きい．これで初めの主張を得る．

部分木の各語に質量 \(w_z/(bt_z)\) を与えると，総和は \(1\) で \(t_z\) の平均は \(q\) である．\(\CubicExpect[W\mid E_z^-]=\TreeMean{z}-c\) なので
\begin{equation}\label{eq:law-cubic-variance}
 \begin{aligned}
 \frac{\CubicExpect W^2}{b}
    &=\sum_{z\succeq i}\frac{w_z}{bt_z}(\TreeMean{z}-c)
                    \le\min\{bq,r q^{1/3}-c\},\\
 \CubicExpect W^3&\le bq\,\CubicExpect W^2
 \end{aligned}
\end{equation}
となる．実際，第一の候補は \(W\le bq\) から，第二の候補は \(\TreeMean{z}\le r t_z^{1/3}\) と凹性から従う．従って \eqref{eq:law-cubic-branch} の左辺は
\[
            (bq+3c)\min\{bq,r q^{1/3}-c\}-2\lambda q
\]
以下である．この式の \(1\le q\le y\) での微分は \(2b^2q+3bc-2\lambda>0\) である．\(y\le q\le1.1\) での微分は
\[
        b(rq^{1/3}-c)+(bq+3c)(r/3)q^{-2/3}-2\lambda
\]
である．さらに微分した値の符号は \(4bq-6c\) の符号で，\(c>1.251-0.67=0.581\) なので，この微分は \(1\le q\le1.1\) で減少する．\(q=1\) では \(c\) について増加するから，\(c\le r-b\) より
\[
     b^2+(3r-2b)r/3-2\lambda
                    <0.67^2+(3r-1.34)r/3-1.474<0
\]
が上界である．従って最大値は \(q=y\) で得られ，\eqref{eq:law-cubic-branch} が従う．
\end{proof}

\subsection{三辺の重みを等しくする}
\(\lambda\) を固定し，\(u,\mu,U\) に対して \eqref{eq:law-cubic-contact} の \(y\) を使い，
\begin{equation}\label{eq:law-cubic-objective}
 \begin{aligned}
 J&=y-1,\qquad g=3bm-b^2,\qquad h=b^2,\\
 A(u,\mu,U)&=3\mu v+gJ+hJ^2-2\lambda y,\qquad
 \Phi(u,\mu,U)=u A(u,\mu,U)
 \end{aligned}
\end{equation}
とおく．

\begin{lemma}\label{lem:law-cubic-objective}
\NamedRef{命題}{prop:law-cubic-three} の仮定の下で
\begin{equation}\label{eq:law-cubic-objective-bound}
 \CubicExpect\TreeSum^3-\lambda L
   \le \mu^3-\lambda w+z_0(0.19-\mu^2)+
                        \sum_{i\text{ 主}}\Phi(u_i,\mu,U)
\end{equation}
が成り立つ．
\end{lemma}
\begin{proof}
最初の組だけを全て開示した条件付き期待値の三次モーメントは，\eqref{eq:law-cubic-mart} により \(\mu^3\) に各組の \(3\mu V_g+K_g\) を足したものである．主な三辺の組では \(K_g=0,\ V_g=\sum_{i\in g}u_i v_i\) である．主な辺の一つの下の部分木の抽出を全て開示するときの増分は
\[
     \tfrac12\{\CubicExpect[W^3+3cW^2]-b^3-3cb^2\}
\]
である．実際，その辺を通らなければ増分は零であり，通った後は外からの量と \(W\) とが独立で \(\CubicExpect(W-b)=0\) である．ほかの部分木を先に開示していても，その辺を通る条件での外からの平均は同じ \(c\) である．この増分と \(3\mu u_i v_i\) と \(-2\lambda u_i q\) の和は，\eqref{eq:law-cubic-branch} により \(\Phi(u_i,\mu,U)\) 以下である．

主な三辺以外の最初の辺には，\eqref{eq:law-cubic-identity} から \eqref{eq:law-cubic-deficits} を得たときの計算を使う．主な三辺と同じ組でも，最初の段では \eqref{eq:law-tree-low} の第一式が等号なので各辺に分けられる．他の組は全体を使う．各辺の増分に \(\mu^2u_i\) を加えておくと，残る辺での合計は
\[
               \sum_{z\text{ 残}}\TreeMass{z}\mu^{s-1}\TreeReciprocal{z}^s
                                                       -0.12z_0
\]
以下である．ここで和は残る辺を通る語について取る．実際，これらの辺で \(v_i\le u_i\le z_0<0.006\) より \(\epsilon_i>0.253\) なので，\eqref{eq:law-cubic-first} の右辺は \(-0.000389+0.20\epsilon_i+1.5\epsilon_i^2>0.12\) 以上である．一方，\(t\ge0\) に対して
\[
              \mu^{s-1}t^s-\lambda t
                  =\frac1\mu\{(\mu t)^s-\lambda\mu t\}
                   \le K/\mu<0.31
\]
である．従って \(-\lambda\sum_{z\text{ 残}}\TreeMass{z}\TreeReciprocal{z}\) を加え，始めに加えた量を引くと，\(z_0(0.19-\mu^2)\) が上界となる．根の費用は \(-\lambda w\) であるから \eqref{eq:law-cubic-objective-bound} を得る．
\end{proof}

\begin{lemma}\label{lem:law-cubic-concavity}
\(u,\mu,U\) が \eqref{eq:law-cubic-local} で \(u_i=u\) とした範囲にあるとする．このとき
\begin{equation}\label{eq:law-cubic-concavity}
       \Phi_{uu}<-1,\qquad \Phi_u>-0.55,\qquad
              \Phi_\mu>-0.57,\qquad \Phi_U>-0.029
\end{equation}
が成り立つ．ただし各偏微分では他の二変数を固定する．
\end{lemma}
\begin{proof}
\(b=2u,\ m=\mu+(10u-U)/9\) である．
\[
 \begin{gathered}
   D=b-(r/3)y^{-2/3},\qquad S=-y_u=(2y-8/9)/D,\\
   Q=\frac{g+2hJ-2\lambda}{D}
     =\frac{3br y^{1/3}-b^2y-2\lambda}{D}
 \end{gathered}
\]
とおく．\(D>0.234\) なので \(y=1\) でも陰函数としての微分が使える．\(0.654<b<0.67,\ 1\le y<1.03\) から
\[
                   4.30<S<5.01,\qquad 2.30<Q<2.45
\]
となる．後者を確かめる．\(q=2.30,2.45\) に対して \(D(Q-q)\) の \(y\) 微分は
\[
      br y^{-2/3}-b^2-(2qr/9)y^{-5/3}
                        \le r^2/4-(4.60r/9)\,1.03^{-5/3}<0
\]
である．\(y=1,\ q=2.45\) のとき \(D(Q-q)\le(3r-q)^2/4+qr/3-1.474<0\) より上界が従う．下界では \(y=1.03,\ q=2.30\) とし，\(b\) の凹二次式の両端を用いる．\(2\lambda\) を \(1.492\) に替えても \(b=0.654,0.67\) の両方で \(0.006\) より大きい．

\(g_u=6m-2b/3,\ g_{uu}=16/3\) であり，\eqref{eq:law-cubic-contact} より \(D y_{uu}=4S-(2r/9)y^{-5/3}S^2\) を得る．従って
\[
 \begin{aligned}
 A_u&=10\mu/3+g_u J+4bJ^2-(10/9+2J)Q,\\
 A_{uu}&=g_{uu}J+8J^2\\
   &\quad+ S\left(-2(g_u+8bJ)+2hS+(4-(2r/9)y^{-5/3}S)Q\right)
 \end{aligned}
\]
となる．\(7.05<g_u<7.13,\ (2r/9)y^{-5/3}>0.26\) なので \(0.60<A_u<1.01\) であり，
\[
 \begin{aligned}
 A_{uu}
 &\le0.168+4.30\left(-14.10+2\cdot0.67^2\cdot5.01
                      +(4-0.26\cdot4.30)2.45\right)\\
 &<-10
 \end{aligned}
\]
を得る．これで \(\Phi_{uu}=2A_u+u A_{uu}<-1\) となる．また \(A\ge3\mu v-2\lambda+(g-2\lambda)J>-0.737\) より \(\Phi_u=A+uA_u>-0.55\) を得る．さらに \(D y_\mu=-1,\ D y_U=1/9\) を使うと
\[
       \Phi_\mu=u(3v+3bJ-Q),\qquad
       \Phi_U=-u(3\mu+3bJ-Q)/9
\]
であり，上の数値を代入すれば残りの二式も従う．
\end{proof}

\begin{proof}[定理\ref{thm:law-cubic-finite}の証明]
\eqref{eq:law-cubic-objective-bound} で三つの \(u_i\) をその平均 \(u=(\mu-w-z_0)/3\) に替えると，\NamedRef{補題}{lem:law-cubic-concavity} より右辺は下がらない．主な三辺と同じ組の中の残りの質量を \(z_g\) とすると \(U=\mu-w-z_0+z_g\) である．新しい右辺を
\[
            P=\mu^3-\lambda w+z_0(0.19-\mu^2)+3\Phi(u,\mu,U)
\]
とする．\(\mu\) を \(1\) に，\(w,z_0,z_g\) を \(0\) に，同じ割合で線形に動かす．\eqref{eq:law-cubic-local} の各条件は線形で，終点も満たすので，移動中も \NamedRef{補題}{lem:law-cubic-concavity} を使える．\(\lambda\) を固定したまま \eqref{eq:law-cubic-concavity} を使うと
\[
 \begin{aligned}
 P_\mu&=3\mu^2-2z_0\mu+\Phi_u+3\Phi_\mu+3\Phi_U>0,\\
 P_w&=-\lambda-\Phi_u-3\Phi_U<0,\\
 P_{z_0}+\theta P_{z_g}
       &=0.19-\mu^2-\Phi_u-3(1-\theta)\Phi_U<0
                             \qquad(0\le\theta\le1)
 \end{aligned}
\]
となる．最後は \(z_0>0\) ならば \(\theta=z_g/z_0\) で用いる．ゆえに終点での値が上界である．そこでは \(u=1/3,\ m=m_*,\ y=y_*\) であり，\eqref{eq:law-cubic-objective} と \eqref{eq:law-cubic-value} から
\[
       P=H_*-\lambda(2y_*)=(2y_*)^s-\lambda(2y_*)\le K
\]
を得る．従って \(\CubicExpect\TreeSum^3\le K+\lambda L=L^s\) が成り立つ．
\end{proof}

\subsection{定理\ref*{thm:law-cubic}の証明（三次の最良指数）}\label{subsec:law-cubic-proof}
\begin{proof}[定理\ref{thm:law-cubic}の証明]
\NamedRef{命題}{prop:law-cubic-tree} の有限木で \(w_z=\omega_z/B_\varepsilon\) とし，\NamedRef{定理}{thm:law-cubic-finite} を使うと
\[
   \CubicExpect Z_\varepsilon^3\le B_\varepsilon^{3-s}
                                     \le\bigl(\CubicTest{1}+t\varepsilon\bigr)^{3-s}
\]
である．\eqref{eq:law-cubic-tree-approx} で \(\varepsilon\downarrow0\) とし，\(\CubicTest{1}\le\CubicTest{k}\) を用いれば \eqref{eq:law-cubic-best} で \(\delta=\delta_*\) とできる．

逆に \(\CubicTest{\infty}\) について最良性を示す．有理数 \(y=1+l/n>1\) を取り，\(n,l\) を正整数とする．\(0<c<b\) とし，\(n\) 個の六点集合，二つの二点集合，\(l\) 個の三点集合の互いに素な和を \(P\) とする．同じ部分内の異なる二点の距離を \(c\)，異なる部分間の距離を \(b\) とする．\NamedRef{命題}{prop:law-sharp-moment} の証明と同じく，\(\K(P)\) の歩幅 \(b\) 未満の成分のうち \(63\) 元のものは，六点集合の \(n\) 個の冪空間と，二つの二点集合と一つの三点集合だけに全て出会う集合の作る \(l\) 個の成分で尽きる．これらを一巡するように成分間に全単射を取り，他の点は固定して \(\K(P)\) の等長自己同型写像 \(g\) を定める．

\(P\) の五つの写し \(P_i\)（\(0\le i<5\)）と一点 \(o\) とを互いに距離 \(2b\) で置き，有限超距離空間 \(\MetricSpace{X}{d}\) を作る．\(\MetricSpace{Y}{e}=\MetricSpace{X}{d}\) とする．\(A\subseteq P\) の \(P_i\) における写しを \(A_i\) と書く．添字を \(5\) を法として取り，\(A\in\K(P)\) に対して
\[
 \begin{gathered}
       F(A_i)=\{o\}\cup A_i,\qquad
       F(\{o\}\cup A_i)=(g_i(A))_{i+1},\\
       g_0=g_1=g_2=g_3=\mathrm{id},\qquad g_4=g
 \end{gathered}
\]
とし，他の元は固定する．これは相互に距離 \(2b\) の十個の成分を等長に移すので，\(\K(X)\) の等長自己同型写像である．

全ての印はちょうど
\[
       E=L=\{o\}\cup\bigcup_{i<5} A_i,\qquad
                      A\subseteq P,\quad g(\K(A))=\K(A)
\]
という形である．実際，\(\{o\}\) は固定されるので \(E,L\) はともに \(o\) を含むか，ともに含まない．後者では \(E\) の各点の単点集合の像が \(o\) を含むため矛盾する．\(o\) を含むときは，\(\{o\}\cup A_i\) の逆像から \(E,L\) は各 \(P_i\) で一致する．さらに \(g_i\) による対応から上の条件を得る．逆にこの形なら，二つ以上の \(P_i\) に出会う集合は固定されるので十分である．ここでは \(\K(\EmptySet)=\EmptySet\) とする．

従って歩幅 \(2b\) では十成分の印付き等長型が一致し，そのうち五つが単点成分である．二つ以上の \(P_i\) に出会う成分の点数は \(\Card(\K(P))\) より大きい．歩幅 \(b\) では各 \(P_i\) が一つの \(\sim_b\) の類となる．その中の \(63\) 元の \(n+l\) 個の成分は \(g\) が印の制限を保つため同じ印付き等長型であり，\(n\) 個が単点成分である．

\NamedRef{命題}{prop:law-sharp-moment} の証明で用いた積確率空間で，\(0\le i<3\) に対し，\(P_i\) に対応する最初の位置と，その下の六点集合の一つに対応する位置の抽出の指示函数をそれぞれ \(S_i,N_i\) とする．すなわち \(S_i\) は十個から五個を選ぶときの指定した三位置の指示函数で，\(N_i\) は互いに独立な成功確率 \(1/y\) の Bernoulli 変数であり，最初の抽出からも独立である．指定した各六点集合から一点を取り，これらに質量を等分した測度に，零に近付く割合で全台確率測度を混ぜて \(\xi\) とする．\(t>0\) を固定したまま \(b\to\infty,\ c\downarrow0\) とする．指定した点では二段とも通過すれば直径は \(c\) 以下，それ以外では \(b\) 以上である．よって積確率空間で表した \(Z_t\) と
\[
             \TreeSum_0/(2y),\qquad
             \TreeSum_0=\frac{2y}{3}\sum_{i<3} S_i N_i
\]
との差は一様に零に近付く．正の確率の集合に関する条件付き平均でも同じ誤差である．三位置のうち一つ，二つ，三つを指定して全て通過する確率は順に \(1/2,2/9,1/12\) であるから
\[
     \CubicExpect\TreeSum_0=1,\qquad
     \CubicExpect\TreeSum_0^3=\frac8{27}\left(\frac32 y^2+4y+\frac12\right)
\]
である．後者は \(y\to y_*\) のとき \(H_*\) に収束する．

ここで \(\CubicTest{\infty}\) に使う集合を調べる．\(N_i=1\) を課すには必ず \(S_i=1\) も課す．これら六位置以外の指定を外せば，確率は減らず，\(\TreeSum_0\) の条件付き平均も減らない．実際，同じ組で他の位置を指定すれば未指定の位置の通過確率は増えず，別の組の抽出は独立である．\(S_i=1\) を \(h\) 個，そのうち \(N_i=1\) も \(j\) 個課すと，確率は \(v_h y^{-j}\)，\(\TreeSum_0\) の条件付き平均は \(m_h+(2/3)j(y-1)\) となる．ただし
\[
 \begin{gathered}
 (v_0,v_1,v_2,v_3)=(1,1/2,2/9,1/12),\\
 m_h=\tfrac23\{h+(3-h)(5-h)/(10-h)\},\\
 (m_0,m_1,m_2,m_3)=(1,34/27,19/12,2)
 \end{gathered}
\]
とする．\(y=y_*\) では
\[
             m_h+(2/3)j(y_*-1)\le v_h^{-1/3}y_*^{j/3}
\]
である．実際，\(h=0\) では等号であり，\(h=1\) では \eqref{eq:law-cubic-value} による．\(h=2,3\) では \(v_h^{1/3}m_h\cdot1.003<1\) を使えばよい．全空間での等号と有限個の候補の連続性から，有理数 \(y\) を \(y_*\) に近付ければ
\[
             \CubicTest{\infty}\to\frac1{2y_*},\qquad
             P_{3,t}^{1/3}\to\frac{H_*^{1/3}}{2y_*}
\]
となる．従って \(\delta\le\delta_*\) である．
\end{proof}

\subsection{最良指数に近付くときの極限法則}
まず \(\CubicTest{1}\) が零または \(1\) に近い場合を除く．
\begin{lemma}\label{lem:law-cubic-ends}
\(B=\CubicTest{1}\) とおくと，\(P_{3,t}\le2B^{7/3}\) である．さらに，もしも \(B\ge1/2\) ならば
\[
                  P_{3,t}\le\big(1+(2B-1)^3\big)/2
\]
が成り立つ．
\end{lemma}
\begin{proof}
\NamedRef{命題}{prop:law-cubic-tree} の木で \(p_z=\mathbb P(E_z)\) とする．二つの語 \(a,b\) を固定すると
\[
 \CubicExpect[Z_\varepsilon\mid E_a\cap E_b]
       \le\CubicExpect[Z_\varepsilon\mid E_a]
          +\CubicExpect[Z_\varepsilon\mid E_b]
\]
である．実際，別の語 \(z\) に対し，\(z\) と共通する初めの部分が長い方を \(a,b\) から選ぶ．\(a\) が選ばれたとする．このとき \(z\) の位置のうち \(a,b\) のいずれかで指定されたものは全て \(a\) に含まれる．他の位置では同じ組での指定が増えても条件付き通過確率は増えない．よって
\[
             \mathbb P(E_z\mid E_a\cap E_b)\le\mathbb P(E_z\mid E_a)
\]
となる．どちらを選ぶかは \(z\) によるので，両方の寄与を足して重み付き和を取ればよい．従って
\[
 \begin{aligned}
  \CubicExpect Z_\varepsilon^3
   &\le 2B_\varepsilon\sum_{a,b}\omega_a\omega_b
                   \mathbb P(E_a\cap E_b)p_a^{-1/3}\\
   &\le 2B_\varepsilon^2\sum_a\omega_a p_a^{1/3}
                 \le 2B_\varepsilon^{7/3}
 \end{aligned}
\]
である．第二式では \(b\) について足し，最後に \(\sum_a\omega_a p_a=\CubicExpect Z_\varepsilon\le B_\varepsilon\) を用いた．\eqref{eq:law-cubic-tree-approx} から初めの結論を得る．

一方，\(u=P_{1,t}\) とする．\NamedRef{補題}{lem:law-first-draw} より \(\gamma(\TestEvent{z})\) は \(1\) であるか \(1/2\) 以下である．従って \(\gamma(\TestEvent{z})<1\) となる \(z\) の集合の \(\lambda\) 測度は \(2(1-u)\) 以下である．ここでは \(\lambda\) は \eqref{eq:law-moment-identity} の確率測度である．よって Tonelli の定理で \(Z_t\ge2u-1\) がほとんど確実に成り立つ．\(u\ge1/2\) ならば \([2u-1,1]\) の両端を結ぶ弦で三乗を上から抑え，平均が \(u\le B\) であることを使う．\(u<1/2\) ならば \(P_{3,t}\le u\) で十分である．
\end{proof}

十個から五個を一様に選ぶ有限確率空間と，成功確率 \(1/y_*\) の三つの二点確率空間の積を \((\Omega_*,\mathbb P_*)\) とする．初めの空間の指定した三位置の抽出と，残る三つの空間での成功の指示函数をそれぞれ \(S_i,N_i\)（\(0\le i<3\)）とし，
\[
    \CubicLaw=\left(\frac13\sum_{i<3}S_iN_i\right)_*\mathbb P_*
\]
とおく．この法則の台は \(\{0,1/3,2/3,1\}\) である．

\begin{theorem}\label{thm:law-cubic-law}
\NamedRef{定理}{thm:law-cubic} で空間，写像，測度，時刻および \(k\) を列に沿って変える．各項で \(0<\CubicTest{k}<1\) とする．もしも
\[
           \frac{\log P_{3,t}^{1/3}}{\log\CubicTest{k}}\longrightarrow\delta_*
\]
ならば，\(\CubicTest{k}\to1/(2y_*)\) および \((Z_t)_*\gamma\Rightarrow\CubicLaw\) が成り立つ．
\end{theorem}
\begin{proof}
\(B=\CubicTest{1}\) とすると
\[
          \delta_*\le\frac{\log P_{3,t}^{1/3}}{\log B}
                        \le\frac{\log P_{3,t}^{1/3}}{\log\CubicTest{k}}
\]
である．\NamedRef{補題}{lem:law-cubic-ends} より \(B\) は零と \(1\) から離れる．実際，零に近付くとき中辺の極限下限は \(7/9\) 以上であり，\(1\) に近付くときは \(B\le P_{3,t}^{1/3}\) と補題の後半から中辺は \(1\) に近付く．従って \(\CubicTest{k}/B\to1\) も得る．

\NamedRef{命題}{prop:law-cubic-tree} の \(\varepsilon\) を \(t\varepsilon\to0\) となるように取る．\eqref{eq:law-cubic-tree-approx} と \(\CubicExpect Z_\varepsilon^3\le B_\varepsilon^{3-s}\) から \(B_\varepsilon/B\to1\) となる．実際，\(B_\varepsilon\le B+o(1)\) であり，仮定より \(P_{3,t}=B^{3-s}+o(1)\) である．よって \(L=1/B_\varepsilon\) は有界で \(1\) から離れ，\(w_z=\omega_z/B_\varepsilon\) とすれば
\[
                L^s-\CubicExpect\TreeSum^3\longrightarrow0
\]
となる．\(\CubicExpect\TreeSum^3\le L^2\mu\) より \(\mu\) は零から離れる．根以外の \(\nu\) 質量 \(N=\mu-w\) も零から離れる．実際，部分列で \(N\to0\) ならば \(0\le\TreeSum-w\le L\) より \(\CubicExpect\TreeSum^3-w^3\to0\) となり，\(w\le1\) と \(L\) が \(1\) から離れることに反する．

\NamedRef{命題}{prop:law-cubic-three} の証明をこの列に用いる．\(\mu\le0.994\) ならば \NamedRef{補題}{lem:law-cubic-first} により \(L^s-\CubicExpect\TreeSum^3\ge0.00008N\) なので，十分後には \(\mu>0.994\) である．\eqref{eq:law-cubic-deficits} より，\(L\) の上界と \eqref{eq:law-cubic-budget} の右辺にそれぞれ \(o(1)\) を加えたものが使える．\(e_*<0.000389\) は狭義であるから，十分後には同じ数値の範囲に入る．従って主な三辺があり，\eqref{eq:law-cubic-local} が成り立つ．

\eqref{eq:law-cubic-objective-bound} から \eqref{eq:law-cubic-finite} までの全ての不等式で両辺の差は零に近付く．\NamedRef{定理}{thm:law-cubic-finite} の証明の \(P\) の三つの微分の絶対値は \eqref{eq:law-cubic-concavity} と \eqref{eq:law-cubic-tangent} により零から離れる．また \(\Phi_{uu}<-1\) なので，三辺の平均を \(u\) とすると，平均に替えたときの増加は \(\tfrac12\sum_{i\text{ 主}}(u_i-u)^2\) 以上である．従って
\[
           1-\mu+w+z_0\to0,\qquad u_i\to1/3
                        \quad(i\text{ は主な三辺の一つ})
\]
を得る．さらに \(K-(H_*-\lambda(2y_*))\to0\) である．\(q^s-\lambda q\) の最大点は \(L\) だけで，\(L\) は有界かつ \(1\) 以上なので，任意の収束部分列で極限を取ると \(L\to2y_*\) が従う．

主な各辺で \eqref{eq:law-cubic-contact} より \(y\to y_*\) である．\NamedRef{補題}{lem:law-cubic-branch} の証明で \(q=y\) の両側の微分の絶対値は一様に零から離れる．\eqref{eq:law-cubic-branch} の両辺の差は零に近付くから \(q\to y_*\) であり，\eqref{eq:law-cubic-variance} で
\[
             b^2q-\CubicExpect W^2\longrightarrow0
\]
となる．実際，第一式の二つの上界は \(q=y\) で一致し，その式の両辺の差に \(bq+3c\) を掛けた量は \eqref{eq:law-cubic-branch} の両辺の差以下である．\(W/(bq)\) は \([0,1]\) に値を取り，平均が \(1/q\) で，その一次と二次のモーメントの差が零に近付く．従って法則の各集積点は \(\{0,1\}\) に集中し，\(1\) に質量 \(1/y_*\) を置く．三つの部分木は互いに独立で，最初の抽出からも独立である．残りの重みの総和は \(L-\sum_{i\text{ 主}}2u_i q_i\to0\) である．ここで \(q_i\) は辺 \(i\) における \(q\) である．よって \(\TreeSum/L=Z_\varepsilon\) の法則は \(\CubicLaw\) に弱収束する．\NamedRef{命題}{prop:law-cubic-tree} の一様誤差から結論が従う．
\end{proof}

\begin{corollary}\label{cor:law-cubic-bounded}
\(A>0\) を固定する．もしも \(t\MetricDiameter{X}{d}\le A\) の場合だけを考えるならば，\eqref{eq:law-cubic-best} の指数には \(k\) によらず \(\delta_*\) より大きい数が使える．
\end{corollary}
\begin{proof}
そうでなければ \NamedRef{定理}{thm:law-cubic-law} の仮定を満たす列がある．しかし \(Z_t\ge\exp(-A)>0\) であり，その法則の弱極限は \(0\) に正の質量を置けない．これは \(\CubicLaw(\{0\})>0\) に反する．
\end{proof}
\section{直径を制限した三次の最良指数と安定性}\label{sec:law-cubic-stability}
\NamedRef{系}{cor:law-cubic-bounded} では時刻と直径の積を上から抑えた．どれだけ指数が大きくなるかを調べる．\NamedRef{命題}{prop:law-cubic-tree} の木で，空の語に移る閾値には直径以上のものが全て含まれる．そこで，根の重みを残して \NamedRef{定理}{thm:law-cubic-finite} の証明を用いる．

\subsection{根の重みと三辺の寄与}
\(w\) を零の近くで動かし，
\begin{equation}\label{eq:law-diam-profile}
 \begin{aligned}
   \beta(w)&=\tfrac23(1-w),\qquad M(w)=1+\tfrac7{27}(1-w),\\
   M(w)+\beta(w)(y(w)-1)&=r y(w)^{1/3},\qquad y(0)=y_*,\\
   C(w)&=w+2(1-w)y(w),\\
   H(w)&=w^3+3w^2(1-w)\\
        &\quad+3w(1-w)^2\{m_*+b_*(y(w)-1)\}\\
        &\quad+\tfrac8{27}(1-w)^3
                      \left(\tfrac32y(w)^2+4y(w)+\tfrac12\right)
 \end{aligned}
\end{equation}
とおく．\(b_*-(r/3)y_*^{-2/3}>0\) なので，第二式で \(y(w)\) は実解析函数として一意に定まる．\(a\ge0\) が十分小さいとき
\begin{equation}\label{eq:law-diam-constants}
 \begin{gathered}
 w_a=a C(w_a),\qquad w_0=0,\qquad L_a=C(w_a),\\
 s_a=\frac{\log H(w_a)}{\log L_a},\qquad \delta(a)=1-s_a/3
 \end{gathered}
\end{equation}
とする．\(a=0\) で \(w-aC(w)\) の \(w\) に関する微分は \(1\) なので，やはり零の近くの実解析函数が得られる．特に \(L_0=2y_*,\ H(0)=H_*,\ s_0=s_*,\ \delta(0)=\delta_*\) である．

これらの式の意味を述べる．\NamedRef{定理}{thm:law-cubic-law} の直前の確率空間で，三つの \(N_i\) の成功確率を \(1/y(w)\) に替えた積確率を \(\mathbb P_w\) とし，
\[
          Y_w=w+\beta(w)y(w)\sum_{i<3}S_iN_i
\]
とおく．重みの和は \(C(w)\) である．\NamedRef{定理}{thm:law-cubic} の証明で計算した三位置の確率より
\[
        \int Y_w\dd\mathbb P_w=1,\qquad
        \int Y_w^3\dd\mathbb P_w=H(w)
\]
である．実際，\(Y_w-w\) を \(1-w\) で割った函数の二次モーメントは \(m_*+b_*(y(w)-1)\) である．また \(S_i=1\) の下での \(Y_w\) の平均は \(M(w)\)，さらに \(N_i=1\) を課したときの平均は \eqref{eq:law-diam-profile} の第二行の左辺である．

\subsection{二つの傾きによる評価}
\eqref{eq:law-tree-normalization} の有限木で，少なくとも一つの \(z\) について \(\TreeMean{z}=\TreeReciprocal{z}^{1/3}\) となるものを取る．\(L>1\) とし，
\[
       D=\frac{s_*\log L-\log\CubicExpect\TreeSum^3}{3\log L}
\]
とおく．\NamedRef{定理}{thm:law-cubic-finite} より \(D\ge0\) である．

\begin{lemma}\label{lem:law-cubic-slope}
もしも \(w\ge aL\) であり，\(a,D\) が十分小さいならば，\NamedRef{命題}{prop:law-cubic-three} の主な三辺が定まり，\eqref{eq:law-cubic-local} が成り立つ．さらに，三辺の \(u_i\) の平均を \(\bar u\) とし，辺ごとの \NamedRef{補題}{lem:law-cubic-branch} の量に添字 \(i\) を付けて
\[
       D_i=|q_i-y_i|+b_i^2 q_i-\CubicExpect W_i^2
\]
とおけば，木および \(a\) によらない定数 \(d_0>0\) について
\begin{equation}\label{eq:law-diam-deficit}
 \begin{aligned}
 L^{s_a}-\CubicExpect\TreeSum^3
    &\ge d_0\bigg(|L-L_a|+ w-aL+1-\mu+z_0\\
    &\hspace{23mm}+\sum_{i\text{ 主}}\big((u_i-\bar u)^2+D_i\big)\bigg)
 \end{aligned}
\end{equation}
が成り立つ．
\end{lemma}
\begin{proof}
\(D\to0\) ならば \(L\to L_0\) となり，十分後には主な三辺が定まって \eqref{eq:law-cubic-local} が成り立つ．実際，\NamedRef{定理}{thm:law-cubic-law} の証明で，初めから \(Z_\varepsilon=\TreeSum/L,\ B_\varepsilon=1/L\) とすればよい．両端を除くために用いた \NamedRef{補題}{lem:law-cubic-ends} の前半はこの有限木での評価であり，後半でも根以外の各語の確率が \(1/2\) 以下であることを使えばよい．その \(z\) での等号と Hölder の不等式により \(1/L\le(\CubicExpect\TreeSum^3)^{1/3}/L\) も成り立つ．これで両端が除かれ，その後は有限木の計算だけである．

\NamedRef{定理}{thm:law-cubic-finite} の証明の \(\lambda\) を変える．\(\lambda_*=s_*L_0^{s_*-1}\) とし，\(\lambda_-<\lambda_*<\lambda_+\) となる二数を十分近くに取る．どちらを \(\lambda\) に選んでも
\[
      0.737<\lambda<0.746,\qquad
      \mu^{-1}\max_{q\ge0}(q^{s_*}-\lambda q)<0.31
\]
が成り立つ．実際，\(\mu>0.999\) であり，最大値は
\((1-s_*)(s_*/\lambda)^{s_*/(1-s_*)}\) であるから，\eqref{eq:law-cubic-tangent} と同じ数値の範囲が使える．\NamedRef{補題}{lem:law-cubic-branch} から \NamedRef{補題}{lem:law-cubic-concavity} までは \(\lambda\) に関してこの二条件しか使っていない．

\eqref{eq:law-cubic-objective-bound} で右辺から左辺を引いた差は \(\sum_{i\text{ 主}}D_i\) の正の定数倍以上である．これを確かめる．\NamedRef{補題}{lem:law-cubic-branch} の証明の \(q=y_i\) の両側の傾きの絶対値は一様に零から離れる．また
\[
  A_i=\min\{b_iq_i,r q_i^{1/3}-c_i\},\qquad c_i=\mu+v_i-b_i
\]
とおくと，二候補は \(q_i=y_i\) で等しく，\(1\le q_i\le1.1\) で共通の Lipschitz 定数を持つ．従ってある定数 \(C_1>0\) について
\[
  0\le b_i q_i-\CubicExpect W_i^2/b_i
       \le C_1|q_i-y_i|+A_i-\CubicExpect W_i^2/b_i
\]
となる．右辺の最後の差には \eqref{eq:law-cubic-branch} の証明で \(b_i q_i+3c_i\) が掛かり，辺ごとの寄与にはさらに \(u_i>0.327\) が掛かるから，所要の下界を得る．

次に \eqref{eq:law-cubic-objective-bound} の右辺で主な三辺の質量を平均に替えると，\(\Phi_{uu}<-1\) より少なくとも \(\tfrac12\sum_{i\text{ 主}}(u_i-\bar u)^2\) 増加する．\NamedRef{定理}{thm:law-cubic-finite} の証明の線分の終点を
\[
                \mu=1,\qquad w=aL,\qquad z_0=z_g=0
\]
に替える．\(L\) は固定する．終点で \(\bar u=(1-aL)/3,\ U=1-aL\) となるので，\(aL\) が十分小さければ終点も \eqref{eq:law-cubic-local} の範囲にある．同じ定理の証明の三つの方向の微分には一様な正の余裕がある．従って移動による増加は \(1-\mu+w-aL+z_0\) の正の定数倍以上である．終点で \(y=y(aL)\) となるから，\eqref{eq:law-cubic-objective} に代入すると終点での値は \(H(aL)-\lambda C(aL)\) となる．よって \eqref{eq:law-diam-deficit} の右辺の括弧内から \(|L-L_a|\) を除いた和を \(D_{\mathrm{rem}}\) として，ある定数 \(d_1>0\) について
\[
        \CubicExpect\TreeSum^3
          \le H(aL)+\lambda\{L-C(aL)\}-d_1D_{\mathrm{rem}}
\]
を得る．

ここで \(x\) の函数
\[
          x^{s_a}-H(ax)-\lambda\{x-C(ax)\}
\]
は \(x=L_a\) で零である．\((a,x)=(0,L_0)\) での \(x\) に関する微分は \(\lambda_*-\lambda\) となる．そこで \(L\ge L_a\) ならば \(\lambda_-\)，\(L<L_a\) ならば \(\lambda_+\) を取る．\(L_a,L\) を結ぶ区間では微分の符号は一定であり，絶対値は一様に零から離れる．従って \(x=L\) での値は \(|L-L_a|\) の正の定数倍以上となり，\eqref{eq:law-diam-deficit} が従う．
\end{proof}

\subsection{時刻と直径の積に上限を課した場合の最良指数}
\begin{theorem}\label{thm:law-cubic-diameter}
ある \(a_0>0\) が存在し，各 \(0\le a\le a_0\) について次が成り立つ．\NamedRef{定理}{thm:law-cubic} でもしも
\begin{equation}\label{eq:law-diam-floor}
                          \exp(-t\MetricDiameter{X}{d})\ge a
\end{equation}
ならば，\eqref{eq:law-cubic-best} の指数 \(\delta\) の最大値は \(\delta(a)\) である．有限超距離空間 \(\MetricSpace{X}{d}=\MetricSpace{Y}{e}\) と全台確率測度に限っても同じ値である．
\end{theorem}
\begin{proof}
\NamedRef{命題}{prop:law-cubic-tree} の木で \(w_z=\omega_z/B_\varepsilon\) とする．\(h\ge\MetricDiameter{X}{d}\) のときは空の語となるから \(w\ge aL\) である．\(L=1\) ならば \(\TreeSum\le1\) である．\(L>1\) として，前小節の \(D\) が十分小さければ \NamedRef{補題}{lem:law-cubic-slope} により
\[
                    \CubicExpect\TreeSum^3\le L^{s_a}
\]
である．残りの場合も，\(s_a\to s_*\) より \(a_0\) を小さく取れば \(s_*-3D\le s_a\) であるから同じ評価を得る．\eqref{eq:law-cubic-tree-approx} で \(\varepsilon\downarrow0\) とすれば所要の上界を得る．

\(a=0\) の最良性は \NamedRef{定理}{thm:law-cubic} で示した．\(a>0\) では同じ定理の十位置の例で，距離 \(2b\) を \(-(\log a)/t\) に替え，距離 \(b\) はこれより小さい値から同じ値に近付ける．\(c\downarrow0\) とし，第二段の有理数 \(y\) を \(y(w_a)\) に近付ける．全台にするために混ぜる確率の割合も零に近付ける．二段のうち一度でも通過しなかった点での指数函数の値は \(a\) に，二段とも通過した点での値は \(1\) に一様に近付く．従って \(\mathbb P_*\) の三つの成功確率を \(1/y\) にした積確率空間で，\(Z_t\) を表す函数と
\[
                 a+\frac{1-a}{3}\sum_{i<3} S_i N_i
\]
との差は一様に零に近付く．最後の式を \(L_a\) 倍したものは，極限の成功確率での \(Y_{w_a}\) である．

条件の候補は \NamedRef{定理}{thm:law-cubic} の証明の \((h,j)\) に帰着できる．\(Y_{w_a}\) の条件付き平均は
\[
          w_a+(1-w_a)\{m_h+b_*j(y(w_a)-1)\}
\]
であり，確率の立方根との積は \((h,j)=(0,0),(1,1)\) で \(1\) となる．残りの有限個の候補では \(a=0\) で \(1\) より小さいので，\(a_0\) を小さくすれば連続性により全て \(1\) より小さい．よって
\[
         \CubicTest{k}\longrightarrow 1/L_a,\qquad
         P_{3,t}^{1/3}\longrightarrow H(w_a)^{1/3}/L_a
\]
となる．対数の比を取れば最良性が従う．
\end{proof}

\begin{corollary}\label{cor:law-cubic-asymptotic}
\(t\MetricDiameter{X}{d}\le A\) の下での \eqref{eq:law-cubic-best} の最良指数は \(A\to\infty\) のとき
\[
          \delta_*+c_*\exp(-A)+O(\exp(-2A)),\qquad
                      0.10392<c_*<0.10393
\]
と表される．
\end{corollary}
\begin{proof}
\(y,C,H\) の \(w=0\) での微分をそれぞれ \(\dot y,\dot C,\dot H\) とする．\eqref{eq:law-diam-profile} より
\[
 \begin{aligned}
  \dot y&=\frac{m_*-1+b_*(y_*-1)}{b_*-(r/3)y_*^{-2/3}},\\
  \dot C&=1-2y_*+2\dot y,\\
  \dot H&=-3H_*+3\{m_*+b_*(y_*-1)\}+\tfrac8{27}(3y_*+4)\dot y
 \end{aligned}
\]
となる．\(a=0\) での \(w_a\) の微分は \(L_0\) なので，\eqref{eq:law-diam-constants} より
\[
       c_*=\frac{L_0(\lambda_*\dot C-\dot H)}
                      {3H_*\log L_0},\qquad \lambda_*=s_* H_*/L_0
\]
が \(\delta(a)\) の一次の係数である．ここで \((r/3)y_*^{-2/3}=\{m_*+b_*(y_*-1)\}/(3y_*)\) と書き，\eqref{eq:law-cubic-decimals} とその直後の対数の評価を使えば主張の範囲を得る．\(a=\exp(-A)\) を代入すればよい．
\end{proof}

\subsection{指数の差と法則の距離}
\(\JumpLevels\) の二番目に大きい元を \(d_2\) と書く．二元未満なら \(d_2=0\) とする．\eqref{eq:law-diam-floor} を仮定し，
\[
 \pi_a=\left(\frac{Y_{w_a}}{L_a}\right)_*\mathbb P_{w_a},\qquad
 B=\CubicTest{k},\qquad \Delta=\frac{\log P_{3,t}^{1/3}}{\log B}-\delta(a)
\]
とおく．ただし \(0<B<1\) とする．\(\pi_0=\CubicLaw\) である．区間 \([0,1]\) に通常の距離を入れる．

\begin{theorem}\label{thm:law-cubic-stability}
\NamedRef{定理}{thm:law-cubic-diameter} の \(a_0\) を十分小さく取れば，\(0\le a\le a_0\) で共通の定数 \(K>0\) が存在して
\begin{equation}\label{eq:law-cubic-stability}
 \left|B-L_a^{-1}\right|
    + W_{1,[0,1]}((Z_t)_*\gamma,\pi_a)^2
    +\exp(-t d_2)-a\le K\Delta
\end{equation}
が成り立つ．定数 \(K\) は空間，写像，測度，時刻および \(k\) によらない．
\end{theorem}
\begin{proof}
左辺は有界なので \(\Delta\) が十分小さいときだけを調べる．\(B_1=\CubicTest{1}\) とすれば
\[
       (\delta(a)+\Delta)\log(1/B)
           =-\log P_{3,t}^{1/3}\ge\delta(a)\log(1/B_1)
\]
である．従って
\[
       0\le B-B_1\le B\log(B/B_1)
                    \le\Delta B\log(1/B)/\delta(a)
\]
を得る．\(B_1\) に対する指数の差は \(\Delta\) 以下なので，一条件で示せばよい．

\NamedRef{命題}{prop:law-cubic-tree} で \(\varepsilon\downarrow0\) とすると \(B_\varepsilon\to B_1\) である．実際，極限上限には \eqref{eq:law-cubic-tree-approx} を使う．逆に，任意の正の閾値は十分小さい \(\varepsilon\) で木の条件として現れ，平均の誤差は \(t\varepsilon\) 以下である．同じ一様誤差により \((Z_t)_*\gamma\) と \((Z_\varepsilon)_*\mathbb P\) の一次 Wasserstein 距離も \(t\varepsilon\) 以下となる．従って十分小さい \(\varepsilon\) で木に対する評価を示せばよい．以下では \(B=1/L=B_\varepsilon,\ Z_\varepsilon=\TreeSum/L\) として，対応する指数の差を改めて \(\Delta\) と書く．

\(D=\Delta+\delta(a)-\delta_*\) は十分小さく，\(L\) は \(L_0\) の近くにある．\eqref{eq:law-diam-deficit} の左辺は \(L^{s_a}(1-L^{-3\Delta})=O(\Delta)\) である．よって主な各辺で
\begin{equation}\label{eq:law-cubic-rate}
 \begin{gathered}
 |L-L_a|+|w-w_a|+1-\mu+z_0=O(\Delta),\\
 u_i=(1-w_a)/3+O(\sqrt\Delta),\qquad
 q_i=y(w_a)+O(\sqrt\Delta),\\
 b_i^2 q_i-\CubicExpect W_i^2=O(\Delta)
 \end{gathered}
\end{equation}
を得る．実際，\(\bar u=(\mu-w-z_0)/3,\ U=\mu-w-z_0+z_g,\ 0\le z_g\le z_0\) である．\eqref{eq:law-cubic-contact} の左辺と右辺の差の \(y\) に関する微分は \(0.234\) より大きいので，\(y_i-y(w_a)=O(\sqrt\Delta)\) である．

\(V_i=W_i/(b_i q_i)\) とおくと，\(\CubicExpect V_i=1/q_i\) かつ \(\CubicExpect[V_i(1-V_i)]=O(\Delta)\) である．積確率空間に各辺ごとに独立な \([0,1]\) の一様変数 \(T_i^*\) を加え，\(I_i=\ind_{\{T_i^*\le V_i\}}\) とおく．\(V_i\) を条件として平均を取ると
\[
            \CubicExpect|I_i-V_i|=2\CubicExpect[V_i(1-V_i)]
\]
を得る．成功確率 \(1/q_i\) を \(1/y(w_a)\) に変えるには，増やすときは失敗を，減らすときは成功を，必要な割合だけさらに独立な一様変数で反転すればよい．反転確率は二つの成功確率の差の絶対値である．このように取った三つの指示函数は独立で，最初の抽出からも独立である．最初の三位置の指示函数を共通に使い，
\[
       \frac{w}{L}=a+O(\Delta),\qquad
       \frac{b_i q_i}{L}=\frac{1-a}{3}+O(\sqrt\Delta)
\]
を用いる．残る辺の寄与の平均は \(z_0/L\) なので，この結合の平均絶対誤差は \(O(\sqrt\Delta)\) となる．

主な辺 \(i\) だけからなる語の重みを \(w_i\) と書く．\(W_i\ge w_i\) だから
\[
       b_i^2 q_i-\CubicExpect W_i^2
         \ge w_i\CubicExpect(b_iq_i-W_i)=w_i b_i(q_i-1)
\]
である．\(y_*>1\) と \eqref{eq:law-cubic-rate} から \(w_i=O(\Delta)\) を得る．最初の位置として \(i\) を指定する \(x\) の全体を \(X_i\) とおく．この辺を通る語の重みの総和から \(\xi(X_i)\ge b_iq_i/L\) であり，右辺は正の定数以上である．閾値が \(d_2\) 以上ならば語の長さは高々一である．また \(a>0\) のとき，閾値が \(-(\log a)/t\) 以上ならば全ての点で空の語になる．従って \eqref{eq:law-moment-identity} の確率測度でこの最後の部分を先に除くと
\[
          \xi(X_i)\{\exp(-td_2)-a\}\le (w-aL+w_i)/L
\]
となる．\(a=0\) ならば除く必要はない．以上を合わせて \eqref{eq:law-cubic-stability} を得る．
\end{proof}

\(B<1\) のとき \(d_2<\MetricDiameter{X}{d}\) であるから，\eqref{eq:law-cubic-stability} より \(\Delta>0\) である．また \(a=0\) で \(\Delta\to0\) ならば \(td_2\to\infty\) となる．\(a>0\) を固定して \(\Delta\to0\) とすれば，\(\JumpLevels\) の大きい方から二つの元に \(t\) を掛けた値はともに \(-\log a\) に収束する．

\begin{proposition}\label{prop:law-cubic-exact-rate}
十分小さい各 \(a\ge0\) と任意の \(t>0\) を固定する．もしも \(\alpha>1/2\) ならば，\eqref{eq:law-diam-floor} を満たす有限超距離空間と全台確率測度に限っても
\[
             W_{1,[0,1]}((Z_t)_*\gamma,\pi_a)=O(\Delta^\alpha)
                        \qquad(\Delta\downarrow0)
\]
は一様には成り立たない．
\end{proposition}
\begin{proof}
\(u=(1-w)/3\) として
\[
 \begin{gathered}
   u_0=u+\theta,\qquad u_1=u-\theta,\qquad u_2=u,\qquad U=1-w,\\
   b_i=2u_i,\qquad m_i=1+(10u_i-U)/9,\qquad
                m_i+b_i(y_i-1)=r y_i^{1/3}
 \end{gathered}
\]
とおく．\(w\) が \(w_a\) に近く，\(\theta\) が十分小さければ，\(y(w_a)\) に近い解 \(y_i>1\) を取れる．\(L(w,\theta)=w+\sum_{i<3}b_i y_i\) として
\[
                        w=aL(w,\theta)
\]
を \(w_a\) の近くで解く．\(L(w,0)=C(w)\) なので，\eqref{eq:law-diam-constants} と同じく陰函数定理を使える．\(w\) と \(L=L(w,\theta)\) は \(\theta\) の偶函数で実解析的だから，それぞれ \(w_a,L_a\) との差は \(O(\theta^2)\) である．

\(\mathbb P_*\) で \(N_i\) の成功確率を \(1/y_i\) に替え，
\[
                   Y=w+\sum_{i<3} b_i y_i S_i N_i
\]
とおく．平均は \(1\)，\(S_i=1\) を課したときの平均は \(m_i\)，さらに \(N_i=1\) を課したときの平均は \(r y_i^{1/3}\) である．\NamedRef{定理}{thm:law-cubic-diameter} の証明と同じく，これらのほかに三位置について課す条件では上限まで狭義の余裕がある．従って \(Y/L\) の比較量は \(1/L\) となる．三次モーメントも \(\theta\) の偶函数で実解析的なので，指数の差は \(O(\theta^2)\) である．

一方，\(S_iN_i\) のうち \(S_0N_0\) だけが \(1\) となる確率は正の定数以上である．このときの値 \((w+b_0y_0)/L\) は，\(\theta=0\) では \(\pi_a\) の台の小さい方から二番目の点である．そこでの \(w,L\) の微分は零であり，分子の \(\theta\) に関する微分は \NamedRef{補題}{lem:law-cubic-concavity} の証明の \(S\) を用いて
\[
                   2y_0-b_0 S<2.06-0.654\cdot4.30<0
\]
となる．よって \(Y/L\) から \(\pi_a\) の台までの距離の平均は \(|\theta|\) の正の定数倍以上であり，どの結合の輸送費もこの平均以上である．

最後にこの三つの成功確率を別々に近似する．\NamedRef{定理}{thm:law-cubic} の証明で五つ複製する空間 \(P\) を，三つの部分 \(P^{(i)}\) の和とする．それぞれの部分は \(y_i\) の有理近似に合わせて，六点，二点，三点の集合と \(63\) 元成分の巡回を用いて作る．三つの部分の間の距離は第二段と最上段の距離の厳密な中間とする．\(g\) は各 \(\K(P^{(i)})\) 内で巡回し，外では恒等とする．各 \(P^{(i)}\) の五つの写しと \(o\) の和集合は印の両成分となる．この印の冪空間と \(\K(P_j)\) の共通部分は \(\K(P^{(i)})\) の \(j\) 番目の写しである．従って中間の歩幅でこの写しは単点成分として区別され，通過確率は \(1\) である．第二段では各 \(P^{(i)}\) の写しが一つの \(\sim_b\) の類となり，\(g\) による巡回が全ての印の制限を保つ．そこで \(P_i\) の中の \(P^{(i)}\) の写しで六点集合の一点を取ればよい．

三点の質量の比を \(b_i y_i\) の比とし，全台にするための微小な確率を混ぜる．\(a>0\) では \NamedRef{定理}{thm:law-cubic-diameter} の証明と同じ距離の極限を取り，\(a=0\) では最上段と第二段の距離をともに無限大に近付ける．いずれも最小の距離を零に近付ける．指定した位置以外の条件を外して条件付き平均を上から抑えることは同じである．従って各 \(\theta\ne0\) について，\(B\)，三次平均，\(\pi_a\) までの一次 Wasserstein 距離をそれぞれ誤差 \(|\theta|^3\) 以下で近似できる．最後の量には，有限個の指示函数の各値の確率が収束することと，\([0,1]\) 上の弱収束を一次 Wasserstein 距離が定めることを用いた．これで \(\Delta=O(\theta^2)\) と \(\pi_a\) までの距離の \(|\theta|\) の正の定数倍による下界が同時に得られる．
\end{proof}

\notepart{radii}{指定した半径の開球と冪空間からの復元}\label{part:radii}
\section{単点集合の像と回避確率}\label{sec:avoidance}
第\ref{sec:cloud}節では，閉対応を構成するために連鎖成分を対応させた．一方，第1版では，等長同型写像が単点集合を中心とする閉球をどこへ移すかを調べた．改訂稿では，二点間の距離がある半径より小さいという条件を一つずつ調べる．例えば，$d(x,z)<1$ を調べた後に $d(x,z)<1/2$ を調べるとき，半径 $1$ の開球を保つという制約を外す．その代わりに，既に対応させた部分冪空間の対を全て保つ．最初の比較がこのような写像の取り替えに耐えることが，次節の証明の要点である．

\subsection{指定した半径の開球と部分冪空間}
$\MetricSpace{X}{d}$ と $\MetricSpace{Y}{e}$ を非空コンパクト距離空間とする．本節と次節では，写像 $f\colon S\to T$ と $A\subseteq S$ に対して，$A$ の\emph{順像}を $\DirectImage{f}(A)=\{f(x)\mid x\in A\}$ と書く．特に，冪空間の間の写像 $J$ について，集合族 $\mathcal A$ の順像 $\DirectImage{J}(\mathcal A)$ と，各 $A\in\mathcal A$ における写像の値 $J(A)$ とを区別する．
可算集合 $L\subseteq(0,\infty)$ は最大元 $\MaxRadius$ をもつとする．改訂稿の条件 (D) と (R) を次のように課す．任意の $r\in L$ について
\begin{equation}\label{eq:record-below}
 r=\sup\bigl(L\cap(0,r)\bigr)
\end{equation}
が成り立つとする．また，列 $\{r_n\}_{n\in\Nzero}$ を一つ固定し，任意の $n\in\Nzero$ について $r_n\in L$ かつ $0<r_{n+1}<r_n$ であり，$\lim_{n\to\infty}r_n=0$ であるとする．

同相写像 $J\colon\Kmetric{X}{d}\to\Kmetric{Y}{e}$ のうち，任意の $r\in L$ と $A,B\in\CompactHyperspace(X)$ に対して
\begin{equation}\label{eq:record-test}
 \HausdorffDistance{d}(A,B)<r
 \quad\Longleftrightarrow\quad
 \HausdorffDistance{e}(J(A),J(B))<r
\end{equation}
を満たすものの全体を $\Js(L)$ と書く．$J\in\Js(L)$ に対して
\[
 \begin{aligned}
 \SubspacePairs{J}
 &=\{(U,V)\in\CompactHyperspace(X)\times\CompactHyperspace(Y)
       \mid \DirectImage{J}(\CompactHyperspace(U))=\CompactHyperspace(V)\},\\
 \PairRel{r}{J}
 &=\{(x,y)\in X\times Y\mid
            \HausdorffDistance{e}(J(\{x\}),\{y\})<r\}\qquad (r\in L)
 \end{aligned}
\]
とおく．$\SubspacePairs{J}$ は空集合の対を除いた印の全体である．同じ定義で任意の同相写像 $T$ に対して $\SubspacePairs{T}$ を定める．式\eqref{eq:record-test}を $A=\{x\}$，$B=J^{-1}(\{y\})$ に用いると，$(x,y)\in\PairRel{r}{J}$ と $(y,x)\in\PairRel{r}{J^{-1}}$ は同値である．

\begin{proposition}[著者 {\cite[命題2.8]{IshikiReconstructionJa2026}}]\label{cit:record-maxim}
任意の $J_0\in\Js(L)$ に対して，ある $J\in\Js(L)$ が存在し，$\SubspacePairs{J_0}\subseteq\SubspacePairs{J}$ であり，$\SubspacePairs{J}$ は $\{\SubspacePairs{T}\mid T\in\Js(L)\}$ の包含に関する極大元である．
\end{proposition}

\begin{theorem}[著者 {\cite[定理6.7]{IshikiReconstructionJa2026}}]\label{cit:record-good}
$J\in\Js(L)$ とする．もしも $\SubspacePairs{J}$ が $\{\SubspacePairs{T}\mid T\in\Js(L)\}$ の包含に関する極大元ならば，$\PairRel{\MaxRadius}{J}$ は $X$ と $Y$ の間の対応である．
\end{theorem}

\NamedRef{定理}{cit:record-good}の結論は，どの $x\in X$ についても，$J(\{x\})$ 全体を含む半径 $\MaxRadius$ の開球が $Y$ に存在し，逆写像についても同じことが成り立つという意味である．以下では，この定理の証明のうち，開集合の和集合を避ける確率を求める箇所を詳しく述べ，その前後の議論の概略を記す．

\subsection{空集合を加えた冪空間の上で測度を選ぶ理由}
$\MetricSpace{Z}{h}$ を非空コンパクト距離空間とする．$\KK(Z)=\CompactHyperspace(Z)\cup\{\EmptySet\}$ とおく．$\KK(Z)$ 上の距離 $\ExtendedHausdorff{h}$ は，非空集合の間では $\HausdorffDistance{h}$ に等しく，$\EmptySet$ と各非空集合との距離を $1+\MaxRadius+\MetricDiameter{Z}{h}$ とする．第\ref{sec:sample-proof}節で加えた空集合と同様に，$\EmptySet$ は孤立点である．ここではさらに，空集合と非空集合との距離が $L$ のどの元よりも大きいことを使う．

第\ref{part:law}部では，基礎空間に与えた確率測度を復元するために標本を取った．ここで必要なのは，$J\in\Js(L)$ を取り替えても，空集合を空集合に移す延長によって互いに移り合う二つの全台確率測度である．このために\NamedRef{命題}{cit:law-cover}の被覆情報量をもう一度使う．$W=\KK(Z)$ とし，$W$ の Borel 確率測度 $\lambda$ に対する半径 $r>0$ の被覆情報量を $H_r(W,\lambda)$ と書く．具体的には，直径が $r$ 未満の空でない開集合の指示函数の有限凸結合全体を $v$ が動くとき，
\[
 H_r(W,\lambda)=\inf_v\int_W -\log v\dd\lambda
\]
である（\cite[第3節]{IshikiReconstructionJa2026}）．ここで $\log 0=-\infty$ とする．改訂稿（\cite[命題3.4，3.6--3.8]{IshikiReconstructionJa2026}）では
\[
 M_n=\max_\lambda H_{r_n}(W,\lambda),\qquad
 \Phi(\lambda)=\sum_{n\in\Nzero}\frac{2^{-n-1}}{1+M_{n+1}}H_{r_n}(W,\lambda)
\]
とおく．ここで最大値は $W$ 上の全ての Borel 確率測度について取る．$M_n\le M_{n+1}$ だから各項は $2^{-n-1}$ 以下であり，級数は一様に収束する．$\Phi$ を最大にする唯一の測度を $\HypLaw{Z}$ とする．直径が $r_n$ 未満の開集合は，その閉包の任意の二点の距離が $r_n$ 未満であることによって特徴付けられる．従って式\eqref{eq:record-test}により，両側で同じ列を使えば被覆情報量も係数も保たれる．また，全台性より $\HypLaw{Z}(\{\EmptySet\})>0$ である．

\subsection{有限個の共通部分への包含から和集合の回避へ}
$Z$ の開集合の族 $\OpenFamily$ を取る．各 $U\in\OpenFamily$ について，その開近傍
\[
 \setopen{U}{\MaxRadius}{h}=\{z\in Z\mid h(z,U)<\MaxRadius\}
\]
も $\OpenFamily$ に属するとし，$G=\bigcup_{U\in\OpenFamily}U$ とおく．正整数 $k$ と開集合 $U_0,\ldots,U_{k-1}\subseteq G$ を取り，任意の $U\in\OpenFamily$ に対し，ある $i<k$ が存在して $U\subseteq U_i$ となると仮定する．単に $G$ が $U_i$ の和集合であるというだけでは，以下の打ち消しに必要な添字を選べない．

$\setopen{S}{\MaxRadius}{h}=S$ を満たす $S\subseteq Z$ を取り，$T=Z\setminus S$ とおく．$S,T$ は開かつ閉であり，両者の間の距離は $\MaxRadius$ 以上である．$R=S,T$ のそれぞれについて，$\KK(R)$ に $\ExtendedHausdorff{h}$ の制限距離を入れる．各 $A\in\KK(Z)$ に対して $\pi_R(A)=A\cap R$ とおき，$\pi=(\pi_S,\pi_T)$ とする．

\begin{proposition}[著者 {\cite[補題4.2，命題4.3]{IshikiReconstructionJa2026}}]\label{cit:record-independent}
上の仮定の下で，$\KK(Z)$ から $\KK(S)$ と $\KK(T)$ の最大積への写像 $\pi$ は同相写像であり，
\[
 \pi\Pushforward\HypLaw{Z}
 =\bigl((\pi_S)\Pushforward\HypLaw{Z}\bigr)\otimes
  \bigl((\pi_T)\Pushforward\HypLaw{Z}\bigr)
\]
が成り立つ．
\end{proposition}

この独立性を得るために，改訂稿では $\pi\Pushforward\HypLaw{Z}$ と，その両周辺測度の積を比較した．半径が $\MaxRadius$ 以下なら，二つの集合の Hausdorff 距離がその半径未満であるかどうかは両側の制限から判定できる．そこで，周辺測度の積を和集合を取る写像 $\pi^{-1}$ で戻す．最大積の被覆情報量の不等式（\cite[定理4.1]{IshikiReconstructionJa2026}）により，各 $r_n$ について，こうして得た測度の被覆情報量はもとの値以上である．従ってこの測度も $\Phi$ を最大にする．最大化測度の一意性から，戻した測度は $\HypLaw{Z}$ に等しい．

\begin{lemma}[著者 {\cite[補題4.6]{IshikiReconstructionJa2026}}]\label{cit:record-stable}
上の開集合族 $\OpenFamily$ に対して，ある $p\in\Nzero$ と $\OpenFamily$ の元の有限列 $\{S_j\}_{j<p}$ が存在し，$G=\bigcup_{j<p}S_j$ であり，任意の $j<p$ について $\setopen{S_j}{\MaxRadius}{h}=S_j$ が成り立つ．
\end{lemma}

正整数 $m$ に対し，$\KK(Z)^m$ に Borel 集合族と積確率測度 $P=\HypLaw{Z}^{\otimes m}$ を入れる．各 $i<m$ に対し，連続写像 $A_i\colon\KK(Z)^m\to\KK(Z)$ を
\[
 A_i(B_0,\ldots,B_{m-1})=B_i
\]
により定める．このとき $(A_i)\Pushforward P=\HypLaw{Z}$ であり，$(A_0,\ldots,A_{m-1})\Pushforward P=\HypLaw{Z}^{\otimes m}$ である．
\[
 \ExtendedHausdorff{h}(A_i,A_j)<r,\qquad A_i\subseteq D,\qquad A_i=\EmptySet
\]
の形の条件を合わせて有限個課して得られる事象を $E$ とする．条件ごとに $i,j<m$，$0<r\le\MaxRadius$，開集合 $D\subseteq Z$ を必要に応じて選ぶ．開集合 $O\subseteq Z$ に対し
\[
 \JointContainment{E}(O)=P(E\cap\{A_0\subseteq O\})
\]
とおく．全ての座標が空集合である組が右辺の事象に属するので，$\JointContainment{E}(O)\ge\HypLaw{Z}(\{\EmptySet\})^m>0$ である．ここで $E$ と $\{A_0\subseteq O\}$ は開集合であり，いずれも可測である（\cite[補題4.4]{IshikiReconstructionJa2026}）．

\smallskip
まず $k=2$ の場合を考える．このとき $G=U_0\cup U_1$ であり，求める同時確率は
\begin{equation}\label{eq:record-two}
 P(E\cap\{A_0\cap G=\EmptySet\})
 =\frac{\JointContainment{E}(\EmptySet)\JointContainment{E}(Z)
          \JointContainment{E}(U_0\cap U_1)}
        {\JointContainment{E}(U_0)\JointContainment{E}(U_1)}
\end{equation}
となる．分母で二度除いた共通部分の寄与が分子に一度現れる．一般に $I\subseteq\{0,\ldots,k-1\}$ に対し $U_I=\bigcap_{i\in I}U_i$ とおき，$U_{\EmptySet}=Z$ とする．各開集合 $O\subseteq Z$ に対して
\[
 \IntersectionProduct{E}(O)=\prod_{I\subseteq\{0,\ldots,k-1\}}
           \JointContainment{E}(O\cap U_I)^{(-1)^{\Card(I)}}
\]
とおく．

\begin{proposition}[著者 {\cite[命題4.7]{IshikiReconstructionJa2026}}]\label{cit:record-avoid}
上の仮定の下で，
\begin{equation}\label{eq:record-avoid}
 P(E\cap\{A_0\cap G=\EmptySet\})=\JointContainment{E}(\EmptySet)\IntersectionProduct{E}(Z)
\end{equation}
が成り立つ．
\end{proposition}
\begin{proof}[{\NamedRef{命題}{cit:record-avoid}の証明}]
\NamedRef{補題}{cit:record-stable}により，$\setopen{S}{\MaxRadius}{h}=S$ を満たす $\OpenFamily$ の元 $S$ を有限個取って $G$ を覆える．各 $S$ はその補集合と距離 $\MaxRadius$ 以上離れているので，開かつ閉である．従って $G$ も開かつ閉である．

このような $S$ を一つ取る．\NamedRef{命題}{cit:record-independent}と $P$ が積測度であることにより，各座標を $S$ と $Z\setminus S$ に制限して得られる二つの組 $\{A_i\cap S\}_{i<m}$ と $\{A_i\setminus S\}_{i<m}$ は独立である．また，$E$ の各条件は両側の制限に同じ条件を課すことと同値である（\cite[補題4.2]{IshikiReconstructionJa2026}）．実際，距離が $r$ 未満であることを調べるとき，$r\le\MaxRadius$ なので，一方の側の点に対する相手の点は同じ側にある．包含と空集合の条件も両側で調べればよい．従って $\JointContainment{E}(O)$ は，$S$ 側では $O\cap S$，補集合側では $O\setminus S$ を用いて求めた二つの確率の積である．この分解を $O$，$O\setminus S$，$O\cap S$，$\EmptySet$ についてそれぞれ用いると
\[
 \frac{\JointContainment{E}(O)}{\JointContainment{E}(O\setminus S)}
 =\frac{\JointContainment{E}(O\cap S)}{\JointContainment{E}(\EmptySet)}
\]
を得る（\cite[補題4.5]{IshikiReconstructionJa2026}）．

$S\subseteq U_a$ となる $a<k$ を取る．$\IntersectionProduct{E}(O)/\IntersectionProduct{E}(O\setminus S)$ の各因子に今の等式を用いる．$a\notin I$ ならば $O\cap U_I\cap S=O\cap U_{I\cup\{a\}}\cap S$ であり，二つの指数の符号は反対だから，これらの因子は打ち消し合う．従って $\IntersectionProduct{E}(O)=\IntersectionProduct{E}(O\setminus S)$ である．$O=Z$ から始めて被覆の各元を順に除くと
\[
 \IntersectionProduct{E}(Z)=\IntersectionProduct{E}(Z\setminus G)
   =\frac{\JointContainment{E}(Z\setminus G)}{\JointContainment{E}(\EmptySet)}
\]
となる．最後の等号には，空でない全ての $I$ について $(Z\setminus G)\cap U_I=\EmptySet$ であり，それらの指数の和が $-1$ であることを用いた．分子は式\eqref{eq:record-avoid}の左辺に等しい．
\end{proof}

\subsection{射影に入らない点を仮定したときの二つの極大性}
$\SubspacePairs{J}$ を\NamedRef{定理}{cit:record-good}のように極大に取り，$\PairRel{\MaxRadius}{J}$ の両射影の像を $G_X,G_Y$ と書く．開集合の対 $(U,V)$ で
\[
 U\subseteq G_X,\qquad V\subseteq G_Y,\qquad
 \DirectImage{J}(\CompactHyperspace(U))=\CompactHyperspace(V)
\]
を満たすものを全て取る．ここでは空集合を許し，コンパクト性を課さない．改訂稿の補題5.6によれば，両側の開集合の族はそれぞれ半径 $\MaxRadius$ の開近傍を取る操作で閉じ，その和集合はそれぞれ $G_X,G_Y$ である．さらに，これらの対から有限列 $\{(U_i,V_i)\}_{i<k}$ を選び，各対 $(U,V)$ について，ある一つの $i<k$ で $U\subseteq U_i$ と $V\subseteq V_i$ が同時に成り立つようにできる．

$U_I$ に含まれるという条件は，各 $i\in I$ について $U_i$ に含まれるという条件の共通部分である．従って $J$ の延長は，前者を $V_I$ に含まれるという条件に移す．一方，$U_i$ の和集合に含まれる集合が，どの $U_i$ にも含まれないことがある．ここで式\eqref{eq:record-avoid}を使う．距離の比較には $r\in L$ を使い，包含の条件には $J$ の延長によって対応する条件を使うと，積写像がもとの積測度を移すので，同じ $I$ について両側の因子が一致する．空集合への包含の確率も一致するから，$E$ と第零座標が $G_X$ を避ける事象との同時確率を，$Y$ 側での同時確率に等しいと結論できる．

$Z=X,Y$ の各側で，$P_Z=\HypLaw{Z}^{\otimes m}$ とし，今の条件で定まる事象を $E_Z$ と書く．さらに
\[
 \mathscr H_Z=\KK(Z\setminus G_Z),\qquad H_Z=\{A_0\in\mathscr H_Z\}
\]
とおく．$m=1$ として他の条件を課さなければ，
\[
 \HypLaw{X}(\mathscr H_X)=\HypLaw{Y}(\mathscr H_Y)
 \ge\HypLaw{X}(\{\EmptySet\})>0
\]
を得る．最後の不等式は，空集合が孤立点であり，$\HypLaw{X}$ が全台であることによる．従って，先に得た同時確率をそれぞれの回避確率で割ると
\[
 \frac{P_X(E_X\cap H_X)}{\HypLaw{X}(\mathscr H_X)}
 =\frac{P_Y(E_Y\cap H_Y)}{\HypLaw{Y}(\mathscr H_Y)}
\]
となる．各辺は，第零座標の法則を $\HypLaw{Z}(\,\cdot\mid\mathscr H_Z)$ とし，他の座標の法則を $\HypLaw{Z}$ とした積測度の下での $E_Z$ の確率である．元の $J$ の延長が条件付けた二測度を互いに移すとは仮定していない．
$G_Z$ は開かつ閉である（\cite[命題5.4]{IshikiReconstructionJa2026}）．従って $\mathscr H_Z$ も開かつ閉であり，全台性により条件付き測度の台は $\mathscr H_Z$ である．特に $x\in X\setminus G_X$ ならば $\{x\}$ はこの台に属する．改訂稿の定理5.2と命題5.7では，第零座標で $\{x\}$ に近づき，他の座標で両側の有限ネットを同時に取って，極限で写像を選び直す．その結果，任意の $x\in X\setminus G_X$ に対して
\[
 T_x\in\Js(L),\qquad \SubspacePairs{J}\subseteq\SubspacePairs{T_x},
 \qquad T_x(\{x\})\subseteq Y\setminus G_Y
\]
となる $T_x$ を選べる．ここで写像は $x$ に依存する．

最後に，この選択がなぜ両射影の全射性を導くかを記す．直和
\[
 B=(X\setminus G_X)\sqcup(Y\setminus G_Y)
\]
が空でないと仮定する．$B$ はコンパクトである．各 $p\in B$ に対し
\[
 \mathcal I(p)=\{(U,V)\in\SubspacePairs{J}\mid p\in U\sqcup V\}
\]
とおく．$\{\mathcal I(p)\mid p\in B\}$ の極大元を一つ取り，その値を与える点全体を $S$ とする（\cite[補題2.7，定理6.7の証明]{IshikiReconstructionJa2026}）．この極大元を $\mathcal I_*$ と書けば $S=B\cap\bigcap_{(U,V)\in\mathcal I_*}(U\sqcup V)$ だから，$S$ もコンパクトである．

$x\in S\cap X$ とし，$D_x=T_x(\{x\})$ とおく．最初に選んだ $\SubspacePairs{J}$ の極大性により $\SubspacePairs{T_x}=\SubspacePairs{J}$ である．従って $y\in D_x$ ならば $\mathcal I(x)\subseteq\mathcal I(y)$ であり，今度は $\mathcal I(x)$ の極大性から等号が成り立つ．よって $D_x\subseteq S\cap Y$ である．また，改訂稿の命題5.5を $T_x,J$ の順に用いると，$\PairRel{\MaxRadius}{T_x}$ の第一射影の像は $G_X$ に含まれる．$x\notin G_X$ だから，$D_x$ はどの単点集合からも距離 $\MaxRadius$ 以上離れている．従って同論文の命題6.6により $0<d(x,z)<\MaxRadius$ を満たす $z\in X$ が存在する．$J^{-1}$ にも同じ議論を用いると，$y\in S\cap Y$ に対して $D_y\subseteq S\cap X$ が得られ，$y$ にも距離 $\MaxRadius$ 未満の別の点がある．

式\eqref{eq:record-below}と $S$ のコンパクト性により，全ての $p\in S$ に共通の $b\in L\cap(0,\MaxRadius)$ を取り，各 $p$ から距離 $b$ 未満に別の点があるようにできる．実際，距離 $b$ 未満に別の点をもつ点全体は開集合であり，$b$ に関して単調に増大するので，有限部分被覆に現れる半径の最大値を取ればよい．従って冪空間で $D_p$ を中心とする半径 $b$ の開球にも，$D_p$ と異なる元がある．

冪空間で $A$ を中心とする半径 $b$ の開球の閉包に，互いの距離が $r_n$ 以上の点を取れる最大個数を $\RadiusCount{b}{n}(A)$ と書く．開球の閉包を取るのは，同相写像が開球を移せば，その閉包も移すからである．改訂稿の命題6.1，6.4により，一つの $n$ を両側で十分大きく取ると，各 $p\in S$ に対してある $u\in D_p$ が存在し，
\[
 \RadiusCount{b}{n}(\{p\})=\RadiusCount{b}{n}(D_p)
             \ge \RadiusCount{b}{n}(\{u\})+1
\]
が成り立つ．ところが $u\in S$ である．従って $S$ 上で正整数 $\RadiusCount{b}{n}(\{p\})$ が最小となる $p$ を取れば矛盾する．これが\NamedRef{定理}{cit:record-good}の証明の最後の議論である．
\section{有限個の半径による距離の比較と全ての印の復元}\label{sec:radii-proof}
前節の記号を用いる．一つの半径について\NamedRef{定理}{cit:record-good}を使った後で，もっと小さい半径を扱うために写像を選び直す．選び直した写像に対しても次の評価が残る．

\begin{proposition}[著者 {\cite[命題7.1]{IshikiReconstructionJa2026}}]\label{cit:record-transfer}
$J\in\Js(L)$ とし，$T\colon\Kmetric{X}{d}\to\Kmetric{Y}{e}$ を同相写像とする．もしも $\PairRel{\MaxRadius}{J}$ が対応であり，$\SubspacePairs{J}\subseteq\SubspacePairs{T}$ ならば，任意の $x,z\in X$，$y\in T(\{x\})$ と $w\in T(\{z\})$ について
\[
 d(x,z)<\MaxRadius\quad\Longrightarrow\quad e(y,w)<\MaxRadius
\]
が成り立つ．
\end{proposition}

$T$ が半径 $\MaxRadius$ の開球を保つとは仮定していない．改訂稿の証明（\cite[第7節]{IshikiReconstructionJa2026}）をたどり，最後に全ての印が保たれることを示す．

\begin{proof}[定理\ref{thm:reconstruction}の別証明]
定理の $\rho$ を $e$ と書き，等長同型写像 $F\colon\Kmetric{X}{d}\to\Kmetric{Y}{e}$ を固定する．正の有理数全体を $\{q_i\}_{i\in\Nzero}$ と枚挙し，各 $j\in\Nzero$ について
$B_j=\{q_0,\ldots,q_j\}$，
$s_j=\min B_j$ とおく．
任意の $\varepsilon>0$ に対して $q_i<\varepsilon$ となる $i$ を取ると，$j\ge i$ ならば $s_j\le q_i$ だから，$s_j\to0$ である．

$j$ を固定する．$t\in B_j$ に対し $L_t=\Q\cap(0,t]$ とおく．各 $L_t$ は式\eqref{eq:record-below}を満たし，最大元は $t$ である．任意の $n\in\Nzero$ に対し $r_n=2^{-n}s_j$ とすれば，全ての $L_t$ に共通の狭義単調減少列であって零に収束するものを得る．

$B_j$ の元を大きい順に取る．初めの $t$ では $F\in\Js(L_t)$ だから，\NamedRef{命題}{cit:record-maxim}で $J_0=F$ として $J_{j,t}$ を取る．次に $s>t$ がこの順で隣り合うとする．$L_t\subseteq L_s$ より $J_{j,s}\in\Js(L_t)$ なので，今度は $J_0=J_{j,s}$ として同じ命題を用いる．こうして選んだ最後の写像を $T_j=J_{j,s_j}$ と書く．各 $t\in B_j$ に対し，\NamedRef{定理}{cit:record-good}と選び方より
\begin{equation}\label{eq:record-chain}
 \PairRel{t}{J_{j,t}}\text{ は対応であり，}\qquad
 \SubspacePairs{F}\subseteq\SubspacePairs{J_{j,t}}\subseteq\SubspacePairs{T_j}
\end{equation}
が成り立つ．

最大積 $\MetricSpace{X\times Y}{d\bp e}$ で $C_j=\cl(\PairRel{s_j}{T_j})$ とおく．$C_j$ はコンパクトな対応である．$T_j^{-1}$ についての関係は座標を入れ替えたものだから，両方向の写像の連続性より，任意の $(x,y)\in C_j$ に対し
\begin{equation}\label{eq:record-fiber}
 \HausdorffDistance{e}(T_j(\{x\}),\{y\})\le s_j,\qquad
 \HausdorffDistance{d}(T_j^{-1}(\{y\}),\{x\})\le s_j
\end{equation}
となる．閉包を取ったので，ここでは等号を許す．

$t\in B_j$ と $(x,y),(z,w)\in C_j$ を取る．もしも $d(x,z)<t$ ならば，式\eqref{eq:record-chain}により\NamedRef{命題}{cit:record-transfer}を $J_{j,t}$ と $T_j$ に用いることができる．従って $u\in T_j(\{x\})$ と $v\in T_j(\{z\})$ を取れば $e(u,v)<t$ である．式\eqref{eq:record-fiber}より $e(y,u)\le s_j$ かつ $e(v,w)\le s_j$ である．逆写像についても印の両座標を入れ替えれば式\eqref{eq:record-chain}の包含が保たれる．従って三角不等式を両側で用いて
\begin{equation}\label{eq:record-comparison}
 \begin{aligned}
 d(x,z)<t&\quad\Longrightarrow\quad e(y,w)<t+2s_j,\\
 e(y,w)<t&\quad\Longrightarrow\quad d(x,z)<t+2s_j
 \end{aligned}
\end{equation}
を得る．

\NamedRef{定理}{cit:blaschke}により，部分列 $\{C_{j_k}\}_{k\in\Nzero}$ と $C\in\CompactHyperspace(X\times Y)$ を一つ取り，$\HausdorffDistance{d\bp e}(C_{j_k},C)\to0$ とする．両座標への射影は $1$-Lipschitz 写像であるから，射影の像も Hausdorff 距離で収束する．各 $C_{j_k}$ の両射影の像はそれぞれ $X,Y$ であり，従って $C$ も対応である．

任意の $(x,y),(z,w)\in C$ を取り，これらにそれぞれ収束する $(x_k,y_k),(z_k,w_k)\in C_{j_k}$ を取る．背理法で $d(x,z)=e(y,w)$ を示す．まず $d(x,z)<e(y,w)$ と仮定し，その間に正の有理数 $t$ を取る．十分大きい $k$ について $t\in B_{j_k}$ かつ $d(x_k,z_k)<t$ だから，式\eqref{eq:record-comparison}の第一行より $e(y_k,w_k)<t+2s_{j_k}$ である．従って
\[
 e(y,w)=\lim_{k\to\infty}e(y_k,w_k)
 \le\lim_{k\to\infty}(t+2s_{j_k})=t
\]
となる．これは $t<e(y,w)$ に矛盾する．もしも $e(y,w)<d(x,z)$ ならば，両者の間に正の有理数 $t$ を取り，同じ式の第二行を用いると $d(x,z)\le t$ となり，やはり矛盾する．よって $d(x,z)=e(y,w)$ である．特に $x=z$ と $y=w$ は同値である．両射影は全射なので，$C$ は等長同型写像 $f\colon\MetricSpace{X}{d}\to\MetricSpace{Y}{e}$ のグラフである．

印 $(E,V)\in\SubspacePairs{F}$ と $x\in E$ を固定する．各 $k$ について第一座標を $x$ に固定して $(x,y_k)\in C_{j_k}$ を取る．式\eqref{eq:record-chain}より $T_{j_k}(\{x\})\subseteq V$ だから，式\eqref{eq:record-fiber}より $e(y_k,V)\le s_{j_k}$ である．
$Y$ はコンパクトなので $\{y_k\}_{k\in\Nzero}$ の収束部分列を取れる．その極限を $y$ とすると，$V$ は閉集合だから $y\in V$ である．また $C_{j_k}$ が $C$ に収束するので $(x,y)\in C$ であり，$f(x)=y\in V$ となる．逆に $y\in V$ を固定して第二座標を $y$ に取れば，同じ議論で $f^{-1}(y)\in E$ を得る．よって $\DirectImage{f}(E)=V$ である．

グラフ $C$ は印を選ぶ前に固定したから，同じ $f$ が全ての印を保つ．空集合の対についても結論は成り立つ．
\end{proof}

\notepart{diary}{研究日誌と記録の索引}\label{part:diary}
\section{復元の試みの経過}\label{sec:diary}
2026年11月16日から12月20日までを日本時間で一日ずつ記す．日付は研究ノート，計算記録，保存稿および改訂の記録による．同じ問題を何度か調べた場合には，その日に得た結論と後の訂正を分けて記した．日付を確認できる資料がない日については，前後の日の結果から進捗を推定しなかった．各日の末尾の番号は次節の研究記録を指す．

\researchday{11月16日（月）}{単点集合の像はどこまで分かるか}

冪空間の等長同型写像 \(F\) を与えたとき，\(F(\{x\})\) の中から一点ずつ選んで基礎空間の等長同型写像を作れるかを調べ始めた．各尺度で連鎖成分を定め，コンパクト集合がどの成分と交わるかを指定すると，冪空間の一部を最大距離を入れた積で表せる．この表示から因子がどこまで分かるかを，孤立点の有無や連結性によって分けて調べた．基礎空間を動かしたときの逆写像の連続性も問題にした．（記録\hyperlink{record-1}{1}，\hyperlink{record-5}{5}，\hyperlink{record-15}{15}，\hyperlink{record-25}{25}）

\researchday{11月17日（火）}{包含を保たない例と印を保つ復元}

互いの距離を \(3\) とした三つの単位区間 \(C_0,C_1,C_2\) を考えた．ちょうど \(C_0,C_1\) と交わる集合の族と，ちょうど \(C_0,C_2\) と交わる集合の族とは，区間の添字を交換することで等長に対応する．この二族を交換し，それ以外の集合を固定しても Hausdorff 距離は変わらない．ところが，\(x_i\in C_i\) を取ると，\(\{x_1\}\) は固定されるのに，\(\{x_0,x_1\}\) の像は \(x_1\) を含まない．孤立点を除けば包含が保たれるという予想はここで退けた．

同日，\(F\) が部分冪空間どうしを対応させるとき，もとの部分集合の組を印として残す方法で，一般のコンパクト距離空間の復元を証明した．全ての印を同時に保つ写像を一つ得られることが，任意の包含を保つという予想との違いである．距離の大小関係だけを与える場合も調べた．（記録\hyperlink{record-84}{84}，\hyperlink{record-163}{163}，\hyperlink{record-164}{164}）

\researchday{11月18日（水）}{閉近傍と距離の縮小率}

連鎖成分との交わり方を指定したとき，どの孤立点を集合に加えられるかを調べ，閉近傍が作る印の判定を簡略にした．一方で，Gromov--Hausdorff 空間の各開球の中に冪空間作用素の像と交わらない開球を作り，半径の比 \(1/3\) を得た．同じ点を二度指定した二点空間と，点とその補集合を指定した三点空間では，印を考慮した距離が冪空間を取ると \(1\) から \(1/2\) になる．（記録\hyperlink{record-168}{168}，\hyperlink{record-178}{178}，\hyperlink{record-191}{191}，\hyperlink{record-203}{203}）

\researchday{11月19日（木）}{Poisson 標本の強度を変える}

独立標本の個数を Poisson 分布で定め，重複と順序を忘れて得る有限集合を調べた．全台確率測度から異なる二つの正の強度で作った法則を比べると，冪空間の位相とこれら二法則から単点集合の族と基礎測度を復元できる．任意の有限集合の点数まで分かる強度の範囲を別に求めた．局所有限グラフでは，連結成分が有限個の場合の復元と，無限個の場合の反例を得た．（記録\hyperlink{record-208}{208}，\hyperlink{record-217}{217}，\hyperlink{record-218}{218}，\hyperlink{record-220}{220}）

\researchday{11月20日（金）}{空集合を含む標本と弱収束}

標本数が零の場合も扱うため，連鎖成分のうち集合と交わるものの添字全体を空集合についても定めた．正の強度を固定し，標本数ごとに積分を分けて Poisson 級数に書くことで，基礎測度の弱収束に伴って有限集合の法則も弱収束することを示した．閉集合との交わりを避ける確率から得られる情報も整理した．

\researchday{11月21日（土）}{日付を確認できる記録なし}

この日の進捗を記した資料は，今回調べた範囲では見つからなかった．

\researchday{11月22日（日）}{写像を選ぶ順序}

各印について写像を選び直すと，二つの印の中から選んだ点の間の距離を比較できない．そこで，まず基礎等長同型写像を一つ取り，その写像で任意の印を保つという順に主定理を書き直した．証明で用いる閉対応も，一つの対応が全ての印について二つの射影条件を満たすと明記した．

\researchday{11月23日（月）}{日付を確認できる記録なし}

この日の進捗を記した資料は，今回調べた範囲では見つからなかった．

\researchday{11月24日（火）}{閾値ごとの関係と標本による議論}

二点間の距離が \(t\) 以下となる組を辺とするグラフを考えた．二集合の各点が相手の集合に隣点を持つ条件は，Hausdorff 距離が \(t\) 以下となる条件である．この事実を使う箇所と，支配集合の族からもとの関係に戻る箇所を分けて書いた．当時の原稿を復元定理とその応用の二部に分け，Poisson 標本に関する記述も改めた．

\researchday{11月25日（水）}{日付を確認できる記録なし}

この日の進捗を記した資料は，今回調べた範囲では見つからなかった．

\researchday{11月26日（木）}{日付を確認できる記録なし}

この日の進捗を記した資料は，今回調べた範囲では見つからなかった．

\researchday{11月27日（金）}{日付を確認できる記録なし}

この日の進捗を記した資料は，今回調べた範囲では見つからなかった．

\researchday{11月28日（土）}{ランダム閉集合の文献との照合}

Molchanov の著書の第1章と第4章で，閉集合に当たる確率による法則の一意性と Poisson 表示を調べた．特に空集合を許す確率法則と，非空閉集合全体の上で定める測度とを，どの段階で使い分けるかを確認した．

\researchday{11月29日（日）}{日付を確認できる記録なし}

この日の進捗を記した資料は，今回調べた範囲では見つからなかった．

\researchday{11月30日（月）}{引用した結果の仮定と必要な範囲}

当時の94頁稿で出典を付した番号付きの主張56件を原典と照合した．記された仮定だけでは反例があるものと，証明の中の不等式が成り立たないものが各一件あった．この研究に用いる範囲の結論について，仮定と導出を確認した．また，主定理の証明で同じ閉対応の情報を二度取り出す必要があるかを調べた．

\researchday{12月1日（火）}{閉対応をそのまま極限に移す}

歪みが零に近づく閉対応の部分列を取り，積空間の冪空間で Hausdorff 極限に移ればよいことを確認した．各印に関する射影条件は極限にも残る．この証明と，有限標本の法則を経由して極限を取る証明とを分け，応用も独立に読めるようにした．また，任意の空でない Gromov--Hausdorff 開集合の中で，一方の有限距離空間を固定しても，冪空間を取る前後の距離の比として区間 \([1/2,1]\) の各値を実現できることを示した．（記録\hyperlink{record-224}{224}，\hyperlink{record-225}{225}）

\researchday{12月2日（水）}{連鎖成分の添字と有限積}

開連鎖関係の同値類全体を添字集合として，指定された成分と交わる集合の族を有限積で表した．全ての頂点を支配する集合の条件，積の各因子を対応させる全単射，およびその全単射の定義域を照合した．

\researchday{12月3日（木）}{単点集合の像の直径を使う}

閉球の個数を比較する議論と，印を保つ閉対応の構成を読み直した．その結果，単点集合の像の直径についての命題を独立させ，その値を使って閉対応の射影像を判定するように改めた．英訳でも印の定義と閉近傍に関する仮定を照合した．

\researchday{12月4日（金）}{日本語稿と英訳の対応}

三点空間の例から主定理の証明までを日英の両稿で照合した．特に，冪空間上に与えられた写像 \(F\) と，\(F\) に関する全ての印を保つように選ぶ基礎空間の写像 \(f\) とを区別した．この時点の日本語稿は44頁，英訳は46頁であった．

\researchday{12月5日（土）}{日付を確認できる記録なし}

この日の進捗を記した資料は，今回調べた範囲では見つからなかった．

\researchday{12月6日（日）}{閉球を共有する点と有限例による検算}

閉球を共有する点の全体を単点像から求める箇所と，孤立点を除いて帰納する箇所を短くした．併せて，頂点数が5以下のラベル付き単純グラフ1099個で閉近傍の一致を，指定した距離値を持つ距離空間509個と七つの尺度の組で帰納の条件を検算した．これらの検算では範囲をこの有限族に限った．

\researchday{12月7日（月）}{日付を確認できる記録なし}

この日の進捗を記した資料は，今回調べた範囲では見つからなかった．

\researchday{12月8日（火）}{日付を確認できる記録なし}

この日の進捗を記した資料は，今回調べた範囲では見つからなかった．

\researchday{12月9日（水）}{対応の代わりに函数を最小化する}

閉対応への距離を非負の \(1\)-Lipschitz 函数に置き換え，歪みの残りと印の射影条件の誤差に分けた．後者の係数を \(\lambda\geq 0\) とすると，両項の和の最小値は，印を指定した最小歪みの \(\min\{1,\lambda/2\}\) 倍である．最小歪みが零で \(\lambda>0\) のときには，最小化函数の全体から印を保つ等長同型写像の全体が分かる．また，二つの閉球の共通部分の分数パッキング数により近傍の包含を調べた．（記録\hyperlink{record-226}{226}，\hyperlink{record-228}{228}，\hyperlink{record-229}{229}，\hyperlink{record-230}{230}）

\researchday{12月10日（木）}{閉球のエネルギーと輸送計画}

閉球上で独立に選んだ二点の距離からエネルギーを定め，中心が単点集合である閉球を判定する方法を調べた．一方，出発点と印の組を稠密に並べ，各組に対して到着点の分布を選ぶ問題も考えた．二つの出発点の距離と二つの到着点の距離の差を費用に含めると，最小値を与える輸送計画から全ての印を保つ一つの等長同型写像を取り出せる．さらに，測度を時間とともに動かせば何が分かるかを調べ始めた．（記録\hyperlink{record-232}{232}，\hyperlink{record-234}{234}，\hyperlink{record-236}{236}，\hyperlink{record-237}{237}）

\researchday{12月11日（金）}{有限個の点を同時に置く}

各点対ごとに別の到着点を許すと，一つの点列の距離行列は得られない．そこで，有限個の出発点 \(x_i\) とそれぞれを含む印を指定し，すべての \(i,j\) について \(\max\{d(x_i,x_j)-\varepsilon,0\}\) を同時に再現する到着点を求めた．さらに，単点像の直径が等しい点だけを取った場合の問題に帰着した．この帰着で必要なのは有限個の点についての同時選択であり，無限個の選択の間の整合性はコンパクト性から従う．（記録\hyperlink{record-267}{267}，\hyperlink{record-317}{317}，\hyperlink{record-327}{327}，\hyperlink{record-328}{328}）

\researchday{12月12日（土）}{正の一時刻で足りるか}

有限個の単点集合の像を同時に単点集合にする等長自己同型写像の Haar 確率を調べた．測度の復元については，標本を取った順序と重複を記録した法則を用いた．これとは別に，hyperspatial lift が正の一時刻で一致するだけでも極限の一致が従うかを問うた．有限等距離空間では肯定できた．

一般の場合には，同日中に反例が得られた．ある一つの測度の選択と，可算なコンパクト超距離空間およびその冪空間の一つの等長対合を固定する．各 \(t>0\) に対し，異なる二つの全台確率測度を，時刻 \(t\) における持ち上げがこの対合で移り合うように取れる．基礎空間にはこの二測度を移し合う等長同型写像がない．記録376はこの反例によって否定された問いである．（記録\hyperlink{record-332}{332}，\hyperlink{record-360}{360}，\hyperlink{record-375}{375}，\hyperlink{record-376}{376}，\hyperlink{record-392}{392}）

\researchday{12月13日（日）}{反例の量化，三次の最良指数と第1版の証明}

前日の反例を強めた．測度の選択を任意に先に指定しても，基礎空間の等長自己同型写像が恒等写像しかない例を作れる．空間と冪空間の対合を固定し，各 \(t>0\) で二つの全台確率測度 \(\mu_t,\nu_t\) を選ぶ．ここで \(t\) によって測度を変えている．二測度まで固定して無限大に発散する時刻列で一致を仮定すれば，極限の一致が従う．

Haar 積分の三次の評価では条件の種類を区別した．点と閾値で定まる条件では，一条件の場合も任意有限個の共通部分を許す場合も最良指数は \(0.72287648174\ldots\) となる．抽出する語の個々の位置を指定できる場合の最良指数は \(0.72287665762\) と \(0.72287665764\) の間にある．この二つの値を区別して，極限法則からのずれも調べた．

幾何学的な復元については，単点集合を中心とする閉球の像の公式を境界の半径まで拡張した．印の補集合を復元するには，空集合を加えた二因子の積で距離行列の分布を比較すればよい．さらに，印の閉近傍と有限個の点を用いて，連鎖成分を使わずに証明を進められるようになった．この方法による日本語稿と英訳を当時の正本とした．（記録\hyperlink{record-481}{481}，\hyperlink{record-572}{572}，\hyperlink{record-583}{583}，\hyperlink{record-593}{593}，\hyperlink{record-597}{597}，\hyperlink{record-598}{598}，\hyperlink{record-599}{599}，\hyperlink{record-600}{600}，\hyperlink{record-601}{601}，\hyperlink{record-602}{602}）

\researchday{12月14日（月）}{別証明と研究記録の統合}

当時の正本を除く九稿のうち，最初の復元定理の英訳を日本語稿と照合し，重複していた応用を一箇所にまとめた．閉対応の極限と Poisson 標本による極限を続けて置き，両証明がどこまで共通かを示した．研究記録の番号を残し，反例で否定した予想と，有限範囲で計算した結果とを証明の記録から区別した．この日は本稿の編集について記した．

\researchday{12月15日（火）}{日付を確認できる記録なし}

この日の進捗を記した資料は，今回調べた範囲では見つからなかった．

\researchday{12月16日（水）}{点過程への一点の付加と二組の交換}

確率測度に質量 $\varepsilon$ の点を加えたとき，指数 $1/2$ の Sibuya 点過程の位置の法則の変化を調べた．変化を $\sqrt{\varepsilon}$ で割った極限には，もとの台と，その台に一点を加えた集合が現れる．一方，二つの集合のうち指定した部分に入る点だけを交換すれば，その部分と補集合が十分離れている場合に，積測度の不変性から確率の等式が得られる．後の改訂稿では，同じ分割の両側への制限が独立であることを，被覆情報量の比較と最大化測度の一意性から導いた．

一つの写像が保つ条件を増やすため，函数の最大値が一致する対の族を包含に関して極大にした．同じ日に，被覆情報量から全台確率測度を選ぶ方法を調べた．このときは半径について積分しており，後の証明で用いた可算個の半径での加重和とは選び方が異なる．（記録\hyperlink{record-603}{603}，\hyperlink{record-605}{605}，\hyperlink{record-608}{608}，\hyperlink{record-611}{611}，\hyperlink{record-615}{615}，\hyperlink{record-632}{632}）

\researchday{12月17日（木）}{一つの座標の指定と有限ネット}

どの冪空間の等長同型写像が対応させる印についても両側の質量が一致するように，基礎空間上の全台確率測度を選んだ．印への所属，距離の上界，函数の最大値について，いくつもの条件を一つの写像で同時に保つことを試みた．二値函数や有限距離空間で行った検算は，調べた範囲を各記録に残した．

一つの点の像に条件を付けるには，最初の座標と，有限ネットを作る残りの座標を分けるとよい．最初の座標だけの法則を替えたときに必要な同時確率を調べ，部分冪空間の対を保つ同相写像を選ぶ問題に用いた．また，有限集合上で最大化測度がどのように積に分かれるかを調べるため，非負行列の列の重みを動かす変分問題を考えた．（記録\hyperlink{record-633}{633}，\hyperlink{record-645}{645}，\hyperlink{record-665}{665}，\hyperlink{record-670}{670}，\hyperlink{record-680}{680}，\hyperlink{record-687}{687}，\hyperlink{record-691}{691}，\hyperlink{record-694}{694}，\hyperlink{record-708}{708}，\hyperlink{record-721}{721}）

\researchday{12月18日（金）}{開球の閉包の分離数と回避確率}

各半径をそれより小さい半径で下から近似し，距離の比較に零に収束する誤差を許して，閉対応の極限を取った．両射影の全射性を示すために，開球の閉包に入る分離集合の濃度を比較した．比較の半径と分離の尺度を全ての候補点に共通に選ぶと，分離数が最小の点で矛盾を得る．

この日の後の稿では，開閉集合と補集合への制限の独立性を用いた．開集合の和集合を第零座標が避ける確率の計算をさらに改めた．有限個の開集合の共通部分に含まれる確率を，添字の個数の偶奇に従って掛け，または割ればよい．この計算を第\ref{sec:avoidance}節に記した．（記録\hyperlink{record-726}{726}，\hyperlink{record-729}{729}，\hyperlink{record-735}{735}，\hyperlink{record-740}{740}，\hyperlink{record-743}{743}，\hyperlink{record-744}{744}，\hyperlink{record-745}{745}，\hyperlink{record-746}{746}，\hyperlink{record-747}{747}，\hyperlink{record-748}{748}）

\researchday{12月19日（土）}{条件付ける前と後の積測度}

回避条件を課す前の積測度は，初めに与えた同相写像の延長の積写像で対応する．一方，第零座標の法則を回避条件で条件付けた後には，指定した条件の真偽の組の分布を比較する．この順序を改訂稿の序論に補った．また，両側で開集合の対を有限個選ぶとき，一つの対の両方の包含に同じ添字を使うことを明記した．（関連記録\hyperlink{record-745}{745}，\hyperlink{record-748}{748}）

\researchday{12月20日（日）}{半径の範囲と極限で保つ印}

改訂稿で，各半径を下から近似する条件を全ての $r\in L$ に課し，減少列の条件を全ての $n\ge0$ に課すことを明示した．また，開近傍の定義，二つの極大性の使い分け，閉包を取った後の距離の評価を補った．順像と写像の値を区別し，開閉集合に制限した二つの冪空間にどの距離を入れるかも明記した．

本稿では，この証明で選んだ閉対応の極限を一つ固定し，印に属する点を第一座標に固定して第二座標の極限を調べた．これにより，同じ等長同型写像が全ての印を保つことも分かる．この最後の議論を第\ref{sec:radii-proof}節に加えた．（関連記録\hyperlink{record-725}{725}，\hyperlink{record-727}{727}，\hyperlink{record-740}{740}，\hyperlink{record-747}{747}）
\section{研究記録の索引}\label{sec:records}
番号は研究記録の通し番号である．例えば，前節の「記録\hyperlink{record-84}{84}」は，集合の包含が保存されるという予想に反例が見つかったことを示す．各項の題名は調べた主張を表している．本文に合わせて用語を改めた箇所がある．「証」は証明の記録があるもの，「計」は記載された有限の範囲で計算したもの，「否」は反例で否定したものを表す．「証」は著者による確認や独立査読の終了を意味しない．「否」の二項は肯定形のまま題名を残した．同じ問題を仮定や結論を変えて調べた場合には番号を分けた．

記録748件のうち，証明の記録があるものは721件，有限範囲の計算は25件，反例で否定したものは2件である．定理の番号と記録の番号は別である．原記録内での論文の節番号は，その記録を作成したときの版による．
\begingroup\small\raggedright

\Needspace{4\baselineskip}\subsection*{最初の十分条件と局所的な逆評価}\leavevmode\par\nobreak
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-1}{1}\hfill 証\enspace}各尺度での連鎖成分の切断冪空間の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-2}{2}\hfill 証\enspace}零次元等長斉次無限コンパクト空間の単点復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-3}{3}\hfill 証\enspace}局所被覆情報量による連結コンパクト空間の単点復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-4}{4}\hfill 証\enspace}完全零次元コンパクト空間と連結成分の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-5}{5}\hfill 証\enspace}有限空間の正則閾値および木閾値\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-6}{6}\hfill 証\enspace}直径対・局所区間・接空間からの単点復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-7}{7}\hfill 計\enspace}小さい有限空間での全数検査\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-8}{8}\hfill 証\enspace}固有性、閉像と稠密な単元ファイバー\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-9}{9}\hfill 計\enspace}最大情報量と木に沿う距離分布の限界\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-10}{10}\hfill 証\enspace}完全零次元空間での二尺度の逆評価\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-11}{11}\hfill 証\enspace}有限の単元ファイバーにおける局所GH等長性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-12}{12}\hfill 証\enspace}直径二以下の閾値グラフ\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-13}{13}\hfill 証\enspace}有限長連続体およびコンパクトなダブリング実木\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-14}{14}\hfill 証\enspace}単点アンカーの距離座標による有限の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-15}{15}\hfill 証\enspace}各ブロックが二点以下の有限復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-16}{16}\hfill 証\enspace}二成分支持の被覆条件と二重コピーの単点復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-17}{17}\hfill 証\enspace}ノルム球の非分解性とノルム接空間からの復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-18}{18}\hfill 証\enspace}コンパクト実木・一意測地空間・非分岐測地空間\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-19}{19}\hfill 証\enspace}点数を固定したときの一様な逆Lipschitz評価\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-20}{20}\hfill 証\enspace}固定した点数で必要な距離値の数\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-21}{21}\hfill 証\enspace}CAT(0) 空間のGH逆Lipschitz評価\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-22}{22}\hfill 証\enspace}階層化された有限直方体の最大積非分解性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-23}{23}\hfill 証\enspace}成分間距離が一様な有限和\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-24}{24}\hfill 計\enspace}小規模有限空間の印の適合性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-25}{25}\hfill 証\enspace}孤立点が一つの零次元コンパクト空間\par
\Needspace{4\baselineskip}\subsection*{連鎖商，有限空間と距離の復元}\leavevmode\par\nobreak
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-26}{26}\hfill 証\enspace}零次元の単射性と有限の単射性の同値\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-27}{27}\hfill 証\enspace}孤立点が二つの零次元コンパクト空間\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-28}{28}\hfill 証\enspace}有限次元ノルム球のコンパクト可算最大積\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-29}{29}\hfill 証\enspace}支持に付いた非自明な最大積因子の配置\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-30}{30}\hfill 証\enspace}連結な空間と任意のコンパクト零次元空間の積\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-31}{31}\hfill 証\enspace}局所閉球が中心対称なコンパクト凸集合\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-32}{32}\hfill 計\enspace}五点以下の商に付いた因子の配置\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-33}{33}\hfill 証\enspace}任意の距離を持つ八点までの印の適合性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-34}{34}\hfill 計\enspace}任意の距離を持つ九点までの印の適合性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-35}{35}\hfill 証\enspace}純粋支持だけからの一般の貼り合わせへの反例\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-36}{36}\hfill 証\enspace}成分間の閾値被覆による全支持の包含復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-37}{37}\hfill 計\enspace}任意の距離を持つ十点までの印の適合性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-38}{38}\hfill 証\enspace}コンパクト実木と非分岐測地空間の最大積\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-39}{39}\hfill 証\enspace}稠密な孤立点とその半径・偏心度\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-40}{40}\hfill 証\enspace}正則な直径グラフの外層による印付き・重み付き復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-41}{41}\hfill 証\enspace}直径の相手が一意な点の単点認識\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-42}{42}\hfill 証\enspace}一意な直径相手の近傍によるGH逆評価\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-43}{43}\hfill 計\enspace}六点三距離の商における支持上の非負重み\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-44}{44}\hfill 証\enspace}二距離超距離空間における最大レート・ひずみ曲線の完全性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-45}{45}\hfill 証\enspace}有理独立な超距離階層と最大レート・ひずみ曲線\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-46}{46}\hfill 証\enspace}超距離階層の最小距離と最大二距離\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-47}{47}\hfill 証\enspace}初めの二距離の従属を許す超距離階層\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-48}{48}\hfill 証\enspace}等距離の直径子を持つ整数比超距離空間\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-49}{49}\hfill 証\enspace}三距離超距離空間そのものの最大曲線の一致例\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-50}{50}\hfill 証\enspace}冪空間の最大曲線による超距離階層の分岐数\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-51}{51}\hfill 計\enspace}三距離超距離空間の冪空間曲線の有限検査\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-52}{52}\hfill 証\enspace}超距離冪空間の曲線の低次係数の一致例\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-53}{53}\hfill 証\enspace}一点の零重みを持つ連鎖分離有限商\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-54}{54}\hfill 計\enspace}高々三点のブロックの同時復元\par
\Needspace{4\baselineskip}\subsection*{有限計算と開閉分割}\leavevmode\par\nobreak
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-55}{55}\hfill 計\enspace}任意の距離を持つ十一点までの印の適合性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-56}{56}\hfill 証\enspace}実直線のコンパクト部分集合に対する一様なGH逆評価\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-57}{57}\hfill 証\enspace}球面全体を含むユークリッドコンパクト集合のGH逆評価\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-58}{58}\hfill 証\enspace}定幅凸体の境界を含むコンパクト集合のGH逆評価\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-59}{59}\hfill 証\enspace}全ての有限距離空間での印の適合性と単射性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-60}{60}\hfill 証\enspace}コンパクト零次元距離空間の印の適合性と単射性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-61}{61}\hfill 証\enspace}レート・ひずみの被覆情報量によるコンパクト開閉分割の貼り合わせ\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-62}{62}\hfill 証\enspace}切断冪空間の最大積非分解性による有限個の連結成分の認識\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-63}{63}\hfill 証\enspace}任意の有限商の支持和と印、および最大積因子の配置\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-64}{64}\hfill 証\enspace}一定の成分間距離表を持つコンパクト空間の印付き復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-65}{65}\hfill 証\enspace}連鎖成分の径と個数によるGH逆評価\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-66}{66}\hfill 証\enspace}閉閾値グラフが有限開閉な閉近傍類を持つ場合\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-67}{67}\hfill 証\enspace}二つの連鎖成分の印付き復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-68}{68}\hfill 証\enspace}コンパクト閾値グラフの支配集合族と閉近傍類の認識\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-69}{69}\hfill 証\enspace}孤立点のない空間の閉近傍写像の保存\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-70}{70}\hfill 証\enspace}任意のコンパクト空間の連鎖商に付いた印付き切断因子の配置\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-71}{71}\hfill 証\enspace}有限と零次元の距離順序による印付き復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-72}{72}\hfill 証\enspace}有限点数の三次式による一様なGH逆評価\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-73}{73}\hfill 証\enspace}稠密な零次元開閉近傍とその閉包の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-74}{74}\hfill 証\enspace}冪空間の閉球の共通部分における和の保存\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-75}{75}\hfill 証\enspace}任意のコンパクト凸集合とコンパクト超凸空間の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-76}{76}\hfill 証\enspace}真正な印の内部の有限印と共通単点\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-77}{77}\hfill 証\enspace}冪空間の閉球とその全支持の零ひずみ被覆容量の比\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-78}{78}\hfill 証\enspace}無限コンパクト等長斉次空間の単点と濃度の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-79}{79}\hfill 証\enspace}等長斉次因子の冪空間と支持混合積の非一致\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-80}{80}\hfill 証\enspace}一点の連結成分の閉包とその印付き復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-81}{81}\hfill 証\enspace}一点連結成分を持たない場合の局所接空間による復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-82}{82}\hfill 証\enspace}開な等長斉次連結成分の個数を制限しない復元\par
\Needspace{4\baselineskip}\subsection*{集合の包含と最大積の分解}\leavevmode\par\nobreak
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-83}{83}\hfill 証\enspace}純粋な印の内側への半径操作\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-84}{84}\hfill 否\enspace}孤立点のない場合の任意の集合包含の保存\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-85}{85}\hfill 証\enspace}等長斉次空間の被覆容量を用いたGH逆評価\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-86}{86}\hfill 証\enspace}拡張内在距離とHausdorff化および単点保存の移送\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-87}{87}\hfill 証\enspace}閉球内の測地線を持つ空間の距離の順序からの復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-88}{88}\hfill 証\enspace}一様な直径を持つ等長斉次有限長成分の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-89}{89}\hfill 証\enspace}片側が有限のときの点数二次式によるGH逆評価\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-90}{90}\hfill 証\enspace}交互の高さを持つ超距離木の任意の深さでの割当て判定\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-91}{91}\hfill 証\enspace}有界次数の周波数条件と有限サンプルによる曲線復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-92}{92}\hfill 証\enspace}任意のコンパクト基礎での距離順序から等長問題への帰着\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-93}{93}\hfill 証\enspace}無限コンパクト基礎の冪空間と最大積の排除\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-94}{94}\hfill 証\enspace}孤立点のない任意のコンパクト基礎で単点集合を保存\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-95}{95}\hfill 計\enspace}四距離の超距離冪空間の最大レート・ひずみ曲線の有限照合\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-96}{96}\hfill 証\enspace}一つの非自明成分と孤立点への連続距離プロファイル\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-97}{97}\hfill 証\enspace}一つの非自明成分と超距離をなす有限孤立点からの復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-98}{98}\hfill 証\enspace}孤立点一個の任意のコンパクト空間と有限孤立支持の逆算\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-99}{99}\hfill 証\enspace}有限孤立点の距離で切断した非孤立部分の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-100}{100}\hfill 証\enspace}非孤立成分に加わって交換される孤立点の定数距離\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-101}{101}\hfill 証\enspace}コンパクトな可算最大積に対する冪空間の分解排除\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-102}{102}\hfill 証\enspace}一つの非孤立連鎖成分と任意有限個の孤立点の印付き復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-103}{103}\hfill 証\enspace}道直径二の閉閾値での切断因子の印付き貼り合わせ\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-104}{104}\hfill 証\enspace}連結成分の冪空間像と非拡大全射\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-105}{105}\hfill 証\enspace}一つの連結成分に対する交換可能な孤立支持の制約\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-106}{106}\hfill 証\enspace}一連続成分への全距離が成分直径以下の場合の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-107}{107}\hfill 証\enspace}コンパクト超距離の最大曲線の実解析接続と上位分岐\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-108}{108}\hfill 証\enspace}最大曲線からのコンパクト超距離の距離値の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-109}{109}\hfill 証\enspace}孤立点のない区間の分離和の冪空間での最大曲線の衝突\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-110}{110}\hfill 証\enspace}各高さで分岐が同じコンパクト超距離基礎の最大曲線による復元\par
\Needspace{4\baselineskip}\subsection*{距離比とレート・ひずみ函数}\leavevmode\par\nobreak
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-111}{111}\hfill 証\enspace}片側が等距離の場合の最良一様GH逆評価\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-112}{112}\hfill 証\enspace}距離値の種類数での片側GH逆評価\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-113}{113}\hfill 証\enspace}全孤立点と各非孤立点の真正印からの復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-114}{114}\hfill 証\enspace}孤立点への距離が点付き切断因子型で一定の場合\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-115}{115}\hfill 証\enspace}コンパクト超距離冪空間の正指数係数だけの衝突\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-116}{116}\hfill 計\enspace}高々六点で二つの二距離表の同時冪空間照合\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-117}{117}\hfill 計\enspace}五、六距離の超距離冪空間の最大曲線の全数照合\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-118}{118}\hfill 証\enspace}閉区間冪空間の有限最大積の全等長写像\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-119}{119}\hfill 証\enspace}有限個の区間成分と有限個の孤立点からの印付き復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-120}{120}\hfill 証\enspace}有限距離グラフ冪空間の有限最大積の全等長写像\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-121}{121}\hfill 証\enspace}円周を除く有限距離グラフ成分と孤立点の印付き復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-122}{122}\hfill 証\enspace}有限孤立支持が単点に移る場合の切断型と全点距離\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-123}{123}\hfill 証\enspace}最大値型の孤立支持を持たない場合の印付き復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-124}{124}\hfill 証\enspace}有限孤立点が非孤立部分から十分離れた場合の印付き復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-125}{125}\hfill 証\enspace}有限孤立点の真正印による距離表の固定\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-126}{126}\hfill 証\enspace}各孤立点が非孤立部分に最近点を持つ場合の印付き復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-127}{127}\hfill 証\enspace}リーマン多様体と距離グラフの混合最大積の冪空間因子の剛性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-128}{128}\hfill 証\enspace}有限等長群を持つ距離グラフとリーマン多様体成分の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-129}{129}\hfill 証\enspace}孤立点のない冪空間の有限最大積での共通単点組\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-130}{130}\hfill 証\enspace}付加してもよい孤立支持の内在的な認識\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-131}{131}\hfill 証\enspace}有限孤立点と混在する任意の非孤立部分の完全な距離の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-132}{132}\hfill 証\enspace}孤立点が高々四個のコンパクト空間の印付き復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-133}{133}\hfill 証\enspace}区間近傍が稠密なコンパクト実木冪空間の最大積の剛性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-134}{134}\hfill 証\enspace}支持別等長写像と小さい正規部分群による復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-135}{135}\hfill 証\enspace}区間近傍が稠密なコンパクト実木成分の貼り合わせ\par
\Needspace{4\baselineskip}\subsection*{超距離空間と一般の復元への帰着}\leavevmode\par\nobreak
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-136}{136}\hfill 計\enspace}七距離の超距離冪空間の最大曲線の有限照合\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-137}{137}\hfill 証\enspace}距離尺度が十分速く離れるコンパクト超距離空間の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-138}{138}\hfill 証\enspace}最大曲線写像の像に対する固有性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-139}{139}\hfill 証\enspace}超距離冪空間と基礎自身の最大曲線の一般点での復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-140}{140}\hfill 証\enspace}通常のGH空間での冪空間最大曲線の一般点での復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-141}{141}\hfill 証\enspace}一次独立な辺長の有限基礎の両端の辺の情報\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-142}{142}\hfill 計\enspace}一次独立な距離の高々五点の基礎の最大曲線による復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-143}{143}\hfill 証\enspace}任意のGH開集合内の最大曲線が一致するCantor族\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-144}{144}\hfill 計\enspace}三距離の超距離冪空間の最大曲線を二十五点まで照合\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-145}{145}\hfill 証\enspace}有限孤立点への横断距離を点ごとの尺度で同時に合わせる\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-146}{146}\hfill 証\enspace}深い交互高さの超距離冪空間での純粋支持への割当て障害\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-147}{147}\hfill 証\enspace}距離のべき乗の最大曲線族による任意のコンパクト超距離空間の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-148}{148}\hfill 証\enspace}基礎と冪空間で全径方向核と木の全距離が一致するCantor族\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-149}{149}\hfill 証\enspace}孤立点が高々五個のコンパクト基礎の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-150}{150}\hfill 証\enspace}点ごとの切断尺度の復元に真正印を同時に加える\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-151}{151}\hfill 証\enspace}孤立点が高々六個のコンパクト基礎の印付き復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-152}{152}\hfill 証\enspace}有限孤立部分が超距離をなす基礎の印付き復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-153}{153}\hfill 証\enspace}有限個の孤立点を持つ任意のコンパクト基礎の印付き復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-154}{154}\hfill 証\enspace}一点連結成分が稠密な印の近傍計数と基礎の貼り合わせ\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-155}{155}\hfill 証\enspace}非自明な連結成分が一個の全コンパクト基礎の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-156}{156}\hfill 証\enspace}開な非自明連結成分の像と固定孤立点の全距離\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-157}{157}\hfill 証\enspace}開な非自明連結成分が有限個のコンパクト基礎の印付き復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-158}{158}\hfill 証\enspace}開な非自明連結成分の和の印付き復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-159}{159}\hfill 証\enspace}全ての非自明連結成分が開であるコンパクト基礎の印付き復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-160}{160}\hfill 証\enspace}全冪空間と固定コンパクト集合を必ず含む部分冪空間の区別\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-161}{161}\hfill 証\enspace}任意の非自明連結成分の固定孤立支持と単点\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-162}{162}\hfill 証\enspace}任意の非自明連結成分での固定孤立支持の全点距離式\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-163}{163}\hfill 証\enspace}Hausdorff冪空間写像の一般の単射性と印付き復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-164}{164}\hfill 証\enspace}コンパクト基礎の距離弱順序と印の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-165}{165}\hfill 証\enspace}冪空間写像の像の強いZ集合性と一様多孔性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-166}{166}\hfill 証\enspace}GH空間と冪空間写像の像の直径を保つ標準形\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-167}{167}\hfill 証\enspace}印付き因子の分数被覆による反転\par
\Needspace{4\baselineskip}\subsection*{閉近傍と印を保つ対応}\leavevmode\par\nobreak
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-168}{168}\hfill 証\enspace}一つの開閾値の二重極による閉近傍の認識\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-169}{169}\hfill 証\enspace}冪等な印の消去による因子と付加支持の反転\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-170}{170}\hfill 証\enspace}球面へのレトラクションを用いるHilbert球面対の短い証明\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-171}{171}\hfill 証\enspace}一点連結成分の閉包から正に離れた部分での付加支持の有限回除去\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-172}{172}\hfill 証\enspace}冪空間上の道直径を使う閉近傍認識の共通条件\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-173}{173}\hfill 証\enspace}下から切った距離の復元と正距離の層\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-174}{174}\hfill 証\enspace}一点連結成分が稠密な場合に対応する連鎖成分の直径\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-175}{175}\hfill 証\enspace}有限入力の分数被覆とコンパクト入力の零ひずみ最大値の差\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-176}{176}\hfill 証\enspace}閉球の一点型・最大型による固定孤立支持の有限性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-177}{177}\hfill 証\enspace}共通近傍点を持つ閉球と部分冪空間\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-178}{178}\hfill 証\enspace}冪空間写像の像を避ける孔の最良半径比\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-179}{179}\hfill 証\enspace}冪空間の等長埋込みと基礎の等長埋込みの反例\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-180}{180}\hfill 証\enspace}切断等長埋込みでの支配集合族の認識\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-181}{181}\hfill 証\enspace}開連鎖成分を保った外側の付加支持の除去\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-182}{182}\hfill 証\enspace}コンパクトな閉直径ラベルによる零ひずみの上限\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-183}{183}\hfill 証\enspace}支配集合との閉球の比較による閉近傍\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-184}{184}\hfill 証\enspace}孤立点の閉包と非孤立点の付加可能支持\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-185}{185}\hfill 証\enspace}非空部分和の平均による最大積基礎の連結性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-186}{186}\hfill 証\enspace}零ひずみの情報量と分数開被覆\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-187}{187}\hfill 証\enspace}開連鎖成分の切断因子の直接反転\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-188}{188}\hfill 証\enspace}付加支持を印付き型の多重集合から除く式\par
\Needspace{4\baselineskip}\subsection*{冪空間作用素の像と局所的な距離比}\leavevmode\par\nobreak
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-189}{189}\hfill 証\enspace}等長埋込みの順序による部分積の反転と成分の全積\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-190}{190}\hfill 証\enspace}有限個のコンパクトな印を持つ冪空間写像\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-191}{191}\hfill 証\enspace}有限基礎からの印付きGH距離を保存する鋭い閾値\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-192}{192}\hfill 証\enspace}距離の収縮比の上限のGH開集合への局在\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-193}{193}\hfill 証\enspace}反復冪空間像までの距離\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-194}{194}\hfill 証\enspace}独立に選んだ部分積の分布からの因子の識別\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-195}{195}\hfill 証\enspace}全台の Charatonik–Insall 測度を移せない冪空間等長写像\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-196}{196}\hfill 証\enspace}大きな尺度で単点と閉球を共有する部分とその有限な補集合\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-197}{197}\hfill 証\enspace}支配集合からの閉近傍の復元に必要な条件\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-198}{198}\hfill 証\enspace}固定集合をもつ長方形にも適用できる縮小\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-199}{199}\hfill 証\enspace}点対の雲の極限における零歪みと交差の保存\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-200}{200}\hfill 証\enspace}必須集合の排除による固定孤立点の有限性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-201}{201}\hfill 証\enspace}反復像までの距離の有限段評価と最良係数\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-202}{202}\hfill 証\enspace}一つの印を持つ二点空間からの全距離の保存\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-203}{203}\hfill 証\enspace}二つの印を持つ二点空間での鋭い収縮\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-204}{204}\hfill 証\enspace}雲の法則の台と確率測度空間の埋込み\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-205}{205}\hfill 証\enspace}閉球の最大型の個数と必須な孤立点\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-206}{206}\hfill 証\enspace}非自明な冪空間の有限最大積に分解する唯一の有限基礎\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-207}{207}\hfill 証\enspace}印のない距離の収縮に必要な最小の基礎点数\par
\Needspace{4\baselineskip}\subsection*{Poisson 標本と閉集合との交差}\leavevmode\par\nobreak
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-208}{208}\hfill 証\enspace}Poisson標本の台の法則の一次Wasserstein距離\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-209}{209}\hfill 計\enspace}三点等距離空間からの収縮に必要な比較先の最小点数\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-210}{210}\hfill 証\enspace}二つの雲の法則の小球確率による点数と基礎測度の判定\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-211}{211}\hfill 証\enspace}等距離空間から全ての有限反復像と直径スライスへの距離\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-212}{212}\hfill 証\enspace}閉対応から取る雲の歪みの極限による印付き距離\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-213}{213}\hfill 証\enspace}全不連結完全集合での点数と，無限濃度の非保存\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-214}{214}\hfill 証\enspace}閉グラフの支配集合族と二つの異なる関係による近傍復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-215}{215}\hfill 計\enspace}一方向の被覆の十点までの保存\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-216}{216}\hfill 証\enspace}局所有限連結グラフでの全ての閉近傍類の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-217}{217}\hfill 証\enspace}局所有限グラフの有限成分での復元と無限成分での反例\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-218}{218}\hfill 証\enspace}二強度の雲による基礎測度の復元と点数保存の最良範囲\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-219}{219}\hfill 証\enspace}孤立点を単点集合の像に加えられる条件\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-220}{220}\hfill 証\enspace}一つの雲の法則による基礎からの誘導の判定\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-221}{221}\hfill 証\enspace}三角形と長さ二の道の条件による一方向の被覆の保存\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-222}{222}\hfill 証\enspace}基礎測度の線分上で雲を運べる混合比\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-223}{223}\hfill 証\enspace}高強度の雲で見た閉近傍の測度\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-224}{224}\hfill 証\enspace}持ち上げた閉関係からの基礎の閉関係の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-225}{225}\hfill 証\enspace}各GH開集合における距離比の区間の実現\par
\Needspace{4\baselineskip}\subsection*{点集合の軟化，閉球のエネルギーと輸送計画}\leavevmode\par\nobreak
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-226}{226}\hfill 証\enspace}実数値関数の最小誤差の局所化\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-227}{227}\hfill 証\enspace}冪空間のパッキング数の最小化による極値の選択\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-228}{228}\hfill 証\enspace}二球の重なりの分数パッキング数による近傍の包含判定\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-229}{229}\hfill 証\enspace}連鎖成分の交差数の最小化による一般の印付き復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-230}{230}\hfill 証\enspace}印付き最小歪みの罰則表示と最小化関数の同定\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-231}{231}\hfill 証\enspace}印を保つ閉対応の中での非孤立点の条件\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-232}{232}\hfill 証\enspace}距離のエネルギーによる単点中心の閉球の識別\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-233}{233}\hfill 証\enspace}距離関数の差と下限による印付き復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-234}{234}\hfill 証\enspace}時刻ごとの全台測度から最短距離と全単点集合を復元する公式\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-235}{235}\hfill 証\enspace}二集合の最短距離のずれによる印付き閉対応の歪み評価\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-236}{236}\hfill 証\enspace}行き先を確率測度とする輸送計画の最小費用\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-237}{237}\hfill 証\enspace}枚挙的確率測度流の輸送計画と印を保つ等長同型写像\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-238}{238}\hfill 証\enspace}同時刻の二つの閉球の測度によるグラフと一様距離の復元\par
\Needspace{4\baselineskip}\subsection*{測度流と有限距離行列}\leavevmode\par\nobreak
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-239}{239}\hfill 証\enspace}冪空間の等長写像のグラフから作る長方形の和集合\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-240}{240}\hfill 証\enspace}印付き有限距離行列の片方向近似とグラフ上の最小誤差\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-241}{241}\hfill 証\enspace}順に並べた点の距離誤差と実直線のコンパクト部分集合の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-242}{242}\hfill 証\enspace}被覆情報量による測度の持ち上げと部分冪空間の等長同型による移送\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-243}{243}\hfill 証\enspace}二点基礎の確率区間に対する冪空間の巡回置換の障害\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-244}{244}\hfill 証\enspace}部分集合の平均の多重集合の反転と有限距離空間の測度の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-245}{245}\hfill 証\enspace}冪空間の等長自己同型群で動かした持ち上げの極限と印を保つ等長同型\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-246}{246}\hfill 証\enspace}冪空間上の確率測度の一つの法則から全ての標本距離行列を復元する\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-247}{247}\hfill 証\enspace}距離の縮みを測る輸送費用と二つの全台測度の法則の一致\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-248}{248}\hfill 証\enspace}最小正距離の歩幅で結ばれる有限空間の閉球による復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-249}{249}\hfill 証\enspace}印への所属と部分集合の対の個数による距離の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-250}{250}\hfill 証\enspace}部分冪空間で条件付けることと被覆情報量を最大にすることの不一致\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-251}{251}\hfill 証\enspace}両周辺を固定した輸送計画の法則の等長同型写像への集中\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-252}{252}\hfill 証\enspace}一つの等長同型写像のグラフへ弱収束する全台輸送計画\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-253}{253}\hfill 証\enspace}独立な二標本による互いに一意な最遠点対の識別\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-254}{254}\hfill 証\enspace}最遠点対の端点への距離と閉じた部分冪空間の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-255}{255}\hfill 証\enspace}直径だけ離れた孤立点の出現確率による消去\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-256}{256}\hfill 証\enspace}共通の冪空間上の法則から得る全台輸送計画の収束率\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-257}{257}\hfill 証\enspace}共通の等長変換の下での確率試験と測度の法則の一致\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-258}{258}\hfill 証\enspace}枚挙的確率測度流から求まる最小球の中心\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-259}{259}\hfill 証\enspace}冪空間の球からの多尺度標本と局所標本の逆算\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-260}{260}\hfill 証\enspace}印付き有限標本とコンパクト超距離空間の同時復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-261}{261}\hfill 証\enspace}孤立点のない超距離空間での直径の認識\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-262}{262}\hfill 証\enspace}歩幅の擬超距離と印までの距離による復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-263}{263}\hfill 証\enspace}重なる閉球を同時に打つ確率と直線三点の障害\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-264}{264}\hfill 証\enspace}単点像の双方向の平均直径と対応のひずみ\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-265}{265}\hfill 証\enspace}枚挙的確率測度流の片側の平均直径と全射性\par
\Needspace{4\baselineskip}\subsection*{標本のモーメントと部分積}\leavevmode\par\nobreak
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-266}{266}\hfill 証\enspace}冪空間の部分積のモーメントから局所量の和を取る公式\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-267}{267}\hfill 証\enspace}有限標本の配置数を用いる一般の印付き復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-268}{268}\hfill 証\enspace}有限標本の冪空間の等長埋め込みからの非縮小配置の反例\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-269}{269}\hfill 証\enspace}通常の閉球による極小印の分類と単点集合族までの距離\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-270}{270}\hfill 証\enspace}重なりを許す全二点印上の同時復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-271}{271}\hfill 証\enspace}各半径の球の点数が中心によらない有限空間の直接復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-272}{272}\hfill 証\enspace}閉球内の混合標本と各ラベル内標本の限界\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-273}{273}\hfill 証\enspace}無作為に補助点を加えた点標本の同時分布\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-274}{274}\hfill 証\enspace}一定距離以上孤立する点を除いた切断冪空間の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-275}{275}\hfill 証\enspace}二つまでの周囲の孤立点を含む各有限印の同時復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-276}{276}\hfill 証\enspace}有限印の稠密性と一点を残す集合族の保存の障害\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-277}{277}\hfill 証\enspace}回転を伴う冪空間等長変換による点集中流の輸送費\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-278}{278}\hfill 証\enspace}有限な印の差の一様標本がもつ距離の同時分布\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-279}{279}\hfill 証\enspace}有限な差から得た距離関数による印付き復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-280}{280}\hfill 証\enspace}全台の集合標本による小さい差の同時復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-281}{281}\hfill 証\enspace}正の間隔をもつ印の差の切断冪空間と制限した印\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-282}{282}\hfill 証\enspace}共通の無作為な付加による Wasserstein 距離の表示\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-283}{283}\hfill 証\enspace}全ての印の差からの距離が点を区別しない円周の例\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-284}{284}\hfill 証\enspace}交互の集合標本が孤立点または対応単点に達する確率\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-285}{285}\hfill 証\enspace}有限過程の再帰点が定める距離の行\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-286}{286}\hfill 証\enspace}独立な二つの集合標本による三つの残りの点の同時復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-287}{287}\hfill 証\enspace}一定の距離にある印の除去と切断距離の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-288}{288}\hfill 証\enspace}塩谷の復元補題への印付き有限距離行列の帰着\par
\Needspace{4\baselineskip}\subsection*{切断と同時輸送}\leavevmode\par\nobreak
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-289}{289}\hfill 証\enspace}単点像の半径で切断した空間の分離された印\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-290}{290}\hfill 証\enspace}空集合を含む最大積からの印付き距離行列の消去\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-291}{291}\hfill 証\enspace}一空間内の連鎖分解を用いない一般の印付き復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-292}{292}\hfill 証\enspace}遠い集合標本の個数による有限基礎の単点識別\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-293}{293}\hfill 証\enspace}離れた一点を記録した有限標本の全距離の同時分布\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-294}{294}\hfill 証\enspace}有限な印の和をまたぐ距離の点別の切断値\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-295}{295}\hfill 証\enspace}独立な二標本による点対の比較と稠密な印からの延長\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-296}{296}\hfill 証\enspace}離れた一点と独立な三標本による無限コンパクト基礎の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-297}{297}\hfill 証\enspace}実数値距離関数の振幅による単点識別\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-298}{298}\hfill 証\enspace}印付き独立標本の実現確率の指数率と最大質量\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-299}{299}\hfill 証\enspace}平均の縮みと全ての印に共通な配置\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-300}{300}\hfill 証\enspace}任意の固定次数まで整合する雲内標本の限界\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-301}{301}\hfill 証\enspace}指定した中間の印と同時輸送の周辺\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-302}{302}\hfill 証\enspace}単調関数で変形したコンパクト測地距離の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-303}{303}\hfill 証\enspace}外部点の距離劣位集合と切断円周の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-304}{304}\hfill 証\enspace}部分冪空間の等長埋め込みと一方向の縮み\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-305}{305}\hfill 証\enspace}単点像からの往復と閉球への包含\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-306}{306}\hfill 証\enspace}局所的な確率測度と単点像の直径\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-307}{307}\hfill 証\enspace}局所的な重心で識別した非孤立点と可算個の孤立点\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-308}{308}\hfill 証\enspace}両方向の集合標本による最小の印と配置の一様近似\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-309}{309}\hfill 証\enspace}最小の印の間の最大距離と中心を共通にする制約\par
\Needspace{4\baselineskip}\subsection*{有限配置と極大値への帰着}\leavevmode\par\nobreak
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-310}{310}\hfill 証\enspace}三点の全ての非空部分集合の一方向の等長埋め込み\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-311}{311}\hfill 証\enspace}任意のコンパクト因子とカントール集合の積での単点保存\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-312}{312}\hfill 証\enspace}三層の中央における距離の誤差と印付き復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-313}{313}\hfill 証\enspace}全選択列に共通する時刻と極限法則の台\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-314}{314}\hfill 証\enspace}極限標本による球面と有限個の距離の同時実現\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-315}{315}\hfill 証\enspace}二層の最近点による包含の復元と混合標本\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-316}{316}\hfill 証\enspace}三層の有限標本で決まる最遠点の個数\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-317}{317}\hfill 証\enspace}任意のコンパクト基礎で集合標本に共通する無作為時刻\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-318}{318}\hfill 証\enspace}全ての印の全体集合の像と非孤立点の被覆\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-319}{319}\hfill 証\enspace}孤立点を除いた二つの標本が一歩で合一する例\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-320}{320}\hfill 証\enspace}最小の印における単点像の直径の一致\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-321}{321}\hfill 証\enspace}三辺の長さが相異なる標本の単点像内での選択\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-322}{322}\hfill 証\enspace}二つの直径が等しい場合の球との交わりの反復\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-323}{323}\hfill 証\enspace}一般の三点の印付き同時選択\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-324}{324}\hfill 証\enspace}初期の全距離を保つ有限集合の定常標本\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-325}{325}\hfill 証\enspace}正の単点像の直径が点を区別する場合の全印の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-326}{326}\hfill 証\enspace}二つの大きい単点像および四つの単点像の選択障害\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-327}{327}\hfill 証\enspace}基準点の有限部分集合からの一点拡張\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-328}{328}\hfill 証\enspace}等しい正の単点像直径の標本への十分条件\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-329}{329}\hfill 証\enspace}一つの閉球と二進列を用いる正三角形の同時選択\par
\Needspace{4\baselineskip}\subsection*{印の除去と閉球の確率}\leavevmode\par\nobreak
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-330}{330}\hfill 証\enspace}有限な印の和集合の閉包での正三角形\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-331}{331}\hfill 証\enspace}高い直径の無限の選択列がない場合の行き先\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-332}{332}\hfill 証\enspace}四つの単点像から六辺を同時に保つ選択\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-333}{333}\hfill 証\enspace}正の直径を一つ固定した独立標本による必要十分条件\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-334}{334}\hfill 証\enspace}有限な印の和集合の非復元抽出\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-335}{335}\hfill 証\enspace}同じ直径の点を印の中で識別できる場合の全空間の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-336}{336}\hfill 証\enspace}分離距離と全印までの距離差がともに不足する四点\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-337}{337}\hfill 証\enspace}小さい直径の点が対応するときの任意個の独立採用\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-338}{338}\hfill 証\enspace}三つの短辺・長辺の割当てを全印と合わせる有限補題\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-339}{339}\hfill 証\enspace}正の単点像直径の重複度三以下における全印の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-340}{340}\hfill 証\enspace}任意の重複度での切断した部分冪空間の和の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-341}{341}\hfill 証\enspace}劣位集合の標本確率の包除と全冪空間の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-342}{342}\hfill 証\enspace}同じ正の直径を取る全点の冪空間と印の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-343}{343}\hfill 証\enspace}孤立した二標本の交換による定数値の処理\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-344}{344}\hfill 証\enspace}確率の包除と一尺度の分離数による一般の印付き復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-345}{345}\hfill 証\enspace}有限な印で同時近似できる一般基礎と独立なコイン\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-346}{346}\hfill 証\enspace}有限印の距離判定と所属の等しい点の交換\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-347}{347}\hfill 証\enspace}重なる印からの点標本の切断距離行列\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-348}{348}\hfill 証\enspace}劣位集合に含まれる真の印からの基礎復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-349}{349}\hfill 証\enspace}空間の直径を実現する単点像に限った確率的な必要十分条件\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-350}{350}\hfill 証\enspace}有限個の印の被覆による最大値集合の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-351}{351}\hfill 証\enspace}冪空間の閉球上の確率と孤立点\par
\Needspace{4\baselineskip}\subsection*{Haar 確率と基礎測度の復元}\leavevmode\par\nobreak
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-352}{352}\hfill 証\enspace}有限個の印を同時に覆う等長な有限ネット\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-353}{353}\hfill 証\enspace}反復を記録した冪空間上の法則の弱収束\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-354}{354}\hfill 証\enspace}基礎等長同型を先に選ばずに得る法則の一致\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-355}{355}\hfill 証\enspace}同じ群の元で移したhyperspatial liftの全時刻の法則\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-356}{356}\hfill 証\enspace}全ての基礎測度と時刻でのhyperspatial liftの対応\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-357}{357}\hfill 証\enspace}二進分数の質量からの点列の復元と法則の弱連続性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-358}{358}\hfill 証\enspace}基礎測度を動かした二段の法則の比較\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-359}{359}\hfill 証\enspace}順序を記録した一つの法則からの単点測度の軌道の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-360}{360}\hfill 証\enspace}全台性を仮定しない法則の一致による印付き復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-361}{361}\hfill 証\enspace}各単点と列全体の値集合による順序と反復の記録\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-362}{362}\hfill 証\enspace}同じコンパクト集合に入る確率の極限と Haar 積分による単点の判定\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-363}{363}\hfill 証\enspace}孤立した単点像の交換と有限な印から作る輸送計画の二点の距離誤差\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-364}{364}\hfill 証\enspace}稠密な有限印の上の小さい距離誤差から先に法則を比較する条件\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-365}{365}\hfill 証\enspace}有限配置の連結成分への分割と閉球の分離点数の比較\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-366}{366}\hfill 証\enspace}軌道の法則を復元する写像の一様連続性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-367}{367}\hfill 証\enspace}二つの指定測度に対する最小費用と法則による判定\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-368}{368}\hfill 証\enspace}各座標に同じ質量を置く法則による復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-369}{369}\hfill 証\enspace}直径の小さいコンパクト集合を値に取る等長埋め込み\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-370}{370}\hfill 証\enspace}単点集合を含む成分の有限軌道と Haar 積分の下界\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-371}{371}\hfill 証\enspace}集合内の自然な測度による不変測度の両平均の直接比較\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-372}{372}\hfill 証\enspace}全ての指定に属する孤立点を持つ共通因子の消去\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-373}{373}\hfill 証\enspace}単点測度の軌道間距離と基礎測度の等長同型による最小距離\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-374}{374}\hfill 証\enspace}有限空間の一時刻の判定と集合上の実数値函数の保存の同値性\par
\Needspace{4\baselineskip}\subsection*{一時刻の問題と選択の条件}\leavevmode\par\nobreak
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-375}{375}\hfill 証\enspace}有限等距離空間での任意の正の一時刻による判定\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-376}{376}\hfill 否\enspace}一つの正の時刻でのhyperspatial liftによる復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-377}{377}\hfill 証\enspace}切断した有限空間における閉球の指定と成分の対応\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-378}{378}\hfill 証\enspace}付加した孤立点を識別せずに実数値函数の列を復元できる条件\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-379}{379}\hfill 証\enspace}固定した任意の有限空間で開稠密な選択に対する一時刻の判定\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-380}{380}\hfill 証\enspace}正距離が二種類の場合に全ての選択で一時刻判定が十分な条件\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-381}{381}\hfill 証\enspace}可算個の有限空間で一時刻判定を同時に満たす自然な連続選択\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-382}{382}\hfill 証\enspace}三点の等距離成分と四孤立点の一時刻判定\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-383}{383}\hfill 証\enspace}連結基礎の冪空間の有限最大積における単点の組と分離点数\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-384}{384}\hfill 証\enspace}元の全距離を保つ冪空間成分の交換による単点集合族の同時配置\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-385}{385}\hfill 証\enspace}Haar 測度で動かした単点集合族までの距離の有限次元分布\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-386}{386}\hfill 証\enspace}Haar 積分の多重積分による表示と部分集合を用いた下界\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-387}{387}\hfill 証\enspace}時刻列に沿う Haar 積分の指数率が一となる必要十分条件\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-388}{388}\hfill 証\enspace}Haar 積分で発散時刻列により実現する極限値の全体\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-389}{389}\hfill 証\enspace}一集積点の超距離空間における Haar 積分と共通の発散時刻列の不存在\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-390}{390}\hfill 証\enspace}固定したコンパクト距離空間の部分空間で指定する自然な確率の延長\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-391}{391}\hfill 証\enspace}二つの収束列での極限点の質量と費用の引き下げ\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-392}{392}\hfill 証\enspace}全単点集合を固定する等長対合での正の一時刻の反例\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-393}{393}\hfill 証\enspace}有限語と無限語を合わせた超距離空間の単点像の分布\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-394}{394}\hfill 証\enspace}荷重付きの独立な部分木による Haar 積分の極限\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-395}{395}\hfill 証\enspace}非原子的な部分があるときの Haar 積分の部分列極限と振動\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-396}{396}\hfill 証\enspace}定理5.9の choice map による重心の範囲\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-397}{397}\hfill 証\enspace}正の一時刻の反例を与える選択の稠密性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-398}{398}\hfill 証\enspace}全単点集合を固定する冪空間等長同型の場合の有限空間での復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-399}{399}\hfill 証\enspace}二進の有限超距離空間での情報量の誤差と輸送費用\par
\Needspace{4\baselineskip}\subsection*{有限空間での復元と近似}\leavevmode\par\nobreak
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-400}{400}\hfill 証\enspace}有限空間における一時刻の誤差の任意に速い減少と復元の不安定性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-401}{401}\hfill 証\enspace}全標本数と時刻での単点像の Haar 積分の定量評価\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-402}{402}\hfill 証\enspace}非孤立点上の単点近似の許容誤差による評価と収束速度\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-403}{403}\hfill 証\enspace}全ての印を使っても点別許容誤差の最小化だけでは捉えられない平均誤差\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-404}{404}\hfill 証\enspace}半分より大きく 1 より小さい通過確率が生じる位置の分類\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-405}{405}\hfill 証\enspace}全ての印を使うとき各点の最初に止まり得る段での通過確率\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-406}{406}\hfill 証\enspace}許容誤差を先に指定したときの有限空間の損失の最適な次数\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-407}{407}\hfill 証\enspace}有限超距離空間の等分配の標本を同時に比較する順序\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-408}{408}\hfill 証\enspace}有限超距離空間での枝ごとの等分配による一時刻判定\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-409}{409}\hfill 証\enspace}コンパクト超距離空間でのhyperspatial liftの点ごとの最大化条件\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-410}{410}\hfill 証\enspace}固定したコンパクト超距離空間での枝ごとの等分配による正の一時刻の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-411}{411}\hfill 証\enspace}閉じた等長型の族に指定した自然な全台確率の延長\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-412}{412}\hfill 証\enspace}枝ごとの等分配が一つの全域の選択で使える範囲と三点の障害\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-413}{413}\hfill 証\enspace}集合を拡げたときの単調性による下半連続函数の積分の有限集合近似\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-414}{414}\hfill 証\enspace}球の条件付き分布が一致する場合の各点での最大化条件\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-415}{415}\hfill 証\enspace}単点集合を保つ場合と一方の台に孤立点がない場合の超距離空間の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-416}{416}\hfill 証\enspace}コンパクト超距離空間の平均距離の最大点と包含による部分測度の単調性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-417}{417}\hfill 証\enspace}全超距離空間に共通の選択での孤立点を持たない台などの一時刻判定\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-418}{418}\hfill 証\enspace}点別の許容誤差の指定による損失の固定した入力での一様な上界\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-419}{419}\hfill 証\enspace}固定した一集積点の空間における点別許容誤差の損失のほぼ線形な増大\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-420}{420}\hfill 証\enspace}外の点の値が低いときの指定付き有限距離空間の標本の順序\par
\Needspace{4\baselineskip}\subsection*{単調な選択と超距離部分空間}\leavevmode\par\nobreak
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-421}{421}\hfill 証\enspace}包含に関して単調な選択による全ての有限距離空間での一時刻判定\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-422}{422}\hfill 証\enspace}孤立点の集積点が高々可算な超距離空間での拡張実数値函数の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-423}{423}\hfill 証\enspace}孤立点の集積点が高々可算なコンパクト超距離空間での一時刻判定\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-424}{424}\hfill 証\enspace}標本中の極大な語の反鎖による Haar 積分の分解\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-425}{425}\hfill 証\enspace}任意の Haar 積分を一変数の最小化の和で相対誤差評価\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-426}{426}\hfill 証\enspace}非復元抽出による Haar 積分と独立な通過の比較\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-427}{427}\hfill 証\enspace}語の木での Haar 積分の非負係数による漸化式\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-428}{428}\hfill 証\enspace}Haar 分散と独立な通過の分散の比較の最良上限\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-429}{429}\hfill 証\enspace}独立な通過との二次モーメントの最良比較\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-430}{430}\hfill 証\enspace}全ての印を取る場合の分散の最良比較\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-431}{431}\hfill 証\enspace}全有限距離空間における無作為な順序による自然選択の剛性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-432}{432}\hfill 証\enspace}正の一時刻の十分条件を全域の無作為な順序で得ることへの障害\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-433}{433}\hfill 証\enspace}包含に関する単調性が大きい等距離な点群に課す総質量の下界\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-434}{434}\hfill 証\enspace}自然な確率選択の包含に関する単調性と二点への弱連続性の非両立\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-435}{435}\hfill 証\enspace}任意の冪空間等長同型による単点集合の像の超距離構造\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-436}{436}\hfill 証\enspace}単点集合の像の実現と各冪空間の不変な部分族\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-437}{437}\hfill 証\enspace}超距離部分空間上だけの単調性による有限距離空間での値の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-438}{438}\hfill 証\enspace}一つの全域の自然な弱連続選択での全有限距離空間の一時刻判定\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-439}{439}\hfill 証\enspace}閉じた台の単点集合が正の直径の集合に移る高さでの有限な子\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-440}{440}\hfill 証\enspace}台上での単点集合の対応と内部の写像を延長できる開閉集合の分解\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-441}{441}\hfill 証\enspace}有限超距離部分空間での単調性からコンパクト超距離部分空間での単調性\par
\Needspace{4\baselineskip}\subsection*{閉部分空間と境界の測度}\leavevmode\par\nobreak
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-442}{442}\hfill 証\enspace}任意のコンパクト基礎の閉じた台上での値の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-443}{443}\hfill 証\enspace}有限または超距離の台を持つ測度の最大化条件の周囲の空間への適用\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-444}{444}\hfill 証\enspace}任意のコンパクト基礎で有限台と超距離の台を扱う一つの選択\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-445}{445}\hfill 証\enspace}規格化した三数の三乗和の差と三角形上の確率\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-446}{446}\hfill 証\enspace}三点の成分一つと任意有限個の遠い点での一時刻判定\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-447}{447}\hfill 証\enspace}同型の三点成分の平均と偏差の二乗和への局所化\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-448}{448}\hfill 証\enspace}共通な外の値の下での三点入力の多重集合の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-449}{449}\hfill 証\enspace}三点成分を任意個並べ，遠い点の正の質量を揃えた一時刻判定\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-450}{450}\hfill 証\enspace}一様な二分岐を繰り返したときの全ての固定次数での積分比\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-451}{451}\hfill 証\enspace}三次以上での二次の最良比の冪による下界の破れ\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-452}{452}\hfill 証\enspace}独立な通過の三次の 2/5 倍と一次，二次による正の項\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-453}{453}\hfill 証\enspace}同じ回数使う二位置を一位置にまとめる多項式の不等式\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-454}{454}\hfill 証\enspace}Haar 積分の独立な通過による全次数の下界の改良\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-455}{455}\hfill 証\enspace}超距離の台で非孤立点の単点集合を動かした族\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-456}{456}\hfill 証\enspace}周囲の指定を保った孤立点とその閉包の外での同時復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-457}{457}\hfill 証\enspace}孤立点からの下極限と単点像における値の差\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-458}{458}\hfill 証\enspace}孤立点からの下極限と値の差が有界なら集積点が非可算でも復元できる\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-459}{459}\hfill 証\enspace}平均距離の選択で孤立点からの下極限との差が有界な台の一時刻判定\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-460}{460}\hfill 証\enspace}近い孤立点を省くときの増加質量の対数和\par
\Needspace{4\baselineskip}\subsection*{境界における比較と対合の構成}\leavevmode\par\nobreak
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-461}{461}\hfill 証\enspace}有界な対数平均による単点と非単点の差の比較\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-462}{462}\hfill 証\enspace}部分への制限に伴う定数と対数平均を使う各閾値の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-463}{463}\hfill 証\enspace}超距離の台の単点値の無条件の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-464}{464}\hfill 証\enspace}一つの選択による全コンパクト超距離の台の一時刻判定\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-465}{465}\hfill 証\enspace}一般のコンパクト距離空間での非孤立点の単点像\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-466}{466}\hfill 証\enspace}一般の台で孤立点とその閉包の外を同時に復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-467}{467}\hfill 証\enspace}一般の台での対数平均の上界\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-468}{468}\hfill 証\enspace}全コンパクト距離空間での指定付き函数の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-469}{469}\hfill 証\enspace}六種類の記号による尺度境界の情報量\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-470}{470}\hfill 証\enspace}境界の記号を添えた最大化での緩和の解消\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-471}{471}\hfill 証\enspace}全超距離空間上の平均距離の選択を保つ境界への延長\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-472}{472}\hfill 証\enspace}点を付加したときの極限点への質量の出現\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-473}{473}\hfill 証\enspace}超距離の台では判定できる一つの選択の一般の台での反例\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-474}{474}\hfill 証\enspace}有限記号の最大積と境界での二つの原子\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-475}{475}\hfill 証\enspace}超距離の平均距離の選択を保ち周囲の印を外した一時刻の反例\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-476}{476}\hfill 証\enspace}任意の選択についての収束列の設計\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-477}{477}\hfill 証\enspace}微小な報酬による境界の最大点の存在\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-478}{478}\hfill 証\enspace}報酬がある場合の条件付き最大点の相違\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-479}{479}\hfill 証\enspace}全コンパクト空間に対する正の一時刻の判定を満たす選択の不存在\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-480}{480}\hfill 証\enspace}尺度を変えて並べた例の被覆数と最大点\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-481}{481}\hfill 証\enspace}全ての正時刻に共通な周囲の空間と等長対合\par
\Needspace{4\baselineskip}\subsection*{三次の評価と一時刻の反例}\leavevmode\par\nobreak
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-482}{482}\hfill 証\enspace}三次の一組の比較での四項の下界\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-483}{483}\hfill 証\enspace}三次の Haar 積分比の下界 443/1000\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-484}{484}\hfill 証\enspace}幾何級数の重みによる三次の積分比の極限\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-485}{485}\hfill 証\enspace}三次の Haar 積分比の上界の改良\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-486}{486}\hfill 証\enspace}三点の端点に対する二変数不等式\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-487}{487}\hfill 証\enspace}同型三点成分の付加の個数が二通り並ぶ場合\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-488}{488}\hfill 証\enspace}任意の選択を固定し外の値を動かす三点成分の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-489}{489}\hfill 証\enspace}印と台で自由に入れ替えられる三点がないときの一時刻復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-490}{490}\hfill 証\enspace}単点のまま移らない点が三点以下なら常に十分\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-491}{491}\hfill 証\enspace}単点における式からの線形な一意決定\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-492}{492}\hfill 証\enspace}全ての正の時刻を合わせても有限の例外測度は余次元三以上\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-493}{493}\hfill 証\enspace}有限個の条件の交わりで正のモーメントを挟む\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-494}{494}\hfill 証\enspace}単点集合族の Haar 積分を少数の条件付き平均から評価する\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-495}{495}\hfill 証\enspace}条件付き平均の対数費用の一様最良係数\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-496}{496}\hfill 証\enspace}非復元抽出で先に通過を要求する費用の増分評価\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-497}{497}\hfill 証\enspace}点別の許容距離による Haar 下界の一様最良係数\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-498}{498}\hfill 証\enspace}一点での条件付き平均による全ての実次数の Haar 積分の評価\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-499}{499}\hfill 証\enspace}一点の条件付き平均と対数費用の最良べき指数\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-500}{500}\hfill 証\enspace}単独部分と二点の成分を付けた部分の料金の分離\par
\Needspace{4\baselineskip}\subsection*{全台測度と有限点の復元}\leavevmode\par\nobreak
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-501}{501}\hfill 証\enspace}指定したどの選択についても全正時刻に共通の全台反例\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-502}{502}\hfill 証\enspace}離れた小部分と局所超距離の小球で条件付き分布を保つ自然な選択\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-503}{503}\hfill 証\enspace}小さい部分で条件付き分布を保つ場合の持ち上げの台\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-504}{504}\hfill 証\enspace}局所的に超距離で被覆尺度の直下に隙間のある台での最大化条件\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-505}{505}\hfill 証\enspace}一つの選択で局所的に超距離な台の一時刻判定を拡張する\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-506}{506}\hfill 証\enspace}有限台での例外時刻の有限性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-507}{507}\hfill 証\enspace}対数と多項式の方程式の正則零点数\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-508}{508}\hfill 証\enspace}台の点数だけから例外時刻を数える\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-509}{509}\hfill 証\enspace}同時通過の比に対する接頭語からの制限\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-510}{510}\hfill 証\enspace}全ての印の固定次数での条件付き平均の評価の改善\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-511}{511}\hfill 証\enspace}任意の独立な小確率を最初の通過に実現する\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-512}{512}\hfill 証\enspace}三次の全印での最良指数の区間\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-513}{513}\hfill 証\enspace}条件付き平均下界が一に近いときの全印の鋭い曲線\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-514}{514}\hfill 証\enspace}実次数での条件付き平均の局所評価\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-515}{515}\hfill 証\enspace}一部の印を許したときの一における係数の最良性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-516}{516}\hfill 証\enspace}一般の条件族での非整数次数の最良指数\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-517}{517}\hfill 証\enspace}非整数次数での補間と内部の値の差\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-518}{518}\hfill 証\enspace}一部の印も許した非整数次数の指数の改善\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-519}{519}\hfill 証\enspace}等距離四点で外の点数による閉路の制限\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-520}{520}\hfill 証\enspace}四数の積と二点和の積の比較\par
\Needspace{4\baselineskip}\subsection*{有限個の距離と集合の交換}\leavevmode\par\nobreak
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-521}{521}\hfill 証\enspace}外の値が共通なときの四次の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-522}{522}\hfill 証\enspace}コンパクトな周囲での有限台の次数分解\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-523}{523}\hfill 証\enspace}大きい交換可能な組が固定される場合の一終端への帰着\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-524}{524}\hfill 証\enspace}台が六点以下の場合は任意の選択で復元できる\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-525}{525}\hfill 証\enspace}七点から残る三つの距離配置と付加の軌道\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-526}{526}\hfill 証\enspace}一組の最後のべき和と次の次数での閉路の不等式\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-527}{527}\hfill 証\enspace}七点以下の台での一時刻判定\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-528}{528}\hfill 証\enspace}四点の六次の差に対する一辺の実変数評価\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-529}{529}\hfill 証\enspace}外の二十九点の値を任意とする四点の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-530}{530}\hfill 証\enspace}四点の組と遠い二十九点までの空間での一時刻判定\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-531}{531}\hfill 証\enspace}有限台の標本の一次方程式と階数低下の総和\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-532}{532}\hfill 証\enspace}有限台の等長型ごとに全ての周囲に使える任意に小さい選択の摂動\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-533}{533}\hfill 証\enspace}有限台の一時刻判定に対する小行列式による例外条件\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-534}{534}\hfill 証\enspace}一つの語に沿う三次の増分の恒等式\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-535}{535}\hfill 証\enspace}非復元抽出の組による三次の補正\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-536}{536}\hfill 証\enspace}最初の通過確率と三次の各段での増分の評価\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-537}{537}\hfill 証\enspace}全ての印で一つの条件を使う三次のべき指数\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-538}{538}\hfill 証\enspace}最初の非復元抽出の個数が強制する三次の指数の厳密な差\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-539}{539}\hfill 証\enspace}十位置から五位置を選んだ後で高確率の通過を独立に使う\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-540}{540}\hfill 証\enspace}全印での三次の最良指数の二段の例による上界\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-541}{541}\hfill 証\enspace}冪空間全体で保たれる等距離部分空間の族\par
\Needspace{4\baselineskip}\subsection*{質量の復元と有限個の条件}\leavevmode\par\nobreak
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-542}{542}\hfill 証\enspace}標本の一次方程式の解空間による付加集合の個数の制限\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-543}{543}\hfill 証\enspace}五点以下の動く部分と三点以上の一組を含む最小の指定\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-544}{544}\hfill 証\enspace}単点のまま移らない点数と対応済みの点の値の次元の関係\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-545}{545}\hfill 証\enspace}有限台での例外測度の余次元六\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-546}{546}\hfill 証\enspace}五点までの移動点の内部の層への制限\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-547}{547}\hfill 証\enspace}付加の候補数を下げるアフィン超平面\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-548}{548}\hfill 証\enspace}五点までの移動点に対する余次元六の境界\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-549}{549}\hfill 証\enspace}直径の係数を任意とした六点の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-550}{550}\hfill 証\enspace}同型な成分と共通の付加でのモーメント\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-551}{551}\hfill 証\enspace}単点の指定のある子の制限と型による差し引き\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-552}{552}\hfill 証\enspace}外の独立な座標による三点組の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-553}{553}\hfill 証\enspace}空と交換される付加の中の一点による零時刻への帰着\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-554}{554}\hfill 証\enspace}有限台の非対応には単点の自由度の損失が七以上必要\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-555}{555}\hfill 証\enspace}有限台の例外測度の余次元七\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-556}{556}\hfill 証\enspace}三次の Haar 積分で条件のべきを動かす増分不等式\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-557}{557}\hfill 証\enspace}最初の通過後に枝の外から残る条件付き平均\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-558}{558}\hfill 証\enspace}実数の条件のべきでの三次の Haar 積分\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-559}{559}\hfill 証\enspace}全印で実数の次数に対する固定次数の指数の改善\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-560}{560}\hfill 証\enspace}確率のべきを変えた三次の最良性の必要条件\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-561}{561}\hfill 証\enspace}三次の最良性を与える確率のべきの分類\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-562}{562}\hfill 証\enspace}二位置の通過から全位置の比較\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-563}{563}\hfill 証\enspace}一条件と二条件で最良指数が異なる三次の Haar 積分\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-564}{564}\hfill 証\enspace}単点間の距離の函数の法則と基礎等長同型の独立な選択\par
\Needspace{4\baselineskip}\subsection*{輸送費の評価と三次の最良指数}\leavevmode\par\nobreak
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-565}{565}\hfill 証\enspace}単点像の直径の平均と輸送費の差の最大値\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-566}{566}\hfill 証\enspace}単点成分を合わせる条件下の輸送費の法則\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-567}{567}\hfill 証\enspace}点列のうち異なる二座標に続く標本の法則\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-568}{568}\hfill 証\enspace}長さを固定した経験測度の法則による一様な誤差\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-569}{569}\hfill 証\enspace}片側の台の点数による一つの長さでの法則の判定\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-570}{570}\hfill 証\enspace}細分した質量の対数による最大点の比較\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-571}{571}\hfill 証\enspace}共通の外点を使う境界での料金の連続な選択\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-572}{572}\hfill 証\enspace}基礎の等長自己同型群が自明な全台の一時刻反例\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-573}{573}\hfill 証\enspace}持ち上げの直径の指数積分と有限台の収束率\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-574}{574}\hfill 証\enspace}一時刻の一致が基礎測度の共通結合に課す指数評価\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-575}{575}\hfill 証\enspace}固定した周囲と有限台での一時刻判定の時刻独立性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-576}{576}\hfill 証\enspace}有限台で失敗を仮定したときの反例の二曲線\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-577}{577}\hfill 証\enspace}全台反例の二つの係数を直接選ぶ方法\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-578}{578}\hfill 証\enspace}全台の反例での二測度の差の主要項\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-579}{579}\hfill 証\enspace}一時刻の反例の距離と減衰率の指定\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-580}{580}\hfill 証\enspace}三次の経路ごとの損失と最初の辺の不足分\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-581}{581}\hfill 証\enspace}三次の上界を決める十位置の組\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-582}{582}\hfill 証\enspace}有限木での最良の三次の上界\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-583}{583}\hfill 証\enspace}一条件と任意有限個の条件で共通する三次の最良指数\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-584}{584}\hfill 証\enspace}三次の損失評価の簡約\par
\Needspace{4\baselineskip}\subsection*{安定性，複数の位置の条件と第1版の証明}\leavevmode\par\nobreak
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-585}{585}\hfill 証\enspace}三次の最良指数に近づく列の極限法則\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-586}{586}\hfill 証\enspace}親の通過を外すことによる三次の最良指数の差\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-587}{587}\hfill 証\enspace}三次の有限木の根と二つの傾き\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-588}{588}\hfill 証\enspace}直径と時刻の積を制限した三次の最良指数\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-589}{589}\hfill 証\enspace}三次の最良指数に対する安定性と二番目の歩幅\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-590}{590}\hfill 証\enspace}三次の法則の誤差に対する最良の冪\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-591}{591}\hfill 証\enspace}任意個の極限点での交換と質量の分離\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-592}{592}\hfill 証\enspace}係数の置換と主要な点の質量\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-593}{593}\hfill 証\enspace}一つの持ち上げの等長類における辺長の同時指定\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-594}{594}\hfill 証\enspace}一時刻の有限 L$^1$ 距離空間の実現\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-595}{595}\hfill 証\enspace}主要な辺の下の二値への帰着\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-596}{596}\hfill 証\enspace}親を条件から外したときの不足分と凹性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-597}{597}\hfill 証\enspace}積確率空間の位置による三次の最良指数\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-598}{598}\hfill 証\enspace}位置の条件の下での三次の最良指数と安定性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-599}{599}\hfill 証\enspace}位置の条件の安定性の最良の次数\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-600}{600}\hfill 証\enspace}閉球の共通部分への二つの点の付加と端点での閉球の像\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-601}{601}\hfill 証\enspace}空集合を両因子に加える印の補集合の復元と小直径の集合への埋め込み\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-602}{602}\hfill 証\enspace}印の閉近傍と有限ネットによる分割\par

\Needspace{4\baselineskip}\subsection*{点過程，切断した距離と極大な函数の対}\leavevmode\par\nobreak
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-603}{603}\hfill 証\enspace}Sibuya 点過程の台への一点付加と Whitney 函数の積分\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-604}{604}\hfill 証\enspace}冪空間に持ち上げた輸送計画の距離の等号と全ての印の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-605}{605}\hfill 証\enspace}Hausdorff 距離と最大距離の二つの切断を保つ全単射\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-606}{606}\hfill 証\enspace}Sibuya 点過程の位置の法則からの距離行列分布の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-607}{607}\hfill 証\enspace}集合上の最大値から復元される実数値函数\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-608}{608}\hfill 証\enspace}二組の交換による確率恒等式\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-609}{609}\hfill 証\enspace}最大値を保つ函数の対の族と切断値の下降\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-610}{610}\hfill 証\enspace}確率母函数による単点の質量の補正と全台性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-611}{611}\hfill 証\enspace}全台確率測度による極大な全単射の選択と切断値の下降\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-612}{612}\hfill 証\enspace}単点集合上の二つの確率測度の混合による基礎空間の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-613}{613}\hfill 証\enspace}空集合を加えた因子と連続函数の最大値の消去\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-614}{614}\hfill 証\enspace}親密度の下側切断を保つ全射による歪みの評価\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-615}{615}\hfill 証\enspace}被覆情報量の積分による確率測度の選択と安定性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-616}{616}\hfill 証\enspace}二点を選んで得る集合による積分の最小化と切断値の下降\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-617}{617}\hfill 証\enspace}集合とその中の点の同時分布を用いた冪空間からの復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-618}{618}\hfill 証\enspace}単点集合の像の和集合と同じ分布を与える不変確率測度の最大化\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-619}{619}\hfill 証\enspace}閉球上の最大値の下界と稠密な二点の組での上界による復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-620}{620}\hfill 証\enspace}孤立点のない倍加空間で閉球の変分値の二つの評価が共存しない例\par

\Needspace{4\baselineskip}\subsection*{有限計算と全ての写像に共通の測度}\leavevmode\par\nobreak
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-621}{621}\hfill 計\enspace}二点と三点の等距離空間の冪空間で不変確率測度の最大値を全列挙\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-622}{622}\hfill 証\enspace}冪空間の等長自己同型群で平均した一つの測度と二集合間の平均距離\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-623}{623}\hfill 証\enspace}一点集合と二点集合を等確率で選ぶ群上の判定\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-624}{624}\hfill 証\enspace}和集合で表せない有限個の例外と制約の前後での最大値の有界差\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-625}{625}\hfill 証\enspace}単点集合の二つの族の片向きの距離と同時確率の比較点数\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-626}{626}\hfill 証\enspace}同じ半径での対数値の和と単点集合に近づけない場合の二点\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-627}{627}\hfill 証\enspace}二つの劣位集合ごとに異なる群元と有限ネットからの同時成功\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-628}{628}\hfill 計\enspace}三点での同時成功数と五点の固定した写像が保つ二値函数\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-629}{629}\hfill 証\enspace}最小の印への写像による閉球の像\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-630}{630}\hfill 証\enspace}同じ最小の印を与える集合までの距離と同時成功の判定\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-631}{631}\hfill 証\enspace}半径の平均による重なる印の被覆の評価\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-632}{632}\hfill 証\enspace}全群元についての最小の印の分布と距離の積分の最大点\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-633}{633}\hfill 証\enspace}全ての冪空間等長同型写像の印で質量の一致する全台確率測度\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-634}{634}\hfill 証\enspace}最小の印に対する一点の誤差の消滅と二点の平均距離\par

\Needspace{4\baselineskip}\subsection*{同時確率と函数の最大値の分布}\leavevmode\par\nobreak
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-635}{635}\hfill 証\enspace}印と複数の冪空間閉球の共通部分から求める最小値の確率\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-636}{636}\hfill 証\enspace}両端での失敗確率の積による距離行列の同時比較\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-637}{637}\hfill 証\enspace}閉近傍の共通部分の像と切断した距離函数の法則\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-638}{638}\hfill 証\enspace}各点を一度動かしたときの距離の減少による同時比較\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-639}{639}\hfill 証\enspace}切断した距離函数の全ての移動先に共通な不変有限測度\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-640}{640}\hfill 証\enspace}既に一致した函数を保つ条件の下での一点の確率と同時成功\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-641}{641}\hfill 証\enspace}開球に入る確率から選んだ全台測度と対数の混合差分\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-642}{642}\hfill 証\enspace}最大値の同時分布から最小値の同時分布への移行\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-643}{643}\hfill 証\enspace}二中心からの距離の差の加重平均と閉部分群の Haar 確率\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-644}{644}\hfill 証\enspace}全点同時成功の Haar 確率の下界による冪空間からの復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-645}{645}\hfill 計\enspace}混合差分の逆算と閉球比較の有限範囲の検算\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-646}{646}\hfill 証\enspace}有限ネット上の函数値の減少と最大値及び最小値の法則\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-647}{647}\hfill 証\enspace}単点像の距離についての二方向の近似と切断値の下降\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-648}{648}\hfill 証\enspace}小直径の集合とその族における二つの最大化測度の極限\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-649}{649}\hfill 証\enspace}持ち上げの法則の一致と全次数を通じた距離行列の分布の一意性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-650}{650}\hfill 計\enspace}閉球の評価，和集合，反復を許す行列の有限検算\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-651}{651}\hfill 証\enspace}平均情報量と一つの尺度での単点像の比較\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-652}{652}\hfill 証\enspace}平均情報量により定める全ての写像に共通な全台測度\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-653}{653}\hfill 証\enspace}距離の下界と所属条件の同時確率\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-654}{654}\hfill 証\enspace}経験測度の重み付けと持ち上げの法則からの復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-655}{655}\hfill 計\enspace}一つの尺度の写像と二点の条件の整数検算\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-656}{656}\hfill 証\enspace}最大値と最小値の法則の一致及び一つの尺度での写像の選択\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-657}{657}\hfill 証\enspace}距離の同時確率による全ての印の同時復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-658}{658}\hfill 証\enspace}任意個の函数対を保つ選択と全ての正の切断値への延長\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-659}{659}\hfill 証\enspace}函数値を保つ輸送計画と最大化測度\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-660}{660}\hfill 証\enspace}正の混合比を用いた持ち上げの法則の比較\par

\Needspace{4\baselineskip}\subsection*{Lipschitz 函数と等長自己同型群の軌道}\leavevmode\par\nobreak
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-661}{661}\hfill 証\enspace}Lipschitz 函数の対の確率測度による冪空間表示\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-662}{662}\hfill 証\enspace}切断値での二値函数の補対と極大性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-663}{663}\hfill 証\enspace}閉球上で最大値を取る Lipschitz 函数の確率平均\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-664}{664}\hfill 証\enspace}平均函数の法則の台と冪空間からの復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-665}{665}\hfill 計\enspace}三点等距離空間上で二値函数に限った最小解\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-666}{666}\hfill 証\enspace}共通の函数対と積分作用素の最大特異値\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-667}{667}\hfill 証\enspace}寛容度の不一致の上限と単点集合の像の直径\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-668}{668}\hfill 証\enspace}開球での条件付けによる二つの射影の独立性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-669}{669}\hfill 証\enspace}最大特異値を最大にする閉対応と零費用解の共役性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-670}{670}\hfill 計\enspace}三点距離空間の許される自己対応の検算\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-671}{671}\hfill 証\enspace}稠密な極小点をもつ一つの函数の最大値からの復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-672}{672}\hfill 証\enspace}対応する函数対の一意な延長と等長自己同型群上の判定\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-673}{673}\hfill 証\enspace}指定した稠密な列の各点で極小値を一意にする全台確率測度\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-674}{674}\hfill 証\enspace}最大値を取った函数を等長自己同型群で動かした法則の零一律\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-675}{675}\hfill 証\enspace}部分冪空間の対応を距離函数の積分により選ぶ変分問題\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-676}{676}\hfill 証\enspace}被覆情報量で選んだ積測度と補集合に関する同時確率\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-677}{677}\hfill 証\enspace}開球の比較と単点集合への近似\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-678}{678}\hfill 証\enspace}当初の全ての対応を同時に近似する和集合を保つ写像\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-679}{679}\hfill 証\enspace}等長自己同型群上の最大化による全連続函数の同時対応\par

\Needspace{4\baselineskip}\subsection*{最初の座標の指定と同相写像の選択}\leavevmode\par\nobreak
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-680}{680}\hfill 証\enspace}独立性からの補集合の対応\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-681}{681}\hfill 証\enspace}確率測度の混合による一様な増加\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-682}{682}\hfill 証\enspace}極大な対応と両方向の近似\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-683}{683}\hfill 証\enspace}持ち上げた函数の積分と確率測度のアフィンな等長性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-684}{684}\hfill 証\enspace}確率測度の極点からの復元と極限の一意性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-685}{685}\hfill 証\enspace}コンパクトな場合の Weaver の定理と確率測度の面\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-686}{686}\hfill 証\enspace}被覆情報量の最大化測度の有限近似と積表示\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-687}{687}\hfill 証\enspace}開集合に当たる確率と最初の座標の指定\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-688}{688}\hfill 証\enspace}一点を指定して同相写像を選ぶ\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-689}{689}\hfill 証\enspace}一座標を固定した積分による単点集合の近似\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-690}{690}\hfill 証\enspace}一座標の同時確率からの復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-691}{691}\hfill 証\enspace}部分冪空間の対応の極大元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-692}{692}\hfill 証\enspace}開球への包含を固定した点で保つ同相写像\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-693}{693}\hfill 証\enspace}一元集合の質量と被覆情報量による近似\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-694}{694}\hfill 証\enspace}対応の歪みを零に近づけることによる復元\par

\Needspace{4\baselineskip}\subsection*{有限近似，変分問題と最大化測度の積表示}\leavevmode\par\nobreak
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-695}{695}\hfill 証\enspace}直径による被覆情報量と有限ネットの最大化測度\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-696}{696}\hfill 証\enspace}冪空間の集合族の和集合と有限問題の因子分解\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-697}{697}\hfill 証\enspace}同時確率の比較と同相写像の選択\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-698}{698}\hfill 証\enspace}直径制約下の総質量と単点集合への近似\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-699}{699}\hfill 証\enspace}被覆情報量の最大化と対応の極限による復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-700}{700}\hfill 証\enspace}指定した開球を保つ写像の選択\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-701}{701}\hfill 証\enspace}有限冪空間上の最大化測度の積表示\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-702}{702}\hfill 証\enspace}包含に関する同時確率と各点の像\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-703}{703}\hfill 証\enspace}正測度の総質量と両射影の全射性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-704}{704}\hfill 証\enspace}対応の歪みの評価と等長同型写像の存在\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-705}{705}\hfill 証\enspace}補題4.4の正規化と順序保存性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-706}{706}\hfill 証\enspace}部分冪空間の閉包，内部と開近傍\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-707}{707}\hfill 証\enspace}正則な半径と距離の狭義不等式\par

\Needspace{4\baselineskip}\subsection*{正行列の列と周辺分布の指定}\leavevmode\par\nobreak
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-708}{708}\hfill 証\enspace}有限個の行列に関する最大解と列の凸包\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-709}{709}\hfill 証\enspace}周辺化，変分問題，包含確率の商に共通する条件\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-710}{710}\hfill 証\enspace}一つの正行列の周辺分布と変分問題の最大解の同時指定\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-711}{711}\hfill 証\enspace}集合族の拡張条件と二項関係による包含確率の復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-712}{712}\hfill 証\enspace}正の因子分解と列が生成する凸集合を保つ周辺分布の指定\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-713}{713}\hfill 証\enspace}正行列の列数と全ての列の不可欠性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-714}{714}\hfill 証\enspace}列から決まる凸集合を保つ場合の列数\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-715}{715}\hfill 証\enspace}十分大きい全ての列数での同時指定\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-716}{716}\hfill 証\enspace}比較不能な列による同時指定と凸結合による支配の障害\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-717}{717}\hfill 証\enspace}他の列の凸結合に支配される列の割合\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-718}{718}\hfill 証\enspace}二分布の同時指定と非負階数\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-719}{719}\hfill 証\enspace}指定した有限集合を含む相異なる点の算術平均\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-720}{720}\hfill 証\enspace}放物線上の列の選択と既存の不可欠な列の保持\par

\Needspace{4\baselineskip}\subsection*{半径の近似と分離数の比較}\leavevmode\par\nobreak
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-721}{721}\hfill 証\enspace}列の重みの変分による最大化測度の因子分解\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-722}{722}\hfill 証\enspace}包含確率の比の極限と両側で共通の有限被覆\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-723}{723}\hfill 証\enspace}有限ネットの同時選択と第零座標の法則\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-724}{724}\hfill 証\enspace}開球の閉包上の総質量と両射影の全射性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-725}{725}\hfill 証\enspace}各半径を下から近似するときの対応の極限\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-726}{726}\hfill 証\enspace}零に収束する誤差を許す対応の極限\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-727}{727}\hfill 証\enspace}グラフのコンパクト性と部分冪空間の対の極大性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-728}{728}\hfill 証\enspace}開集合の縮小と連続集合の確率による極限\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-729}{729}\hfill 証\enspace}真偽の組の共通の法則による有限ネットの選択と開球の像\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-730}{730}\hfill 証\enspace}有限被覆による一様な添字の選択と対応の全射性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-731}{731}\hfill 証\enspace}半径の下からの近似による Hausdorff 冪空間からの復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-732}{732}\hfill 証\enspace}分離された二部分への制限の独立性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-733}{733}\hfill 証\enspace}有限ネットへの事象の制限と包含確率の商\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-734}{734}\hfill 証\enspace}同時確率の一致による有限ネットと写像の選択\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-735}{735}\hfill 証\enspace}共通の分離数による両射影の全射性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-736}{736}\hfill 証\enspace}有理数の有限集合と二方向の距離評価による復元\par

\Needspace{4\baselineskip}\subsection*{制限の独立性と回避確率}\leavevmode\par\nobreak
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-737}{737}\hfill 証\enspace}有限ネットで全ての半径を使う被覆情報量の最大化\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-738}{738}\hfill 証\enspace}有限ネットへの制限の独立性と包含確率の比\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-739}{739}\hfill 証\enspace}グラフ上の点列の収束と第零座標の選択\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-740}{740}\hfill 証\enspace}所属する対の族の極大元を与える点の集合と両射影の全射性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-741}{741}\hfill 証\enspace}有理数の半径とコンパクトな対応による復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-742}{742}\hfill 証\enspace}極大な開集合の対に直接制限する別証明\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-743}{743}\hfill 証\enspace}被覆情報量によるコンパクト冪空間上の測度の選択\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-744}{744}\hfill 証\enspace}開閉集合への制限の独立性と開集合の和集合を避ける確率\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-745}{745}\hfill 証\enspace}回避確率による第零座標の指定と同相写像の選択\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-746}{746}\hfill 証\enspace}制限の独立性から選んだ写像と両射影の全射性\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-747}{747}\hfill 証\enspace}開閉集合への制限の独立性を用いた冪空間からの復元\par
\noindent\hangindent=4.3em\makebox[4.3em][s]{\hypertarget{record-748}{748}\hfill 証\enspace}有限交差への包含条件と和集合の回避条件\par
\endgroup


\clearpage
\begin{thebibliography}{999}
\small\raggedright
\setlength{\itemsep}{.13\baselineskip}
\bibitem{AbbadiniEtAl2024}
M.~Abbadini, G.~Bezhanishvili, and L.~Carai.
\textit{Vietoris endofunctor for closed relations and its de {Vries} dual}.
Topology Proceedings 64 (2024), pp.~213--250.
arXiv: \href{https://arxiv.org/abs/2308.16823}{\nolinkurl{2308.16823}}.

\bibitem{Abdullaev2026}
E.~Abdullaev.
\textit{On the estimation of the {Gromov--Hausdorff} distance}.
2026.
arXiv: \href{https://arxiv.org/abs/2610.40873v1}{\nolinkurl{2610.40873v1}}.

\bibitem{AcinEtAl2017}
A.~Acín, R.~Duan, D.~E.~Roberson, A.~B.~Sainz, and A.~Winter.
\textit{A new property of the {Lovász} number and duality relations between graph parameters}.
Discrete Applied Mathematics 216 (2017), pp.~489--501.
DOI: \href{https://doi.org/10.1016/j.dam.2016.04.028}{\nolinkurl{10.1016/j.dam.2016.04.028}}.
arXiv: \href{https://arxiv.org/abs/1505.01265v2}{\nolinkurl{1505.01265v2}}.

\bibitem{AdlerTaylor2007}
R.~J.~Adler and J.~E.~Taylor.
\textit{Random Fields and Geometry}.
Springer, 2007.
DOI: \href{https://doi.org/10.1007/978-0-387-48116-6}{\nolinkurl{10.1007/978-0-387-48116-6}}.

\bibitem{AgeevRepovsScepin1999}
S.~M.~Ageev, D.~Repov{\v{s}}, and {\v{S}}{\v{c}}epin, E. V.
\textit{The extension problem for complete {$UV^n$}-preimages}.
Tsukuba Journal of Mathematics 23.1 (1999), pp.~97--111.
\url{https://tsukuba.repo.nii.ac.jp/records/17233}.

\bibitem{AhumadaChe2024}
A.~Ahumada Gómez and M.~Che.
\textit{{Gromov--Hausdorff} convergence of metric pairs and metric tuples}.
Differential Geometry and its Applications 94, Art.~102135 (2024).
DOI: \href{https://doi.org/10.1016/j.difgeo.2024.102135}{\nolinkurl{10.1016/j.difgeo.2024.102135}}.
arXiv: \href{https://arxiv.org/abs/2308.04510v2}{\nolinkurl{2308.04510v2}}.

\bibitem{AlonsoMoronEtAl2008}
M.~Alonso-Morón, E.~Cuchillo-Ibáñez, and A.~Luzón.
\textit{{$\varepsilon$}-connectedness, finite approximations, shape theory and coarse graining in hyperspaces}.
Physica D: Nonlinear Phenomena 237.23 (2008), pp.~3109--3122.
DOI: \href{https://doi.org/10.1016/j.physd.2008.05.016}{\nolinkurl{10.1016/j.physd.2008.05.016}}.
\href{https://www.researchgate.net/publication/243244124_e_-connectedness_finite_approximations_shape_theory_and_coarse_graining_in_hyperspaces}{著者公開稿}，第4節，系12.

\bibitem{AmbartzumianMeckeStoyan1989}
R.~V.~Ambartzumian, J.~Mecke, and D.~Stoyan.
\textit{\RussianText{1584}{Введение в стохастическую геометрию}}.
\RussianText{1585}{Наука}, \RussianText{1586}{Москва}, 1989.
ISBN~\nolinkurl{5020139335}.

\bibitem{Anderson1967}
R.~D.~Anderson.
\textit{On topological infinite deficiency}.
Michigan Mathematical Journal 14 (1967), pp.~365--383.
DOI: \href{https://doi.org/10.1307/mmj/1028999787}{\nolinkurl{10.1307/mmj/1028999787}}.

\bibitem{AseevTetenovMaksimova2005}
V.~V.~Aseev, A.~V.~Tetenov, and A.~P.~Maksimova.
\textit{The Generalized {Pompeiu} Metric in the Isometry Problem for Hyperspaces}.
Mathematical Notes 78.2 (2005), pp.~149--155.
DOI: \href{https://doi.org/10.1007/s11006-005-0110-3}{\nolinkurl{10.1007/s11006-005-0110-3}}.
\href{https://m.mathnet.ru/eng/mzm2573}{ロシア語原著}は \textit{Mat. Zametki} 78 (2005), pp.~163--170（三点の例は164頁）.

\bibitem{AubinFrankowska1990}
J.-P.~Aubin and H.~Frankowska.
\textit{Set-Valued Analysis}.
Birkhäuser, 1990.
DOI: \href{https://doi.org/10.1007/978-0-8176-4848-0}{\nolinkurl{10.1007/978-0-8176-4848-0}}.

\bibitem{Bandt1986}
C.~Bandt.
\textit{On the metric structure of hyperspaces with {Hausdorff} metric}.
Mathematische Nachrichten 129.1 (1986), pp.~175--183.
DOI: \href{https://doi.org/10.1002/mana.19861290116}{\nolinkurl{10.1002/mana.19861290116}}.

\bibitem{Beer1993}
G.~Beer.
\textit{Topologies on Closed and Closed Convex Sets}.
Kluwer Academic Publishers, 1993.
DOI: \href{https://doi.org/10.1007/978-94-015-8149-3}{\nolinkurl{10.1007/978-94-015-8149-3}}.

\bibitem{BellPelant1987}
M.~Bell and J.~Pelant.
\textit{Continuous images of compact semilattices}.
Canadian Mathematical Bulletin 30.1 (1987), pp.~109--113.
DOI: \href{https://doi.org/10.4153/CMB-1987-016-4}{\nolinkurl{10.4153/CMB-1987-016-4}}.

\bibitem{BenYaacov2015}
I.~Ben Yaacov.
\textit{Fraïssé limits of metric structures}.
The Journal of Symbolic Logic 80.1 (2015), pp.~100--115.
DOI: \href{https://doi.org/10.1017/jsl.2014.71}{\nolinkurl{10.1017/jsl.2014.71}}.
arXiv: \href{https://arxiv.org/abs/1203.4459v4}{\nolinkurl{1203.4459v4}}.

\bibitem{BenesRataj2004}
V.~Beneš and J.~Rataj.
\textit{Stochastic Geometry: Selected Topics}.
Kluwer Academic Publishers, 2004.
DOI: \href{https://doi.org/10.1007/b129604}{\nolinkurl{10.1007/b129604}}.

\bibitem{BergChristensenRessel1984}
C.~Berg, J.~P.~R.~Christensen, and P.~Ressel.
\textit{Harmonic Analysis on Semigroups: Theory of Positive Definite and Related Functions}.
Springer, 1984.
DOI: \href{https://doi.org/10.1007/978-1-4612-1128-0}{\nolinkurl{10.1007/978-1-4612-1128-0}}.

\bibitem{Bierme2025}
H.~Biermé, ed.
\textit{Stochastic Geometry: Percolation, Tesselations, Gaussian Fields and Point Processes}.
Lecture Notes in Mathematics.
Vol.~2365.
Springer, 2025.
DOI: \href{https://doi.org/10.1007/978-3-031-87264-8}{\nolinkurl{10.1007/978-3-031-87264-8}}.

\bibitem{Billingsley1999}
P.~Billingsley.
\textit{Convergence of Probability Measures}.
2nd ed.
Wiley Series in Probability and Statistics.
John Wiley \& Sons, 1999.
DOI: \href{https://doi.org/10.1002/9780470316962}{\nolinkurl{10.1002/9780470316962}}.

\bibitem{BilodeauMeyerSchmitt2005}
M.~Bilodeau, F.~Meyer, and M.~Schmitt, eds.
\textit{Space, Structure and Randomness. Contributions in Honor of Georges Matheron in the Fields of Geostatistics, Random Sets and Mathematical Morphology}.
Lecture Notes in Statistics.
Vol.~183.
Springer, 2005.
DOI: \href{https://doi.org/10.1007/0-387-29115-6}{\nolinkurl{10.1007/0-387-29115-6}}.

\bibitem{Bocsan1986}
G.~Bocșan.
\textit{Random Sets and Related Topics}.
Universitatea din Timișoara, Timișoara, 1986.

\bibitem{BondarenkoHardinSaff2014}
A.~V.~Bondarenko, D.~P.~Hardin, and E.~B.~Saff.
\textit{Mesh ratios for best-packing and limits of minimal energy configurations}.
Acta Mathematica Hungarica 142 (2014), pp.~118--131.
DOI: \href{https://doi.org/10.1007/s10474-013-0339-3}{\nolinkurl{10.1007/s10474-013-0339-3}}.

\bibitem{Boxer2023}
L.~Boxer.
\textit{Hyperspaces and function graphs in digital topology}.
Filomat 37.7 (2023), pp.~2279--2293.
DOI: \href{https://doi.org/10.2298/FIL2307279B}{\nolinkurl{10.2298/FIL2307279B}}.

\bibitem{VanBreugelCostantiniWatson2004}
F.~van Breugel, C.~Costantini, and S.~Watson.
\textit{Isometries between a metric space and its hyperspace, function space, and space of measures}.
Topology and its Applications 137.1--3 (2004), pp.~51--57.
DOI: \href{https://doi.org/10.1016/S0166-8641(03)00198-6}{\nolinkurl{10.1016/S0166-8641(03)00198-6}}.

\bibitem{BBI2001}
D.~Burago, Y.~Burago, and S.~Ivanov.
\textit{A Course in Metric Geometry}.
Graduate Studies in Mathematics.
Vol.~33.
American Mathematical Society, 2001.
DOI: \href{https://doi.org/10.1090/gsm/033}{\nolinkurl{10.1090/gsm/033}}.

\bibitem{CastaingValadier1977}
C.~Castaing and M.~Valadier.
\textit{Convex Analysis and Measurable Multifunctions}.
Lecture Notes in Mathematics.
Vol.~580.
Springer, 1977.
DOI: \href{https://doi.org/10.1007/BFb0087685}{\nolinkurl{10.1007/BFb0087685}}.

\bibitem{CharatonikInsall2016}
W.~J.~Charatonik and M.~Insall.
\textit{Measures on hyperspaces}.
Proceedings of the American Mathematical Society 144.11 (2016), pp.~4753--4757.
DOI: \href{https://doi.org/10.1090/proc/13215}{\nolinkurl{10.1090/proc/13215}}.

\bibitem{ChiuStoyanKendallMecke2013}
S.~N.~Chiu, D.~Stoyan, W.~S.~Kendall, and J.~Mecke.
\textit{Stochastic Geometry and its Applications}.
3rd ed.
Wiley, 2013.
DOI: \href{https://doi.org/10.1002/9781118658222}{\nolinkurl{10.1002/9781118658222}}.

\bibitem{Choquet1954}
G.~Choquet.
\textit{Theory of capacities}.
Annales de l'institut Fourier 5 (1954), pp.~131--295.
DOI: \href{https://doi.org/10.5802/aif.53}{\nolinkurl{10.5802/aif.53}}.

\bibitem{ChowdhuryMemoli2018}
S.~Chowdhury and F.~Mémoli.
\textit{Explicit geodesics in {Gromov--Hausdorff} space}.
Electronic Research Announcements in Mathematical Sciences 25 (2018), pp.~48--59.
DOI: \href{https://doi.org/10.3934/era.2018.25.006}{\nolinkurl{10.3934/era.2018.25.006}}.

\bibitem{CousoDuboisSanchez2014}
I.~Couso, D.~Dubois, and L.~Sánchez.
\textit{Random Sets and Random Fuzzy Sets as Ill-Perceived Random Variables. An Introduction for Ph.D. Students and Practitioners}.
Springer, 2014.
DOI: \href{https://doi.org/10.1007/978-3-319-08611-8}{\nolinkurl{10.1007/978-3-319-08611-8}}.

\bibitem{Crauel2002}
H.~Crauel.
\textit{Random Probability Measures on Polish Spaces}.
Taylor \& Francis, 2002.

\bibitem{DaleyVereJones2003}
D.~J.~Daley and D.~Vere-Jones.
\textit{An Introduction to the Theory of Point Processes. Elementary Theory and Methods}.
2nd ed.
Vol.~1.
Springer, 2003.
DOI: \href{https://doi.org/10.1007/b97277}{\nolinkurl{10.1007/b97277}}.

\bibitem{DaleyVereJones2008}
D.~J.~Daley and D.~Vere-Jones.
\textit{An Introduction to the Theory of Point Processes. General Theory and Structure}.
2nd ed.
Vol.~2.
Springer, 2008.
DOI: \href{https://doi.org/10.1007/978-0-387-49835-5}{\nolinkurl{10.1007/978-0-387-49835-5}}.

\bibitem{Denneberg1994}
D.~Denneberg.
\textit{Non-Additive Measure and Integral}.
Kluwer Academic Publishers, 1994.
DOI: \href{https://doi.org/10.1007/978-94-017-2434-0}{\nolinkurl{10.1007/978-94-017-2434-0}}.

\bibitem{DepperschmidtGrevenPfaffelhuber2011}
A.~Depperschmidt, A.~Greven, and P.~Pfaffelhuber.
\textit{Marked Metric Measure Spaces}.
Electronic Communications in Probability 16 (2011), pp.~174--188.
DOI: \href{https://doi.org/10.1214/ECP.v16-1615}{\nolinkurl{10.1214/ECP.v16-1615}}.
arXiv: \href{https://arxiv.org/abs/1101.4213v1}{\nolinkurl{1101.4213v1}}.

\bibitem{Durrett2019}
R.~Durrett.
\textit{Probability: Theory and Examples}.
5th ed.
Cambridge Series in Statistical and Probabilistic Mathematics.
Vol.~49.
Cambridge University Press, 2019.
DOI: \href{https://doi.org/10.1017/9781108591034}{\nolinkurl{10.1017/9781108591034}}.

\bibitem{Foertsch2005}
T.~Foertsch.
\textit{Isometries of spaces of convex compact subsets of globally non-positively {Busemann} curved spaces}.
Colloquium Mathematicum 103.1 (2005), pp.~71--84.
DOI: \href{https://doi.org/10.4064/cm103-1-9}{\nolinkurl{10.4064/cm103-1-9}}.

\bibitem{Franz1965}
W.~Franz.
\textit{General Topology}.
Frederick Ungar Publishing Co., New York, 1965.

\bibitem{FreudenthalHurewicz1936}
H.~Freudenthal and W.~Hurewicz.
\textit{Dehnungen, Verk{\"u}rzungen, Isometrien}.
Fundamenta Mathematicae 26 (1936), pp.~120--122.
DOI: \href{https://doi.org/10.4064/fm-26-1-120-122}{\nolinkurl{10.4064/fm-26-1-120-122}}.

\bibitem{GoodmanMahlerNguyen1997}
I.~R.~Goodman, R.~P.~S.~Mahler, and H.~T.~Nguyen.
\textit{Mathematics of Data Fusion}.
Kluwer Academic Publishers, 1997.
DOI: \href{https://doi.org/10.1007/978-94-015-8929-1}{\nolinkurl{10.1007/978-94-015-8929-1}}.

\bibitem{GoutsiasMahlerNguyen1997}
J.~Goutsias, R.~P.~S.~Mahler, and H.~T.~Nguyen, eds.
\textit{Random Sets: Theory and Applications}.
The IMA Volumes in Mathematics and its Applications.
Vol.~97.
Springer, 1997.
DOI: \href{https://doi.org/10.1007/978-1-4612-1942-2}{\nolinkurl{10.1007/978-1-4612-1942-2}}.

\bibitem{GoyPetrisanAiguier2021}
A.~Goy, D.~Petrişan, and M.~Aiguier.
\textit{Powerset-Like Monads Weakly Distribute over Themselves in Toposes and Compact {Hausdorff} Spaces}.
In \textit{48th International Colloquium on Automata, Languages, and Programming ({ICALP} 2021)}.
Ed. by N.~Bansal, E.~Merelli, and J.~Worrell.
Leibniz International Proceedings in Informatics.
Vol.~198.
Schloss Dagstuhl -- Leibniz-Zentrum für Informatik, 2021, pp.~132:1--132:14.
DOI: \href{https://doi.org/10.4230/LIPIcs.ICALP.2021.132}{\nolinkurl{10.4230/LIPIcs.ICALP.2021.132}}.

\bibitem{Grabisch2016}
M.~Grabisch.
\textit{Set Functions, Games and Capacities in Decision Making}.
Springer, 2016.
DOI: \href{https://doi.org/10.1007/978-3-319-30690-2}{\nolinkurl{10.1007/978-3-319-30690-2}}.

\bibitem{GrevenPfaffelhuberWinter2009}
A.~Greven, P.~Pfaffelhuber, and A.~Winter.
\textit{Convergence in distribution of random metric measure spaces ({$\Lambda$}-coalescent measure trees)}.
Probability Theory and Related Fields 145.1-2 (2009), pp.~285--322.
DOI: \href{https://doi.org/10.1007/s00440-008-0169-3}{\nolinkurl{10.1007/s00440-008-0169-3}}.
arXiv: \href{https://arxiv.org/abs/math/0609801v3}{\nolinkurl{math/0609801v3}}.
定義の番号はarXiv第3版による.

\bibitem{GrigorevIvanovTuzhilin2019}
D.~S.~Grigor'ev, A.~O.~Ivanov, and A.~A.~Tuzhilin.
\textit{The {Gromov--Hausdorff} distances to simplexes}.
Chebyshevskii Sbornik 20.2 (2019), pp.~108--122.
DOI: \href{https://doi.org/10.22405/2226-8383-2018-20-2-108-122}{\nolinkurl{10.22405/2226-8383-2018-20-2-108-122}}.
arXiv: \href{https://arxiv.org/abs/1906.09644v1}{\nolinkurl{1906.09644v1}}.

\bibitem{Gromov2007MetricStructures}
M.~Gromov.
\textit{Metric Structures for Riemannian and Non-Riemannian Spaces}.
Modern Birkh{\"a}user Classics.
Birkh{\"a}user Boston, 2007.
DOI: \href{https://doi.org/10.1007/978-0-8176-4583-0}{\nolinkurl{10.1007/978-0-8176-4583-0}}.

\bibitem{Hall1988}
P.~Hall.
\textit{Introduction to the Theory of Coverage Processes}.
Wiley, 1988.
ISBN~\nolinkurl{0471857025}.

\bibitem{Hida2026}
C.~S.~Hida.
\textit{Plasticity in graph metric spaces and their hyperspaces}.
2026.
arXiv: \href{https://arxiv.org/abs/2609.39593v1}{\nolinkurl{2609.39593v1}}.

\bibitem{HuPapageorgiou1997}
S.~Hu and N.~S.~Papageorgiou.
\textit{Handbook of Multivalued Analysis. Theory}.
Vol.~1.
Kluwer Academic Publishers, 1997.
ISBN~\nolinkurl{9780792346821}.

\bibitem{HuPapageorgiou2000}
S.~Hu and N.~S.~Papageorgiou.
\textit{Handbook of Multivalued Analysis. Applications}.
Vol.~2.
Kluwer Academic Publishers, 2000.
DOI: \href{https://doi.org/10.1007/978-1-4615-4665-8}{\nolinkurl{10.1007/978-1-4615-4665-8}}.

\bibitem{Illanes2011}
A.~Illanes.
\textit{Hereditarily indecomposable {Hausdorff} continua have unique hyperspaces {$2^X$} and {$C_n(X)$}}.
Publications de l'Institut Math{\'e}matique (N.S.) 89(103) (2011), pp.~49--56.
DOI: \href{https://doi.org/10.2298/PIM1103049I}{\nolinkurl{10.2298/PIM1103049I}}.

\bibitem{IllanesNadler1999}
A.~Illanes and S.~B.~Nadler, Jr.
\textit{Hyperspaces: Fundamentals and Recent Advances}.
Marcel Dekker, 1999.
ISBN~\nolinkurl{9780824719821}.

\bibitem{IllianEtAl2008}
J.~Illian, A.~Penttinen, H.~Stoyan, and D.~Stoyan.
\textit{Statistical Analysis and Modelling of Spatial Point Patterns}.
Wiley, 2008.
DOI: \href{https://doi.org/10.1002/9780470725160}{\nolinkurl{10.1002/9780470725160}}.

\bibitem{IshikiCancellation}
Y.~Ishiki.
\textit{Cancellation and Uniqueness of Finite Roots for Products of Compact Metric Spaces}.
2026.
arXiv: \href{https://arxiv.org/abs/2612.05613v1}{\nolinkurl{2612.05613v1}}.

\bibitem{IshikiFiniteHyperspaces}
Y.~Ishiki.
\textit{Finite {Hausdorff} Hyperspaces and {Gromov--Hausdorff} Geometry}.
2026.
\href{https://hexagonmath.org/2609.00146v1}{Hexagon:2609.00146v1}.

\bibitem{IshikiReconstructionJa2026}
Y.~Ishiki.
\textit{Reconstruction of Compact Metric Spaces from Their Hyperspaces}.
日本語改訂稿，全7節，52頁，2026年12月20日．

\bibitem{IshikiReconstruction2026}
Y.~Ishiki.
\textit{Reconstruction of Compact Metric Spaces from Their Hyperspaces}.
Dec.~13, 2026.
\href{https://hexagonmath.org/2612.01685v1}{Hexagon:2612.01685v1}.

\bibitem{Ishiki2026GH}
Y.~Ishiki.
\textit{The topology of {Gromov--Hausdorff} space}.
2026.
arXiv: \href{https://arxiv.org/abs/2609.09639v5}{\nolinkurl{2609.09639v5}}.

\bibitem{IshikiGHspace}
Y.~Ishiki.
\textit{The topology of {Gromov--Hausdorff} space}.
2026.
arXiv: \href{https://arxiv.org/abs/2609.09639v6}{\nolinkurl{2609.09639v6}}.

\bibitem{IvanovTuzhilinTwoDistances}
A.~O.~Ivanov and A.~A.~Tuzhilin.
\textit{The {Gromov--Hausdorff} Distance between Simplexes and Two-Distance Spaces}.
2019.
arXiv: \href{https://arxiv.org/abs/1907.09942v1}{\nolinkurl{1907.09942v1}}.

\bibitem{Jeulin1997}
D.~Jeulin, ed.
\textit{Advances in Theory and Applications of Random Sets}.
World Scientific, 1997.
ISBN~\nolinkurl{9789810230012}.

\bibitem{Jeulin2021}
D.~Jeulin.
\textit{Morphological Models of Random Structures}.
Springer, 2021.
DOI: \href{https://doi.org/10.1007/978-3-030-75452-5}{\nolinkurl{10.1007/978-3-030-75452-5}}.

\bibitem{KaenmakiRajalaSuomala2016}
A.~K{\"a}enm{\"a}ki, T.~Rajala, and V.~Suomala.
\textit{Local homogeneity and dimensions of measures}.
Annali della Scuola Normale Superiore di Pisa, Classe di Scienze (5) 16.4 (2016), pp.~1315--1351.
DOI: \href{https://doi.org/10.2422/2036-2145.201504_001}{\nolinkurl{10.2422/2036-2145.201504_001}}.

\bibitem{Kakutani1943}
S.~Kakutani.
\textit{Topological properties of the unit sphere of a {Hilbert} space}.
Proceedings of the Imperial Academy 19.6 (1943), pp.~269--271.
DOI: \href{https://doi.org/10.3792/pia/1195573487}{\nolinkurl{10.3792/pia/1195573487}}.

\bibitem{Kallenberg1986}
O.~Kallenberg.
\textit{Random Measures}.
4th ed.
Akademie-Verlag and Academic Press, 1986.

\bibitem{Kallenberg2002}
O.~Kallenberg.
\textit{Foundations of Modern Probability}.
2nd ed.
Springer, 2002.
DOI: \href{https://doi.org/10.1007/978-1-4757-4015-8}{\nolinkurl{10.1007/978-1-4757-4015-8}}.

\bibitem{Kallenberg2017}
O.~Kallenberg.
\textit{Random Measures, Theory and Applications}.
Springer, 2017.
DOI: \href{https://doi.org/10.1007/978-3-319-41598-7}{\nolinkurl{10.1007/978-3-319-41598-7}}.

\bibitem{Kamalutdinov2017}
K.~G.~Kamalutdinov.
\textit{On mappings that preserve metric order}.
Siberian Electronic Mathematical Reports 14 (2017), pp.~1434--1439.
DOI: \href{https://doi.org/10.17377/semi.2017.14.122}{\nolinkurl{10.17377/semi.2017.14.122}}.

\bibitem{Kendall1974}
D.~G.~Kendall.
\textit{Foundations of a theory of random sets}.
In \textit{Stochastic Geometry: A Tribute to the Memory of Rollo Davidson}.
Ed. by E.~F.~Harding and D.~G.~Kendall.
Wiley, 1974, pp.~322--376.

\bibitem{Khezeli2023}
A.~Khezeli.
\textit{A Unified Framework for Generalizing the {Gromov--Hausdorff} Metric}.
Probability Surveys 20 (2023), pp.~837--896.
DOI: \href{https://doi.org/10.1214/20-PS340}{\nolinkurl{10.1214/20-PS340}}.
arXiv: \href{https://arxiv.org/abs/1812.03760v5}{\nolinkurl{1812.03760v5}}.

\bibitem{Kingman1993}
J.~F.~C.~Kingman.
\textit{Poisson Processes}.
Oxford Studies in Probability.
Vol.~3.
Oxford University Press, 1993.
ISBN~\nolinkurl{0198536933}.

\bibitem{Kisielewicz2013}
M.~Kisielewicz.
\textit{Stochastic Differential Inclusions and Applications}.
Springer, 2013.
DOI: \href{https://doi.org/10.1007/978-1-4614-6756-4}{\nolinkurl{10.1007/978-1-4614-6756-4}}.

\bibitem{Kisielewicz2020}
M.~Kisielewicz.
\textit{Set-Valued Stochastic Integrals and Applications}.
Springer, 2020.
DOI: \href{https://doi.org/10.1007/978-3-030-40329-4}{\nolinkurl{10.1007/978-3-030-40329-4}}.

\bibitem{Klee1953}
V.~L.~Klee.
\textit{Convex bodies and periodic homeomorphisms in {Hilbert} space}.
Transactions of the American Mathematical Society 74 (1953), pp.~10--43.
DOI: \href{https://doi.org/10.1090/S0002-9947-1953-0054850-X}{\nolinkurl{10.1090/S0002-9947-1953-0054850-X}}.

\bibitem{KruseMeyer1987}
R.~Kruse and K.~D.~Meyer.
\textit{Statistics with Vague Data}.
D. Reidel, 1987.
DOI: \href{https://doi.org/10.1007/978-94-009-3943-1}{\nolinkurl{10.1007/978-94-009-3943-1}}.

\bibitem{Kurowski2022}
K.~Kurowski.
\textit{Isometries in {Hausdorff} metric}.
In \textit{20 Years of the Faculty of Mathematics and Information Science, Warsaw University of Technology}.
Ed. by K.~Chełmiński, P.~Górka, and A.~Kubica.
Warsaw University of Technology Press, Warsaw, 2022, pp.~127--140.
\url{https://ww2.mini.pw.edu.pl/wp-content/uploads/2022_monografia_minipw2.pdf}.

\bibitem{Lantuejoul2002}
C.~Lantuéjoul.
\textit{Geostatistical Simulation: Models and Algorithms}.
Springer, 2002.
DOI: \href{https://doi.org/10.1007/978-3-662-04808-5}{\nolinkurl{10.1007/978-3-662-04808-5}}.

\bibitem{LastPenrose2017}
G.~Last and M.~Penrose.
\textit{Lectures on the {Poisson} Process}.
Institute of Mathematical Statistics Textbooks.
Vol.~7.
Cambridge University Press, 2017.
DOI: \href{https://doi.org/10.1017/9781316104477}{\nolinkurl{10.1017/9781316104477}}.

\bibitem{LeinsterMeckes2016}
T.~Leinster and M.~W.~Meckes.
\textit{Maximizing Diversity in Biology and Beyond}.
Entropy 18.3, Art.~88 (2016).
DOI: \href{https://doi.org/10.3390/e18030088}{\nolinkurl{10.3390/e18030088}}.

\bibitem{Leskela2024}
L.~Leskel{\"a}.
\textit{Information divergences and likelihood ratios of {Poisson} processes and point patterns}.
IEEE Transactions on Information Theory 70.12 (2024), pp.~9084--9101.
DOI: \href{https://doi.org/10.1109/TIT.2024.3472448}{\nolinkurl{10.1109/TIT.2024.3472448}}.

\bibitem{LiOguraKreinovich2002}
S.~Li, Y.~Ogura, and V.~Kreinovich.
\textit{Limit Theorems and Applications of Set-Valued and Fuzzy Set-Valued Random Variables}.
Kluwer Academic Publishers, 2002.
DOI: \href{https://doi.org/10.1007/978-94-015-9932-0}{\nolinkurl{10.1007/978-94-015-9932-0}}.

\bibitem{Mahler2007}
R.~P.~S.~Mahler.
\textit{Statistical Multisource-Multitarget Information Fusion}.
Artech House, 2007.
ISBN~\nolinkurl{9781596930926}.

\bibitem{Maisonneuve1974}
B.~Maisonneuve.
\textit{Systèmes régénératifs}.
Astérisque 15.
Société mathématique de France, 1974.
\url{https://www.numdam.org/item/AST_1974__15__1_0/}.

\bibitem{MaseTakeda2001}
{間瀬茂}，{武田純}.
\textit{空間データモデリング. 空間統計学の応用}.
データサイエンス・シリーズ 7.
共立出版, 2001.
ISBN~\nolinkurl{9784320120068}.

\bibitem{Matheron1969}
G.~Matheron.
\textit{Théorie des ensembles aléatoires}.
Les Cahiers du Centre de morphologie mathématique 4.
École des mines de Paris, Paris, 1969, 54~pp.

\bibitem{Matheron1975}
G.~Matheron.
\textit{Random Sets and Integral Geometry}.
Wiley, 1975.
ISBN~\nolinkurl{9780471576211}.

\bibitem{MeckeSchneiderStoyanWeil1990}
J.~Mecke, R.~Schneider, D.~Stoyan, and W.~Weil.
\textit{Stochastische Geometrie}.
DMV-Seminar.
Vol.~16.
Birkhäuser, 1990.
DOI: \href{https://doi.org/10.1007/978-3-0348-7029-0}{\nolinkurl{10.1007/978-3-0348-7029-0}}.

\bibitem{MeesterRoy1996}
R.~Meester and R.~Roy.
\textit{Continuum Percolation}.
Cambridge Tracts in Mathematics.
Vol.~119.
Cambridge University Press, 1996.

\bibitem{Meizis2020}
R.~Meizis.
\textit{Convergence of metric two-level measure spaces}.
Stochastic Processes and their Applications 130.6 (2020), pp.~3499--3539.
DOI: \href{https://doi.org/10.1016/j.spa.2019.10.002}{\nolinkurl{10.1016/j.spa.2019.10.002}}.
arXiv: \href{https://arxiv.org/abs/1805.00853v3}{\nolinkurl{1805.00853v3}}.

\bibitem{Memoli2011}
F.~Mémoli.
\textit{Gromov--Wasserstein Distances and the Metric Approach to Object Matching}.
Foundations of Computational Mathematics 11.4 (2011), pp.~417--487.
DOI: \href{https://doi.org/10.1007/s10208-011-9093-5}{\nolinkurl{10.1007/s10208-011-9093-5}}.

\bibitem{Michael1951}
E.~Michael.
\textit{Topologies on Spaces of Subsets}.
Transactions of the American Mathematical Society 71.1 (1951), pp.~152--182.
DOI: \href{https://doi.org/10.1090/S0002-9947-1951-0042109-4}{\nolinkurl{10.1090/S0002-9947-1951-0042109-4}}.

\bibitem{Miermont2009}
G.~Miermont.
\textit{Tessellations of random maps of arbitrary genus}.
Annales scientifiques de l'École Normale Supérieure 42.5 (2009), pp.~725--781.
DOI: \href{https://doi.org/10.24033/asens.2108}{\nolinkurl{10.24033/asens.2108}}.

\bibitem{Mikhailov2018}
I.~A.~Mikhailov.
\textit{Hausdorff mapping: $1$-Lipschitz and isometry properties}.
Moscow University Mathematics Bulletin 73.6 (2018), pp.~211--216.
DOI: \href{https://doi.org/10.3103/S0027132218060013}{\nolinkurl{10.3103/S0027132218060013}}.
arXiv: \href{https://arxiv.org/abs/1710.08472}{\nolinkurl{1710.08472}}.
本文で引用する定理・命題・系の番号は出版版による.

\bibitem{Molchanov1993Unions}
I.~Molchanov.
\textit{Limit Theorems for Unions of Random Closed Sets}.
Lecture Notes in Mathematics.
Vol.~1561.
Springer, 1993.
DOI: \href{https://doi.org/10.1007/BFb0073527}{\nolinkurl{10.1007/BFb0073527}}.

\bibitem{Molchanov1997Boolean}
I.~Molchanov.
\textit{Statistics of the Boolean Model for Practitioners and Mathematicians}.
Wiley, 1997.
ISBN~\nolinkurl{0471971022}.

\bibitem{Molchanov2017}
I.~Molchanov.
\textit{Theory of Random Sets}.
2nd ed.
Probability Theory and Stochastic Modelling.
Vol.~87.
Springer, 2017.
DOI: \href{https://doi.org/10.1007/978-1-4471-7349-6}{\nolinkurl{10.1007/978-1-4471-7349-6}}.

\bibitem{MolchanovMolinari2018}
I.~Molchanov and F.~Molinari.
\textit{Random Sets in Econometrics}.
Cambridge University Press, 2018.
DOI: \href{https://doi.org/10.1017/9781316392973}{\nolinkurl{10.1017/9781316392973}}.

\bibitem{Moller1994}
J.~Møller.
\textit{Lectures on Random Voronoi Tessellations}.
Springer, 1994.
DOI: \href{https://doi.org/10.1007/978-1-4612-2652-9}{\nolinkurl{10.1007/978-1-4612-2652-9}}.

\bibitem{MollerWaagepetersen2004}
J.~Møller and R.~P.~Waagepetersen.
\textit{Statistical Inference and Simulation for Spatial Point Processes}.
Chapman \& Hall/CRC, 2004.
ISBN~\nolinkurl{9781584882657}.

\bibitem{MullaneEtAl2011}
J.~Mullane, B.-N.~Vo, M.~Adams, and B.-T.~Vo.
\textit{Random Finite Sets for Robot Mapping \& SLAM. New Concepts in Autonomous Robotic Map Representations}.
Springer, 2011.
DOI: \href{https://doi.org/10.1007/978-3-642-21390-8}{\nolinkurl{10.1007/978-3-642-21390-8}}.

\bibitem{Munkres2013}
J.~R.~Munkres.
\textit{Topology}.
2nd ed.
Pearson New International Edition.
Pearson Education Limited, Harlow, 2013.
ISBN~\nolinkurl{9781292023625}.

\bibitem{NakajimaShioyaCompactification}
H.~Nakajima and T.~Shioya.
\textit{A Natural Compactification of the {Gromov--Hausdorff} Space}.
Geometriae Dedicata 218, Art.~10 (2024).
DOI: \href{https://doi.org/10.1007/s10711-023-00852-5}{\nolinkurl{10.1007/s10711-023-00852-5}}.
arXiv: \href{https://arxiv.org/abs/2109.14853v1}{\nolinkurl{2109.14853v1}}.

\bibitem{Nguyen2006}
H.~T.~Nguyen.
\textit{An Introduction to Random Sets}.
Chapman \& Hall/CRC, 2006.
DOI: \href{https://doi.org/10.1201/9781420010619}{\nolinkurl{10.1201/9781420010619}}.

\bibitem{Niemiec2012}
P.~Niemiec.
\textit{Extending maps in {Hilbert} manifolds}.
Bulletin of the Polish Academy of Sciences. Mathematics 60.3 (2012), pp.~295--306.
DOI: \href{https://doi.org/10.4064/ba60-3-9}{\nolinkurl{10.4064/ba60-3-9}}.
arXiv: \href{https://arxiv.org/abs/1107.1494v1}{\nolinkurl{1107.1494v1}}.

\bibitem{Nies2013}
A.~Nies.
\textit{Notes from {Hausdorff Institute} talk. The complexity of similarity relations for {Polish} metric spaces}.
Oct.~10, 2013.
\href{https://www.cs.auckland.ac.nz/~nies/talks/2013/Nies_HIM_PolishSpaces.pdf}{University of Auckland}.

\bibitem{OhserMucklich2000}
J.~Ohser and F.~Mücklich.
\textit{Statistical Analysis of Microstructures in Materials Science}.
Wiley, 2000.
ISBN~\nolinkurl{9780471974864}.

\bibitem{OhserSchladitz2009}
J.~Ohser and K.~Schladitz.
\textit{3D Images of Materials Structures: Processing and Analysis}.
Wiley-VCH, 2009.
DOI: \href{https://doi.org/10.1002/9783527628308}{\nolinkurl{10.1002/9783527628308}}.

\bibitem{OkabeEtAl2000}
A.~Okabe, B.~Boots, K.~Sugihara, and S.~N.~Chiu.
\textit{Spatial Tessellations: Concepts and Applications of Voronoi Diagrams}.
2nd ed.
Wiley, 2000.
DOI: \href{https://doi.org/10.1002/9780470317013}{\nolinkurl{10.1002/9780470317013}}.

\bibitem{Parthasarathy2005}
K.~R.~Parthasarathy.
\textit{Probability Measures on Metric Spaces}.
AMS Chelsea Publishing, Providence, RI, 2005.
DOI: \href{https://doi.org/10.1090/chel/352}{\nolinkurl{10.1090/chel/352}}.

\bibitem{Penev2023}
I.~Penev.
\textit{Coloring {$(4K_1,C_4,C_6)$}-free graphs}.
Discrete Mathematics 346.11, Art.~113225 (2023).
DOI: \href{https://doi.org/10.1016/j.disc.2022.113225}{\nolinkurl{10.1016/j.disc.2022.113225}}.

\bibitem{RepovsSemenovScepin1997}
D.~Repov{\v{s}}, P.~V.~Semenov, and {\v{S}}{\v{c}}epin, Evgenij V.
\textit{On exact {Milyutin} mappings}.
Topology and its Applications 81.3 (1997), pp.~197--205.
DOI: \href{https://doi.org/10.1016/S0166-8641(97)00033-3}{\nolinkurl{10.1016/S0166-8641(97)00033-3}}.

\bibitem{Resnick1987}
S.~I.~Resnick.
\textit{Extreme Values, Regular Variation and Point Processes}.
Springer, 1987.
DOI: \href{https://doi.org/10.1007/978-0-387-75953-1}{\nolinkurl{10.1007/978-0-387-75953-1}}.

\bibitem{Ristic2013}
B.~Ristic.
\textit{Particle Filters for Random Set Models}.
Springer, 2013.
DOI: \href{https://doi.org/10.1007/978-1-4614-6316-0}{\nolinkurl{10.1007/978-1-4614-6316-0}}.

\bibitem{RockafellarWets1998}
R.~T.~Rockafellar and R.~J.-B.~Wets.
\textit{Variational Analysis}.
Springer, 1998.

\bibitem{Rosenfeld1981}
A.~Rosenfeld, ed.
\textit{Image Modeling}.
Academic Press, 1981.
ISBN~\nolinkurl{9780125973205}.

\bibitem{Rota1964}
G.-C.~Rota.
\textit{On the foundations of combinatorial theory. {I}. Theory of {Möbius} functions}.
Zeitschrift für Wahrscheinlichkeitstheorie und Verwandte Gebiete 2.4 (1964), pp.~340--368.
DOI: \href{https://doi.org/10.1007/BF00531932}{\nolinkurl{10.1007/BF00531932}}.

\bibitem{Schmidt2015}
V.~Schmidt, ed.
\textit{Stochastic Geometry, Spatial Statistics and Random Fields: Models and Algorithms}.
Springer, 2015.
DOI: \href{https://doi.org/10.1007/978-3-319-10064-7}{\nolinkurl{10.1007/978-3-319-10064-7}}.

\bibitem{Schneider2014}
R.~Schneider.
\textit{Convex Bodies: The Brunn–Minkowski Theory}.
2nd ed.
Cambridge University Press, 2014.
ISBN~\nolinkurl{9781107601017}.

\bibitem{SchneiderWeil2008}
R.~Schneider and W.~Weil.
\textit{Stochastic and Integral Geometry}.
Springer, 2008.
DOI: \href{https://doi.org/10.1007/978-3-540-78859-1}{\nolinkurl{10.1007/978-3-540-78859-1}}.

\bibitem{Serra1982}
J.~Serra.
\textit{Image Analysis and Mathematical Morphology}.
Academic Press, 1982.

\bibitem{Shafer1976}
G.~Shafer.
\textit{A Mathematical Theory of Evidence}.
Princeton University Press, 1976.
ISBN~\nolinkurl{9780691100425}.

\bibitem{Shioya}
T.~Shioya.
\textit{Metric Measure Geometry. Gromov's Theory of Convergence and Concentration of Metrics and Measures}.
IRMA Lectures in Mathematics and Theoretical Physics.
Vol.~25.
European Mathematical Society, 2016.
DOI: \href{https://doi.org/10.4171/158}{\nolinkurl{10.4171/158}}.
arXiv: \href{https://arxiv.org/abs/1410.0428v1}{\nolinkurl{1410.0428v1}}.

\bibitem{Spodarev2013}
E.~Spodarev, ed.
\textit{Stochastic Geometry, Spatial Statistics and Random Fields: Asymptotic Methods}.
Lecture Notes in Mathematics.
Vol.~2068.
Springer, 2013.
DOI: \href{https://doi.org/10.1007/978-3-642-33305-7}{\nolinkurl{10.1007/978-3-642-33305-7}}.

\bibitem{StoyanMecke1983}
D.~Stoyan and J.~Mecke.
\textit{Stochastische Geometrie: eine Einführung}.
Akademie-Verlag, Berlin, 1983.

\bibitem{StoyanStoyan1994}
D.~Stoyan and H.~Stoyan.
\textit{Fractals, Random Shapes and Point Fields: Methods of Geometrical Statistics}.
Wiley, 1994.
ISBN~\nolinkurl{9780471937579}.

\bibitem{SugenoMurofushi1993}
{菅野道夫}，{室伏俊明}.
\textit{ファジィ測度}.
講座ファジィ 3.
日刊工業新聞社, 1993.
ISBN~\nolinkurl{9784526032646}.

\bibitem{Torquato2002}
S.~Torquato.
\textit{Random Heterogeneous Materials: Microstructure and Macroscopic Properties}.
Springer, 2002.
DOI: \href{https://doi.org/10.1007/978-1-4757-6355-3}{\nolinkurl{10.1007/978-1-4757-6355-3}}.

\bibitem{Tsarkov2018}
I.~G.~Tsar'kov.
\textit{Stability of the relative {Chebyshev} projection in polyhedral spaces}.
Trudy Instituta Matematiki i Mekhaniki UrO RAN 24.4 (2018), pp.~235--245.
DOI: \href{https://doi.org/10.21538/0134-4889-2018-24-4-235-245}{\nolinkurl{10.21538/0134-4889-2018-24-4-235-245}}.
ロシア語.

\bibitem{Valov2009}
V.~Valov.
\textit{Probability measures and {Milyutin} maps between metric spaces}.
Journal of Mathematical Analysis and Applications 350.2 (2009), pp.~723--730.
DOI: \href{https://doi.org/10.1016/j.jmaa.2008.06.003}{\nolinkurl{10.1016/j.jmaa.2008.06.003}}.
arXiv: \href{https://arxiv.org/abs/0801.1721v2}{\nolinkurl{0801.1721v2}}.

\bibitem{Villani2009}
C.~Villani.
\textit{Optimal Transport: Old and New}.
Grundlehren der mathematischen Wissenschaften.
Vol.~338.
Springer-Verlag, Berlin, 2009.
DOI: \href{https://doi.org/10.1007/978-3-540-71050-9}{\nolinkurl{10.1007/978-3-540-71050-9}}.

\bibitem{WangKlir2009}
Z.~Wang and G.~J.~Klir.
\textit{Generalized Measure Theory}.
Springer, 2009.
DOI: \href{https://doi.org/10.1007/978-0-387-76852-6}{\nolinkurl{10.1007/978-0-387-76852-6}}.

\bibitem{Weil2007}
W.~Weil, ed.
\textit{Stochastic Geometry. Lectures given at the C.I.M.E. Summer School held in Martina Franca, Italy, September 13--18, 2004}.
Lecture Notes in Mathematics.
Vol.~1892.
Springer, 2007.
DOI: \href{https://doi.org/10.1007/3-540-38174-0}{\nolinkurl{10.1007/3-540-38174-0}}.

\bibitem{Witz2015}
E.~Witz.
\textit{Symmetric Product Graphs}.
Master's thesis.
Rochester Institute of Technology, 2015.
\url{https://repository.rit.edu/theses/8641/}.

\bibitem{YagerLiu2008}
R.~R.~Yager and L.~Liu, eds.
\textit{Classic Works of the Dempster–Shafer Theory of Belief Functions}.
Springer, 2008.
DOI: \href{https://doi.org/10.1007/978-3-540-44792-4}{\nolinkurl{10.1007/978-3-540-44792-4}}.

\bibitem{ZhangLiWangGao2007}
{\ChineseNames {张文修}，{李寿梅}，{汪振鹏}，{高勇}.
集值随机过程引论.
科学出版社, 2007.
ISBN~\nolinkurl{9787030195692}.}

\bibitem{Zsigmondy1892}
K.~Zsigmondy.
\textit{Zur {Theorie} der {Potenzreste}}.
Monatshefte f{\"u}r Mathematik und Physik 3 (1892), pp.~265--284.
DOI: \href{https://doi.org/10.1007/BF01692444}{\nolinkurl{10.1007/BF01692444}}.
\end{thebibliography}
\end{document}